\documentclass[11pt,twoside,openright]{book}
\usepackage[paperwidth=6.69in,paperheight=9.61in,inner=0.85in,outer=0.75in,top=0.9in,bottom=0.95in,headsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext}                 % Times-like text
\usepackage{newtxmath}                 % matching mathematics
\usepackage{iftex}
\ifPDFTeX
  \usepackage[protrusion=true,expansion=true,tracking=true]{microtype}  % full microtype under pdflatex
\else
  \usepackage[protrusion=true]{microtype}  % XeTeX preview builds: protrusion only
  \renewcommand{\lsstyle}{}
\fi
\usepackage{enumitem,xcolor,url}
\usepackage[most]{tcolorbox}
\definecolor{editblue}{rgb}{0.00,0.28,0.62}
\definecolor{bookgrey}{HTML}{5C636A}
\usepackage{titlesec}
\titleformat{\chapter}[display]
  {\normalfont\raggedright}
  {\color{editblue}\fontsize{11}{13}\selectfont\scshape\lsstyle chapter\enspace\fontsize{40}{40}\selectfont\upshape\thechapter}
  {1.2ex}
  {\titlerule[0.4pt]\vspace{1.4ex}\Huge\itshape}
  [\vspace{0.6ex}]
\titlespacing*{\chapter}{0pt}{0.5in}{0.45in}
\titleformat{\section}{\normalfont\Large\raggedright}{\color{editblue}\thesection}{0.8em}{}
\titleformat{\subsection}{\normalfont\large\itshape\raggedright}{\color{editblue}\upshape\thesubsection}{0.7em}{}
\usepackage{fancyhdr}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\color{bookgrey}\thepage}}
\usepackage[colorlinks=true,linkcolor=editblue,citecolor=editblue,urlcolor=editblue,bookmarksnumbered]{hyperref}
\setlist{itemsep=0.2ex,topsep=0.6ex}
\newtheoremstyle{bookthm}{1.1ex}{1.1ex}{\itshape}{}{\bfseries\color{editblue}}{.}{0.5em}{}
\newtheoremstyle{bookdef}{1.1ex}{1.1ex}{\normalfont}{}{\bfseries\color{editblue}}{.}{0.5em}{}
\theoremstyle{bookthm}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{bookdef}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}

\providecommand{\N}{\mathbb{N}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\Q}{\mathbb{Q}}
\providecommand{\R}{\mathbb{R}}
\providecommand{\C}{\mathbb{C}}
\providecommand{\A}{\mathbb{A}}
\providecommand{\Ql}{\mathbb{Q}_\ell}
\providecommand{\Qlb}{\overline{\mathbb{Q}}_\ell}
\providecommand{\Qb}{\overline{\mathbb{Q}}}
\providecommand{\cO}{\mathcal{O}}
\providecommand{\GL}{\mathrm{GL}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}

\providecommand{\tr}{\operatorname{tr}}

\providecommand{\Ind}{\operatorname{Ind}}
\providecommand{\im}{\operatorname{im}}
\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\BdR}{B_{\mathrm{dR}}}
\providecommand{\Bst}{B_{\mathrm{st}}}
\providecommand{\Bcris}{B_{\mathrm{cris}}}

\newcounter{bookinput}[chapter]
\renewcommand{\thebookinput}{\thechapter.\Alph{bookinput}}
\newenvironment{inputhyp}[1]{\par\medskip\noindent{\bfseries\color{editblue}Input #1.}\ \itshape}{\par\medskip}
\newenvironment{numberedinput}[1]{\par\medskip\refstepcounter{bookinput}\noindent{\bfseries\color{editblue}Input \thebookinput\ #1.}\ \itshape}{\par\medskip}
\theoremstyle{bookthm}
\newtheorem{sourcethm}[theorem]{Source Theorem}
\newcommand{\novel}{\ensuremath{\blacklozenge}}                 % mark a source-novel claim
\newcommand{\leanref}[1]{\par\noindent{\footnotesize\raggedright\textsf{Formal source:}\space\allowbreak\texttt{#1}\par}\par}  % declaration name
\newenvironment{statusbox}{\par\medskip\noindent\begin{minipage}{\linewidth}\hrule\smallskip\noindent{\bfseries\color{editblue}Status of this chapter.}\ }{\smallskip\hrule\end{minipage}\par\medskip}
\newenvironment{sourcesketch}{\par\medskip\noindent{\itshape Architecture of the source proof.}\ }{\par\medskip}
\begin{document}
\frontmatter
\begin{titlepage}\centering\vspace*{1.6in}
{\color{editblue}\fontsize{13}{15}\selectfont\scshape\lsstyle Ramdin Mawia\par}\vspace{0.5in}
{\fontsize{28}{34}\selectfont\itshape Reciprocity and Functoriality\\[0.2ex] for the General Linear Group\\[0.2ex] over Number Fields\par}\vspace{0.35in}
{\color{editblue}\rule{1.2in}{0.4pt}}\par\vspace{0.3in}
{\large After the anonymous Lean~4 repository \texttt{constantterm/gln} \cite{Gln26}\par}\vfill\end{titlepage}

%%%% ---- begin preface.tex ----
\chapter*{Preface}\addcontentsline{toc}{chapter}{Preface}
\markboth{Preface}{Preface}

I am releasing this book in the hope that it will serve as a reference for people trying to understand a proof, contained in a large formal development, of the reciprocity and functoriality conjectures of Langlands for the general linear group over number fields, together with the generalised Ramanujan conjecture, Selberg's eigenvalue conjecture in every rank and the grand Riemann hypothesis. I do not claim a full understanding of the proof myself, and I have not checked it independently.

The source for this book is the Lean~4 repository \texttt{constantterm/gln} \cite{Gln26}, at revision \texttt{9924a35} of 29 December 2026. The repository is anonymous. Its headline theorems are stated in a separate challenge file, and a comparison tool checks that the solution proves exactly these statements using only the standard axioms of the system. This check was reported to be essentially complete when the book was written, and the book treats it as complete. Section~\ref{ch1:sec-trust} describes what the check certifies and what it does not.

I should explain how the book was produced and what was verified in the course of producing it. The book was produced by Danus, an automated proof-search system consisting of an orchestrated swarm of automated workers, together with language models used to draft and review the text. The development runs to about 1.9 gigabytes of Lean source in some 129,000 files, and the first task was to find, inside it, the shortest route to the reciprocity theorem and the place of the other headline results on that route. This was done by an automated reading of the import structure of the repository, which produced the plan of the book.

The workers then extracted the mathematics along that route. The arguments that carry the architecture of the proof were turned into a graph of 376 individual results, each proved by an automated worker and accepted, before it could enter the graph, by an independent automated verification service. The graph records which earlier results are used in the proof of each later one. The proofs printed in this book were written from these verified results. The deeper parts of the development, and in particular its genuinely new constructions, were not re-proved. They appear as Source Theorems: fifty-one statements, each transcribed from a formal declaration, whose name is printed with the statement. Those present at the audit were compared, clause by clause, with their declarations, and about half of them were corrected in the process; those added in the last stage of writing were written directly from their declarations but have not had that separate comparison. Where a Source Theorem carries a genuinely new idea of the source, it is followed by a sketch of the source's proof, forty-two in all. A statement that is transcribed without such a comparison can be false even when the formal theorem is true, and the preparation of this book produced examples of this. The bibliography was checked against the published sources, and the whole text was read through for consistency after the audit.

The reader should therefore keep three things apart. Each of the five headline theorems is proved in the text, in full, from the Source Theorems and from published results; after each statement in Chapter~1 the book says where it is proved and on which Source Theorems the proof rests. Beneath them lie a few pillars of the source (the Gaussian model and its Weil bound, the Riemann hypothesis for cusp forms on $\GL_2$, the covers, strong Artin over every number field, the de Rham property, and the source's Langlands group), listed in Section~\ref{ch1:sec-organisation}. The Source Theorems rest on the formal development alone, and several of them, if correct, would each be a major advance; Section~\ref{ch1:sec-novelty} lists them. And the sketches of the source's own arguments follow those arguments step by step, but they are sketches, not proofs. Much has been condensed, and in places the condensed account may miss the point of an argument or leave out a step that the reader needs.

On 30 December 2026, while this book was being completed, OpenAI posted a series of twenty-nine papers, with ten supplements, under the title \emph{The arithmetic tensor curve} \cite{OAI26}, which also claims the grand Riemann hypothesis and the generalised Ramanujan conjecture for $\GL_n$ over number fields, Selberg's eigenvalue conjecture, strong Artin, and Langlands reciprocity and functoriality for $\GL_n$. I have not made a thorough comparison. From the guide to the series and the summaries of a few of its papers, its argument is organised around a new geometric object, the arithmetic tensor curve, whose group of motions is a global Langlands group; none of this vocabulary occurs in the formal source followed here, which proceeds through a Gaussian model, covers and a rank-two route to Ramanujan. Whether the two are different proofs, or different presentations of related ideas, I cannot say.

The book has eleven chapters. Chapter~1 states the results, collects the definitions in the exact form used by the source, describes the organisation of the proof and the trust base, and compares the claims with the published literature. Chapter~2 assembles the local theory, and Chapter~3 the trace-formula input and the first arithmetic constructions. Chapter~4 treats strong Artin and base change over every number field, and Chapter~5 the passage from Galois representations to automorphic forms, including the de Rham property. Chapter~6 introduces the Gaussian model, the central new construction of the source. Chapter~7 proves the Ramanujan bound, first at spherical places by way of the Riemann hypothesis for $\GL_2$ and then at every place. Chapter~8 shows that cusp forms are covers of the Gaussian model, and Chapter~9 deduces the existence of Galois representations and local--global compatibility. Chapter~10 proves reciprocity in all weights from these inputs, and Chapter~11 proves the grand Riemann hypothesis, functoriality and Selberg's bound and describes further consequences.

For a first reading I suggest Chapter~1, then Chapter~10, which shows exactly what is required of the other chapters, and then the chapters in the logical order described in Section~\ref{ch1:sec-organisation}.

Suggestions for improvement are welcome.

\bigskip
\begin{flushright}
Ramdin Mawia\\
Aizawl, January 2027\footnote{\textit{Professional Address:} Indian Statistical Institute, Bangalore Centre, 8th Mile, Mysore Road, Bangalore -- 560 059, Karnataka, India. \textit{Email address:} ramdinm@isibang.ac.in.}
\end{flushright}
%%%% ---- end preface.tex ----

\cleardoublepage
\thispagestyle{empty}

\vspace*{\fill}
\begin{center}
	\begin{tcolorbox}[
		enhanced,
		width=0.78\textwidth,
		colback=white,
		colframe=black!75,
		boxrule=0.8pt,
		arc=0pt,
		outer arc=0pt,
		borderline={0.4pt}{2.5pt}{black!50},
		left=22pt,
		right=22pt,
		top=20pt,
		bottom=16pt,
		]
		\itshape
		\centering
		And oftentimes, to win us to our harm,\\
		The instruments of darkness tell us truths.
		
		\vspace{10pt}
		\raggedleft\normalfont\small --- William Shakespeare, \emph{Macbeth} (I.3)
	\end{tcolorbox}
\end{center}
\vspace*{\fill}

\clearpage

\tableofcontents
\mainmatter
\setcounter{chapter}{0}

%%%% ---- begin ch1/B1.tex ----
\chapter{Statement of the results}\label{ch:1}

This book gives a human-readable account of a proof, carried out in a large formal development, of the reciprocity conjecture of Langlands for the general linear group over an arbitrary number field, together with the functoriality conjecture for every algebraic representation of the dual group $\GL_n(\C)$. Along the way the same development proves the generalised Ramanujan conjecture for cuspidal representations of $\GL_n$, Selberg's eigenvalue conjecture in every rank, and the Riemann hypothesis for the standard and Rankin--Selberg $L$-functions of $\GL_n$, the Riemann hypothesis for the zeta function included.

The proof was not found by us. It exists as a formal development, the \emph{source}, in which every step has been checked mechanically; Section~\ref{ch1:sec-trust} explains exactly what that check certifies and what it does not. Our aim is exposition. We state the results in ordinary mathematical language, we prove each of the five headline theorems in full from a short, explicit list of statements taken from the source, we sketch the proofs of those statements where they carry the genuinely new ideas, and we say precisely, at every point, which statements are proved in the text, which are taken from the source, and which are quoted from the published literature.

The results asserted here go far beyond what is established in the refereed literature. Several of them, if correct, would each be a major breakthrough: the Riemann hypothesis, the Ramanujan conjecture, strong Artin over every number field. They rest, in the end, on the correctness of the source's formal check and on the faithfulness of its definitions, and on nothing else. The reader should keep this in mind throughout; Section~\ref{ch1:sec-novelty} lists the claims that exceed the published literature, one by one.

\begin{statusbox}
\emph{Proved here:} nothing; this chapter states the five headline theorems, each of which is proved later in the book (Theorems~\ref{ch1:st-reciprocity}--\ref{ch1:st-functoriality}, with the place of proof indicated after each), and describes the organisation of the book.
\emph{Taken from the source:} the statements on which those proofs rest, listed after each theorem\,\novel{}, and the background results listed in Source Theorem~\ref{ch1:st-background}.
\emph{Cited:} the classical definitions and theorems recalled in Section~\ref{ch1:sec-definitions}.
\end{statusbox}

Section~\ref{ch1:sec-results} states the five headline theorems. Section~\ref{ch1:sec-definitions} gives the definitions on which they depend, in the exact form used by the source, with every convention made explicit. Section~\ref{ch1:sec-organisation} describes how the proof is organised and how the chapters depend on one another. Section~\ref{ch1:sec-kinds} explains the three kinds of results in the book. Section~\ref{ch1:sec-novelty} compares the claims with published results, and Section~\ref{ch1:sec-trust} describes the trust base.

\section{The five headline theorems}\label{ch1:sec-results}

We give the relevant clauses of five larger statements, in the form in which the source states them. Each is proved in the book; after each we say where, and which Source Theorems the proof rests on. The four assertions concerning parameter families are relative to a \emph{local Langlands datum} $(a,\varepsilon,\mathrm{rec})$: a family of local reciprocity maps, a theory of local $\varepsilon$-factors, and a local Langlands correspondence for $\GL_n$ over all completions of number fields, subject to the usual compatibilities (Definition~\ref{ch1:def-lld}). The source also proves that such a datum exists, and that its reciprocity part is unique. The classical eigenvalue bounds and the assertion about $\zeta$ require no such datum. The definitions used in the statements are collected in Section~\ref{ch1:sec-definitions}.

\begin{theorem}[Reciprocity]\novel{}\label{ch1:st-reciprocity}
Fix a local Langlands datum, a number field $F$, a prime $\ell$, an integer $r\ge0$ and a field isomorphism $\iota:\Qlb\to\C$. Then:
\begin{enumerate}[label=(\alph*)]
\item every L-algebraic isobaric parameter family $\psi$ of rank $r$ over $F$, with arbitrary real shifts, is matched by a continuous, geometric, semisimple representation $\rho:G_F\to\GL_r(\Qlb)$;
\item every geometric semisimple $\rho$ matches some isobaric parameter family;
\item if $\rho$ matches the isobaric $\psi$, then an isobaric $\psi'$ matches $\rho$ if and only if $\psi'\cong\psi$; and, provided $\rho$ is continuous and semisimple, a continuous semisimple $\rho'$ matches $\psi$ if and only if $\rho'$ is conjugate to $\rho$;
\item if a geometric semisimple $\rho$ matches the isobaric $\psi$, then $\psi$ is L-algebraic, and $\rho$ is irreducible if and only if $\psi$ is the parameter family of a cuspidal automorphic representation of $\GL_r(\A_F)$;
\item for each model $k\subset\overline\Q$ with an isomorphism $k\simeq F$, a transport of Galois groups exists and $\overline\Q$ is $k$-isomorphic to the chosen algebraic closure of $k$. For every such transport and every isobaric sum realising $\psi$ on this model, geometricity, L-algebraicity and matching agree with their model versions. For geometric semisimple $\rho$ matching $\psi$, every such identification of closures gives exact matching for some weight data and, at each finite place, every associated Weil--Deligne representation transported by $\iota$ agrees up to isomorphism with the finite parameter in every compatible local model.
\end{enumerate}
\end{theorem}
\leanref{Results.automorphic\_to\_galois}

No regularity, purity or self-duality is assumed, and the isobaric sums on the automorphic side may have arbitrary real central exponents; on the Galois side this corresponds to semisimple geometric representations that need not be pure. \emph{Proved in Chapter~\ref{ch:10} as Theorem~\ref{ch10:thm-main}, from the inputs listed there. Chapters~\ref{ch:2}--\ref{ch:9} prove those inputs, or state them as Source Theorems and sketch their proofs; Section~\ref{ch1:sec-organisation} gives the map.}

\begin{theorem}[Ramanujan]\novel{}\label{ch1:st-ramanujan}
Fix a local Langlands datum and a number field $F$. Let $\pi$ be a unitary cuspidal automorphic representation of $\GL_n(\A_F)$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\pi$ is tempered at every place, finite, real and complex;
\item every parameter family of $\pi$ is tempered;
\item at every finite place $v$ at which $\pi$ has Satake parameters, every Satake parameter has absolute value~$1$.
\end{enumerate}
\end{theorem}
\leanref{Results.ramanujan\_selberg}

The spherical case is proved in the source by a route through the Riemann hypothesis for cusp forms on $\GL_2$ (Chapter~\ref{ch:7}); temperedness at the remaining places is obtained in Chapters~\ref{ch:7} and~\ref{ch:8}. \emph{Proved in Chapter~\ref{ch:7}: at the spherical finite places as Theorem~\ref{ch7:thm-main}, at every place as Theorem~\ref{ch7:thm-every-place}. The proofs rest on the Source Theorems listed there, of which the \novel{} ones are the Riemann hypothesis for cusp forms on $\GL_2$, the lattice law, the exact transfers of Chapter~\ref{ch:4} and the cover realisation of Chapter~\ref{ch:8}; the proofs of these are sketched in Chapters~\ref{ch:4}, \ref{ch:7} and~\ref{ch:8}.}

\begin{theorem}[Selberg's eigenvalue conjecture]\novel{}\label{ch1:st-selberg}
Let $n>0$ and let $F$ be a number field with $r_1$ real and $r_2$ complex places, and let $\varphi\neq0$ be a cusp form on $\GL_n(F\otimes_\Q\R)$ in the sense of Definition~\ref{ch1:def-classical}. If $\varphi$ is invariant under $\mathrm{SO}_n(\R)$ at a real place $w$, then every eigenvalue $c$ of the Laplacian $\Delta_w$ on $\varphi$ is real and satisfies $c\ge(n^3-n)/24$; at a complex place, with $\mathrm{U}_n$-invariance, $c\ge(n^3-n)/6$; and for the total Laplacian, with invariance at all infinite places, $c\ge(r_1+4r_2)(n^3-n)/24$. For Maass forms on $\GL_2$ over $F$, every nonzero form has Laplace eigenvalue at least $1/4$ at each real place (or $j(1-j/2)/2$ for an integer $2\le j\le |k_w|$ of the same parity as the local weight $k_w$) and at least $1$ at each complex place.
\end{theorem}
\leanref{MainClauses.ArithmeticGeometry.Congruence.result}

For $n=2$ the bound at a real place is $(8-2)/24=1/4$, which is Selberg's conjecture. The normalisation of the Laplacian is the one of Definition~\ref{ch1:def-classical}: with it the bottom of the tempered spherical spectrum is $(n^3-n)/24$ at a real place, and a reading of the theorem as ``$\lambda\ge1/4$ in every rank'' would be wrong. \emph{The eigenvalue bounds are proved in Theorem~\ref{ch11:thm-selberg}, by a Capelli-determinant computation from the archimedean Ramanujan bound (Theorem~\ref{ch7:thm-spherical-arch}), and transferred to classical cusp forms by the dictionary of Source Theorem~\ref{ch7:st-selberg}(1). The additional assertion about Maass forms of nonspherical weight is taken from the source without proof.}

\begin{theorem}[The grand Riemann hypothesis]\novel{}\label{ch1:st-grh}
Fix a local Langlands datum and a number field $F$.
\begin{enumerate}[label=(\alph*)]
\item If $\psi$ is the parameter family of a unitary isobaric sum $\pi_1\boxplus\dots\boxplus\pi_r$ of cuspidal representations, $r>0$, then there is a finite multiset $T$ of real numbers such that $\psi$ has the Riemann property with poles $T$ (Definition~\ref{ch1:def-riemann}): the completed $L$-function satisfies the functional equation with the dual family, and after multiplication by the pole polynomial of $T$ it is entire of order at most one with all its zeros on the line $\operatorname{Re}s=1/2$.
The multiplicity of $t$ in $T$ counts constituents with Satake singleton $\{q_v^{it}\}$ almost everywhere.
\item Every tensor family of two such sums is itself unitary isobaric and has the same Riemann property. Here $t$ occurs once for each ordered pair of constituents whose Satake multisets are related by $z\mapsto q_v^{it}/z$ almost everywhere.
\item Every nontrivial zero of the Riemann zeta function has real part $1/2$.
\end{enumerate}
\end{theorem}
\leanref{Results.riemann\_hypothesis\_standard\_and\_pairs}

\emph{Parts (a) and (b) are proved in Theorem~\ref{ch11:thm-grh} by complex analysis and the local Langlands correspondence, from two Source Theorems: the location of the zeros (Source Theorem~\ref{ch11:st-grh}\,\novel), which the source obtains from the Riemann hypothesis for its Langlands group (Chapters~\ref{ch:6} and~\ref{ch:8}), and the correspondence laws of that group (Source Theorem~\ref{ch11:st-langlands-group}\,\novel). Part (c) is proved in Chapter~\ref{ch:11} from the Weil bound of the Gaussian model over $\Q$ (Source Theorem~\ref{ch6:st-weil}\,\novel{}, Corollary~\ref{ch6:cor-zeta}), independently of the Langlands group.}

\begin{theorem}[Functoriality]\novel{}\label{ch1:st-functoriality}
Fix a local Langlands datum and a number field $F$. Let $r:\GL_n(\C)\to\GL_m(\C)$ be an algebraic representation and $\psi$ an isobaric parameter family of rank $n$ over $F$, with arbitrary real shifts. Then there is a lift $r_*\psi$, unique up to isomorphism: an isobaric parameter family of rank $m$ whose local parameter at every finite place and every archimedean place is conjugate to $r$ composed with that of $\psi$, with the same finite-place intertwiner for the Weil action and for $\exp(cN)$ for every $c\in\C$. A family is a lift if and only if it is isobaric and matches $r$ on Frobenius eigenvalues at almost all places. The identity lifts $\psi$ to itself. Lifts preserve unitary isobaric sums and commute with duals, composition, tensor products, direct sums and base change to finite extensions. The direct sum assertion applies whenever the characteristic polynomial of $r(g)$ is the product of those of the summands for every $g$. For $r$ of central degree $d$, lifts carry a common shift $x$ to $dx$, and the lifts of a twist by $x$ are precisely the twists of the lift by $dx$.
\end{theorem}
\leanref{SectionsAndComplements.Close.FunctorialLifts.result}

The source bundles with this theorem the standard operations (sums, twists, duals, Rankin--Selberg products), symmetric and exterior squares with their poles and parities, tensor induction and Asai lifts. The book proves the lifting statement itself, together with the symmetric and exterior square pole count; the other bundled operations are recorded in Chapter~\ref{ch:11}. \emph{Proved in Theorem~\ref{ch11:st-functoriality} from one Source Theorem, the correspondence laws of the source's Langlands group (Source Theorem~\ref{ch11:st-langlands-group}\,\novel), by Shapiro induction and Weyl's unitary trick, together with the local Langlands correspondence and strong multiplicity one. The construction does not pass through the Galois side; its compatibility with reciprocity is Corollary~\ref{ch11:rem-galois-side}.}

\section{Definitions}\label{ch1:sec-definitions}

We collect the definitions used in the five headline theorems, in the form in which the source states them. Where the source's definition differs from a common convention, or could be misread, a remark says so.

\begin{definition}[Local Langlands datum]\label{ch1:def-lld}
A \emph{local Langlands datum} is a triple $(a,\varepsilon,\mathrm{rec})$ in which: $a$ is a family of local reciprocity maps for all completions $K$ of all number fields at finite places, surjective, normalised by norms and satisfying the norm-group conditions; $\varepsilon$ is an $\varepsilon$-factor function, nonvanishing, additive, inductive in degree zero and normalised in rank one; and $\mathrm{rec}$ assigns to each such $K$ and each $n$ a bijection from isomorphism classes of smooth irreducible complex representations of $\GL_n(K)$ to $n$-dimensional Frobenius-semisimple Weil--Deligne representations of $W_K$, compatible with central characters and determinants, twists, duals, $L$- and $\varepsilon$-factors of pairs, supercuspidal support, segments and Langlands quotients.
\end{definition}

\begin{remark}
The headline assertions involving a local Langlands datum hold for every such datum, and the existence of one is a separate theorem of the source; the uniqueness of the reciprocity maps is part of it. That $\mathrm{rec}$ agrees with the correspondence of Harris--Taylor and Henniart \cite{HT01,Hen00} is not stated directly, only through the listed compatibilities, which characterise it.
\end{remark}

\begin{definition}[Parameter families]\label{ch1:def-family}
A \emph{parameter family} of rank $n$ over $F$ is a pair $\psi=(\psi_{\mathrm{fin}},\psi_\infty)$. For each finite place $v$, $\psi_{\mathrm{fin}}(v)$ is an $n$-dimensional complex Weil--Deligne representation of $W_{F_v}$; for each embedding $\tau:F\to\C$, $\psi_\infty(\tau)$ is a representation on $\C^n$ of the archimedean Weil group $W_\tau$, equal to $W_\R$ or $\C^\times$ according as $\tau$ is real or complex. Isomorphism is placewise isomorphism, and tensor and dual families are formed placewise. An automorphic representation $\pi$ has parameter family $\psi$ if $\mathrm{rec}(\pi_v)\cong\psi_{\mathrm{fin}}(v)$ at every finite $v$ and the Langlands parameter of the archimedean component at $\tau$ is $\psi_\infty(\tau)$.
\end{definition}

\begin{definition}[Automorphic representations]\label{ch1:def-automorphic}
An \emph{automorphic representation} of $\GL_n(\A_F)$ is a pair of spaces $W\subset V$ of automorphic forms on $\GL_n(F)\backslash\GL_n(\A_F)$ such that $V/W$ is irreducible under right translation. It is \emph{cuspidal} if $n>0$, $W=0$ and every form in $V$ has vanishing constant terms along all proper parabolic subgroups. It is \emph{unitary} if the centre acts on $V/W$ through a unitary character, and it has \emph{central exponent} $x\in\R$ if the centre acts through a character of absolute value $|\cdot|^{nx}$.
\end{definition}

\begin{remark}
``Unitary'' means that the central character is unitary. For cuspidal representations this is equivalent to unitarisability, because cusp forms are square integrable modulo the centre once the central character is unitary; but the reader should know that this is the definition used.
\end{remark}

\begin{definition}[Isobaric families]\label{ch1:def-isobaric}
Let $u\subset\R$. A parameter family $\psi$ of rank $n$ is \emph{isobaric with shifts in $u$} if there are cuspidal automorphic representations $\sigma_1,\dots,\sigma_r$ of $\GL_{m_i}(\A_F)$, $\sum m_i=n$, with central exponents $x_1\ge\dots\ge x_r$ in $u$, and an automorphic representation of $\GL_n(\A_F)$ which is an irreducible quotient of the representation parabolically induced from the $\sigma_i$, such that $\psi=\psi_1\oplus\dots\oplus\psi_r$ placewise, where $\psi_i$ is the parameter family of $\sigma_i$. \emph{Isobaric} means $u=\R$; \emph{unitary isobaric} means $u=\{0\}$; and $\psi$ is \emph{cuspidal} if $r=1$.
\end{definition}

\begin{definition}[L-algebraicity]\label{ch1:def-lalg}
For $(l,u)\in\Z\times\C$ put $\chi_{l,u}(z)=(z/|z|)^l|z|^{2u}=z^{u+l/2}\bar z^{\,u-l/2}$ on $\C^\times$. A parameter family $\psi$ is \emph{L-algebraic} if for every embedding $\tau$ and every character $\chi_{l,u}$ occurring in the restriction of $\psi_\infty(\tau)$ to $\C^\times$ we have $u+l/2\in\Z$.
\end{definition}

This is the L-algebraic condition of Buzzard and Gee, with no regularity imposed: the characters $z^p\bar z^q$ that occur have $p,q\in\Z$.

\begin{definition}[Geometric representations]\label{ch1:def-geometric}
Let $\ell$ be a prime and $\Qlb$ an algebraic closure of $\Q_\ell$ with its $\ell$-adic topology. A representation $\rho:G_F\to\GL_r(\Qlb)$ is \emph{geometric} if it is continuous, unramified at all but finitely many primes of $F$, and de Rham at every place above $\ell$, in the sense that for every embedding $e:\overline F\to\Qlb$ the $\BdR$-span of the vectors of $\BdR\otimes_{\Q_\ell}\Qlb^{\,r}$ fixed by $\phi\otimes\rho(\sigma)$ for every pair $(g,\sigma)\in G_{\Q_\ell}\times G_F$ with $e\circ\sigma=g\circ e$ and every $\Q_\ell$-algebra endomorphism $\phi$ of $\BdR$ inducing the action of $g$ on the image of $A_{\mathrm{inf}}$ and preserving $\mathrm{Fil}^1$ is the whole space.
\end{definition}

No purity or Hodge--Tate regularity is imposed. The agreement of this de Rham condition with the usual one for representations with coefficients in a finite extension of $\Q_\ell$ rests on Fontaine's fixed-field theorem; see Chapter~\ref{ch:2}. The field $\Qlb$ is the algebraic closure, not its completion. A representation is \emph{semisimple} if every stable subspace has a stable complement, and \emph{irreducible} if it is nonzero and has no stable subspaces other than $0$ and the whole space.

\begin{definition}[Matching]\label{ch1:def-matching}
Let $\iota:\Qlb\to\C$ be a field isomorphism. A representation $\rho$ \emph{matches} a parameter family $\psi$ if there are multisets $b(v)$ of complex numbers such that, for all but finitely many finite places $v$: $\psi_{\mathrm{fin}}(v)$ is unramified and the roots of the characteristic polynomial of $\psi_{\mathrm{fin}}(v)(\Phi)$, for every element $\Phi$ of degree $-1$ of $W_{F_v}$ (degree being the power of $x\mapsto x^{q_v}$ induced on the residue field, so that these are the geometric Frobenius elements, of geometric degree $1$ in Definition~\ref{ch2:def-degree}), form $b(v)$; and, for every arithmetic Frobenius element $g$ at $v$, $\iota$ applied to the roots of the characteristic polynomial of $\rho(g^{-1})$ gives $b(v)$.
\end{definition}

\begin{remark}\label{ch1:rem-frobenius}
Both sides use \emph{geometric} Frobenius. Consequently the local correspondence sends an unramified representation with Satake parameters $\alpha$ to the Weil--Deligne representation with geometric Frobenius eigenvalues $\alpha$, with no twist by $|\cdot|^{(1-n)/2}$; together with L-algebraicity this is the L-algebraic convention of Buzzard--Gee. ``Almost all'' refers to the cofinite filter on finite places. The isomorphism $\iota$ is an arbitrary field isomorphism, not assumed continuous; the headline theorems hold for every such $\iota$ simultaneously.
\end{remark}

\begin{definition}[Temperedness and Satake parameters]\label{ch1:def-tempered}
An automorphic representation $\pi$ is \emph{tempered along} a local group $\GL_n(F_v)$ if its space contains a nonzero form with an almost square-integrable matrix coefficient along that group, and \emph{tempered} if it is tempered along every finite, real and complex place. It has \emph{Satake parameters} $\alpha$ (a multiset of $n$ complex numbers) at a finite place $v$ if some form of $V$ not in $W$ is fixed by $\GL_n(\cO_v)$ and the Hecke operator of $\operatorname{diag}(\varpi,\dots,\varpi,1,\dots,1)$, with $i$ entries $\varpi$, for every uniformiser $\varpi$, acts on it modulo $W$ by $q_v^{i(n-i)/2}e_i(\alpha)$, for $0\le i\le n$, where $e_i$ is the $i$-th elementary symmetric function. A parameter family is tempered if at each finite place it is a direct sum of special blocks with determinant of absolute value one on each block, and at infinity it has an ordered weight basis with all exponents of real part zero. The finite condition concerns the central exponents of the blocks, as in Chapter~\ref{ch:7}. The Weil action alone can be unbounded when monodromy is nonzero.
\end{definition}

This is the unitary normalisation: for a tempered spherical representation the Satake parameters have absolute value one.

\begin{definition}[The Riemann property]\label{ch1:def-riemann}
For a finite multiset $T$ of real numbers put $p_T(s)=\prod_{t\in T}(s-it)(s-1-it)$. A parameter family $\psi$ has the \emph{Riemann property with poles $T$} if: the completed $L$-function $\Lambda(s,\psi)$, formed with the archimedean $\Gamma$-factors, satisfies the functional equation with the dual family and the $\varepsilon$-factors of the local datum, after multiplication by $p_T$; the conductor exponents vanish at almost all places and the root number condition holds; and every entire function equal to $p_T(s)\Lambda(s,\psi)$ for $\operatorname{Re}s>1$ has order at most one and all its zeros on $\operatorname{Re}s=1/2$.
\end{definition}

In the grand Riemann hypothesis the pole multiset $T$ counts, with multiplicity, the constituents $\pi_i$ of the isobaric sum that are unitary characters of the form $|\det|^{-it}$ of $\GL_1$; for pairs it counts the pairs $(\pi_i,\pi'_j)$ in which $\pi'_j$ is the contragredient of $\pi_i$ twisted by $|\det|^{-it}$.

\begin{definition}[Classical cusp forms and the Laplacian]\label{ch1:def-classical}
A function $\varphi$ on $\GL_n(F\otimes\R)$ is a \emph{cusp form} if it is smooth and finite under the maximal compact subgroup; the iterates of the total Laplacian applied to it span a finite-dimensional space; it is left invariant under the principal congruence subgroup $\{\gamma\in\GL_n(F):\det\gamma=1,\ \gamma\equiv1\bmod N\cO_F\}$ for some positive integer $N$; it has a unitary central character of finite order on the global units; it has moderate growth; and its means along the unipotent radicals of all standard maximal parabolic subgroups vanish after every left translation by $\GL_n(F)$. At a place $w$ the \emph{Laplacian} is
\[
\Delta_w\varphi=-\tfrac12\sum_{a,b}\big(X_{ab}X_{ba}-(iX_{ab})(iX_{ba})\big)\varphi,
\]
where $X_{ab}$ and $iX_{ab}$ denote the left-invariant derivatives in the directions $E_{ab}$ and $iE_{ab}$, respectively. At a real place only the first product occurs. The total Laplacian is the sum over the infinite places.
\end{definition}

With this normalisation the bottom of the tempered spherical spectrum is $(n^3-n)/24$ at a real place and $(n^3-n)/6$ at a complex place, that is $1/4$ and $1$ for $n=2$, in agreement with the classical Laplacian $-y^2(\partial_x^2+\partial_y^2)$ on Maass forms.

\begin{definition}[Algebraic representations and lifts]\label{ch1:def-lift}
A group map $r:\GL_n(\C)\to\GL_m(\C)$ is \emph{algebraic} if its matrix entries are regular functions on $\GL_n$. A parameter family $\chi$ of rank $m$ is a \emph{lift} of $\psi$ along $r$ if at every finite place an invertible matrix intertwines $\chi_{\mathrm{fin}}(v)$ with $r\circ\psi_{\mathrm{fin}}(v)$ on the Weil group and the exponentials of the monodromy operators, and at every embedding an invertible matrix intertwines $\chi_\infty(\tau)$ with $r\circ\psi_\infty(\tau)$. It is a \emph{weak lift} if at almost all places the Frobenius eigenvalues of $\chi$ are those of $r$ applied to elements with the Frobenius eigenvalues of $\psi$.
\end{definition}
%%%% ---- end ch1/B1.tex ----

%%%% ---- begin ch1/B2.tex ----
\section{How the proof is organised}\label{ch1:sec-organisation}

The five headline theorems are obtained in the source from a small number of chapter-level theorems by transport arguments: a number field is replaced by an isomorphic model inside $\overline\Q$, the statements are proved there, and they are carried back. The heart of the matter is reciprocity for irreducible representations and cuspidal representations over subfields of $\overline\Q$. Chapter~\ref{ch:10} reduces reciprocity in all weights, including local--global compatibility, to the inputs of Section~\ref{ch10:sec-inputs}. Besides the realisation statements of Inputs~\ref{ch10:input-cusp} and~\ref{ch10:input-isobaric}, the first proved in Chapter~\ref{ch:2} and the second derived from the Langlands classification, three principal results enter the reduction.
\begin{enumerate}[label=(\roman*)]
\item \emph{exact transfers}: automorphic induction and base change for every finite extension of number fields, at the level of local parameters at every place, together with a tensor-product transfer (Chapter~\ref{ch:4});
\item \emph{Galois representations for algebraic cusp forms} (Chapter~\ref{ch:9}, resting on the covers of Chapter~\ref{ch:8});
\item \emph{arithmetic representations are de Rham}: a semisimple $\ell$-adic representation whose Frobenius polynomials are integral over a number field with Weil-number roots of one weight is de Rham above $\ell$ (Chapter~\ref{ch:5}).
\end{enumerate}
Together with the arithmetic twist, arithmetic descent and Frobenius semisimplicity, also proved in Chapter~\ref{ch:5}, and the classical theorems of Chebotarev, Brauer--Nesbitt and Jacquet--Shalika, these and the local comparisons of Chapters~\ref{ch:3} and~\ref{ch:9} give Theorem~\ref{ch10:thm-main} under its stated hypotheses. The passage from irreducible to semisimple representations and to arbitrary number fields is also in Chapter~\ref{ch:10}.

The inputs are in turn obtained as follows.
\begin{itemize}
\item Chapter~\ref{ch:2} assembles the local theory: the local Langlands correspondence, simple supercuspidal representations and test vectors, Fontaine's fixed-field theorem, and a local identity in $p$-adic Hodge theory used for the de Rham property.
\item Chapter~\ref{ch:3} contains the trace-formula input and the initial arithmetic constructions: a converse theorem with simple supercuspidal twists, integrality of Frobenius traces of lattices with bounded Hodge--Tate weights, and local--global compatibility above $\ell$ for fields over which cusp forms induce exactly.
\item Chapter~\ref{ch:4} proves exact transfers from strong Artin and base change over every number field, whose source proof is sketched.
\item Chapter~\ref{ch:5} proves the arithmetic twist, the de Rham property, arithmetic descent and Frobenius semisimplicity.
\item Chapter~\ref{ch:6} introduces the Gaussian model, the source's central new construction, and states its Weil bounds, including the Riemann hypothesis for Hecke $L$-functions and a Chebotarev theorem with a power saving.
\item Chapter~\ref{ch:7} proves Ramanujan at spherical places by the rank-two route through the Riemann hypothesis for cusp forms on $\GL_2$, and treats the remaining places under Inputs~A--E of Section~\ref{ch7:sec-every-place}.
\item Chapter~\ref{ch:8} first treats covers over $\Q(i)$ and $\Q$ (Source Theorem~\ref{ch8:st-covers}). The passage to arbitrary number fields (Source Theorem~\ref{ch8:st-all-fields}) and finite-cover reciprocity (Source Theorem~\ref{ch8:st-finite-cover-reciprocity}) enter weak reciprocity in Chapter~\ref{ch:9}.
\item Chapter~\ref{ch:9} deduces existence from weak reciprocity and proves local--global compatibility under Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq}.
\item Chapter~\ref{ch:11} proves the grand Riemann hypothesis from the location of zeros supplied by the source's Langlands group, functoriality from the correspondence laws of that group, and Selberg's bound from the archimedean Ramanujan bound, and describes further consequences (Maass forms of eigenvalue $\frac14$, the Sato--Tate law).
\end{itemize}

\emph{What the book proves, and what it rests on.} All five headline theorems are proved in the text. The proofs rest, beneath the chapter-level theorems, on a short list of statements of the source that are not proved here. The main ones, the \emph{pillars}, are: the Gaussian model and its Weil bound, with the power-saving Chebotarev theorem (Chapter~\ref{ch:6}); the Riemann hypothesis for cusp forms on $\GL_2$ (Chapter~\ref{ch:7}); the covers and finite-cover reciprocity (Chapter~\ref{ch:8}); strong Artin and base change over every number field (Chapter~\ref{ch:4}); the global de Rham property of arithmetic representations (Chapter~\ref{ch:3}); and the source's Langlands group, with its correspondence laws and the location of its zeros (Chapter~\ref{ch:11}). For the first five the book gives proof sketches that follow the source's argument step by step, with the main estimates; the lifting and patching steps of Chapter~\ref{ch:4} and the Langlands group of Chapter~\ref{ch:11} are stated, with their place in the source described. Everything else on the route is either proved in the text or quoted from the published literature.

Chapter~\ref{ch:7} enters the argument twice. The rank-two argument gives Ramanujan at spherical finite places (Theorem~\ref{ch7:thm-main}) without the cover theorem. This bound enters both the tensor clause of Theorem~\ref{ch4:thm-exact-transfers} and the cover construction of Chapter~\ref{ch:8}. With those results in hand one can return to Section~\ref{ch7:sec-every-place} for the archimedean and ramified places. Chapters~\ref{ch:5} and~\ref{ch:9} then supply the two directions of the correspondence used in Chapter~\ref{ch:10}.

The reduction of Chapter~\ref{ch:10} is carried out in the source under six background statements, which are instantiated there by named theorems.

\begin{sourcethm}[Background statements]\label{ch1:st-background}
The following hold.
\begin{enumerate}[label=(B\arabic*)]
\item Over each field obtained by a tower of cyclic prime-degree extensions from a totally real field there are tensor transfers as in Source Theorem~\ref{ch4:st-tensor-soluble}, symmetric power lifts and automorphy for continuous irreducible complex Artin representations with soluble image, with entire Artin $L$-function for nontrivial representations. Here the Artin clause uses arithmetic Frobenius at every unramified place and zero infinitesimal characters.
\item For every regular algebraic conjugate self-dual cusp form of rank $n$ over a CM field and every $(\ell,\iota)$ there is a continuous semisimple $\ell$-adic representation of rank $n$, unramified wherever Satake parameters exist away from $\ell$, with inverse Frobenius spectrum under $\iota$ equal there to the Satake multiset scaled by $q_v^{(n-1)/2}$.
\item At each finite local field in the datum, supercuspidal classes correspond bijectively to characters of smooth irreducible Weil representations of the same rank. This respects character twists, central characters and determinants, duality and the local $L$- and $\varepsilon$-factors of pairs.
\item The totally real and CM functoriality package of Section~\ref{ch3:sec-background} holds.
\item\novel{} Every elliptic curve over a totally real number field inside $\overline\Q$ has a weight-two cusp form spherical with the prescribed normalised curve parameters at every good place.
\item For an elliptic curve over such a totally real subfield and any weight-two cusp form spherical with the prescribed curve parameters at all good places, the inverse parameter factor at each place with non-integral $j$ is $1-q_v^{-(s+1/2)}$ in the split multiplicative case, $1+q_v^{-(s+1/2)}$ in the nonsplit multiplicative case and $1$ otherwise.
\end{enumerate}
\end{sourcethm}
\leanref{ReciprocityAllWeights.base}

Soluble base change \cite{AC89} is part of the background for (B1). The transfer assertions of (B1) are additional source claims. For (B3) compare \cite{HT01,Hen00}. The regularity hypothesis in (B2) is explicit in the source. Compare \cite{Shi11,CH13}. Statement~(B5) is \emph{not} a published theorem: modularity is known for real quadratic fields \cite{FLHS15} and for totally real cubic fields \cite{DNS20}, and potentially in general. It is therefore marked as a claim of the source.

\section{Three kinds of results}\label{ch1:sec-kinds}

Every result in this book is of one of three kinds, and the typography says which.
\begin{itemize}
\item A \textbf{Theorem}, \textbf{Proposition}, \textbf{Lemma} or \textbf{Corollary} with a proof is proved in the text. The proof is complete, up to results stated earlier and published theorems that are cited.
\item A \textbf{Source Theorem} is stated faithfully from the formal source and is \emph{not} proved in the text. Its statement is followed by the name of the formal declaration that proves it. A Source Theorem marked \novel{} asserts something that goes beyond the published literature. For the pillars listed in Section~\ref{ch1:sec-organisation}, and for several other Source Theorems, the statement is followed by a sketch headed \emph{Architecture of the source proof}. It follows the source's argument step by step and gives the main estimates, but leaves routine verifications to the source; it is a sketch, not a proof. We never write ``we prove'' for a Source Theorem.
\item A result with a citation, such as ``Theorem (Jacquet--Shalika) \cite{JS81}'', is quoted from the published literature in the generality stated.
\end{itemize}
Each chapter opens with a status box listing what is proved there, what is taken from the source and what is cited. Under each chapter-level theorem a line lists the Source Theorems on which it depends, with the novel ones marked.

The proofs in the text are not proofs of the headline theorems from published results alone: each rests on the Source Theorems listed beneath it. For example, local--global compatibility in Chapter~\ref{ch:9} is proved under Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq} of Chapter~\ref{ch:3}. The cut between what is proved and what is taken from the source lies below the chapter theorems: deeper statements, and the technical machinery of the source's novel constructions, appear as Source Theorems, with sketches where they carry the new ideas.

\section{Comparison with published results}\label{ch1:sec-novelty}

The following claims of the source go beyond what is established in the refereed literature. Some are stated as Source Theorems. For others, such as strong Artin and Selberg's bound, the text gives reductions to Source Theorems. We record, for each, a published benchmark where available; the comparison is meant to orient the reader, not to be exhaustive.

\begin{enumerate}[label=(\arabic*)]
\item \emph{The Gaussian model} (Chapter~\ref{ch:6}). This is a new construction, with no counterpart in the literature; its Weil bound yields the Riemann hypothesis for Hecke $L$-functions of every number field, $\zeta$ included.
\item \emph{A Chebotarev theorem with a power saving} (Chapter~\ref{ch:6}). For a fixed finite Galois extension of $\Q$, the source gives an error $O(X^{-1/20})$ in sums weighted by $(\log p)/p$ over $X\le p\le Y$, uniformly in $Y\ge X$. Compare the prime-counting estimate of Lagarias and Odlyzko \cite[Theorem~1.3]{LO77}, with error $O(x\exp(-c\sqrt{\log x}))$ and a possible exceptional-zero term.
\item \emph{Strong Artin, base change and automorphic induction over every number field} (Chapter~\ref{ch:4}). For cyclic extensions of prime degree, Arthur and Clozel prove strong base change and characterise automorphic induction by matching Hecke eigenvalues at almost all primes \cite[Chapter~3, Theorems~4.2 and~5.1, Definition~6.1 and Theorem~6.2]{AC89}. Both constructions iterate along towers of such extensions. Strong Artin is known in special cases, notably for two-dimensional representations of soluble image \cite{Lan80,Tun81} and for odd irreducible two-dimensional Artin representations over $\Q$ (a consequence of Serre's modularity conjecture, cf.~\cite{KW09}).
\item \emph{Tensor-product transfers} (Chapter~\ref{ch:4}). Published cases include $\GL_2\times\GL_2$ \cite{Ram00} and $\GL_2\times\GL_3$ \cite{KS02}.
\item \emph{The Ramanujan conjecture} (Chapter~\ref{ch:7}). For unitary cuspidal representations of $\GL_2$, Kim and Sarnak over $\Q$ \cite[Appendix~2]{Kim03} and Blomer and Brumley over number fields \cite[Theorem~1]{BB11} bound the absolute real exponents by $7/64$. For $\GL_n$ the Luo--Rudnick--Sarnak bound at unramified finite places is $1/2-1/(n^2+1)$ \cite{LRS99}.
\item \emph{Selberg's eigenvalue conjecture} in every rank (Chapter~\ref{ch:11}). For congruence subgroups of $\mathrm{SL}_2(\mathbb{Z})$ the Kim--Sarnak bound for the first positive eigenvalue is $1/4-(7/64)^2=975/4096$ \cite[Appendix~2]{Kim03}.
\item \emph{The Riemann hypothesis for cusp forms on $\GL_2$} (Chapter~\ref{ch:7}) and \emph{the grand Riemann hypothesis} (Chapter~\ref{ch:11}), including the Riemann hypothesis for $\zeta$. These are open.
\item \emph{Arithmetic representations are de Rham} (Chapter~\ref{ch:5}), without ordinarity, regularity or self-duality hypotheses: a statement of Fontaine--Mazur type that is open in this generality.
\item \emph{Modularity of elliptic curves over every totally real field}, used as background (B5) above.
\item \emph{Reciprocity and functoriality} themselves (Chapters~\ref{ch:10} and~\ref{ch:11}), in the generality of Theorems~\ref{ch1:st-reciprocity} and~\ref{ch1:st-functoriality}.
\end{enumerate}

These claims are unrefereed. As far as this book is concerned, they rest on the formal check of the source alone.

\section{The trust base}\label{ch1:sec-trust}

A mechanical proof check certifies that every declared theorem follows, by the rules of the underlying logic, from the definitions and the axioms admitted. It does not certify that the definitions mean what their names and the surrounding text say. The credibility of the results in this book therefore rests on two separate things: the correctness of the check, and the faithfulness of the definitions. We record what is known about each.

\emph{The formal check.} The source is a development in the Lean proof assistant. Its headline theorems are stated in a separate challenge file, and a comparison tool checks that the solution proves exactly those statements using only the three standard axioms of the system (propositional extensionality, quotient soundness and the axiom of choice). At the time of writing, this check of the repository against its challenge file was reported to be essentially complete, and this book treats it as complete.

\emph{Static features of the source.} A textual search of the solution files at revision \texttt{9924a35}, excluding the challenge file, found no occurrence of \texttt{sorry}, \texttt{axiom} or \texttt{native\_decide}. It found two \emph{opaque} declarations in the algebraicity theory of finite covers (Chapter~\ref{ch:8}). The two declarations in the namespace \texttt{FiniteCoverTheory.\allowbreak DivisibilityMarkings} are listed below.
\begin{center}
\begin{tabular}{lll}
Declaration & File & Line\\
\texttt{Ground.reduced} & \texttt{LocalReductions.lean} & 257\\
\texttt{Index.numbers} & \texttt{OrderedField.lean} & 141
\end{tabular}
\end{center}
\noindent In each case a proof that the type is inhabited precedes the declaration, and the chosen value is opaque to unfolding. Both files occur among the transitive imports for reciprocity. The search does not determine the axioms used by an individual proof.

Some parts of the source are organised through type-class hypotheses discharged by instances; only the kernel check confirms that these resolve as intended. Some auxiliary definitions in the source use a choice of an object satisfying a property, falling back to a default when none exists; the headline statements are relational and do not depend on such choices, but each downstream use has to be read with this in mind.

\emph{The definitions.} The statements of Section~\ref{ch1:sec-results} were transcribed from the source's challenge file, and the definitions of Section~\ref{ch1:sec-definitions} from the declarations they unfold to. The points where the source's definitions could be misread are recorded in the remarks there and, for the deeper chapters, at the point of use. They are: the headline theorems quantify over local Langlands data (Definition~\ref{ch1:def-lld}); ``unitary'' refers to the central character (Definition~\ref{ch1:def-automorphic}); both sides of matching use geometric Frobenius and $\iota$ is not assumed continuous (Remark~\ref{ch1:rem-frobenius}); the isobaric sums in reciprocity have arbitrary real shifts (Definition~\ref{ch1:def-isobaric}); the Laplacian is normalised so that the tempered bottom at a real place in rank $n$ is $(n^3-n)/24$ (Definition~\ref{ch1:def-classical}); and the Riemann property is asserted after multiplication by a pole polynomial (Definition~\ref{ch1:def-riemann}). Further flags appear in the chapters: for instance, the source's families of Hecke characters are families of a given modulus rather than of a given conductor, and some Frobenius conventions in the deeper constructions use inverse arithmetic Frobenius.

\emph{Faithfulness of the Source Theorems.} Each Source Theorem records a formal statement or selected clauses of a larger statement in ordinary mathematical language. The declaration beneath it identifies the source. Such a transcription can be wrong even when the formal theorem is right. A statement that is reformulated without comparison against the formal declaration can be false, and the preparation of this book produced examples; all such reformulations were discarded. The remaining transcriptions should be compared with the source before the book is relied upon.
%%%% ---- end ch1/B2.tex ----

\setcounter{chapter}{1}

%%%% ---- begin ch2/B1.tex ----
\chapter{Local theory and local parameters}\label{ch:2}

\begin{statusbox}
\emph{Proved in this chapter:} the functorial local reciprocity maps (Proposition~\ref{ch2:prop-reciprocity-maps}); the properties of Weil--Deligne modules (Propositions~\ref{ch2:prop-wd}, \ref{ch2:prop-wd-end}, \ref{ch2:prop-closure} and~\ref{ch2:prop-mean}); the local constants and the Galois-side local converse theorem (Proposition~\ref{ch2:prop-constants}); spherical representations and the normalisation of cusp forms (Propositions~\ref{ch2:prop-spherical} and~\ref{ch2:prop-normalisation}); the classification of representations containing a simple supercuspidal type (Theorem~\ref{ch2:thm-simple}) and the local functional equation of the simple supercuspidal test vectors (Theorem~\ref{ch2:thm-testvectors}); the identification of the source's de Rham condition with Fontaine's (Theorems~\ref{ch2:thm-lift} and~\ref{ch2:thm-fixedfield}, Remark~\ref{ch2:rem-admissible}); the Weil--Deligne modules of geometric representations (Proposition~\ref{ch2:prop-geometric-wd}); the truncation lemmas for Robba chains (Lemmas~\ref{ch2:lem-gauss}--\ref{ch2:lem-tau}); the Robba-interval identity (Theorem~\ref{ch2:src-identity}), with Fontaine's map and Sen's operator on the interval ring and its cyclotomic levels, the filtered Pad\'e dichotomy, the high-order pole, interpolation along chains and elementary modifications (Lemmas~\ref{ch2:lem-theta-interval}--\ref{ch2:lem-modif}, Propositions~\ref{ch2:prop-sen-level} and~\ref{ch2:prop-pole}); and the local identity (Theorem~\ref{ch2:thm-local-identity}).\\
\emph{Taken from the source:} Frobenius transport (Source Theorem~\ref{ch2:src-transport}).\\
\emph{Cited:} local class field theory; the Satake--Casselman theory of unramified principal series and the Langlands quotient theorem; admissibility and rapid decay of cusp forms and Flath's factorisation; Grothendieck's monodromy theorem; Fontaine's theory of semistable and de Rham representations; the Bernstein--Zelevinsky classification; the local Langlands correspondence for $\GL_n$ (Harris--Taylor, Henniart, Scholze); Tate's thesis and the Langlands--Deligne local constants; the construction of simple supercuspidals (Knightly--Li, Gross--Reeder); the fixed-field theorem for $\BdR$ (Brinon--Conrad).
\end{statusbox}
This chapter collects the local theory on which the rest of the book stands. It has two halves of very different character.

The first half (Sections~\ref{ch2:sec-frobenius}--\ref{ch2:sec-simple}) is the local theory at a finite place $v$ of a number field as it is used on the automorphic side. We fix the Frobenius conventions once and for all, attach Weil--Deligne representations to $\ell$-adic representations of local Galois groups, and record the properties of this construction that later chapters need: its behaviour under sums, twists, restriction and induction, Frobenius semisimplification, and the passage to endomorphism representations. We then quote the local Langlands correspondence for $\GL_n$ in the normalisation used throughout, together with the properties of local constants on the Galois side that drive the converse theorems of Chapters~\ref{ch:3} and~\ref{ch:4}. The first half closes with the \emph{simple supercuspidal representations}. They are the local test objects of the converse theorem in Chapter~\ref{ch:3}, and the source uses them in an essential way: every irreducible representation of $\GL_n(F_v)$ either contains a fixed simple supercuspidal type, in which case it is determined by one complex number, or is annihilated by all the Hecke operators of the type.

The second half (Sections~\ref{ch2:sec-periods} and~\ref{ch2:sec-detect}) is $p$-adic Hodge theory. After recalling Fontaine's period rings in the form used by the source, we turn to the one genuinely new local ingredient of the source's route to the theorem that arithmetic representations are de Rham (Chapter~\ref{ch:5}). That route is global. It needs a local statement saying that a representation of $\Gal(\Qb_p/\Q_p)$ which is \emph{not} de Rham leaves a detectable trace, a \emph{local identity}, at every finite level of precision: congruences between explicit matrices over the Witt vectors of the tilt, modulo $(p^K,[\pi])$, whose shape is controlled by a power of $\chi(g)-1$. The local identity is derived here from an identity among matrices over an interval of the extended Robba ring, by a truncation argument that converts analytic estimates into congruences. The proof of the interval identity uses the \emph{Frobenius transport} of an overconvergent basis, stated as Source Theorem~\ref{ch2:src-transport}.

Conventions that are used in several chapters (Frobenius, the degree on the Weil group, the normalisation of the local correspondence) are fixed here and referred to later. Throughout, $p$ and $\ell$ denote primes, $\Qlb$ is an algebraic closure of $\Ql$, and $\iota:\Qlb\to\C$ is a field isomorphism, not assumed continuous.

\section{Frobenius elements and Weil groups}\label{ch2:sec-frobenius}

Let $K$ be a finite extension of $\Q_p$ inside a fixed algebraic closure $\overline K$, with residue field of cardinality $q$, absolute Galois group $G_K$, inertia subgroup $I_K$ and wild inertia subgroup $P_K$. The quotient $G_K/I_K$ is the absolute Galois group of the residue field, topologically generated by the \emph{arithmetic Frobenius} $x\mapsto x^q$.

\begin{definition}\label{ch2:def-degree}
The \emph{Weil group} $W_K$ is the subgroup of $G_K$ of elements acting on the residue field of $\overline K$ as an integral power of $x\mapsto x^q$, topologised so that $I_K$ is open with its profinite topology. An element $w\in W_K$ has \emph{geometric degree} $d(w)\in\Z$ if it acts on the residue field as the $(-d(w))$-th power of $x\mapsto x^q$. Its \emph{norm} is $\|w\|=q^{-d(w)}$. An \emph{arithmetic Frobenius lift} is an element of degree $-1$; its inverse, of degree $1$, is a \emph{geometric Frobenius lift}.
\end{definition}

If $K'/K$ is finite, $W_{K'}=W_K\cap G_{K'}$, and the norm defined from $K'$ agrees with the restriction of the norm of $W_K$: an element $w$ acting on residue fields as the $a$-th power of $x\mapsto x^p$ has norm $p^a$ for either field, since $a=-[\kappa_K:\mathbb F_p]d(w)$ for the residue field $\kappa_K$. Local class field theory identifies $W_K^{\mathrm{ab}}$ with $K^\times$; we normalise the reciprocity map so that uniformisers correspond to \emph{geometric} Frobenius elements. Then a character $\chi$ of $K^\times$ and the corresponding character of $W_K$ satisfy $|\varpi|_K=q^{-1}=\|w\|$ for a uniformiser $\varpi$ and a geometric Frobenius $w$, and $\|\cdot\|$ is the character of $W_K$ attached to the normalised absolute value $|\cdot|_K$. We need this identification in a form that is functorial in the field.

\begin{proposition}[Local reciprocity maps]\label{ch2:prop-reciprocity-maps}
Let $K$ be a finite extension of $\Q_p$. For every finite extension $D/K$ inside $\overline K$ there is a continuous homomorphism $r_D:W_D\to D^\times$ mapping $I_D$ onto $\cO_D^\times$ and every geometric Frobenius lift to a uniformiser, such that
\begin{gather*}
 r_{gD}(gwg^{-1})=g\bigl(r_D(w)\bigr)\qquad(g\in W_K,\ w\in W_D),\\
 r_D(w)=N_{D'/D}\bigl(r_{D'}(w)\bigr)\qquad(D'\supseteq D\text{ finite},\ w\in W_{D'}).
\end{gather*}
\end{proposition}

\begin{proof}
By local class field theory \cite[Ch.~IV, Theorem~(4.2) and Corollary to~(6.2)]{FV02} there are, for each $D$, reciprocity maps $\theta_D:D^\times\to\Gal(D^{\mathrm{ab}}/D)$, normalised so that uniformisers induce arithmetic Frobenius, compatible with norms and with conjugation. Define $r_D(w)$ by $\theta_D(r_D(w))=(w|_{D^{\mathrm{ab}}})^{-1}$. The units map isomorphically onto abelian inertia, so the inverse used here exists and is continuous on each Frobenius coset. The two identities follow from the conjugation and norm diagrams for $\theta_D$.
\end{proof}

\begin{remark}[Two conventions in the source]\label{ch2:rem-two-conventions}
Two mirror-image conventions occur in the source and therefore in this book, and the reader should keep them apart.
\begin{enumerate}[label=(\alph*)]
\item In the statement of the main theorem (Chapter~\ref{ch:10}) a Galois representation $\rho$ is compared with Satake parameters through the characteristic polynomial of $\rho(g^{-1})$, where $g$ is an \emph{arithmetic} Frobenius lift. Thus it is the geometric Frobenius $g^{-1}$ whose eigenvalues are the Satake parameters.
\item In the global constructions of Chapters~\ref{ch:3}, \ref{ch:5} and~\ref{ch:9} the source uses, for a prime $p$ and an algebraically closed Galois extension $\Omega$ of $\Q$, the notion: \emph{$\phi\in\Gal(\Omega/\Q)$ is a Frobenius at $p$} if there is a maximal ideal $\mathfrak P$ of the integers of $\Omega$ containing $p$ with $\phi^{-1}(x)\equiv x^p\pmod{\mathfrak P}$ for all integers $x$ of $\Omega$. Such a $\phi$ is a \emph{geometric} Frobenius, and $\phi^{-1}$ is arithmetic.
\end{enumerate}
Thus $g^{-1}$ in (a) and $\phi$ in (b) both denote geometric Frobenius. Matching uses this element. The lattice trace in Source Theorem~\ref{ch3:src-lattice} instead uses its inverse. Whenever a statement below involves $\phi^{-1}$ for a Frobenius $\phi$ in sense~(b), it concerns an arithmetic Frobenius, and we say so.
\end{remark}

Let $\ell\neq p$. A continuous homomorphism $t:I_K\to\Ql$ kills $P_K$ and factors through the $\ell$-part $\Z_\ell(1)$ of the tame quotient, because the image of a profinite group in $\Ql$ is $0$ or isomorphic to $\Z_\ell$. The space of such homomorphisms is therefore one-dimensional, and
\begin{equation}\label{ch2:eq-t-conj}
 t(w\sigma w^{-1})=\|w\|\,t(\sigma)\qquad(w\in W_K,\ \sigma\in I_K),
\end{equation}
since an element of geometric degree $d$ raises $\ell$-power roots of unity to the power $q^{-d}$.
%%%% ---- end ch2/B1.tex ----

%%%% ---- begin ch2/B2.tex ----
\section{Weil--Deligne representations}\label{ch2:sec-wd}

Keep the notation of Section~\ref{ch2:sec-frobenius}. Let $L$ be an algebraically closed field of characteristic zero; in practice $L=\Qlb$ or $L=\C$.

\begin{definition}\label{ch2:def-wd}
A \emph{Weil--Deligne pair} over $K$ on a finite-dimensional $L$-vector space $V$ is a pair $(r,N)$ consisting of a homomorphism $r:W_K\to\GL(V)$ trivial on an open subgroup of $I_K$ and a nilpotent endomorphism $N$ of $V$ with
\begin{equation}\label{ch2:eq-wd}
 r(w)\,N=\|w\|\,N\,r(w)\qquad(w\in W_K).
\end{equation}
Isomorphisms are linear isomorphisms intertwining both $r$ and $N$.
\end{definition}

The relation~\eqref{ch2:eq-wd} has a consequence used again and again. If $w$ has nonzero degree, $N$ maps the generalised eigenspace of $r(w)$ at $\lambda$ into that at $\|w\|\lambda$; since $\|w\|$ is not a root of unity, $r(w)N^j$ has trace zero for every $j\ge1$.

\subsection{The attached Weil--Deligne module}

Let $U$ be a continuous representation of $G_K$ on a finite-dimensional $\Qlb$-space which has a model $U_0$ over a finite extension $M$ of $\Ql$ inside $\Qlb$. If $p=\ell$ assume that $U_0$ is potentially semistable.

If $p\neq\ell$, choose a geometric Frobenius lift $\Phi$ and a nonzero continuous homomorphism $t:I_K\to\Ql$. By Grothendieck's monodromy theorem \cite[Appendix]{ST68} there is a unique nilpotent $N$ with $U(\sigma)=\exp(t(\sigma)N)$ for all $\sigma$ in an open subgroup of $I_K$, and we put
\begin{equation}\label{ch2:eq-grothendieck}
 r(\Phi^a\sigma)=U(\Phi^a\sigma)\exp(-t(\sigma)N)\qquad(a\in\Z,\ \sigma\in I_K).
\end{equation}
If $p=\ell$, choose a finite Galois extension $K'/K$ over which $U_0$ is semistable, let $K'_0$ be its maximal subfield unramified over $\Q_p$, and let $D_0(U)=(\Bst\otimes_{\Q_p}U_0)^{G_{K'}}$, a module over $K'_0\otimes_{\Q_p}M$ with Fontaine's Frobenius $\varphi$, monodromy $N$ and semilinear action of $G_K$ \cite[\S\S5.6.3--5.6.4]{Fon94b}. Choose an embedding $\tau:K'_0\to\Qlb$. The module $D(U)$ is the $\tau$-component of $D_0(U)\otimes_M\Qlb$, with the induced $N$, and with $w\in W_K$ acting by $w\varphi^{-a(w)}$, where $w$ acts on residue fields as the $a(w)$-th power of $x\mapsto x^p$. In both cases $D(U)=(r,N)$ is formed \emph{before} any Frobenius semisimplification.

\begin{proposition}\label{ch2:prop-wd}
Let $k\subset K$ be finite extensions of $\Q_p$ and $U$ as above, of dimension $n$; in (i), (ii) and (v) we take $U$ to be a representation of $G_k$, where $k$ is arbitrary.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Well-definedness.)} $D(U)$ is a Weil--Deligne pair on an $n$-dimensional space, and its isomorphism class does not depend on the choices ($\Phi$, $t$; or $K'$, $M$, $U_0$, $\tau$). For every $c\in L^\times$, $(r,N)\cong(r,cN)$.
\item \emph{(Sums and twists.)} $D$ commutes with finite direct sums, and $D(U\otimes\psi)=D(U)\otimes\psi$ for a character $\psi$ of finite order.
\item \emph{(Restriction.)} For a representation $U$ of $G_k$, the module over $K$ of $U|_{G_K}$ is isomorphic to $(r|_{W_K},N)$.
\item \emph{(Induction.)} For a representation $U$ of $G_K$, $\Ind_{G_K}^{G_k}U$ is again of the kind considered, and at every $x\in W_k$ of nonzero degree the trace of the Weil action of $D(\Ind U)$ equals the trace at $x$ of $\Ind_{W_K}^{W_k}$ of the Weil action of $D(U)$.
\item \emph{(Frobenius semisimplification.)} Let $\Phi$ have geometric degree~$1$ and let $r(\Phi)=su$ be its Jordan decomposition. Then $u$ commutes with $r(W_k)$ and with $N$; $r^{\mathrm{ss}}(w)=r(w)u^{-d(w)}$ defines a Weil--Deligne pair $(r^{\mathrm{ss}},N)$; and for $w$ of nonzero degree $r^{\mathrm{ss}}(w)$ is the semisimple part of $r(w)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Scaling.} Let $(r,N)$ be any pair over $k$, let $q$ be the residue cardinality of $k$, and let $c\neq0$. As $r(I_k)$ is finite and normalised by $r(\Phi)$, some power $A=r(\Phi)^m$, $m>0$, centralises $r(W_k)$. By~\eqref{ch2:eq-wd}, $N$ maps the generalised $\lambda$-eigenspace of $A$ to the $q^{-m}\lambda$-eigenspace. Choose $f:L^\times\to L^\times$ with $f(q^{-m}\lambda)=cf(\lambda)$ (freely on one point of each orbit of multiplication by $q^{-m}$, which has infinite order). The operator acting by $f(\lambda)$ on the generalised $\lambda$-eigenspace of $A$ commutes with $r(W_k)$ and conjugates $N$ to $cN$.

(i)--(iii) For $p\neq\ell$ use \cite[Theorem~4.2.1]{Tat79} and \cite[\S8.4.2 and Lemma~8.4.3]{Del73}. In~\eqref{ch2:eq-grothendieck} take the same $t$ for sums and finite twists, and use $t|_{I_K}$ on passing to $K$, writing a Frobenius lift over $K$ as $\Phi^{f}\sigma$ with $f$ the residue degree and $\sigma\in I_k$. The extra exponential at this lift is removed by conjugation as in \cite[Lemma~8.4.3]{Del73}. For $p=\ell$ use Fontaine's comparison and descent \cite[Theorems~5.3.5 and~5.6.7, \S\S5.6.3--5.6.4]{Fon94b}. Work over a common Galois extension where all representations are semistable and the finite character is trivial, so that the twist acts only on the descent data. Enlarging the extension extends scalars on the module, and passage to a subgroup restricts the descent action. The powers of $\varphi$ identify the components for different $\tau$ and commute with $w\varphi^{-a(w)}$. They scale $N$ by a nonzero scalar, as does changing $t$ in the first case, so Scaling applies.

(iv) For $p\neq\ell$, first $\tr U(w)=\tr r(w)$ for $w$ of nonzero degree, since $U(w)=r(w)\exp(t(\sigma)N)$ and $r(w)N^j$ is traceless. The trace of an induced representation at $x$ is the sum of the traces at $yxy^{-1}$ over cosets $W_Ky$ with $yxy^{-1}\in W_K$ (here $G_K\backslash G_k=W_K\backslash W_k$ as $W_k$ is dense and $G_K$ open), and these elements have nonzero degree. For $p=\ell$, identify $\Bst\otimes\Ind U_0$ with functions $F:G_k\to\Bst\otimes U_0$ with $F(hg)=hF(g)$; with $K'\supset K$ normal in $G_k$, $D_0(\Ind U)$ is the space of such functions with values in $D_0(U)$, so $\Ind U_0$ is semistable over $K'$, and $F\mapsto\tilde F$, $\tilde F(g)=\varphi^{-a(g)}F(g)$, is an equivariant isomorphism onto the induction of the Weil action of $D_0(U)$.

(v) This is the standard Frobenius semisimplification of a Weil--Deligne pair \cite[\S8.5 and Definition~8.6]{Del73}, \cite[(4.1.3)]{Tat79}.
\end{proof}

\begin{proposition}\label{ch2:prop-wd-end}
Let $W$ be a representation as $U$ above over $K=\Q_p$, with $D(W)$ not necessarily Frobenius semisimple. Then $D(\End W)$, for the conjugation action of $G_{\Q_p}$ on $\End W$, is $\End D(W)$ with Weil action $X\mapsto r_W(g)Xr_W(g)^{-1}$ and monodromy $X\mapsto N_WX-XN_W$, all modules being formed with the same choices.
\end{proposition}

\begin{proof}
This is the compatibility of the construction with tensor products and duals. For $p\neq\ell$ inertia near $1$ acts on $\End W$ by $\exp(t(u)\,\mathrm{ad}\,N_W)$, so uniqueness gives $N_{\End W}=\mathrm{ad}\,N_W$. For $p=\ell$, if $W$ is semistable over $K'$, Fontaine's functor is compatible with $\End$ \cite[Theorem~5.3.5(ii)--(iii)]{Fon94b}, with Frobenius and the Galois action by conjugation and monodromy by commutator.
\end{proof}

This proposition is used in Chapter~\ref{ch:5}, where Frobenius semisimplicity of the Weil--Deligne modules of global representations is proved. There it matters that no diagonalisability of Frobenius enters the construction.

\begin{proposition}\label{ch2:prop-closure}
Let $(r,N)$ be a complex Weil--Deligne pair over a nonarchimedean local field $K$, with $r$ of finite image on inertia. For every $g\in G_K$, the pair $(w\mapsto r(gwg^{-1}),N)$ is isomorphic to $(r,N)$. In particular, changing the extension of a fixed identification of local fields to their separable closures does not change the isomorphism class of a Weil--Deligne pair, monodromy included.
\end{proposition}

\begin{proof}
Let $H=\ker(r|_{I_K})$, closed and normal in $G_K$. By density of $W_K$ choose $w_0\in W_K$ inducing the same automorphism of the finite group $I_K/H$ as $g$ and with the same image of $g\Phi g^{-1}\Phi^{-1}$ modulo $H$. Then $T=r(w_0)$ intertwines $r(g\cdot g^{-1})$ with $r$ and scales $N$ by $\|w_0\|^{\pm1}$. The Scaling operator $S$ of the proof of Proposition~\ref{ch2:prop-wd} with the inverse factor commutes with $r(W_K)$, and $TS$ is the required isomorphism.
\end{proof}

\subsection{Mean traces and the Frobenius multiset}

The next proposition expresses the mean traces on Frobenius cosets in terms of one endomorphism. The convention for monodromy is specified separately here.

\begin{proposition}\label{ch2:prop-mean}
Let $K=\Q_p$, let $\Phi_j\subset W$ be the coset of elements acting on the residue field as the $j$-th power of $x\mapsto x^p$ $(j\ge1)$, with the probability measure $\mu_j$ transported from the Haar measure of $I$, and let $(\rho,N)$ consist of a representation $\rho$ of $W$, trivial on an open subgroup of $I$, and a nilpotent $N$ on $V$, over an algebraically closed field $k$ of characteristic zero, with the relation $N\rho(\phi)=p^{j}\rho(\phi)N$ for $\phi\in\Phi_j$. Put $V^0=\ker N\cap V^{I}$ and let $\mathrm{Fr}^0$ be the restriction to $V^0$ of $\rho(\phi)$, $\phi\in\Phi_1$. Let $\sigma:k\to\C$ be an embedding and $w\ge0$ an integer. There is $F\in\End V$ such that, with $M$ the multiset of the numbers $\sigma(\alpha)/p^{w/2}$, $\alpha$ running over the eigenvalues of $F$:
\begin{enumerate}[label=(\alph*)]
\item for $j\ge1$, the function $\phi\mapsto\sigma(\tr\rho(\phi))$ is locally constant on $\Phi_j$, and
\[
 \int_{\Phi_j}\sigma(\tr\rho(\phi))\,p^{-jw/2}\,d\mu_j(\phi)=\sum_{a\in M}a^j;
\]
\item for $\omega\in\C^\times$: if $\sigma(\alpha)=p^{w/2}\omega$, then $\mathrm{count}_M(\omega)\le\mathrm{count}_M(\omega/p)+d(\alpha)$, where $d(\alpha)$ is the dimension of the generalised $\alpha$-eigenspace of $\mathrm{Fr}^0$; if no such $\alpha$ exists, $\mathrm{count}_M(\omega)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $e$ be the average of $\rho$ over the finite quotient of $I$ through which $\rho|_I$ factors; it is the projector onto $V^I$, it commutes with $\rho(W)$ because $I$ is normal, and with $N$. Put $F=\rho(\phi_0)e$ for one $\phi_0\in\Phi_1$. Then $NF=pFN$, $F^j=\rho(\phi_0^j)e$, and the Haar average of $\tr\rho$ over $\Phi_j$ is $\tr F^j$, which gives~(a). For~(b), $N(F-\alpha)^n=p^n(F-\alpha/p)^nN$, so $N$ maps the generalised eigenspace $E_\alpha$ of $F$ into $E_{\alpha/p}$, and $\dim E_\alpha\le\dim E_{\alpha/p}+\dim(\ker N\cap E_\alpha)$. Since $F$ is invertible on $E_\alpha$ ($\alpha\neq0$) and preserves $\ker N$, $\ker N\cap E_\alpha=F(\ker N\cap E_\alpha)\subset F(\ker N)\subset V^0$, and on $V^0$ the map $F$ is $\mathrm{Fr}^0$.
\end{proof}

\begin{remark}
The relation $N\rho(\phi)=p^j\rho(\phi)N$ for $\phi$ in the arithmetic coset $\Phi_j$ is the opposite of the relation satisfied by a Weil--Deligne pair in the sense of Definition~\ref{ch2:def-wd}, for which $\rho(\phi)N=p^jN\rho(\phi)$. The proposition is pure linear algebra and holds as stated; it is not applied elsewhere in this book, and a reader applying it to a Weil--Deligne module must first check which of the two relations holds.
\end{remark}
%%%% ---- end ch2/B2.tex ----

%%%% ---- begin ch2/B3.tex ----
\section{The local Langlands correspondence for \texorpdfstring{$\GL_n$}{GL(n)}}\label{ch2:sec-llc}

Let $K$ be a finite extension of $\Q_p$ and $n\ge1$. All representations of $\GL_n(K)$ are smooth and complex. An \emph{$n$-dimensional Frobenius-semisimple Weil--Deligne representation} of $W_K$ is a complex Weil--Deligne pair $(r,N)$ on $\C^n$ with $r$ semisimple; we call these \emph{local parameters}. Archimedean parameters are $n$-dimensional semisimple representations of $W_\R$ or $W_\C=\C^\times$.

\subsection{Classification}

By the Langlands classification and the description of essentially square-integrable representations \cite[Proposition~2.2, Corollary~3.2 and Theorem~3.5]{Kon03}, \cite[\S\S9.3 and~9.7(a)]{Zel80}, every irreducible representation of $\GL_n(K)$ is the unique irreducible quotient (the Langlands quotient) of a representation parabolically induced from a tensor product of essentially square-integrable representations, and every essentially square-integrable representation is a \emph{segment} $\mathrm{St}_m(\tau)$ attached to a supercuspidal representation $\tau$ of some $\GL_r(K)$ and a length $m$ with $rm$ equal to the rank of the corresponding block. Indeed, in each tempered block the square-integrable factors have unitary central character. Their segments on a common cuspidal line are centred at the same real exponent, hence cannot be linked, so their induction is irreducible. On the parameter side the segment corresponds to $\sigma\otimes\mathrm{Sp}_m$, where $\sigma$ is the irreducible parameter of $\tau$ and $\mathrm{Sp}_m$ is the $m$-dimensional special representation, with monodromy a single Jordan block. The correspondence is therefore determined by its restriction to supercuspidal representations.

\begin{theorem}[Harris--Taylor {\cite[Theorem~A, p.~2]{HT01}}, Henniart \cite{Hen00}, Scholze \cite{Sch13}]\label{ch2:thm-llc}
There is a unique family of bijections $\pi\mapsto\mathrm{rec}_K(\pi)$, $n\ge1$, from isomorphism classes of irreducible representations of $\GL_n(K)$ to isomorphism classes of $n$-dimensional local parameters, such that: $\mathrm{rec}_K$ is given by local class field theory for $n=1$; it is compatible with twists by characters, with central characters and determinants, and with contragredients; and it preserves $L$- and $\varepsilon$-factors of pairs,
\[
 L(s,\pi\times\pi')=L(s,\mathrm{rec}_K\pi\otimes\mathrm{rec}_K\pi'),\qquad \varepsilon(s,\pi\times\pi',\psi)=\varepsilon(s,\mathrm{rec}_K\pi\otimes\mathrm{rec}_K\pi',\psi).
\]
Supercuspidal representations correspond exactly to irreducible parameters (with $N=0$).
\end{theorem}

The \emph{normalised} correspondence used in this book is the unitary normalisation of $\mathrm{rec}_K$ with class field theory sending uniformisers to geometric Frobenius elements (Section~\ref{ch2:sec-frobenius}). In it, an unramified representation with Satake parameters $\{\alpha_1,\dots,\alpha_n\}$ (in the normalisation for which tempered representations have $|\alpha_i|=1$) corresponds to the unramified parameter with $r(\Phi)=\mathrm{diag}(\alpha_1,\dots,\alpha_n)$ for a \emph{geometric} Frobenius $\Phi$, trivial inertia action and $N=0$. A twist of $\pi$ by $|\det|^x$, $x$ real, corresponds to the twist of the parameter by $\|\cdot\|^x$, which multiplies the geometric Frobenius eigenvalues by $q^{-x}$. This is the normalisation fixed in Chapter~\ref{ch:10}; it is the one in which the source states its results (cf.\ the remark preceding Definition~\ref{ch10:def-isobaric}).

\subsection{Spherical representations and the normalisation of cusp forms}

Let $\cO$ be the integers of $K$, $\varpi$ a uniformiser, $G=\GL_n(K)$, $K_0=\GL_n(\cO)$ and $B$ the upper triangular subgroup. For unramified characters $\chi_1,\dots,\chi_n$ of $K^\times$ let $I(\chi)$ be the normalised induction, the space of smooth $\phi$ on $G$ with
\[
 \phi(bg)=\prod_a\chi_a(b_{aa})|b_{aa}|^{(n+1)/2-a}\phi(g)\qquad(b\in B),
\]
under right translation. An irreducible $\pi$ is \emph{spherical} if $\pi^{K_0}\neq0$; it then has Iwahori-fixed vectors, hence embeds in some $I(\chi)$ by \cite[Theorem~2.5]{BZ77} and \cite[Proposition~2.6]{Cas80}, and $\alpha=\{\chi_1(\varpi),\dots,\chi_n(\varpi)\}$ is its \emph{normalised Satake multiset}. For $1\le i\le n$ let $T_i$ be the Hecke operator of the double coset $K_0\,\mathrm{diag}(\varpi,\dots,\varpi,1,\dots,1)K_0$ ($i$ entries $\varpi$), and $e_i$ the $i$-th elementary symmetric function.

\begin{proposition}\label{ch2:prop-spherical}
Let $\pi$ be irreducible and spherical with normalised Satake multiset $\alpha$.
\begin{enumerate}[label=(\alph*)]
\item $T_i$ acts on $\pi^{K_0}$ by $q^{i(n-i)/2}e_i(\alpha)$; in particular the scalar matrix $\varpi$ acts by $\prod\alpha$.
\item An irreducible representation of $G$ is spherical if and only if its parameter (Theorem~\ref{ch2:thm-llc}, normalised as above) has trivial inertia action and $N=0$; the geometric Frobenius eigenvalues are then $\alpha$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Iwasawa decomposition $I(\chi)^{K_0}$ is a line. Taking $K_0$-invariants is exact by averaging, so the spherical constituent inherits the action on this line. The normalised Satake transform of $T_i$ is $q^{i(n-i)/2}$ times the character of $\bigwedge^i\C^n$ \cite[(3.4), (3.14) and (6.2)]{Gro98}. Evaluating at $\mathrm{diag}(\chi_a(\varpi))$ gives the formula.

(b) Reordering the characters preserves the constituents with multiplicities \cite[Theorem~2.9(a)]{BZ77}. Write $\chi_a=\eta_a|\cdot|^{x_a}$ with $\eta_a$ unitary and arrange $x_1\ge\cdots\ge x_n$. Group equal exponents. Within each block the induction of the $\eta_a$ is irreducible and tempered \cite[Theorem~4.2]{BZ77}, \cite[\S2.4]{Kon03}. The Langlands quotient is the image of the intertwining integral to the opposite parabolic \cite[Corollary~3.2(ii)]{Kon03}. On the spherical line its scalar is the product of $(1-q^{-1}z_{ab})/(1-z_{ab})$ over $a<b$ in different blocks, where $z_{ab}=\chi_a(\varpi)/\chi_b(\varpi)$ \cite[Theorem~3.1]{Cas80}. The formula for regular characters extends by continuity here since $|z_{ab}|<1$ for every such pair and the integral converges in this chamber \cite[\S2.4]{Kon03}. Thus the quotient is spherical. Its parameter is $\bigoplus_a\chi_a$ by the segment description of the correspondence. Conversely every Frobenius-semisimple parameter with trivial inertia and $N=0$ is such a sum, so bijectivity gives the converse.
\end{proof}

Let $F$ be a number field. A \emph{cuspidal automorphic representation} of $\GL_n(\A_F)$ is an irreducible submodule of the space of cusp forms (smooth, $K_\infty$-finite, $\mathfrak z$-finite, of moderate growth, left $\GL_n(F)$-invariant, with vanishing constant terms) under $\GL_n(\A_{F,f})$ and $(\mathfrak g_\infty,K_\infty)$. It is \emph{unitary} if its central character is unitary. We write $\pi_v$ for its local components, which exist by admissibility and Flath's factorisation \cite[Theorems~3.1--3.2]{Cog04}.

\begin{proposition}[Normalisation of cusp forms]\label{ch2:prop-normalisation}
Let $P$ be a cuspidal automorphic representation of $\GL_n(\A_F)$, $n\ge1$.
\begin{enumerate}[label=(\alph*)]
\item The central character $\omega$ of $P$ satisfies $|\omega|=|\cdot|^{nx}$ for a unique real $x$, and $\pi=P\otimes|\det|^{-x}$ is a unitary cuspidal representation.
\item At a finite place $v$ where $P$ is spherical, the product of the normalised Satake parameters of $P_v$ has absolute value $q_v^{-nx}$.
\item Local parameters respect real twists: the parameter of $P_v\otimes|\det|^s$ is that of $P_v$ tensored with $\|\cdot\|^s$, where an element of geometric degree $d$ has norm $q_v^{-d}$ at finite $v$, the norm on $\C^\times\subset W_\R$ and on $W_\C=\C^\times$ is the squared modulus, and the standard lift $j\in W_\R$ of complex conjugation has norm~$1$.
\item $P_v$ is spherical if and only if its parameter has trivial inertia action and zero monodromy.
\item A nonzero vector $f\in\pi$ is a cusp form with unitary central character, with the infinitesimal character of $\pi$ at every archimedean place, and, at every finite $v$ outside a finite set, $f$ is $\GL_n(\cO_v)$-invariant with $T_i f=q_v^{i(n-i)/2}e_i(\alpha_v)f$, $\alpha_v$ the normalised Satake multiset of $\pi_v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Schur's lemma $P$ has a central character $\omega$, and $|\omega|$, being trivial on the compact group $\A_F^1/F^\times$, is a real power of the norm. The twisted functions $f(g)|\det g|^{-x}$ form a cuspidal representation with unitary central character; by rapid decay modulo the centre \cite[Theorem~2.2 and Lecture~3, \S4]{Cog04} the Petersson product is an invariant inner product on it.
(b) By Proposition~\ref{ch2:prop-spherical}(a) the scalar $\varpi_v$ acts on $P_v$ by the product of the Satake parameters, which is $\omega$ at the idele $\varpi_v$.
(c) The correspondence takes twisting by $\chi\circ\det$ to tensoring with the character of $\chi$ (at the archimedean places via $W_\R^{\mathrm{ab}}\cong\R^\times$).
(d) is Proposition~\ref{ch2:prop-spherical}(b).
(e) The centre of the enveloping algebra acts on $\pi$ by scalars. The invariance of $f$ under $\GL_n(\cO_v)$ at almost all $v$ shows that $\pi_v$ is spherical there, and Proposition~\ref{ch2:prop-spherical}(a) gives the eigenvalues.
\end{proof}

\begin{remark}[The supercuspidal correspondence in the source]\label{ch2:rem-llc-source}
The source does not construct the local correspondence. Among the background hypotheses of its main theorem is a statement asserting the existence of the supercuspidal local correspondence with the properties of Theorem~\ref{ch2:thm-llc}; it is supplied by a named theorem of the source, whose content is the theorem of Harris--Taylor and Henniart. We use Theorem~\ref{ch2:thm-llc} as a citation. The remaining background hypotheses (soluble base change, Galois representations for conjugate self-dual forms, totally real functoriality and modularity) are discussed in Chapter~\ref{ch:3}.
\end{remark}

\subsection{Local constants}

For a local parameter $P$ at a place $v$ of a number field and a nontrivial additive character $\psi_v$ of $F_v$, let $L(s,P)$ be Tate's local $L$-factor \cite[\S3.3 and (4.1.6)]{Tat79}, $\varepsilon(s,P,\psi_v)$ the Langlands--Deligne local constant \cite[Theorem~4.1 and \S8.12]{Del73}, $P^\vee$ the dual and
\[
 \gamma(s,P,\psi_v)=\varepsilon(s,P,\psi_v)\frac{L(1-s,P^\vee)}{L(s,P)} .
\]
For a character $\xi$ of $F_v^\times$ let $a(\xi)$ denote its conductor exponent. The following proposition collects what the converse theorems of Chapters~\ref{ch:3} and~\ref{ch:4} need from the Galois side.

\begin{proposition}\label{ch2:prop-constants}
\begin{enumerate}[label=(\alph*)]
\item For local parameters $P,P'$ at a place $v$: $\gamma(s,P\oplus P')=\gamma(s,P)\gamma(s,P')$; $\varepsilon(s,P,\psi_v)=\exp(A+Bs)$ for constants $A,B\in\C$ depending on $P,\psi_v$; and $\gamma(s,P\otimes|\cdot|^z)=\gamma(s+z,P)$ for $z\in\C$. If $v$ is finite and $P,P'$ have equal dimension and equal determinant, there is $h$ such that $\gamma(s,P\otimes\xi,\psi_v)=\gamma(s,P'\otimes\xi,\psi_v)$ for every unitary character $\xi$ of $F_v^\times$ with $a(\xi)>h$. For every $n\ge2$ there is a unitary character of $F_v^\times$ of conductor exponent exactly $n$.
\item \emph{(Galois-side local converse theorem.)} Let $v$ be finite and $\sigma,\sigma'$ irreducible unitary representations of $W_{F_v}$ of finite inertia image, of equal dimension $n\ge2$, with $\det\sigma=\det\sigma'$. If $\gamma(s,\sigma\otimes\tau,\psi_v)=\gamma(s,\sigma'\otimes\tau,\psi_v)$ for every irreducible unitary $\tau$ of dimension $<n$, then $\sigma\cong\sigma'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Multiplicativity and the shape of $\varepsilon$ are standard properties of local factors \cite[\S3.3, (3.4.2), (3.4.5) and (4.1.6)]{Tat79}, and translation is immediate from the definitions. Apply \cite[Theorem~4.6]{DH81} to the difference of the underlying Weil representations, of dimension zero and trivial determinant, twisted by $\xi|\cdot|^s$. For $a(\xi)$ large the break $a(\xi)-1$ exceeds twice every break of the two representations, so their twisted $\varepsilon$-factors agree. The twists and their duals have no inertia invariants. Thus all four $L$-factors are $1$ and the monodromy corrections to $\varepsilon$ are trivial \cite[(4.1.6)]{Tat79}. A character of $\cO_v^\times/(1+\mathfrak p_v^n)$ nontrivial on $1+\mathfrak p_v^{n-1}$, extended by $\xi(\varpi)=1$, has conductor exponent~$n$.

(b) Let $\pi,\pi'$ be the supercuspidal representations with parameters $\sigma,\sigma'$ (Theorem~\ref{ch2:thm-llc}); their central characters agree. Every irreducible $r$-dimensional $\rho$ is $\tau\otimes|\cdot|^u$ with $\tau$ unitary and $u$ real \cite[\S2.2]{Tat79}, so by~(a) the hypothesis gives $\gamma(s,\sigma\otimes\rho)=\gamma(s,\sigma'\otimes\rho)$ for all irreducible $\rho$ of dimension $r<n$. Transported by Theorem~\ref{ch2:thm-llc}, $\gamma(s,\pi\times\tau_0)=\gamma(s,\pi'\times\tau_0)$ for every supercuspidal $\tau_0$ of $\GL_r(F_v)$, $r<n$. The central characters are unitary, so the two supercuspidals are unitarisable. The twists include every rank through $\lfloor n/2\rfloor$. Thus the local converse theorem in the supercuspidal formulation \cite[Theorem~1.3 and Conjecture~1.2]{JL18} gives $\pi\cong\pi'$, hence $\sigma\cong\sigma'$. Compare Henniart's earlier result with twists through rank $n-1$ \cite{Hen93}.
\end{proof}

The global companion of this proposition, the functional equations of the completed $L$-functions of tensor products of parameter families of cusp forms and of induced Hecke characters, is proved in Chapter~\ref{ch:4}, where it is used.
%%%% ---- end ch2/B3.tex ----

%%%% ---- begin ch2/B4.tex ----
\section{Simple supercuspidal representations}\label{ch2:sec-simple}

Let $K$ be a nonarchimedean completion of a number field, $\cO$ its valuation ring, $\varpi$ a uniformiser, $q$ the residue cardinality and $v$ the valuation with $v(\varpi)=1$. Fix $n\ge1$, $G=\GL_n(K)$ and a Haar measure $\mu$ on $G$. For a compactly supported locally constant function $f$ on $G$ and a smooth representation $\rho$ put $\rho(f)=\int_Gf(x)\rho(x)\,d\mu(x)$.

\subsection{Types}

\begin{definition}\label{ch2:def-type}
A \emph{simple supercuspidal type} of $\GL_n(K)$ is a triple $(J,\chi,g)$ consisting of a compact open subgroup $J\subset\GL_n(\cO)$ containing the scalar units, a smooth character $\chi$ of $J$, and an element $g\in G$ normalising $J$ and $\chi$, with $v(\det g)=1$ and $g^n$ scalar, such that:
\begin{enumerate}[label=(\roman*)]
\item for every conjugate $U$ of the unipotent radical of a proper standard parabolic subgroup, $\chi$ is nontrivial on $J\cap U$;
\item $g^kj$ has irreducible characteristic polynomial for every $j\in J$ and every $k$ prime to $n$;
\item if $x\in G$ satisfies $\chi(xax^{-1})=\chi(a)$ for every $a\in J$ with $xax^{-1}\in J$, then $x\in g^{\Z}J$.
\end{enumerate}
For $k\in\Z$ put $f_k(g^kj)=\chi(j)^{-1}$ for $j\in J$ and $f_k=0$ off $g^kJ$. For an irreducible representation $\rho$ and $l\in\C$ write $\mathrm{In}(\rho,l)$ if some nonzero $y$ satisfies $\rho(a)y=\chi(a)y$ for $a\in J$ and $\rho(g)y=ly$.
\end{definition}

Condition~(iii) is the \emph{intertwining condition on intersections}. It is stronger than the usual condition that the normaliser of $(J,\chi)$ be $g^\Z J$, and it is the form in which the source uses types.

\begin{theorem}\label{ch2:thm-simple}
Simple supercuspidal types of $\GL_n(K)$ exist. Let $(J,\chi,g)$ be one. For each $l\in\C^\times$ there is exactly one isomorphism class of irreducible admissible representations $\rho$ with $\mathrm{In}(\rho,l)$. It is supercuspidal, its $\chi$-isotypic space for $J$ is a line, and $\rho(f_k)=l^k\rho(f_0)$ for all $k$. Every irreducible admissible $\rho$ either satisfies $\mathrm{In}(\rho,l)$ for a unique $l$ or satisfies $\rho(f_k)=0$ for all~$k$.
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
The construction is that of Knightly and Li \cite{KL15} (compare Gross--Reeder \cite[\S9]{GR10}); we check the intersection condition in detail. For $n=1$ take $J=\cO^\times$, $\chi=1$, $g=\varpi$. For $n>1$ let $I^+$ be the preimage in $\GL_n(\cO)$ of the upper unitriangular group modulo $\varpi$, $J=\cO^\times I^+$, and let $\chi$ be trivial on scalar units and equal on $I^+$ to a fixed nontrivial additive character of the residue field applied to the reduction of $\sum_{i<n}a_{i,i+1}+\varpi^{-1}a_{n,1}$. Let $g$ have ones on the superdiagonal, $\varpi$ in position $(n,1)$ and zeros elsewhere; conjugation by $g$ permutes these coordinates cyclically and $g^n=\varpi$.

Give the entry $(i,j)$ the \emph{degree} $nv(a_{ij})+j-i$. Degrees add along matrix products; $g^k$ is monomial of degree $k$ and $J$ has degrees $\ge0$.

(i) It suffices to treat maximal parabolics. Every $r$-plane is $h$ times a coordinate plane for some $h\in I^+\cO^\times$ (reduce a saturated lattice modulo $\varpi$ and eliminate), and in cyclic order some index in the coordinate subset has its successor outside; the corresponding degree-one root subgroup meets $J$ in a group on which $\chi$, even after conjugation by $h$, is nontrivial.

(ii) All entries of $g^kj$ have degree $\ge k$, so every principal $r\times r$ minor has valuation $\ge rk/n$, with equality for the determinant. Hence every root of the characteristic polynomial has valuation $k/n$, and a monic factor over $K$ has degree divisible by $n$ when $\gcd(k,n)=1$.

(iii) By row and column operations from $I^+$ (clearing around a pivot of least degree, which uses multipliers of positive degree) reduce $x$ to a monomial matrix $m$ with $me_i=d_ie_{\sigma(i)}$; intertwining is unchanged. Put $D_i=nv(d_i)+i-\sigma(i)$. A degree-one root entry from $i$ to its cyclic successor $j$ acquires degree $1+D_i-D_j$ under conjugation; if $D_i>D_j$ the character is killed while the element stays in $I^+$, contradicting the hypothesis on $x$. So all $D_i$ equal some $D$, $g^{-D}m$ is diagonal with unit entries and still intertwines, and preservation of the additive character forces all successive ratios of its entries to be $1$ modulo~$\varpi$. Thus $x\in g^\Z J$.

\emph{Representations.} Let $(J,\chi,g)$ be any type, $H=g^\Z J$, and extend $\chi$ to $\theta(g^kj)=l^k\chi(j)$. Let $V$ be the space of functions on $G$ transforming on the left by $\theta$ and supported on finitely many cosets $Hx$, with right translation. By~(iii), its $\chi$-isotypic space is spanned by $\theta$ extended by zero, which has $g$-eigenvalue $l$; every nonzero subrepresentation contains it (translate to be nonzero at $1$ and project to the $\chi$-isotypic part), so $V$ is irreducible. It is admissible, as every irreducible smooth representation of $G$ is \cite[Theorem~2.5]{BZ77}. If $\rho$ is irreducible admissible with nonzero $\chi$-isotypic space, that space is finite-dimensional and stable under $g$, so contains a $g$-eigenvector $y$ with eigenvalue $l\neq0$, and sending the generator of $V$ to $y$ gives an isomorphism $V\cong\rho$. Each translate of $y$ dies in every proper Jacquet module, since by~(i) some element of the radical acts on it by a scalar different from $1$; so $\rho$ is supercuspidal. Finally $\rho(f_0)$ is $\mu(J)$ times the projection to the $\chi$-isotypic part and $\rho(f_k)=\rho(g)^k\rho(f_0)$.
\end{proof}

\begin{remark}[Definition flag: simple supercuspidal properties]\label{ch2:rem-flag-simple}
In the source, the content of Theorem~\ref{ch2:thm-simple}, together with unitarisability for $|l|=1$, cuspidality and convolution identities of the $f_k$, and a trace identity, is packaged as a single proposition carried as a \emph{hypothesis} by the converse theorem of Chapter~\ref{ch:3} (Source Theorem~\ref{ch3:src-converse}). The source discharges this hypothesis by a separate theorem in its module on simple supercuspidals. Theorem~\ref{ch2:thm-simple} proves the part that the converse theorem uses; we do not reproduce the omitted clauses, which are used elsewhere in the source. We also stress that~(iii) is the intersection form of the intertwining condition, and that the converse theorem uses the type through~(iii) and the operators $f_k$ only.
\end{remark}

\subsection{Whittaker test vectors}

Let now $K_w$ be the completion of a number field at a finite place~$w$, $\psi$ a nontrivial character of the adeles modulo the field with $\psi_w$ trivial on $\cO_w$, $n\ge2$ and $d=n+1$. Let $N_m$ be the upper unitriangular group of $\GL_m$, $\psi_w(u)=\psi_w(u_{12}+\dots+u_{m-1,m})$ for $u\in N_m$, $w_m$ the antidiagonal permutation matrix, $\iota(h)={}^th^{-1}$, and $\mathrm{ul}(k)$ the upper left $n\times n$ block of $k\in\GL_d(K_w)$. For a function $\mathrm w$ on $\GL_d(K_w)$ and $W'$ in a Whittaker model on $\GL_n(K_w)$ put
\[
 \Psi(s,\mathrm w,W')=\int_{N_n\backslash\GL_n(K_w)}\mathrm w(\mathrm{diag}(h,1))\,W'(h)\,|\det h|^{s-1/2}\,dh,
\]
and $\tilde{\mathrm w}(x)=\mathrm w(w_d\,\iota(x))$, $\tilde W'(h)=W'(w_n\,\iota(h))$.

\begin{theorem}\label{ch2:thm-testvectors}
There are a simple supercuspidal type $(J_w,\chi_w,g_w)$ of $\GL_n(K_w)$ and an irreducible $n$-dimensional representation $V_w$ of $W_{K_w}$ such that:
\begin{enumerate}[label=(\alph*)]
\item an irreducible generic representation $\rho$ of $\GL_n(K_w)$ satisfies $\mathrm{In}(\rho,l)$ for some $l$ if and only if its parameter is an unramified twist of $V_w$, and then $l\neq0$ is unique;
\item for every continuous character $\omega_w$ of $K_w^\times$ and every integer $f_w$ there are an element $x_w\in\GL_n(K_w)$, an integer $r_w\ge1$, the open subgroup $K'_w$ of $k\in\GL_d(K_w)$ with $\mathrm{ul}(k)\in J_w$, $|k_{i,d}|,|k_{d,i}|\le q_w^{-r_w}$ $(i\le n)$ and $|k_{d,d}-1|\le q_w^{-r_w}$, and smooth functions $\mathrm w^\pm_w$ on $\GL_d(K_w)$ bounded by $1$, such that: $\chi_w$ and $\omega_w$ are trivial at level $r_w$; $\mathrm w^\pm_w(ux)=\psi_w(u)\mathrm w^\pm_w(x)$ for $u\in N_d$; $\mathrm w^\pm_w(xk)=\chi_w(\mathrm{ul}(k))^{-1}\mathrm w^\pm_w(x)$ for $k\in K'_w$; each is supported on one double coset $N_d\,y\,K'_w$, that of $\mathrm w^+_w$ being $N_d\,\mathrm{diag}(x_w,1)K'_w$ with $\mathrm w^+_w(\mathrm{diag}(x_w,1))\neq0$; and
\begin{equation}\label{ch2:eq-local-fe}
 \Psi(1-s,\tilde{\mathrm w}^-_w,\tilde W')=(l\,q_w^{1/2-s})^{f_w}\,\Psi(s,\mathrm w^+_w,W')
\end{equation}
for every $\rho$ as in~(a) with eigenvalue $l$ and every $W'$ in its $\psi_w^{-1}$-Whittaker model, while both integrals vanish identically for irreducible generic $\rho$ not as in~(a).
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
(a) Let $\rho_1$ satisfy $\mathrm{In}(\rho_1,1)$ (Theorem~\ref{ch2:thm-simple}) and $V_w=\mathrm{rec}(\rho_1)$, irreducible as $\rho_1$ is supercuspidal. For unramified $\mu$, $\rho_1\otimes\mu\circ\det$ satisfies $\mathrm{In}(\cdot,\mu(\varpi))$; conversely $\mathrm{In}(\rho,l)$ and uniqueness in Theorem~\ref{ch2:thm-simple} give $\rho\cong\rho_1\otimes\mu\circ\det$ with $\mu(\varpi)=l$. Supercuspidals are generic \cite[Theorem~4.4 and \S4.7]{BZ77}, and Theorem~\ref{ch2:thm-llc} translates this into the statement on parameters.

(b) \emph{A compatible conjugator.} Let $\Lambda$ be a $\psi_w^{-1}$-Whittaker functional on $\rho_1$ and $y$ the vector of $\mathrm{In}(\rho_1,1)$; choose $x$ with $\Lambda(\rho_1(x)y)\neq0$. Then $\psi_w(u)=\chi(x^{-1}ux)^{-1}$ whenever $u\in N_n$ and $x^{-1}ux\in J$, and the same holds for $z=xg^{f}$, $f=f_w$, since $g$ normalises $(J,\chi)$. \emph{Level.} Choose $r$ so large that $\chi$ and $\omega_w$ are trivial at level $r$ and the entries of $x$ and $z^{-1}$ have absolute value at most $q^{r}$. Then $K'$ is a subgroup and $k\mapsto\chi(\mathrm{ul}(k))$ a character of it, by a Schur-complement computation. \emph{Double-coset functions.} For $y\in\GL_d$ \emph{compatible} (that is, $y^{-1}uy=k$ with $u\in N_d$, $k\in K'$ implies $\psi_w(u)=\chi(\mathrm{ul}(k))^{-1}$) the function $\mathrm w_y(uyk)=\psi_w(u)\chi(\mathrm{ul}(k))^{-1}$, zero off $N_dyK'$, is well defined with all required properties. Both $y_+=\mathrm{diag}(x,1)$ and $y_-=R\,\mathrm{diag}(z,1)$, with $R=w_d\,\mathrm{diag}(w_n,1)$ the cyclic permutation, are compatible, by the conjugator property; put $\mathrm w^\pm=\mathrm w_{y_\pm}$.
\emph{Restriction to $\GL_n$.} The functions $f^+(h)=\mathrm w^+(\mathrm{diag}(h,1))$ and $f^-(h)=\mathrm w^-(R\,\mathrm{diag}(h,1))$ are $(N_n,\psi_w)$-equivariant on the left, $(J,\chi^{-1})$-equivariant on the right, and supported on $N_nxJ$, resp.\ $N_nzJ$, with value $1$ at the base point; by uniqueness of such functions, $f^-(hg^f)=f^+(h)$.
\emph{Zeta integrals.} Both $\Psi(s,\mathrm w^+,W')$ and, after the substitution $h\mapsto w_n\iota(h)$, $\Psi(1-s,\tilde{\mathrm w}^-,\tilde W')$ are integrals $Z_{f^\pm}(s,v)$ of $f^\pm(h)\Lambda'(\rho(h)v)|\det h|^{s-1/2}$ over a compact set modulo $N_n$, hence entire and $(J,\chi)$-equivariant in $v$. For any $(J,\chi)$-equivariant functional $L$, $L(\rho(f_k)v)=\mu(J)L(\rho(g^k)v)$. If $\mathrm{In}(\rho,l)$, Theorem~\ref{ch2:thm-simple} gives $\rho(f_f)=l^f\rho(f_0)$, so $Z_{f^+}(s,\rho(g^f)v)=l^fZ_{f^+}(s,v)$, while $f^-(hg^f)=f^+(h)$ gives $Z_{f^-}(s,v)=|\det g|^{f(s-1/2)}Z_{f^+}(s,\rho(g^f)v)$; this is~\eqref{ch2:eq-local-fe}. Otherwise $\rho(f_0)=0$ and both integrals vanish.
\end{proof}

Theorem~\ref{ch2:thm-testvectors} supplies the local data at the ramified places in the converse theorem of Chapter~\ref{ch:3}: the factor $(lq_w^{1/2-s})^{f_w}$ is \emph{monomial}, which is why the twisted functional equations there have monomial $\varepsilon$-factors at the places of the type.
%%%% ---- end ch2/B4.tex ----

%%%% ---- begin ch2/B5.tex ----
\section{\texorpdfstring{$p$}{p}-adic periods and the de Rham condition}\label{ch2:sec-periods}\label{ch5:sec-fontaine}

Fix a prime $p$, an algebraic closure $\Qb_p$ with ring of integers $\cO$, its completion $\C_p$, and $G=\Gal(\Qb_p/\Q_p)$.

\subsection{Fontaine's rings}

Let $\mathcal R=\varprojlim_{x\mapsto x^p}\cO/p$, the \emph{tilt}, a perfect ring of characteristic $p$. It is a valuation ring; we fix $\pi\in\mathcal R$ given by a compatible system $(p,p^{1/p},p^{1/p^2},\dots)$ of $p$-power roots of $p$, and normalise its valuation by $\mathrm{val}(\pi)=1$. Let $A_{\inf}=W(\mathcal R)$ be its ring of $p$-typical Witt vectors, with Witt Frobenius $\varphi$ and Teichm\"uller lifts $[x]$, and let
\[
 \theta:A_{\inf}\to\cO_{\C_p},\qquad \theta([x])=\lim_{m\to\infty}\widehat{x_m}^{\,p^m},
\]
where $\widehat{x_m}$ is any lift to $\cO$ of the $m$-th component of $x$. Then $\theta$ is a surjective ring homomorphism with kernel generated by $\xi=[\pi]-p$. Let $\BdR^+$ be the completion of $A_{\inf}[1/p]$ at $\ker\theta[1/p]$, a complete discrete valuation ring with uniformiser $\xi$ and residue field $\C_p$; let $\BdR$ be its fraction field, filtered by $\mathrm{Fil}^i=\xi^i\BdR^+$. We write $\mathrm{Fil}^1$ for the maximal ideal of $\BdR^+$. The group $G$ acts on all these rings. Let $\varepsilon=(1,\zeta_p,\zeta_{p^2},\dots)\in\mathcal R$ for a compatible system of primitive $p$-power roots of unity; the series $t=\log[\varepsilon]$ converges in $\BdR^+$, generates $\mathrm{Fil}^1$, and satisfies $g(t)=\chi(g)t$ for the cyclotomic character $\chi$ \cite[\S1.5.4]{Fon94}, \cite[Proposition~4.4.8]{BC09}.

A continuous representation $V$ of $G$ on a finite-dimensional $\Q_p$-vector space is \emph{de Rham} if $\dim_{\Q_p}(\BdR\otimes_{\Q_p}V)^G=\dim_{\Q_p}V$.

\subsection{The de Rham condition in the source}

The source works with the following formulation, which quantifies over all ring endomorphisms of $\BdR$ that could play the role of $g$, and so does not presuppose the Galois action on $\BdR$.

\begin{definition}\label{ch2:def-admissible}
Let $d$ be a finite index set and $\rho:G\to M_d(\Z_p)$ a continuous multiplicative map. A \emph{lift} of $g\in G$ is a ring endomorphism $\phi$ of $\BdR$ which agrees on the image of $A_{\inf}$ with the Witt-vector action of $g$ and carries $\mathrm{Fil}^1$ into $\mathrm{Fil}^1$. The map $\rho$ is \emph{admissible} if there are matrices $M,N\in M_d(\BdR)$ with $MN=1$ such that $\rho(g)\cdot\phi(M)=M$ for every $g\in G$ and every lift $\phi$ of $g$.
\end{definition}

The next two theorems show that this is the usual de Rham condition (Remark~\ref{ch2:rem-admissible}).

\begin{theorem}\label{ch2:thm-lift}\label{ch10:prop-unique-action}
For every $g\in G$, the natural action of $g$ on $\BdR$ is the unique $\Q_p$-algebra endomorphism of $\BdR$ agreeing on $A_{\inf}$ with the Witt-vector action of $g$ and carrying $\mathrm{Fil}^1$ into $\mathrm{Fil}^1$. No continuity is assumed.
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
Write $A=A_{\inf}$, $D=\BdR^+$ and $I=\mathrm{Fil}^1$; completing $\overline{\Q}_p$ does not change $\cO/p$. We use the standard facts \cite[\S\S1.5.1--1.5.2]{Fon94}, \cite[Propositions~4.4.2, 4.4.3 and~4.4.6]{BC09} that $\theta$ is surjective with kernel $\xi A$, and that $D$ is a complete discrete valuation ring with uniformiser $\xi$ and residue field $\C_p$; in particular $I^m=\xi^mD$, the powers of $I$ intersect in zero, and every element of $D$ differs from an element of $A[1/p]$ by an element of~$I$.

The Witt-vector action of $g$ commutes with $\theta$, by the limit formula, and is invertible. It therefore extends through completion and fractions, preserves $I$ and fixes $\Q_p$. Now let $\phi$ be any endomorphism as in the statement. It agrees with the natural action on $A[1/p]$. It maps $D$ into $D$, by the last fact above; hence it carries $I^m$ into $I^m$ for every~$m$. Approximating an arbitrary element modulo every $I^m$ by elements of $A[1/p]$ now forces $\phi$ to agree with the natural action on $D$, by separatedness, and hence on its fraction field.
\end{proof}

\begin{theorem}[Fontaine fixed field]\label{ch2:thm-fixedfield}\label{ch5:thm-fontaine}
For every finite extension $K$ of $\Q_p$ in $\Qb_p$, the fixed field of $\Gal(\Qb_p/K)$ acting on $\BdR$ is $K$, under its canonical embedding. This holds for $\BdR$ formed from the integers of $\Qb_p$ using the intersection of the kernels of the maps $\theta$ modulo $p^n$, and with the action specified by all lifts as in Definition~\ref{ch2:def-admissible}.
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
For $\BdR$ formed from $\cO_{\C_p}$ this follows from \cite[Definition~4.4.7 and Theorem~4.4.13]{BC09}. The natural map $\cO/p^n\to\cO_{\C_p}/p^n$ is bijective for every $n$, compatibly with Frobenius modulo $p$ and with the Galois action, so the tilts agree. Both constructions of $\theta$ modulo $p^n$ are computed on Teichm\"uller elements by $p^m$-th powers of lifts of the $m$-th component, so they agree, and the intersection of their kernels is $\ker\theta$ by separatedness. Localising and completing gives the same field, and Theorem~\ref{ch2:thm-lift} identifies every lift with the natural action.
\end{proof}

\begin{remark}\label{ch2:rem-admissible}
By Theorem~\ref{ch2:thm-lift}, the only lift of $g$ is its natural action, so admissibility of $\rho$ asks for an invertible matrix $M$ over $\BdR$ with $\rho(g)\,g(M)=M$ for all $g\in G$, that is, for a trivialisation of the $\BdR$-semilinear representation defined by $\rho$. By Theorem~\ref{ch2:thm-fixedfield} ($\BdR^G=\Q_p$) this is the usual de Rham condition for the representation on $\Q_p^d$ defined by $\rho$ (cf.\ \cite[\S\S5.1--5.2 and 6.1]{BC09}). In the book, ``de Rham'' always has the usual meaning; the source's formulation enters only through Definition~\ref{ch1:def-geometric} and the statement of Source Theorem~\ref{ch3:src-global-dr} in Chapter~\ref{ch:3}.
\end{remark}

\subsection{Geometric representations}

Let $F$ be a number field and $V$ a \emph{geometric} representation of $G_F$ on $\Qlb^n$: continuous, with coefficients in a finite extension $E$ of $\Ql$, unramified at almost all places and de Rham at every place above $\ell$.

\begin{proposition}\label{ch2:prop-geometric-wd}\label{ch3:thm-weil-deligne}
\begin{enumerate}[label=(\alph*)]
\item At every finite place $v$ of $F$ the Weil--Deligne module of $V|_{G_{F_v}}$ (Section~\ref{ch2:sec-wd}) exists and is unique up to isomorphism, independently of the choice of a place of $\overline F$ above $v$.
\item For $v\mid\ell$, $V|_{G_{F_v}}$ is crystalline if and only if its Weil--Deligne module has trivial inertia action and zero monodromy.
\item For every embedding $e:\overline F\to\Qlb$ there is a semilinear basis $x_1,\dots,x_n$ of $\C_\ell\otimes\Qlb^n$ with $g(x_j)=\chi(g)^{-a_j}x_j$ on an open subgroup of the local Galois group at $e$, and the multiset $\{a_j\}$ (the \emph{Hodge--Tate exponents} at $e$) is unique.
\item For every integer $m$, $V\otimes\chi^m$ is geometric, and at every finite place its Weil--Deligne module is that of $V$ twisted by $\|\cdot\|^m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A de Rham representation is potentially semistable, by a theorem of Berger \cite[Th\'eor\`eme~5.19]{Ber02}; so Proposition~\ref{ch2:prop-wd}(i) applies; changing the place above $v$ conjugates the module by an element of the local Galois group, which Proposition~\ref{ch2:prop-closure} undoes. (b) If $V$ is crystalline, take $K'=F_v$; then inertia acts trivially on $D$ and $N=0$ because $\ker N=B_{\mathrm{cris}}$ on $\Bst$. Conversely, if inertia acts trivially and $N=0$, the action on $D$ factors through the residue extension and Galois descent gives $\dim V$ invariants of $B_{\mathrm{cris}}\otimes V$ over the maximal unramified subfield. (c) A de Rham representation is Hodge--Tate; by Tate's theorem \cite[\S3.3]{Tat67} ($\C_\ell^{H}$ is the fixed field and $\C_\ell(i)^H=0$ for $i\neq0$, $H$ open) the Hodge--Tate decomposition of the underlying $\Ql$-representation splits along the embeddings of $E$, giving the basis; the count of $j$ with $a_j=a$ is the dimension of the $\chi^{-a}$-eigenspace over $\C_\ell^H$, which does not change on shrinking $H$. (d) $\chi$ is unramified away from $\ell$ and crystalline above $\ell$ ($B_{\mathrm{cris}}$ contains $t$ with $\varphi(t)=\ell t$); at $v\nmid\ell$ an element of geometric degree $d$ acts by $\chi=q_v^{-d}$, and at $v\mid\ell$ the invariants of $V\otimes\chi^m$ are $t^{-m}D$, on which $w\varphi^{-a}$ acts by the extra factor $\ell^{ma}=q_v^{-dm}$.
\end{proof}

\begin{remark}\label{ch2:rem-kummer}
In the local--global compatibility statements of Chapters~\ref{ch:3} and~\ref{ch:9} the source uses a variant of the de Rham hypothesis on a global representation $\rho$: for every embedding of $\overline F$ into $\Qlb$, every $\Ql$-linear functional $\lambda$ and every vector $x$, the function $g\mapsto\lambda(\rho(g)x)$ on the local Galois group is an admissible element of $\BdR$ in a Kummer-theoretic sense. The source proves that de Rham representations satisfy it; we therefore state those results under the de Rham hypothesis.
\end{remark}
%%%% ---- end ch2/B5.tex ----

%%%% ---- begin ch2/B6.tex ----
\section{Detecting representations that are not de Rham}\label{ch2:sec-detect}

This section proves the local identity (Theorem~\ref{ch2:thm-local-identity}): a representation of $G=\Gal(\Qb_p/\Q_p)$ on $\Z_p^d$ which is not de Rham produces, at every sufficiently large precision $K$, explicit small Witt vectors satisfying congruences modulo $(p^K,[\pi])$ whose shape is governed by $(\chi(g)-1)^P$. Chapter~\ref{ch:5} turns this into the local half of the theorem that arithmetic representations are de Rham. The argument has three layers: an analytic identity over an interval of the extended Robba ring (Theorem~\ref{ch2:src-identity}), proved in Section~\ref{ch2:ssec-identity-proof} from Frobenius transport (Source Theorem~\ref{ch2:src-transport}) by Sen theory on cyclotomic levels, a high-order pole and elementary modifications; a truncation layer converting Robba-valued estimates into Witt-vector congruences (Lemmas~\ref{ch2:lem-gauss}--\ref{ch2:lem-tau}); and the assembly.

\subsection{The Gauss norm and the interval ring}

Keep the notation of Section~\ref{ch2:sec-periods}: $\mathcal R$ is the tilt with $|x|=p^{-\mathrm{val}(x)}$, $\mathrm{val}(\pi)=1$, and $A=A_{\inf}=W(\mathcal R)$ with Frobenius $\varphi$. Put $z_0=[\pi]$, $z_b=[\pi^{1/p^b}]$, $\xi_b=p-z_b$ and $u=pz_0$. Since $\mathcal R$ is perfect, every $a\in A$ is a $p$-adically convergent sum $a=\sum_{n\ge0}p^n[b_n(a)]$ with \emph{digits} $b_n(a)\in\mathcal R$ (the $n$-th Witt coordinate is $b_n^{p^n}$). An element of $A$ is \emph{small} if all its Witt coordinates are nonunits of $\mathcal R$. \emph{At precision $K$} all congruences in $A$ are modulo the ideal $(p^K,z_0)$.

Fix an irrational real number $r$ with $1/p<r<1$. The \emph{Gauss norm} $\|a\|_r=\sup_np^{-n}|b_n(a)|^r$ is a multiplicative norm on $A[1/p]$. Let $B$ be the completion of $A[1/p,1/z_0]$ for it, a complete nonarchimedean field with absolute value $|\cdot|_B$ extending $\|\cdot\|_r$, and let $B_I$ be the closure in $B\times B$, with the norm $\|(x,y)\|=\max(|x|_B,|y|_B)$, of the $\Q_p$-subalgebra generated by the pairs
\[
 \iota(c)=(c,\varphi(c))\quad(c\in A)\qquad\text{and}\qquad \iota(z_0)^{-1}.
\]
The two projections are denoted $\mathrm{res},\mathrm{frob}:B_I\to B$. In the source $B_I$ is the \emph{extended Robba interval ring}; one thinks of $\mathrm{res}$ and $\mathrm{frob}$ as restrictions to the two ends of an interval, related by Frobenius. The group $G$ acts isometrically on $A$, $B$ and $B_I$, compatibly with $\iota$, $\mathrm{res}$ and $\mathrm{frob}$. The series $t=\log\iota([\varepsilon])$ converges in $B_I$ and satisfies $g(t)=\chi(g)t$ and $\mathrm{frob}(t)=p\,\mathrm{res}(t)$.

\begin{definition}\label{ch2:def-chain}
A \emph{chain of length $M$ and bound $C$} is a sequence $(y_m)_{0\le m\le M}$ in $B_I$ with $\mathrm{frob}(y_m)=\mathrm{res}(y_{m+1})$ for $m<M$ and $\|y_m\|\le C$ for all $m$.
\end{definition}

A chain is a function on a long interval obtained by gluing $M+1$ copies of the basic interval end to end under Frobenius. The point of the truncation layer is that a chain which is long compared with the precision can be replaced, after multiplication by a suitable small Teichm\"uller element, by a single small Witt vector.

\subsection{The truncation layer}

\begin{lemma}\label{ch2:lem-gauss}
For every $a\in A$, $\|a\|_r\le1$. If $K\ge0$ and $\|a\|_r\le p^{-K}$, then $a\equiv0$ at precision~$K$.
\end{lemma}

\begin{proof}
The first claim holds as $|b_n|\le1$. If $\|a\|_r\le p^{-K}$ and $n<K$, then $|b_n|^r\le p^{n-K}\le p^{-1}$, hence $|b_n|\le|b_n|^r\le p^{-1}$, so $\mathrm{val}(b_n)\ge1$ and $b_n=\pi c_n$ with $c_n\in\mathcal R$. Thus $a=z_0\sum_{n<K}p^n[c_n]+p^K\sum_{n\ge K}p^{n-K}[b_n]\in(p^K,z_0)$.
\end{proof}

For $c\in A$ and integers $j,k\ge0$ put $f_j^k(c)=\varphi^j(c)/\varphi^j(u)^k\in B$. Since the digits of $\varphi^j(c)$ are $b_n(c)^{p^j}$,
\begin{equation}\label{ch2:eq-N}
 |f_j^k(c)|_B=\sup_n p^{k-n}\,\omega_n(c,k)^{p^j},\qquad \omega_n(c,k)=(p^k|b_n(c)|)^r .
\end{equation}
For a set $S$ of indices let $c_S=\sum_{n\in S}p^n[b_n(c)]$; then $c=c_S+c_{S'}$ for the complement $S'$, and~\eqref{ch2:eq-N} holds for $c_S$ with the supremum over $S$.

\begin{lemma}[Gluing]\label{ch2:lem-gluing}
For every $M\ge0$, every $\eta>0$ and every sequence $y_0,\dots,y_M$ in $B_I$ with $\mathrm{frob}(y_m)=\mathrm{res}(y_{m+1})$ for $m<M$, there are $c\in A$ and $k\ge0$ with $|\mathrm{res}(y_m)-f_m^k(c)|_B\le\eta$ and $|\mathrm{frob}(y_m)-f_{m+1}^k(c)|_B\le\eta$ for all $0\le m\le M$.
\end{lemma}

\begin{proof}
\emph{One level.} Elements of the algebra generated by $\iota(A)$ and $\iota(z_0)^{-1}$ have the form $\iota(a_0)\iota(u)^{-k}$, so for $y\in B_I$ there are $a_0$, $k$ with $\|y-\iota(a_0)\iota(u)^{-k}\|\le\eta$; choosing $a$ with $\varphi^m(a)=a_0[\pi]^{(p^m-1)k}$ gives $f_m^k(a)=a_0/u^k$ and $f_{m+1}^k(a)=\varphi(a_0)/\varphi(u)^k$. \emph{Induction on $M$.} Given $(a_0,k_0)$ for $y_0,\dots,y_M$ and $(a_1,k_1)$ for $y_{M+1}$ at level $M+1$, put $k=k_0+k_1$, $a=a_0u^{k_1}$, $a'=a_1u^{k_0}$ and $c=a'-a$; then $|f_{M+1}^k(c)|_B\le\eta$ because $\mathrm{res}(y_{M+1})=\mathrm{frob}(y_M)$. Let $S=\{n:\omega_n(c,k)\ge1\}$. By~\eqref{ch2:eq-N}, $|f_j^k(c_S)|_B\le\eta$ for $j\le M+1$ and $|f_j^k(c_{S'})|_B\le\eta$ for $j\ge M+1$: large digits shrink under fewer Frobenius twists, small digits under more. Then $a+c_S=a'-c_{S'}$ works for all $m\le M+1$.
\end{proof}

\begin{lemma}[Chain approximation]\label{ch2:lem-chain}
Let $a,b,K\ge0$ be integers and $\tau>0$ real with $K+1\le p^a$ and $K\le(p^b-1)\tau$. Let $(y_m)$ be a chain of length $a+b$ and bound $1$, and $s\in\mathcal R$ with $|s|\le p^{-\tau}$. Then there is a small $x\in A$ with $|[s]\,\mathrm{res}(y_a)-x|_B\le p^{-K}$.
\end{lemma}

\begin{proof}
Lemma~\ref{ch2:lem-gluing} with $\eta=p^{-K}$ gives $c,k$; the bounds at the two ends give $p^{k-n}\omega_n\le1$ and $p^{k-n}\omega_n^{p^{a+b+1}}\le1$ for all $n$. Let $S=\{n\ge k:p^{-\tau}(p^k|b_n|)^{p^a}<1\}$. For $n\notin S$, $p^{k-n}\omega_n^{p^a}\le p^{-K}$: if $n<k$ this follows from $\omega_n\le p^{-1}$ and $p^a-1\ge K$; otherwise from the top-level bound and $r(p^{b+1}-1)\ge p^b-1$ (here $r>1/p$ is used). For $n\in S$ the elements $d_n=s\,b_n^{p^a}/\pi^{kp^a}$ lie in the maximal ideal of $\mathcal R$, and $x=\sum_{n\in S}p^{n-k}[d_n]=[s]f_a^k(c_S)$ is small. The ultrametric inequality gives the claim.
\end{proof}

For $i\ge1$ put $\tau_i=[e^{1/p^{\lfloor 3i/2\rfloor}}-1]\in A$, where $e\in\mathcal R$ is given by the reductions of $1,\zeta_p,\zeta_{p^2},\dots$. Since $\mathrm{val}(e-1)=p/(p-1)$, $\tau_i$ has valuation about $p^{-3i/2}$.

\begin{lemma}[Truncation]\label{ch2:lem-trunc}
Let $i\ge1$, $K\ge0$ and $N\le N'$ be integers with $K+1\le2^{\lfloor i/2\rfloor}$, and let $(z_m)$ be a chain of length $3i$ and bound $p^N$. Then there is a small $x\in A$ with $|x-p^{N'}\tau_i\,\mathrm{res}(z_i)|_B\le p^{-K}$.
\end{lemma}

\begin{proof}
$(p^{N'}z_m)$ is a chain of length $3i$ and bound $1$. Apply Lemma~\ref{ch2:lem-chain} with $a=i$, $b=2i$, $s=e^{1/p^m}-1$, $m=\lfloor3i/2\rfloor$, $\tau=p^{-m}$: indeed $K+1\le p^{\lfloor i/2\rfloor}\le p^a$ and $(K+1)p^m\le p^{2i}$.
\end{proof}

\begin{lemma}\label{ch2:lem-tau}
If $x,y\in\mathcal R$ have the same component of index $2K$, then $\|[x]-[y]\|_r\le p^{-K}$. Consequently, for $0\le m\le K$ and $g\in G_{3K}=\{g:\chi(g)\equiv1\bmod p^{3K}\}$, $\|g([e^{1/p^m}-1])-[e^{1/p^m}-1]\|_r\le p^{-K}$.
\end{lemma}

\begin{proof}
The digits $b_n$ of $[x]-[y]$ have vanishing component of index $2K-n$, so $|b_n|\le p^{-p^{2K-n}}$; hence $p^{-n}|b_n|^r\le p^{-K}$ for $n\ge K$ trivially and for $n<K$ because $rp^{K+1}>p^K\ge K$. An element of $G_{3K}$ fixes $\zeta_{p^k}$ for $k\le3K$, hence the component of index $2K$ of $e^{1/p^m}$, which is the component of index $2K+m\le3K$ of~$e$.
\end{proof}

\subsection{Frobenius transport and the interval identity}

For a continuous multiplicative map $\rho:G\to M_d(\Z_p)$ and a $d\times d$ matrix $Y$ over $B_I$ put $g\star Y=g(Y)\rho(g^{-1})$. Let $K_n$ be the closed $\Q_p$-subalgebra of $B$ generated by $[\varepsilon^{1/p^n}]$ and $([\varepsilon^{1/p^n}]-1)^{-1}$, and $\Lambda_n=\mathrm{res}^{-1}(K_{n+1})\cap\mathrm{frob}^{-1}(K_n)$. These \emph{cyclotomic levels} are Laurent-series fields in $[\varepsilon^{1/p^n}]-1$ whose norm is a Gauss norm, because $r$ is irrational.

\begin{sourcethm}[Frobenius transport]\label{ch2:src-transport}
Let $\rho:G\to M_d(\Z_p)$ be continuous and multiplicative. There exist integers $n,b\ge0$ and matrices $c_{m,k},Q_m\in M_d(B_I)$ $(m,k\ge0)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $Q_mc_{m,0}=1$;
\item $\mathrm{frob}(c_{m+1,k})=\mathrm{res}(c_{m,k})$ and $\mathrm{frob}(Q_{m+1})=\mathrm{res}(Q_m)$;
\item $\|Q_m\|\le p^b$ and $\|c_{m,k}\|\le p^{b+(b+m)k}$;
\item for all $m$ and all $g$ with $|\chi(g)-1|_p\le p^{-(b+m+1)}$, $\sum_k(\chi(g)-1)^kc_{m,k}$ converges to $g\star c_{m,0}$;
\item for every $g\in G$ all entries of $(g\star c_{0,0})Q_0$ lie in $\Lambda_{n+1}$;
\item for every $m$ there are $e_0,e_1,\dots\in M_d(B_I)$ with $c_{0,k}=\sum_{i+j=k}t^ie_ic_{m,j}$ for all $k$.
\end{enumerate}
\end{sourcethm}
\leanref{DeRhamLocal.nonempty\_transport}

The matrix norm is the maximum of the norms of the entries; $\rho$ is only assumed multiplicative (invertibility of $\rho(g)$ follows from $\rho(g)\rho(g^{-1})=1$); and $G$ is the Galois group of $\Qb_p$, not of $\C_p$.

\begin{sourcesketch}
The source proves Frobenius transport in three stages; all three are integral, interval-ring versions of classical Tate--Sen and Sen theory, with the cyclotomic levels $K_n$ and $\Lambda_n$ in place of the cyclotomic fields. Write $H=\ker\chi$ and $R$ for the closure in $B_I$ of $\iota(A)[\iota(z_0)^{-1}]$.
(1) \emph{An integral $H$-invariant basis.} The reduction $\bar\rho$ of $\rho$ modulo $p$ has an $H$-invariant basis over the tilt with determinant of absolute value arbitrarily close to $1$, by Hilbert~90 for a finite quotient $H/J$ acting faithfully on $J$-invariants (Dedekind--Artin independence of characters) and extraction of $p$-power roots in the perfect ring $\mathcal R$. The faithful level $J$ comes from the density in the tilt of the elements integral over the cyclotomic tilt, which is proved by approximating algebraic integers by roots of reductions of monic polynomials. The Teichm\"uller lift of this basis is $H$-invariant up to an error $p^{-1}$, and Tate--Sen averaging with a trace-one element corrects the error geometrically inside $R$. This gives $Y_0\in\GL_d(R)$ with $h\star Y_0=Y_0$ for $h\in H$.
(2) \emph{Descent to a cyclotomic level and the Frobenius tower.} The $H$-invariants of $R$ are identified, through $\mathrm{frob}$, with the closure of $\Z_p[u_n,u_n^{-1}]$ over all $n$; this uses an elementary approximation of $H$-fixed elements of $\C_p$ by elements of the cyclotomic extension. Twisting $Y_0$ by the cocycle $g\mapsto(g\star Y_0)Y_0^{-1}$, which depends only on $\chi(g)$, gives a basis $Y$ whose Galois cocycle has entries in some $\Lambda_n$ and whose Frobenius change of basis lies in the next level. Applying inverse Frobenius repeatedly gives matrices $Y_m,Q_m$ with $\mathrm{frob}(Y_{m+1})=\mathrm{res}(Y_m)$, uniformly bounded, with cocycles in $\Lambda_{n+m+1}$ and close to $1$ at a fixed $\gamma$.
(3) \emph{Expansion and transport.} At each level $m$, Lemma~\ref{ch2:lem-sen} applied to $a\mapsto g(a)(g\star Y_m)Q_m$ on $M_d(\Lambda_{n+m+2})$ expands $g\star Y_m$ as a power series in $\chi(g)-1$. The coefficients are the $c_{m,k}$, and uniqueness of coefficients transports the Frobenius compatibility of the tower to them, which gives (2)--(4). The change of basis between levels $0$ and $m$ has entries in a cyclotomic level, so by Lemma~\ref{ch2:lem-taylor} it contributes only powers of $t$, which is~(6); (5) is the cocycle condition at $m=0$.
\end{sourcesketch}

\subsection{Proof of the interval identity}\label{ch2:ssec-identity-proof}

The interval identity is proved from Frobenius transport in three steps. First, Fontaine's map $\theta$ and Sen's operator are carried over to the interval ring and its cyclotomic levels. Second, if $\rho$ is not de Rham, Sen's operator on the transported basis cannot act semisimply with integer eigenvalues in the filtered sense, and a dichotomy of linear algebra turns this failure into a \emph{high-order pole}: a combination of the transported basis whose Taylor coefficients in $t$ vanish to high order up to a last coefficient that does not (Proposition~\ref{ch2:prop-pole}). Third, the pole is interpolated on all legs of a chain (Lemma~\ref{ch2:lem-interp}) and its numerator is replaced by a Witt vector with one controlled entry (Lemma~\ref{ch2:lem-modif}). In this subsection $\rho:G\to M_d(\Z_p)$ is continuous and multiplicative with values in $\GL_d(\Z_p)$, $d\ge1$, so that $g\star(h\star Y)=(gh)\star Y$. Matrix norms are maxima of entry norms. For $m\ge0$ put $\lambda_m=\iota\circ\varphi^m:A\to B_I$, and write $\xi_0=p-z_0$.

\begin{lemma}\label{ch2:lem-theta-interval}
The map $\theta:A\to\cO_{\C_p}$ of Section~\ref{ch2:sec-periods} extends uniquely to a continuous $\Q_p$-algebra homomorphism $\theta:B_I\to\C_p$ with $\theta\circ\iota=\theta$. It is surjective and $G$-equivariant, and its kernel is $tB_I=\iota(\xi_0)B_I$. Both $\mathrm{res}(t)$ and $\mathrm{frob}(t)$ are nonzero.
\end{lemma}

\begin{proof}
Since $\theta([\pi])=p$, $\theta$ extends to $A[1/p,1/z_0]$. For an element with denominator $p^az_0^b$ and numerator with digits $x_n$, the negative logarithms of the two endpoint norms are $\min_n\bigl(n-a+s(\mathrm{val}(x_n)-b)\bigr)$ at $s=r$ and $s=pr$, and the valuation of the image is at least the same minimum at $s=1$, hence at least the smaller of the two, because each term is affine in $s$ and $r<1<pr$. So the extension is contractive and extends to the closure $B_I$. On the localisation the kernel is generated by $\xi_0$ (clear denominators and use $\ker\theta=\xi_0A$). An element of the completed kernel is a limit of elements of the localisation whose images are small; correcting each by an integral lift of its image divided by a power of $p$ gives approximants in $\iota(\xi_0)B_I$, and this ideal is closed because multiplication by $\iota(\xi_0)$ is bounded below by its smaller endpoint norm $p^{-1}$. So $\ker\theta=\iota(\xi_0)B_I$. Both endpoint norms of $\iota([\varepsilon])-1$ are $<1$, so $t$ converges, $\theta(t)=0$ and $\mathrm{frob}(t)=p\,\mathrm{res}(t)$. The first endpoint of $t$ is nonzero: repeated $p$-th powers bring $[\varepsilon]$ arbitrarily close to $1$ without reaching it, and close to $1$ the first term of the logarithm dominates; hence also $\mathrm{frob}(t)\ne0$. Finally write $t=\iota(\xi_0)u$. The two endpoint valuations of $u$ differ by $r$. Approximate $u$ by an element $f$ of the localisation. Since digit valuations are rational and $r$ is irrational, a single monomial $p^{n-a}[x_n]/z_0^b$ dominates $f$ at both ends. It is a unit, and $u$ divided by it is within distance $<1$ of $1$ at both ends, so $u$ is a unit and $tB_I=\iota(\xi_0)B_I$. Equivariance holds on $\iota(A)$ because $(gx)^\sharp=g(x^\sharp)$, and extends by continuity.
\end{proof}

For $n\ge0$ put $y_n=[\varepsilon^{1/p^n}]\in B$ and $u_n=y_n-1$, so that $K_n$ is the closed subalgebra generated by $y_n$ and $u_n^{-1}$.

\begin{lemma}[Cyclotomic levels]\label{ch2:lem-levels}
Let $n\ge1$ and $s_n=rp^{1-n}/(p-1)$.
\begin{enumerate}[label=(\alph*)]
\item $\|u_n\|=p^{-s_n}$ with $s_n$ irrational; a Laurent polynomial $\sum_ic_iu_n^i$ has norm $\max_i|c_i|_pp^{-s_ni}$; $K_n$ is the closure of the Laurent polynomials in $u_n$, and it is a field.
\item $K_n$ is $G$-stable and fixed pointwise by every $h$ with $\chi(h)=1$. Moreover $K_{n-1}\subset K_n$ and $\Lambda_{n-1}\subset\Lambda_n$, and $\Lambda_n$ is a closed $G$-stable $\Q_p$-subalgebra of $B_I$ fixed pointwise by every $h$ with $\chi(h)=1$.
\item If $n\ge2$ and $|\chi(\gamma)-1|_p\le p^{-1}$, then $\|\gamma f-f\|\le p^{-p^{-n}}\|f\|$ for $f\in K_n$, and $\|\gamma z-z\|\le p^{-p^{-(n+1)}}\|z\|$ for $z\in\Lambda_n$.
\item $t\in\Lambda_m$ for every $m\ge0$; more precisely $\mathrm{res}(t)=p^m\log y_m\in K_m$.
\item If $z\in B_I$ and $\mathrm{res}(z)\in K_{n+1}$, then $\theta(z)\in\Q_p(\zeta_{p^{n+1}})$. In particular $\theta(\Lambda_n)\subset\Q_p(\zeta_{p^{n+1}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $x\in\mathcal R$ with $|x-1|<1$, the zeroth digit of $[x]-1$ is $x-1$ and the others have absolute value $\le1$, so $\|[x]-1\|\le\max(|x-1|^r,p^{-1})$, with equality $\|[x]-1\|=|x-1|^r$ when $|x-1|^r>p^{-1}$. Since $\mathrm{val}(\varepsilon-1)=p/(p-1)$, $\mathrm{val}(\varepsilon^{1/p^n}-1)=p^{1-n}/(p-1)$ and (a) follows: $s_n<1$, and distinct terms $c_iu_n^i$ have distinct norms by irrationality. A Laurent polynomial has a unique dominant term $c_au_n^a$, so it equals $c_au_n^a(1+h)$ with $\|h\|<1$ and is invertible in $K_n$; hence $K_n$ is the closure of the field $\Q_p(u_n)$, a field. For (b), $g(y_n)=y_n^{\chi(g)}=\sum_s\binom{\chi(g)}{s}u_n^s\in K_n$, and $g(y_n)-1$ is invertible in the field $K_n$; if $\chi(h)=1$ then $h$ fixes $y_n$, hence $K_n$. From $y_{n-1}=(1+u_n)^p$ one gets $u_{n-1}=u_n^p(1+pv)$ with $v$ a polynomial in $u_n^{-1}$ and $\|pv\|<1$, so $u_{n-1}^{-1}\in K_n$ and $K_{n-1}\subset K_n$; this gives $\Lambda_{n-1}\subset\Lambda_n$, and the properties of $\Lambda_n$ follow because $\mathrm{res}$ and $\mathrm{frob}$ are continuous and commute with $G$. For (c), write $\chi(\gamma)=1+px'$. Then $\gamma(u_n)/u_n-1=y_n([z]-1)/u_n$ with $z=(\varepsilon^{1/p^{n-1}})^{x'}$ and $\mathrm{val}(z-1)\ge p^{2-n}/(p-1)$, so this quotient has norm $\le\max(p^{-rp^{1-n}},p^{-(1-s_n)})\le p^{-p^{-n}}$, using $r>1/p$ and $s_n\le1/2$ for $n\ge2$. Hence $\|\gamma(u_n^i)-u_n^i\|\le p^{-p^{-n}}\|u_n^i\|$ for all $i\in\Z$; this passes to Laurent polynomials by (a) and to $K_n$ by continuity. The bound on $\Lambda_n$ follows from the bounds on $K_{n+1}$ and on $K_n\subset K_{n+1}$. For (d), $\mathrm{res}(t)=\log y_0=\log(y_m^{p^m})=p^m\log y_m$, a limit of polynomials in $u_m$, and $\mathrm{frob}(t)=p\,\mathrm{res}(t)$.

For (e) put $J=n+1$ and $U=\iota(y_J)-1$. Its endpoints $u_J$ and $u_n$ have norms $p^{-s_J}$ and $p^{-ps_J}$ with $ps_J<1$, and $U$ is a unit of $B_I$, since $U=\iota([\varepsilon^{1/p^J}-1])+p\iota(a)$ with $a\in A$, and the first term is a unit whose two norms agree with those of $U$. Two estimates hold for every $x\in B_I$. First, if $\|\mathrm{res}(x)\|=p^{-m-r\mu}$ with $m\in\Z$, $\mu\in\Q$, then $\|\mathrm{frob}(x)\|\ge p^{-m-pr\mu}$: on the localisation the minimum defining the first norm is attained at a single term, because digit valuations are rational and $r$ is irrational, and that term bounds the second minimum. Second, with $\alpha=(pr-1)/(pr-r)\in(0,1)$, $|\theta(x)|_p\le\|\mathrm{res}(x)\|^\alpha\|\mathrm{frob}(x)\|^{1-\alpha}$, because each affine term at $s=1$ is at least the corresponding convex combination of its values at $s=r$ and $s=pr$. Now let $\mathrm{res}(z)\in K_J$. By (a), $\mathrm{res}(z)=\sum_{i\in\Z}c_iu_J^i$ with $|c_i|_pp^{-s_Ji}\to0$ in both directions, and the nonzero terms have distinct norms. Subtract $c_iU^i$ from $z$ in order of decreasing norm. At each step the first norm of the remainder is that of the term removed, so by the first estimate the second norm never increases, while the first norm tends to $0$. By the second estimate the $\theta$-images of the remainders tend to $0$. Since $\theta(U)=\zeta_{p^J}-1$, every subtracted term has $\theta$-image in the closed subfield $\Q_p(\zeta_{p^J})$, and so has $\theta(z)$.
\end{proof}

For a bounded $\Q_p$-linear operator $D$ on a $\Q_p$-Banach space and an integer $i\ge0$ put $\binom Di=D(D-1)\cdots(D-i+1)/i!$. We use repeatedly the following \emph{uniqueness of coefficients}: if $V$ is an ultrametric normed $\Q_p$-space, $d_i\in V$ with $\|d_i\|\le\alpha\beta^i$, and $\sum_i(\chi(g)-1)^id_i=0$ for all $g$ with $|\chi(g)-1|_p\le\delta$, then all $d_i$ vanish. Indeed $\chi$ is onto $\Z_p^\times$, so $x=p^M$ occurs for every large $M$, and if $d_a$ is the first nonzero coefficient then $\|d_a\|\le p^{-M}\alpha\beta^{a+1}$ for all large~$M$.

\begin{lemma}[Sen operator]\label{ch2:lem-sen}
Let $W$ be an ultrametric $\Q_p$-Banach space and $\mathrm{act}:G\to\mathrm{End}_{\Q_p}(W)$ a homomorphism with $\mathrm{act}(h)=1$ whenever $\chi(h)=1$ and with continuous orbit maps. Let $k\ge2$, $m\ge0$ be integers and $\gamma\in G$ with $|\chi(\gamma)-1|_p=p^{-k}$ and $\|\mathrm{act}(\gamma)v-v\|\le p^{-p^{-m}}\|v\|$ for all $v$. Then there is a bounded operator $D$ on $W$ with $\|\binom Div\|\le p^{(k+m)i}\|v\|$ for all $i\ge0$, $v\in W$, and $\mathrm{act}(g)v=\sum_{i\ge0}(\chi(g)-1)^i\binom Div$ whenever $|\chi(g)-1|_p\le p^{-(k+m+1)}$.
\end{lemma}

\begin{proof}
Put $T_s=\mathrm{act}(\gamma^{p^s})-1$. From $1+T_s=(1+T_{s-1})^p$ one gets $\|T_s\|\le\max(p^{-1}\|T_{s-1}\|,\|T_{s-1}\|^p)$, hence $\|T_s\|\le p^{-p^{s-m}}$ for $s\le m$ and $\|T_{m+1}\|\le p^{-2}$. Put $\gamma'=\gamma^{p^{m+1}}$, $T=T_{m+1}$ and $L=\log(1+T)$, which converges with $\|L\|\le p^{-2}$. In the closed commutative algebra generated by $T$ the exponential and logarithm series may be composed and regrouped, because every monomial of total degree $N$ has norm at most $p^{-N}$; hence $\exp(cL)=\mathrm{act}(\gamma'^c)$ for integers $c\ge0$, and $\|\exp(zL)-\exp(z'L)\|\le|z-z'|_p$ for $z,z'\in\Z_p$. Also $\chi(\gamma')=1+y'$ with $|y'|_p=p^{-K}$, $K=k+m+1$, so $\lambda=\log\chi(\gamma')$ has $|\lambda|_p=p^{-K}$, and $\log$ maps $1+p^K\Z_p$ onto $\lambda\Z_p$. Put $D=\lambda^{-1}L$, so $\|D\|\le p^{k+m-1}$. If $|\chi(g)-1|_p\le p^{-K}$, write $\log\chi(g)=c\lambda$ with $c\in\Z_p$ and choose integers $c_i\ge0$ tending to $c$. By compactness some subsequence of $\gamma'^{c_i}$ converges to an element $h$ with $\chi(h)=\chi(g)$, so $\mathrm{act}(g)=\mathrm{act}(h)$, and by continuity $\mathrm{act}(g)v=\exp(cL)v=\exp(\log(1+x)D)v$ with $x=\chi(g)-1$. Expanding and regrouping (monomials of $x$-degree $N$ have norm $\le p^{-N}$), the coefficient of $x^i$ is a polynomial in $D$ which at every integer $n\ge0$ equals $\binom ni$, because $\exp(n\log(1+X))=(1+X)^n$; so it is $\binom Di$. The bound on $\binom Di$ follows from $\|D-j\|\le p^{k+m-1}$ and $|1/i!|_p\le p^i$.
\end{proof}

\begin{proposition}[Sen operator on a level]\label{ch2:prop-sen-level}
Let $j,k\ge2$, $\gamma\in G$ with $|\chi(\gamma)-1|_p=p^{-k}$, and $Y,Q\in M_d(B_I)$ with $QY=1$, $h\star Y=Y$ whenever $\chi(h)=1$, all entries of $(g\star Y)Q$ in $\Lambda_j$ for every $g$, and $\|(\gamma\star Y)Q-1\|\le p^{-p^{-(j+1)}}$. Let $W=M_d(\Lambda_j)$, let $G$ act by $\mathrm{act}(g)a=g(a)\,(g\star Y)Q$, and put $F_m=\{a\in W:\text{all entries of $a$ lie in }t^mB_I\}$. Then there is a bounded operator $D$ on $W$ such that:
\begin{enumerate}[label=(\roman*)]
\item $\|\binom Dia\|\le p^{(k+j+1)i}\|a\|$ and $\mathrm{act}(g)a=\sum_i(\chi(g)-1)^i\binom Dia$ whenever $|\chi(g)-1|_p\le p^{-(k+j+2)}$;
\item $F_m=t^mW$, $D(t^ma)=t^m(Da+ma)$, and $D(F_m)\subset F_m$, for all $m\ge0$;
\item there is a nonzero $b\in\Q_p[X]$ with $b(D-m)(F_m)\subset F_{m+1}$ for every $m\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
The map $\mathrm{act}$ is a homomorphism, since $g(g'\star Y)\rho(g)^{-1}=(gg')\star Y$ and $g(Q)g(Y)=1$; it is trivial on $\ker\chi$, and $\mathrm{act}(\gamma)a-a=\gamma(a)((\gamma\star Y)Q-1)+(\gamma(a)-a)$ has norm $\le p^{-p^{-(j+1)}}\|a\|$ by Lemma~\ref{ch2:lem-levels}(c). Lemma~\ref{ch2:lem-sen} with $m=j+1$ gives~(i). For~(ii): if $a=t^me$ entrywise with $e\in B_I$, then $\mathrm{res}(e)=\mathrm{res}(a)/\mathrm{res}(t)^m\in K_{j+1}$ and $\mathrm{frob}(e)\in K_j$, since these are fields containing the nonzero endpoints of $t$ (Lemmas~\ref{ch2:lem-theta-interval} and~\ref{ch2:lem-levels}(d)); so $F_m=t^mW$. As $g(t)=\chi(g)t$, comparing $\mathrm{act}(g)(ta)=(1+x)t\,\mathrm{act}(g)a$ coefficientwise by uniqueness of coefficients gives $\binom Di(ta)=t(\binom Dia+\binom D{i-1}a)$, so $D(ta)=t(Da+a)$, and induction gives~(ii). For~(iii), the map $a\mapsto\theta(a)$ has kernel $F_1$ by Lemma~\ref{ch2:lem-theta-interval} and image in $M_d(\Q_p(\zeta_{p^{j+1}}))$ by Lemma~\ref{ch2:lem-levels}(e), so $W/F_1$ is finite-dimensional over $\Q_p$. Let $b$ be the characteristic polynomial of the operator induced by $D$ on it. Then $b(D)W\subset F_1$, and for $a=t^ma'$, (ii) gives $b(D-m)a=t^mb(D)a'\in t^mF_1=F_{m+1}$.
\end{proof}

A sequence $(c_i)_{i\ge0}$ in $M_d(B_I)$ is an \emph{expansion} of $Y\in M_d(B_I)$ if $\|c_i\|\le\alpha\beta^i$ for some $\alpha,\beta>0$ and $\sum_i(\chi(g)-1)^ic_i$ converges to $g\star Y$ whenever $|\chi(g)-1|_p\le\delta$, for some $\delta>0$.

\begin{lemma}[Change of basis over a level]\label{ch2:lem-taylor}
Let $j\ge1$, $Z\in M_d(\Lambda_j)$ and $Y\in M_d(B_I)$. If $(c_i)$ is an expansion of $Y$ and $(c'_i)$ an expansion of $ZY$, then there are $e_a\in M_d(B_I)$ with $c'_l=\sum_{a+b=l}t^ae_ac_b$ for all $l\ge0$.
\end{lemma}

\begin{proof}
Put $J=j+1$ and apply Lemma~\ref{ch2:lem-sen} to the action of $G$ on $\Lambda_J$, with $\chi(\gamma)=1+p^2$; Lemma~\ref{ch2:lem-levels}(b),(c) supply the hypotheses. This gives $D$ with $gw=\sum_i(\chi(g)-1)^i\binom Dw$ for $|\chi(g)-1|_p\le p^{-(J+4)}$. As in Proposition~\ref{ch2:prop-sen-level}, $D(t^kw)=t^k(Dw+kw)$. Moreover $Dw$ is divisible by $t$ in $\Lambda_J$: by Lemma~\ref{ch2:lem-levels}(e), $\theta(w)$ lies in $\Q_p(\zeta_{p^{J+1}})$ and is fixed by $g$ with $\chi(g)\equiv1\bmod p^{J+1}$, so $\sum_{i\ge1}x^i\theta(\binom Diw)=0$ and uniqueness of coefficients gives $\theta(Dw)=0$; then $Dw=te$ with $e\in\Lambda_J$, as in the proof of Proposition~\ref{ch2:prop-sen-level}(ii). By induction $\binom Dkw=t^ke_k(w)$ with $e_k(w)\in\Lambda_J$, since $\binom D{k+1}w=(D-k)(t^ke_k)/(k+1)=t^kD(e_k)/(k+1)$. Let $E_a$ be the matrix with entries $e_a(Z_{uv})$. Then $g(Z)=\sum_ax^at^aE_a$, and $g\star(ZY)=g(Z)\,g\star Y$. Multiplying the two convergent series and comparing with $\sum_lx^lc'_l$ by uniqueness of coefficients gives the claim with $e_a=E_a$.
\end{proof}

The next lemma is pure linear algebra. Write $B_i(X)=X(X-1)\cdots(X-i+1)/i!$.

\begin{lemma}[Filtered Pad\'e dichotomy]\label{ch2:lem-pade}
Let $V$ be a vector space over a field $k$ of characteristic zero, $N$ an endomorphism of $V$ preserving a decreasing sequence of subspaces $F_0=V\supset F_1\supset\cdots$, and suppose that some nonzero $b\in k[X]$ satisfies $b(N-j)F_j\subset F_{j+1}$ for all $j\ge0$. Then one of the following holds.
\begin{enumerate}[label=(\arabic*)]
\item There are integers $a,w\ge0$ with $B_{w+m}(N+a)V\subset F_m$ for all $m\ge0$.
\item There is an integer $o\ge0$ such that for every $\Delta\ge0$ there are integers $W,P$ with $P>W+o+\Delta$ and vectors $z_0,\dots,z_W\in V$ such that $s_l=\sum_{x+y=l}B_x(N)z_y$ lies in $F_P$ for $W<l<P$, while $s_P\notin F_{o+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $H_m=\prod_{0\le j<m}b(X-j)$, so $H_m(N)V\subset F_m$, and the minimal polynomial $m_m$ of $N$ on $V/F_m$ divides $H_m$. If every $m_m$ is a product of distinct factors $X-c$ with $c\in\Z$, let $a$ bound the absolute values of the integer roots of $b$ and put $w=2a+1$. Every root $c$ of $m_m$ satisfies $-a\le c\le a+m-1$, so $m_m$ divides $B_{w+m}(X+a)$, and~(1) holds. Otherwise fix $m$ and a monic irreducible factor $f$ of $m_m$ which either is not of the form $X-c$, $c\in\Z$, or is of that form and occurs at least twice; put $e=1$, respectively $e=2$. Only finitely many $j$ have $f\mid b(X-j)$. Choose $L\ge\max(m,1)$ beyond them and put $o=L-1$. Some $u\in V/F_L$ has annihilator exactly $(f^e)$. In $\mathcal A=k[X]/(f^e)$, with $x$ the class of $X$, the series $R(T)=\sum_iB_i(x)T^i$ is not rational: no nonzero $q\in k[T]$ makes $qR$ a polynomial. Otherwise $(1+T)R'=xR$ in $\mathcal A\otimes k(T)$, and expanding in powers of $U=1+T$ gives $(x-n)r_n=0$ for all $n\in\Z$. Since $x-n$ is a unit unless $f=X-n$, this forces $R=0$, or $f=X-n$ and $f(x)R=0$, contradicting $R(0)=1$ (in the second case $e=2$, so $f(x)\ne0$). Let $M=o+\Delta$ and $W=M\dim_k\mathcal A$. Requiring the coefficients of $qR$ in degrees $W+1,\dots,W+M$ to vanish imposes at most $W$ linear conditions on the $W+1$ coefficients of a $q$ of degree $\le W$. Take a nonzero solution and let $P>W$ be the first degree above $W$ in which $qR$ has a nonzero coefficient; then $P>W+M$. With $J=\prod_{L\le j<P}b(X-j)$, which is prime to $f$ and satisfies $J(N)F_L\subset F_P$, choose $C$ divisible by $J$ with $C\equiv1\bmod f^e$, and put $z_y=q_yC(N)\tilde u$ for a lift $\tilde u$ of $u$. Then $s_l=C(N)c_l(N)\tilde u$ with $c_l=\sum_{y\le l}q_yB_{l-y}$. For $W<l<P$, $f^e$ divides $c_l$, so $c_l(N)\tilde u\in F_L$ and $s_l\in F_P$; and $c_P\not\equiv0\bmod f^e$ gives $s_P\notin F_L=F_{o+1}$.
\end{proof}

Write $C_m(X)=\sum_kc_{m,k}X^k$ for the series of Source Theorem~\ref{ch2:src-transport}.

\begin{proposition}[High-order pole]\label{ch2:prop-pole}
Suppose that $\rho$ is not de Rham, and fix data $n,b,c_{m,k},Q_m$ as in Source Theorem~\ref{ch2:src-transport}. For every integer $\Delta_0\ge0$ there are integers $P\ge D\ge\Delta_0$, a row series $U(X)$ over $B_I$ and a row $\omega\in B_I^d$ with $\theta(\omega_k)\ne0$ for some $k$, such that the coefficients $S_l$ of $S(X)=U(tX)C_0(X)$ satisfy $S_l\in t^lB_I^d$ for $l<P$ and $S_P=t^{P-D}\omega$.
\end{proposition}

\begin{proof}
Put $Y=c_{0,0}$ and $Q=Q_0$. Evaluating~(4) of Source Theorem~\ref{ch2:src-transport} at $g$ with $\chi(g)=1$ gives $h\star Y=Y$ for $h\in\ker\chi$. Let $j=\max(n+1,2)$; by~(5) and Lemma~\ref{ch2:lem-levels}(b) the entries of $(g\star Y)Q$ lie in $\Lambda_j$. Choose $\gamma$ with $|\chi(\gamma)-1|_p=p^{-k}$ for $k\ge2$ large; by continuity of the expansion~(4) at $x=0$, $\|(\gamma\star Y)Q-1\|\le p^{-p^{-(j+1)}}$. Proposition~\ref{ch2:prop-sen-level} gives $D$ and $b$ on $W=M_d(\Lambda_j)$, and each $F_m$ is closed because multiplication by $t^m$ is bounded below. Apply Lemma~\ref{ch2:lem-pade} over $\Q_p$ to $N=D$.

\emph{The period ring.} By Lemma~\ref{ch2:lem-theta-interval}, $\theta$ identifies $A[1/p]/\xi_0$ with $B_I/t$, and since $\xi_0$ and $\iota(\xi_0)$ are regular, induction on the successive quotients gives $A[1/p]/\xi_0^m\simeq B_I/t^m$ for every $m\ge1$, $G$-equivariantly. Hence the $t$-adic completion of $B_I$ is $\BdR^+$, a discrete valuation ring with uniformiser $t$ and residue field $\C_p$.

\emph{Alternative~(1) is impossible.} Suppose $B_{w+m}(D+a)W\subset F_m$ for all $m$. On $W/F_m$ the operator $D+a$ satisfies $\prod_{0\le i<w+m}(D+a-i)=0$, so $W/F_m$ is the direct sum of its eigenspaces for the integers $0\le i<w+m$, with projections given by Lagrange polynomials, compatible in $m$. Let $Z_i\in M_d(\BdR^+)$ be the limit of the projections of the identity matrix to the eigenvalue $i$. On that eigenspace $\mathrm{act}(g)$ is $\chi(g)^{i-a}$, by the binomial series of Proposition~\ref{ch2:prop-sen-level}(i), for $|\chi(g)-1|_p$ small. Hence $g\star(Z_iY)=\chi(g)^{i-a}Z_iY$, and the rows of $t^{a-i}Z_iY$ are fixed by the star action of an open subgroup $H'$ of $G$. Since $\sum_{0\le i\le w}Z_iY\equiv Y\bmod t$ is invertible, these rows span $(\BdR)^d$. To descend to $G$, lift $\zeta_{p^{m_0}}$ to a $p^{m_0}$-th root of unity $\lambda\in\BdR^+$, where $H'=\{g:\chi(g)\equiv1\bmod p^{m_0}\}$; its stabiliser is $H'$. For an $H'$-fixed row $v$, the sums $\sum_{g\in G/H'}g(\lambda)^lg\star v$, $0\le l<[G:H']$, are $G$-fixed and, by a Vandermonde argument, span $v$. Choosing $d$ independent $G$-fixed rows gives an invertible $M$ with $g(M)=M\rho(g)$, so $\rho$ is de Rham, contrary to the hypothesis.

\emph{Alternative~(2).} Take $o$ from the lemma, and $W_0,P',z_y,s_l$ for $\Delta=\Delta_0$. For each $y$ the sequence $(\binom Diz_y)Y$ is an expansion of $z_yY$, since $\mathrm{act}(g)(z_y)Y=g\star(z_yY)$. By Lemma~\ref{ch2:lem-taylor}, applied with $Z=z_y$ and the expansion $(c_{0,k})$ of $Y$, it equals $E'_y(tX)C_0(X)$ for a matrix series $E'_y$. Therefore
\[
 \Bigl(\sum_{y=0}^{W_0}t^{W_0-y}(tX)^yE'_y(tX)\Bigr)C_0(X)=\sum_lt^{W_0}s_lY\,X^l .
\]
The coefficient of $X^l$ is divisible by $t^l$ for $l\le W_0$ directly, and for $W_0<l<P'$ because $s_l\in F_{P'}$. Let $h\le o$ be largest with $s_{P'}\in F_h$, and write $s_{P'}Y=t^h\Omega$; some entry of $\Omega$ is not in $\ker\theta$, since otherwise $s_{P'}=t^h\Omega Q\in F_{h+1}$. Put $P=P'$ and $D=P'-W_0-h$, so that $D\ge\Delta_0$ and the coefficient of $X^P$ is $t^{W_0+h}\Omega=t^{P-D}\Omega$. Taking a row of $\Omega$ with an entry outside $\ker\theta$ as $\omega$, and the corresponding row of $\sum_yt^{W_0-y}X^yE'_y(X)$ as $U$, proves the proposition.
\end{proof}

An array $(Z_{i,m})_{i\ge1,\,0\le m\le3i}$ in $B_I$ is \emph{bounded} if there is an integer $L\ge0$ such that for every $i$ the sequence $(Z_{i,m})_m$ is a chain of length $3i$ and bound $p^{Li}$. This applies entrywise to matrices, rows and series.

\begin{lemma}[Interpolation and division along chains]\label{ch2:lem-interp}
\begin{enumerate}[label=(\alph*)]
\item For every integer $P\ge0$, every $s\in B_I$ and every array $(a_{i,m})$ in $A$ there is a bounded array $Z$ with $Z_{i,m}\equiv\iota(a_{i,m})s\bmod t^P$ for all $i,m$.
\item For every bounded array $H$ whose entries are divisible by $t^l$, for a fixed $l\ge0$, there is a bounded array $V$ with $H_{i,i}=t^lV_{i,i}$ for all $i\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $P=0$ take $Z=0$. Since $\theta_m=\theta\circ\lambda_m$ maps $A$ onto $\cO_{\C_p}$ and $\lambda_m(\xi_m)=\iota(\xi_0)$, one finds $k\ge0$ and $b\in A$ with $p^ks\equiv\iota(b)\bmod t^P$, raising the order one step at a time by Lemma~\ref{ch2:lem-theta-interval}. Fix $i$ and put $M=3i$. For $m\ne j$ in $[0,M]$, $\theta_m(\xi_j)$ has valuation $\min(1,p^{m-j})$; choose $c\in A$ with $\theta_m(c)=p/\theta_m(\xi_j)$ and put $D_{mj}=(p^P-(p-c\xi_j)^P)^P$. Then $\lambda_m(D_{mj})\equiv p^{P^2}$ and $\lambda_j(D_{mj})\equiv0$ modulo $t^P$. The element $y_i=\sum_{m=0}^M\bigl(\prod_{j\ne m}D_{mj}\bigr)\varphi^{-m}(a_{i,m}b)$ satisfies $\lambda_m(y_i)\equiv p^{MP^2}\iota(a_{i,m}b)$ modulo $t^P$ for every $m$. Put $Z_{i,m}=p^{-MP^2-k}\lambda_m(y_i)$. These rows are chains, because $\mathrm{frob}\circ\lambda_m=\mathrm{res}\circ\lambda_{m+1}$, and integral Witt vectors have norm $\le1$; so $Z$ is bounded with $L=3P^2+k$.
(b) Write $H_{i,m}=t^lh_{i,m}$. With $c$ the smaller endpoint norm of $t$, $\|h_{i,m}\|\le c^{-l}\|H_{i,m}\|$. Put $V_{i,m}=p^{(i-m)l}h_{i,m}$. Since $(p^{m-i}t)_m$ is a chain, because $\mathrm{frob}(t)=p\,\mathrm{res}(t)$, and $H_{i,m}=(p^{m-i}t)^lV_{i,m}$, cancelling the nonzero endpoint factors in the field $B$ shows that $V$ is a chain in~$m$; its bound grows by at most $p^{2il}c^{-l}$. On the diagonal $V_{i,i}=h_{i,i}$.
\end{proof}

\begin{lemma}[Elementary modifications]\label{ch2:lem-modif}
Let $P\ge D\ge0$ be integers and $\omega\in B_I^d$ a row with $\theta(\omega_h)\ne0$ for some $h$. There is $\gamma\in B_I$ such that for every $i\ge1$ there exist a row $r'\in A^d$, an index $k$, an integer $v\ge0$ and elements $a_m\in A$ $(0\le m\le3i)$ with $r'_k-p^v$ small, $dv+Di\le dDi$, and
\[
 \lambda_m(F_ir')\equiv\iota(a_m)\,\gamma\,t^{P-D}\omega\pmod{t^P}\quad\text{entrywise, for }0\le m\le3i,
\]
where $F_i=\prod_{j=0}^{3i}\xi_j^{e_j}$ with $e_j=P-D$ for $i<j\le2i$ and $e_j=P$ otherwise.
\end{lemma}

\begin{proof}
By Lemma~\ref{ch2:lem-theta-interval} write $\iota(\xi_0)=t\nu$ with $\nu\in B_I$. Lift $\theta(\omega_h)^{-1}$ to $b\in B_I$; then $x=1-b\omega_h\in tB_I$, and $\beta=b\sum_{j<D}x^j$ satisfies $\beta\omega_h\equiv1\bmod t^D$. Put $\gamma=\nu^{P-D}\beta$. Fix $i$ and start from the identity matrix over $A$. For each row $r$, each $i<m\le2i$ and each $e\ne h$, impose the condition $\omega_h\lambda_m(r_e)-\omega_e\lambda_m(r_h)\equiv0\bmod t^D$, raising its order by one at a time. Row operations over $A$ preserve conditions already imposed, because each condition $L$ satisfies $L(cr)=\lambda_m(c)L(r)$. To raise one order, write the current values as $t^sb_j$ and pick a pivot row maximising $|\theta(b_j)|_p$. Subtract from every other row the multiple $c_j$ of the pivot with $\theta_m(c_j)=\theta(b_j)/\theta(b_{j_0})$, which exists since $\theta_m$ maps $A$ onto $\cO_{\C_p}$, and multiply the pivot row by $\xi_m$, using $\lambda_m(\xi_m)=t\nu$. Each step multiplies the determinant by one $\xi_m$. At the end the determinant is $\prod_{i<m\le2i}\xi_m^{D(d-1)}$. Reduce modulo the small elements, that is, map $A=W(\mathcal R)$ to the Witt vectors $W(\kappa)$ of the residue field $\kappa$ of $\mathcal R$. Every $\xi_m$ becomes $p$, so the reduced determinant is $p^{iD(d-1)}$. In $W(\kappa)$ every nonzero element is a power of $p$ times a unit, so some entry has $p$-adic valuation $v\le\lfloor iD(d-1)/d\rfloor$, whence $dv+Di\le dDi$. Let $r$ be its row and $k$ its column, and scale $r$ by a unit of $A$ so that $r'_k-p^v$ is small; the imposed conditions survive. For $m$ outside $(i,2i]$, $\lambda_m(F_i)\in t^PB_I$ because $e_m=P$ and $\lambda_m(\xi_m)=t\nu$, and $a_m=0$ works. For $i<m\le2i$ write $F_i=\xi_m^{P-D}G_m$ with $G_m\in A$ and put $a_m=\varphi^m(G_mr'_h)$. The conditions give $\lambda_m(r'_e)\equiv\beta\omega_e\lambda_m(r'_h)\bmod t^D$ for all $e$, and multiplying by $(t\nu)^{P-D}\lambda_m(G_m)$ gives the congruence modulo $t^P$.
\end{proof}

\begin{theorem}[The Robba-interval identity]\label{ch2:src-identity}
Let $\rho:G\to M_d(\Z_p)$ be continuous and multiplicative, and suppose that the representation it defines is not de Rham. Then for every integer $\Delta_0\ge0$ there are integers $P,\Delta,b$ with $\Delta_0\le\Delta\le P$ such that for every $i\ge1$ there exist $d\times d$ matrices $Y_m,Q_m$ over $B_I$ and vectors $u_{a,m},w_{a,m}\in B_I^d$ $(a,m\ge0)$, elements $R_1,\dots,R_d\in A$, an index $k$ and an integer $v\ge0$, with the following properties: $R_k-p^v$ is small; $dv+\Delta i\le d\Delta i$; $Q_iY_i=1$; all entry sequences of $(Y_m)$, $(Q_m)$, $(u_{a,m})$, $(w_{a,m})$ are chains of length $3i$ and bound $p^{bi}$; and for every $g$ with $|\chi(g)-1|_p\le p^{-bi}$,
\[
 \|g\star Y_i-Y_i\|\le|\chi(g)-1|_p\,p^{bi},
\]
and for every $1\le h\le d$,
\begin{equation}\label{ch2:eq-identity}
 \Bigl\|\sum_{a=0}^{P}\bigl(u_{a,i}\cdot g\star(t^aY_i)\bigr)_h-\sum_{a=0}^{P}g(t)^a\,w_{a,i,h}-(\chi(g)-1)^P\iota\bigl(\Phi_i\,\Xi\,R_h\bigr)\Bigr\|\le|\chi(g)-1|_p^{P+1}p^{bi},
\end{equation}
where $\Phi_i=\prod_{j=0}^{i}(p-[\pi^{p^j}])^P$ and $\Xi=\prod_{b'=1}^{i}\xi_{b'}^{P-\Delta}\prod_{b'=i+1}^{2i}\xi_{b'}^{P}$.
\end{theorem}

Here $u\cdot M$ is the row vector $u$ times the matrix $M$. The identity~\eqref{ch2:eq-identity} says that a combination of the translated basis $g\star Y_i$ with polynomial coefficients in $t$ agrees, to order $(\chi(g)-1)^{P+1}$, with a polynomial in $g(t)$ plus an explicit leading term of order exactly $(\chi(g)-1)^P$. If $\rho$ were de Rham, a basis of invariants would allow all such leading terms to be absorbed; the nonvanishing leading term is the obstruction.

\noindent\emph{Depends on Source Theorem~\ref{ch2:src-transport}, which is not marked~\novel{}.}

\begin{proof}
Fix data $n$, $b_0$, $c_{m,k}$, $Q_m$ as in Source Theorem~\ref{ch2:src-transport}, and take $P$, $D$, $U$, $\omega$, $S$ from Proposition~\ref{ch2:prop-pole}; put $\Delta=D$. Take $\gamma$ from Lemma~\ref{ch2:lem-modif}, and for each $i$ its row $r'_i$, index $k$, integer $v$ and elements $a_{i,m}$. All series are truncated modulo $X^{P+1}$. Bounded arrays form a ring: norms are ultrametric and submultiplicative, and both projections are homomorphisms. Constant integers, the array $T_{i,m}=p^{m-i}t$ and the arrays $\lambda_m(c_i)$ for $c_i\in A$ are bounded.

At $(i,m)$ put $n'=3i-m$, $C=C_{n'}(X)$ and $Q=Q_{n'}$. These arrays are bounded by~(2),(3) of Source Theorem~\ref{ch2:src-transport}, since $n'$ drops by one from leg to leg and $b_0+(b_0+n')l\le(b_0+(b_0+3)P)i$ for $l\le P$. Build a bounded row polynomial $Z$ with $Z_P=\lambda_m(F_ir'_i)$ and, by Lemma~\ref{ch2:lem-interp}(a), lower coefficients with $Z_l\equiv\iota(a_{i,m})\gamma S_l\bmod t^P$. By Lemma~\ref{ch2:lem-modif} and $S_P=t^{P-D}\omega$, $Z\equiv\iota(a_{i,m})\gamma S\bmod t^P$ coefficientwise, including degree $P$. Solve $HC=Z$ recursively, $H_l=(Z_l-\sum_{j<l}H_jc_{n',l-j})Q$, using $Qc_{n',0}=1$. By~(6) of Source Theorem~\ref{ch2:src-transport}, $Z\equiv\iota(a_{i,m})\gamma U(tX)E_{n'}(tX)C$ modulo $t^P$, so cancelling $C$ shows that $t^l$ divides $H_l$ for $l\le P$; similarly $t^l$ divides $Z_l$ for $l<P$. Lemma~\ref{ch2:lem-interp}(b) gives bounded rows $V_l$ $(l\le P)$ and $W_l$ $(l<P)$ with $H_l=t^lV_l$ and $Z_l=t^lW_l$ on the diagonal.

Put $Y_m=c_{3i-m,0}$ with inverse $Q_{3i-m}$. Let $u_{a,m}$ and $w_{a,m}$ be the coefficients of $J^a$ in $\sum_{l\le P}V_l(J-T_{i,m})^l$ and $\sum_{l<P}W_l(J-T_{i,m})^l$; they are bounded. On the diagonal $m=i$, substituting $J=g(t)$ and using $g(t)-t=xt$ with $x=\chi(g)-1$ turns these into $H(x)$ and $\sum_{l<P}Z_lx^l$, and $g\star(t^aY_i)=g(t)^a\,g\star Y_i$. Put $R=\varphi^i(r'_i)$; Frobenius preserves smallness and fixes $p$, so $k$ and $v$ still work, and $\varphi^i(\xi_j)=p-[\pi^{p^{i-j}}]$ for $j\le i$ and $\xi_{j-i}$ for $j>i$. Hence $Z_P=\iota(\Phi_i\Xi R)$ on the diagonal.

Let $L$ be a common exponent for $H$ and all arrays above, and $b=L+b_0+(b_0+3)(P+1)$. If $|x|_p\le p^{-bi}$, then at $n'=2i$ the tail of $C_{2i}(x)$ from degree $q\ge1$ has norm $\le|x|_p^qp^{b_0+(b_0+2i)q}$ by~(3) and~(4). The case $q=1$ is the estimate for $g\star Y_i-Y_i$. Since $HC=Z$ through degree $P$, the left side of~\eqref{ch2:eq-identity} is $\sum_{l\le P}x^lH_l$ times the tail of $C$ from degree $P+1-l$, which is at most $|x|_p^{P+1}p^{Li+b_0+(b_0+2i)(P+1)}\le|x|_p^{P+1}p^{bi}$.
\end{proof}

\subsection{The local identity}

Let $\rho:G\to\GL_d(\Z_p)$ be continuous and $K\ge0$, $P\ge0$ integers. A \emph{datum at $K$ of sizes $P$} consists of small $d\times d$ matrices $\Psi_a$, small elements $s_a\in A$ and small $(d+1)\times d$ matrices $H_a,R'_a$ over $A$ $(0\le a\le P)$. Put
\[
 M(g)=\sum_aH_a\,g(\Psi_a)\rho(g)^{-1},\qquad M'(g)=\sum_ag(s_a)R'_a,
\]
and let $\Delta(g)$ be the last row of $M(g)-M'(g)$. Write $G_n=\{g\in G:\chi(g)\equiv1\bmod p^n\}$.

\begin{theorem}[The local identity]\label{ch2:thm-local-identity}
Let $\rho:G\to\GL_d(\Z_p)$ be continuous, $d\ge1$, and suppose that the representation it defines is not de Rham. For every integer $C_0\ge0$ there are integers $P\ge D>dC_0$ and a real $\varepsilon_1>0$ such that for every $0<\varepsilon\le\varepsilon_1$ and every sufficiently large $K$, with $i=\lfloor\varepsilon K\rfloor$, there exist an integer $n\ge1$ with $P(n+i)\le K$ and $(P+C_0)i\le K$, an integer $v\ge0$, an index $k$, elements $R_1,\dots,R_d\in A$, and a datum at $K$ of sizes $P$ with
\[
 g(\Psi_a)\rho(g)^{-1}\equiv\Psi_a,\qquad g(s_a)\equiv s_a\qquad\text{at precision $K$ for all $g\in G_{3K}$},
\]
such that $R_k-p^v$ is small, $dv+Di\le dDi$, and for every $g\in G_n$:
\begin{enumerate}[label=(\alph*)]
\item the first $d$ rows of $M(g)$ and of $M'(g)$ are both congruent at precision $K$ to $p^{K-(P+C_0)i}\,\tau_ig(\tau_i)\cdot\mathrm{Id}$;
\item the $h$-th entry of $\Delta(g)$ $(1\le h\le d)$ is congruent at precision $K$ to $p^{K-P(n+i)}(\chi(g)-1)^P\tau_ig(\tau_i)\,\Xi\,R_h$, with $\Xi$ as in Theorem~\ref{ch2:src-identity} for $\Delta=D$.
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on Source Theorem~\ref{ch2:src-transport} (through Theorem~\ref{ch2:src-identity}), which is not marked~\novel{}.}

\begin{proof}
Say that $x\in A$ \emph{approximates} $y\in B_I$, written $x\approx y$, if $|x-\mathrm{res}(y)|_B\le p^{-K}$. This relation is compatible with sums and products (as $\|\cdot\|_r\le1$ on $A$), $c\approx\iota(c)$ for $c\in A$, it commutes with the Galois action, and if $x\approx y$ with $|\mathrm{res}(y)|_B\le p^{-K}$ then $x\equiv0$ at precision $K$ (Lemma~\ref{ch2:lem-gauss}).

\emph{The period chain.} From $\mathrm{frob}(t)=p\,\mathrm{res}(t)$, the sequence $t_m=p^{m-i}t$ $(0\le m\le3i)$ is a chain of length $3i$ and bound $p^{ci}$, where $c=c_0+1$ and $c_0\ge0$ is chosen with $\|t\|\le p^{c_0}$; products of chains are chains with multiplied bounds, so the entries of $(t_m^aY_m)$ $(a\le P)$ are chains of bound $p^{ciP+bi}$, where $Y_m$, $P$ and $b$ are as chosen below.

\emph{Constants.} Apply Theorem~\ref{ch2:src-identity} with $\Delta_0=dC_0+1$, obtaining $P,D,b$ with $dC_0<D\le P$. Put $N=P+C_0+2b+3P+1$, $L=2(cP+b)+PN+3P+(P+C_0)+2$ and $\varepsilon_1=1/L$. For $0<\varepsilon\le\varepsilon_1$ and $K$ large, $i=\lfloor\varepsilon K\rfloor$ satisfies $K+1\le2^{\lfloor i/2\rfloor}$, hence $i\ge1$, and $Li\le K$. Put $n=Ni$, $B'=ciP+bi$, $m_1=K-(P+C_0)i-B'$ and $m_2=K-P(n+i)-B'-P(i+1)$; both are $\ge bi$, and the inequalities $P(n+i)\le K$, $(P+C_0)i\le K$ hold.

\emph{The datum.} Take $Y$, $Q$, $u$, $w$, $R_h$, $k$, $v$ from Theorem~\ref{ch2:src-identity} for this $i$. By Lemma~\ref{ch2:lem-trunc} choose small elements of $A$:
$\Psi_a\approx p^{B'}\tau_i\,t^aY_i$; $s_a\approx p^{B'}\tau_it^a$; the first $d$ rows of $H_a$ approximating $p^{m_1}\tau_iQ_i$ if $a=0$ and $0$ otherwise, and its last row approximating $p^{m_2}\tau_iu_{a,i}$; the first $d$ rows of $R'_a$ approximating $p^{m_1}\tau_i\mathrm{Id}$ if $a=0$ and $0$ otherwise, and its last row approximating $p^{m_2}\tau_iw_{a,i}$.

\emph{Invariance.} For $g\in G_{3K}$, $g(\Psi_a)\rho(g)^{-1}\approx p^{B'}g(\tau_i)\,g\star(t^aY_i)$, and
$p^{B'}g(\tau_i)g\star Z-p^{B'}\tau_iZ=(g(\tau_i)-\tau_i)p^{B'}g\star Z+\tau_ip^{B'}(g\star Z-Z)$ for $Z=t^aY_i$. The first term has norm $\le p^{-K}$ by Lemma~\ref{ch2:lem-tau}, the second by the estimate $\|g\star Z-Z\|\le|\chi(g)-1|_pp^{B'}\le p^{-3K}p^{B'}$ derived from Theorem~\ref{ch2:src-identity}. Likewise for $s_a$.

\emph{First rows.} For $g\in G_n$, $M(g)_{e,e'}\approx p^{m_1+B'}\tau_ig(\tau_i)(Q_i\,g\star Y_i)_{e,e'}$, and $Q_i\,g\star Y_i-1=Q_i(g\star Y_i-Y_i)$ has norm $\le p^{2bi-n}$, which is absorbed since $(P+C_0)i+2bi\le Ni$. So $M(g)_{e,e'}\equiv p^{m_1+B'}\tau_ig(\tau_i)\delta_{e,e'}$, and the same holds for $M'(g)$; note $m_1+B'=K-(P+C_0)i$. This is~(a).

\emph{Last row.} $\Delta_h(g)\approx p^{m_2+B'}\tau_ig(\tau_i)\bigl[\sum_a(u_{a,i}\cdot g\star(t^aY_i))_h-\sum_ag(t)^aw_{a,i,h}\bigr]$. By~\eqref{ch2:eq-identity} the bracket is $(\chi(g)-1)^P\iota(\Phi_i\Xi R_h)$ up to an error of norm $\le p^{-n(P+1)+bi}$, which is absorbed since $2Pi+P+bi\le n$. Finally $p-[\pi^{p^j}]\equiv p$ modulo $z_0$, so $\Phi_i\equiv p^{P(i+1)}$ at precision $K$, and $m_2+B'+P(i+1)=K-P(n+i)$. This is~(b).
\end{proof}

In Chapter~\ref{ch:5} the local identity yields the local statement on which the global argument rests: for a representation that is not de Rham, the congruences of Theorem~\ref{ch2:thm-local-identity} can be arranged with a \emph{thin} leading element. That local statement is the hypothesis carried by Source Theorem~\ref{ch3:src-global-dr} of Chapter~\ref{ch:3}, which shows that integral forms of arithmetic representations are admissible.
%%%% ---- end ch2/B6.tex ----

\setcounter{chapter}{2}

%%%% ---- begin ch3/B1.tex ----
\chapter{The trace formula and initial arithmetic constructions}\label{ch:3}

\begin{statusbox}
\emph{Proved in this chapter:} completeness of cusp forms against a simple supercuspidal type (Theorem~\ref{ch3:thm-complete}); the series identity of the converse theorem (Proposition~\ref{ch3:prop-series}); the induced trace comparison, the local weight estimate and the infinity tests (Propositions~\ref{ch3:prop-induced-trace}, \ref{ch3:prop-local-weight} and~\ref{ch3:prop-infinity-tests}), Hodge symmetry (Theorem~\ref{ch3:thm-hodge-symmetry}), descent of Hodge--Tate exponents and weights over totally real and CM fields (Propositions~\ref{ch3:prop-descent} and~\ref{ch3:prop-weights-cm}), each from the hypotheses stated with it.\\
\emph{Taken from the source:} the unitary converse theorem with simple supercuspidal twists (Source Theorem~\ref{ch3:src-converse}); the Frobenius eigenvalue bound on inertia invariants (Source Theorem~\ref{ch3:src-eigen}); integrality of Frobenius traces for lattices with bounded weights (Source Theorem~\ref{ch3:src-lattice}) \novel; admissibility of integral forms of arithmetic representations (Source Theorem~\ref{ch3:src-global-dr}) \novel; local--global compatibility above $\ell$ under exact induction (Source Theorem~\ref{ch3:src-lgc}) \novel; the rational trace comparison, the weights and signs over $\Q$, and the angle functions (Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-wq} and~\ref{ch3:hyp-angles}), which the source obtains from lemmas on the complete system of Source Theorem~\ref{ch8:st-complete-params} \novel{} and from angle functions built from the compact trace model of Source Theorem~\ref{ch6:st-compact-trace} \novel{}; the remark after each hypothesis names these lemmas. The hypotheses are stated in the generality in which the source proves them: tempered cuspidal summands, which Theorem~\ref{ch7:thm-ramanujan} supplies where they are applied, and the extreme bound on a finite family fixed in advance. Among the background theorems, the totally real and CM functoriality package and the modularity of elliptic curves over totally real fields are source-novel (Remark~\ref{ch3:rem-background-status}).\\
\emph{Cited:} Arthur--Clozel base change; Galois representations for regular algebraic conjugate self-dual representations (Shin, Chenevier--Harris); the local Langlands correspondence; reduction theory and the discreteness of the cuspidal spectrum; the Cogdell--Piatetski-Shapiro method (by comparison); the Grunwald--Wang theorem; algebraic Hecke characters of CM fields.
\end{statusbox}
This chapter gathers the global theorems that the rest of the argument takes as its starting point, and the first constructions that the source builds on them. They fall into three groups.

The first group (Section~\ref{ch3:sec-background}) consists of the six background statements in Source Theorem~\ref{ch1:st-background}. We explain where cyclic base change and the construction of Galois representations for regular conjugate self-dual forms enter. Remark~\ref{ch3:rem-background-status} distinguishes these published results from the full assertions used by the source.

The second group (Sections~\ref{ch3:sec-converse} and~\ref{ch3:sec-converse-proof}) is a \emph{converse theorem}. It produces automorphic representations of $\GL_{n+1}$ from collections of local data whose twisted $L$-functions, against cusp forms on $\GL_n$ carrying a fixed simple supercuspidal type at a finite set $S$ of places, are entire, of polynomial growth, and satisfy a functional equation with a \emph{monomial} factor at $S$. This is a variant of the converse theorem of Cogdell and Piatetski-Shapiro \cite{CPS94,CPS99}; the choice of twisting family is the source's. It is the engine of the transfers in Chapter~\ref{ch:4}. We state it as a Source Theorem and prove the two steps of the source's argument that carry its ideas: the completeness of cusp forms against a simple supercuspidal type, and the series identity that turns functional equations into an equality of Whittaker series.

The third group (Sections~\ref{ch3:sec-arithmetic} and~\ref{ch3:sec-lgc}) concerns \emph{arithmetic} Galois representations of $\Gal(\Qb/\Q)$: continuous representations whose Frobenius traces at good primes are algebraic integers in a fixed number field, pure of some weight $w$. The source proves three basic results concerning them: a Weil-type bound for Frobenius eigenvalues on inertia invariants, integrality of Frobenius traces of lattices with bounded Hodge--Tate weights (the step ``geometric $\Rightarrow$ arithmetic''), and the global half of the theorem ``arithmetic $\Rightarrow$ de Rham''. The last rests on the local identity of Chapter~\ref{ch:2} and on a transport of local data along Galois towers, whose purpose we explain. The group continues with local--global compatibility at the places above~$\ell$ for representations attached to cusp forms over fields where cusp forms induce exactly.

The chapter ends (Section~\ref{ch3:sec-comparisons}) with three \emph{local comparisons} between a geometric and a cuspidal representation matching it at almost all places, which are the input of the local--global compatibility theorem of Chapter~\ref{ch:9}.

\section{The trace formula and the background theorems}\label{ch3:sec-background}

The main theorem of the book (Chapter~\ref{ch:10}) is proved by the source under a package of six hypotheses, each supplied by a named theorem of the source. We describe them here because they fix the ``initial arithmetic'' from which all later constructions start. Throughout, a \emph{cusp} over a number field $K$ is a cuspidal automorphic representation of $\GL_m(\A_K)$ for some $m\ge1$.

\begin{enumerate}[label=(B\arabic*)]
\item \emph{Transfers over towers.} At the top of any tower of cyclic prime-degree extensions starting with a totally real field the source asserts tensor transfers, symmetric power lifts and Artin transfers for soluble image. One ingredient is the cyclic base change theorem of Arthur and Clozel \cite[Chapter~3, Theorems~4.2 and~5.1]{AC89}, proved by comparing the trace formula of $\GL_n$ over the extension, twisted by a generator of the Galois group, with the trace formula of $\GL_n$ over the base.
\item \emph{Galois representations for conjugate self-dual forms.} Let $K$ be a CM field and $f$ a cusp on $\GL_n(\A_K)$ which is conjugate self-dual and regular algebraic (at every complex place the infinitesimal character has distinct entries in $\Z+\frac{n-1}2$). For every prime $\ell$ and every isomorphism $\iota:\Qlb\to\C$ there is a continuous semisimple $r:G_K\to\GL_n(\Qlb)$, unramified at every $v\nmid\ell$ at which $f$ is spherical, with
\[
 \iota\,\mathrm{charpoly}\bigl(r(g_v^{-1})\bigr)=\prod_{\alpha}\bigl(X-q_v^{(n-1)/2}\alpha\bigr),
\]
the product over the Satake parameters $\alpha$ of $f_v$ (here $g_v$ is an arithmetic Frobenius lift). For the construction in the regular conjugate self-dual case compare Shin \cite{Shi11} and Chenevier--Harris \cite[Theorem~3.2.3]{CH13}. The construction uses the stable trace formula for unitary groups and the cohomology of Shimura varieties. In the source it is derived from its own development of the twisted trace formula.
\item \emph{The supercuspidal local correspondence}, Theorem~\ref{ch2:thm-llc}.
\item \emph{Totally real and CM functoriality.} For $F$ totally real and $K/F$ totally real or CM, the package gives induction of unitary cusps from $K$ and base change of unitary cusps from $F$, with unitary isobaric outputs. Over $F$ it gives tensor transfer with the prescribed finite support, and exact unitary tensor transfer if one factor is tempered almost everywhere. It includes all symmetric powers of unitary cusps of rank two, automorphy of continuous irreducible complex Artin representations on which each complex conjugation acts by a scalar, and a temperedness criterion using unitary support at a finite place or unshifted one-dimensional parameters at a real place. The rank-at-most-five temperedness assertion extends to intermediate fields in the source's soluble extension case.
\item \emph{Modularity of elliptic curves over totally real fields}: every elliptic curve over every totally real field is modular.
\item \emph{Local factors for nonintegral $j$-invariant}: a statement on the local factors, at places where the $j$-invariant is not integral, of the automorphic representations attached to modular elliptic curves over totally real fields.
\end{enumerate}

\begin{remark}[Status of the background theorems]\label{ch3:rem-background-status}
The full package (B1) goes beyond cyclic base change. For (B3) see Chapter~\ref{ch:2}. (B2) requires the regularity condition stated, and the source's notion of conjugate self-duality must be matched with the polarisation hypothesis of \cite{CH13}. (B4) and (B5) exceed the published literature. Published results on (B4) cover symmetric powers of non-CM holomorphic cuspidal eigenforms of weight at least two over $\Q$ (Newton--Thorne \cite{NT21,NT21b}) and soluble base change; strong Artin over totally real fields, Ramanujan in rank up to five, and symmetric powers of arbitrary cusps on $\GL_2$ are not known. Published results on (B5) cover real quadratic, totally real cubic and many totally real quartic fields (\cite{FLHS15}, \cite{DNS20}, \cite{Box22}). Both are therefore source-novel claims, carried by the book as part of the background package stated in Chapter~\ref{ch:1}. For the three local factors in (B6) see Source Theorem~\ref{ch1:st-background}(B6).
\end{remark}

\subsection{Where the trace formula enters}

In the source the trace formula is a foundational input, entering through (B1) and (B2). The remaining automorphic constructions of the source --- the transfers of Chapter~\ref{ch:4} along arbitrary extensions, tensor products, and induction --- rest on converse theorems, of which Section~\ref{ch3:sec-converse} states the one with simple supercuspidal twists, applied to families of local parameters whose twisted $L$-functions are controlled by Galois-theoretic means (Proposition~\ref{ch2:prop-constants}) and by the results of Chapters~\ref{ch:5} and~\ref{ch:6}.

A further, local, trace-formula input is the theory of simple supercuspidal types (Theorem~\ref{ch2:thm-simple}), which the source develops in a module devoted to a simple trace formula: representations containing a type are characterised by the action of the Hecke operators $f_k$, and these operators isolate them spectrally. In the converse theorem this is what allows twisting only by cusp forms with a prescribed supercuspidal component at $S$, while still testing enough forms to recover automorphy.
%%%% ---- end ch3/B1.tex ----

%%%% ---- begin ch3/B2.tex ----
\section{A converse theorem with simple supercuspidal twists}\label{ch3:sec-converse}

Let $k$ be a number field and $n\ge2$. In this section and the next, \emph{places} of $k$ are finite places unless said otherwise; all archimedean information is carried by Whittaker functions on $\GL_{n+1}(k_\infty)$, $k_\infty=k\otimes\R$. Fix a nontrivial character $\psi=\prod_v\psi_v$ of $\A_k/k$. For a finite place $v$ let $q_v$ be its residue cardinality.

\subsection{Converse data and niceness}

By the Bernstein--Zelevinsky classification (Section~\ref{ch2:sec-llc}), an irreducible representation of $\GL_m(k_v)$ is determined by a multiset of \emph{segments}; we call an isomorphism class of essentially square-integrable representations a \emph{segment class}, with its \emph{degree} and its \emph{cuspidal support}. The cuspidal support of a multiset of segment classes is the union of their supports.

\begin{definition}\label{ch3:def-converse-datum}
Let $S$ be a finite set of finite places of $k$ and $m\ge1$. A \emph{converse datum of rank $m$ controlled outside $S$} is a family $\phi=(D_v)_v$, indexed by the finite places, of finite multisets $D_v$ of segment classes of the groups $\GL_\bullet(k_v)$, such that:
\begin{enumerate}[label=(\alph*)]
\item for $v\notin S$, every class in $D_v$ has positive degree and is generic for $\psi_v$, and the degrees in $D_v$ add up to $m$;
\item there is a real $b$ such that for almost all $v$ every class in $D_v$ is an unramified character $|\cdot|_v^z$ with $|\mathrm{Re}\,z|\le b$.
\end{enumerate}
\end{definition}

For an irreducible generic representation $\tau_v$ of $\GL_n(k_v)$ and a segment class $a$, let $L(s,\tau_v\times a)$ and $\varepsilon(s,\tau_v\times a,\psi_v)$ be the local factors of pairs of Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS83}, and $L(s,\tau_v\times D_v)=\prod_{a\in D_v}L(s,\tau_v\times a)$, similarly for $\varepsilon$ and for the contragredient data.

\begin{definition}\label{ch3:def-whittaker-family}
Let $\omega$ be a unitary Hecke character of $k$. A \emph{Whittaker family for $\omega$} is a set $\mathcal W$ of functions on $\GL_{n+1}(k_\infty)$ which is stable under right translation and consists of continuous functions $W$ with $W(ug)=\psi_\infty(u)W(g)$ for upper unitriangular $u$, transforming under the centre by $\omega_\infty$, of moderate growth on the diagonal torus; and some $W\in\mathcal W$ has $W(1)\neq0$.
\end{definition}

Fix, for every finite place $u$, a simple supercuspidal type $t(u)=(J_u,\chi_u,g_u)$ of $\GL_n(k_u)$ (Definition~\ref{ch2:def-type}). For a unitary cuspidal automorphic representation $\tau$ of $\GL_n(\A_k)$ and a family $l=(l_u)_{u\in S}$ of complex numbers, say that \emph{$\tau$ is a twist of type $t$ with eigenvalues $l$} if $\mathrm{In}(\tau_u,l_u)$ holds for every $u\in S$.

\begin{definition}\label{ch3:def-nice}
Let $\phi$ be a converse datum of rank $n+1$ controlled outside $S$, $\mathcal W$ a Whittaker family and $x_0$ real. The datum is \emph{nice for all twists of type $t$}, with abscissa $x_0$, if there are $c\in\C^\times$ and integers $f(u)$, $u\in S$, such that for every unitary cuspidal $\tau$ of $\GL_n(\A_k)$ which is a twist of type $t$ with eigenvalues $l$ there are $\alpha\in[0,\frac12)$ and functions $\gamma,E,\tilde E$ with:
\begin{enumerate}[label=(\alph*)]
\item \emph{(archimedean functional equation)} there is a nonzero continuous Whittaker function $w$ of $\tau_\infty$ such that, for every $W\in\mathcal W$, the archimedean zeta integrals of $(W,w)$ and of their duals are holomorphic and polynomially bounded in vertical strips on $\mathrm{Re}\,s>\alpha$ and are related by the factor $\gamma(s)$ on the strip $\alpha<\mathrm{Re}\,s<1-\alpha$;
\item $E$ and $\tilde E$ are entire and of polynomial growth in vertical strips, $|E(s)|\le C(1+|\mathrm{Im}\,s|)^N$ on each strip;
\item for $\mathrm{Re}\,s\ge x_0$ the Euler products $\prod_{v\notin S}L(s,\tau_v\times D_v)$ and $\prod_{v\notin S}L(s,\tilde\tau_v\times\tilde D_v)$ converge to $E(s)$ and $\tilde E(s)$;
\item on the strip $\alpha<\mathrm{Re}\,s<1-\alpha$,
\begin{equation}\label{ch3:eq-fe}
 E(s)=c\prod_{u\in S}\bigl(l_uq_u^{-s}\bigr)^{f(u)}\cdot\gamma(s)\cdot\prod_{v\notin S}\varepsilon(s,\tau_v\times D_v,\psi_v)\cdot\tilde E(1-s).
\end{equation}
\end{enumerate}
\end{definition}

The constants $c$ and $f(u)$ do not depend on $\tau$. The factor at $S$ in~\eqref{ch3:eq-fe} is monomial, of the shape of the $\varepsilon$-factor of a pair with a simple supercuspidal representation; this matches the local functional equation~\eqref{ch2:eq-local-fe} of the simple supercuspidal test vectors.

\subsection{The theorem}

\begin{sourcethm}[Unitary converse theorem with simple supercuspidal twists]\label{ch3:src-converse}
Assume the properties of simple supercuspidal types of Theorem~\ref{ch2:thm-simple} (in the packaged form of Remark~\ref{ch2:rem-flag-simple}) and the standing automorphic inputs described in Remark~\ref{ch3:rem-In}. Let $k$ be a number field, $n\ge2$, $S$ a nonempty finite set of finite places, $t$ a choice of simple supercuspidal type of $\GL_n(k_u)$ at every finite place $u$, $\phi$ a converse datum of rank $n+1$ controlled outside $S$, $\omega$ a unitary Hecke character, $\mathcal W$ a set of functions on $\GL_{n+1}(k_\infty)$ and $x_0$ real. Suppose:
\begin{enumerate}[label=(\roman*)]
\item for every finite $v\notin S$, the multiset $D_v$ is irreducible generic for $\psi_v$, and the central character of its cuspidal support is unitary;
\item $\mathcal W$ is a Whittaker family for $\omega$;
\item $\phi$ is nice for all twists of type $t$, relative to $\mathcal W$, with abscissa $x_0$.
\end{enumerate}
Then there is an isobaric sum $\mathcal A$ of cuspidal automorphic representations of $\GL_\bullet(\A_k)$, of total rank $n+1$, whose cuspidal support at every finite $v\notin S$ equals the cuspidal support of $D_v$.
\end{sourcethm}
\leanref{SolubleTowers.Cv.converseTheoremUnitary\_of\_simpleSupercuspidal}

\noindent Compare Cogdell--Piatetski-Shapiro \cite{CPS94,CPS99}. The novelty lies in the twisting family: unitary cusps on $\GL_n$ with one fixed simple supercuspidal type at every place of $S$, with monomial factors at $S$.

\begin{remark}[Reading the hypotheses]\label{ch3:rem-In}
We record precisely what the statement does and does not assume.
\begin{enumerate}[label=(\alph*)]
\item There is no hypothesis relating the central character of $D_v$ to $\omega_v$ at the finite places; $\omega$ enters only at infinity, through $\mathcal W$. (A sibling statement in the source, with non-unitary data, does require this matching and adds a sphericity clause to the conclusion.)
\item The conclusion is an isobaric sum, that is, a multiset of cuspidal representations of total rank $n+1$; it carries no unitarity or sphericity clause, and it says nothing at the places of $S$.
\item The ``standing automorphic inputs'' form a single structure in the source with twenty-nine components: the Jacquet--Shalika bounds, the Rankin--Selberg theory of pairs (partial and completed $L$-functions, their entireness and functional equation), Godement--Jacquet gamma factors, strong multiplicity one, base change, and a converse theorem for class forms over CM fields, among others. The source proves this structure (it is discharged in its module on the Ramanujan conjecture), and it proves the simple supercuspidal properties in its module on simple supercuspidals. The Source Theorem is therefore used unconditionally.
\end{enumerate}
\end{remark}

\begin{sourcesketch}
The source follows the architecture of Cogdell and Piatetski-Shapiro \cite{CPS94,CPS99}. The new ingredient is the twisting family at~$S$. Write $P$ for the mirabolic subgroup of $\GL_{n+1}$ and embed $\GL_n$ in the upper left corner.

\emph{Step 1 (local data at $S$).} For each $u\in S$ the source takes \emph{ramified local data} attached to the type $t(u)$, the character $\omega_u$ and the exponent $f(u)$. These are a compact open subgroup $K'_u$ of $\GL_{n+1}(k_u)$ of some depth $r_u$, a smaller open subgroup $K''_u\subset K'_u$, and two local functions $w^+_u,w^-_u$ on $\GL_{n+1}(k_u)$. They are supplied by the simple supercuspidal properties (Theorem~\ref{ch2:thm-simple}). Their role is to make the local zeta integrals at $u$, against twists of type $t$, into the monomial factors of~\eqref{ch3:eq-fe}.

\emph{Step 2 (global Whittaker functions and series).} For $W\in\mathcal W$ and a pure tensor $\xi$ of Whittaker functions of the generic representations with cuspidal support $D_v$, $v\notin S$, put
\[
 W^\pm_\xi(g)=W(g_\infty)\,\xi(g^S)\prod_{u\in S}w^\pm_u(g_u),
\]
with $W^-$ read through the dual Whittaker function. Let $U_\xi$ and $V_\xi$ be the associated Whittaker series, summed over $N(k)\backslash P(k)$ and its dual. The source proves \emph{gauge bounds} for $W^\pm_\xi$: locally at $v\notin S$ from genericity and the unitary central character of the cuspidal support (hypothesis~(i)), and at $S$ from the local data. Hence $U_\xi$ and $V_\xi$ converge absolutely and locally uniformly, and they are continuous and of moderate growth.

\emph{Step 3 (the twisted integrals).} Let $\tau$ be a unitary cuspidal representation of $\GL_n(\A_k)$ and $\varphi$ a form in it with archimedean Whittaker function $w$ as in Definition~\ref{ch3:def-nice}(a). Integrate $U_\xi|_{\GL_n}\cdot\varphi\cdot|\det|^{s-1/2}$ over a fundamental domain, and similarly $V_\xi$. Unfolding turns these into Euler products of local zeta integrals. Niceness (Definition~\ref{ch3:def-nice}) then gives an entire function $I(s)$ of polynomial growth in vertical strips. It equals the first integral for $\mathrm{Re}\,s$ large, and $I(1-s)$ equals $C$ times the second, with one constant $C$ for all~$\tau$. The factors at $S$ are absorbed by Step~1.

\emph{Step 4 ($U=V$).} Mellin inversion in $s$ and the spectral expansion of $L^2$ functions on $\GL_n(k)\backslash\GL_n(\A_k)$ along the cuspidal spectrum turn the identities of Step~3 into $U_\xi(g)=C\,V_\xi(\iota g)$ for all $g$ whose components at $S$ lie in~$K'_u$. Here $\iota$ is the outer involution (transpose inverse, conjugated by the long Weyl element).

\emph{Step 5 (automorphy).} $U_\xi$ is invariant on the left under $P(k)$, and $V_\xi\circ\iota$ under the opposite mirabolic, within the congruence conditions at~$S$. Step~4 combines the two. Then $U_\xi(\gamma h)=U_\xi(h)$ for every $\gamma\in\GL_{n+1}(k)$ with components in $K''_u$ at $u\in S$, and every $h$ with components in $K'_u$. By weak approximation every $g$ can be written $g=\gamma h$ with $h$ in the smaller subgroups at~$S$. Setting $\Phi_\xi(g)=U_\xi(h)$ gives a well-defined function on $\GL_{n+1}(k)\backslash\GL_{n+1}(\A_k)$. It is continuous, of moderate growth, and equivariant for right translation away from $S$, and it is not zero for some $\xi$, because $W(1)\ne0$ for some $W\in\mathcal W$. So $\xi\mapsto\Phi_\xi$ is an automorphic family.

\emph{Step 6 (realisation and classification).} The source realises this family in the space of automorphic forms, with local maps at $v\notin S$. The Hecke relations at these places identify the local constituents with the cuspidal supports of $D_v$. The Langlands classification then gives an isobaric sum $\mathcal A$ of cuspidal representations of total rank $n+1$ with these cuspidal supports.
\end{sourcesketch}

\begin{remark}\label{ch3:rem-converse-use}
In Chapter~\ref{ch:4} the theorem is applied to converse data built from Galois-theoretic parameter families (tensor products of parameters of cusps, restrictions and inductions along finite extensions), whose twisted $L$-functions are controlled by Proposition~\ref{ch2:prop-constants} and its global companion.
\end{remark}
%%%% ---- end ch3/B2.tex ----

%%%% ---- begin ch3/B3.tex ----
\section{The source's proof of the converse theorem}\label{ch3:sec-converse-proof}

The source proves Source Theorem~\ref{ch3:src-converse} along the lines of Cogdell and Piatetski-Shapiro: from the twisted functional equations one builds a Whittaker function $W$ on $\GL_{n+1}(\A_k)$ whose series over $N_n(k)\backslash\GL_n(k)$ is invariant, on a suitable open set, under a second group of rational matrices; gluing gives an automorphic function, and its spectral realisation gives the isobaric sum. The two steps in which the simple supercuspidal types do their work are proved below in full. The remaining steps are described at the end of the section.

Throughout, $K$ is a number field, $\A=\A_K$, $G=\GL_n(\A)$, $\Gamma=\GL_n(K)$ embedded diagonally, and $X=\Gamma\backslash G$ with a right invariant measure. The \emph{height} of $g\in\GL_m(\A)$ is
\[
 H(g)=\prod_v\max\bigl(1,\ |g_{ij}|_v,\ |(g^{-1})_{ij}|_v\bigr)
\]
(normalised absolute values); a function has \emph{moderate growth} if it is bounded by $cH^N$. A \emph{smooth bounded cusp form} is a cusp form on $X$ that is right invariant under an open compact subgroup of $\GL_n(\A_f)$, smooth in the archimedean variable, and has all archimedean right derivatives bounded. A unitary cuspidal automorphic representation is realised on a space of cusp forms on $X$, and ``$\varphi\in\pi$'' refers to this realisation.

\subsection{Completeness against a type}

Let $v$ be a finite place and $(J,\chi,g)$ a simple supercuspidal type of $\GL_n(K_v)$ (Definition~\ref{ch2:def-type}), viewed in $G$ at the place $v$.

\begin{theorem}\label{ch3:thm-complete}
Let $f:G\to\C$ be continuous, left $\Gamma$-invariant, right invariant under an open subgroup of $\GL_n(\A_f)$, of moderate growth, with $f(hj)=\chi(j)^{-1}f(h)$ for $h\in G$, $j\in J$. Suppose that for every unitary cuspidal automorphic representation $\pi$ of $G$ there is a set $S_\pi$ of smooth bounded cusp forms in $\pi$, containing a nonzero element and stable under right translation by $G$, such that for every $\varphi\in S_\pi$ and every continuous compactly supported $\theta:\R\to\C$,
\[
 \int_Xf(h)\varphi(h)\theta(\log|\det h|)\,dh=0
\]
where the integrand is assumed integrable on $X$. Then $f=0$. Only condition~(i) of the type is used.
\end{theorem}

\noindent\emph{Depends on no Source Theorem. The proof uses reduction theory and the cuspidal spectral decomposition.}

\begin{proof}
We use reduction theory \cite[I.2.1--I.2.2]{MW95} (with $G^1=\{|\det|=1\}$, $\Gamma\backslash G^1$ has finite volume and is covered by a Siegel set $\mathfrak S$), the rapid decay on $\mathfrak S$ of cuspidal functions of uniform moderate growth \cite[I.2.18]{MW95}, and the discrete decomposition of $L^2_{\mathrm{cusp}}(\Gamma\backslash G^1)$ into irreducible closed $G^1$-invariant subspaces \cite[Ch.~3, \S7]{GGPS69}\cite[I.2.18, Corollary]{MW95}. (For a fixed central character this decomposition is also \cite[Theorem~3.7]{Cog04}. Decomposing under the compact central group of norm-one idele classes and extending each character trivially across the positive real scalar factor of $G$ reduces to that case. Irreducibility survives restriction to $G^1$ because the complementary factor acts by scalars.) Let $a(\tau)$ be the central element equal to $e^\tau$ at the archimedean places and $1$ elsewhere; then $G=G^1\times\{a(\tau)\}$. Suppose $f\neq0$.

\emph{$f$ is cuspidal.} Let $N$ be the unipotent radical of a proper standard parabolic and $x\in G$. By~(i) there is $w\in N(K_v)$ with $j=x_v^{-1}wx_v\in J$ and $\chi(j)\neq1$. Translating the integration variable of the constant term by $w$ (placed at $v$) multiplies it by $\chi(j)^{-1}$, so the constant term vanishes.

\emph{Smoothing.} Convolving $f$ on the right with a smooth approximate identity at infinity gives a function $F$ with $F(x_0)\neq0$ for some $x_0$, which is cuspidal, right invariant under an open compact subgroup, smooth, and of uniform moderate growth (derivatives fall on the approximate identity; $H$ is submultiplicative up to a constant). By rapid decay, every right translate $F(\cdot\,b)$ is bounded on $G^1$.

\emph{Pairing.} Fix $b$ and put $A(y)=F(yb)$ on $G^1$. For $\pi$ with central character trivial on $\{a(\tau)\}$ and $\varphi\in S_\pi$, Fubini and the decomposition $\Gamma\backslash G=(\Gamma\backslash G^1)\times\R$ rewrite $\int_{\Gamma\backslash G^1}A\varphi$ as an integral over $z\in G^1$ of integrals $\int_Xf\,\varphi_z\,\theta_z(\log|\det|)$ with $\varphi_z=R(z^{-1})\varphi\in S_\pi$ and $\theta_z$ continuous of compact support; all vanish by hypothesis.

\emph{Spectral argument.} $A$ is continuous, bounded and cuspidal on $\Gamma\backslash G^1$, so $A\in L^2_{\mathrm{cusp}}(\Gamma\backslash G^1)$. An irreducible closed invariant subspace $\sigma$ extends to a unitary cuspidal representation $\pi_\sigma$ of $G$ trivial on $\{a(\tau)\}$ (Schur's lemma gives the central character); the restrictions of $S_{\pi_\sigma}$ span a dense subspace of $\sigma$, so $A$ is orthogonal to $\bar\sigma$. As $\bar\sigma$ runs over all irreducible summands, $A=0$. Hence $F(b)=A(1)=0$ for all $b$, contradicting $F(x_0)\neq0$.
\end{proof}

\subsection{The series identity}

Let $d=n+1\ge3$. Embed $\GL_n$ in $\GL_d$ by $h\mapsto\hat h=\mathrm{diag}(h,1)$ and write $\iota(g)={}^tg^{-1}$. For a function $W$ on $\GL_d(\A)$ put
\[
 U_W(g)=\sum_{\delta\in N_n(K)\backslash\GL_n(K)}W(\hat\delta g)
\]
when the series converges absolutely, and $R(y)W(g)=W(gy)$. Call $(J,\chi)$, at a finite place $w_0$, \emph{complete} if the conclusion of Theorem~\ref{ch3:thm-complete} holds for functions right invariant under an open compact subgroup away from $w_0$ and $(J,\chi^{-1})$-equivariant at $w_0$. By Theorem~\ref{ch3:thm-complete}, every simple supercuspidal type is complete.

\begin{proposition}\label{ch3:prop-series}
Let $(J,\chi)$ be complete, $\Omega$ a subgroup of $\GL_d(\A)$, $a\in\C$, and $\mathcal P$ a set of pairs $(W,W')$ of functions on $\GL_d(\A)$; put $F_{W,W'}(g)=U_W(g)-a\,U_{W'}(\iota(g))$. Assume:
\begin{enumerate}[label=(P\arabic*)]
\item $(R(y)W,R(\iota(y))W')\in\mathcal P$ for $(W,W')\in\mathcal P$ and $y\in\Omega$;
\item for every pair the two series converge absolutely everywhere, and $h\mapsto F_{W,W'}(\hat h)$ is continuous, of moderate growth, and right invariant under an open compact subgroup away from $w_0$;
\item $F_{W,W'}(\hat h\hat j)=\chi(j)^{-1}F_{W,W'}(\hat h)$ for $j\in J$;
\item for every unitary cuspidal $\pi$ of $\GL_n(\A)$ there is a set $S_\pi$ of smooth bounded cusp forms in $\pi$, not all zero and stable under right translation, such that for every pair and every $\varphi\in S_\pi$ there are $x_0\in\R$ and an entire function $I$, polynomially bounded in vertical strips, with
\begin{align*}
 \int_XU_W(\hat h)\varphi(h)|\det h|^{s-1/2}dh&=I(s)\qquad(\mathrm{Re}\,s>x_0),\\
 \int_Xa\,U_{W'}(\iota(\hat h))\varphi(h)|\det h|^{s-1/2}dh&=I(s)\qquad(\mathrm{Re}\,s<-x_0).
\end{align*}
\end{enumerate}
Then $U_W(y)=a\,U_{W'}(\iota(y))$ for every $(W,W')\in\mathcal P$ and every $y\in\Omega$.
\end{proposition}

\begin{proof}
For this pair put $f(h)=F_{W,W'}(\hat h)$. Both series are left $\GL_n(K)$-invariant in $h$ (right multiplication by $\gamma\in\GL_n(K)$ permutes the cosets, and $\iota(\hat\gamma)=\widehat{\iota(\gamma)}$), so $f$ and $|\det|$ are functions on $X$. By~(P4) the functions $U_W(\hat h)\varphi(h)$ and $a\,U_{W'}(\iota(\hat h))\varphi(h)$ have Mellin transforms in $\log|\det h|$ on opposite half-planes that continue to the same entire function of polynomial growth; by Mellin inversion their difference $f\varphi$ integrates to zero against every $\theta(\log|\det|)$ with $\theta$ continuous of compact support. By (P2), (P3) and completeness, $f=0$; in particular $U_W(1)=aU_{W'}(1)$. For $y\in\Omega$, apply this to the pair $(R(y)W,R(\iota(y))W')$ given by~(P1): $U_{R(y)W}(1)=U_W(y)$ and $U_{R(\iota(y))W'}(1)=U_{W'}(\iota(y))$.
\end{proof}

\subsection{Architecture of the rest of the proof}

We describe, without proof, how the source assembles Source Theorem~\ref{ch3:src-converse} from Theorem~\ref{ch3:thm-complete} and Proposition~\ref{ch3:prop-series}.

\emph{Test functions.} At the places $w\in S$ the source takes the simple supercuspidal test vectors $\mathrm w^\pm_w$ of Theorem~\ref{ch2:thm-testvectors}; away from $S$ at the finite places, a factorisable Whittaker function which is spherical, with the Satake parameters of the converse datum, at almost all places; at infinity, elements of the Whittaker family $\mathcal W$. The product $W=G^+$, and the analogous $W'=\tilde G^-$ built from $\mathrm w^-_w$ and the contragredient data, are Whittaker functions on $\GL_{n+1}(\A_k)$. Translating them by the open subgroup $\Omega=\prod_{w\in S}K'_w$ of Theorem~\ref{ch2:thm-testvectors} only multiplies them by the type character, so the set of such pairs satisfies~(P1) and~(P3).

\emph{Euler identity.} The source then proves~(P4): for a unitary cusp $\pi$ of $\GL_n(\A_k)$ containing the types at $S$, the global Rankin--Selberg integral of $U_W$ against a cusp form in $\pi$ unfolds to an Euler product of local integrals; at $S$ the local functional equation~\eqref{ch2:eq-local-fe} contributes exactly the monomial factor of~\eqref{ch3:eq-fe}, at the other finite places one obtains the local factors of the datum, and the archimedean functional equation of Definition~\ref{ch3:def-nice}(a) handles infinity. The local functional equations leave one common scalar, because the central signs multiply to one; the two archimedean denominators cover opposite half-planes, and the finite Euler product removes the remaining zeros, so that both sides continue to a single entire function of polynomial growth. For cusps \emph{not} containing the types, both sides vanish identically by Theorem~\ref{ch2:thm-testvectors}. Proposition~\ref{ch3:prop-series} now gives $U_W(y)=aU_{W'}(\iota(y))$ on $\Omega$.

\emph{Gluing.} The function $U_W$ is left invariant under the rational mirabolic subgroup, and $U_{W'}\circ\iota$ under its transpose; their agreement on $\Omega$ supplies the missing invariance. They are glued as in Step~5 of the sketch of Source Theorem~\ref{ch3:src-converse}; the glued function has moderate growth because every $g$ can be moved into $\Omega$ by some $\gamma\in\GL_{n+1}(k)$ with $H(\gamma)\le CH(g)^N$.

\emph{Spectral realisation.} Successive averages over last-column characters recover $W$ from its series, so the glued function is a nonzero automorphic form of moderate growth, an eigenfunction of the spherical Hecke algebras at almost all places with the Satake parameters of the datum. Its constant term along the parabolic with the most blocks on which it survives is cuspidal, and the Hecke eigen-equations pass to it through the Satake transform; pairing with a cusp form of the Levi leaves a function of the central log-norms, on which the Hecke operators act by translations, and two finite places suffice to recover one simultaneous character accounting for all local shifts. This identifies an isobaric sum $\mathcal A$ with the required cuspidal support at the places outside $S$.
%%%% ---- end ch3/B3.tex ----

%%%% ---- begin ch3/B4.tex ----
\section{Arithmetic representations over \texorpdfstring{$\Q$}{Q}}\label{ch3:sec-arithmetic}

Fix a prime $\ell$ and an algebraically closed Galois extension $\Omega$ of $\Q$ (for instance $\Qb$), with ring of integers $\cO_\Omega$. Frobenius elements are taken in the sense of Remark~\ref{ch2:rem-two-conventions}(b): $\phi\in\Gal(\Omega/\Q)$ is a \emph{Frobenius at $p$} if $\phi^{-1}(x)\equiv x^p\pmod{\mathfrak P}$ for all $x\in\cO_\Omega$, for some maximal ideal $\mathfrak P\ni p$. Such $\phi$ is a geometric Frobenius.

\subsection{Arithmetic traces and integral forms}

For a finite set $\mathrm{bad}$ of primes, let $I_{\mathrm{bad}}$ be the closed subgroup of $\Gal(\Omega/\Q)$ generated by the inertia groups at all primes $p\notin\mathrm{bad}$. A \emph{good Frobenius} is a Frobenius at a prime $p\notin\mathrm{bad}$.

\begin{definition}\label{ch3:def-arithmetic}
Let $w\ge0$ be an integer. A continuous representation $\rho:\Gal(\Omega/\Q)\to\GL_r(\Qlb)$ is \emph{arithmetic of weight $w$ outside $\mathrm{bad}$} if:
\begin{enumerate}[label=(\alph*)]
\item $\ell\in\mathrm{bad}$, and $\tr\rho$ is continuous and invariant under right translation by $I_{\mathrm{bad}}$;
\item \emph{(purity)} for every good Frobenius $\phi$ at $p$ and every $i\ge0$, every eigenvalue $\alpha$ of $\rho(\phi^i)$ is an algebraic integer with $|\sigma(\alpha)|^2=p^{iw}$ for \emph{every} ring embedding $\sigma:\Qlb\to\C$;
\item \emph{(rationality)} there is a number field $E\subset\Qlb$ containing $\tr\rho(\phi^i)$ for all good Frobenius elements $\phi$ and all $i\ge0$.
\end{enumerate}
\end{definition}

The definition is phrased in the source for the trace function alone, the eigenvalues being read off from the trace; for a representation it amounts to the above.

An \emph{adic base at $\ell$} consists of a totally complex number field $E$ with a chosen complex embedding at each infinite place, an element $\varpi\in\cO_E$ of absolute value at least $2$ at every infinite place, and a complete discrete valuation ring $\cO$ which is an $\cO_E$-algebra in which $\cO_E$ is $\varpi$-adically dense, with an embedding $\cO\to\Qlb$ under which divisibility in $\cO$ is detected by absolute values. We write $\|a\|_\infty$ for the maximum of the absolute values of $a\in\cO_E$ at the infinite places of~$E$ (the \emph{house} of $a$).

\begin{definition}\label{ch3:def-integral-form}
Let $(E,\varpi,\cO)$ be an adic base at $\ell$, $\mathrm{bad}$ a finite set of primes, and $w\ge0$, $r\ge1$ integers. An \emph{integral form of weight $w$ unramified outside $\mathrm{bad}$} is a multiplicative map $R:\Gal(\Omega/\Q)\to M_r(\cO)$ such that: its trace, transported to $\Qlb$, is arithmetic of weight $w$ outside $\mathrm{bad}$; it is continuous; for every $k$, $R(g)\equiv1\pmod{\varpi^k}$ for $g$ near $1$; $R(g)=1$ for $g\in I_{\mathrm{bad}}$; $\varpi^eM_r(\cO)$ lies in the $\cO$-span of the image of $R$ for some $e$; and for every good Frobenius $\phi$ at $p$ and every $i\ge0$, $\tr R(\phi^i)$ is the image of some $a\in\cO_E$ with $\|a\|_\infty\le r\,p^{iw/2}$.
\end{definition}

The source shows that every continuous absolutely irreducible $\rho$ which is arithmetic of weight $w$ has, after conjugation, integral forms over all sufficiently large adic bases.

\subsection{Three Source Theorems}

\begin{sourcethm}[Frobenius eigenvalues on inertia invariants]\label{ch3:src-eigen}\label{ch3:st-eigenvalue-bound}
Let $\mathrm{bad}$ be a finite set of primes, $w,r\ge0$ integers, and $\rho:\Gal(\Omega/\Q)\to M_r(\Qlb)$ a continuous multiplicative map whose image spans $M_r(\Qlb)$ and which is arithmetic of weight $w$ outside $\mathrm{bad}$ (in particular $\ell\in\mathrm{bad}$). Let $q\neq\ell$ be a prime, $\mathfrak Q$ a maximal ideal of $\cO_\Omega$ containing $q$, and $\phi$ a Frobenius at $q$ with respect to $\mathfrak Q$. If $v\neq0$ is fixed by $\rho$ of the inertia group of $\mathfrak Q$ and $\rho(\phi)v=\alpha v$, then $\alpha$ is an algebraic integer and $|\tau(\alpha)|^2\le q^w$ for every ring embedding $\tau:\Qlb\to\C$.
\end{sourcethm}
\leanref{FontaineMazurTheory.Local.eigenvalueBound}

\noindent Compare Deligne \cite[1.8.4]{Del80} for representations arising from geometry. The source proves the bound for \emph{arithmetic} representations over $\Q$, and only the upper bound on inertia invariants is asserted; the spanning hypothesis is absolute irreducibility, and the semisimple case is reduced to it where the theorem is used (Chapter~\ref{ch:5}).

\begin{sourcesketch}
We describe how the source proves Source Theorem~\ref{ch3:src-eigen}. It uses the same tower-and-model machinery as Source Theorem~\ref{ch3:src-global-dr} (Steps~1 and~3 of its sketch), in the simplest case: a block of size one with a scalar Frobenius.

\emph{Step 1 (an integral form and an integral eigenvector).} Since $\rho$ is continuous, spans $M_r(\Qlb)$ and is arithmetic, there are a matrix $P$ and, for every sufficiently large adic base $(E,\varpi,\cO)$, an integral form $R$ with $R=P\rho P^{-1}$ over~$\cO$. The traces of $R$ at good Frobenius elements are algebraic integers of $E$ whose conjugates are bounded by $r\,p^{iw/2}$. Rescale $Pv$ so that its largest coordinate is~$1$. For a large enough base, this vector $u$ has entries in $\cO$, and $\alpha$ lies in~$\cO$. Then $u$ is fixed by $R$ of the inertia group of $\mathfrak Q$, and $R(\phi)u=\alpha u$.

\emph{Step 2 (a period).} Take a Galois tower of places (no conductor hypothesis is needed here) and the far boxes of the integral form at~$q$. The vector $u$ is a block of size one on which Frobenius acts by the scalar~$\alpha$. It defines a Frobenius period in the models of the tower, with coefficient modules $\cO/\varpi^k$, whose logarithmic size grows linearly in~$k$.

\emph{Step 3 (the line).} At a centre of a generic place above $q$ the source obtains a model and a definable subgroup $L$: the range of the period map. It has dimension at least one unit and is stable under scalars. Multiplication by $\alpha^{j(k)}$ moves $L\cap B(D)$ into the box $B(D+\varepsilon g)$, where $g$ is the growth shape with value $\frac w2\log q$ at every infinite place of~$E$. Everything else is a contradiction with $\dim L\ge1$:
\begin{itemize}
\item \emph{$\alpha$ is algebraic.} If not, a box principle gives integer polynomials of controlled size that take small values at~$\alpha$. In the model they force $\dim L<1$.
\item \emph{$\alpha$ is integral.} Write $\alpha=b/d$ with $b,d\in\cO_E$. If $d\nmid b$, some power $\alpha^n$ \emph{shrinks} boxes at a finite place dividing the denominator. A ladder of boxes then forces $\dim L<1$.
\item \emph{The archimedean bound.} If $|\iota(\alpha)|>q^{w/2}$ at an infinite place $\iota$, multiplication by $\alpha$ shrinks boxes at $\iota$ by more than the growth shape allows, and the same ladder argument forces $\dim L<1$.
\end{itemize}
Hence $\alpha\in\cO_E$ and $|\tau(\alpha)|^2\le q^w$ for every embedding~$\tau$.

\end{sourcesketch}

For the next theorem we need the source's Kummer-theoretic notion of weights. For a continuous $M:\Gal(\Omega/\Q)\to M_n(\Z_\ell)$, a matrix coefficient $f=M_{ij}$, viewed as a $\Ql$-valued function, \emph{has de Rham periods in $\BdR^+$} if for every embedding $e:\Omega\to\Qlb$ its restriction along $e$ to the local Galois group is an admissible function with values in the positive period ring. We say that \emph{$M$ has weights in $[0,w]$} if every matrix coefficient $f$ and every function $g\mapsto\chi(g)^wf(g^{-1})$ has de Rham periods in $\BdR^+$, $\chi$ the $\ell$-adic cyclotomic character. For a de Rham lattice this says that its Hodge--Tate weights lie in $[0,w]$.

\begin{sourcethm}[Lattices with bounded weights have small integral traces]\label{ch3:src-lattice}\label{ch3:S3}\novel{}
Let $n\ge0$ and $w\ge1$ be integers and $M:\Gal(\Omega/\Q)\to M_n(\Z_\ell)$ a continuous multiplicative map which is unramified at all primes $p$ beyond some bound and has weights in $[0,w]$. For each prime $p$ let $\mathrm{Frob}_p$ be a chosen Frobenius at $p$ (geometric) and $a_p=p^w\tr M(\mathrm{Frob}_p^{-1})$. Then there are a number field $E$ with an embedding $E\to\Ql$, a set $X$ of primes and $c<1$ with $\#\{p\in X:p\le x\}\le x^c$ for all large $x$, such that for every $\varepsilon>0$ and every sufficiently large prime $p\notin X$, $a_p$ is the image of an algebraic integer $b\in\cO_E$ whose house is at most $\exp(p^\varepsilon)$.
\end{sourcethm}
\leanref{FontaineMazurTheory.DeRham.latticesAreIntegral}

\noindent Here $\mathrm{Frob}_p^{-1}$ is an \emph{arithmetic} Frobenius, so $a_p$ is $p^w$ times the trace of arithmetic Frobenius. ``Small'' allows an exceptional set of power density less than one and a subexponential house bound, far weaker than Weil purity. This theorem is the source's step ``geometric $\Rightarrow$ arithmetic''; its proof uses the Gaussian model of Chapter~\ref{ch:6}.

\begin{sourcesketch}
We describe how the source proves Source Theorem~\ref{ch3:src-lattice}. The proof has five stages. The first two build an arithmetic structure around $M$, and the last three turn a growth bound for the traces into integrality. Throughout, $\mathrm{Frob}_q$ is the chosen geometric Frobenius and ``trace'' means a trace of $M$, or of a representation built from it, at a power $\mathrm{Frob}_q^{\pm j}$ with $q$ unramified.

\emph{Stage 0 (padding).} Choose $k>0$ with $\ell\nmid n+k$ and replace $M$ by $\rho=M\oplus\mathbf 1^{k}$. Continuity, unramifiedness almost everywhere and weights in $[0,w]$ pass to $\rho$, because constants have de Rham periods in $\BdR^+$. The traces change by the constant $k$, and the trivial summand is used again in Stage~4. The rank condition is needed for the source's notion of a representation with levels.

\emph{Stage 1 (levels from the Gaussian model).} For each $N\ge1$ let $F_N$ be the field cut out by $\rho\bmod\ell^N$ and the cyclotomic character mod $\ell^N$. Source Theorem~\ref{ch6:st-uplus} (U$^+$) gives for each $F_N$ a Frobenius model: place sets $V_p$ with Frobenius maps to $\Gal(F_N/\Q)$, equidistributed according to the Chebotarev law, with the fibre property for marks. Its constants are uniform in~$N$, and its size parameter is at most $C(N+1)$. Together with $\rho$ and the cyclotomic character $\chi$ this is the source's ``large representation'' $\mathbf R$: a representation with levels $F_N$, equidistributed Frobenius, and $\chi(\mathrm{Frob}_q)=q$ at good primes.

\emph{Stage 2 (polynomial sizes).} This stage uses the weights. Over each level $F_N$ the source builds curves whose points, the \emph{marks}, live in the cone models of Chapter~\ref{ch:6}. The weights in $[0,w]$ enter through Tate-period comparisons on these curves. They bound the cost of the marks attached to the matrix coefficients almost linearly in their norm, which is of order~$\sqrt N$. A Bezout inequality for pairs of marks on these curves, and a cancellation lemma, give the ``curved'' property at every level. From it the source deduces the following. There are a finitely generated subring $O\subset\Z_\ell$, presented as a finite free module over a polynomial ring in finitely many variables, and a constant $C$, such that every trace with $q^j\le2^x$ is a fraction whose numerator and denominator have degree and height at most $(x+2)^C$ in this presentation.

\emph{Stage 3 (algebraicity and heights).} Polynomial sizes force every trace to be algebraic. If one were transcendental, the source builds a stage of the free order in which that trace has a pole, contradicting the regularity of stages that holds eventually. Hence all traces lie in one number field $E$ with an embedding $E\to\Q_\ell$. Moreover, for $j\log q\le x$, each trace is a quotient of elements of $\cO_E$ whose houses are at most $Cx^a$ for fixed $a\ge1$ and $C\ge0$. These are \emph{moderate heights}, polynomial in the logarithm.

\emph{Stage 4 (common denominators from a moving family).} Apply the moving-family theorem of the source to $\mathbf R$ with the weight $w$. For every representation $\tau$ whose entries are read off $\rho$, the models of the levels carry a moving family of marks. On the places above $q$ it transforms by $\tau(\mathrm{Frob}_q)$ on one side and by $q^w\tau(\mathrm{Frob}_q)^{-1}$ on the other, and it lies in fibres over small seeds. Combined with the trivial summand of Stage~0, this gives \emph{common denominators} for $t_p=p^w\,\mathrm{tr}\,\rho(\mathrm{Frob}_p^{-1})$. If $a<a'$ and the traces are fractions of height $(\log p)^a$, then for every large $x$ there are an integer $D$ with $\log D\le x^{a'}$ and integers $d_p\ge1$ for the primes $p$ in the window $[x,e^x]$ such that $Dd_pt_p\in\cO_E$ and
\[
 \sum_{x\le p\le e^x}\frac{\log p}{p}\log d_p\le x^{1+a'-c_0},
\]
with $c_0>0$ fixed.

\emph{Stage 5 (few poles).} The moderate heights of Stage~3 improve, using Stage~4 at every power of the Frobenius, to quotients with denominators close to one. Then the weighted sum of the $\log d_p$ forces the primes with $d_p>1$, the \emph{poles}, into a set $X$ with $\#\{p\in X:p\le x\}\le x^c$ for some $c<1$. For $p\notin X$, the number $a_p=p^w\,\mathrm{tr}\,M(\mathrm{Frob}_p^{-1})=t_p-kp^w$ is the image of an element $b\in\cO_E$. The moderate heights of Stage~3, together with the term $kp^w$, bound its house by $\exp(p^\varepsilon)$ for every $\varepsilon>0$ and all large~$p$.

\end{sourcesketch}

\begin{sourcethm}[Integral forms of arithmetic representations are admissible]\label{ch3:src-global-dr}\novel{}
Assume the local statement of Chapter~\ref{ch:5} at $\ell$ (derived there from the local identity, Theorem~\ref{ch2:thm-local-identity}): every continuous multiplicative map $G_{\Q_\ell}\to M_d(\Z_\ell)$ that is not admissible admits the local obstruction data. Let $(E,\varpi,\cO)$ be an adic base at $\ell$, $\mathrm{bad}$ a finite set of primes, $w,m\ge0$ and $r\ge1$ integers, and $R$ an integral form of weight $w$ unramified outside $\mathrm{bad}$, of size $r$. Suppose $\varpi$ is associate in $\cO$ to $\ell^m$ with $m>0$. Then for every $\Z_\ell$-basis $b$ of $M_r(\cO)$ and every embedding $e:\Omega\to\Qlb$, the representation of $G_{\Q_\ell}$ obtained by restricting along $e$ the left multiplication action $g\mapsto[X\mapsto R(g)X]$ on $M_r(\cO)$, written in the basis $b$, is admissible (Definition~\ref{ch2:def-admissible}), that is, de Rham.
\end{sourcethm}
\leanref{GlobalDeRham.isAdmissible\_leftRep}

\noindent Combined with the local statement of Chapter~\ref{ch:5} and the existence of integral forms, this gives the theorem that arithmetic representations are de Rham (Chapter~\ref{ch:5}). No published theorem deduces de Rham-ness from arithmeticity in this generality.

\subsection{What tower transport is for}

The proof of Source Theorem~\ref{ch3:src-global-dr} argues by contradiction, since that hypothesis says something only about maps that are not admissible. Suppose the restriction $\sigma$ of the left multiplication action is not admissible. The local statement then provides, at every large precision $K$, Witt-vector data $\Psi_a,s_a,H_a,R'_a$ as in Theorem~\ref{ch2:thm-local-identity}, almost invariant under $G_{3K}$, whose matrices $M(g)$, $M'(g)$ agree on their first rows up to an explicit thin scalar and whose last rows differ by a leading term of exact order $(\chi(g)-1)^P$.

\emph{Tower transport} compares two such situations inside one algebraic structure: the source builds, from a Galois tower of number fields adapted to the global representation, two \emph{models} carrying a real-valued dimension, and shows that the dimension of the solution group of the equations $M(g)x=M'(g)y$ at an element $g$ close to the identity of the cyclotomic character is at most that at an element in a cyclotomic annulus. The integral form, and with it arithmeticity, enters through a change of variables that cancels the global Galois action.

The supporting machinery (towers with windows, level shifts, block graphs, far boxes and the dimension theory of the models) is single-use scaffolding. We do not reproduce it in full; the following sketch describes the main steps, the key constructions and estimates, and where each hypothesis is used.
\providecommand{\gal}{\mathrm{gal}}
\providecommand{\Ainf}{A_{\mathrm{inf}}}
\providecommand{\Reg}{\mathrm{Reg}}
\providecommand{\Near}{\mathrm{Near}}

\begin{sourcesketch}
We describe how the source proves Source Theorem~\ref{ch3:src-global-dr}, and how that theorem gives the de Rham property of arithmetic representations. The argument is long, and most of its objects belong to the source's own analytic framework (the towers of places and the ``models'' in which sizes of finite groups are compared). We name these objects by their role and state what each step produces. We do not reconstruct the framework.

\paragraph{0. Shape of the argument.} Fix the data of Source Theorem~\ref{ch3:src-global-dr}: an adic base $(E,\varpi,\cO)$ at $\ell$ with $\varpi$ associate to $\ell^m$, $m>0$; an integral form $R:\Gal(\Omega/\Q)\to M_r(\cO)$ of weight $w$ unramified outside $\mathrm{bad}$; a $\Z_\ell$-basis $b$ of $M_r(\cO)$, of cardinality $N=r^2[\cO:\Z_\ell]$; and an embedding $e:\Omega\to\Qlb$. Let $\sigma$ be the left multiplication representation $g\mapsto[X\mapsto R(g)X]$ written in the basis $b$, so $\sigma:\Gal(\Omega/\Q)\to\GL_N(\Z_\ell)$, and let $\sigma_e$ be its restriction to $G_{\Q_\ell}$ along~$e$. The proof is by contradiction. Suppose that $\sigma_e$ is not admissible. Then:
\begin{enumerate}[label=(\alph*)]
\item the local statement at~$\ell$ (the hypothesis of the theorem, proved in Chapter~\ref{ch:5} from the local identity) turns non-admissibility into \emph{local obstruction data} at every precision $K=mk$, $k\to\infty$: small elements of $\Ainf$ whose twisted Galois behaviour is controlled modulo $(p^K,[\,\cdot\,])$ (Step~4);
\item the integral form supplies \emph{far boxes}: inside each register $M_r(\cO/\varpi^k)$, a large subgroup that is stable under Galois translation and contains no element killed by a small power of~$\varpi$ (Step~3);
\item these are combined, in a model attached to a tower of places over~$\ell$ (Step~1), into a group of \emph{solutions}. The size of this group is computed in two incompatible ways. Near the identity of the cyclotomic character the obstruction data satisfy a congruence, so the solution group contains a whole far box and is \emph{large} (the source estimate). At Galois elements in a cyclotomic annulus the obstruction data have a ``thin'' shape, so the solution group is \emph{small} (the target estimate). A maximum principle for the tower (Step~2) transports the first estimate to the second region, at the cost of a negligible error (the test estimate).
\end{enumerate}
The two dimension bounds have the form ``$f(k)\le o(k)$ along an ultrafilter''. Combining them with the moving lemma gives $\varepsilon m\log\ell\cdot k\le o(k)$ for a fixed $\varepsilon>0$, which is absurd (Step~6).

\paragraph{1. The tower, its situations, and cyclotomic levels.} The source constructs, for the algebraically closed Galois extension $\Omega$ of $\Q$, a \emph{tower}. This consists of a compact metric group $K$ with a normalised Haar measure and a continuous surjection $\gal:K\to\Gal(\Omega/\Q)$. It carries a $\sigma$-finite measure space of \emph{places}~$v$, each with a prime $p(v)$ (the places over $p$ have total mass $\log p$) and a \emph{sheet} $\mathrm{sheet}(v)\in K$ whose image is a Frobenius at $p(v)$, together with a local kernel, a measure on the space $\R\times K$ of points $\varphi=(u,\text{sheet})$. The tower has rank zero and no bad primes. It realises every finite Galois subextension as a ``cover'' in the sense of the source's Chebotarev machinery, and it carries \emph{windows}. Concretely, the tower records the following. Almost every place $v$ over a prime $p$ has a local kernel that gives mass at least $1$ to the points of height $j\log p$ for each $j\ge1$. For every open normal subgroup $N$ of $\Gal(\Omega/\Q)$ the map $K\to\Gal(\Omega^N/\Q)$ realises the places as a cover for the Frobenius law of $\Omega^N$, with a kernel form bounding the test divisors. The depth of the set of places over an unramified $p$ whose sheet restricts to a given $g\in\Gal(F/\Q)$ is the Chebotarev depth of $(p,g)$ for the Galois number field $F\subset\Omega$. A \emph{window} attached to a number field $F$ and an embedding $F\to\overline\Q$ is a limit map along an ultrafilter on $\R$. It sends tame paths $u\mapsto x(u)$ in the filtration cone of $F$, built from digit profiles of integers of $F$, to filtrations in the tower's ground. The map sends the rescaled cone pairings $e^{-u}\langle y(u),x(u)\rangle_{\mathfrak p,\,se^u}$ to the pairings at depth $s$, and it is compatible with truncation, height bounds, local permutations and the register points of constants. Windows are what let the later steps read off finite register data (Steps~3 and~5) as points of the tower. The source obtains tower and windows together, in stages. It starts from a first ground that receives all places and carries windows, and passes to an iterated limit in which every Galois level of $\Omega$ has its curves, without losing the windows. It then treats the finitely many embeddings $e$ needed later one at a time. For each it passes to an extension of the ground in which places split, and builds there a \emph{pretower} for $e$, recording the arithmetic characters to be realised. Every later ground still carries the earlier pretowers, the windows and the level curves. A last extension makes the archimedean places available (``carries infinity''). Each pretower is completed to a tower from the level curves, and a common lifting of the primes makes the towers for the different embeddings live on the same sites. The limit constructions themselves are not reproduced here.

A \emph{situation} $s$ is an ultrafilter on $\N$ finer than the Fr\'echet filter, a sequence of heights $u_k$, scales $\delta_k$ with $e^{u_k-1-\sqrt k}\le\delta_k\le e^{u_k-1}$, and a sequence of bands of places over~$\ell$. Its \emph{scale} is the class of functions $f(k)=o(k)$ along the ultrafilter. For a situation the source builds \emph{models}. In a model, sequences of finite groups attached to points of the tower (``register points'') become definable groups with a \emph{dimension}, a value of a real sequence in $k$ taken modulo $o(k)$ (for instance, the far boxes of Step~3 have dimension $r^2\deg(D)\,k$). Dimensions add over exact sequences, and sizes are measured by pairings of register points at a given depth. Formally, a model for the situation $s$ assigns to every sequence $(A_k)$ of abelian groups an abelian group $\mathrm{El}(A)$ of ``elements'', functorially in homomorphisms $A_k\to B_k$. Exactness is preserved for sequences of moderate size: if $g\circ f$ is exact levelwise, elements killed by $g$ come from $f$. It also carries a class of \emph{definable} subgroups and a \emph{dimension} on them in an ordered field extending $\R$. The axioms are the ones used below. The image and kernel of a definable group under a map are definable, and $\dim X=\dim f(X)+\dim(X\cap\ker f)$. Intersections with preimages are definable. Inclusion gives a weak inequality of dimensions. To every sequence of register points $Z_k$ there is attached a subgroup $\mathrm{group}(Z)$, compatible with morphisms of register points. For a crude subgroup, that is, one cut out by $\iota_k:A_k\to B_k$, the preimage of $\mathrm{group}(Z)$ is definable of dimension equal to the class of $k\mapsto\langle\mathrm{noise}(\operatorname{im}\iota_k),Z_k\rangle_{s}+\log\#\ker\iota_k$, the pairing being taken at the depth of~$s$. For the argument below one needs the following sign rule for the real-linear map $V$ taking sequences to dimension values. With $\mathcal U$ the ultrafilter of the situation,
\[
 V(f)\le0\quad\Longleftrightarrow\quad
 \lim_{\mathcal U} f(k)/k\le0.
\]
Here the limit may be infinite. Equivalently, the positive part of $f$ is $o(k)$ when $V(f)\le0$. We use $f\le o(k)$ in precisely this sense. The construction of the models is omitted.

\emph{Comparing two models.} The scalar register at precision $mk$ has dimension $L=V(k\mapsto mk\log\ell)>0$. Divide each dimension by $L$ and take the standard part, the supremum of the real lower bounds. This exists for subgroups of $a$ registers since the quotient lies in $[0,a]$. The quotient differs from its standard part by less than every positive real number, so addition and weak inequalities survive this operation. For a pairing sequence $f$ giving such a dimension, the normalised dimension is
\[
 \operatorname{st}\bigl(V(f)/L\bigr)
 =\lim_{\mathcal U}\frac{f(k)}{mk\log\ell}.
\]
Indeed, compare $V(f)$ with $bL$ for each real $b$ by applying the sign rule to $f(k)-bmk\log\ell$ and its negative. Thus the original and raised models can use different ordered fields. They need only share the ultrafilter and the register size. An error of order $\sqrt k$ in comparing their pairings disappears after normalisation.

The Galois side enters through the \emph{cyclotomic levels}: the open subgroup $\mathrm{cyc}(a)$ of $\Gal(\Omega/\Q)$ of elements $\gamma$ with $\chi_\ell(\gamma)\equiv1\bmod\ell^a$, of index at most $\ell^a$, with $[\mathrm{cyc}(n):\mathrm{cyc}(n+i)]\le\ell^i$. Since $\chi_\ell(\mathrm{res}_e g)=\chi_\ell(g)$ for $g\in G_{\Q_\ell}$, the local condition ``$\|\chi(g)-1\|\le\ell^{-a}$'' of the obstruction data matches membership in $\mathrm{cyc}(a)$. By continuity of $\sigma$ (which holds because $R$ is continuous and $\varpi$-adically close to $1$ near the identity), for each $k$ there is an open normal subgroup $N_1(k)$ of index at most $\ell^{c\,mk}$ on which $\sigma\equiv1\bmod\ell^{mk}$.

\paragraph{2. The maximum principle.} This is the one place where the tower is used as more than bookkeeping. First, an \emph{Artin mass} estimate: there is $m_0\ge1$ such that for every $n\ge1$ and almost every place $v$ over~$\ell$, the local kernel at $v$ gives mass greater than $\ell^{-m_0}$ to the points of height $0$ whose sheet lies in the annulus $\mathrm{cyc}(n)\setminus\mathrm{cyc}(n+m_0)$. Second, a covering lemma (the ``cells''). For large $k$ there are finitely many elements $x$ in that annulus and sets $A_k(x)$ of places, covering at least half of the places over $\ell$, such that at each $v\in A_k(x)$ the kernel gives mass at least $\ell^{-m_0-i}$ to the coset $x\,\mathrm{cyc}(n+i)$, while its mass on points nontrivial on the level subgroups is at most polynomial in~$k$.

From these and a one-frequency estimate for regular families of register points, the source proves the following \emph{moving lemma}. There is $m_0$ such that, for any two regular families $y,w$ of register points along the tower and any sequences $n(k),i(k)$ with $1\le n$, $m_0\le i$ and the level of $y$ inside $\mathrm{cyc}(n+i)$, there are a situation $s$ (satisfying any prescribed generic property) and a constant $C$ with the following property. For all large $k$, every $\gamma\in K$ and every test point $u$, there are $j$ with $\gal(j)\in\mathrm{cyc}(n+i)$ and $x$ with $\gal(x)\in\mathrm{cyc}(n)\setminus\mathrm{cyc}(n+m_0)$ such that
\begin{multline*}
 \bigl\langle u,\ y_k(u_k+i\log\ell,\,j)+w_k(u_k+i\log\ell,\,\gamma)\bigr\rangle_{\text{depth }e^{u_k+i\log\ell-1}}\\
 \le\bigl\langle u,\ y_k(u_k+i\log\ell,\,x)+w_k(u_k+i\log\ell,\,\gamma)\bigr\rangle_{s}+C\|u\|.
\end{multline*}
In words, a pairing evaluated at a point deep inside the cyclotomic level, where the local congruences hold, is bounded by the same pairing at a point of the annulus, where the local data have their thin shape, up to an error linear in the size of the test point. The moving lemma is obtained from a \emph{one-frequency estimate}, which is the same inequality for a single coset: given a subgroup $J\subset K$ containing the preimage of the level $N(k)$, an element $x\notin J$, and masses $a\le c$ with $c\ge1$ such that at every place of a band $\mathcal V$ over~$\ell$ the local kernel gives mass at least $a$ to the height-zero points with sheet in $xJ$ and mass at most $c$ to the points nontrivial on $N(k)$, one has, for $0<\delta\le a/(c\,k^{C})$, all large heights $l$, every $\gamma$ and every $u$, elements $j,j'\in J$ with
\[
 \langle u,\ y_k(l,j)+w_k(l,\gamma)\rangle_{\text{depth }e^{l-1}}\le\langle u,\ y_k(l,xj')+w_k(l,\gamma)\rangle_{\text{depth }e^{l}\delta}+C\|u\|.
\]
Its proof has three steps. (a) \emph{Scaling.} Regularity of $y$ and $w$ gives an integer $A\ge1$ such that, for large $k$, the rescaled families $A^{-1}y_k$, $A^{-1}w_k$ are \emph{analytic} with constants $(1,k^{A})$ for the gauge on $\R\times K$ whose length is $(1+M_k)|u|$ plus $1$ off the preimage of $N(k)$. Analyticity packages a doubling constant for the gauge, a bounded family of ``curves'' carrying measures, and a regularity (modulus of continuity) statement along the tower. (b) \emph{Bridges.} For an analytic family the source's local maximum principle produces, at all large heights $l$, a \emph{bridge} from the filtrations $\{y(l,j):j\in J\}$ at depth $e^l\delta'$ to $\{y(l,xj):j\in J\}$ at depth $e^l\delta$. That is, means $m$ and $n$ over $\varepsilon$-neighbourhoods of the two sets, with $m\le n+\varepsilon\omega$ on their barycentres, and a bounded filtration $\Theta$ sandwiched between them after tensoring with any bounded $w$, up to a factor $1-\mathrm{val}(Z)$ with $\mathrm{val}(Z)<1$. The hypotheses are exactly the two mass conditions: the thin depth $\delta\le\vartheta(\varepsilon/M)^{C_0}a$ is paid for by the mass $a$ on the coset $xJ$, and $\vartheta c\le\delta'$ by the mass $c$ on the points nontrivial on the level. Inside the local principle the bridge is built from a compactly supported Lipschitz ``divisor'' on the points of the tower, a Schwarz-type source estimate at height~$l$, and the approximation of the family by far sections. Because a bridge also compares pairings at the two depths monotonically, it yields a \emph{move}, namely an inequality between the means of the coweights. Tensoring with the single point $w_k(l,\gamma)$, which moves to itself, and evaluating the means at actual points then produce the indices $j,j'$. (c) \emph{Unscaling.} Pairings are homogeneous under the rescaling $A^{-1}$ and the depth change $A$, and the errors $6(\varepsilon+\varepsilon)\|u\|$ of step~(b) become $C\|u\|$ with $C=AC_0+1+960A$. The moving lemma follows by applying the one-frequency estimate with $J$ the preimage of $\mathrm{cyc}(n+i)$, $x$ running over the cells, $a=\ell^{-m_0-i}$ and $c=k^{1+C'}$, and by choosing a generic situation whose bands of places lie in the cell sets $A_k(x)$ (possible because these cover at least half of the places over~$\ell$); the product $xj'$ again lies in the annulus.

The local maximum principle itself (divisors, Green functions, bump functions and the source estimate on the tower) is the source's analytic engine. We describe its route.

\emph{The local maximum principle.} The data are the gauge on $\R\times K$ (a left-invariant length with doubling constant $M$), a band $\mathcal V$ of places of positive finite mass, and an analytic family $y$ of bounded filtrations of the ground. Analyticity supplies a bounded family of \emph{curves}. For every height $d>0$ and every \emph{divisor} $D$ (a nonnegative, compactly supported, Lipschitz function on the points) the curves give a subgroup $S_d(D)$ of the ground with four properties.
\begin{enumerate}[label=(M\arabic*)]
\item $S_d(D\vee D')=S_d(D)\cap S_d(D')$.
\item The value of $S_d(D)$ is $\max(1-d^{-1}\!\int D,\,0)$. A divisor of larger mass cuts out a smaller subgroup.
\item \emph{Schwarz lemma.} If $E$ swallows $D$ relative to an off-diagonal test function $f$, then for large $d$ the reduction of $S_d(E)$ at the Green depth of $f$ is at most that of $S_d(D)$.
\item \emph{Contacts.} Put $G_E(x,v)=\mathrm{freq}(x)\int E(\varphi x)\,d\kappa_v(\varphi)$, the Green function built from the local kernels $\kappa_v$. For a thin bump $\xi$ at $x$, the contact between $S_d(L+E)$ and $S_d(L+\xi)$, multiplied by $d$, is $\int\xi$ times the size of the Green depth of $E$ at $x$, up to $\varepsilon\int\xi$. For disjoint $D$ and $E$, $d$ times the contact at depth $t$ times the band depth tends to $\int D(x)\int_{\mathcal V}G_E(x,v)\,dv$ as $t\to\infty$.
\end{enumerate}
These play the role, on the tower, of Riemann--Roch spaces $L(dD)$ and of the pairing of a divisor with a Green function. The bridge is then built in four steps.

(i) \emph{Layout.} The move hypothesis provides $\vartheta\in(0,1]$ and $a,c\ge0$ with $\delta\le\vartheta\theta a\,\mathrm{freq}(x)$ and $\vartheta c\,\mathrm{freq}(z)\le\delta'$. At every place of $\mathcal V$ the kernel gives mass at least $a$ to the $\theta$-neighbourhood of $J\cdot zx^{-1}$, and at most $c$ to the set $\Psi$ of points within $\frac14$ of an element of $J$ of length at least~$1$. Because lengths on $J$ are $0$ or at least~$1$, there is a finite set of representatives of $J$, pairwise at distance at least~$1$. The doubling constant gives a radius $\rho$ and a bump divisor $D$, of height $(1+\frac\tau4)\vartheta\sigma$ on the $(\rho+3\theta)$-neighbourhood of $Jx$ and supported in its $(\rho+4\theta)$-neighbourhood. At height $l$ one places bumps of height $\vartheta\sigma$ on the $\rho$-balls about the source points $(l,j)z$ and arranges them into a \emph{source}: a finite sequence of pieces $P_0,P_1,\dots$, centred at source points, with the support of each piece separated from the earlier ones by elements of~$\Psi$. Doubling gives $\int D\le(1+\tau)\int\sum_iP_i$. The Schwarz lemma (M3) shows that, for large $d$, the subgroup of the translate of $D$ to height $l$ lies below that of $\sum_iP_i$ at depth $A e^l\delta$ times the band. \emph{This is where the mass $a$ on the coset is used,} through $\delta\le\vartheta\theta a\,\mathrm{freq}(x)$.

(ii) \emph{Far sections.} For every compact set $B$ and divisor supported in $B$, at all large heights the source approximates $y$ on the translate of $B$, within $40\varepsilon$, by a bounded family $\eta$ whose means lie within $\omega$ of a common value. It also provides \emph{sections}. Build $D$ from $0$ by a path $0=D_0\le D_1\le\dots\le D_N=D$ of thin Lipschitz increments centred at points of the support of $D$. The sections are then subgroups $V$ of the tensor square lying in $S_d(E)\otimes1+1\otimes\eta_z(c-\omega)$ for every small bump $E$ at a point $z$ of $B$, with total shortfall along the path at most a prescribed $e^le$. The family $\eta$ is obtained from markings of $y$ on cells of the tower.

(iii) \emph{Two flags.} Fix a large $d$. The source gives a decreasing flag $E_i=S_d(P_0+\dots+P_{i-1})$, with $E_{i+1}=E_i\cap S_d(P_i)$ by (M1); the path gives a decreasing flag $X_j=S_d(D_j)$. Each flag defines a \emph{mean} on filtrations: the average of the filtrations at the centres, weighted by the drops of value $\mathrm{val}(X_j)-\mathrm{val}(X_{j+1})$. These are the means $m$ (over the source) and $n$ (over the target) of the bridge. An abstract lemma in the ground compares the two flags. Fix a length function on lattices, such as a covolume. Along the source flag it is bounded below by the value drops times the levels, minus the \emph{contacts} $\mathrm{contact}(E_i,S_d(P_i))$. Along the target flag it is bounded above by the value drops times the levels, plus the \emph{shortfalls} of the sections. The two ends are linked by the Schwarz comparison of (i) and by the degree inequality $R(\mathrm{val}\,E_n-\mathrm{val}\,X_N)\le\omega(1-\mathrm{val}\,E_n)$, which is a restatement of $\int D\le(1+\frac\omega R)\int\sum_iP_i$ via (M2). If the total contact is at most $\omega(1-\mathrm{val}\,E_n)$ times the size of $\delta'$, and the total shortfall is at most $\omega(1-\mathrm{val}\,E_n)$ times the size of $\delta$ (up to the factor $\lfloor2R/\omega\rfloor+1$), the lemma produces a bounded filtration $\Theta$ and the bridge inequality between $m$ and $n$ with error $9\omega$, with $Z=E_n\otimes1$ of value less than~$1$. The shortfall bound is (ii). For the contact bound, (M4) bounds $d$ times the contact of each new piece with the earlier ones by $\int P_i$ times $2F\vartheta\sigma c$ times the mass of~$\mathcal V$, where $F$ bounds the frequencies of the source points. The Green function at the new centre sees the earlier pieces only through kernel mass on~$\Psi$, because their supports are separated from it by elements of $\Psi$. \emph{This is where the mass $c$ on the points nontrivial on $J$ is used,} through $\vartheta c\,\mathrm{freq}(z)\le\delta'$.

(iv) \emph{Conclusion.} The means are over the $\varepsilon$-neighbourhoods of the two sets of filtrations. At the source points this holds because $\eta$ is $40\varepsilon$-close to $y$. At the points of the support of $D$, which lie within $r$ of $Jx$, it holds by the same approximation together with continuity of $y$ along the tower. The deeper clause of a bridge is the monotonicity of normalised pairings in the depth. The exponent $C$ of step~(b) is chosen so that $(\varepsilon/M)^C$ meets the thinness constraint of~(i) and the section constraint of~(ii).

\paragraph{3. Far boxes from the integral form.} Recall the integral form: $R$ is continuous, $R\equiv1\bmod\varpi^k$ near the identity for every $k$, $R$ is trivial on inertia outside $\mathrm{bad}$, some power of $\varpi$ times $M_r(\cO)$ lies in the $\cO$-span of the image of $R$, and at every good Frobenius $\varphi$ at $p\notin\mathrm{bad}$ the traces $\operatorname{tr}R(\varphi^i)$ are algebraic integers of $E$ with house at most $r\,p^{iw/2}$. The trace of $R$ is arithmetic of weight $w$ with exceptional set $\mathrm{bad}$. From these data the source constructs, for the tower, a family of \emph{far boxes}. For each admissible radius vector $D=(D_v)$ indexed by the infinite places of $E$ (``$D$ fits''), each level $k$ and each point $\varphi$ of the tower of height at least a starting height, there is a subgroup $\mathrm{Box}_D(k,\varphi)$ of the register $\Reg_k=M_r(\cO/\varpi^k)$. The family has the following properties:
\begin{enumerate}[label=(\roman*)]
\item \emph{dimension:} at the points of a situation, $\dim\mathrm{Box}_D=r^2\deg(D)\,k$ up to $o(k)$, where $\deg D=\sum_v2D_v$;
\item \emph{flatness:} translating the point by a sheet $g$ corresponds to applying $R(\gal g)$, so $R(\gal g)$ maps $\mathrm{Box}_D(\varphi\cdot g)$ into $\mathrm{Box}_D(\varphi)$;
\item \emph{nesting:} raising the height by $j\log\ell$ with $j\sim\varepsilon k$ lands inside the box of radius $D+\varepsilon\,\mathrm{growth}_w$, where $\mathrm{growth}_w$ is the radius increment dictated by the weight $w$, with $\deg\mathrm{growth}_w=\#\{\text{infinite places of }E\}\cdot w\log\ell$;
\item \emph{no small torsion:} for generic situations, if $e_k$ are nonnegative integers with $e_k/k\to\eta$ and $\eta u_\varpi+\deg D\le u_\varpi$, where $u_\varpi=\log|\cO/\varpi|$, multiplication by the sequence $\varpi^{e_k}$ is injective on the box in the model.
\end{enumerate}
Property~(iv) is the arithmetic heart of the integral form: the house bound $r\,p^{iw/2}$ on Frobenius traces is what makes small $\varpi$-power torsion impossible inside a box, and the weight $w$ enters only through $\mathrm{growth}_w$. The construction runs through the source's \emph{lattice representations}. Reducing $R$ modulo $\varpi^k$ gives matrices over $\cO/\varpi^k$ and open normal subgroups $N_R(k)=\ker(R\bmod\varpi^k)$. Their fixed fields are ramified only in $\mathrm{bad}$ and have degree at most $\#M_r(\cO/\varpi^k)$, so the bound of the logarithmic root discriminant by $\sum_{p\text{ ramified}}(\log p+\log\text{degree})$ gives $\log\mathrm{rd}\le\sum_{p\in\mathrm{bad}}(\log p+r^2\log|\cO/\varpi|)\,(k+1)$. The trace bound, conjugated by any sheet $\kappa$, says that at every place $v$ of the tower over a good prime $p$ the trace of $R(\gal(\kappa^{-1}\mathrm{sheet}(v)\kappa))$ is an integer $a\in\cO_E$ with $|\sigma(a)|\le r\,e^{(w/2)\log p}$ at the chosen infinite place~$\sigma$. From these two inputs the source builds a \emph{far structure}: for each $k$ and each readable modulus, a ``setting'' on the tower whose matrix is $R\bmod\varpi^k$, whose gauge is attached to the level $N_R(k+e)$, and whose far distance is $C\log(L(k+1))+C'=o(k)$. The setting produces register points $\eta(\varphi)$ which form a regular family with polynomial constants $k^{C}$. The box $\mathrm{Box}_D(k,\varphi)$ is the register point of this family cut at the radii $k D$, that is, matrices whose entries have archimedean size at most $e^{kD_v}$ at the place $v$, read at the point $\varphi$. Property~(iii) is the case where the radius grows by $\varepsilon\,\mathrm{growth}_w$, because moving up the tower by height $j\log q$ multiplies Frobenius traces by at most $q^{jw/2}$. The trace bound enters all of (ii)--(iv) through the far structure, which records that the traces along the tower are integers of $E$ of controlled size. Property~(iv) is then proved inside the models by a dimension count. At a point far above the starting height, the pairing of the box with the ``noise'' of the subgroup of registers divisible by $\varpi^{t}$ is small at the relevant depth. So the intersection of the box with that subgroup has dimension at most $0$, and a definable group of dimension at most $0$ in a model is zero. The consequence used below is the \emph{box injectivity lemma}. If $D$ and $D+\varepsilon\,\mathrm{growth}_w$ fit, the larger family is good, $i(k)\sim\varepsilon k$, and $\eta\cdot\log|\cO/\varpi|+\deg(D+\varepsilon\,\mathrm{growth}_w)\le\log|\cO/\varpi|$, then an element of the box at height $u_k+i\log\ell$ that is killed by $\ell^{t}$ with $t\le m\,e(k)$, $e(k)\sim\eta k$, is zero. The proof moves the element by $R(\gal\gamma)$ into the larger box at the base point, using flatness and nesting. There, property~(iv) and $\varpi\sim\ell^m$ force it to vanish.

The hypothesis $\varpi\sim\ell^m$ is used here and throughout to identify the register $\Reg_k=M_r(\cO/\varpi^k)$ with $(\Z/\ell^{mk})^N$ via the basis~$b$. Under this identification the action of $R(g)$ by left multiplication is the matrix $\sigma(g)\bmod\ell^{mk}$, and $r^2\log|\cO/\varpi|=N\,m\log\ell$.

\paragraph{4. Packs from the local obstruction.} The local statement at $\ell$ says the following. If a continuous $\rho:G_{\Q_\ell}\to M_d(\Z_\ell)$ is not admissible, then for every $C,m_0$ there are $P,Q$ and $\varepsilon_0\in(0,1/Q)$ with $Q>C$ such that for every large precision $K$, with $i=\lfloor\varepsilon_0K\rfloor$ and $\kappa=\lceil K^{1/3}\rceil$, there exist $n\ge1$ with $n+i\le K$ and small elements $\Psi_a\in M_d(\Ainf)$, $s_a\in\Ainf$, $h_a,R_a\in M_{(d+1)\times d}(\Ainf)$ ($0\le a\le P$) with two properties. (\emph{Invariance}) Each $\Psi_a$ is invariant under the $\rho$-twisted Galois action, and each $s_a$ under the Galois action, modulo the ideal $(p^K,[\,\cdot\,])$ of precision $K$, for $g$ with $\chi(g)\equiv1\bmod p^{3K}$. (\emph{Law}) For $g$ with $\chi(g)\equiv1\bmod p^n$, put $A=\sum_ah_a\cdot g(\Psi_a)$ and $A'=\sum_ag(s_a)R_a$. Then:
\begin{itemize}
\item the $d$ main rows of both $A$ and $A'$ are $p^{K-Qi}u$ times the identity, for a \emph{thin} element $u$ (a small element dividing $[p^{\flat\,1/p^{i+\kappa}}]$ modulo precision~$K$);
\item the extra row satisfies $A_{\mathrm{none}}\equiv A'_{\mathrm{none}}$ when $\chi(g)\equiv1\bmod p^{n+i}$, and $p^{Qi}(A_{\mathrm{none}}-A'_{\mathrm{none}})\equiv0$ always;
\item when $\chi(g)\not\equiv1\bmod p^{n+m_0}$, some integral combination $\sum_e(A_{\mathrm{none},e}-A'_{\mathrm{none},e})\omega_e$ equals $u'f$ with $u'$ thin and $f$ a small perturbation of $p^j$, where $j+(C+1)i\le K$.
\end{itemize}
The source applies this to $\rho=\sigma\circ\mathrm{res}_e$, with $C=r^2\,\#\{\text{infinite places of }E\}\,w$ and the $m_0$ of the maximum principle, at precisions $K=mk$. The only use of non-admissibility is to invoke the local statement. It then spreads the local data over the global group. For $\gamma\in\Gal(\Omega/\Q)$ it chooses $g_\gamma\in G_{\Q_\ell}$ with $\chi(g_\gamma)\equiv\chi_\ell(\gamma)\bmod\ell^{3K}$ and sets
\[
 \Psi(\gamma)_a=g_\gamma(\Psi_a)\cdot\sigma(\gamma),\qquad s(\gamma)_a=g_\gamma(s_a).
\]
The result is a \emph{pack} of precision $K$: a function on $\Gal(\Omega/\Q)$ which is locally constant modulo $K$ on cosets of $\{\nu:\chi(\nu)\equiv1\bmod\ell^{3K},\ \sigma(\nu)\equiv1\bmod\ell^K\}$, transforms under $\mathrm{res}_e(G_{\Q_\ell})$ by the Galois action on $\Ainf$, and has a finite set $S$ of auxiliary elements, each close to an integer. Writing $A(\gamma)=\big(\sum_ah_a\Psi(\gamma)_a\big)\sigma(\gamma)^{-1}$ and $A'(\gamma)=\sum_as(\gamma)_aR_a$, the pack \emph{obeys} the local law. This means a \emph{source law}, $A(\gamma)\equiv A'(\gamma)$ modulo precision $K$ whenever $\chi_\ell(\gamma)\equiv1\bmod\ell^{n+i}$, and a \emph{target law}, the thin shape above, with parameters $c=Qi$, $j_0=i+\kappa$, $t=(C+1)i$, whenever $\gamma$ lies in the annulus $\mathrm{cyc}(n)\setminus\mathrm{cyc}(n+m_0)$.

\paragraph{5. Graphs.} To compare the pack with the far boxes, the source realises the matrices $\Psi(\cdot)$ and $h$ of the pack as \emph{graphs} along the tower. It produces mild levels $N(k)\le\mathrm{cyc}(3mk)\cap N_1(k)$ and regular families of register points $y_k(\varphi)$, $w_k(\varphi)$ in registers $(\Z/\ell^{mk})^{n\sqcup m}$. For a generic situation there are, in addition, sheets $\tau_k$ with $\chi_\ell(\gal\tau_k)=1$, subrings $\cO_k\subset\Ainf$ containing the pack entries, the auxiliary set $S$, the precision ideal and the Teichm\"uller root $[p^{\flat\,1/p^{j_0}}]$, and, in every model, an action of $\cO_k$ by definable operators on the registers of level $mk$. With respect to these, membership of a vector in the group of $y_k(u_k,\gamma)$ means that its second block is the pack matrix $\Psi(\gal(\tau_k\gamma))$ applied to its first block, and similarly for $w$ with $h$. The operator attached to the Teichm\"uller root is injective as soon as $e^{u_k}/(\delta_k\ell^{j_0})\to0$. The construction has four steps. (a) \emph{Algebraic approximation.} The pack matrix $\Psi(\gamma)$ has small entries in $\Ainf$. Modulo the precision ideal of level $mk$ it is constant on cosets of an open normal subgroup $N_0(k)$ of index at most $\ell^{ck}$, and it is Galois-equivariant: $\Psi(\mathrm{res}_e(g)\gamma)\equiv g\cdot\Psi(\gamma)$ for $g$ in the decomposition group. Such an equivariant, locally constant function is approximated by a single matrix $B$ of Witt vectors over the algebraic integers $\cO_\Omega$, fixed by a smaller level $N(k)\le N_0(k)$ whose index is still at most exponential in $k$. The approximation means that $e(\gamma\cdot B)\equiv\Psi(\gamma)$ to half the precision, for every $\gamma$. The constant matrix $h$ is approximated in the same way by an algebraic matrix $B'$, and the chosen compatible system of $\ell$-power roots of $\ell$ is hit by an algebraic integer $z$ with $z^{\ell^{i}}=\ell$. (b) \emph{Bands and stacks.} From the windows of the tower the source obtains, for the ring of integers of a fixed field $\Omega^{N_1(k)}$, stacks of registers $W(u)$ over the heights $u$ and a finite cover of almost all places over $\ell$ by measurable sets. For a band $\mathcal V$ inside one of these sets there are a sheet $\tau$ with $\chi_\ell(\gal\tau)=1$ and an embedding $\theta$ of $\cO_{\Omega^{N_1(k)}}$ into $\cO_{\mathbb C_\ell}$ compatible with the band. Along $\theta$ the algebraic approximations of step~(a) become the pack data translated by $\tau$. (c) \emph{Rows.} The register point $y_k(\varphi)$ is the \emph{solution group} of the graph rows of $B(\gal(\mathrm{sheet}\,\varphi))$ in the stack at height $u(\varphi)$, that is, the group of pairs $(v,v')$ with $v'=Bv$, and $w_k$ is the same with $B'$. These families are regular because $B$ is fixed by the level $N(k)$, and their groups are crude because graph rows are free. The levels are mild by the index bounds. (d) \emph{Operators.} In a model, the subring $\cO_k\subset\Ainf$ consists of the elements that are admissible at precision $mk$ and are approximated through $\theta$ by some Witt vector over $\cO_{\Omega^{N_1(k)}}$. It contains the small pack entries, the auxiliary set $S$, the precision ideal and the Teichm\"uller root by construction. The source turns each element of $\cO_k$ into a definable operator on the registers of level $mk$. Membership in the graph-row group then becomes the displayed equation for the pack matrices, and the root operator is injective under the stated growth condition. Each $y_k(\varphi)$, $w_k(\varphi)$ gives a crude subgroup in every model, so dimensions of groups cut out by them are defined.

\paragraph{6. The solution group and the three estimates.} Fix a model of a situation $s$ and radii $D$, and put $\Gamma_k=\tau_k\gamma_k$. Using the graphs and the far boxes at the two points $(u_k,\gamma_k)$ and $(u_k,\tau_k^{-1})$, the source forms the \emph{solution group} $\mathrm{Sol}\subset\Reg\times\Reg$. It consists of the pairs $(\sigma(\Gamma_k)^{-1}\mu',\mu)$ with $\mu',\mu$ in the box at $(u_k,\tau_k^{-1})$ satisfying the linear system $\sum_a M_{t,a}\,\mu'_a=\sum_aM'_{t,a}\,\mu_a$ for all rows $t$. Here $M,M'$ are matrices over $\cO_k$ congruent modulo precision $mk$ to $A(\Gamma_k),A'(\Gamma_k)$. The dimension of $\mathrm{Sol}$ equals the pairing $\Pi_k$ of the test point with the sum of the four register points (two boxes and two graphs).

\emph{Why the same test works on both sheets.} We spell out the change of variables in the notation of Definition~\ref{ch5:def-datum}. At a fixed precision write $\rho$ for the global matrix action extending the local action $\sigma$, and $\lambda$ for the Galois image of $\tau_k\gamma_k$. Choose $g$ with the cyclotomic residue of $\lambda$ modulo $\ell^{3K}$. Such a local representative exists because the cyclotomic polynomial of order $\ell^{3K}$ shifted by $1$ is Eisenstein at $\ell$. Put
\[
 Y_a=g(\Psi_a)\sigma(g)^{-1}\rho(\lambda),
 \qquad b_a=g(s_a).
\]
These are well defined at precision $K$ by the invariance in the datum. The factor $\rho(\lambda)$ ensures equivariance. Indeed, on replacing $\lambda$ by $\mathrm{res}_e(t)\lambda$ we may take $tg$ as representative, and the factor $\sigma(t)^{-1}$ next to $\rho(\mathrm{res}_e(t))$ cancels. This gives $t(Y_a)$ and $t(b_a)$, as required in Step~5.

Use the two graphs of
\begin{align*}
 (x,(w_a)_a)&\longmapsto ((Y_ax)_a,(b_aw_a)_a),\\
 ((v_a)_a,y)&\longmapsto \Bigl(\sum_a H_av_a,(R_ay)_a\Bigr).
\end{align*}
Here $x,y,v_a$ have $d$ coordinates and $w_a$ has $d+1$. Identify $x,y$ with the first and second box vectors, identify the first list of outputs of the first graph with $(v_a)_a$ and the last list of the second with $(w_a)_a$, and equate the remaining single output to the sum of the remaining list. All these equations use only addition and equality, independently of $\lambda$. By the sheet action in both directions the first box is $\rho(\lambda)^{-1}B$ when the second is $B$. Substituting $x=\rho(\lambda)^{-1}X$ leaves
\[
 \sum_a H_aY_a\rho(\lambda)^{-1}X=\sum_a b_aR_ay,
 \qquad X,y\in B.
\]
This is $M(g)X=M'(g)y$. All auxiliary coordinates are uniquely recovered from $X,y$ by the graph equations, so projection and the change of variables preserve dimension. The moving lemma can therefore compare the two solution groups even though the entries of their matrices depend on the chosen sheets.

\emph{Source estimate.} If the source law holds at $\Gamma_k$, i.e.\ $A(\Gamma_k)\equiv A'(\Gamma_k)$, then every $(\sigma(\Gamma_k)^{-1}\mu,\mu)$ with $\mu$ in the box is a solution. Hence $\dim\mathrm{Sol}\ge\dim\mathrm{Box}_D=r^2\deg(D)k$, that is,
\[
 r^2\deg(D)\,k-\Pi_k^{\mathrm{source}}\le o(k).
\]

\emph{The two injectivity estimates.} The moving lemma gives a more precise choice of depth than the general bounds in Step~1. For some fixed integer $H\ge1$ the original depth is $\delta_k=e^{u_k}/k^H$ for all large $k$. At the raised height $U_k=u_k+i\log\ell$ this gives
\[
 \frac{e^{U_k}}{\delta_k\ell^{i+\kappa}}
 =\frac{k^H}{\ell^\kappa}\longrightarrow0
 \qquad(\kappa=\lceil(mk)^{1/3}\rceil).
\]
The general lower bound for $\delta_k$ alone would lose a factor $e^{\sqrt k}$ here. Step~5 now gives injectivity of the root operator and hence of each thin factor, since the product with its partner is the root operator.

For the box, use the radii chosen below. After sheet translation, nesting puts the raised box inside the original box of radius $D'=D+\varepsilon m\,\mathrm{growth}_w$, of degree $\varepsilon Q u_\varpi$. Take
\[
 e_k=\lceil(1-\varepsilon Q)k\rceil+Q .
\]
Then $me_k\ge mk-Q\lfloor\varepsilon mk\rfloor=mk-c$, and $(1-\varepsilon Q)u_\varpi+\deg D'=u_\varpi$. Thus Step~3(iv) applies at the endpoint. Since $\varpi$ is associated to $\ell^m$, any vector killed by $\ell^{mk-c}$ is killed by $\varpi^{e_k}$ and therefore vanishes.

\emph{Target estimate.} If the target law holds at $\Gamma_k$, the main rows of $M$ and $M'$ are both $\ell^{mk-c}$ times the thin element. Injectivity of the thin operator and box injectivity (Step~3, with $c=Qi$) then force $\mu'=\mu$. The solutions are the $\mu$ in the box annihilated by the extra row $\sum_a(M-M')_{\mathrm{none},a}\mu_a$. A row-reduction count gives
\[
 \dim\mathrm{Sol}+mk\log\ell\le N\,c\log\ell+\dim\ker F,
\]
where $F$ is the operator attached to $u'f$. Its kernel has dimension at most $j\log\ell$ (the operator $f$ is a small perturbation of $p^j$), and $j+t\le mk$. Altogether
\[
 \Pi_k^{\mathrm{target}}-\bigl(N\,c\,\log\ell-t\log\ell\bigr)\le o(k),\qquad c=Qi,\ t=(C+1)i,
\]
with $C=r^2\,\#\{\text{infinite places of }E\}\,w$ the constant of Step~4.

\emph{Test estimate.} Write $C_{\mathrm{mv}}$ for the constant of the moving lemma (Step~2). The norm of the test point $u$ is $o(k)$ along the situation, so $C_{\mathrm{mv}}\|u\|=o(k)$.

\emph{Assembly.} Apply the maximum principle of Step~2 to the families $y\oplus\mathrm{Box}$ and $w\oplus\mathrm{Box}$, with $n(k)$ from the packs and $i(k)=\lfloor\varepsilon mk\rfloor$. The generic conditions give the far threshold at $u_k$, goodness for the enlarged radii $D'$ at the original height, and the graphs. The two comparisons use the same sheet $\tau_k$. Fix the second point at $\tau_k^{-1}$ and use the test of Step~6. The moving principle selects $j_k$ deep in $\mathrm{cyc}(n+i)$ and $x_k$ in the annulus. Both pairs of points are evaluated at height $U_k=u_k+i\log\ell$. The source pairing uses depth $e^{U_k-1}$ and the target pairing retains depth $\delta_k$. The comparison reads
\[
 \Pi_k^{\mathrm{source}}(j_k)\le\Pi_k^{\mathrm{target}}(x_k)+C_{\mathrm{mv}}\|u\|.
\]
The graph equations see $\tau_kj_k$ and $\tau_kx_k$. Since $\chi_\ell(\gal\tau_k)=1$, these products retain the respective cyclotomic depths. Thus the source and target laws apply precisely at the arguments of the graph equations. The radii are chosen as
\begin{gather*}
 D=\varepsilon Q\cdot\log\varpi-\varepsilon m\cdot\mathrm{growth}_w,\\
 \deg D=\varepsilon Q\,u_\varpi-\varepsilon m\,\#\{\text{infinite places of }E\}\,w\log\ell,
\end{gather*}
where $u_\varpi=\log|\cO/\varpi|$. Then $D+\varepsilon m\,\mathrm{growth}_w=\varepsilon Q\log\varpi$ has degree $\varepsilon Qu_\varpi$. Elementary arithmetic shows that both radii fit. It uses $r^2u_\varpi=Nm\log\ell$, $\varepsilon Q<1$ and $C=r^2\,\#\{\text{infinite places}\}\,w<Q$, the last being the reason for the choice of $C$ in Step~4. It also gives
\[
 r^2\deg D=\varepsilon m\log\ell\,(QN-C)>0.
\]
Adding the three estimates, and using $i\le\varepsilon mk$,
\begin{multline*}
 \varepsilon m\log\ell\cdot k\;\le\;\bigl(r^2\deg D\,k-\Pi^{\mathrm{source}}_k\bigr)\\
 +\bigl(\Pi^{\mathrm{target}}_k-(NQi-(C+1)i)\log\ell\bigr)+C_{\mathrm{mv}}\|u\|\le o(k)
\end{multline*}
along the ultrafilter. Since $\varepsilon m\log\ell>0$, this is impossible. Hence $\sigma_e$ is admissible. To compare with Chapter~\ref{ch:5}, divide the estimates by $mk\log\ell$ and pass to standard parts. The moving error disappears by the test estimate, and $i/(mk)$ tends to $\varepsilon$. The source lower bound becomes $\varepsilon(NQ-C)$ and the target upper bound becomes $\varepsilon(NQ-C)-\varepsilon$. These are the bounds in the proof of Theorem~\ref{ch5:thm-de-rham}, with $N$ here playing the role of $d$ there. This comparison concerns the two counts for integral forms. Statement~T in that chapter assumes transport for a larger class of representations.

Thus the hypotheses enter as follows. \emph{Non-admissibility} enters only through the local statement, which produces the packs. The \emph{weight} $w$ and the \emph{Frobenius trace bounds} enter through the far boxes: their growth and the absence of small torsion. The restriction to \emph{unramified outside} $\mathrm{bad}$ is used only to make the trace of $R$ arithmetic, which the far boxes require. The \emph{step} $\varpi\sim\ell^m$ identifies the registers with $(\Z/\ell^{mk})^N$ and fixes the size identity $r^2u_\varpi=Nm\log\ell$. \emph{Continuity} gives the levels $N_1(k)$.

\paragraph{7. From admissible forms to de Rham representations.} Let $r_0:G_F\to\GL_n(\Qlb)$ be continuous and semisimple, with Frobenius polynomials at almost all primes having algebraic integer coefficients in a number field and roots pure of weight~$w$. Take $\Omega=\overline F$, which is algebraically closed and Galois over $\Q$, so that $G_F$ is an open subgroup of index $[F:\Q]$ in $\Gal(\Omega/\Q)$ via the inclusion $i$. The source calls a function $\tau$ on $\Gal(\Omega/\Q)$ \emph{arithmetic of weight $w$ on an open subgroup $H$} if there is a finite set $\mathrm{bad}$ of primes containing $\ell$ such that: $H$ contains the inertia groups at all primes outside $\mathrm{bad}$; $\tau$ vanishes off $H$ and restricts to a continuous trace on $H$; $\tau$ is invariant under right translation by inertia outside $\mathrm{bad}$; for a Frobenius $\varphi$ at a good prime $p$ and $i\ge0$ with $\varphi^i\in H$ the eigenvalues attached to $\tau(\varphi^i)$ are algebraic integers all of whose complex absolute values have square $p^{iw}$; and the values $\tau(\varphi^i)$ lie in one number field. The hypotheses on $r_0$ give exactly this for $\tau=\operatorname{tr} r_0$ extended by zero, with $H=i(G_F)$. The Frobenius polynomials give the traces and their rationality, and purity for a prime $\mathfrak p$ of residue degree $f$ over $p$ reads $|\alpha|=N\mathfrak p^{w/2}=p^{fw/2}$. To pass to $\Gal(\Omega/\Q)$ the source induces. Choose a transversal $y$ of $i(G_F)$ containing $1$ and let $\widetilde r=\operatorname{Ind}_{G_F}^{G_\Q}r_0$, realised on $\bigoplus_{y}\Qlb^n$. Its character is the induced character $\operatorname{ind}\tau$, which is again arithmetic of weight $w$, now with $H=\Gal(\Omega/\Q)$.

Two points in this reduction deserve attention. First, by Lemma~\ref{ch5:lem-operations}(b), $\widetilde r$ is semisimple. Write it as a direct sum of simple representations $Y$. Each $Y$ is arithmetic by Proposition~\ref{ch5:prop-constituents}, which uses Source Theorem~\ref{ch4:S5}. The eigenvalues of a summand inherit integrality and purity immediately, but the existence of a \emph{single} number field containing its traces as the prime varies is a separate input.

Second, evaluation at the identity coset gives a surjective $G_F$-map $\widetilde r\to r_0$. Its restrictions to the summands $Y$ have images that together span $r_0$. At each embedding into $\Qlb$, restrict the local action to the subgroup fixing the completion of $F$. Invariant periods for each $Y$ remain invariant under this subgroup, and their images under evaluation are invariant periods for $r_0$. Thus spanning for every $Y$ gives spanning for $r_0$.

Simple arithmetic representations of $\Gal(\Omega/\Q)$ admit integral forms $R$ over large adic bases, with a step $\varpi\sim\ell^m$ after passing to a power of the base. For every integral form the left multiplication representation in a $\Z_\ell$-basis is admissible, by the argument above applied at every embedding $e$. An admissible representation has a \emph{period matrix} over $\BdR$: an invertible matrix $M$ with $\sigma(g)\,g(M)=M$ for every $g$ in the decomposition group. To see how this supplies periods for $Y$, choose coordinates in which $R$ acts on $Y$ via the given embedding of the coefficient ring. For each $y\in Y$ the $\Q_\ell$-linear map
\[
 M_r(\cO)\otimes_{\Z_\ell}\Q_\ell\longrightarrow Y,\qquad X\longmapsto Xy
\]
intertwines left multiplication with the action on $Y$ and takes the identity to $y$. After tensoring over $\Q_\ell$ with $\BdR$, the columns of $M$ therefore map to invariant vectors whose span contains $1\otimes y$. Varying $y$ gives spanning for $Y$, and evaluation gives it for $r_0$. So $\BdR\otimes r_0$ is spanned by its invariants at every place above $\ell$, which is the de Rham property. This gives the source's route to Theorem~\ref{ch5:thm-de-rham}. Proposition~\ref{ch5:prop-integral} instead retains the whole induction in the reduction to integral matrices, so that this reduction needs no rationality theorem for summands.
\end{sourcesketch}
%%%% ---- end ch3/B4.tex ----

%%%% ---- begin ch3/B5.tex ----
\section{Local--global compatibility above \texorpdfstring{$\ell$}{l}}\label{ch3:sec-lgc}

Let $F$ be a number field. We say that \emph{cusp forms over $F$ induce exactly} if every unitary cuspidal automorphic representation $\pi$ of $\GL_r(\A_F)$, $r\ge1$, admits an \emph{exact induction to $\Q$}. This means that there is a unitary formal isobaric sum $\Sigma$ of cusps over $\Q$ whose parameter at each place of $\Q$ is the sum of the inductions of the local parameters of $\pi$ from all places of $F$ above it, as in Proposition~\ref{ch2:prop-wd}(iv). This is the transfer statement of Chapter~\ref{ch:4} for $F$ (exact automorphic induction to $\Q$).

Let $\ell$ be a prime, $\iota:\Qlb\to\C$ a field isomorphism and $w\ge0$ an integer. A continuous $\rho:G_F\to\GL_r(\Qlb)$ is \emph{attached with weight $w$ through $\iota$} to a unitary cusp $\pi$ of $\GL_r(\A_F)$ if $\rho$ is arithmetic of weight $w$ (purity and rationality of Frobenius traces at good places, with a finite bad set), and there is a compatible family of multisets $(Z_v)$ matching the $\iota$-transported geometric Frobenius traces of $\rho$ in weight $w$ (in the normalisation of Chapter~\ref{ch:9}), such that $\pi_v$ has Satake parameters $Z_v$ at all but finitely many places. For a local Weil--Deligne representation $V$ and a real number $x$, let $V\langle x\rangle$ denote the representation with every exponent shifted by $x$ (the source's shift of local parameters).

\begin{sourcethm}[Local--global compatibility above $\ell$ under exact induction]\label{ch3:src-lgc}\label{ch3:st-matches-above}\novel{}
Assume (B2)--(B6) of Section~\ref{ch3:sec-background}, the classical facts on elliptic curves over $\Q$ assumed in Source Theorem~\ref{ch5:S1}, and the following two inputs (together with (B2), these are the three borrowed results on which the statement rests). Over CM fields, continuous irreducible complex Artin representations of prime rank $q$, diagonal on the kernel of a homomorphism to a cyclic group of order $q$, have cusp forms matching arithmetic Frobenius spectra almost everywhere. For every abelian CM extension of $\Q$ assume induction and base change for cusp forms with the Satake and infinitesimal character rules of Theorem~\ref{ch4:thm-exact-transfers}(a),(b). Let $F\subset\overline\Q$ be a number field over which cusp forms induce exactly. Let $\ell$ be a prime, $\iota:\Qlb\cong\C$, $w\ge0$, $\pi$ a unitary cuspidal automorphic representation of $\GL_r(\A_F)$, and $\rho:G_F\to\GL_r(\Qlb)$ continuous, attached to $\pi$ with weight $w$ through $\iota$, and satisfying the Kummer condition on matrix coefficients at $\ell$ (Remark~\ref{ch2:rem-kummer}). Then at every finite place $v$ of $F$ of residue characteristic $\ell$:
\begin{enumerate}[label=(\alph*)]
\item $\rho|_{G_{F_v}}$ has a Weil--Deligne representation in Fontaine's sense (Section~\ref{ch2:sec-wd}); and
\item for every such Weil--Deligne representation $V$, the representation $(\iota_*V)\langle w/2\rangle$ is the local Langlands parameter of $\pi_v$ (Theorem~\ref{ch2:thm-llc}, unitary normalisation).
\end{enumerate}
\end{sourcethm}
\leanref{FontaineMazurTheory.InducesExactly.matchesAbove}

\begin{remark}[Reading the statement]\label{ch3:rem-lgc}
\begin{enumerate}[label=(\alph*)]
\item The source states the de Rham hypothesis in its Kummer form (Remark~\ref{ch2:rem-kummer}), which it proves to follow from de Rham-ness.
\item The shift by $w/2$ is by a real number: the weight-$w$ normalisation of the Galois side is moved to the unitary normalisation of the automorphic side. No rounding occurs.
\item The background packages enter as parameterless hypotheses of the source's statement; all are discharged by named theorems of the source, so the Source Theorem is used unconditionally, with the novelty status of (B4) and (B5) recorded in Remark~\ref{ch3:rem-background-status}.
\item The companion statement away from $\ell$ --- the same conclusion at places $v\nmid\ell$, with no de Rham hypothesis, the Weil--Deligne representation being Grothendieck's --- is proved by the source in the same module and is used together with this one in Chapter~\ref{ch:9}.
\end{enumerate}
\end{remark}

Published local--global compatibility at $\ell$ (Barnet-Lamb, Gee, Geraghty and Taylor \cite{BLGGT14}; Caraiani \cite{Car14}) concerns regular algebraic, polarised representations over CM or totally real fields. Source Theorem~\ref{ch3:src-lgc} makes no regularity or polarisation assumption, and applies to every field over which cusp forms induce exactly; this is why it is marked as source-novel.

\begin{sourcesketch}
The source reduces the statement over $F$ to the same statement over $\Q$, where it is clause~(i) of the local--global theorem at $p=\ell$. That rational theorem is proved by the method sketched after Source Theorem~\ref{ch8:st-local-global}, with Fontaine's Weil--Deligne module in place of Grothendieck's.

\emph{Step 1 (induction to $\Q$ and the Fontaine module).} Let $\sigma=\operatorname{Ind}_{G_F}^{G_\Q}\rho$, realised by block matrices indexed by the cosets $G_\Q/G_F$. Its matrix coefficients are translates of those of $\rho$. The Kummer condition therefore passes to $\sigma$, so $\sigma$ is \emph{admissible at $\ell$}: its matrix coefficients lie in the algebra generated by the continuous de Rham functions. For an admissible representation the source constructs a \emph{frame} and a \emph{basis}: a finite extension of $\Q_\ell$ and a period-ring basis over which the inertia action becomes unipotent. This produces a Weil--Deligne module with Frobenius, monodromy and a Weil group action, whose traces are partial traces of the period matrices. Projecting onto the block of the coset of $G_F$ attached to $v$ gives clause~(a) for~$\rho|_{G_{F_v}}$.

\emph{Step 2 (the rational case).} Over $\Q$ the parameters of unitary cuspidal representations tempered at every place form a complete system (Source Theorem~\ref{ch5:S3} and the remark after it). The argument of the sketch after Source Theorem~\ref{ch8:st-local-global} applies at $p=\ell$ with the following changes. The test representation is the Tate curve at $\ell$, read through its Kummer classes. The transport of eigenvalue multiplicities uses the Fontaine module of Step~1. The weight bounds for the Frobenius eigenvalues on the kernels of the monodromy operator are proved from the period ring. The conclusion: for every arithmetic admissible representation of $G_\Q$ matched almost everywhere by a parameter $P$ in the additive closure of the system, $P$ at $\ell$ has shifts of real part $0$, and its level-$k$ traces equal the normalised traces of Frobenius on the kernel of $N^k$ in the Fontaine module.

\emph{Step 3 (twists and Mackey).} Let $\chi$ be a character of finite order of $G_F$. Then $\chi\rho$ is attached to a twist $\pi\otimes\chi'$, which induces exactly to $\Q$ by hypothesis, with parameter $P_\chi$. Step~2 applied to $\operatorname{Ind}(\chi\rho)$ and $P_\chi$, together with the Mackey formula for the trace of an induced parameter, gives for every element $\varphi$ of degree $j>0$ of the decomposition group at~$\ell$
\[
 \operatorname{tr}P_\chi(\varphi)=\frac1{\ell^{jw/2}}\sum_{y\in G_\Q/G_F}\chi(y^{-1}\varphi y)\,t_y(\varphi),
\]
where $t_y$ is the partial trace of the Fontaine module on the block $y$. The same sum with $t_y$ replaced by $\iota$ of the local Langlands trace of $\pi$ at the place below $y$ is also $\operatorname{tr}P_\chi(\varphi)$, by exact induction of $\pi\otimes\chi'$.

\emph{Step 4 (separating the cosets).} The source proves that characters of finite order of $G_F$ separate the cosets. For $y\neq y'$ and any $\varphi$, there are elements $\varphi'$ arbitrarily close to $\varphi$, of the same degree, and a finite-order $\chi$ with $\chi(y^{-1}\varphi'y)\neq\chi(y'^{-1}\varphi'y')$. The local Langlands traces are locally constant in $\varphi$, and the partial traces $t_y$ are continuous. A linear-independence lemma for such families then gives equality of the individual terms: the Frobenius trace of the Fontaine module of $\rho|_{G_{F_v}}$ equals the trace of the local Langlands parameter of $\pi_v$ at every element of negative degree, after the normalisation $\ell^{jw/2}$.

\emph{Step 5 (parameters).} The source first proves, from exact induction and the temperedness of the rational parameters, that $\pi$ is tempered at every place, so $\pi_v$ is tempered. The weight bounds of Step~2 bound the eigenvalues of the Fontaine module. A Weil--Deligne representation satisfying these bounds whose traces agree with those of a tempered parameter on all elements of negative degree is that parameter after the shift by $w/2$. This gives~(b).
\end{sourcesketch}
\leanref{FontaineMazurTheory.InducesExactly.parameterTrace\_eq\_of\_twists, FontaineMazurTheory.Local.Parameters.IsComplete.matchesAtEll, FontaineMazurTheory.Local.Parameters.matchAtEll}
%%%% ---- end ch3/B5.tex ----

%%%% ---- begin ch3/B6.tex ----
\section{Local comparisons for matching pairs}\label{ch3:sec-comparisons}

\providecommand{\Ind}{\operatorname{Ind}}
\providecommand{\InfChar}{\operatorname{InfChar}}
\ifcsname hypothesis\endcsname\else\theoremstyle{bookthm}\newtheorem{hypothesis}[theorem]{Hypothesis}\fi

This section prepares the local--global compatibility theorem of Chapter~\ref{ch:9}. There a geometric representation and a cuspidal representation are known to match at almost all places, and one wants to compare them at every place. The source does this with three local comparisons, which we prove here. The first compares traces of Weil parts at a finite place. The second bounds Frobenius eigenvalues on the kernels of the powers of monodromy. The third compares Hodge--Tate exponents with archimedean exponents, and traces of complex conjugations with archimedean parameters. Each is reduced, by induction, twisting and tensor products, to a statement over $\Q$ or over a totally real or CM field. The statements over $\Q$ are taken from the source (Hypotheses~\ref{ch3:hyp-rtc} and~\ref{ch3:hyp-wq} below, whose provenance is described after them). The passage from $\Q$ to CM fields uses a labelling lemma and Hodge symmetry (Section~\ref{ch3:sub-hodge}).

\subsection{Pure pairs}

Fix an algebraic closure $\Qb$ of $\Q$ containing all number fields considered, a prime $\ell$ and a field isomorphism $\iota:\Qlb\to\C$. For a number field $F$ write $G_F=\Gal(\Qb/F)$ and $q_v$ for the residue cardinality at a finite place~$v$. \emph{Geometric} representations are as in Section~\ref{ch2:sec-periods}. For a geometric $R$ and an embedding $e:\Qb\to\Qlb$, $H_e(R)$ is its multiset of Hodge--Tate exponents at $e$ (Proposition~\ref{ch2:prop-geometric-wd}(c)); we write $g(x_j)=\chi_\ell(g)^{-a_j}x_j$, so these are \emph{inverse cyclotomic} exponents. For a cuspidal $\pi$ and an embedding $\phi:F\to\C$, the restriction to $\C^\times$ of the archimedean parameter of $\pi$ at $\phi$ is a sum of characters $(z/|z|)^l|z|^{2u}$ with $l\in\Z$, $u\in\C$; the multiset of the numbers $u+l/2$ is the \emph{infinitesimal character} $\InfChar(\pi,\phi)$, the numbers $l$ are the \emph{angular exponents} and the numbers $u$ the \emph{radial exponents}. For a finite sum $\Pi$ of cuspidal representations, $\InfChar(\Pi,\phi)$ is the union over the summands.

\begin{definition}\label{ch3:def-pure-pair}
Let $t\ge0$ be an integer. A \emph{pure pair of weight $t$ over $F$} is a pair $(S,\Pi)$, where $S$ is a nonzero semisimple geometric representation of $G_F$ over $\Qlb$ that is arithmetic of weight $t$ (Definition~\ref{ch5:def-arithmetic}), and $\Pi$ is a finite nonempty sum of unitary cuspidal representations over $F$ whose combined normalised Satake multiset at almost every finite $v$ is $Z_v(S)=\{\iota(\alpha)q_v^{-t/2}\}$, $\alpha$ running over the geometric Frobenius eigenvalues of $S$ at $v$. If $S$ is irreducible and $\Pi=\pi$ is cuspidal, we call $(S,\pi)$ a \emph{matching pair of weight $t$}.
\end{definition}

\begin{lemma}\label{ch3:lem-geometric-operations}
Let $F_0\subseteq F$ be number fields and $R$ a semisimple geometric representation of $G_F$, arithmetic of weight $t$.
\begin{enumerate}[label=(\alph*)]
\item $S=\Ind_{G_F}^{G_{F_0}}R$ is semisimple, geometric and arithmetic of weight $t$, with $Z_u(S)$ the union over $v\mid u$ of all $f(v/u)$-th roots of the members of $Z_v(R)$, for almost all $u$.
\item For an embedding $e:\Qb\to\Qlb$, $H_e(S)$ is the union of $H_{e'}(R)$ over embeddings $e'$, one for each extension of $e|_{F_0}$ to $F$, with $e'|_F$ equal to it; and $H_{e'}(R)$ depends only on $e'|_F$.
\item If $R'$ is semisimple geometric and $\psi$ is a character of finite order, then $R\otimes R'$ and $R\otimes\psi$ are semisimple and geometric; $H_e(R\otimes R')$ is the multiset of pairwise sums, and $H_e(R\otimes\psi)=H_e(R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are standard consequences of Clifford theory and Mackey's formula; we indicate the points used. Let $\Gamma'$ be the intersection of the conjugates of $G_F$ in $G_{F_0}$, open and normal; $S|_{\Gamma'}=\bigoplus_gR^g$, $R^g(x)=R(g^{-1}xg)$, over representatives $g$ of $G_{F_0}/G_F$.
(a) Semisimplicity follows from Clifford's theorem and averaging over $G_{F_0}/\Gamma'$. Almost all places are unramified, and de Rham-ness is insensitive to finite extensions, by Galois descent (Theorem~\ref{ch2:thm-fixedfield}). The arithmetic statements are Lemma~\ref{ch5:lem-operations}(b), whose proof applies verbatim to any $F_0$.
(b) The semilinear representation defined by $S$ at $e$ is the sum of those defined by $R$ at $e\circ g$, and the restrictions $(e\circ g)|_F$ run once over the extensions of $e|_{F_0}$. If $e'|_F=e''|_F$, then $e''=e'\circ\gamma$ with $\gamma\in G_F$, and $R(\gamma)$ identifies the exponents.
(c) Tensor products of semisimple representations in characteristic zero are semisimple, invariant bases and semilinear bases multiply, and a character of finite order is de Rham with exponent~$0$.
\end{proof}

\subsection{Traces of Weil parts}

\begin{hypothesis}[Rational trace comparison]\label{ch3:hyp-rtc}
Let $t\ge0$ and let $(S,\Pi)$ be a pure pair of weight $t$ over $\Q$ whose cuspidal summands are all tempered. Then at every prime $p$, including $p=\ell$, the trace of the Weil part of the Weil--Deligne module of $S$ at $p$, transported by $\iota$ and twisted by $\|\cdot\|^{t/2}$, equals the trace of the Weil part of the local parameter of $\Pi$ at $p$, at every element of positive geometric degree of $W_{\Q_p}$.
\end{hypothesis}

\noindent In the source this comparison is used inside the proofs of Source Theorem~\ref{ch3:st-matches-above} and of its companion away from $\ell$. It is not stated there as one result; it is supplied by lemmas about a system $\mathcal S$ as in Source Theorem~\ref{ch8:st-complete-params} (every irreducible arithmetic representation matches a member of $\mathcal S$ at almost all primes). These lemmas are applied to the system of parameters of \emph{tempered} unitary cuspidal representations over $\Q$, which the source shows to have this property. Each lemma concerns a representation $S$ of $G_\Q$, arithmetic of weight $t$, together with a finite sum $P$ of members of $\mathcal S$ whose traces match those of $S$ at almost all primes. Away from $\ell$, the source splits $S$ into irreducible constituents, each arithmetic of weight $t$, and matches each constituent with a member of $\mathcal S$. It applies clause~(i) of Source Theorem~\ref{ch8:st-complete-params} with $k$ so large that $M_k$ is the whole space, and adds the results. It then passes to the given $P$ by a further lemma: two finite sums of members of $\mathcal S$ that match the same $S$ at almost all primes have equal traces at every prime, at every element of positive degree. So no summand of $\Pi$ is assigned to a constituent of $S$. At $p=\ell$ the identity is proved directly for every such $P$, with the trace computed from a basis of the Weil--Deligne module of $S$ at $\ell$. The source's version thus covers exactly the pure pairs $(S,\Pi)$ whose cuspidal summands are all tempered, and Hypothesis~\ref{ch3:hyp-rtc} is stated with this condition. Where it is applied below, the cuspidal summands are unitary cuspidal representations over $\Q$, which are tempered by the Ramanujan bound of Chapter~\ref{ch:7} (Theorem~\ref{ch7:thm-ramanujan}); that bound is proved without any result of this section, so the forward reference is not circular.
\leanref{FontaineMazurTheory.Automorphy.CMFields.trace\_eq\_of\_belongs}
\leanref{FontaineMazurTheory.Automorphy.CMFields.Above.trace\_eq\_value}
\leanref{FontaineMazurTheory.Local.Parameters.IsComplete.trace\_eq}
\leanref{FontaineMazurTheory.Automorphy.CMFields.isComplete}

\begin{proposition}[Induced trace comparison]\label{ch3:prop-induced-trace}
Assume Hypothesis~\ref{ch3:hyp-rtc}. Let $(R,\pi)$ be a matching pair of weight $t$ over a number field $F$, of rank $n\ge1$, and let $p$ be a prime. For $v\mid p$ let $A_v$ be the Weil part of the Frobenius-semisimplified Weil--Deligne module of $R$ at $v$, transported by $\iota$ and twisted by $\|\cdot\|^{t/2}$, and $B_v$ the Weil part of the parameter of $\pi_v$. For every family $(\chi_v)_{v\mid p}$ of finite-order characters $\chi_v:F_v^\times\to\C^\times$, the representations
\[
 \bigoplus_{v\mid p}\Ind_{W_{F_v}}^{W_{\Q_p}}\bigl(A_v\otimes(\chi_v\circ r_{F_v})\bigr)\quad\text{and}\quad\bigoplus_{v\mid p}\Ind_{W_{F_v}}^{W_{\Q_p}}\bigl(B_v\otimes(\chi_v\circ r_{F_v})\bigr)
\]
have equal traces at every element of positive geometric degree, $r_{F_v}$ being the reciprocity map of Proposition~\ref{ch2:prop-reciprocity-maps}.
\end{proposition}

\noindent\emph{Depends on Source Theorems~\ref{ch3:st-matches-above} and~\ref{ch8:st-complete-params}, of which \novel: both; and on Theorems~\ref{ch4:thm-exact-transfers} and~\ref{ch7:thm-ramanujan} (the latter under Inputs A--E of Chapter~\ref{ch:7}).}

\begin{proof}
By the Grunwald--Wang theorem \cite[Ch.~X, Thm.~5]{AT09}, with no prescribed global order, there is a finite-order Hecke character $\psi$ of $F$ with $\psi_v=\chi_v$ for all $v\mid p$; by class field theory (uniformisers to geometric Frobenius) it is also a finite-order character of $G_F$, whose restriction to $W_{F_v}$ is $\chi_v\circ r_{F_v}$, valued in $\Qlb$ through $\iota^{-1}$.

Put $R'=R\otimes\psi$ and $\pi'=\pi\otimes(\psi\circ\det)$. The parameter of $\pi'$ at every place is that of $\pi$ tensored with $\psi$, and the Frobenius eigenvalues of $R'$ differ from those of $R$ by roots of unity, so $(R',\pi')$ is again a matching pair of weight $t$ (Lemma~\ref{ch3:lem-geometric-operations}(c)). Let $S=\Ind_{G_F}^{G_\Q}R'$; by Lemma~\ref{ch3:lem-geometric-operations}(a) it is semisimple, geometric and arithmetic of weight $t$. By Theorem~\ref{ch4:thm-exact-transfers}(a) there is a finite sum $\Pi$ of unitary cuspidal representations over $\Q$, each tempered by Theorem~\ref{ch7:thm-ramanujan}, whose parameter at every prime $u$ is $\bigoplus_{v\mid u}\Ind_{W_{F_v}}^{W_{\Q_u}}$ of the parameters of $\pi'_v$. At almost every $u$ these parameters are unramified, and induction from the unramified extension of degree $f$ replaces each Satake parameter by its $f$-th roots (Proposition~\ref{ch2:prop-spherical}(b)); so the combined Satake multiset of $\Pi$ at $u$ is $Z_u(S)$ by Lemma~\ref{ch3:lem-geometric-operations}(a). Hence $(S,\Pi)$ is a pure pair of weight $t$ over $\Q$, and Hypothesis~\ref{ch3:hyp-rtc} applies at $p$.

On the Galois side, by Mackey's formula $S|_{G_{\Q_p}}$ is $\bigoplus_{v\mid p}\Ind(R'|_{G_{F_v}})$. By Proposition~\ref{ch2:prop-wd}(ii), (iv), at every $x$ of nonzero degree the trace of the Weil part of the module of $S$ at $p$ is the sum over $v$ of the traces at $x$ of the inductions of the Weil parts of the modules of $R'$ at $v$, which are those of $R$ tensored with $\chi_v\circ r_{F_v}$. Twisting by $\|\cdot\|^{t/2}$ commutes with induction, since the norm of $W_{F_v}$ is the restriction of that of $W_{\Q_p}$. Frobenius semisimplification does not change traces at elements of nonzero degree (Proposition~\ref{ch2:prop-wd}(v)), and it commutes with twisting by a finite-order character, since the Jordan decomposition of $r(\Phi)\chi(\Phi)$ is $(s\chi(\Phi))u$. In the trace of an induction at $x$ only conjugates of $x$ of the same nonzero degree occur. On the automorphic side the Weil part of the parameter of $\Pi$ at $p$ is $\bigoplus_{v\mid p}\Ind(B_v\otimes(\chi_v\circ r_{F_v}))$. Hypothesis~\ref{ch3:hyp-rtc} equates the two traces.
\end{proof}

\subsection{A bound on Frobenius eigenvalues along monodromy}

\begin{proposition}[Local weight estimate]\label{ch3:prop-local-weight}
Let $(R,\pi)$ be a matching pair of weight $t$ over a number field $F$ and $v$ a finite place of $F$. In the Frobenius-semisimplified Weil--Deligne module $(r_v,N_v)$ of $R$ at $v$, transported by $\iota$, there is an element $x$ of geometric degree $d>0$ such that, for every integer $k\ge0$, every eigenvalue of $r_v(x)$ on $\ker N_v^{k+1}$ has absolute value at most $q_v^{d(t+k)/2}$.
\end{proposition}

\noindent\emph{Depends on the Source Theorems listed under Theorem~\ref{ch5:thm-weight-monodromy}.}

\begin{proof}
Let $p$ be the prime below $v$, $K=F_v$, $q=q_v$, and $S=\Ind_{G_F}^{G_\Q}R$; it is semisimple, geometric and arithmetic of weight $t$ (Lemma~\ref{ch3:lem-geometric-operations}(a)).

Let $(r,N)$ be the Weil--Deligne module of $S$ at $p$ (Proposition~\ref{ch2:prop-geometric-wd}(a)), before Frobenius semisimplification, transported by $\iota$, $\Phi$ a geometric Frobenius lift and $A=r(\Phi)$. By Theorem~\ref{ch5:thm-weight-monodromy} applied to $S$, the space is $\bigoplus_iV_i$, $V_i$ the sum of the generalised eigenspaces of $A$ for eigenvalues of absolute value $p^{(t+i)/2}$, and $N^i$ is injective on $V_i$ for $i\ge0$. Since $ANA^{-1}=p^{-1}N$, the operator $N$ maps $V_i$ into $V_{i-2}$, and $\ker N^{k+1}$, being $A$-stable, is the sum of its intersections with the $V_i$. For $i\ge k+1$ the map $N^{k+1}$ is injective on $V_i$. Hence every eigenvalue of $A$ on $\ker N^{k+1}$ has absolute value at most $p^{(t+k)/2}$.

Choose the decomposition group at $p$ inducing $v$. By Mackey's formula $R|_{G_K}$ is a direct summand of $S|_{G_K}$. By Proposition~\ref{ch2:prop-wd}(iii), (ii), the module of $R$ at $v$ is a direct summand of $(r|_{W_K},N)$, so $\ker N_v^{k+1}$ is isomorphic, as a $W_K$-representation, to a subspace of $\ker N^{k+1}$. Some power $\Phi^m$, $m>0$, lies in $W_K$; let $x=\Phi^m$ and $d>0$ its degree over $K$, so $p^m=q^d$. Every eigenvalue of $x$ on $\ker N_v^{k+1}$ has absolute value at most $p^{m(t+k)/2}=q^{d(t+k)/2}$. Frobenius semisimplification leaves $N_v$ unchanged and replaces the action of $x$ by its semisimple part, with the same eigenvalues (Proposition~\ref{ch2:prop-wd}(v)).
\end{proof}

\subsection{Hodge symmetry}\label{ch3:sub-hodge}

For finite multisets $A,A'$ of integers let $A\oplus A'$ be the multiset of pairwise sums and $A\sqcup A'$ the union.

\begin{lemma}[Tensor labelling]\label{ch3:lem-labelling}
Let $I$ be a finite nonempty set and $\mathcal R$ a set of pairs $(A,B)$ of functions from $I$ to finite multisets of integers, such that: (i) with $(A,B)$ and $(A',B')$, also $(i\mapsto A(i)\oplus A'(i),\ i\mapsto B(i)\oplus B'(i))$ lies in $\mathcal R$; (ii) $\bigsqcup_iA(i)=\bigsqcup_iB(i)$ for every $(A,B)\in\mathcal R$. Then for every $i\in I$ there is $j\in I$ with $A(i)=B(j)$ for \emph{all} $(A,B)\in\mathcal R$.
\end{lemma}

\begin{proof}
Put $P(A)=\sum_{a\in A}z^a\in\Z[z,z^{-1}]\subset\Q(z)$. Then $P$ determines $A$, $P(A\sqcup A')=P(A)+P(A')$ and $P(A\oplus A')=P(A)P(A')$. The families $(P(A(i)),P(B(i)))_i$ together with the identity form a commutative monoid $M$ under componentwise multiplication, by~(i), and $f_i$, $g_i$ (first and second components at $i$) are monoid homomorphisms $M\to\Q(z)$. By~(ii), $\sum_if_i=\sum_ig_i$ on $M$. By Dedekind's independence of distinct monoid homomorphisms into a field (the usual induction), each homomorphism occurs equally often among the $f_i$ and among the $g_j$. So for each $i$ there is $j$ with $f_i=g_j$, which is the claim.
\end{proof}

A \emph{complex conjugation} of $\Qb$ is the restriction of complex conjugation along an embedding $\Qb\to\C$; the complex conjugations form one conjugacy class of elements of order dividing~$2$ in $G_\Q$.

\begin{lemma}\label{ch3:lem-cm}
Let $F$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item A subfield $K\subseteq F$ is totally real or CM if and only if all complex conjugations agree on $K$. The compositum $D$ of all totally real and CM subfields of $F$ is totally real or CM.
\item The subgroup of $G_\Q$ generated by $G_F$ and all products $cc'$ of complex conjugations is $G_D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is the standard characterisation of totally real and CM fields by complex conjugations; homomorphisms agreeing on two subfields agree on their compositum. (b) The subgroup $H$ is open, hence $H=G_K$ for its fixed field $K\subseteq F$. For $x\in K$, $cc'(x)=x$ gives $c(x)=c'(x)$, so $K\subseteq D$ by~(a); conversely $H$ fixes $D$ by~(a).
\end{proof}

Hodge symmetry is deduced in the source from the existence of an \emph{angle function}. Let $T$ be an open normal subgroup of $G_\Q$ and $\mathcal A_T$ the class of nonzero semisimple geometric representations $V$ of $T$ that are arithmetic of some weight $w_V$. For $x\in G_\Q$ put $V^x(g)=V(x^{-1}gx)$. For a multiset $M$ of $n$ integers and $1\le k\le n$ let $M^{(k)}$ be the multiset of sums of its $k$-element sub-multisets.

\begin{hypothesis}[Angle functions with extreme bounds]\label{ch3:hyp-angles}
For every prime $\ell$, every open normal subgroup $T$ of $G_\Q$ and every finite set $\mathcal F$ of isomorphism classes in $\mathcal A_T$ there is a function $\Theta=\Theta_{\mathcal F}$ from isomorphism classes in $\mathcal A_T$ to finite multisets of integers such that, for $V,V'\in\mathcal A_T$: ($\Theta1$) $\Theta(V\oplus V')=\Theta(V)\sqcup\Theta(V')$ when $w_V=w_{V'}$; ($\Theta2$) $\Theta(V\otimes V')=\Theta(V)\oplus\Theta(V')$; ($\Theta3$) if $U$ is a nonzero semisimple geometric representation of $G_\Q$ arithmetic of weight $w$, then $\Theta(U|_T)=\{2a-w:a\in H_e(U)\}$ for every $e$; ($\Theta5$) $\Theta(V)$ has $\dim V$ elements; ($\Theta6$) $\Lambda^kV\in\mathcal A_T$ and $\Theta(\Lambda^kV)=\Theta(V)^{(k)}$ for $1\le k\le\dim V$; ($\Theta7$) if $V\in\mathcal F$, then for every complex conjugation $c$ and every $k'\in\Theta(V^c)$, $-k'\le\max\Theta(V)$ and $k'\le-\min\Theta(V)$.
\end{hypothesis}

\noindent The labels follow the source, which has no property ($\Theta4$) in this list. The source constructs $\Theta$ as a limit, along a maximal filter on the finite subsets of $\mathcal A_T$, of finite families of \emph{polarised tests}: one-dimensional characters of an open subgroup, pure of some weight $h$, with labels in $\{-h,-h+2,\dots,h\}$, for which an integrality criterion on twists $V\otimes\chi^N$ reads off the extreme angles of $V$ and of its conjugates. The tests are supplied by the compact trace model of Chapter~\ref{ch:6}. The limit function has properties ($\Theta1$), ($\Theta2$), ($\Theta5$) and ($\Theta6$) for all members of $\mathcal A_T$. Moreover, whenever an arithmetic representation of $G_\Q$ is matched by a member of the complete system of Source Theorem~\ref{ch8:st-complete-params}, the function agrees with the angles of that member; combined with invariance under restriction and the source's identification of those angles with Hodge--Tate exponents, this gives ($\Theta3$). The source proves the bound ($\Theta7$) only for a finite family of members of $\mathcal A_T$ fixed in advance, and the function it constructs depends on that family. The family the source uses consists of the exterior powers of the conjugates of one representation. Hypothesis~\ref{ch3:hyp-angles} is stated in this form: the bound ($\Theta7$) is required only on a finite family $\mathcal F$ given in advance, and $\Theta$ may depend on $\mathcal F$. In the proof of Theorem~\ref{ch3:thm-hodge-symmetry} below, $\mathcal F$ is the finite family of exterior powers of the conjugates of $R|_T$. Step~1 of that proof is the source's statement that $\Theta(V^{c\gamma})=-\Theta(V^\gamma)$ for every $\gamma\in G_\Q$.
\leanref{FontaineMazurTheory.Weights.exists\_isTensorial}
\leanref{FontaineMazurTheory.Weights.exists\_extremes}
\leanref{FontaineMazurTheory.Weights.exists\_symmetric\_angles}

\begin{theorem}[Hodge symmetry]\label{ch3:thm-hodge-symmetry}
Assume Hypothesis~\ref{ch3:hyp-angles}. Let $F$ be a number field and $R$ an irreducible geometric representation of $G_F$ that is arithmetic of weight $t$. Then $H_{e\circ c}(R)=\{t-a:a\in H_e(R)\}$ for every embedding $e:\Qb\to\Qlb$ and every complex conjugation $c$.
\end{theorem}

\noindent\emph{Depends on Source Theorem~\ref{ch6:st-compact-trace}\,\novel{} through Hypothesis~\ref{ch3:hyp-angles}.}

\begin{proof}
\emph{Step 1: $\Theta(V^c)=-\Theta(V)$ whenever $\Lambda^kV$ and $\Lambda^k(V^c)$ lie in $\mathcal F$ for $1\le k\le\dim V$.} For a multiset $M$ of $n$ integers in decreasing order $m_1\ge\dots\ge m_n$ put $\sigma_k(M)=m_1+\dots+m_k$; then $\sigma_k(M)=\max M^{(k)}$, $\min M^{(k)}=-\sigma_k(-M)$, and the $\sigma_k$ determine $M$. Let $V\in\mathcal A_T$ be such a representation, $M=\Theta(V)$, $M'=\Theta(V^c)$; $V^c\in\mathcal A_T$ has the same weight and dimension, $(V^c)^c=V$, and $(\Lambda^kV)^c=\Lambda^k(V^c)$. By ($\Theta6$) and ($\Theta7$) for $\Lambda^kV$: $\sigma_k(M')=\max M'^{(k)}\le-\min M^{(k)}=\sigma_k(-M)$. By ($\Theta7$) for $\Lambda^k(V^c)$, whose conjugate is $\Lambda^kV$: $\sigma_k(-M)=-\min M^{(k)}\le\max M'^{(k)}=\sigma_k(M')$. So $M'=-M$.

\emph{Step 2: conjugates and induction.} For $V\in\mathcal A_T$ and $x\in G_\Q$, $V^x\in\mathcal A_T$ with the same weight, its class depends on $xT$, $(V^y)^x=V^{xy}$, and $H_e(V^x)=H_{e\circ x}(V)$, because the element attached to $h$ by $e\circ x$ is $x^{-1}h_ex$. If $U=\Ind_T^{G_\Q}V$ and $X$ is a set of representatives of $G_\Q/T$, then $U|_T\cong\bigoplus_{x\in X}V^x$ and $H_e(U)=\bigsqcup_{x\in X}H_{e\circ x}(V)$ (Lemma~\ref{ch3:lem-geometric-operations}).

\emph{Step 3: labelling.} Let $T\subseteq G_F$ be the intersection of the conjugates of $G_F$, $X\ni1$ representatives of $G_\Q/T$, $\mathcal F$ the set of classes of $\Lambda^k\bigl((R|_T)^x\bigr)$ for $x\in G_\Q$ and $1\le k\le\dim R$, which is finite because the class of $(R|_T)^x$ depends only on $xT$, and $\Theta=\Theta_{\mathcal F}$ as in Hypothesis~\ref{ch3:hyp-angles}. (Here $R|_T\in\mathcal A_T$ by Step~4 below.) For $V\in\mathcal A_T$ put $A_V(x)=\{2a-w_V:a\in H_{e\circ x}(V)\}$ and $B_V(x)=\Theta(V^x)$. Tensor products add weights and exponents (Lemma~\ref{ch3:lem-geometric-operations}(c)) and ($\Theta2$) holds, so hypothesis~(i) of Lemma~\ref{ch3:lem-labelling} holds; by Step~2, ($\Theta3$) and ($\Theta1$), $\bigsqcup_xA_V(x)=\Theta(U|_T)=\bigsqcup_x\Theta(V^x)$, which is~(ii). Lemma~\ref{ch3:lem-labelling} gives $y\in X$ with
\[
 \{2a-w_V:a\in H_e(V)\}=\Theta(V^y)\qquad\text{for all }V\in\mathcal A_T.\tag{$*$}
\]
For a complex conjugation $c$, $c'=ycy^{-1}$ is one as well and $(V^c)^y=(V^y)^{c'}$. Now take $V=R|_T$. Since $(V^y)^{c'}=V^{c'y}$ and $\Lambda^k$ commutes with conjugation, Step~1 applies to $V^y$ and $c'$. Applying $(*)$ to $V^c$, Step~1 to $V^y$ and $c'$, and $(*)$ to $V$, we get $\{2a-w_V:a\in H_e(V^c)\}=-\Theta(V^y)=\{w_V-2a:a\in H_e(V)\}$, so $H_{e\circ c}(V)=H_e(V^c)=\{w_V-a:a\in H_e(V)\}$.

\emph{Step 4.} By Clifford's theorem $R|_T$ is semisimple; it is geometric and arithmetic of weight $t$ (Lemma~\ref{ch5:lem-operations}(a)), so $R|_T\in\mathcal A_T$, and $H_{e'}(R|_T)=H_{e'}(R)$ for every $e'$. The last paragraph of Step~3, for $V=R|_T$, gives the theorem.
\end{proof}

\begin{proposition}[Descent of Hodge--Tate exponents]\label{ch3:prop-descent}
Assume Hypothesis~\ref{ch3:hyp-angles}. Let $R$ be as in Theorem~\ref{ch3:thm-hodge-symmetry} and $D$ the compositum of the totally real and CM subfields of $F$. Then $H_e(R)$ depends only on $e|_D$.
\end{proposition}

\begin{proof}
The set of $\gamma\in G_\Q$ with $H_{e\circ\gamma}(R)=H_e(R)$ for all $e$ is a subgroup. It contains $G_F$ (Lemma~\ref{ch3:lem-geometric-operations}(b)) and every product $cc'$ of complex conjugations, because Theorem~\ref{ch3:thm-hodge-symmetry} applied twice gives $H_{e\circ cc'}=\{t-(t-a)\}=H_e$. By Lemma~\ref{ch3:lem-cm}(b) it contains $G_D$. If $e|_D=e'|_D$ then $e'=e\circ\gamma$ with $\gamma\in G_D$.
\end{proof}

\subsection{Weights at infinity}

\begin{hypothesis}[Weights and signs over $\Q$]\label{ch3:hyp-wq}
Let $(S,\Pi)$ be a pure pair of weight $t$ over $\Q$ whose cuspidal summands are all tempered. Then $\InfChar(\Pi,\infty)=\{t/2-a:a\in H_e(S)\}$ for every embedding $e:\Qb\to\Qlb$, and $\iota\operatorname{tr}S(c)=i^t\operatorname{tr}P_\infty(\Pi)(j)$ for every complex conjugation $c$, where $P_\infty(\Pi)$ is the archimedean parameter of $\Pi$, $j\in W_\R$ the standard lift of complex conjugation, and $i$ the square root of $-1$ with positive imaginary part.
\end{hypothesis}

\noindent In the source both halves are lemmas about the complete system of tempered cuspidal parameters over $\Q$ described after Hypothesis~\ref{ch3:hyp-rtc}. Each lemma concerns a finite sum $P$ of members of that system whose traces match those of a representation arithmetic of weight $t$ at almost all primes. The weight lemma is stated for a representation induced to $G_\Q$ from a number field. It equates the angles of $P$ with the union, over the embeddings of that field, of the Hodge--Tate exponents in the normalisation of clause~(ii) of Source Theorem~\ref{ch8:st-complete-params}. It therefore gives directly the identity of totals in the first step of the proof of Proposition~\ref{ch3:prop-weights-cm}. The sign lemma is the trace formula for complex conjugation of that clause, proved for every arithmetic representation rather than only for irreducible ones. As with Hypothesis~\ref{ch3:hyp-rtc}, the source's version covers exactly the pure pairs whose cuspidal summands are all tempered, and the hypothesis is stated with this condition. Where it is applied below, the summands are unitary cuspidal representations over $\Q$, tempered by Theorem~\ref{ch7:thm-ramanujan}.
\leanref{FontaineMazurTheory.Automorphy.CMFields.angles\_eq\_sum}
\leanref{FontaineMazurTheory.Local.Parameters.Belongs.trace\_conjugation}

We use algebraic Hecke characters and their $\ell$-adic realisations \cite[Ch.~II, \S\S2.5--2.6 and Ch.~III, Appendix, Theorem~2 and Proposition~6]{Ser68}. For a CM field $K$, an integer $w\ge0$ and nonnegative integers $n_\phi$, indexed by the embeddings $\phi:K\to\C$, with $n_\phi+n_{\bar\phi}=w$, there is a pure pair $(\chi_\ell,\chi)$ of weight $w$ over $K$ of rank one, $\chi$ a unitary Hecke character, with $H_e(\chi_\ell)=\{n_\phi\}$ and $\InfChar(\chi,\phi)=\{w/2-n_\phi\}$ whenever $\phi=\iota\circ e|_K$. To apply \cite[Proposition~2.1.1]{BG17}, take the differences $n_\phi-n_{\bar\phi}$ for one embedding from each conjugate pair. They all have the parity of $w$, and specifying the weight $w$ fixes the two exponents in each pair. Here $\chi_\ell$ realises the algebraic character of infinity type $(n_\phi)$ and $\chi$ is its unitary normalisation. At each place above $\ell$ the local character agrees on an open subgroup of units with its algebraic part. After a finite extension the norm of the unit group lies in that subgroup, so the restricted character is crystalline by Serre's abelian criterion \cite[\S2.2 and \S2.3, Corollary~2]{Ser79b} (the finite inertia action left after removing the algebraic part is trivial). Thus it is de Rham over the original field. To see integrality, raise a prime ideal away from the conductor and $\ell$ to a power making it principal in the ray class group. For an integral generator $a$ congruent to $1$ modulo the conductor, the corresponding power of the Frobenius value is $\prod_\phi\phi(a)^{n_\phi}$ under $\iota$, an algebraic integer. The conjugate-pair sums give the required absolute values under every embedding.

\begin{proposition}[Weights over totally real and CM fields]\label{ch3:prop-weights-cm}
Assume Hypothesis~\ref{ch3:hyp-wq}. Let $D$ be totally real or CM and $(S,\Pi)$ a pure pair of weight $t$ over $D$. Then $\InfChar(\Pi,\iota\circ e|_D)=\{t/2-a:a\in H_e(S)\}$ for every embedding $e:\Qb\to\Qlb$.
\end{proposition}

\noindent\emph{Depends on Source Theorem~\ref{ch8:st-complete-params}\,\novel{} through Hypothesis~\ref{ch3:hyp-wq}, and on Theorems~\ref{ch4:thm-exact-transfers} and~\ref{ch7:thm-ramanujan} (the latter under Inputs A--E of Chapter~\ref{ch:7}).}

\begin{proof}
For a geometric representation $S$ over a number field $K$ we may, by Lemma~\ref{ch3:lem-geometric-operations}(b), write $H_\phi(S)$ for $H_e(S)$, where $\iota\circ e|_K=\phi$.

\emph{Totals.} Let $K$ be a number field and $(S',\Pi')$ a pure pair of weight $t$ over $K$. Inducing $S'$ to $\Q$ and each summand of $\Pi'$ by Theorem~\ref{ch4:thm-exact-transfers}(a), the argument of the proof of Proposition~\ref{ch3:prop-induced-trace} gives a pure pair of weight $t$ over $\Q$, whose unitary cuspidal summands are tempered by Theorem~\ref{ch7:thm-ramanujan}; Hypothesis~\ref{ch3:hyp-wq}, the infinitesimal characters of inductions and Lemma~\ref{ch3:lem-geometric-operations}(b) give $\bigsqcup_\phi\InfChar(\Pi',\phi)=\bigsqcup_\phi\{t/2-a:a\in H_\phi(S')\}$, over all $\phi:K\to\C$. In particular all entries lie in $t/2+\Z$.

\emph{CM fields.} Let $K$ be CM and $\phi_0:K\to\C$. For a pure pair $\mathfrak p=(S',\Pi')$ of weight $t_{\mathfrak p}$ over $K$ put $A_{\mathfrak p}(\phi)=\{2z:z\in\InfChar(\Pi',\phi)\}$ and $B_{\mathfrak p}(\phi)=\{t_{\mathfrak p}-2a:a\in H_\phi(S')\}$. Tensor products of pure pairs (Lemma~\ref{ch3:lem-geometric-operations}(c) and Theorem~\ref{ch4:thm-exact-transfers}(c), the Satake parameters of a member of a pure pair having absolute value one almost everywhere) are pure pairs, with both $A$ and $B$ forming pairwise sums; the totals agree by the previous step. Lemma~\ref{ch3:lem-labelling} gives $\phi_1$ with $A_{\mathfrak p}(\phi_0)=B_{\mathfrak p}(\phi_1)$ for all $\mathfrak p$. Apply it to the Hecke pair with $w=2$, $n_{\phi_0}=2$, $n_{\bar\phi_0}=0$ and $n_\phi=1$ otherwise: $\{-2\}=A(\phi_0)=B(\phi_1)=\{2-2n_{\phi_1}\}$ forces $n_{\phi_1}=2$, so $\phi_1=\phi_0$. Hence $A_{\mathfrak p}(\phi_0)=B_{\mathfrak p}(\phi_0)$ for every pure pair.

\emph{Totally real fields.} If $D$ is totally real, let $K=D(\sqrt{-1})$, a CM field. Restrict $S$ to $G_K$ (semisimple by Clifford's theorem, with $H_e$ unchanged) and base change each summand of $\Pi$ by Theorem~\ref{ch4:thm-exact-transfers}(b); this is a pure pair of weight $t$ over $K$ whose infinitesimal character at $\iota\circ e|_K$ is that of $\Pi$ at $\iota\circ e|_D$. The CM case gives the claim.
\end{proof}

\subsection{The infinity tests}

\begin{proposition}[Infinity tests]\label{ch3:prop-infinity-tests}
Assume Hypotheses~\ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq}. Let $(R,\pi)$ be a matching pair of weight $t$ over a number field $F$, $H_e=H_e(R)$, $L_e$ the multiset of angular exponents of $\pi$ at $\iota\circ e|_F$, and $D$ the compositum of the totally real and CM subfields of $F$.
\begin{enumerate}[label=(\alph*)]
\item The radial exponents of $\pi$ are all zero, and $H_e$ depends only on $e|_D$.
\item Fix an embedding of $D$ and choose one $e$ for each of its extensions to $F$. For $j=1,2$ the union over these $e$ of the $j$-fold additive convolutions of $L_e$ equals the corresponding union for $t-2H_e$.
\item For every $a\in F^\times$,
\[
 \sum_{v\text{ real}}\operatorname{sign}(v(a))\,\iota\operatorname{tr}R(c_v)=i^t\sum_{v\text{ real}}\operatorname{sign}(v(a))\operatorname{tr}P_v(\pi)(j),
\]
where $c_v$ is a complex conjugation over $v$ and $P_v(\pi)$ the parameter of $\pi_v$.
\end{enumerate}
\end{proposition}

\noindent\emph{Depends on Source Theorems~\ref{ch8:st-complete-params} and~\ref{ch6:st-compact-trace}, of which \novel: both; on Theorems~\ref{ch4:thm-exact-transfers} and~\ref{ch7:thm-ramanujan} (the latter under Inputs A--E of Chapter~\ref{ch:7}).}

\begin{proof}
The dependence on $e|_D$ is Proposition~\ref{ch3:prop-descent}, and $D$ is totally real or CM by Lemma~\ref{ch3:lem-cm}(a).

\emph{Induction to $D$.} Let $(R_1,\Pi_1)$ be a pure pair of weight $t_1$ over $F$. Inducing to $G_D$ and inducing the summands of $\Pi_1$ by Theorem~\ref{ch4:thm-exact-transfers}(a) gives, as in the proof of Proposition~\ref{ch3:prop-induced-trace}, a pure pair over $D$. Proposition~\ref{ch3:prop-weights-cm} and Lemma~\ref{ch3:lem-geometric-operations}(b) give, for each embedding of $D$ and one $e$ for each extension to $F$,
\[
 \textstyle\bigsqcup_e\InfChar(\Pi_1,\iota\circ e|_F)=\bigsqcup_e\{t_1/2-a:a\in H_e(R_1)\}.\tag{$**$}
\]

\emph{(a) and $j=1$.} For $(R,\pi)$, $(**)$ shows that every entry $u+l/2$ is real, so every $u$ is real. By Theorem~\ref{ch7:thm-ramanujan} $\pi$ is tempered at the archimedean places, so its parameter there has bounded image \cite{Kna94}, which forces $\mathrm{Re}\,u=0$. So $u=0$, the entries are $l/2$, and doubling $(**)$ gives~(b) for $j=1$.

\emph{$j=2$.} Take $R_1=R\otimes R$, of weight $2t$, with exponents the pairwise sums (Lemma~\ref{ch3:lem-geometric-operations}(c)), and $\Pi_1$ the tensor transfer of $\pi$ with itself (Theorem~\ref{ch4:thm-exact-transfers}(c); the Satake parameters of $\pi$ have absolute value one almost everywhere), with infinitesimal character the pairwise sums $l/2+l'/2$. Doubling $(**)$ gives the sums $l+l'$ on one side and $(t-2a)+(t-2a')$ on the other.

\emph{(c).} Let $\psi$ be the quadratic character of $G_F$ cut out by $\sqrt a$, also a Hecke character of finite order; at a real $v$, $\psi(c_v)=\operatorname{sign}(v(a))$ and $\psi_v$ takes the value $\operatorname{sign}(v(a))$ at $j$. Then $(R\otimes\psi,\pi\otimes(\psi\circ\det))$ is a matching pair of weight $t$. Induce it to $\Q$ as in the proof of Proposition~\ref{ch3:prop-induced-trace}, obtaining a pure pair $(S,\Pi)$ over $\Q$ whose archimedean parameter is $\bigoplus_{v\mid\infty}\Ind_{W_{F_v}}^{W_\R}$ of the parameters of $\pi_v\otimes\psi_v$ (Theorem~\ref{ch4:thm-exact-transfers}(a)). For a complex conjugation $c$ of $\Qb$ the trace of $S(c)$ is the sum over the cosets $gG_F$ with $g^{-1}cg\in G_F$, which correspond to the real places $v$ of $F$, of $\operatorname{tr}(R\otimes\psi)(c_v)=\operatorname{sign}(v(a))\operatorname{tr}R(c_v)$. On the automorphic side the real places contribute $\operatorname{sign}(v(a))\operatorname{tr}P_v(\pi)(j)$, and the complex places contribute zero, their parameters being induced from $\C^\times$, which contains no conjugate of $j$. The sign clause of Hypothesis~\ref{ch3:hyp-wq} for $(S,\Pi)$ is~(c).
\end{proof}

\begin{remark}\label{ch3:rem-comparisons-use}
The three comparisons are used together in Chapter~\ref{ch:9}. Proposition~\ref{ch3:prop-induced-trace}, with characters of finite order as test functions, recovers the individual Weil traces at a place $v$ from traces of sums of inductions. Proposition~\ref{ch3:prop-local-weight} then pins down the monodromy. Proposition~\ref{ch3:prop-infinity-tests}, with $j=1,2$ and positivity, separates the embeddings above a fixed embedding of $D$, and the signed identities isolate each real place.
\end{remark}
%%%% ---- end ch3/B6.tex ----

\setcounter{chapter}{3}

%%%% ---- begin ch4/B1.tex ----
\chapter{Strong Artin and base change}\label{ch:4}

\begin{statusbox}
\emph{Proved here:} the detection of local parameters by twisted gamma factors (Proposition~\ref{ch4:prop-recovery}); exactness of the induction of Hecke characters (Theorem~\ref{ch4:thm-hecke-exact}) and of induction and base change in every rank (Theorem~\ref{ch4:thm-ind-bc}), given weak transfers; the strong Artin conjecture (Theorem~\ref{ch4:thm-strong-artin}), given exact induction of Hecke characters; the passage from tensor products at almost all places to all spherical places and infinity, and the vanishing of their shifts (Propositions~\ref{ch4:prop-tensor-places} and~\ref{ch4:prop-shifts}); the exact transfer theorem (Theorem~\ref{ch4:thm-exact-transfers}) from these; and base change to a place of principal series type (Proposition~\ref{ch4:prop-principal-series}); the varying-prime lemma of the weak induction to $\Q$ (Lemma~\ref{ch4:lem-varying-prime}) and the last step of that induction, which removes the auxiliary twists (Proposition~\ref{ch4:prop-varying-prime}); the construction of shifted base changes under the restricted converse, exchange and analytic hypotheses (Proposition~\ref{ch4:prop-restricted}) and the removal of shifts and padding from weak base changes (Lemma~\ref{ch4:lem-unshift}); the construction of the auxiliary CM fields adapted to a large prime (Proposition~\ref{ch4:prop-cm-fields}); the descent through independently ramified cyclic towers used for the density theorem (Proposition~\ref{ch4:prop-tower-descent}).
\emph{Taken from the formal source:} weak induction and base change between any two number fields (Source Theorem~\ref{ch4:st-weak})\,\novel; the density theorem behind it (\ref{ch4:st-density})\,\novel; tensor products over fields soluble over a totally real field (\ref{ch4:st-tensor-soluble})\,\novel\ and over every number field (\ref{ch4:st-tensor-all})\,\novel; the parahoric tensor transfer (\ref{ch4:st-parahoric})\,\novel; exact tensor products at principal series places (\ref{ch4:st-principal-series})\,\novel; constituents of arithmetic traces (\ref{ch4:S5})\,\novel.
\emph{Taken from other chapters:} Ramanujan at spherical places (Theorem~\ref{ch7:thm-main}), for the tensor clause only.
\emph{Cited:} the local Langlands correspondence; the analytic theory of Rankin--Selberg $L$-functions; the classification of generic unitary representations; Brauer induction; Henniart's local converse theorem and the stability theorem of Deligne and Henniart, through Proposition~\ref{ch2:prop-constants}; Pontryagin duality; the theorem of Grunwald and Wang; Chebotarev's density theorem.
\end{statusbox}
Let $K/F$ be a finite extension of number fields. On the Galois side two operations connect the representations of $G_F$ with those of~$G_K$: restriction and induction. Langlands' principle of functoriality predicts that both have counterparts for automorphic representations, called \emph{base change} and \emph{automorphic induction}. For cyclic extensions of prime degree they were constructed by Arthur and Clozel \cite{AC89}, by a comparison of trace formulas, and by iteration one reaches soluble extensions. When the Galois closure of $K/F$ is not soluble there is no chain of cyclic steps, and the trace formula gives no direct access.

This chapter describes how the two operations are obtained for \emph{all} finite extensions of number fields, and with them a third one, the tensor product with a factor that is tempered almost everywhere. These statements together form the exact transfer theorem, Theorem~\ref{ch4:thm-exact-transfers}. It is the first input of Chapter~\ref{ch:10}, and every later chapter of the automorphic part of the book uses it. Its most visible consequence is the strong Artin conjecture over every number field (Theorem~\ref{ch4:thm-strong-artin}): every irreducible complex representation of $G_F$ is attached to a cuspidal automorphic representation, with agreement of local parameters at every place.

The chapter has one source of depth and a good deal of structure around it. The source of depth is the existence of \emph{weak} transfers between arbitrary number fields, that is, of transfers whose Satake parameters are correct at almost all places. This is a theorem of the source (Source Theorem~\ref{ch4:st-weak}), and it is new. The idea of its proof is to work with a varying auxiliary prime~$p$. For each large $p$ one finds an abelian extension of $\Q$, depending on~$p$, over which the desired induction can be constructed. The result is a collection of partial answers, each correct only on certain powers of Frobenius. An elementary argument on exponential polynomials then shows that, as $p$ varies, the partial answers have a common solution. The existence of the abelian extensions rests in turn on a density theorem (Source Theorem~\ref{ch4:st-density}) which says that a positive proportion of all conjugate self-dual cusp forms of a given large level admit base change along non-soluble towers. We state both theorems and describe the architecture of their proofs in Section~\ref{ch4:sec-weak}.

The structure around this core is proved in the text, and it is mostly classical in spirit. A weak transfer is pinned down at the remaining places by its twisted $L$-functions: two families of local parameters that agree at almost all places and satisfy functional equations of the same shape have the same gamma factors, up to exponentials, at each remaining place. We show in Section~\ref{ch4:sec-local} that gamma factors, twisted by enough test representations, determine a local parameter completely, monodromy included. The supply of test representations comes from Hecke characters of extensions, and so the first step is to make the induction of Hecke characters exact (Section~\ref{ch4:sec-hecke}). This step is more delicate than the others, because no test representations are available yet; it uses the integrality of the representation ring and a local converse theorem. Once it is done, exact induction and base change in all ranks follow (Section~\ref{ch4:sec-exact}), and so does the strong Artin conjecture, by Brauer's theorem and the orthogonality of cusp forms (Section~\ref{ch4:sec-artin}).

Tensor products are treated in Section~\ref{ch4:sec-tensor}. Here the source argues in an unexpected order. It constructs tensor products directly only over number fields that are soluble over a totally real field. Over a general field $K$ it deduces them from induction and base change: one induces to~$\Q$, multiplies there, returns to the Galois closure of~$K$ and descends. So the tensor clause of the transfer theorem is a consequence of the other two. We show moreover that only the existence of the tensor product at almost all places need be taken from the source. The correct behaviour at every unramified place and at infinity, and the absence of non-unitary twists, can be proved by $L$-function arguments. The last two sections contain finer results at ramified places, needed for the Ramanujan bound of Chapter~\ref{ch:7}, and a theorem on constituents of arithmetic representations that is used throughout Chapter~\ref{ch:5}.

\section{The transfer theorems}\label{ch4:sec-statements}

\subsection{Conventions}

Number fields are finite extensions of~$\Q$ inside one algebraic closure. For a number field $F$ and a place $v$ we write $F_v$ for the completion, $W_{F_v}$ for its Weil group and, if $v$ is finite, $q_v$ for the residue cardinality. We use $W_\C=\C^\times$ and $W_\R=\C^\times\cup j\C^\times$, with $j^2=-1$ and $jzj^{-1}=\bar z$. The character $|\cdot|$ of $W_{F_v}$ is the one corresponding to the normalised absolute value. At a finite place it takes the value $q_v^{-1}$ on geometric Frobenius elements, and we fix one such element~$\Phi_v$.

A \emph{cusp} over $F$ is a unitary cuspidal automorphic representation $\pi$ of $\GL_m(\A_F)$ for some $m\ge1$, its \emph{rank}. Cusps of rank one are the unitary Hecke characters. For a cusp $\pi$ and a place $v$ we write $P(\pi)_v$ for the local parameter of~$\pi_v$ in the normalised local Langlands correspondence of Section~\ref{ch2:sec-llc}: a Frobenius-semisimple Weil--Deligne representation at a finite place, a semisimple representation of the Weil group at an archimedean one \cite{HT01,Hen00,Kud94,Kna94}. A \emph{list} is a nonempty finite family of cusps, with repetitions allowed. Its rank is the sum of the ranks of its members, and its parameter $P(X)_v$ is the direct sum of theirs. In the language of Chapter~\ref{ch:10}, a list is an isobaric sum of unitary cuspidal representations. A \emph{shifted list} is a finite family of pairs $(\sigma_i,x_i)$ of cusps and real numbers, and it stands for the sum of the $\sigma_i\otimes|\det|^{x_i}$. Its parameter is $\bigoplus_iP(\sigma_i)_v\otimes|\cdot|^{x_i}$.

If $\pi_v$ is spherical, its Satake multiset $c_v(\pi)$ consists of the eigenvalues of $\Phi_v$ on $P(\pi)_v$. Conversely, $\pi_v$ is spherical if its parameter is trivial on inertia with zero monodromy; see Section~\ref{ch2:sec-llc}. A shifted list \emph{has Satake data} at $v$ if all its members are spherical there, and its Satake multiset is then the union of the multisets $q_v^{-x_i}c_v(\sigma_i)$. Twisting by $|\det|^x$ multiplies Satake parameters by $q_v^{-x}$.

Let $\tau:F\to\C$ be an embedding and $v$ its place. Restricted to $\C^\times\subset W_{F_v}$, the group being identified through~$\tau$, the parameter of $\pi_v$ is a sum of characters $z^{p}\bar z^{q}=(z/|z|)^{p-q}|z|^{p+q}$ with $p-q\in\Z$. The multiset of the first exponents $p$ is the \emph{infinitesimal character} of $\pi$ at~$\tau$. Passing to $\bar\tau$ exchanges $p$ and~$q$.

For a finite extension $K/F$ and a place $w$ of $K$ above $v$ we embed $K_w$ in the algebraic closure of~$F_v$, so that $W_{K_w}$ is a subgroup of finite index in $W_{F_v}$. If $Y=(Y_w)$ is a family of local parameters over~$K$, its \emph{induction} is the family
\begin{equation}\label{ch4:eq-J}
 (JY)_v=\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{F_v}}Y_w
\end{equation}
over~$F$; if $X$ is a family over $F$, its \emph{restriction} is $(RX)_w=X_v|_{W_{K_w}}$ for $w\mid v$. Monodromy operators are induced and retained, respectively. We write $f(w/v)$ for the residue degree.

\subsection{The theorems}

\begin{theorem}[Exact transfers]\label{ch4:thm-exact-transfers}
Let $K/F$ be a finite extension of number fields and $n,m\ge1$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Induction.)} For every cusp $\pi$ of rank $n$ over $K$ there is a list $I(\pi)$ over $F$, of rank $n[K:F]$, with $P(I(\pi))_v\cong(JP(\pi))_v$ at every place $v$ of~$F$, finite or archimedean. If $v$ is finite, unramified in~$K$, and $\pi$ is spherical at every $w\mid v$, then $I(\pi)$ has Satake data at $v$, equal to the union over $w\mid v$ of all $f(w/v)$-th roots of the members of $c_w(\pi)$. At each embedding $\tau$ of $F$ the infinitesimal character of $I(\pi)$ is the union of those of $\pi$ at the embeddings of $K$ extending~$\tau$.
\item \emph{(Base change.)} For every cusp $\pi$ of rank $n$ over $F$ there is a list $B(\pi)$ over $K$, of rank~$n$, with $P(B(\pi))_w\cong(RP(\pi))_w$ at every place $w$ of~$K$. If $\pi$ is spherical at the finite place $v$ and $w\mid v$, then $B(\pi)$ has Satake data at $w$, equal to $\{\alpha^{f(w/v)}:\alpha\in c_v(\pi)\}$. At each embedding $t$ of $K$ the infinitesimal character of $B(\pi)$ is that of $\pi$ at~$t|_F$.
\item \emph{(Tensor product.)} Let $\pi$ and $\pi'$ be cusps over $F$ of ranks $n$ and~$m$, and suppose that almost all Satake parameters of $\pi$ have modulus one. Then there is a list $\pi\boxtimes\pi'$ over~$F$, of rank $nm$, with the following properties. At every finite place $v$ at which $\pi$ and $\pi'$ are spherical it has Satake data, equal to $\{\alpha\alpha':\alpha\in c_v(\pi),\ \alpha'\in c_v(\pi')\}$. At every embedding of $F$ its infinitesimal character is the multiset of sums $p+p'$ of the members of those of $\pi$ and~$\pi'$.
\end{enumerate}
All multisets are counted with multiplicity, and no real shifts occur.
\end{theorem}

\noindent\emph{Depends on Source Theorems~\ref{ch4:st-weak} and~\ref{ch4:st-density} for {\rm(a)} and {\rm(b)}, and in addition on Source Theorems~\ref{ch4:st-tensor-soluble} and~\ref{ch4:st-tensor-all} and Theorem~\ref{ch7:thm-main} for {\rm(c)}; of which \novel: all the Source Theorems named.}

\medskip
This is the statement used as Input~\ref{ch10:input-transfers} in Chapter~\ref{ch:10}. By strong multiplicity one (Input~\ref{ch10:input-uniqueness}) the three lists are determined by their Satake data at almost all places, so they depend only on~$\pi$ (and~$\pi'$). Parts (a) and~(b) say more than is usually asked of a functorial transfer: the local parameters are correct at \emph{every} place, including the ramified places and their monodromy operators. Part~(c) makes no such claim at ramified places. A partial result in that direction is Source Theorem~\ref{ch4:st-principal-series}.

\begin{theorem}[Strong Artin conjecture]\label{ch4:thm-strong-artin}
Let $F$ be a number field and $\rho:G_F\to\GL_n(\C)$, $n\ge1$, a continuous irreducible representation. There is a cusp $\pi$ over $F$ of rank~$n$, unique up to isomorphism, such that $P(\pi)_v\cong\rho|_{W_{F_v}}$ at every place $v$ of~$F$. It is tempered at every place, and it is spherical exactly at the finite places where $\rho$ is unramified. In particular, if $\rho$ is not trivial, its completed Artin $L$-function is entire.
\end{theorem}

\noindent\emph{Depends on Source Theorems~\ref{ch4:st-weak} and~\ref{ch4:st-density}, of which \novel: both.}

\medskip
No hypothesis of solubility is made on the image of~$\rho$. The theorem is used in Chapter~\ref{ch:11}.

\subsection{The order of the argument}

Since several of the implications below run in directions that may look circular, we list them. An arrow means that the left side is used to prove the right side.
\begin{align*}
&\text{density (\ref{ch4:st-density})}\ \Longrightarrow\ \text{weak induction and base change (\ref{ch4:st-weak})}\\
&\text{weak induction of Hecke characters}\ \Longrightarrow\ \text{exact induction of Hecke characters (\ref{ch4:thm-hecke-exact})}\\
&\text{weak transfers}+\text{(\ref{ch4:thm-hecke-exact})}\ \Longrightarrow\ \text{exact induction and base change (\ref{ch4:thm-ind-bc})}\\
&\text{(\ref{ch4:thm-hecke-exact})}\ \Longrightarrow\ \text{strong Artin (\ref{ch4:thm-strong-artin})}\\
&\text{(\ref{ch4:thm-ind-bc}), (\ref{ch4:thm-strong-artin})}+\text{tensor products over $\Q$ (\ref{ch4:st-tensor-soluble})}\ \Longrightarrow\ \text{tensor products (\ref{ch4:st-tensor-all})}\\
&\text{(\ref{ch4:st-tensor-all})}+\text{Ramanujan at spherical places (\ref{ch7:thm-main})}\ \Longrightarrow\ \text{part (c)}
\end{align*}
The Ramanujan bound enters only in the last line, and only at spherical places. The proof of Theorem~\ref{ch7:thm-main} given in Chapter~\ref{ch:7} does not quote Theorem~\ref{ch4:thm-exact-transfers}. Ramanujan at \emph{all} places, Theorem~\ref{ch7:thm-every-place}, is deduced from the exact transfers and is not used in this chapter.
%%%% ---- end ch4/B1.tex ----

%%%% ---- begin ch4/B2.tex ----
\section{Local parameters and their \texorpdfstring{$L$}{L}-functions}\label{ch4:sec-local}

This section collects the tools that turn information at almost all places into information at all places. They are of three kinds. The first is a bound on the exponents of local components. The second is a purely local statement: a parameter whose exponents are small is determined by the zeros and poles of its twisted gamma factors. The third consists of global facts, namely the functional equations of the relevant twisted $L$-functions and the existence of enough Hecke characters.

\subsection{Small parameters}

Let $v$ be a place of a number field. At a finite place let $\mathrm{Sp}(d)$ be the sum of the characters $|\cdot|^{-(d-1)/2+i}$, $0\le i<d$, with monodromy carrying each basis vector to the next and killing the last. Every local parameter is, uniquely up to order, a direct sum of \emph{blocks}
\begin{equation}\label{ch4:eq-block}
 U|\cdot|^{t}\otimes\mathrm{Sp}(d),
\end{equation}
where $U$ is an irreducible unitary representation of the Weil group, $t$ is real and $d\ge1$; at archimedean places $d=1$. We call the numbers $t$ the \emph{exponents} of the parameter. A parameter is \emph{small} if all its exponents satisfy $|t|<\frac12$. It is \emph{conjugate self-dual} if it is isomorphic to the complex conjugate of its dual. Since $U$ is unitary, this means that the multiplicities of the blocks~\eqref{ch4:eq-block} are unchanged under $t\mapsto-t$. A list has small and conjugate self-dual parameters, by the following classical fact.

\begin{proposition}\label{ch4:prop-small}
Let $\pi$ be a cusp over a number field. At every place its parameter is small and conjugate self-dual. If $\pi_v$ is spherical at a finite place, every $\alpha\in c_v(\pi)$ satisfies $q_v^{-1/2}<|\alpha|<q_v^{1/2}$, and the multiset of the $\alpha^{-1}$ equals that of the $\bar\alpha$.
\end{proposition}

\begin{proof}
Each $\pi_v$ is irreducible, unitary and generic \cite{Sha74}. At a finite place, Tadi\'c's classification of the unitary dual \cite[Theorem~D]{Tad86} writes $\pi_v$ as an irreducible product of representations $u(\Delta,k)$ and $u(\Delta,k)|\det|^{\beta}\times u(\Delta,k)|\det|^{-\beta}$ with $\Delta$ square integrable with unitary central character, $k\ge1$ and $0<\beta<\frac12$. Here $u(\Delta,k)$ is the Langlands quotient of the product of the $\Delta|\det|^{(k-1)/2-i}$, $0\le i<k$. The segments of the Langlands data of a generic representation are pairwise unlinked \cite[Theorem~9.7]{Zel80}, whereas those of $u(\Delta,k)$ with $k\ge2$ contain two consecutive translates of one segment, which are linked. So $k=1$ throughout. The parameter of $\Delta$ is $U\otimes\mathrm{Sp}(d)$ with $U$ irreducible and unitary, so $P(\pi)_v$ is a sum of blocks with $t=0$ and of pairs of blocks with $t=\pm\beta$. Both assertions follow. At an archimedean place the classification of generic unitary representations has the same form \cite{BR10}, with the same consequence. At a spherical place the parameter is a sum of unramified characters $U|\cdot|^t$, whose values at $\Phi_v$ are the numbers $U(\Phi_v)q_v^{-t}$. Their inverses and conjugates are $\overline{U(\Phi_v)}q_v^{t}$ and $\overline{U(\Phi_v)}q_v^{-t}$, and $t\mapsto-t$ preserves multiplicities.
\end{proof}

Smallness and conjugate self-duality are preserved by direct sums, by restriction to $W_{K_w}$, by induction from $W_{K_w}$, and by unitary twists. Indeed unitary representations restrict and induce to unitary representations, which decompose into irreducible unitary ones, $|\cdot|$ restricts to the corresponding character of $W_{K_w}$, and $\mathrm{Sp}(d)$ restricts to $\mathrm{Sp}(d)$. The same observation at an archimedean place uses that the restriction of a two-dimensional irreducible representation of $W_\R$ to $\C^\times$ is a sum of two conjugate characters.

\subsection{Recovery from gamma factors}

Let $V$ be a local parameter. Up to a nowhere vanishing factor, its gamma factor is the quotient
\begin{equation}\label{ch4:eq-quotient}
 \mathcal Q(s,V)=\frac{L(1-s,V^\vee)}{L(s,V)},
\end{equation}
and we write $\operatorname{div}\mathcal Q(s,V)$ for its divisor, zeros being counted positively. At a finite place of residue cardinality $q$ one has $L(s,V)=\det(1-q^{-s}\Phi\mid(\ker N)^{I})^{-1}$, with $I$ the inertia group. At infinity the factors are built from $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$, as follows. Over $\C$ a character $(z/|z|)^{m}|z|^{2u}$, which we denote by $(m,u)$, contributes $\Gamma_\C(s+u+|m|/2)$. Over $\R$ a character $\operatorname{sgn}^{e}|\cdot|^{u}$ with $e\in\{0,1\}$ contributes $\Gamma_\R(s+u+e)$, and the induction from $\C^\times$ of $(m,u)$ with $m>0$ contributes $\Gamma_\C(s+u+m/2)$. The poles of $\Gamma_\R$ are the even integers $\le0$, those of $\Gamma_\C$ the integers $\le0$; all are simple, and neither function has zeros.

\begin{proposition}[Recovery]\label{ch4:prop-recovery}
Let $V$ and $V'$ be small local parameters at a place~$v$. At a real place assume that both are conjugate self-dual. Suppose that
\[
 \operatorname{div}\mathcal Q(s,V\otimes T)=\operatorname{div}\mathcal Q(s,V'\otimes T)
\]
for every continuous representation $T$ of finite image of the absolute Galois group of $F_v$, if $v$ is finite, and for every unitary character $T$ of $F_v^\times$, if $v$ is archimedean. Then $V\cong V'$.
\end{proposition}

\begin{proof}
\emph{Finite places: separation.} A block $U|\cdot|^t\otimes\mathrm{Sp}(d)$ has kernel $U|\cdot|^{a}$ with $a=t+(d-1)/2$. So the zeros of $1/L(s,V\otimes T)$ have real parts of the form $-t-(d-1)/2<\frac12$. By duality the poles of $L(1-s,(V\otimes T)^\vee)$ have real part $>\frac12$. There is no cancellation in~\eqref{ch4:eq-quotient}, and the divisor determines both $L$-factors. Thus for every $T$ we know the multiset of eigenvalues of $\Phi$ on $(\ker N\otimes T)^{I}$, and likewise for $V^\vee$.

\emph{Finite places: the ends of the blocks.} Let $U$ be an irreducible unitary representation of~$W$. Some power of $\Phi$ commutes with the finite image of inertia, so it acts on $U$ by a scalar of modulus one. Hence $U=U_0\otimes\mu$, with $\mu$ an unramified unitary character and $U_0$ of finite image, and $U_0$ extends to the absolute Galois group. Take $T=U_0^\vee$. For real $a$, the multiplicity of the eigenvalue $\mu(\Phi)q^{-a}$ on $(\ker N\otimes U_0^\vee)^I$ is the dimension of $\Hom_W(U|\cdot|^a,\ker N)$, since $W$ is generated by $I$ and~$\Phi$. So the semisimple representation $\ker N$ is determined. Applied to $V^\vee$, the same argument determines the cokernel of~$N$.

\emph{Finite places: matching the ends.} Fix $U$. For every block containing $U$ put $a=t+(d-1)/2$ and $b=t-(d-1)/2$. We know the multiset of all $a$ and the multiset of all~$b$, and must recover the multiset of pairs. A pair $(b,a)$ can occur only if
\[
 a-b\in\Z_{\ge0}\quad\text{and}\quad-1<a+b<1 .
\]
Consider the bipartite graph of admissible pairs on the finitely many occurring values. \emph{It has no cycle.} In a cycle choose the smallest $b$. Its two neighbours lie in the coset $b+\Z$ and in the open interval $(-1-b,1-b)$ of length two, so they are $a$ and $a+1$ for some~$a$. The second neighbour $b'$ of $a+1$ in the cycle satisfies $b'\ge b+1$, whence $(a+1)+b'\ge a+b+2>1$, a contradiction. On a finite graph without cycles, edge multiplicities are determined by the sums at the vertices: remove leaves one at a time. Each pair gives back $t=(a+b)/2$ and $d=a-b+1$.

\emph{Complex places.} For $T=(k,0)$ the zeros of $\mathcal Q$ contributed by $(m,u)$ are at $-u-|m+k|/2-i$ and the poles at $1-u+|m+k|/2+i$, $i\ge0$. By smallness they lie to the left and to the right of the line $\operatorname{Re}s=\frac12$, so they do not cancel. Subtracting from the multiset of zeros its translate by $-1$, we obtain the multiset of the numbers $-u-|m+k|/2$, for every $k\in\Z$. Let $x>0$ and $r=e^{-x/2}$. Summing $e^{xz}$ over this multiset gives
\[
 f(k)=\sum_{m}c_m r^{|m+k|},\qquad c_m=\sum_{u:\,(m,u)\text{ occurs}}e^{-xu}.
\]
The function $h(i)=r^{|i|}$ satisfies $(1+r^2)h(i)-r\bigl(h(i-1)+h(i+1)\bigr)=(1-r^2)\delta_{i,0}$. Hence $(1-r^2)c_{-k}=(1+r^2)f(k)-r\bigl(f(k-1)+f(k+1)\bigr)$. So $c_m$ is known as a function of $x>0$, and by the linear independence of exponentials it determines the multiset of $u$ belonging to~$m$.

\emph{Real places.} Again zeros and poles are separated by the line $\operatorname{Re}s=\frac12$, and we consider the zeros for $T=1$ and $T=\operatorname{sgn}$. Subtracting from each multiset its translate by~$-2$, we are left with the point $-u-e$ for a character $\operatorname{sgn}^e|\cdot|^u$, and with $-u-m/2$ and $-u-m/2-1$ for an induced block. The twist by $\operatorname{sgn}$ exchanges the two parities and fixes the induced blocks. The difference between the cases $T=1$ and $T=\operatorname{sgn}$, restricted to the half plane $\operatorname{Re}s>-\frac12$, is therefore the function that assigns to $-u$ the number of even characters minus the number of odd characters with exponent~$u$.

It remains to find the number of characters with exponent~$u$ irrespective of parity, and the induced blocks. Add the zeros for $T=1$ and $T=\operatorname{sgn}$. A character gives the progression $-u-i$, $i\ge0$, once, and an induced block gives $-u-m/2-i$ twice. Subtract the translate by~$-1$. We obtain the multiset in which $-u$ is counted once for each character and $-u-m/2$ twice for each induced block. Let $\delta_0(u)$ be the difference between $V$ and $V'$ of the numbers of characters with exponent~$u$, and $\delta_m(u)$, $m>0$, twice the corresponding difference for the induced blocks $(m,u)$. Then
\[
 \sum_{m\ge0}\ \sum_{u}\delta_m(u)\,[u+m/2]=0 .
\]
Suppose that not all $\delta_m$ vanish, and let $m$ be the largest index with $\delta_m\ne0$. Conjugate self-duality gives $\delta_m(u)=\delta_m(-\bar u)$, so we may choose $u$ with $\operatorname{Re}u\ge0$ and $\delta_m(u)\neq0$. Its contribution sits at a point of real part at least~$m/2$. For $m'<m$ and $|\operatorname{Re}u'|<\frac12$ the real part of $u'+m'/2$ is less than $m'/2+\frac12\le m/2$. So nothing cancels this contribution, a contradiction.
\end{proof}

The symmetry assumption at real places cannot be dropped from this proof, since $u+m/2$ alone does not separate $m$ from~$u$. It holds in all applications, by Proposition~\ref{ch4:prop-small}.

\begin{remark}\label{ch4:rem-tests}
At a finite place it suffices to assume the hypothesis for the representations $T=\Ind_{H}^{G}\psi$, where $G$ runs through the finite Galois groups over $F_v$, $H$ through the cyclic subgroups of $G$ and $\psi$ through the characters of~$H$. By Artin's theorem \cite[\S9.2]{Ser77} every character of $G$ is a rational linear combination of characters of this kind. Since $\operatorname{div}\mathcal Q(s,V\otimes T)$ is additive in~$T$, equality for these $T$ implies equality for all, after multiplication by a common denominator.
\end{remark}

\subsection{Global functional equations}

Fix a nontrivial character $\psi=\prod\psi_v$ of $\A_F/F$. For a family $X=(X_v)$ of local parameters over~$F$ let $\Lambda(s,X)=\prod_vL(s,X_v)$ and $\varepsilon(s,X)=\prod_v\varepsilon(s,X_v,\psi_v)$, the product of the local constants of Section~\ref{ch2:sec-llc}. We say that $X$ \emph{has a functional equation} if $\Lambda(s,X)$ and $\Lambda(s,X^\vee)$ converge absolutely in some right half plane and continue meromorphically to~$\C$, almost all local constants are~$1$, and
\begin{equation}\label{ch4:eq-fe}
 \Lambda(s,X)=\varepsilon(s,X)\,\Lambda(1-s,X^\vee).
\end{equation}
The following proposition is the global companion of Proposition~\ref{ch2:prop-constants}.

\begin{proposition}\label{ch4:prop-fe}
Let $F$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item If $X$ and $Y$ are lists over~$F$, the family $P(X)\otimes P(Y)$ has a functional equation.
\item Let $K/F$ be finite, $Y$ a family over $K$ and $A$ a family over~$F$. Then $A\otimes JY\cong J(RA\otimes Y)$ and $(JY)^\vee\cong J(Y^\vee)$. Moreover $L(s,(JY)_v)=\prod_{w\mid v}L(s,Y_w)$ for every~$v$.
\item Let $\eta$ be a unitary Hecke character of a finite extension $E/F$ and $K/F$ another finite extension. Write $E\otimes_FK=\prod_iE_i$ with fields $E_i$. Then the restriction to $K$ of the family $J_{E/F}(\eta)$ is the direct sum of the families $J_{E_i/K}(\eta\circ N_{E_i/E})$.
\item If $Y=\bigoplus_iJ(\eta_i)$ and $Y'=\bigoplus_jJ(\eta'_j)$ are finite sums of inductions of unitary Hecke characters of finite extensions of~$F$, and $\chi$ is a unitary Hecke character of~$F$, then $Y\otimes Y'\otimes\chi$ has a functional equation.
\item If $X$ is a list over $F$ or a family as in~{\rm(d)}, there is a unitary Hecke character of $F$ whose component at every $v$ corresponds to $\det X_v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By additivity we may take $X=\{\pi\}$ and $Y=\{\pi'\}$. The local correspondence carries the $L$- and $\varepsilon$-factors of $\pi_v\times\pi'_v$ to those of the tensor product of parameters, at finite places by Theorem~\ref{ch2:thm-llc} and at archimedean places by \cite[Theorems~2.1 and~2.6]{Jac09} (cf.~\cite{JS90}). Here the local components are generic, so the standard modules are irreducible by \cite[Lemma~2.5 and its consequence]{Jac09}. So~\eqref{ch4:eq-fe} is the functional equation of the complete Rankin--Selberg $L$-function \cite{JPSS83,Cog04}. Absolute convergence for $\operatorname{Re}s>1$ is proved in \cite{JS81a}.

(b) The isomorphisms are the projection formula $M\otimes\Ind_H^\Gamma Y\cong\Ind_H^\Gamma(M|_H\otimes Y)$ and the duality of induction; both respect the monodromy operators. The identity of $L$-factors follows from $\ker(\Ind N)=\Ind(\ker N)$ and the inductivity of Artin's local factors \cite[\S3.3 and (4.1.6)]{Tat79}, which holds at archimedean places as well.

(c) This is Mackey's formula, applied globally and combined at each place with the decomposition of $E_i\otimes_KK_w$ into completions \cite[Chapter~II, Proposition~8.3]{Neu99}.

(d) By (b) and~(c) the family $Y\otimes Y'\otimes\chi$ is a finite sum of families $J(\mu_k)$, with $\mu_k$ a unitary Hecke character of a finite extension $L_k/F$. By (b), $\Lambda(s,J(\mu_k))=\Lambda(s,\mu_k)$, and the same holds for the dual. The functional equation of $\Lambda(s,\mu_k)$ with its local constants is given in \cite[Theorem~3.5.3]{Tat79}. Finally, the product of the local constants is unchanged by induction. In degree zero this is the inductivity of local constants \cite[Theorem~4.1(3)]{Del73}. The correction factors, the quotients $\varepsilon(s,\Ind1,\psi_v)/\prod_w\varepsilon(s,1_w,\psi_v\circ\operatorname{Tr})$, have product one over all $v$, by comparison of the functional equation of the Artin $L$-function of $\Ind_{G_{L_k}}^{G_F}1$ with that of the zeta function of~$L_k$.

(e) For a cusp, the determinant of the parameter corresponds to the central character. For $J(\eta)$ one has $\det\Ind\eta=\det(\Ind1)\cdot(\eta\circ\mathrm{Ver})$, where $\mathrm{Ver}$ is the transfer, which corresponds to the inclusion of $F_v^\times$ in $\prod_wE_w^\times$ \cite[\S1.1, (W3), and (2.3.4)]{Tat79}. So $\det J(\eta)$ is the product of the quadratic or trivial Hecke character $\det\Ind_{G_E}^{G_F}1$ with $\eta|_{\A_F^\times}$.
\end{proof}

\subsection{Supply of Hecke characters}

\begin{proposition}\label{ch4:prop-density}
Let $F$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item For every finite set $S$ of places of~$F$, the restrictions of unitary Hecke characters of $F$ are dense in $\prod_{v\in S}\widehat{F_v^\times}$, where $\widehat{F_v^\times}$ is the group of unitary characters of $F_v^\times$ with the compact-open topology.
\item Let $v$ be a finite place and $L/F_v$ a finite extension. There is an extension $E/F$ with $[E:F]=[L:F_v]$ that has a single place $w$ above~$v$ and satisfies $E_w\cong L$ over~$F_v$. Moreover, for every unitary character $\lambda$ of $L^\times$ there are a unitary Hecke character $\eta$ of $E$ and an unramified unitary character $\mu$ of $F_v^\times$ with $\eta_w=\lambda\cdot(\mu\circ N_{L/F_v})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The map $j:\prod_{v\in S}F_v^\times\to\A_F^\times/F^\times$ is continuous and injective: an element of $F^\times$ equal to~$1$ at a place outside $S$ is~$1$. The restriction map is its dual. If the closure $C$ of its image were a proper subgroup, there would be a nontrivial continuous character of the dual group trivial on~$C$. By Pontryagin duality \cite[Chapter~4]{Fol95} it is evaluation at some $x\neq1$ in $\prod_{v\in S}F_v^\times$. Then every unitary Hecke character is trivial at $j(x)$, so $j(x)=1$ and $x=1$, a contradiction.

(b) The existence of $E$ is a standard consequence of Krasner's lemma: approximate the minimal polynomial over $F_v$ of a generator of~$L$ by a polynomial over~$F$. By~(a), applied to $E$ and $\{w\}$, there is a unitary Hecke character $\eta$ with $\eta_w$ arbitrarily close to $\lambda$ on the units. Two close characters of a compact group coincide, so $\eta_w\lambda^{-1}$ can be taken unramified, and an unramified unitary character of $L^\times$ has the form $\mu\circ N_{L/F_v}$.
\end{proof}

\subsection{The comparison argument}

The three ingredients combine into one argument, which we shall use four times. Let $X$ and $Y$ be families of local parameters over $F$ of the same rank that agree outside a finite set $S$ of places containing the archimedean ones. Suppose that for every unitary Hecke character $\chi$ of~$F$ the completed products of $X\otimes\chi$ and $Y\otimes\chi$ and of their duals converge absolutely in a right half plane, continue meromorphically and satisfy~\eqref{ch4:eq-fe} up to a factor of the form $e^{A+Bs}$.

\begin{lemma}[Comparison]\label{ch4:lem-comparison}
In this situation $\operatorname{div}\mathcal Q(s,X_v\otimes\xi)=\operatorname{div}\mathcal Q(s,Y_v\otimes\xi)$ for every $v\in S$ and every unitary character $\xi$ of~$F_v^\times$.
\end{lemma}

\begin{proof}
Divide the functional equations of $X\otimes\chi$ and $Y\otimes\chi$. In a right half plane the quotient of $\Lambda(s,X\otimes\chi)$ and $\Lambda(s,Y\otimes\chi)$ is the finite product over $v\in S$ of the quotients of local factors, and this identity persists by continuation; the same holds for the duals. Exponentials have no divisor. Hence
\[
 \sum_{v\in S}D_v(\chi_v)=0,\qquad D_v(\xi)=\operatorname{div}\mathcal Q(s,X_v\otimes\xi)-\operatorname{div}\mathcal Q(s,Y_v\otimes\xi).
\]
We claim that $\sum_{v\in S}D_v(\xi_v)=0$ for arbitrary unitary characters $\xi_v$, $v\in S$. By Proposition~\ref{ch4:prop-density}(a) there are Hecke characters $\chi^{(i)}$ whose components at all $v\in S$ converge to the~$\xi_v$. On the maximal compact subgroup of $F_v^\times$ they eventually agree with $\xi_v$, as in the last proof. So eventually $\chi^{(i)}_v=\xi_v|\cdot|^{\sqrt{-1}\,t_i}$ with real $t_i\to0$, and $D_v(\chi_v^{(i)})$ is the translate of $D_v(\xi_v)$ by $-\sqrt{-1}\,t_i$. Since divisors are locally finite, the translates converge to $D_v(\xi_v)$ when tested against continuous functions of compact support. The claim follows.

Now fix $v\in S$ and all $\xi_{v'}$ with $v'\ne v$, and replace $\xi_v$ by $\xi_v|\cdot|^{\sqrt{-1}\,t}$. The sum remains zero, so $D_v(\xi_v)$ is invariant under all translations by imaginary numbers. A locally finite divisor with this property is zero.
\end{proof}
%%%% ---- end ch4/B2.tex ----

%%%% ---- begin ch4/B3.tex ----
\section{Exact induction of Hecke characters}\label{ch4:sec-hecke}

In this section and the next we assume the weak transfers of Source Theorem~\ref{ch4:st-weak}, stated in Section~\ref{ch4:sec-weak}. We use them in the following form. Let $K/F$ be a finite extension. For every cusp $\pi$ over $K$ there is a list $X$ over $F$ of rank $[K:F]\operatorname{rank}\pi$ whose parameters agree with $JP(\pi)$ at almost all places, and for every cusp $\pi$ over $F$ there is a list over $K$ of rank $\operatorname{rank}\pi$ whose parameters agree with $RP(\pi)$ at almost all places. Indeed the Source Theorem provides isobaric sums that are unitary, so without real shifts, and whose Satake parameters are the expected ones at almost all places. At a finite place where all the data are unramified both families are unramified parameters with the same Frobenius eigenvalues, and such a parameter is determined by its eigenvalues. We call such lists \emph{weak} inductions and base changes.

The aim of this section is to make the induction of a Hecke character exact at every place. The difficulty is that the comparison argument of Section~\ref{ch4:sec-local} needs test representations, and at this stage the only available tests are the weak inductions themselves. The way out is to test the weak inductions against each other.

\begin{theorem}[Exact induction of Hecke characters]\label{ch4:thm-hecke-exact}
Let $E/F$ be a finite extension of number fields and $\eta$ a unitary Hecke character of~$E$. Every weak induction $X$ of $\eta$ to $F$ satisfies $P(X)_v\cong(J\eta)_v$ at every place $v$ of~$F$.
\end{theorem}

\noindent\emph{Depends on Source Theorems~\ref{ch4:st-weak} and~\ref{ch4:st-density}, of which \novel: both.}

\medskip
The proof occupies the rest of this section. Fix~$F$ and let $\mathcal P$ be the set of pairs $(X,Y)$ in which $Y=J\eta$ for some finite extension $E/F$ and unitary Hecke character $\eta$ of~$E$, and $X$ is a weak induction of~$\eta$. It contains the pair $(1,1)$ given by $E=F$ and $\eta=1$. For $(X,Y)\in\mathcal P$ the family $Y$ is small and conjugate self-dual, because induction preserves both properties, and so is $X$, by Proposition~\ref{ch4:prop-small}.

\begin{lemma}\label{ch4:lem-ratios}
Let $(X,Y)$ and $(X',Y')$ be in $\mathcal P$, possibly with $X'$ and $Y'$ replaced by their duals, and let $S$ be a finite set of places containing the archimedean ones and all places at which $X\neq Y$ or $X'\neq Y'$. For $v\in S$ and a unitary character $\xi$ of $F_v^\times$ put
\[
 R_v(s,\xi)=\frac{\gamma(s,X_v\otimes X'_v\otimes\xi,\psi_v)}{\gamma(s,Y_v\otimes Y'_v\otimes\xi,\psi_v)} .
\]
Then $R_v(s,\xi)=1$ identically if $v$ is finite. If $v$ is archimedean, $R_v(s,\xi)$ is a constant independent of $s$ and~$\xi$; in particular $\operatorname{div}\mathcal Q(s,X_v\otimes X'_v\otimes\xi)=\operatorname{div}\mathcal Q(s,Y_v\otimes Y'_v\otimes\xi)$.
\end{lemma}

\begin{proof}
\emph{The determinants agree.} By Proposition~\ref{ch4:prop-fe}(e) the determinants of $X$ and $Y$ correspond to unitary Hecke characters of~$F$. These agree at almost all places, hence everywhere, since a Hecke character is determined by its components at almost all places (strong approximation for $\GL_1$, or the case $n=1$ of strong multiplicity one). So $\det X_v=\det Y_v$ for all~$v$, and likewise for $X',Y'$. As $\det(A\otimes B)=(\det A)^{\dim B}(\det B)^{\dim A}$, the two tensor products in $R_v$ have equal dimension and equal determinant.

\emph{The product over $S$ is one.} Let $\chi$ be a unitary Hecke character of~$F$. The family $P(X)\otimes P(X')\otimes\chi$ is a tensor product of two lists, $\chi$ being absorbed in one of them, and has a functional equation by Proposition~\ref{ch4:prop-fe}(a); the family $Y\otimes Y'\otimes\chi$ has one by Proposition~\ref{ch4:prop-fe}(d). In both cases the multiplier is exactly the product of the local constants. Divide the two functional equations. The Euler factors outside $S$ coincide. Cancelling them in a right half plane for $\Lambda(s,\cdot)$ and in a left half plane for $\Lambda(1-s,\cdot^\vee)$, and continuing meromorphically, we obtain
\begin{equation}\label{ch4:eq-product-one}
 \prod_{v\in S}R_v(s,\chi_v)=1 .
\end{equation}

\emph{Independence.} Let $(\xi_v)_{v\in S}$ be arbitrary unitary characters. By Proposition~\ref{ch4:prop-density}(a) there are Hecke characters $\chi^{(i)}$ with $\chi^{(i)}_v\to\xi_v$ for $v\in S$. As in the proof of Lemma~\ref{ch4:lem-comparison}, eventually $\chi^{(i)}_v=\xi_v|\cdot|^{\sqrt{-1}\,t_{i,v}}$ with real $t_{i,v}\to0$, and $R_v(s,\chi^{(i)}_v)=R_v(s+\sqrt{-1}\,t_{i,v},\xi_v)$. Letting $i\to\infty$ at a point $s$ away from the finitely many divisors involved, \eqref{ch4:eq-product-one} holds for $(\xi_v)$, first near such points and then everywhere by continuation. Fix all $\xi_{v'}$, $v'\neq v$. Then $R_v(s,\xi_v)$ does not depend on~$\xi_v$.

\emph{Finite places.} Since the two tensor products have equal dimension and determinant, Proposition~\ref{ch2:prop-constants}(a) shows that $R_v(s,\xi)=1$ for all $\xi$ of large conductor. Such characters exist, so $R_v\equiv1$.

\emph{Archimedean places.} Replacing $\xi$ by $\xi|\cdot|^{\sqrt{-1}\,t}$ translates $s$, so $R_v(s+\sqrt{-1}\,t,\xi)=R_v(s,\xi)$ for all real~$t$. A meromorphic function invariant under all imaginary translations is constant. Since the local constants have no divisor, the equality of divisors follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch4:thm-hecke-exact}]
\emph{Archimedean places.} Apply Lemma~\ref{ch4:lem-ratios} with $(X',Y')=(1,1)$. For every archimedean $v$ and unitary character $\xi$ of $F_v^\times$ the divisors of $\mathcal Q(s,X_v\otimes\xi)$ and $\mathcal Q(s,Y_v\otimes\xi)$ agree. Both parameters are small and conjugate self-dual, so $X_v\cong Y_v$ by Proposition~\ref{ch4:prop-recovery}.

From now on fix a finite place~$v$, with residue cardinality~$q$, and write $W=W_{F_v}$.

\emph{What the divisor detects.} For a local parameter $P=\bigoplus U|\cdot|^t\otimes\mathrm{Sp}(d)$ let $P^\flat$ be the underlying representation of~$W$, in which $\mathrm{Sp}(d)$ is replaced by the sum of the characters $|\cdot|^{-(d-1)/2+i}$, $0\le i<d$, and let $M(P)$ be the multiset of the inverses of the eigenvalues of $\Phi_v$ on the inertia invariants of $P^\flat$, regarded as a divisor on~$\C^\times$. In the coordinate $z=q^{-s}$ the divisor of $\mathcal Q(s,P)$ is $M(P)$ minus its image under $z\mapsto z/q$. Indeed, for an eigenvalue $\lambda$ of $\Phi_v$ on $U^I$ the string of points $\lambda^{-1}q^{\,t-(d-1)/2+i}$, $0\le i<d$, telescopes to its last point, a pole of $L(s,P)$, minus the image of its first point, a pole of $L(1-s,P^\vee)$; this is the kernel formula of Section~\ref{ch4:sec-local}. No nonzero divisor of finite support is invariant under multiplication by~$q$, so $\operatorname{div}\mathcal Q(s,P)$ determines $M(P)$. The same holds for tensor products, since $(P\otimes P')^\flat=P^\flat\otimes P'^\flat$: the diagonal torus of $\mathrm{SL}_2$ acts on both factors.

\emph{$X_v$ is unitary.} Lemma~\ref{ch4:lem-ratios} with $(X',Y')=(X^\vee,Y^\vee)$ gives $M(X_v\otimes X_v^\vee)=M(Y_v\otimes Y_v^\vee)$. The right side lies on the unit circle, because $Y_v$ is a unitary representation of $W$ with zero monodromy. Let $U|\cdot|^a$ be an irreducible summand of $X_v^\flat$, with $U$ unitary and $a$ real. By conjugate self-duality $U|\cdot|^{-a}$ is a summand as well, so $X_v\otimes X_v^\vee$ contains $U|\cdot|^{a}\otimes(U|\cdot|^{-a})^\vee\supset|\cdot|^{2a}$, through the identity endomorphism of~$U$. This contributes the point $q^{2a}$ to $M(X_v\otimes X_v^\vee)$, whence $a=0$. By smallness a block with $d\ge2$ would have an underlying summand of exponent $t+(d-1)/2>0$, so all blocks have $d=1$, and then $t=0$: $X_v$ is a unitary representation of $W$ with zero monodromy.

\emph{An isometry.} Let $\mathcal G$ be the free abelian group on the isomorphism classes of irreducible unitary representations of~$W$, with the inner product $\langle A,B\rangle=\dim\Hom_W(B,A)$, for which these classes are orthonormal. Enlarge $\mathcal P$ locally at $v$ by allowing the twist of both members of a pair by the same unramified unitary character $|\cdot|^{\sqrt{-1}\,t}$ and by allowing duals. Lemma~\ref{ch4:lem-ratios} persists, since these operations translate $s$ or exchange the roles of the two pairs. For unitary $A,B$ with zero monodromy, the multiplicity of the point~$1$ in $M(A\otimes B^\vee)$ equals $\langle A,B\rangle$, because $\Phi_v$ and inertia generate $W$ and $\Phi_v$ acts semisimply with eigenvalues of modulus one on $(A\otimes B^\vee)^I$. Hence
\[
 \langle X_v,X'_v\rangle=\langle Y_v,Y'_v\rangle\qquad\text{for all pairs }(X,Y),(X',Y')\text{ in the enlarged set}.
\]
Let $\mathcal G_Y\subset\mathcal G$ be the subgroup generated by the classes of the~$Y_v$. If $\sum n_iY_{i,v}=0$ then $\sum n_iX_{i,v}$ has squared norm $\sum n_in_j\langle Y_{i,v},Y_{j,v}\rangle=0$. So $Y_v\mapsto X_v$ extends to an isometry $\iota:\mathcal G_Y\to\mathcal G$. It preserves dimension and determinant, extended multiplicatively to virtual representations. By Lemma~\ref{ch4:lem-ratios} and the multiplicativity of gamma factors, it also preserves the gamma factors of tensor products: $\gamma(s,\iota(A)\otimes\iota(B))=\gamma(s,A\otimes B)$ for $A,B\in\mathcal G_Y$.

\emph{$\mathcal G_Y=\mathcal G$.} Let $U$ be an irreducible unitary representation of~$W$. As in the proof of Proposition~\ref{ch4:prop-recovery}, $U=U_0\otimes\mu$ with $U_0$ of finite image and $\mu$ unramified unitary, and $U_0$ factors through a finite Galois group $G$ over $F_v$. By Brauer's induction theorem \cite[\S10.5, Theorem~20]{Ser77}, $U_0$ is an integral combination of representations $\Ind_H^G\lambda$ with $\lambda$ a character of a subgroup~$H$. Realise the fixed field $L$ of $H$ by an extension $E/F$ with a single place $w$ above $v$ and $E_w\cong L$, and write $\lambda$, inflated, as $\eta_w(\mu'\circ N_{L/F_v})^{-1}$ with $\eta$ a unitary Hecke character of~$E$ and $\mu'$ unramified unitary; both are possible by Proposition~\ref{ch4:prop-density}(b). Then $(J\eta)_v=\Ind_{W_{E_w}}^{W}\eta_w=(\Ind_H^G\lambda)\otimes\mu'$. So every $\Ind_H^G\lambda\otimes\mu$ lies in the enlarged $\mathcal G_Y$, and hence so does~$U$.

\emph{Conclusion.} An integral vector of squared norm one in $\mathcal G$ is $\pm$ a basis element, and the sign is $+$ because $\iota$ preserves the positive dimension. So $\iota$ maps each irreducible $U$ to an irreducible $\iota(U)$ of the same dimension and determinant. We show $\iota(U)=U$ by induction on $\dim U$. In dimension one the determinant decides. Let $\dim U=n\ge2$ and assume $\iota$ is the identity in dimensions $<n$. For every irreducible unitary $T$ of dimension $<n$,
\[
 \gamma(s,\iota(U)\otimes T)=\gamma(s,\iota(U)\otimes\iota(T))=\gamma(s,U\otimes T).
\]
After a common unramified twist $U$ and $\iota(U)$ have finite image, and the Galois-side local converse theorem, Proposition~\ref{ch2:prop-constants}(b), gives $\iota(U)\cong U$. So $\iota$ is the identity, and in particular $X_v\cong Y_v$.
\end{proof}

The argument never uses an automorphic test representation of rank greater than that of a weak induction of a Hecke character. This is why the exactness of Hecke characters comes first: once it is known, the weak inductions of Hecke characters become an unlimited supply of exact test representations.

\section{From weak to exact transfers}\label{ch4:sec-exact}

\begin{theorem}[Exact induction and base change]\label{ch4:thm-ind-bc}
Let $K/F$ be a finite extension of number fields. Every weak induction of a cusp $\pi$ over $K$ is an induction in the sense of Theorem~\ref{ch4:thm-exact-transfers}(a), and every weak base change of a cusp $\pi$ over $F$ is a base change in the sense of Theorem~\ref{ch4:thm-exact-transfers}(b). In particular both exist, with local parameters correct at every place.
\end{theorem}

\noindent\emph{Depends on Source Theorems~\ref{ch4:st-weak} and~\ref{ch4:st-density}, of which \novel: both.}

\begin{proof}
Let $D$ be the target field ($F$ for induction, $K$ for base change), $X$ the weak transfer, a list over~$D$, and $Y$ the expected family, $JP(\pi)$ or $RP(\pi)$. Both are small and conjugate self-dual: $X$ by Proposition~\ref{ch4:prop-small}, and $Y$ because restriction and induction preserve both properties. Fix a finite set $S$ of places of $D$, containing the archimedean ones, outside which $X$ and $Y$ agree.

\emph{Test families.} Let $E/D$ be finite and $\eta$ a unitary Hecke character of~$E$, and let $T$ be a list over $D$ with $P(T)=J\eta$ everywhere, which exists by Theorem~\ref{ch4:thm-hecke-exact}. For a unitary Hecke character $\chi$ of $D$, $T\otimes\chi$ is again of this kind, with $\eta$ replaced by $\eta\cdot(\chi\circ N_{E/D})$, by Proposition~\ref{ch4:prop-fe}(b). We check that $X\otimes T\otimes\chi$ and $Y\otimes T\otimes\chi$ satisfy the hypotheses of Lemma~\ref{ch4:lem-comparison}. For $X$ this is Proposition~\ref{ch4:prop-fe}(a).

\emph{Induction, $D=F$.} By Proposition~\ref{ch4:prop-fe}(b), $JP(\pi)\otimes T\chi\cong J\bigl(P(\pi)\otimes R(T\chi)\bigr)$. By Proposition~\ref{ch4:prop-fe}(c), $R(T\chi)$ is the sum of the families $J_{E_i/K}(\eta\chi_E\circ N_{E_i/E})$, where $E\otimes_FK=\prod_iE_i$ and $\chi_E=\chi\circ N_{E/F}$. Each of these is the parameter family of a list over $K$, by Theorem~\ref{ch4:thm-hecke-exact} over~$K$. So $P(\pi)\otimes R(T\chi)$ is a tensor product of lists over $K$ and has a functional equation by Proposition~\ref{ch4:prop-fe}(a). Since $L$-factors are invariant under~$J$ and $J$ commutes with duality (Proposition~\ref{ch4:prop-fe}(b)), the completed products of $Y\otimes T\chi$ and of its dual are those of $P(\pi)\otimes R(T\chi)$ and its dual. The local constants may differ by a factor $e^{A+Bs}$, which Lemma~\ref{ch4:lem-comparison} allows.

\emph{Base change, $D=K$.} We use the case of induction, already proved. Each member of the list $T\chi$ over $K$ has an exact induction to $F$, so $J(T\chi)$ is the parameter family of a list over~$F$. By Proposition~\ref{ch4:prop-fe}(b), $J(RP(\pi)\otimes T\chi)\cong P(\pi)\otimes J(T\chi)$, a tensor product of lists over~$F$, which has a functional equation. As before, the completed products of $Y\otimes T\chi$ and its dual equal those of this family and its dual.

\emph{Recovery.} By Lemma~\ref{ch4:lem-comparison}, $\operatorname{div}\mathcal Q(s,X_v\otimes T_v\otimes\xi)=\operatorname{div}\mathcal Q(s,Y_v\otimes T_v\otimes\xi)$ for every $v\in S$, every unitary character $\xi$ of $D_v^\times$ and every test list~$T$. At an archimedean place take $T=1$; Proposition~\ref{ch4:prop-recovery} gives $X_v\cong Y_v$. At a finite place $v$ let $G$ be a finite Galois group over $D_v$, $H\subset G$ a cyclic subgroup and $\lambda$ a character of~$H$. By Proposition~\ref{ch4:prop-density}(b) there are an extension $E/D$ with one place $w$ above $v$ and $E_w$ the fixed field of~$H$, a unitary Hecke character $\eta$ of~$E$, and an unramified unitary character $\mu$ of $D_v^\times$ with $\eta_w=\lambda\cdot(\mu\circ N)$. Then $T_v=(J\eta)_v=(\Ind_H^G\lambda)\otimes\mu$, and $\mu$ can be absorbed into~$\xi$. So the divisors agree for all the tests of Remark~\ref{ch4:rem-tests}, hence for all tests, and Proposition~\ref{ch4:prop-recovery} gives $X_v\cong Y_v$.

The assertions on Satake data and infinitesimal characters in Theorem~\ref{ch4:thm-exact-transfers}(a), (b) are read off from the parameters: an unramified parameter induced from $W_{K_w}$, $f=f(w/v)$, has as Frobenius eigenvalues all $f$-th roots of those of $\Phi_v^f$ on the inducing parameter; restriction raises eigenvalues to the power~$f$; and the restriction of $\Ind_{W_{K_w}}^{W_{F_v}}$ to $\C^\times$ at an archimedean place is the sum of the restrictions at the embeddings of $K$ above~$\tau$.
\end{proof}

\section{The strong Artin conjecture}\label{ch4:sec-artin}

Only exact induction of Hecke characters is needed. The argument is the one by which Brauer proved the meromorphy of Artin $L$-functions, with Brauer's virtual characters replaced by virtual sums of cusps and the integrality of characters replaced by the orthogonality of cusps under the Rankin--Selberg pairing.

\begin{proof}[Proof of Theorem~\ref{ch4:thm-strong-artin}]
\emph{A virtual identity.} Let $G$ be the image of~$\rho$. By Brauer's theorem \cite[\S10.5, Theorem~20]{Ser77} there are subgroups $H_k\subset G$, characters $\lambda_k$ of $H_k$ and nonzero integers $n_k$, $1\le k\le t$, with $\tr\rho=\sum_kn_k\tr\Ind_{H_k}^G\lambda_k$. Let $E_k$ be the fixed field of the preimage of $H_k$ in $G_F$ and $\eta_k$ the inflation of $\lambda_k$, a finite order Hecke character of~$E_k$ by class field theory. Put $I_k=\Ind_{G_{E_k}}^{G_F}\eta_k$. The representations $\rho\oplus\bigoplus_{n_k<0}I_k^{|n_k|}$ and $\bigoplus_{n_k>0}I_k^{n_k}$ have finite image and equal characters, so they are isomorphic. By Mackey's formula the restriction of $I_k$ to $W_{F_v}$ is $(J\eta_k)_v$, the double cosets corresponding to the places of $E_k$ above~$v$. By Theorem~\ref{ch4:thm-hecke-exact} there is a list $X_k$ over $F$ with $P(X_k)=J\eta_k$ everywhere. Let $\pi_1,\dots,\pi_r$ be the distinct cusps occurring in the $X_k$, with multiplicities $x_{kj}$, and put $m_j=\sum_kn_kx_{kj}$. Restricting the isomorphism to $W_{F_v}$ and cancelling common summands, which is allowed by the Krull--Schmidt theorem for finite-dimensional modules over an algebra, we get for every place~$v$
\begin{equation}\label{ch4:eq-virtual}
 \rho|_{W_{F_v}}\oplus\bigoplus_{m_j<0}P(\pi_j)_v^{|m_j|}\ \cong\ \bigoplus_{m_j>0}P(\pi_j)_v^{m_j}.
\end{equation}

\emph{The sum of the squares is one.} Let $S$ contain the archimedean places, the places where $\rho$ ramifies and those where some $\pi_j$ is not spherical. For $v\notin S$ the trace of $\Phi_v^k$ in~\eqref{ch4:eq-virtual} gives $\tr\rho(\Phi_v^k)=\sum_jm_jp_k(c_v(\pi_j))$, where $p_k$ is the $k$-th power sum. Put, for real $s>1$,
\[
 \Lambda_{ij}(s)=\sum_{v\notin S}\sum_{k\ge1}\frac{p_k(c_v(\pi_i))\,\overline{p_k(c_v(\pi_j))}}{k\,q_v^{ks}} .
\]
By Proposition~\ref{ch4:prop-small} the Satake parameters have modulus less than $q_v^{1/2}$ and the multiset of inverses of $c_v(\pi_j)$ is that of the conjugates. Hence $\exp\Lambda_{ij}(s)=L^S(s,\pi_i\times\pi_j^\vee)$, the series converging absolutely for $s>1$ \cite[Theorem~5.3]{JS81a}; for $i\neq j$ one uses $2|xy|\le|x|^2+|y|^2$. At $s=1$ the function $L^S(s,\pi_i\times\pi_j^\vee)$ is holomorphic and nonzero for $i\ne j$ and has a simple pole for $i=j$ \cite[Chapter~3, (2.2)--(2.3)]{AC89}, \cite[Appendice]{MW89}. On the Galois side, since $\rho(\Phi_v)$ has finite order,
\[
 \log L^S(s,\rho\otimes\rho^\vee)=\sum_{v\notin S}\sum_{k\ge1}\frac{|\tr\rho(\Phi_v^k)|^2}{k\,q_v^{ks}}=\sum_{i,j}m_im_j\Lambda_{ij}(s).
\]
By Brauer induction, Artin formalism and Hecke non-vanishing \cite[Chapter~VII, (5.11)(ii), (10.3)--(10.4), (10.6) and (13.3)]{Neu99}, the order of the pole of $L^S(s,\rho\otimes\rho^\vee)$ at $s=1$ is the multiplicity of the trivial representation in $\rho\otimes\rho^\vee$ (the removed Euler factors do not affect it), which is $\dim\End_{G_F}(\rho)=1$ by Schur's lemma. Taking real parts and comparing the coefficients of $\log\frac1{s-1}$ gives $\sum_jm_j^2=1$.

\emph{Conclusion.} Exactly one $m_j$ is nonzero, and it is $\pm1$. The value $-1$ would make the left side of~\eqref{ch4:eq-virtual} strictly larger than the right. So $m_j=1$ and $\rho|_{W_{F_v}}\cong P(\pi_j)_v$ for every~$v$; comparing dimensions, $\pi=\pi_j$ has rank~$n$. Uniqueness follows from strong multiplicity one \cite[Theorem~4.4]{JS81}, because the Satake parameters at almost all places are the eigenvalues of $\rho(\Phi_v)$. The parameter $\rho|_{W_{F_v}}$ has bounded image and zero monodromy, so $\pi_v$ is tempered, and $\pi_v$ is spherical exactly at the finite places where $\rho$ is unramified (Section~\ref{ch2:sec-llc}). Finally, if $\rho\neq1$ the completed Artin $L$-function of $\rho$ is the standard $L$-function of the cusp $\pi$ of rank $n\ge1$, $\pi\ne1$, which is entire \cite{GJ72}.
\end{proof}

\begin{remark}\label{ch4:rem-artin-order}
In the source the strong Artin conjecture over $F$ is a clause of the same package as induction and base change, and the three are obtained together. In the book it is a corollary of Theorem~\ref{ch4:thm-hecke-exact} alone; the Source Theorems behind it are those of weak induction of Hecke characters, a special case of Source Theorem~\ref{ch4:st-weak}.
\end{remark}
%%%% ---- end ch4/B3.tex ----

%%%% ---- begin ch4/B4.tex ----
\section{Weak transfers between arbitrary number fields}\label{ch4:sec-weak}

This section states the two theorems of the source on which the chapter rests, and describes how the source proves them. Neither is proved in the book, but four steps of their proofs are: the removal of the auxiliary twists in the weak induction to~$\Q$ (Proposition~\ref{ch4:prop-varying-prime}), the removal of shifts and padding in the base change (Lemma~\ref{ch4:lem-unshift}), the construction of the auxiliary CM fields (Proposition~\ref{ch4:prop-cm-fields}), and the descent through independently ramified towers (Proposition~\ref{ch4:prop-tower-descent}).

\subsection{The language of the source}

The source states its transfer theorems for cusp forms in the sense of Definition~\ref{ch7:def-cusp}, with two additions: the function has a central character, that is, for every idele $z$ there is a constant $c(z)$ with $\varphi(zg)=c(z)\varphi(g)$, and its rank is positive. The central character is unitary, since $\varphi$ is bounded. No irreducibility, smoothness or finiteness condition under a maximal compact subgroup is imposed. Satake parameters are those of Definition~\ref{ch7:def-satake}, in the unitary normalisation; a cusp form is \emph{almost everywhere spherical} if it has a Satake parameter at almost all finite places.

A \emph{real isobaric sum} over a number field $E$ is a finite family $(\varphi_i,x_i)$ of cusp forms and real numbers. It has Satake parameter $a$ at $v$ if every $\varphi_i$ has a Satake parameter $b_i$ at $v$ and $a$ is the union of the multisets $q_v^{-x_i}b_i$; its infinitesimal character at an embedding is the union of those of the $\varphi_i$ translated by the~$x_i$. It is \emph{unitary} if every $x_i$ is zero.

A unitary cusp contains a bounded cusp form with its Satake parameters at almost all places by rapid decay and factorisation \cite[Theorems~2.2, 3.1 and~3.2]{Cog04}. Conversely, a bounded cusp form with unitary central character is square-integrable modulo the centre. Project it onto a cuspidal constituent on which its projection is nonzero \cite[Theorem~3.7 and the discussion following Definition~3.5]{Cog04}. The projection commutes with the Hecke operators, so it preserves the prescribed Satake parameters. In this way a unitary real isobaric sum with almost everywhere prescribed Satake parameters yields a list with the same parameters at almost all places, and conversely.

\subsection{Weak induction and weak base change}

\begin{sourcethm}[Weak transfers between any two number fields]\novel\label{ch4:st-weak}
Assume the source's background package for soluble towers, kept here by name: the background statements of Section~\ref{ch3:sec-background} with their local--global comparisons and local constants, base change of single forms along cyclic steps, the converse theorem in rank at least two, the functional equations of isobaric sums and their gamma factors, exchange of local twist factors, the Weil--Deligne comparisons, equality of parameters from equality of gamma factors, monomial factor comparison, and the transfers between weak induction, base change and strong Artin. Assume also the following induction hypothesis. For every number field inside $\overline\Q$, each almost everywhere spherical cusp form admitting the prescribed tower base changes has a weak induction to $\Q$. Let $F\subseteq K$ be number fields inside a fixed algebraic closure of~$\Q$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Induction.)} For every almost everywhere spherical cusp form $\varphi$ of rank $n$ over $K$ there is a unitary real isobaric sum $S$ over $F$ of rank $n[K:F]$ with the following property at almost every finite place $v$ of~$F$: if every place $w\mid v$ of $K$ has ramification index one over~$v$ and $\varphi$ has Satake parameter $b_w$ at each $w\mid v$, then $S$ has Satake parameter $\bigcup_{w\mid v}\{\text{all $f(w/v)$-th roots of the members of }b_w\}$.
\item \emph{(Base change.)} For every almost everywhere spherical cusp form $\varphi$ of rank $n$ over $F$ there is a unitary real isobaric sum $S$ over $K$ of rank $n$ with the following property at almost every finite place $w$ of~$K$: if $\varphi$ has Satake parameter $a$ at $v=w\cap F$, then $S$ has Satake parameter $\{\alpha^{f(w/v)}:\alpha\in a\}$.
\end{enumerate}
All multisets are counted with multiplicity.
\end{sourcethm}
\leanref{ArtinAllFields.EF.Top.weak}

\noindent The number of roots is correct: at a place unramified in $K$ the residue degrees above $v$ add up to $[K:F]$. In the assembly of its transfer theorem the source proves the background package and obtains the induction hypothesis from Source Theorem~\ref{ch4:st-density}.

\begin{lemma}[varying prime]\label{ch4:lem-varying-prime}
\begin{enumerate}[label=(\alph*)]
\item For every integer $l\ge1$ and every prime $s$ there is a prime $q\ge s$ such that the order of $l$ modulo $q$ divides~$s$.
\item Let $a_1,\dots,a_r\in\C$ and let $\lambda_1,\dots,\lambda_r\in\C$ be pairwise distinct; put $g(m)=\sum_ia_i\lambda_i^m$ for $m\ge0$ (with $0^0=1$). If $g(sn)=0$ for every $n\ge0$ and every prime $s\ge s_0$, then all $a_i$ vanish.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\sigma=1+l+\dots+l^{s-1}\ge2$ and let $q$ be a prime divisor of $\sigma$. If $q\mid l$ then $\sigma\equiv1\bmod q$, which is impossible; so $l$ is invertible modulo $q$, and $l^s-1=(l-1)\sigma\equiv0$, so the order $d$ of $l$ divides $s$. If $d=1$ then $\sigma\equiv s\bmod q$, so $q\mid s$ and $q=s$. If $d=s$ then $s\mid q-1$ and $q>s$.

(b) Choose a prime $s\ge s_0$ larger than the order of every root of unity of the form $\lambda_i/\lambda_j$ with $i\ne j$ and $\lambda_i\lambda_j\ne0$. Then the numbers $\mu_i=\lambda_i^s$ are pairwise distinct: if $\lambda_i,\lambda_j\ne0$ and $\mu_i=\mu_j$, the order of $\lambda_i/\lambda_j$ would divide the prime $s$ and be smaller than $s$, hence equal $1$; and $\lambda^s=0$ only for $\lambda=0$. Now $\sum_ia_i\mu_i^n=g(sn)=0$ for $n=0,\dots,r-1$, and the Vandermonde determinant $\prod_{i<j}(\mu_j-\mu_i)$ is nonzero, so $a_i=0$ for all~$i$.
\end{proof}

The lemma is used in the following form of the last step of the source's weak induction to~$\Q$. The hypothesis~(T) collects what the source constructs with an auxiliary abelian field for each large prime $p$, as explained in Step~3 of the sketch below.

\begin{proposition}[induction to $\Q$ by a varying prime]\label{ch4:prop-varying-prime}
Let $K$ be a number field, $\sigma$ a cusp of rank $n$ over~$K$, and $D=JP(\sigma)$ its induced family over~$\Q$. Let $S$ be the set consisting of the archimedean place and of the primes $v$ at which $D_v$ is nontrivial on inertia or has nonzero monodromy. For a finite abelian extension $k/\Q$ let $\mathbf 1_k$ be the trivial character of~$k$ and $JP(\mathbf 1_k)$ its induced family over~$\Q$. Assume:
\begin{enumerate}
\item[(T)] for every finite set $P$ of primes there is $p_0$ such that for every prime $p\ge p_0$ there are a finite abelian extension $k/\Q$ and a list $A$ over $\Q$ with the following properties: every $\ell\in P$ is unramified in $k$, with residue degree dividing the order of $\ell$ modulo~$p$; and at almost every prime $v$ the list $A$ has Satake data at $v$, equal to the multiset of eigenvalues of $\Phi_v$ on $D_v\otimes JP(\mathbf 1_k)_v$.
\end{enumerate}
Then there is a list $U$ over $\Q$ of rank $n[K:\Q]$ such that:
\begin{enumerate}[label=(\roman*)]
\item for every prime $v\notin S$ the representations of $W_{\Q_v}$ underlying $P(U)_v$ and $D_v$ have the same trace;
\item at almost every prime $v$ the list $U$ has Satake data at~$v$, equal to the union over the places $w\mid v$ of $K$ of all $f(w/v)$-th roots of the members of $c_w(\sigma)$, counted with multiplicity.
\end{enumerate}
In particular $U$ is a weak induction of $\sigma$ to $\Q$ in the sense of Source Theorem~\ref{ch4:st-weak}\textup{(a)}.
\end{proposition}

\begin{proof}
The set $S$ is finite: at a prime $v$ unramified in $K$ such that $\sigma$ is spherical at every $w\mid v$, each summand $\Ind_{W_{K_w}}^{W_{\Q_v}}P(\sigma)_w$ of $D_v$ is induced from an unramified extension and is trivial on inertia with zero monodromy.

\emph{Notation.} For a prime $v$ write $W_v=W_{\Q_v}$, $I_v\subset W_v$ for the inertia subgroup and $d_v:W_v\to\Z$ for the homomorphism with kernel $I_v$ and $d_v(\Phi_v)=1$. For a cusp $\pi$ over $\Q$ let $t_{\pi,v}$ be the trace of the representation of $W_v$ underlying $P(\pi)_v$, the monodromy being forgotten, and for a finite family $B$ of cusps put $t_{B,v}=\sum_{\pi\in B}t_{\pi,v}$. Write $t_{D,v}$ for the trace of the representation underlying~$D_v$. Call $\pi$ \emph{inertia-trivial} at $v$ if $I_v$ acts trivially on $P(\pi)_v$. For a family $B$ of cusps and a finite set $Q$ of primes let $B|_Q$ be the subfamily of the members that are inertia-trivial at every prime outside~$Q$. For a set $X$ of unitary Hecke characters of $\Q$ let $B[X]$ be the family of the cusps $\pi\otimes\chi$, $\pi\in B$, $\chi\in X$, counted with multiplicity; then $t_{\pi\otimes\chi,v}=t_{\pi,v}\,\chi_v$, where $\chi_v$ is viewed as a character of $W_v$ by local class field theory.

We use two general facts.

(O) Let $B$ be a finite family of cusps over $\Q$ and $v$ a prime. If $t_{B,v}(g)$ equals the rank of $B$ for every $g\in I_v$, then every member of $B$ is inertia-trivial at~$v$, since $I_v$ acts on each $P(\pi)_v$ through a finite group, so the real part of the trace is at most the dimension, with equality only at the identity.

(M) If $B$ and $B'$ are finite families of cusps over $\Q$ with $t_{B,v}=t_{B',v}$ for almost all primes $v$, then $B$ and $B'$ agree up to order and isomorphism: by Newton's identities their Satake multisets agree at almost all places, and one applies \cite[Theorem~4.4]{JS81}.

\emph{Step 1: solutions.} Let $P$ be a finite set of primes containing the primes of $S$, $p\ge p_0(P)$ a prime, and $k$, $A$ as in~(T). By class field theory the characters of $\Gal(k/\Q)$ give a set $X$ of $[k:\Q]$ distinct unitary Hecke characters of $\Q$ of finite order, containing the trivial character~$1$. The regular representation of the abelian group $\Gal(k/\Q)$ is the sum of its characters, and by Mackey's formula its restriction to a decomposition group is $\bigoplus_{w\mid v}\Ind_{W_{k_w}}^{W_v}\mathbf 1$. Hence $\bigoplus_{\chi\in X}\chi_v\cong JP(\mathbf 1_k)_v$ at every place~$v$. We claim that $(A,X)$ has the following properties.
\begin{enumerate}[label=(S\arabic*)]
\item If $\chi\in X$ is unramified at every prime, then $\chi=1$.
\item Every $\chi\in X$ is unramified at every $\ell\in P$, and $\chi_\ell(g)=1$ for every $g\in W_\ell$ such that the order of $\ell$ modulo $p$ divides $d_\ell(g)$.
\item For every prime $v\notin S$, $t_{A,v}=t_{D,v}\cdot\sum_{\chi\in X}\chi_v$ on~$W_v$.
\end{enumerate}
Here (S1) holds because $\Q$ has no nontrivial abelian extension unramified at every prime. For (S2): $\ell$ is unramified in $k$, and $\chi_\ell(\Phi_\ell)$ is the value of $\chi$ at the Frobenius element of~$\ell$, whose order is the residue degree of $\ell$ in~$k$ and so divides the order of $\ell$ modulo~$p$. We prove (S3) in Step~2. Every pair $(A,X)$ arising in this way from a set $P$ and a prime $p$ is called a \emph{solution for~$P$}.

\emph{Step 2: proof of {\rm(S3)}.} Put $Y=D\otimes\bigoplus_{\chi\in X}\chi$ and $Z=P(A)$, families of local parameters over~$\Q$. By~(T), at almost every prime both are trivial on inertia with zero monodromy and $\Phi_v$ has the same eigenvalues on both. A Frobenius-semisimple parameter of this kind is determined by these eigenvalues, so $Y_v\cong Z_v$ outside a finite set $S'$ of places containing the archimedean one; in particular $Y$ and $Z$ have the same rank. Let $\lambda$ be a unitary Hecke character of~$\Q$. The family $Z\otimes\lambda=P(A)\otimes P(\lambda)$ has a functional equation by Proposition~\ref{ch4:prop-fe}(a). For $\chi\in X$, Proposition~\ref{ch4:prop-fe}(b) gives $D\otimes\chi\lambda\cong J\bigl(RP(\chi\lambda)\otimes P(\sigma)\bigr)=JP(\sigma_\chi)$, where $\sigma_\chi=\sigma\otimes\bigl((\chi\lambda)\circ N_{K/\Q}\bigr)$ is a cusp over~$K$; here $RP(\chi\lambda)=P((\chi\lambda)\circ N_{K/\Q})$ because restriction of characters corresponds to the norm in local class field theory. By Proposition~\ref{ch4:prop-fe}(b) again, $\Lambda(s,JP(\sigma_\chi))=\Lambda(s,P(\sigma_\chi))$ and $(JP(\sigma_\chi))^\vee\cong J(P(\sigma_\chi)^\vee)$, so the same holds for the duals. The family $P(\sigma_\chi)$ has a functional equation by Proposition~\ref{ch4:prop-fe}(a), applied to the lists $\{\sigma_\chi\}$ and $\{\mathbf 1_K\}$. Hence the completed products of $Y\otimes\lambda$ and of its dual are the products over $\chi\in X$ of those of $P(\sigma_\chi)$ and its dual. They converge absolutely in a right half plane, continue meromorphically, and satisfy~\eqref{ch4:eq-fe} with multiplier the product over $\chi\in X$ of the local constants of $P(\sigma_\chi)$, which is of the form $e^{A+Bs}$. So the hypotheses of the comparison argument of Section~\ref{ch4:sec-local} hold for $Y$, $Z$ and $S'$. Lemma~\ref{ch4:lem-comparison} gives
\[
 \operatorname{div}\mathcal Q(s,Y_v\otimes\xi)=\operatorname{div}\mathcal Q(s,Z_v\otimes\xi)
\]
for every $v\in S'$ and every unitary character $\xi$ of~$\Q_v^\times$.

Now let $v\notin S$ be a prime. If $v\notin S'$ then $Y_v\cong Z_v$ already. Let $v\in S'$. The parameter $Z_v$ is small by Proposition~\ref{ch4:prop-small}. So is $Y_v$, because $P(\sigma)$ is small and smallness is preserved by induction, direct sums and unitary twists. So are $Y_v\otimes\xi$ and $Z_v\otimes\xi$ for unitary~$\xi$. As in the first step of the proof of Proposition~\ref{ch4:prop-recovery}, the zeros of $\mathcal Q(s,V)$ for a small parameter $V$ are those of $1/L(s,V)$ and lie in $\operatorname{Re}s<\frac12$, while its poles lie in $\operatorname{Re}s>\frac12$. So the divisor determines $L(s,V)$, and
\[
 L(s,Y_v\otimes\xi)=L(s,Z_v\otimes\xi)\qquad\text{for every unitary character $\xi$ of $W_v$}.
\]
Since $v\notin S$, $D_v$ is trivial on inertia with zero monodromy, so $Y_v$ is a direct sum of characters of $W_v$ and has zero monodromy. Let $\kappa_1,\dots,\kappa_r$ be the distinct restrictions to $I_v$ of these characters, and $n_i$ the number of them, with multiplicity, whose restriction is~$\kappa_i$; so $\sum_in_i=\dim Y_v=\dim Z_v$. Each $\kappa_i$ is the restriction of a character $\mu_i$ of~$W_v$. Write $\mu_i=\mu_i^{u}|\cdot|^{a_i}$ with $\mu_i^u$ unitary and $a_i$ real, and put $\xi_i=(\mu_i^u)^{-1}$, so that $\xi_i|_{I_v}=\kappa_i^{-1}$. For a parameter $V$ with monodromy $N$, $L(s,V\otimes\xi_i)^{-1}=\det\bigl(1-v^{-s}\Phi_v\mid(\ker N\otimes\xi_i)^{I_v}\bigr)$ is a polynomial in $v^{-s}$ of degree $\dim(\ker N\otimes\xi_i)^{I_v}$, and its roots are the inverses of the eigenvalues of $\Phi_v$ on that space. For $V=Y_v$ the degree is~$n_i$. For $V=Z_v$, with monodromy $N_Z$, the space $(\ker N_Z\otimes\xi_i)^{I_v}$ is the twist by $\xi_i$ of the subspace $Z_v[\kappa_i]$ of $\ker N_Z$ on which $I_v$ acts by~$\kappa_i$. The subspaces $Z_v[\kappa_i]$ for distinct characters $\kappa_i$ are linearly independent, and their dimensions are the $n_i$, which add up to $\dim Z_v$. Hence $\ker N_Z=Z_v$, so $N_Z=0$, and $Z_v=\bigoplus_iZ_v[\kappa_i]$. Each $Z_v[\kappa_i]$ is stable under $W_v$, because $\kappa_i(hgh^{-1})=\mu_i(hgh^{-1})=\kappa_i(g)$ for $h\in W_v$, $g\in I_v$. The same decomposition holds for $Y_v$. On $Z_v[\kappa_i]\otimes\xi_i$ and on $Y_v[\kappa_i]\otimes\xi_i$ inertia acts trivially, $\Phi_v$ acts semisimply (parameters are Frobenius-semisimple), and its eigenvalues are read off from the common polynomial $L(s,Y_v\otimes\xi_i)^{-1}=L(s,Z_v\otimes\xi_i)^{-1}$. So $Z_v[\kappa_i]\cong Y_v[\kappa_i]$ for each~$i$, hence $Z_v\cong Y_v$. Taking traces gives~(S3), since the trace of $Y_v$ is $t_{D,v}\cdot\sum_{\chi\in X}\chi_v$.

\emph{Step 3: a twist-free part.} Let $(A,X)$ be a solution for $P$ and $(A',X')$ a solution for~$P'$. For every prime $v\notin S$, (S3) for both solutions gives
\[
 t_{A[X'],v}=t_{A,v}\sum_{\chi'\in X'}\chi'_v=t_{D,v}\sum_{\chi\in X}\chi_v\sum_{\chi'\in X'}\chi'_v=t_{A',v}\sum_{\chi\in X}\chi_v=t_{A'[X],v}.
\]
By~(M), $A[X']=A'[X]$.

Fix a solution $(A,X)$ for some $P\supseteq S$. Let $Q\supseteq P$ be a finite set of primes containing every prime at which some member of $A$ is not inertia-trivial or some $\chi\in X$ is ramified. Let $(A',X')$ be a solution for a set $P'\supseteq Q$. We compute the two sides of $A[X']=A'[X]$ after restriction to~$Q$.
\begin{itemize}
\item $A[X']|_Q=A$. Let $\pi\in A$ and $\chi'\in X'$. If $\chi'=1$, then $\pi\otimes\chi'=\pi$ is inertia-trivial outside $Q$ by the choice of~$Q$. If $\chi'\neq1$, then by (S1) $\chi'$ is ramified at some prime $u$, and $u\notin Q$ because $\chi'$ is unramified at $P'\supseteq Q$ by~(S2). Since $\pi$ is inertia-trivial at $u$, inertia acts on $P(\pi\otimes\chi')_u$ through the nontrivial character $\chi'_u|_{I_u}$. So $\pi\otimes\chi'\notin A[X']|_Q$. The trivial character occurs once in~$X'$.
\item $A'[X]|_Q=(A'|_Q)[X]$, since every $\chi\in X$ is unramified outside $Q$, so that $\pi'\otimes\chi$ is inertia-trivial at a prime outside $Q$ if and only if $\pi'$ is.
\item $A'|_Q=A'|_S$. Let $v\in Q\setminus S$. By (S3), $t_{A',v}=t_{D,v}\sum_{\chi'\in X'}\chi'_v$, and on $I_v$ the right side is constant, equal to the rank of~$A'$: $D_v$ is trivial on inertia because $v\notin S$, and each $\chi'$ is unramified at $v\in P'$ by~(S2). By~(O) every member of $A'$ is inertia-trivial at~$v$. So a member of $A'$ that is inertia-trivial outside $Q$ is inertia-trivial outside~$S$.
\end{itemize}
Hence $A=(A'|_S)[X]$. Restrict both sides to $S$. For $\pi'\in A'|_S$ and $\chi\in X$, the cusp $\pi'\otimes\chi$ is inertia-trivial at a prime $u\notin S$ if and only if $\chi$ is unramified at~$u$. Every $\chi\in X$ is unramified at $P\supseteq S$ by (S2), so $\pi'\otimes\chi\in A|_S$ only if $\chi$ is unramified everywhere, that is, $\chi=1$ by~(S1). So $A|_S=A'|_S$, and $A=(A|_S)[X]$.

Given two solutions $(A_1,X_1)$ and $(A_2,X_2)$ for sets containing $S$, with sets $Q_1,Q_2$ chosen as above, take a solution $(A_3,X_3)$ for a set containing $Q_1\cup Q_2$. Then $A_1|_S=A_3|_S=A_2|_S$. So $U=A|_S$ does not depend on the solution, and
\begin{equation}\label{ch4:eq-untwist}
 A=U[X]\qquad\text{for every solution $(A,X)$ for a set containing $S$}.
\end{equation}

\emph{Step 4: traces outside $S$.} Fix a prime $v\notin S$ and $g\in W_v$, and put $h(m)=t_{U,v}(g^m)-t_{D,v}(g^m)$ for integers $m\ge0$. Triangularising the matrices of $g$ in the representations involved, $h(m)=\sum_ia_i\lambda_i^m$ with finitely many distinct nonzero complex numbers $\lambda_i$ and complex $a_i$. Let $p_1$ be the number $p_0$ of (T) for the set $P=S_{\rm f}\cup\{v\}$, where $S_{\rm f}$ is the set of primes in~$S$. Let $s\ge p_1$ be a prime. By Lemma~\ref{ch4:lem-varying-prime}(a), applied to $l=v$, there is a prime $p\ge s$ such that the order of $v$ modulo $p$ divides~$s$. Let $(A,X)$ be a solution for $P$ obtained from this~$p$. For $m\ge0$ we have $d_v(g^{sm})=sm\,d_v(g)$, which is divisible by the order of $v$ modulo~$p$, so $\chi_v(g^{sm})=1$ for every $\chi\in X$ by~(S2). By (S3) at $g^{sm}$ and by~\eqref{ch4:eq-untwist},
\[
 |X|\,t_{D,v}(g^{sm})=t_{A,v}(g^{sm})=t_{U,v}(g^{sm})\sum_{\chi\in X}\chi_v(g^{sm})=|X|\,t_{U,v}(g^{sm}).
\]
Since $X$ is nonempty, $h(sm)=0$ for all $m\ge0$ and every prime $s\ge p_1$. By Lemma~\ref{ch4:lem-varying-prime}(b) all $a_i$ vanish, so $h(1)=0$, that is, $t_{U,v}(g)=t_{D,v}(g)$. This proves~(i).

\emph{Step 5: Satake data.} By (i) at $g=1$, the rank of $U$ equals $\dim D_v=n[K:\Q]$; in particular $U$ is nonempty, hence a list. At almost every prime $v$ all members of $U$ are spherical, $v$ is unramified in $K$ and $\sigma$ is spherical at every $w\mid v$. There (i) at $g=\Phi_v^m$, $m\ge0$, and Newton's identities show that the Satake multiset of $U$ at $v$ is the multiset of eigenvalues of $\Phi_v$ on~$D_v$. For $w\mid v$ with $f=f(w/v)$, the characteristic polynomial of $\Phi_v$ on $\Ind_{W_{K_w}}^{W_v}P(\sigma)_w$ is $\prod_{\alpha\in c_w(\sigma)}(T^f-\alpha)$. This proves~(ii). By the passage between lists and real isobaric sums described at the beginning of this section, $U$ is a weak induction of $\sigma$ to~$\Q$.
\end{proof}

The base change of Step~4 of the next sketch first produces transfers that may carry real shifts, and in rank two an auxiliary character. Lemma~\ref{ch4:lem-unshift} removes both. For a cusp $A$ over $F$ and a place $w$ of $K$ above a place $v$ at which $A$ is spherical, write $R(A)_w=\{\alpha^{f(w/v)}:\alpha\in c_v(A)\}$.

We separate the construction of the shifted list from the removal of its shifts. Write $P(U)$ for the family of local Langlands parameters of a cusp $U$ in unitary normalisation, and take direct sums for lists. Write $R$ for restriction from $F$ to $K$ at every place and $J$ for induction back to $F$, summed over places above each place. Use Weil parameters at infinity and Weil--Deligne parameters at finite places, retaining monodromy. Inertia invariants below are taken in the underlying Weil representation, before passing to the kernel of monodromy.

Call a family \emph{nice} if its completed Artin product $\Lambda$ and the product $\Lambda^\vee$ for its dual converge sufficiently far to the right, extend to entire functions bounded on closed vertical strips and satisfy
$\Lambda(s)=\varepsilon(s)\Lambda^\vee(1-s)$.
Use the product of local epsilon factors for the trace pullback of the standard adelic character of $\Q$, with self-dual measures.

\begin{proposition}[the restricted converse argument]\label{ch4:prop-restricted}
Let $A$ have rank $n\ge2$ and suppose every cusp over $K$ has weak induction to~$F$. Put $d=\max(n,3)$. Take $S$ to consist of the finite places of ramification of $A$ and the places above a rational prime $p$, and $T$ to consist of all places above~$S$. Assume the following three inputs.
\begin{enumerate}
\item There are irreducible Weil parameters $V_w$ of dimension $d-1$ with zero monodromy at $w\in T$. Call a cusp $B$ over $K$ of rank $d-1$ a test if its parameters there are unramified twists of $V_w$. For every unshifted list $H$ over $F$ of rank $d$, if
$RP(H)\otimes P(B)$ is nice and has zero inertia invariants throughout $T$ for every test, then a shifted list over $K$ realises the Satake data of $RP(H)$ almost everywhere.
\item For each $U=A$ and, if $n=2$, also for $U=\mathbf1$, there is a unitary Hecke character $\xi_U$ of $F$ such that $C=U\otimes\xi_U$ satisfies the following for every test $B$ and every weak induction $X$ of $B$. No member of $X$ is isomorphic to $C^\vee\otimes|\det|^{it}$ for any $t\in\R$. The family $P(C)\otimes JP(B)$ has zero inertia invariants throughout $S$ and is nice whenever $P(C)\otimes P(X)$ is nice.
\item For cusps $C,D$ over $F$ with $D$ outside the indicated twists of $C^\vee$, the family $P(C)\otimes P(D)$ is nice. The families $RP(C)\otimes P(B)$ and $P(C)\otimes JP(B)$ have the same completed products, dual products and global epsilon factors, with convergence sufficiently far to the right.
\end{enumerate}
Then a shifted list over $K$ realises $R(A)_w$ almost everywhere if $n\ge3$, and $R(A)_w\sqcup R(\chi)_w$ almost everywhere for some unitary Hecke character $\chi$ of $F$ if $n=2$.
\end{proposition}

\begin{proof}
Fix the test types first. Form $H$ from the twists $C$ of (2), choosing the two characters independently in rank two. A unitary determinant twist preserves cuspidality since it factors out of each unipotent constant term, and preserves irreducibility and unitarity. Thus $H$ has rank $d$.

For any test choose a weak induction $X$. By (2) and (3) each member of $X$ gives a nice pair with $C$. Finite products preserve entireness and strip bounds, and the functional equations multiply. Hence (2) gives niceness for $P(C)\otimes JP(B)$, and (3) transfers it to $RP(C)\otimes P(B)$. Here the exchange in (2) is essential: weak induction alone compares Euler factors only almost everywhere.

To transfer the vanishing, fix $w\mid v$ in $T$ and write $G=W_{F_v}$, $L=W_{K_w}$ and $I$ for inertia in $G$. Put $M=P(C)_v$, $N=P(B)_w$ on the underlying Weil spaces. By the projection formula (Proposition~\ref{ch4:prop-fe}(b)), $M\otimes\Ind_L^G N\simeq\Ind_L^G(M|_L\otimes N)$. A nonzero vector $z$ fixed by $I\cap L$ in the inducing space would give the function $li\mapsto lz$ on $LI$, zero elsewhere, a nonzero $I$-fixed vector of the induced representation, contradicting (2).

Taking the sum over $C$ now gives both conditions of (1). Twist the resulting shifted list by $(\xi_A\circ N_{K/F})^{-1}$. The norm of a uniformiser at $w$ has valuation $f(w/v)$ at $v$, so the unramified twist cancels exactly the multiplier on $R(A)_w$. In rank two it leaves $\chi=\xi_{\mathbf1}\xi_A^{-1}$ on the auxiliary term.
\end{proof}

\begin{lemma}[removing shifts and padding]\label{ch4:lem-unshift}
Let $K/F$ be a finite extension of number fields such that every cusp over $K$ has a weak induction to $F$, that is, a list over $F$ whose Satake data at almost every place $v$ are the union over $w\mid v$ of all $f(w/v)$-th roots of the members of the Satake multisets at the places~$w$. Let $A$ be a cusp over $F$ of rank~$n$ and $C$ a shifted list over~$K$.
\begin{enumerate}[label=(\alph*)]
\item If $C$ has Satake data $R(A)_w$ at almost every place $w$ of $K$, then all shifts of $C$ vanish, and $C$ is a weak base change of $A$ to~$K$.
\item Let $n=2$ and let $\chi$ be a unitary Hecke character of~$F$. If $C$ has Satake data $R(A)_w\sqcup R(\chi)_w$ at almost every place $w$, then all shifts of $C$ vanish, some member of $C$ is isomorphic to $\chi\circ N_{K/F}$, and the list obtained by removing one such member is a weak base change of $A$ to~$K$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following facts from the theory of Rankin--Selberg $L$-functions \cite[Proposition~3.6 and Theorem~5.3]{JS81a}, \cite[\S4]{JS81}, \cite[Theorem~5.2]{Sha81}. Let $U$ and $V$ be cusps over one number field and $S$ a finite set of places containing the archimedean ones and all places where $U$ or $V$ is not spherical. Then
\[
 L^S(s,U\times V^\vee)=\prod_{v\notin S}\ \prod_{a\in c_v(U),\,b\in c_v(V)}\bigl(1-ab^{-1}q_v^{-s}\bigr)^{-1}
\]
converges absolutely for real $s>1$ and is finite and nonzero there. As real $s$ decreases to $1$ it tends to a finite nonzero limit if $U\not\cong V$, and it has a simple pole if $U\cong V$. Moreover the product of the members of $c_v(U)$ has absolute value one, since the central character of $U$ is unitary.

Let $C$ consist of the pairs $(C_i,x_i)$, $1\le i\le k$. Put $H=\{A\}$ in case~(a) and $H=\{A,\chi\}$ in case~(b). Comparing the numbers of Satake parameters at one place, $C$ is nonempty.

\emph{A product identity.} Let $B$ be a cusp over $K$ and let $(V_j)$ be a weak induction of $B$ to~$F$. Let $S$ be a finite set of places of $F$ containing the archimedean places, the places ramified in $K$, the places below places of $K$ at which some $C_i$ or $B$ is not spherical or the hypothesis on $C$ fails, the places at which some member of $H$ or some $V_j$ is not spherical, and the places at which the weak induction fails its description. Let $S_K$ be the set of places of $K$ above~$S$. We claim that for real $s>1$ with $s+x_i>1$ for all~$i$,
\begin{equation}\label{ch4:eq-unshift}
 \prod_{i}L^{S_K}(s+x_i,C_i\times B^\vee)=\prod_{U\in H}\ \prod_jL^S(s,U\times V_j^\vee).
\end{equation}
Let $v\notin S$, $w\mid v$, $f=f(w/v)$, $a\in c_v(U)$ and $b\in c_w(B)$. Since $q_w=q_v^f$, we have
\[
 \prod_{\beta^f=b}\bigl(1-a\beta^{-1}q_v^{-s}\bigr)=1-a^fb^{-1}q_w^{-s}.
\]
The Satake multiset of $(V_j)$ at $v$ is the union over $w\mid v$ and $b\in c_w(B)$ of the roots $\beta$ of $T^f-b$. That of $C$ at $w$ is the union of the multisets $q_w^{-x_i}c_w(C_i)$, and by hypothesis it equals the union over $U\in H$ of the $a^f$, $a\in c_v(U)$. Multiplying these local identities over $a$, $b$ and $w\mid v$ and inverting, the Euler factors of the two sides of~\eqref{ch4:eq-unshift} at $v$ agree. Absolute convergence allows the factors to be grouped by the places of~$F$.

\emph{The shifts are nonnegative.} Let $t$ be the least shift and suppose $t<0$. Take $B=C_{i_0}$ with $x_{i_0}=t$ in~\eqref{ch4:eq-unshift}, and let $s$ decrease to $1-t>1$. The right side converges absolutely, uniformly on $[s_1,\infty)$ for each $s_1>1$, so it tends to a finite nonzero limit. On the left, every factor with $x_i=t$ has a simple pole or a finite nonzero limit, and the factor $i=i_0$ has a pole; every factor with $x_i>t$ tends to the finite nonzero value at $1-t+x_i>1$. So the left side is unbounded, a contradiction. Hence $x_i\ge0$ for all~$i$.

\emph{The shifts vanish.} At a place $w$ where the hypothesis on $C$ holds and every member is spherical, the product of the Satake parameters of $C$ has absolute value $q_w^{-\sum_ix_i\operatorname{rk}C_i}$, since each $C_i$ has unitary central character. The product of the members of $R(A)_w$, and of $R(\chi)_w$, has absolute value one for the same reason. Hence $\sum_ix_i\operatorname{rk}C_i=0$, and since all $x_i\ge0$, all $x_i=0$. In case~(a), $C$ is now a list of rank $n$ with Satake data $R(A)_w$ almost everywhere, that is, a weak base change of~$A$.

\emph{The padding in case {\rm(b)}.} Put $\chi_K=\chi\circ N_{K/F}$, a unitary Hecke character of $K$ with Satake data $R(\chi)_w$ at almost every $w$, and take $B=\chi_K$, with weak induction $(V_j)$. First apply the identity~\eqref{ch4:eq-unshift} with $H$ replaced by $\{\chi\}$ and $C$ by $\{\chi_K\}$, which satisfy its hypotheses: $L^{S_K}(s,\chi_K\times\chi_K^\vee)=\prod_jL^S(s,\chi\times V_j^\vee)$. The left side has a simple pole at $s=1$, and each factor on the right has a simple pole or a finite nonzero limit. So exactly one $V_j$ is isomorphic to~$\chi$. Now return to $H=\{A,\chi\}$ and the shifted list $C$, whose shifts vanish. On the right of~\eqref{ch4:eq-unshift} the factors $L^S(s,\chi\times V_j^\vee)$ contribute a simple pole at $s=1$, and the factors $L^S(s,A\times V_j^\vee)$ have poles or finite nonzero limits. So the right side is unbounded as $s$ decreases to~$1$. Hence some factor $L^{S_K}(s,C_i\times\chi_K^\vee)$ on the left has a pole, that is, $C_i\cong\chi_K$. Removing one such member from $C$ removes the multiset $R(\chi)_w$ at almost every~$w$. What remains is a list of rank two with Satake data $R(A)_w$ almost everywhere, a weak base change of~$A$.
\end{proof}

\begin{sourcesketch}
The source first proves weak induction to~$\Q$ for every almost everywhere spherical cusp form over every number field, and deduces the general case from it.

\emph{Step 1: base change along soluble towers.} Every cusp form $\sigma$ over every number field $F$ has \emph{tower base changes}: every twist of $\sigma$ by a Hecke character has a weak base change along every tower $F\subseteq F_1\subseteq\dots\subseteq F_r$ of cyclic extensions of prime degree, unramified above the places where the twist is unramified. A cyclic step is done either by cyclic base change of Arthur--Clozel type \cite{AC89}, or, for a quadratic step into a totally complex field, by a quadratic base change of the source's own, which needs temperedness at the places above one prime. That quadratic step first obtains automorphic induction along the step, by the cyclic theory, and then base change by a converse-theorem argument that needs temperedness at infinity of the cusp forms over the top field which are supercuspidal at some place. This temperedness comes from Step~2 over the totally complex top field, using the induction hypothesis of Source Theorem~\ref{ch4:st-weak}; for this reason Steps~1 and~2 are proved together. The same step provides the matching of local traces at split places for each step of prime degree.

\emph{Step 2: temperedness from one prime.} Let $K$ be totally complex and $\sigma$ a cusp form over $K$ whose local parameters at the places above a prime $p$ are bounded. By Step~1 and the induction of Step~3 below, $\sigma$ has a weak induction $A$ to~$\Q$. The bound at $p$ passes to~$A$. Over the totally real field $\Q$ temperedness at infinity follows, and it pulls back along the induction. For a general $F$ the source passes to $N=F(\zeta_3)$, which is totally complex and abelian over~$F$, chooses $p$ split completely in~$N$, and descends temperedness along the soluble tower $F\subseteq N$ using the trace matching of Step~1.

The passage of the bound to $A$ goes as follows. Let $X_p$ be the local parameter of $A$ at~$p$, a Weil--Deligne representation of the Weil group $W_{\Q_p}$. (i) \emph{A test by restriction.} Since $X_p$ is a sum of twists $W_i\otimes|\cdot|^{z_i}$ of irreducible representations, there is an open subgroup $H$ of finite index in $W_{\Q_p}$, the intersection of the kernels of the $W_i$, with the following property: if $E/\Q_p$ is a finite extension with $W_E\subseteq H$, then $X_p|_{W_E}$ is a sum of unramified characters $|\cdot|^{z_i}$, and $X_p$ is bounded as soon as every unramified character $|\cdot|^t$ occurring in $X_p|_{W_E}$ has $\operatorname{Re}t=0$. (ii) \emph{A global field realising the test.} The source constructs a totally real field $C$, Galois and soluble over $\Q$, with a place $u$ above $p$ such that $W_{C_u}\subseteq H$; it is the splitting field of a suitable polynomial. (iii) \emph{Base change and an identity of inductions.} Base change along the soluble tower $\Q\subseteq C$ turns $A$ into a unitary isobaric sum $B$ over $C$ whose parameter at $u$ is $X_p|_{W_{C_u}}$. On the other side, Mackey's formula for $K$ and $C$ and cyclic base change of Hecke characters give a unitary isobaric sum $T$ over $K$ with bounded local parameters everywhere and with the Satake parameters of $\operatorname{res}_K\operatorname{ind}_C^{\Q}\mathbf 1$ almost everywhere. Since $A$ is the weak induction of $\sigma$,
\[
\operatorname{ind}_C^{\Q}B\;=\;A\otimes\operatorname{ind}_C^{\Q}\mathbf 1\;=\;\operatorname{ind}_K^{\Q}\bigl(\sigma\otimes\operatorname{res}_K\operatorname{ind}_C^{\Q}\mathbf 1\bigr)\;=\;\operatorname{ind}_K^{\Q}(\sigma\otimes T)
\]
at almost all places. (iv) \emph{Comparison at $p$.} Equality almost everywhere forces equality of the gamma factors of the two sides twisted by characters, and hence, at $p$, the same unramified characters $|\cdot|^t$ occur in the two local parameters: an unramified character occurs in a local parameter if and only if the corresponding inverse $L$-factor vanishes. For an induced parameter, $|\cdot|^t$ occurs at $p$ if and only if it occurs at some place above $p$. So if $|\cdot|^t$ occurs in $X_p|_{W_{C_u}}$, it occurs in $\psi_w\otimes\tau_w$ for some place $w\mid p$ of $K$, where $\psi_w$ and $\tau_w$ are the local parameters of $\sigma$ and $T$. Both are bounded, so $\operatorname{Re}t=0$, and $X_p$ is bounded by~(i).

\emph{Step 3: induction to $\Q$ by a varying prime.} This is the new idea. Let $\sigma$ be a cusp form over $K$ with tower base changes, and fix a finite set $P$ of rational primes.

(a) \emph{An abelian twisting field.} For every sufficiently large prime~$p$, Source Theorem~\ref{ch4:st-density} supplies a CM field $c$, a field $k'$ abelian over~$\Q$, and the density condition, with every $\ell\in P$ unramified in $k'$ of residue degree dividing the order of $\ell$ modulo~$p$. The source base-changes $\sigma$ along the soluble tower $K\subseteq Kk'$ by Step~1, weakly induces each constituent from $Kk'$ down to~$c$, and induces solubly from $c$ to~$\Q$. The induction from $Kk'$ to $c$ is where all analytic estimates of the construction sit: counts in families, a trace formula, Rankin--Selberg bounds and Whittaker analysis. The primes dividing the discriminant of $K$ are put into~$P$, so the discriminants of $K$ and $k'$ are coprime; then $K\cap k'$ is unramified over $\Q$ at every prime, hence equal to $\Q$ by Minkowski's theorem, and since $k'/\Q$ is Galois the two fields are linearly disjoint, and Mackey's formula shows that $\bigoplus_\chi(\Ind_K^\Q\sigma)\otimes\chi$ is automorphic, $\chi$ running over the characters of $\Gal(k'/\Q)$.

(b) \emph{Removing the twists.} Writing $k$ for $k'$, this is hypothesis~(T) of Proposition~\ref{ch4:prop-varying-prime}, for every finite set $P$ of primes and every sufficiently large prime~$p$. That proposition, proved above, completes the step. Two solutions for different sets $P$ agree after twisting each by the characters of the other, by strong multiplicity one; this isolates one list $U$ with $A=U[X]$ for every solution. For a fixed prime $v$ outside the ramification of the induced family and a fixed $g$ in its Weil group, the difference of the traces of $U$ and of the induced family at $g^m$ is an exponential polynomial in~$m$. It vanishes on $s\Z_{\ge0}$ for every large prime $s$, through a prime $p$ with $\operatorname{ord}(v\bmod p)\mid s$, so it is zero by Lemma~\ref{ch4:lem-varying-prime}. So $U$ is a weak induction of $\sigma$ to~$\Q$.

\emph{Step 4: base change from induction.} Given a tempered prime for $K$ (Step~2) and weak induction from $K$ to $F$ for all cusp forms, every cusp form $\pi$ over $F$ has a weak base change to~$K$. In rank one this is composition with the norm. In rank two the source pads $\pi$ with an auxiliary unitary Hecke character $\chi$ of~$F$ to rank three and runs the rank-three argument below. This gives a real isobaric sum over $K$ with the Satake parameters of the restrictions of $\pi$ and $\chi$ almost everywhere. The source then removes $\chi$ with the help of a bound towards Ramanujan of Luo--Rudnick--Sarnak type. Lemma~\ref{ch4:lem-unshift}(b) performs this removal, and the removal of the shifts, by Rankin--Selberg theory alone.
Proposition~\ref{ch4:prop-restricted} isolates the converse argument for both ranks. In the source the test types bound the conductors of their local inductions at the exceptional places. This permits a single highly ramified twist for each starting cusp, uniform in the tests. At the places above $p$ the prescribed irreducible parameters of the unitary tests are bounded, so the tempered prime gives temperedness at infinity. The proposition takes the analytic and exchange assertions as hypotheses, so it has no separate use for this temperedness. In ranks at least three Lemma~\ref{ch4:lem-unshift}(a) finishes the argument.

\emph{Step 5: general $F\subseteq K$, by a finite selection of candidates.} Let $\sigma$ be an almost everywhere spherical cusp form of rank $m$ over $K$, put $n=m[K:F]$, and let $M$ be the Galois closure of $F$ over~$\Q$. The inputs are: weak induction to $\Q$ over $F$ and over~$M$, weak base change from $\Q$ to $F$ and to $M$ (Step~4), and tower base changes of the cusp forms over $F$ and~$K$. Write $I_\sigma$ for the family of multisets over $F$ prescribed in~(a) of Source Theorem~\ref{ch4:st-weak}: at almost every finite place $v$ of $F$ it is a multiset of $n$ nonzero complex numbers. It is a formal object; the task is to realise it almost everywhere by a unitary real isobaric sum over~$F$.

(a) \emph{The restriction to $M$ is automorphic.} The source first shows that the restriction of $I_\sigma$ to $M$, defined place by place as in~(b) of Source Theorem~\ref{ch4:st-weak}, agrees almost everywhere with the Satake parameters of a unitary isobaric sum $U$ over~$M$. It multiplies by a virtual combination $\Delta=\sum_ic_i\xi_i$ of unramified Hecke characters of $M$, invariant under $\Gal(M/\Q)$ and cancellable (if $\Delta\cdot b$ vanishes almost everywhere for a virtual sum $b$, so does~$b$), for which $\Delta$ times the restriction is a virtual sum of cusp forms, and then removes $\Delta$ by strong multiplicity one for virtual sums.

(b) \emph{Finitely many candidates.} For every constituent $P$ of $U$, only finitely many cusp forms $\pi$ over $F$, up to equality of Satake parameters at almost all places, have a base change to $M$ containing~$P$; and any two cusp forms over $M$ that occur in the base change of the same $\pi$ are twists of Galois conjugates of each other under $\Gal(M/F)$. Collecting these forms for all constituents of $U$ gives a finite list $g_1,\dots,g_J$ of almost everywhere spherical cusp forms over $F$ such that every cusp form over $F$ whose base change to $M$ shares a constituent with $U$ has almost everywhere the Satake parameters of some~$g_j$.

(c) \emph{A twist that isolates $I_\sigma$ at finitely many primes.} Call a rational prime \emph{good} if it lies outside a finite set of primes fixed in advance, at which the $g_j$, the characters $\xi_i$ and the Galois conjugates of the constituents of $U$ may ramify. Let $\Sigma$ be a finite set of good primes. The source chooses a Hecke character $\chi$ of $F$, unramified almost everywhere, with the following property: whenever $\gamma\in\Gal(M/\Q)$ moves $F$ and the $\gamma$-conjugate of $\chi\circ N_{M/F}$ equals $(\chi\circ N_{M/F})\,\xi$ for a Hecke character $\xi$ of $M$, the character $\xi$ is ramified at some place above every $\ell\in\Sigma$. The twist $\sigma\otimes(\chi\circ N_{K/F})$ has a weak induction to $\Q$, and weak base change from $\Q$ to $F$ and to $M$ yields unitary isobaric sums $S$ over $F$ and $S_M$ over $M$ with
\[
S\otimes\chi\;=\;\operatorname{res}_F\operatorname{ind}_F^{\Q}(\chi\, I_\sigma),\qquad S_M\otimes(\chi\circ N_{M/F})\;=\;\operatorname{res}_M\operatorname{ind}_F^{\Q}(\chi\, I_\sigma)
\]
at almost all places. By Mackey's formula the right-hand side over $F$ is $\chi\,I_\sigma$ plus terms attached to the nontrivial double cosets, which are twisted by Galois conjugates of $\chi$. The choice of $\chi$ makes those terms ramified above~$\Sigma$. Hence at every place $u$ of $F$ above a prime of $\Sigma$, where $I_\sigma$ is unramified, the unramified part of the local parameter of $S$ is the local parameter of $I_\sigma$: each unramified character occurs in both with the same multiplicity.

(d) \emph{A rank count.} Comparing $S_M$ with $U$ by means of the Galois-conjugation structure of~(b), the source shows that the constituents of $S$ that have almost everywhere the Satake parameters of some $g_j$ have total rank at least~$n$. They are unramified at the places above~$\Sigma$, so by~(c) their Frobenius eigenvalues there lie, with multiplicity, among the $n$ eigenvalues of $I_\sigma$. Therefore the total rank is exactly $n$, and, with $c_j\in\{0,1,\dots,n\}$ the number of constituents of $S$ matching $g_j$,
\[
\sum_{j=1}^{J}c_j\,\tr g_j(\Phi_u^{\,k})\;=\;\tr I_\sigma(\Phi_u^{\,k})\qquad(k\ge0)
\]
at every place $u$ of $F$ above a prime of~$\Sigma$, with $\Phi_u$ a Frobenius element at~$u$ and $\tr g_j(\Phi_u^k)$ the $k$-th power sum of the Satake parameter of~$g_j$.

(e) \emph{Compactness.} The vector $c=(c_j)$ lies in the finite set $\{0,\dots,n\}^J$. If no single $c$ satisfied the identity of~(d) at all places above all good primes, choose for each $c$ a good prime $\ell_c$ where it fails, and apply~(d) to $\Sigma=\{\ell_c\}$: the vector it produces fails at some $\ell_c\in\Sigma$, a contradiction. So one $c$ works at every good prime. The isobaric sum in which each $g_j$ occurs $c_j$ times, all shifts zero, is then a weak induction of $\sigma$ from $K$ to~$F$: its power sums agree with those of $I_\sigma$ at almost every place, and a multiset of $n$ complex numbers is determined by its power sums.

Weak base change from $F$ to $K$ then follows from Step~4, given a tempered prime for~$K$ (Step~2).
\end{sourcesketch}

\subsection{The density theorem}

Call a CM field $c$ a \emph{base field} if every finite place of $c$ is unramified over its maximal totally real subfield, $c$ contains a real quadratic field, and $c$ contains $\Q(\sqrt{-d})$ for some $d\equiv7\bmod8$. For a field $E$ with $k'\subseteq E\subseteq L$, $L/k'$ Galois, we say that $E$ is a \emph{nilpotent layer} if $\Gal(L/E)$ is nilpotent.

\begin{sourcethm}[Density of cusp forms with non-soluble base change]\novel\label{ch4:st-density}
Assume that for each prime $p$ there is one choice $\Phi$ of supports on the levels of the $p$-adic families of Steps~4--5 of the sketch below with two properties: (\emph{automorphy criterion}) every guarded setting with $a=1$ and rank $N>p$ has a further setting containing a class whose far part frequently carries, for every pinning over every finite extension of $\Q_p$, a critical point relative to~$\Phi$; and (\emph{support condition}) for every class and every weight $w_1$ with $2(p^2-1)\mid w_1$, eventually along the far part the support given by $\Phi$ is closed and its classical points of weight $w_1$ are automorphic, i.e.\ their pure Galois representations are matched by cusp forms. Let $K_0$ be a number field and $Z$ a finite set of primes. For every sufficiently large prime $p$ there are number fields $c\subseteq k'\subseteq M\subseteq L$ with $M=K_0k'$, where $c$ is a base field, $k'/c$ is Galois with abelian group, $L/k'$ and $L/c$ are Galois, $L$ is finite over $\Q$, $k'$ is abelian over~$\Q$, and every $\ell\in Z$ is unramified in $k'$ with residue degree dividing the order of $\ell$ modulo~$p$, such that the following holds. For every $N_0$ there is a prime $N\ge N_0$ such that for every $g_0$ there exist
\begin{itemize}
\item for each embedding $\tau$ of $c$ a set $l(\tau)$ of $N$ distinct integers, with $l(\bar\tau)=-l(\tau)$ and gap at least $\max(g_0,2)$,
\item disjoint nonempty finite sets $D$ and $B$ of split places of $c$, stable under complex conjugation, and an integer $e_0\ge N$,
\end{itemize}
and $\delta>0$, $x_0$ such that for every $x\ge x_0$ some integer $e\in[x,2x]$ has at least $\delta\bigl(\prod_{w\in D}q_w^{e}\bigr)^{N(N+1)/4}$ distinct (in particular finitely many) systems $t=(t_w)_{w\notin D\cup B}$ of the following kind: $t$ is the system of Satake parameters outside $D\cup B$ of a conjugate self-dual, regular algebraic cusp form $f$ of rank $N$ over $c$ with infinitesimal character $l(\tau)$ at each~$\tau$, which is supercuspidal with a nonzero vector fixed by the mirahoric congruence subgroup of level $e_0$ at each $w\in B$, and has a simple stratum of level $e$ at each $w\in D$; and $t$ admits a weak base change to $M$ and to every nilpotent layer~$E$.
\end{sourcethm}
\leanref{ArtinAllFields.EF.EveryFieldAutomorphy.proportion}

\noindent The hypothesis is not left open in the source: it is proved there from an ordinarity theorem on parallel loci of the families (Section~\ref{ch4:ssec-engines}), and it is consumed in Step~5 of the sketch below. All the data after ``there exist'' are chosen by the theorem; none of them is prescribed. ``A simple stratum of level $e$ at $w$'' means: for some uniformiser $\varpi$, some nontrivial additive character $\psi_0$ of the residue field and some matrix $\beta$ over the residue field with irreducible characteristic polynomial, a nonzero vector in the span of the translates of $f$ transforms under $1+\varpi^{e-1}M_N(\cO_w)$ by $1+\varpi^{e-1}x\mapsto\psi_0(\tr\beta\bar x)$. The weak base changes are real isobaric sums, possibly with shifts.

\begin{sourcesketch}
\emph{Step 1: the fields.} Replace $K_0$ by its normal closure~$M_0$. For every large $p$ not in $Z$ the source constructs a CM field $c$, abelian over~$\Q$, adapted to~$p$: it is a base field, $p$ does not divide $[c:\Q]$, $p^{2j+1}$ is a norm $a\bar a$ of some $a\in c$, and local conditions hold at~$p$. It takes $k'=c(\mu_p)$. It also checks that $M_0$ is unramified above $p$ with $[M_0:\Q]<p$ and surjective cyclotomic character on $G_{M_0c}$. The residue degrees of the $\ell\in Z$ in $k'$ are the orders of the $\ell$ modulo~$p$. This construction is Proposition~\ref{ch4:prop-cm-fields}, proved in full in Section~\ref{ch4:ssec-fields}.

\emph{Step 2: rank and gap.} Choose an odd prime $N=2b+1>N_0+p$ with $N\equiv1\bmod p-1$, which Dirichlet's theorem allows, and enlarge the gap parameter by the factor $g_0+1$.

\emph{Step 3: a crystalline weight.} A result of potential diagonalisability at $p$ gives a weight $w$ with $2(p^2-1)\mid w$ such that every local lift of the relevant kind, of weight~$w$, becomes connected to a fixed crystalline lift after a finite Galois extension of the local field.

\emph{Step 4: counting.} For such data there are then a datum of rank $N$ with the required gap, and a number $\delta>0$, such that, for all large~$e$, at least $\delta\bigl(\prod_{w\in D}q_w^{e}\bigr)^{N(N+1)/4}$ of the Satake systems $t$ of level $e$ carry an $\ell$-adic Galois representation~$r$ with three properties. First, $r$ is eligible: conjugate self-dual, irreducible, residually trivial on the part cut out by the cyclotomic character modulo~$p$, ordinary and triangular at the moving places, and of the required local shape at some place. Second, $r$ is pure. Third, whenever $r$ is automorphic over an extension $K\supseteq c$, the system $t$ has a weak base change to~$K$. The count is a count of eligible automorphic forms on definite unitary groups, and it is the only place where the exponent $N(N+1)/4$ arises.

\emph{Step 5: automorphy after towers.} This is the second new ingredient. The source proves that every such $r$ becomes automorphic over a suitable enlargement of the tower. The route passes from an integral model of $r$ to a Newton exponent, to independent and separated points of a $p$-adic family, to a criterion of criticality on a far part of the family, to congruences at full level, and by Newton approximation and versality to a classical critical point close to~$r$. The classical points of the family are automorphic, and so is~$r$.

\emph{Step 6: descent to intermediate fields.} Using a place where $r$ has the required local shape, together with the connection of Step~3 and local fields of bounded degree inside $M_0$, the source descends the automorphy of Step~5 to every field $K$ with $k'\subseteq K\subseteq M_0k'$. The source takes $L=M_0k'$; it contains $M=K_0k'$ and every nilpotent layer. The final descent, from the tops of the auxiliary towers supplied by Step~5 to each such field, is Proposition~\ref{ch4:prop-tower-descent}, which is proved in full in Section~\ref{ch4:ssec-descent}.

\emph{Step 7: assembly.} By Step~4, automorphy of $r$ over these fields yields the weak base changes of $t$ to $M$ and to every nilpotent layer, and the count of Step~4 gives the lower bound, with $e$ the least integer $\ge x$.
\end{sourcesketch}

\subsection{The auxiliary fields}\label{ch4:ssec-fields}

Step~1 of the last sketch, and Step~3(a) of the sketch of the weak transfers, use a CM field adapted to a large prime~$p$. Its construction is elementary but explicit, and we give it in full. We write $G=\Gal(\overline\Q/\Q)$ and $G_E$ for the subgroup fixing a field $E\subseteq\overline\Q$, $\varepsilon:G\to\Z_p^\times$ for the $p$-adic cyclotomic character and $\omega:G\to\mathbb{F}_p^\times$ for its reduction modulo~$p$. For a positive integer $m$ which is not a square, $\chi_m:G\to\{\pm1\}$ is the quadratic character of $\Q(\sqrt{-m})$. We use Chebotarev's theorem in the form: in a finite Galois extension of number fields every conjugacy class of the Galois group is the class of the arithmetic Frobenius at infinitely many unramified places \cite[Theorem~VII.13.4]{Neu99}. For cyclotomic fields this is Dirichlet's theorem on primes in progressions.

\begin{proposition}[auxiliary CM fields]\label{ch4:prop-cm-fields}
Let $M/\Q$ be a finite Galois extension. For every sufficiently large prime $p$ and every finite set $Z$ of primes with $p\notin Z$ there are positive integers $d<q$, both $\equiv7\bmod8$, with $q$ prime, a continuous surjection $s=(s_1,s_2,s_3):G\to\{\pm1\}^3$ trivial on complex conjugation, and a continuous character $\nu:G\to\mathbb{F}_p^\times$ with the following properties. Let $c$ be the fixed field of the common kernel of $\chi_d,\chi_q,s$ and $\omega/\nu$, and put $k'=c(\mu_p)$.
\begin{enumerate}
\item $c$ is an abelian CM field of degree prime to $p$, every finite place of $c$ is unramified over its maximal totally real subfield, $c$ contains $\Q(\sqrt{-d})$ and the real quadratic field $\Q(\sqrt{dq})$, and $a\bar a=p^{2j+1}$ for some integer $a$ of $c$ and some $j\ge0$, where the bar is complex conjugation.
\item At every $\ell\in Z$ the characters $\chi_d,\chi_q,s,\nu$ are trivial on the decomposition group. Hence $k'/\Q$ is abelian and unramified at $\ell$, with residue degree the order of $\ell$ modulo~$p$.
\item At $p$ the characters $\chi_d,s,\nu$ are trivial on the decomposition group and $\chi_q$ is unramified and nontrivial there. Every completion of $c$ above $p$ is the compositum of $\Q_p(\mu_p)$ and the unramified quadratic extension of $\Q_p$. The decomposition group at $p$ in $\Gal(c/\Q)$ is the kernel of $(\chi_d,s)$, so the places of $c$ above $p$ correspond to the values of $(\chi_d,s)$ on $G$.
\item $p>[M:\Q]$, $M$ is unramified at $p$, and $\varepsilon(G_{Mc})=\Z_p^\times$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $p>\max(7,[M:\Q])$ unramified in~$M$. Let $N=8\prod_{\ell\in Z}\ell$ and $y=(p-1)/2$. Since $p$ is prime to $Ny^2$, there is $j\ge1$ with $p^{2j}=1+Ny^2t$ for a positive integer~$t$. Put $d=Npt-1$. Then
\[
(y+1)^2+dy^2=2y+1+Npty^2=p+p(p^{2j}-1)=p^{2j+1},
\]
so $a=y+1+y\sqrt{-d}$ satisfies $a\bar a=p^{2j+1}$. Also $d\equiv7\bmod8$, and $-d\equiv1\bmod Np$, so $-d$ is a square in $\Q_\ell$ for $\ell\in Z$ (for $\ell=2$ because $-d\equiv1\bmod8$) and in~$\Q_p$. Thus $\chi_d$ is trivial on the decomposition groups at $Z$ and at~$p$.

By Dirichlet's theorem and the Chinese remainder theorem choose a prime $q>d$ with $q\equiv-1\bmod N$ and $-q$ a non-square modulo~$p$. Then $q\equiv7\bmod8$, $-q$ is a square in $\Q_\ell$ for $\ell\in Z$, and $\chi_q$ is unramified and nontrivial at~$p$. In the same way choose distinct primes $r_0,\dots,r_3$, different from $q$ and $p$, with $r_i\equiv-1\bmod Np$, and put $s_i=\chi_{r_i}\chi_{r_0}$ for $i=1,2,3$. Each $\chi_{r_i}$ is odd, so $s$ is trivial on complex conjugation, and each $s_i$ is trivial on the decomposition groups at $Z$ and at $p$ since $-r_i\equiv1\bmod Np$. An inertia group at $r_i$ acts nontrivially on $\Q(\sqrt{-r_i})$ and trivially on the fields of the other $\chi_{r_k}$, so its image under $s$ is the $i$-th coordinate vector; hence $s$ is surjective.

Let $E$ be the compositum of $M$, $\Q(\sqrt{-d})$, $\Q(\sqrt{-q})$ and the fields cut out by $s$. By Chebotarev's theorem choose a prime $R\notin Z\cup\{p\}$, unramified in $E$, which splits completely in the splitting field of the polynomials $X^{p-1}-\ell$ for $\ell\in Z\cup\{p\}$; this field contains $\mu_{p-1}$. Then $p-1$ divides $R-1$ and every $\ell\in Z\cup\{p\}$ is a $(p-1)$-st power modulo~$R$. Let $\nu$ be the composite of the cyclotomic character modulo $R$, $G\to\mathbb{F}_R^\times$, with a surjection $\mathbb{F}_R^\times\to\mathbb{F}_p^\times$. Since $\mathbb{F}_R^\times$ is cyclic, the kernel of that surjection is the group of $(p-1)$-st powers. So $\nu$ is unramified outside $R$ and $\infty$, and the arithmetic Frobenius at each $\ell\in Z\cup\{p\}$, which maps to $\ell\bmod R$, lies in its kernel: $\nu$ is trivial on these decomposition groups. As $\Q(\mu_R)/\Q$ is totally ramified at $R$, $\nu$ maps the inertia group at $R$ onto $\mathbb{F}_p^\times$; this inertia group fixes $E$, because $R$ is unramified in $E$, and fixes all $p$-power roots of unity, because $R\ne p$.

(1) $\Gal(c/\Q)$ embeds into $\{\pm1\}^2\times\{\pm1\}^3\times\mathbb{F}_p^\times$, so $c$ is abelian of degree dividing $32(p-1)$, prime to~$p$. Complex conjugation $\tau$ acts nontrivially on $\Q(\sqrt{-d})\subseteq c$, and is central, so its fixed field is totally real and $c$ is CM. The field $c$ contains $\Q(\sqrt{dq})$, which is real quadratic because the prime $q>d$ does not divide $d$. Since $-d$ and $-q$ are $\equiv1\bmod 4$, the discriminants of $\Q(\sqrt{-d})$ and $\Q(\sqrt{-q})$ divide $d$ and $q$ respectively, and they are coprime; so no prime ramifies in both fields. An inertia group of $c/\Q$ containing $\tau$ would act nontrivially on both fields. So no inertia group contains $\tau$, and $c$ is unramified over its maximal totally real subfield at every finite place.

(2) At $\ell\in Z$ the characters $\chi_d,\chi_q,s,\nu$ are trivial on the decomposition group. The field $k'$ is the fixed field of the common kernel of $\chi_d,\chi_q,s,\nu,\omega$, so $k'/\Q$ is abelian, and on the decomposition group at $\ell$ this family reduces to $\omega$, which is unramified at $\ell\ne p$ and sends the Frobenius to $\ell\bmod p$. This gives the residue degree.

(3) On the decomposition group at $p$ the family $(\chi_d,\chi_q,s,\omega/\nu)$ reduces to $(1,\chi_q,1,\omega)$. Its image is $\{\pm1\}\times\mathbb{F}_p^\times$ in these two coordinates: $\omega$ maps inertia onto $\mathbb{F}_p^\times$ while $\chi_q$ is trivial on inertia, and a Frobenius element gives the sign. So the completion is the compositum of $\Q_p(\mu_p)$ and the unramified quadratic extension. The decomposition group $D$ lies in the kernel of $(\chi_d,s)$. Conversely, if $g$ is in that kernel, some $h\in D$ has the same values of $(\chi_q,\omega/\nu)$, and $gh^{-1}$ lies in the common kernel, so $g=h\in D$.

(4) The first two assertions hold by the choice of~$p$. Let $u\in\Z_p^\times$. Since $\Q_p(\mu_{p^\infty})/\Q_p$ is totally ramified with group $\Z_p^\times$, there is $i$ in an inertia group at $p$ with $\varepsilon(i)=u$. It fixes $E$, which is unramified at $p$, and $\nu(i)=1$. Choose $h$ in the inertia group at $R$ with $\nu(h)=\omega(i)$. Then $hi$ fixes $M$, the two imaginary quadratic fields and the fields of $s$, and $(\omega/\nu)(hi)=\omega(i)/\nu(h)=1$ because $\omega(h)=1$. So $hi\in G_{Mc}$, and $\varepsilon(hi)=\varepsilon(i)=u$.
\end{proof}

In the source, (1) says that $c$ is a base field in the sense of the last subsection. The character $\nu$ agrees locally with the trivial character at the prescribed primes, and its independent inertia at $R$ cancels $\omega$ on $c$ without restricting the $p$-adic cyclotomic character; this is~(4).

\subsection{Descent through independently ramified towers}\label{ch4:ssec-descent}

The descent in Step~6 of the last sketch ends with a general principle, which we state and prove. It turns automorphy at the top of many auxiliary towers into automorphy at the bottom. The towers are required to ramify at fresh primes. This is what separates the character twists that an induction introduces.

Let $p$ be a prime and fix a field isomorphism $\iota:\overline{\Q}_p\to\C$. Let $H$ be a number field and $r:G_H\to\GL_m(\overline\Q_p)$, $m\ge1$, a continuous representation. A \emph{shifted list} over $H$ is as in the conventions of Section~\ref{ch4:sec-statements}, a finite family of pairs of a cusp and a real shift; it is empty only if the family is. We say that it \emph{matches $r$ at} a finite place $u$ of $H$ at which $r$ is unramified if every member is spherical at $u$ and its Satake multiset at $u$ is the image under $\iota$ of the multiset of eigenvalues of $r(\mathrm{Frob}_u)$, with $\mathrm{Frob}_u$ a geometric Frobenius element at~$u$. For finite sets $T$ and $B$ of primes, a tower $H=H_0\subset H_1\subset\dots\subset H_h$ with $h\ge1$ is \emph{admissible for $(T,B)$} if every step $H_i/H_{i-1}$ is cyclic of prime degree, every place of $H_{i-1}$ above a prime of $T$ splits completely in $H_i$, and $H_i/H_{i-1}$ is ramified at some place above a prime not in~$B$.

\begin{proposition}[descent through independently ramified towers]\label{ch4:prop-tower-descent}
Let $K$ be a totally complex number field and $r:G_K\to\GL_m(\overline\Q_p)$, $m\ge1$, a continuous representation, unramified at every place not above a finite set $S$ of primes. Assume that for all finite sets $T$ and $B$ of primes with $T\cap S=\emptyset$ there are a tower over $K$ admissible for $(T,B)$ and a shifted list over its top field $K_h$ that matches $r|_{G_{K_h}}$ at almost every place and at every place above~$T$. Then there is a shifted list over $K$ that matches $r$ at every finite place not above~$S$.
\end{proposition}

\begin{proof}
We use four standard facts. (SMO) Two shifted lists over a number field whose Satake multisets agree at almost all places coincide up to order and isomorphism, by the classification of isobaric sums \cite[Theorem~4.4]{JS81}. (Ch) In a finite Galois extension of number fields every conjugacy class of the Galois group contains geometric Frobenius elements at infinitely many unramified places \cite[Theorem~VII.13.4]{Neu99}. (BC) and (AI) For a cyclic extension $E/H$ of prime degree there are base change and automorphic induction of Arthur and Clozel \cite[Chapter~III, Theorems~4.2 and~6.2]{AC89}, in the following form. Every shifted list $N$ over $H$ has a base change $N_E$ over $E$. If $N$ is spherical at a finite place $v$, then $N_E$ is spherical at every $w\mid v$ with Satake multiset the $f(w/v)$-th powers of that of $N$ at~$v$. If $v$ splits completely in $E$, the local components of $N_E$ at each $w\mid v$ are those of $N$ at~$v$. Every shifted list $X$ over $E$ has an induction $\Ind_E^HX$ over $H$ whose Satake multiset at almost every $v$ is the union over $w\mid v$ of all $f(w/v)$-th roots of the members of that of $X$ at~$w$. Both operations are additive, and by (SMO) they are determined by these properties. For a Hecke character $\chi$ of finite order and a shifted list $N$ we write $\chi N$ for the twist of every member. Characters of Galois groups are regarded as Hecke characters by class field theory, with geometric Frobenius elements corresponding to uniformisers; their values at Galois elements are carried to $\overline\Q_p$ by $\iota^{-1}$. A \emph{sublist} of a shifted list is a subfamily. Two shifted lists are \emph{disjoint} if no member of one is isomorphic, with the same shift, to a member of the other. For an extension $H$ of $K$ we write $r$ also for $r|_{G_H}$; it is unramified at every place not above~$S$.

\emph{Step A: one step.} Let $F\supseteq K$ be a finite extension and $D\supseteq S$ a finite set of primes, and assume:
\begin{itemize}
\item[$(\mathrm H_{F,D})$] for all finite sets $T$, $B$ of primes with $T\cap D=\emptyset$ there are a tower over $F$ admissible for $(T,B)$ and a shifted list over its top field matching $r$ at almost every place and at every place above~$T$.
\end{itemize}
Let $L/F$ be cyclic of prime degree $l$, and suppose that some shifted list over $L$ matches $r$ at almost every place. We show that some shifted list over $F$ matches $r$ at every finite place not above~$D$.

Let $N$ be the induction to $F$ of the given list, and $\Delta$ the set of the $l$ characters of $\Gal(L/F)$. At almost every place $v$ of $F$ the Satake multiset of $N$ is
\begin{equation}\label{ch4:eq-delta}
 \{\iota(\alpha)\,\delta(\mathrm{Frob}_v):\ \alpha\text{ an eigenvalue of }r(\mathrm{Frob}_v),\ \delta\in\Delta\}.
\end{equation}
Indeed, if $v$ splits in $L$ there are $l$ places above it, each contributing the eigenvalues of $r(\mathrm{Frob}_v)$, and every $\delta(\mathrm{Frob}_v)$ is~$1$. If $v$ is inert, the place above it has residue degree $l$, contributes the $l$-th powers of these eigenvalues, and induction returns all $l$-th roots of each; these are the products with the $l$ distinct values $\delta(\mathrm{Frob}_v)$, which are the $l$-th roots of unity.

Fix a finite set $T$ of primes with $T\cap D=\emptyset$. Let $B$ be a finite set of primes containing $S$ and the primes below the places of $F$ ramified in~$L$. By $(\mathrm H_{F,D})$ choose a tower $F=H_0\subset\dots\subset H_h$ admissible for $(T,B)$, and a shifted list $X_h$ over $H_h$ matching $r$ at almost every place and above~$T$. Put $N_0=N$ and $N_i=(N_{i-1})_{H_i}$. By the power formula of (BC), at almost every place $u$ of $H_i$ the Satake multiset of $N_i$ is given by~\eqref{ch4:eq-delta} with $\mathrm{Frob}_v$ replaced by $\mathrm{Frob}_u$ and $\delta$ by its restriction to $G_{H_i}$. So the Satake multisets of $N_h$ and of $\sum_{\delta\in\Delta}\delta X_h$ agree at almost all places, and $N_h=\sum_{\delta\in\Delta}\delta X_h$ by~(SMO). Since the trivial character lies in $\Delta$, $X_h$ is a sublist of~$N_h$.

Now fix $1\le i\le h$ and write $H=H_{i-1}$, $E=H_i$, $e=[E:H]$, which is prime. Let $\chi$ be a generator of the group of characters of $\Gal(E/H)$.

(a) \emph{The lists $\chi^aN_{i-1}$, $0\le a<e$, are pairwise disjoint.} Twisting by a power of $\chi$, it suffices to show that $N_{i-1}$ and $\chi^bN_{i-1}$ are disjoint for $0<b<e$. Suppose not. Then some member $\pi$ of $N_{i-1}$ and its twist $\chi^b\pi$ both occur in $N_{i-1}$. By admissibility $E/H$ is ramified at a place $u_0$ above a prime not in $B$. Choose $\tau$ in an inertia subgroup of $G_H$ at $u_0$ acting nontrivially on~$E$. Since $B\supseteq S$, $r(\tau)=1$. The place of $F$ below $u_0$ is unramified in $L$, so $\tau$ acts trivially on $LH$, and every $\delta\in\Delta$ restricted to $G_H$ is trivial at~$\tau$. The image of $\tau$ generates $\Gal(E/H)$, so $\zeta=\chi^b(\tau)$ is a nontrivial $e$-th root of unity. Let $|\cdot|$ be the absolute value of $\overline\Q_p$ and fix $0<\epsilon<1$ with $\epsilon<|\zeta'-1|$ for all nontrivial $e$-th roots of unity $\zeta'$ in $\overline\Q_p$. By continuity of $r$ there is an open normal subgroup $U$ of $G_H$ fixing $E$ and $L$ such that every entry of $r(g)-1$ has absolute value less than $\epsilon$ for $g\in U$. By~(Ch), applied to the finite Galois extension of $H$ fixed by $U$, there is a place $u$ of $H$ with a geometric Frobenius element $g\in\tau U$, such that $u$ lies above no prime of $B$, $N_{i-1}$ is spherical at $u$, and the description~\eqref{ch4:eq-delta} holds at~$u$. Then $r(g)=r(g')$ with $g'=\tau^{-1}g\in U$. If $x$ is an eigenvector of $r(g')$ with eigenvalue $\lambda$, scaled so that its largest coordinate has absolute value~$1$, then $|\lambda-1|$ is at most the largest absolute value of a coordinate of $(r(g')-1)x$, which is less than $\epsilon$ by the ultrametric inequality. So every eigenvalue $\lambda$ of $r(g)$ satisfies $|\lambda-1|<\epsilon$. Every $\delta\in\Delta$ restricted to $G_H$ takes the value $\delta(\tau)=1$ at~$g$. By~\eqref{ch4:eq-delta}, every Satake parameter $y$ of $N_{i-1}$ at $u$ satisfies $|\iota^{-1}(y)-1|<\epsilon$, hence $|\iota^{-1}(y)|=1$. But the Satake multiset of $N_{i-1}$ at $u$ contains a parameter $y$ of $\pi$ and the parameter $\chi^b(g)y$ of $\chi^b\pi$, and $\chi^b(g)=\chi^b(\tau)=\zeta$ because $U$ fixes~$E$. With $z=\iota^{-1}(y)$ we get $|\zeta-1|=|\zeta z-z|\le\max(|\zeta z-1|,|z-1|)<\epsilon$, contrary to the choice of~$\epsilon$.

(b) \emph{Descent of a matching sublist.} Let $X$ be a sublist of $N_i$ that matches $r$ at every place above~$T$. We show that some sublist $J$ of $N_{i-1}$ matches $r$ at every place above~$T$. Put $Y=\Ind_E^HX$. First, $\Ind_E^HN_i=\sum_{a<e}\chi^aN_{i-1}$ by (SMO): at a place $v$ of $H$ split in $E$ both sides give $e$ copies of the Satake multiset of $N_{i-1}$ at~$v$, and at an inert place both sides give all $e$-th roots of the $e$-th powers of its members. By additivity $Y$ is a sublist of $\sum_a\chi^aN_{i-1}$. Secondly, $\chi Y=Y$ by (SMO), since at split places $\chi(\mathrm{Frob}_v)=1$ and at inert places multiplication by $\chi(\mathrm{Frob}_v)$ permutes the set of all $e$-th roots of a number. By~(a) every member of $Y$ lies in exactly one $\chi^aN_{i-1}$. Write $Y_a$ for the members lying in $\chi^aN_{i-1}$ and put $J=Y_0$, a sublist of $N_{i-1}$. Twisting by $\chi$ carries $Y_a$ into $\chi^{a+1}N_{i-1}$, so $\chi Y=Y$ gives $Y_{a+1}=\chi Y_a$ and $Y=\sum_{a<e}\chi^aJ$. Base change to $E$ kills $\chi$, so $Y_E$ consists of $e$ copies of $J_E$. For $\gamma\in\Gal(E/H)$ let $X^\gamma$ be the shifted list whose members are the conjugates of those of $X$, the conjugate $\pi^\gamma$ of a cusp $\pi$ over $E$ being the cusp $\pi\circ\gamma^{-1}$, with $(\pi^\gamma)_{\gamma w}\cong\pi_w$ at every place~$w$. On the other hand $Y_E=\sum_{\gamma\in\Gal(E/H)}X^\gamma$ by (SMO): at a split place of $H$ both sides give, at each place above it, the union of the Satake multisets of $X$ at all places above it; at an inert place both sides give $e$ copies of the Satake multiset of $X$. Let $w$ be a place of $E$ above $T$, and $v$ the place of $H$ below it. Each $X^\gamma$ matches $r$ at $w$, because $X$ matches at $\gamma^{-1}w$ and $r$ is defined on $G_H$, so $r(\mathrm{Frob}_{\gamma^{-1}w})$ and $r(\mathrm{Frob}_w)$ are conjugate. Hence $e$ copies of $J_E$ are spherical at $w$ with $e$ copies of the multiset $\iota(\mathrm{eigenvalues\ of\ }r(\mathrm{Frob}_w))$, and so $J_E$ is spherical at $w$ with Satake multiset that multiset. By admissibility $v$ splits completely in $E$, so by (BC) the local components of $J_E$ at $w$ are those of $J$ at $v$, and $\mathrm{Frob}_w=\mathrm{Frob}_v$. So $J$ matches $r$ at~$v$. Every place of $H$ above $T$ arises in this way.

(c) \emph{Conclusion of Step A.} Starting from the sublist $X_h$ of $N_h$ and applying (b) for $i=h,h-1,\dots,1$, we obtain a sublist of $N_0=N$ matching $r$ at every place above~$T$. This holds for every finite $T$ disjoint from~$D$. Suppose that no sublist of $N$ matches $r$ at every finite place not above~$D$. For each of the finitely many sublists $Z$ of $N$ choose such a place $v_Z$ at which $Z$ does not match, and let $T$ be the set of primes below the places~$v_Z$. Then $T\cap D=\emptyset$, and some sublist $Z$ matches $r$ at every place above $T$, in particular at $v_Z$, a contradiction. The sublist found is nonempty, since $m\ge1$.

\emph{Step B: assembly.} By hypothesis with $T=B=\emptyset$ there are a tower $K=F_0\subset\dots\subset F_h$ admissible for $(\emptyset,\emptyset)$ and a shifted list over $F_h$ matching $r$ at almost every place. For $0\le j\le h$ let $D_j$ be the union of $S$ and the set of primes below the places of $F_j$ ramified over~$K$; so $D_0=S$. We claim that $(\mathrm H_{F_j,D_j})$ holds. Let $T$, $B$ be finite sets of primes with $T\cap D_j=\emptyset$. By hypothesis there are a tower $K=K_0\subset\dots\subset K_g$ admissible for $(T,B\cup D_j)$ and a shifted list over $K_g$ matching $r$ at almost every place and above~$T$. Consider the tower $F_j=K_0F_j\subset K_1F_j\subset\dots\subset K_gF_j$. The step $K_i/K_{i-1}$, of prime degree, is totally ramified at a place above a prime $q\notin B\cup D_j$. Since $F_j/K$ is unramified above~$q$, the step $K_iF_j/K_{i-1}F_j$ is again cyclic of the same degree and ramified above $q\notin B$. Complete splitting above $T$ is preserved by composing with $F_j$. So this tower is admissible for $(T,B)$. Its top $K_gF_j$ is reached from $K_g$ through the fields $K_gF_1\subseteq\dots\subseteq K_gF_j$, whose successive steps are cyclic of prime degree or trivial, because $F_t/F_{t-1}$ is cyclic of prime degree. Base change along these steps carries the list over $K_g$ to a shifted list over $K_gF_j$. By the power formula of (BC) it matches $r$ at almost every place, and at every place above~$T$, because $r$ is unramified there. This proves the claim.

Now apply Step~A with $F=F_{h-1}$, $D=D_{h-1}$ and $L=F_h$. It gives a shifted list over $F_{h-1}$ matching $r$ at every finite place not above $D_{h-1}$, hence at almost every place. Repeat with $F=F_{j}$, $L=F_{j+1}$ for $j=h-2,\dots,0$. The last application, with $F=K$ and $D=D_0=S$, gives a shifted list over $K$ that matches $r$ at every finite place not above~$S$.
\end{proof}

In the source the proposition is applied, for each field $E$ with $k'\subseteq E\subseteq M_0k'$, to the restriction of the representation $r$ of Step~4 to $G_E$, with $S=\{p\}$. The towers and the lists at their tops are supplied by the automorphy of Step~5, and a twist by a character of finite order then gives the weak base change of the system~$t$ to~$E$ required in Source Theorem~\ref{ch4:st-density}.

\subsection{The two engines in more detail}\label{ch4:ssec-engines}

The two sketches above each contain one step that carries the weight of the pillar: the induction from $Kk'$ to the CM field $c$ in Step~3(a) of the first, and the automorphy of the counted Galois representations in Step~5 of the second. We describe both in more detail. Neither description is a proof; the names of the source's intermediate notions are replaced by what they express.

\subsubsection*{Induction from a positive proportion of base changes}

The analytic engine is the following statement of the source, in which $c\subseteq k'\subseteq L$ and $K\supseteq c$ are number fields, $c$ is a base field in the sense above, and the density condition is the conclusion of Source Theorem~\ref{ch4:st-density}.
\begin{quote}
\emph{If a positive proportion, on the scale $\bigl(\prod_{w\in D}q_w^e\bigr)^{N(N+1)/4}$, of the Satake systems of conjugate self-dual cusp forms of prime rank $N$ over $c$ with prescribed infinitesimal characters and local types admit weak base change to $K$ and to every nilpotent layer, then every almost everywhere spherical cusp form over $K$ has a weak induction to $c$, as a unitary real isobaric sum.}
\end{quote}
The proof is the long analytic chain of the source. Its ingredients, in the order in which the chain uses them, fall into five groups.
\begin{enumerate}[label=(\roman*)]
\item \emph{Local harmonic analysis on the family.} Gaussian moment estimates for the local test functions at the places of $D$, where the family has simple strata of level $e$; Capelli-type spectral identities for the infinitesimal characters; control of cuspidal supports and uniform finiteness of supercuspidal types at the places of $B$.
\item \emph{A trace formula on a compact unitary group.} The family is counted by the trace formula of a unitary group in $N$ variables over the totally real subfield of $c$, compact at infinity, together with comparisons of spectral measures and a count of the family by its mass.
\item \emph{Rankin--Selberg theory for pairs.} For a cusp form $f$ over $K$ and a member $t$ of the family with base change $t_K$, the Rankin--Selberg $L$-function $L(s,f\times t_K)$: its functional equation under highly ramified twists, convexity bounds, the conductor of $f\times t_K$ computed from the local types, gamma-factor ratios via Stirling's formula, and lower bounds of Brumley and of Estermann type.
\item \emph{Whittaker and Kirillov analysis.} Local integrals of Whittaker functions in the Kirillov model, unramified and at inert places; nonvanishing of a global period; factorisation of the Rankin--Selberg scalar product into local integrals.
\item \emph{Sieving and assembly.} A sieve over the family, bounds for local factors on average, and shifted test functions; the output of the chain is the weak induction of $f$ to $c$.
\end{enumerate}
The source runs this chain by a forward-chaining procedure over roughly a hundred named lemmas; we have not unfolded their proofs, and the grouping above records their statements and the order of use only.

\subsubsection*{Automorphy lifting after towers}

The hypothesis of Source Theorem~\ref{ch4:st-density} is a pair of statements, for every prime $p$, about $p$-adic families of automorphic forms on definite unitary groups attached to a \emph{setting}: a CM base field adapted to $p$, a rank $N$, Hodge--Tate weights and levels. Both are proved in the source.

\emph{The support condition.} For each setting the source fixes an \emph{analytic block}: a numbering of the places above $p$ and, at each, a local field, a weight and a Galois-theoretic datum, from which it builds a support $\Phi$ at every level. It proves three properties at every deep level of the far part of each class. The support is closed. It is \emph{controlled}: for every weight $w_1$ with $2(p^2-1)\mid w_1$, points of small slope are classical (small-slope classicality). And its classical points are automorphic, that is, their pure Galois representations are matched by cusp forms. The last statement is assembled from lifts of frames, the presence of the occurring lifts, characteristic-zero chains and the finiteness of arithmetic homology, and the Frobenius and elementary-symmetric description of Satake parameters at the unramified places.

\emph{The automorphy criterion.} For every guarded setting of rank $N>p$, the source first enlarges it by an auxiliary field: a Galois extension $F'$ of the base, of degree $p$, split at the places above $p$, with a set of inert places more than four times as large as its degree, with prescribed local behaviour, a stable level and two anticyclotomic characters (the \emph{seeds}). From the seeds it produces a class whose far part frequently carries, for every pinning over every finite extension of $\Q_p$, a \emph{critical point} relative to $\Phi$. The critical points come from patched complexes with zeta operators attached to the block, whose reality and determinant are controlled by an \emph{ordinarity theorem}: for every odd $p$ and every imaginary quadratic field of the relevant kind, there is an ordinary theory built from a Kronecker class family, obtained from Katz's $p$-adic measure attached to the imaginary quadratic field, with real patched modules and an Eisenstein divisor theorem (a divisibility of Iwasawa main conjecture type, proved through a Selmer determinant).

\emph{How the two combine.} In Step~5 of the sketch of Source Theorem~\ref{ch4:st-density}, a representation $r$ of the relevant kind gives an integral model, a Newton exponent and separated points of a family; the automorphy criterion supplies a critical point of $\Phi$ on a far part; Newton approximation and versality move it to a classical point close to $r$; the support condition makes that point automorphic; and automorphy passes to $r$ itself. The ordinarity theorem for imaginary quadratic fields enters the all-field transfer pillar through this step.

\begin{remark}\label{ch4:rem-pillar}
Within the source, the analytic estimates of the transfer pillar sit in two places only: the induction from $Kk'$ to $c$ in Step~3(a) of the first sketch, and the count of Step~4 of the second. Everything else is field theory, local bookkeeping and the classical tools of cyclic base change, converse theorems and Rankin--Selberg theory. The parahoric tensor transfer of Section~\ref{ch4:sec-principal} is not used in either proof.
\end{remark}
%%%% ---- end ch4/B4.tex ----

%%%% ---- begin ch4/B5.tex ----
\section{Tensor products}\label{ch4:sec-tensor}

In this section we prove part~(c) of Theorem~\ref{ch4:thm-exact-transfers} and complete the proof of that theorem. We use the language of cusp forms and real isobaric sums of Section~\ref{ch4:sec-weak}.

\subsection{What the source provides}

The source constructs tensor products directly only over fields soluble over a totally real field.

\begin{sourcethm}[Tensor products over soluble extensions of totally real fields]\novel\label{ch4:st-tensor-soluble}
Let $F$ be a totally real number field and $K\supseteq F$ a number field admitting an $F$-embedding into a number field $L$ that is Galois over $F$ with soluble group. Let $f,f'$ be cusp forms over $K$ of ranks $n,n'$. There is a real isobaric sum $S$ over $K$ of rank $nn'$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item At every finite place $w$ of $K$ such that every place of $K$ above $w\cap F$ is unramified over $F$ and both forms have Satake parameters at every such place, the sum $S$ has Satake parameter $\{zz':z\in a,\ z'\in a'\}$ at~$w$, where $a,a'$ are the parameters of $f,f'$ at~$w$.
\item If $f$ or $f'$ is tempered at almost all places, then $S$ is unitary, the conclusion of~{\rm(a)} holds at every finite place at which $f$ and $f'$ have Satake parameters, and at every embedding $\tau$ of $K$ the infinitesimal character of $S$ is $\{\lambda+\lambda'\}$, where $\lambda$ and $\lambda'$ run through those of $f$ and $f'$ at~$\tau$.
\end{enumerate}
\end{sourcethm}
\leanref{SolubleTowers.tensorAll'}

\noindent Here ``tempered at almost all places'' means that at almost all finite places the cusp form has a Satake parameter all of whose members have modulus one. Over a general number field the source deduces tensor products from exact induction and base change.

\begin{sourcesketch}
We use the \emph{trace system} $\Theta_A$ of a unitary isobaric sum $A$ over a number field $K$. For every maximal ideal $P$ of the ring of algebraic integers of $\overline\Q$ it records the trace of the local parameter of $A$ at the place of $K$ below~$P$, as a function on the Weil group of the decomposition group of $P$ in $\Gal(\overline\Q/K)$, extended by zero. Exact induction and exact base change act on trace systems by the induced-character formula and by restriction. An \emph{exact tensor product} of $X$ and $Z$ is a unitary isobaric sum $B$ with $\Theta_B=\Theta_X\Theta_Z$. In the form used by the source, strong multiplicity one says that a unitary isobaric sum is determined by its trace system at almost all places. Call a finite place $w$ of $K$ \emph{good} for $X,Z$ and a subfield $F$ if $X$ and $Z$ are spherical at $w$ and every place of $K$ above $w\cap F$ is unramified over~$F$. Tensor products are built over three successively larger classes of fields. The statements at the remaining places come last.

\emph{Step 1 (prime-cyclic towers over CM fields).} Let $F$ be totally real, $k\supseteq F$ a CM field and $K/k$ a tower of cyclic extensions of prime degree. By induction on the length of the tower, the source shows: for unitary isobaric sums $X,Z$ over $K$ there is a unitary isobaric sum $B$ with Satake parameter $\{zz'\}$ at every good place.
\begin{enumerate}[label=(\alph*)]
\item \emph{Length zero.} Here $K=k$ is a CM field. This is the source's Satake tensor product over CM fields. It comes with the source's local Langlands theory, from the cohomology of unitary similitude Shimura varieties, and is not traced here.
\item \emph{Split places of one step.} Let $K/k$ be cyclic of prime degree $d$, with $\Gal(K/k)$ generated by~$t$. For a pair $p=(\chi,\chi')$ of unitary Hecke characters of $K$, the source takes the cyclic automorphic inductions of $X\chi$ and $Z\chi'$ to $k$, their tensor product over $k$ (induction hypothesis) and the cyclic base change of that product back to~$K$. Let $w$ be a good place whose restriction to $k$ splits in~$K$. There the Satake parameter is a group-ring combination $\sum_{(i,j)}\lambda_{ij}(p)\,[X^{t^i}\!\otimes Z^{t^j}]_w$ of the tensor products of the conjugates. The coefficient $\lambda_{ij}(p)$ is a character value built from the $t^i$- and $t^j$-conjugates of $\chi$ and~$\chi'$. An abstract cancellation lemma in the group ring of the character group then isolates the term $(i,j)=(1,1)$. It is applied with pairs whose ratios are ramified at prescribed places, or have large local order. The outcome is a unitary isobaric sum with parameter $\{zz'\}$ at every good split place, spherical at every good place.
\item \emph{Inert places.} Let $w$ be a good place whose restriction to $k$ is inert in~$K$. The source chooses an auxiliary totally real field~$Y$ with the following properties. $Y$ is unramified at the rational prime below~$w$, and $KY/K$ is a prime-cyclic tower. Some place $x$ of $KY$ above $w$ has degree one over $w$ and lies above a place of $kY$ that splits in $KY$. Almost all places of residue degree prime to $d$ behave in the same way. The field $kY$ is a prime-cyclic tower of the same length over the CM field $k_0Y$, where $k_0$ is the CM field at the bottom of the tower. So the induction hypothesis gives tensor products over $kY$, and (b) for $KY/kY$ gives a sum $B''$. Base change $X$, $Z$ and $B$ to $KY$. Two sums that agree at the split places of a cyclic extension of prime degree are equal, by strong multiplicity one; hence the base change of $B$ equals~$B''$. At the degree-one place $x$ this reads: $B$ has parameter $\{zz'\}$ at~$w$.
\end{enumerate}

\emph{Step 2 (soluble extensions of CM fields: two deep characters).} Let $F\subseteq k\subseteq K\subseteq M$, with $F$ totally real, $k$ a CM field and $M/k$ Galois with soluble group. Then $M/k$ is a prime-cyclic tower, so Step~1 applies over $M$ and over~$k$. Let $X,Z$ be unitary isobaric sums over~$K$. The source also uses exact induction and exact base change inside soluble closures, and the fact that a tensor product over a prime-cyclic tower over a CM field has the product trace system.
\begin{enumerate}[label=(\alph*)]
\item \emph{The pieces over $M$.} Let $i=(a,b)$ be a pair of cosets of $\Gal(\overline\Q/K)$ in $\Gal(\overline\Q/k)$. Base change $X$ and $Z$ to $M$, conjugate them by $a$ and by~$b$, and form their tensor product $Y_i$ over~$M$ by Step~1. Then $\Theta_{Y_i}$ is the product of the $a$-conjugate of $\Theta_X$ and the $b$-conjugate of $\Theta_Z$.
\item \emph{Deep characters.} Fix a finite set $R$ of places of $k$ and a finite nonempty set $T$ of maximal ideals $P$ not above~$R$. Choose a finite Galois extension $N\supseteq M$ of $k$ such that, at each $P\in T$, the trace systems of $X$, $Z$ and of every constituent of every $Y_i$ are invariant under the inertia subgroup of level~$N$, that is, the part of the inertia group at $P$ fixing~$N$. Choose finite-order characters $\chi$ and then $\psi$ of $\Gal(\overline\Q/K)$, unramified above $R$ and \emph{deep} at each $P\in T$. This means: whenever $t,t'\in\Gal(\overline\Q/k)$ lie in different cosets of $\Gal(\overline\Q/K)$, the $t$- and $t'$-conjugates of the character differ on the inertia subgroup of level $N$ at~$P$. For $\psi$, the level is one containing $N$ and the level of~$\chi$.
\item \emph{The auxiliary sum.} Put
\[
S=\chi^{-1}\otimes\mathrm{BC}_{K/k}\bigl(\mathrm{Ind}_K^k(X\chi\psi)\otimes\mathrm{Ind}_K^k(Z\psi^{-1})\bigr),
\]
with exact inductions, the tensor product over the CM field $k$ from Step~1(a), and exact base change. Mackey's formula and strong multiplicity one for trace systems show that the base change of $S$ to $M$ is $\sum_i\eta_i\otimes Y_i$. Here $\eta_i$ is the restriction to $\Gal(\overline\Q/M)$ of the product of the $a$-conjugate of $\chi\psi$, the $b$-conjugate of $\psi^{-1}$ and $\chi^{-1}$. In particular $\eta_{(1,1)}=1$.
\item \emph{Selection.} Fix $P_0\in T$. Call a constituent over $M$ \emph{flat} if the inertia subgroups of level $N$ at the $\Gal(\overline\Q/k)$-conjugates of $P_0$ act trivially on its trace system. The constituents of $Y_{(1,1)}$ are flat. For $i\neq(1,1)$, twisting by $\eta_i$ destroys flatness, because $\eta_i$ is nontrivial on that inertia group by depth. The base changes to $M$ of a single constituent over $K$ are Galois conjugate over $K$ (the source's orbit statement for soluble steps), so flatness is the same for all of them. A multiset lemma therefore splits $S=B+B'$ with the base change of $B$ to $M$ equal to $Y_{(1,1)}$. A local computation at each $P\in T$ (Clifford theory for the inertia action, using the depth of $\chi$ and $\psi$) gives $\Theta_B=\Theta_X\Theta_Z$ at~$P$. Moreover $B$ is spherical at every good place above a place of $k$ outside~$R$.
\item \emph{Compactness.} The unitary isobaric sums over $K$ whose base change to $M$ is $Y_{(1,1)}$ form a finite set (finiteness of descents along a soluble step). Every finite $T$ has a candidate in this finite set, so a single candidate $B$ satisfies $\Theta_B=\Theta_X\Theta_Z$ at every $P$ not above~$R$. With $R=\emptyset$ this holds everywhere. Taking $R$ to be the places of $k$ below a given good place $w$ shows, by strong multiplicity one, that $B$ is spherical at~$w$. There its Satake parameter $\{zz'\}$ is read off from the traces.
\end{enumerate}

\emph{Step 3 (soluble extensions of totally real fields: halving).} Let $F$ be totally real and $K\subseteq L$ with $L/F$ Galois soluble; transport along the given $F$-embedding reduces the theorem to this case. Let $X,Z$ be unitary isobaric sums over $K$ and $\Sigma$ a finite set of places of~$K$. Choose an imaginary quadratic field $E\not\subseteq K$ whose quadratic character is trivial at the places below $\Sigma$ and ramified at some other place. Let $\omega$ be its composite with the norm from~$K$. Then $EF$ is a CM field, and $KE$ lies in $LEF$, which is soluble over~$EF$; so Step~2 gives tensor products over~$KE$. Base change $X$ and $Z$ to the quadratic extension $KE/K$, form their tensor product over $KE$, and induce it back to~$K$. At a good place $w$ the resulting sum $A$ has parameter $\{zz'\}\sqcup\omega_w\{zz'\}$. The source's halving lemma rests on strong multiplicity one. It gives a single unitary isobaric sum $U$ such that, for each such choice, $U\boxplus(U\otimes\omega)$ has the parameters of $A$ at the good places. At $w\in\Sigma$ we have $\omega_w=1$, and cancelling the doubled multiset gives the parameter $\{zz'\}$ for $U$ at~$w$. Since $\Sigma$ is arbitrary, $U$ is a tensor product at every good place. Applied to $X=\{f\}$ and $Z=\{f'\}$, and rewritten as a real isobaric sum of rank $nn'$, this is~(a).

\emph{Step 4 (part (b)).} Suppose $f$ is tempered at almost all places. Three further statements of the source, over fields lying in soluble extensions of totally real or CM fields, complete the proof; they are not traced here. First, a weak tensor product of unitary sums, one tempered at almost all places, is unitary. Second, a unitary sum that is tempered at almost all places is tempered at every spherical place; with the Satake parameters of $f$ tempered, the parameter $\{zz'\}$ then holds at every place where $f$ and $f'$ are spherical. Third, at every embedding the infinitesimal characters of the tensor product are the sums $\lambda+\lambda'$.
\end{sourcesketch}

\begin{sourcethm}[Tensor products over every number field]\novel\label{ch4:st-tensor-all}
Assume that for every local Langlands datum and over every number field the strong Artin conjecture holds, and that for every finite extension of number fields induction and base change exist with local parameters correct at every place, in the sense of Theorem~\ref{ch4:thm-exact-transfers}(a), (b). Let $F$ be a number field and $f,f'$ cusp forms over $F$ of ranks $n,n'$, with $f$ tempered at almost all places. Then there is a unitary real isobaric sum $S$ over~$F$ of rank $nn'$ such that
\begin{enumerate}[label=(\alph*)]
\item at every finite place at which $f$ and $f'$ have Satake parameters $a$ and $a'$, the sum $S$ has Satake parameter $\{zz':z\in a,\ z'\in a'\}$;
\item at every embedding at which $f$ and $f'$ have infinitesimal characters $l$ and $l'$, the sum $S$ has infinitesimal character $\{\lambda+\lambda':\lambda\in l,\ \lambda'\in l'\}$.
\end{enumerate}
\end{sourcethm}
\leanref{ReciprocityAllWeights.tensor\_of\_head}

\noindent In the source the hypothesis is quantified over all normalisations of the local Langlands correspondence; only its induction and base change clauses are used. The hypothesis is supplied by Theorems~\ref{ch4:thm-ind-bc} and~\ref{ch4:thm-strong-artin}.

\begin{sourcesketch}
Let $K$ be a number field and $N$ a Galois closure of $K$ over~$\Q$. Given cusp forms over $K$, the source induces them to~$\Q$, which is totally real, and forms the tensor product there by Source Theorem~\ref{ch4:st-tensor-soluble}. It lifts the products to $N$, using induction from $N$ to $\Q$ and base change from $\Q$ to~$N$, and descends them to $K$ by a descent statement for tensor products that uses the transfers between $\Q$, $K$ and~$N$. This gives tensor products at almost all places over every field. A dominance argument then gives the Satake tensor product at every spherical place, and the unitary statement with the correct infinitesimal characters follows with the help of Ramanujan at spherical places, which is where the temperedness hypothesis on $f$ is consumed.
\end{sourcesketch}

\subsection{From almost all places to all spherical places}

The last steps of the preceding sketch can be proved in the text. We show that only the almost-everywhere content of Source Theorem~\ref{ch4:st-tensor-all} is needed. Let $\pi,\pi'$ be cusps over $F$ of ranks $n,m$, and let $Y=P(\pi)\otimes P(\pi')$ be the tensor product of their parameter families. Let $X=\{(\sigma_i,x_i)\}$ be a shifted list over $F$ of rank $nm$ whose parameter agrees with $Y$ at almost all places.

\begin{proposition}\label{ch4:prop-tensor-places}
In this situation the following hold.
\begin{enumerate}[label=(\alph*)]
\item At every finite place $v$ at which $\pi$ and $\pi'$ are spherical, every $\sigma_i$ is spherical, and the multiset union of the $q_v^{-x_i}c_v(\sigma_i)$ is $\{\alpha\alpha':\alpha\in c_v(\pi),\ \alpha'\in c_v(\pi')\}$.
\item At every embedding $\tau$ of $F$ the multiset union of the infinitesimal characters of the $\sigma_i$, translated by the~$x_i$, is the multiset of sums $p+p'$ of members of the infinitesimal characters of $\pi$ and $\pi'$ at~$\tau$.
\end{enumerate}
\end{proposition}

\noindent\emph{Depends on Theorem~\ref{ch7:thm-main}, whose Source Theorems are listed in Chapter~\ref{ch:7}.}

\begin{proof}
\emph{Divisors agree at every place.} Let $S$ be a finite set of places, containing the archimedean ones, outside which $X$ and $Y$ agree. For a unitary Hecke character $\chi$, the family $Y\otimes\chi=(P(\pi)\otimes\chi)\otimes P(\pi')$ has a functional equation by Proposition~\ref{ch4:prop-fe}(a). So has $X\otimes\chi$: its completed product is the product of the $\Lambda(s+x_i,\sigma_i\otimes\chi)$, and that of the dual is the product of the $\Lambda(s-x_i,\sigma_i^\vee\otimes\chi^{-1})$, so \eqref{ch4:eq-fe} for $X\otimes\chi$ is the product of functional equations of Tate's or Godement--Jacquet's type \cite{Tat50,GJ72}. Lemma~\ref{ch4:lem-comparison} applies and gives $\operatorname{div}\mathcal Q(s,X_v\otimes\xi)=\operatorname{div}\mathcal Q(s,Y_v\otimes\xi)$ for $v\in S$ and every unitary character $\xi$ of~$F_v^\times$. Its proof does not use smallness, and signed divisors are additive, so cancellations between zeros and poles are allowed.

\emph{Spherical places.} Let $v$ be finite with $\pi_v,\pi'_v$ spherical and take $\xi=1$. In the variable $z=q_v^{-s}$ the divisor of $\mathcal Q(s,Y_v)$ consists of $nm$ zeros at the points $(\alpha\alpha')^{-1}$ and $nm$ poles at the points $(\alpha\alpha')^{-1}q_v^{-1}$. By Theorem~\ref{ch7:thm-main} all $\alpha,\alpha'$ have modulus one, so the zeros lie on the unit circle and the poles on the circle of radius $q_v^{-1}$. On the side of $X$ the zeros come from $1/L(s,X_v)$, a polynomial in $z$ of degree $\dim(\ker N)^{I}\le nm$, where $I$ is the inertia group. As the divisors agree, the $nm$ zeros on the unit circle must all come from this polynomial. So $(\ker N)^I$ is the whole space: inertia acts trivially and $N=0$ on every constituent, which is therefore spherical (Section~\ref{ch2:sec-llc}), and the roots match with multiplicity. This is~(a).

\emph{Complex places.} Write the characters of $X_v$ and of $Y_v$ as $(m,u)$, in the notation of Section~\ref{ch4:sec-local}, and take $\xi=(k,0)$. A character $(m,u)$ contributes zeros at $-u-|m+k|/2-j$ and poles at $1-u+|m+k|/2+j$, $j\ge0$. For $k$ large and positive all zeros lie to the left of $\operatorname{Re}s=\frac12$ and all poles to the right. Subtracting from the multiset of zeros its translate by $-1$ leaves the points $-u-(m+k)/2$, hence the multiset of the numbers $u+m/2$. Taking $k$ large and negative gives the multiset of the $u-m/2$. These are the exponents $p$ and $q$ of the characters $z^p\bar z^q$ at the two embeddings inducing~$v$.

\emph{Real places.} Add the divisors for $\xi=1$ and $\xi=\operatorname{sgn}$, and let $D$ be the resulting signed order function. A character $\operatorname{sgn}^e|\cdot|^u$ contributes zeros at $-u-j$ and poles at $1-u+j$, $j\ge0$. An induced block $(m,u)$, $m>0$, is fixed by the twist by $\operatorname{sgn}$ and contributes twice its divisor for $k=0$. In $D(s)-D(s+1)$ a character leaves mass two at~$-u$, and an induced block leaves mass two at each of $-u-m/2$ and $-u+m/2$. Halving and negating, we obtain the multiset of the exponents of the characters of $\C^\times$ in the parameter, which is the infinitesimal character at the real embedding.

Since exponents add under tensor products, the infinitesimal characters of $Y$ are the pairwise sums, and~(b) follows. The twist by $|\det|^{x_i}$ adds $x_i$ to every exponent of~$\sigma_i$.
\end{proof}

\subsection{The shifts vanish}

\begin{proposition}\label{ch4:prop-shifts}
Let $\pi,\pi'$ be cusps over $F$ of ranks $n,m$, and assume that almost all Satake parameters of $\pi$ have modulus one. Let $X=\{(\sigma_i,x_i)\}$ be a shifted list of cusps $\sigma_i$ of ranks $n_i$ such that the multiset union of the $q_v^{-x_i}c_v(\sigma_i)$ equals $\{\alpha\alpha':\alpha\in c_v(\pi),\alpha'\in c_v(\pi')\}$ at almost all finite places~$v$. Then every $x_i$ is zero.
\end{proposition}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
Let $S$ be a finite set of places, containing the archimedean ones, outside which all the cusps involved are spherical, the members of $c_v(\pi)$ have modulus one, and the identity of multisets holds; denote this multiset by~$M_v$. We use Proposition~\ref{ch4:prop-small} and the properties of Rankin--Selberg $L$-functions of unitary cusps \cite{JS81a,JS81,Sha81}: for cusps $\sigma,\sigma'$ the partial $L$-function $L^S(s,\sigma\times\sigma'^\vee)$ converges absolutely for $\operatorname{Re}s>1$, and at $s=1$ it is holomorphic and nonzero if $\sigma\not\cong\sigma'$ and has a simple pole if $\sigma\cong\sigma'$. Write $p_k$ for the $k$-th power sum of a multiset.

\emph{The weighted sum of the shifts is zero.} The product of the members of $M_v$ is $(\prod_{\alpha}\alpha)^m(\prod_{\alpha'}\alpha')^n$. The products of the members of $c_v(\pi)$ and $c_v(\pi')$ are values of unitary central characters, of modulus one. In the other description it is $\prod_iq_v^{-n_ix_i}\prod_{\gamma\in c_v(\sigma_i)}\gamma$, of modulus $q_v^{-\sum n_ix_i}$. So $\sum_in_ix_i=0$.

\emph{No shift is negative.} Suppose that the least shift $x_{\min}$ is negative, attained at~$i_0$, and put $s_0=1-x_{\min}>1$. For real $s>1$ consider
\[
 E(s)=\prod_{v\notin S}\ \prod_{\mu\in M_v,\ \gamma\in c_v(\sigma_{i_0})}\bigl(1-\mu\gamma^{-1}q_v^{-s}\bigr)^{-1}.
\]
Every $\mu=\alpha\alpha'$ has $|\mu|<q_v^{1/2}$, and $|\gamma^{-1}|<q_v^{1/2}$, so each term $u=\mu\gamma^{-1}q_v^{-s}$ has $|u|<1$ and
\[
 \log E(s)=\sum_{v\notin S}\sum_{k\ge1}\frac{p_k(c_v(\pi))\,p_k(c_v(\pi'))\,\overline{p_k(c_v(\sigma_{i_0}))}}{k\,q_v^{ks}},
\]
where we used that the inverses of $c_v(\sigma_{i_0})$ are its conjugates. Since $|p_k(c_v(\pi))|\le n$, the $k$-th term is bounded by $\frac n2\bigl(|p_k(c_v(\pi'))|^2+|p_k(c_v(\sigma_{i_0}))|^2\bigr)q_v^{-ks}/k$. The sums of these two series are $\log L^S(s,\pi'\times\pi'^\vee)$ and $\log L^S(s,\sigma_{i_0}\times\sigma_{i_0}^\vee)$, finite and nonincreasing for real $s>1$. Hence $|E(s)|$ is bounded for real $s\ge s_0$. On the other hand $M_v$ is the union of the $q_v^{-x_j}c_v(\sigma_j)$, so for real $s>s_0$
\[
 E(s)=\prod_jL^S(s+x_j,\sigma_j\times\sigma_{i_0}^\vee),
\]
all products converging absolutely because $s+x_j>1$. As $s\to s_0^+$ the factors with $x_j>x_{\min}$ tend to finite nonzero values, those with $x_j=x_{\min}$ and $\sigma_j\not\cong\sigma_{i_0}$ tend to finite nonzero values, and those with $x_j=x_{\min}$ and $\sigma_j\cong\sigma_{i_0}$, among them $j=i_0$, tend to infinity. This contradicts the bound.

So all $x_i\ge0$, and since $\sum n_ix_i=0$ with $n_i\ge1$, all $x_i$ vanish.
\end{proof}

\subsection{Proof of the exact transfer theorem}

\begin{proof}[Proof of Theorem~\ref{ch4:thm-exact-transfers}]
Parts~(a) and~(b), including the statements on Satake data and infinitesimal characters, are Theorem~\ref{ch4:thm-ind-bc}.

For~(c), let $\pi,\pi'$ be as there. By Theorems~\ref{ch4:thm-ind-bc} and~\ref{ch4:thm-strong-artin} the hypothesis of Source Theorem~\ref{ch4:st-tensor-all} holds. Apply it to almost everywhere spherical cusp forms in $\pi$ and $\pi'$ with Satake parameters $c_v(\pi)$, $c_v(\pi')$ at almost all places, and pass from the resulting isobaric sum to a shifted list $X$ as in Section~\ref{ch4:sec-weak}. We retain only that the Satake parameters of $X$ are the products $\alpha\alpha'$ at almost all places. Then the parameter of $X$ agrees with $P(\pi)\otimes P(\pi')$ at almost all places, since both are unramified there with the same Frobenius eigenvalues. Proposition~\ref{ch4:prop-shifts} shows that $X$ has no shifts, so it is a list, and Proposition~\ref{ch4:prop-tensor-places} gives the Satake data at every place where $\pi$ and $\pi'$ are spherical and the infinitesimal characters at every embedding. This is~(c).
\end{proof}

\begin{remark}\label{ch4:rem-tensor-ramified}
Part~(c) makes no claim at ramified places. A statement at ramified places of principal series type, needed for the Ramanujan bound of Chapter~\ref{ch:7}, is the subject of the next section.
\end{remark}
%%%% ---- end ch4/B5.tex ----

%%%% ---- begin ch4/B6.tex ----
\section{Places of principal series type}\label{ch4:sec-principal}

Theorem~\ref{ch4:thm-exact-transfers}(c) controls tensor products only at spherical places. The Ramanujan bound at every place, Theorem~\ref{ch7:thm-every-place}, needs more at ramified places, but only at places where the supercuspidal supports consist of characters. This section collects what is used there: two theorems of the source, and a base change construction that moves an arbitrary place into this situation. Throughout, a \emph{base field} is a CM field as in Section~\ref{ch4:sec-weak}: every finite place is unramified over the maximal totally real subfield, and the field contains $\sqrt m$ for some positive non-square integer $m$ and $\sqrt{-d}$ for some $d\equiv7\bmod8$. For a place $u$ of a CM field, $\bar u$ is its complex conjugate.

\subsection{The parahoric tensor transfer}

We need some vocabulary of the source. Let $k$ be a CM field and $N\ge1$. A \emph{type} of rank $N$ is a nonempty finite set $S_1$ of finite places of $k$ with $S_1\cap\bar S_1=\emptyset$, together with a supercuspidal representation $\tau^0_w$ of $\GL_N(k_w)$ for each $w\in S_1$. For $N=2n+1$ and a function $l$ on the embeddings $\varphi$ of $k$, a cusp $\tau$ over $k$ of rank $N$ is \emph{of type $(T,l)$} if it is conjugate self-dual, its central character is unitary, its weights at $\varphi$ are $(l(\varphi)-1)(n-i)$, $0\le i\le2n$, and at each $w\in S_1$ its component is an unramified twist of~$\tau^0_w$. For partitions $\beta,\beta'$ written as nonincreasing block sizes, let $\beta^*$ be the transposed partition and put
\[
 \mathrm{CG}(t;\beta,\beta')=\sum_{r,r'}\ \sum_{0\le i<\min(\beta^*_r,\beta'^*_{r'})}\min\bigl(t,\ \beta^*_r+\beta'^*_{r'}-1-2i\bigr),
\]
the sum of the sizes, each truncated at~$t$, of the Jordan blocks of a tensor product of unipotent matrices with block partitions $\beta^*$ and~$\beta'^*$ (the Clebsch--Gordan rule). For a partition $\beta$ of $N$, $P_\beta$ is the standard parahoric subgroup of $\GL_N(\cO_w)$ with these block sizes.

\begin{sourcethm}[Parahoric tensor transfer]\novel\label{ch4:st-parahoric}
Assume that for each prime $\ell$ there is a Weil cohomology theory as in the source with the following property. For a smooth projective scheme of relative dimension $d$ over the localised integers of a number field at a place above $\ell$, each integral local Galois representation whose generic fibre occurs as a subquotient of the cohomology in any degree is crystalline and de Rham with weights in $[0,d]$. Let $k$ be a base field, $1\le n<n'$ integers with $N=2n+1$ and $N'=2n'+1$ prime, and $\mathrm{bad}$ a finite set of places. There are types $T,T'$ of ranks $N,N'$ with the same set $S_1$, and with $S=S_1\cup\bar S_1$ disjoint from $\mathrm{bad}$, such that for every integer $K\ge0$ there are centred arithmetic progression weights of steps $l,l'$ with $l\ge K$ and $Nl\le l'$ at every embedding, with the following property. Let $\tau,\tau'$ be cusps of types $(T,l)$ and $(T',l')$ satisfying the \emph{Hilbert-90 tower property} outside~$S$. Then there is a unitary cusp $\sigma$ over $k$ whose Satake parameters are the pairwise products of those of $\tau,\tau'$ at almost all places, a tower $k\subseteq k'$ of cyclic CM steps of prime degree adapted to the non-spherical places of $\tau$ and~$\tau'$, and cuspidal weak base changes $\tau_1,\tau'_1,\sigma_1$ to~$k'$ with unitary central characters, such that at every place $w$ of $k'$ not above $S$: all three have nonzero Iwahori-fixed vectors, and whenever $\tau_{1,w}^{P_\beta}\ne0$ and $\tau'^{P_{\beta'}}_{1,w}\ne0$ there is $\beta''$ with $\sigma_{1,w}^{P_{\beta''}}\neq0$ and $\mathrm{CG}(t;\beta,\beta')\le\sum_{i<t}\beta''_i$ for all~$t$.
\end{sourcethm}
\leanref{LocalLanglandsCorrespondence.LocalLanglandsMain.tt2}

\noindent Here a tower $k\subseteq k'$ \emph{adapted} to a set $\Sigma$ of places is a chain of CM fields, each a cyclic extension of prime degree of the previous one, each having every finite place unramified over its maximal totally real subfield, such that at each step every place $u$ of the smaller field satisfies $\bar u\neq u$, or splits in the step, or is unramified in the step and lies above no place of~$\Sigma$. A list $A$ over $k$ has the \emph{Hilbert-90 tower property outside~$S$} if for every finite extension $X/k$, Galois over~$k$, there is a tower $k\subseteq k'$ adapted to the places where some member of $A$ is not spherical, with $k'$ linearly disjoint from $X$ over $k$ and every place of $S$ split completely in~$k'$, such that every member $\pi$ of $A$ has a weak base change $\pi'$ to $k'$ which is a cusp with unitary central character and, at every place $w$ of $k'$ not above~$S$, has a nonzero Iwahori-fixed vector and is spherical unless $\bar w\neq w$. In the theorem it is applied to the list $\{\tau,\tau'\}$. The next theorem uses this result.

\begin{sourcesketch}
The argument has two outputs at different levels. Patching produces the weak tensor product over $k$. The control of fixed vectors is retained on one of the towers used in patching. This distinction matters because the weak product alone specifies no ramified component.

\emph{Choice of types and weights.}
Choose two split degree-one places over distinct rational primes outside the residue characteristics of $\mathrm{bad}$. The source's auxiliary cusp construction supplies forms in both ranks with prescribed depth-zero supercuspidal types at these places. Take these two places for the common $S_1$ and retain the types of the auxiliary forms. Thus a subsequent cusp of the given type has, in particular, a type of the same order as the auxiliary cusp at the first place. The construction keeps both places split in the extensions used for lifting, so the supercuspidal components are still available to ensure cuspidality under base change. For a prime $q$ larger than $K$, $N'$ and both residue characteristics, take
\[
                 l=Nq,\qquad l'=N^2q.
\]
The sums of the two centred progressions have no repetitions. Indeed, after division by $l$ a coincidence gives $i-i'=N(j'-j)$ with $|i-i'|<N$. This is the regularity needed for the tensor product.

\emph{Preparing the lifting problem.}
For each auxiliary finite set of places the source chooses a quadratic extension with prescribed splitting, then forms its compositum with a tower supplied by the Hilbert-90 property. The two base changes of each cusp agree on the compositum by comparison at almost all places. Away from $S$ the ramified components there have Iwahori vectors. Further soluble extensions and congruences prepare a pair of auxiliary forms for the polarised lifting argument. The source uses an induced character representation $W$ of dimension $c=Nq$ in the Harris construction. It lifts the tensor of the two attached representations with this extra factor and then removes $W$ by automorphic descent. The lifting and descent theorems, including the level condition in the lifting theorem, are substantial inputs here.

\emph{Keeping track of the level.}
At a ramified place under consideration let $A,A'$ denote the two unipotent inertia matrices. The auxiliary factor contributes an identity matrix there. Write $a$ for the transpose of the Jordan partition of $(A\otimes A')\otimes 1_c$. For $U=(A\otimes A')\otimes 1_c$, the first $t$ columns of the Jordan diagram contain $\dim\ker((U-1)^t)$ boxes. The type bounds on $A,A'$ and the Clebsch--Gordan kernel calculation give
\[
 c\,\mathrm{CG}(t;\beta,\beta')\leq\sum_{i<t}a_i .
\]
The source imposes this exact Jordan type in the lifting argument and obtains a vector fixed by $P_a$ on the enlarged automorphic representation.

After the auxiliary base change, the enlarged local support is the union of $c$ unitary twists of the support of the descended cusp, one twist being unramified. Thus Iwahori level upstairs forces unramified character support downstairs. Genericity and the bounds on segment centres identify the enlarged segments with the $c$ twisted copies of the descended segments. In particular their lengths are repeated $c$ times.

Here is the counting argument that removes $c$. Let $d_j$ be the descended segment lengths and put $\beta''_i=\#\{j:d_j>i\}$ for $i\geq0$. The parahoric criterion assigns the entries of each enlarged segment to distinct columns, with column totals $a_i$. In the first $t$ columns a segment of length $d_j$ contributes at most $\min(t,d_j)$. Hence
\[
 \sum_{i<t}a_i\leq c\sum_j\min(t,d_j)
                  = c\sum_{i<t}\beta''_i .
\]
Placing each descended segment in the first $d_j$ columns realises $\beta''$, so the same criterion gives the desired fixed vector. Cancelling $c$ gives the stated inequality. At places where the three components are spherical one can take the single block of size $NN'$, since the truncated count never exceeds the total dimension.

\emph{Patching.}
The source first descends the weak product from the compositum to the quadratic field, using the two prescribed types and the spherical condition away from the exceptional places. Varying the auxiliary finite set now gives the family needed for quadratic patching over $k$. The resulting cusp has the constructed products as weak base changes. Taking the member for the empty auxiliary set and continuing up its lifting tower gives the three base changes in the statement, with the fixed vectors just obtained.
\end{sourcesketch}

\begin{sourcethm}[Tensor parameters at places of principal series type]\novel\label{ch4:st-principal-series}
Assume the conclusion of Source Theorem~\ref{ch4:st-parahoric} and the source's core tensor hypotheses (the standing automorphic inputs, type transfer, central nonvanishing and Maass base change). Let $K$ be a base field, $v$ a finite place of~$K$, and $\pi_1,\pi_2$ unitary cusps over $K$ such that both are spherical at every finite place $u$ with $\bar u=u$, and such that at $v$ and at $\bar v$ the supercuspidal supports of $\pi_1$ and $\pi_2$ consist of characters. Let $B$ be a unitary list over $K$ whose Satake parameters are the pairwise products of those of $\pi_1$ and $\pi_2$ at almost all places. Then the multiset of segments of $B$ at $v$ is the Clebsch--Gordan product of the multisets of segments of $\pi_1$ and $\pi_2$ at~$v$. Read through the local Langlands correspondence (Section~\ref{ch2:sec-llc}), this says
\[
 P(B)_v\cong P(\pi_1)_v\otimes P(\pi_2)_v ,
\]
monodromy included.
\end{sourcethm}
\leanref{CMBaseChange.smP}

\noindent The source proves this from Source Theorem~\ref{ch4:st-parahoric}. It first forms, for $\pi_2$ and an auxiliary conjugate self-dual cusp $\tau$ of a fixed type and large prime rank, a tensor product $\pi_2\boxtimes\tau$ with the correct segments at~$v$. A converse theorem with the twists by all such $\tau$ then produces a list with the correct segments at $v$ for $\pi_1\boxtimes\pi_2$, and strong multiplicity one identifies it with~$B$.

\begin{sourcesketch}
Two local notions of the source are used. For isobaric sums $X,Z$ over a base field $k$ and a finite place $w$, the pair is \emph{small at $w$} if the following holds whenever a segment $p$ of $X$ at $w$, twisted by a character $\chi^{-1}$ of $k_w^\times$, has the supercuspidal class dual to the conjugate of that of a segment $q$ of~$Z$: the exponent of $|\chi|$ lies in $(-\tfrac12,\tfrac12)$. A sum $A$ is a \emph{Clebsch--Gordan tensor product of $X$ and $Z$ outside a finite set $S$} if it has rank $\operatorname{rk}X\cdot\operatorname{rk}Z$, is a tensor product of $X$ and $Z$ at almost all places, and at every finite $w\notin S$ its supercuspidal support is that of the Clebsch--Gordan product of the segments of $X$ and~$Z$. If $A$ is unitary, then in addition its segments at $w$ are that product and the pair $(X,Z)$ is small at~$w$.

\emph{Step 1 (a converse theorem with type twists).} Let $k$ be a base field, $T$ a type of prime rank $N=2n+1$, and $X,Z$ unitary sums with $\operatorname{rk}X\cdot\operatorname{rk}Z\le n$, where $X$ has supercuspidal supports consisting of characters outside $S=S_1\cup\bar S_1$. Suppose that for every cusp $\tau$ of type $(T,l)$ there is a unitary tensor product $A(\tau)$ of $Z$ and $\tau$ such that the pair $(Z,\tau)$ is small outside $S$. Suppose also that an archimedean independence condition on the gamma factors holds, and that the step of $l$ is large. Then $X$ and $Z$ have a Clebsch--Gordan tensor product outside~$S$. Three ingredients give this.
\begin{enumerate}[label=(\alph*)]
\item At a small place the local parameter of $A(\tau)$ has the segment multiplicities of the Clebsch--Gordan product.
\item A twist $\mu$ is stable under all the type twists.
\item A converse theorem for $\GL_{\operatorname{rk}X\operatorname{rk}Z}$ over $k$ is applied with twists by the cusps of type $(T,l)$. The twisted $L$-functions are those of $X\times A(\tau)$; by~(a) and a computation of local poles they are nice, and their local factors outside $S$ are those of the Clebsch--Gordan product.
\end{enumerate}
The converse theorem produces a sum with these local factors. A combinatorial lemma then identifies its segments. It says that a Clebsch--Gordan product of character segments is determined by its supercuspidal support together with the inequalities between the truncated length sums $\sum_p\min(t,\text{length of }p)$.

\emph{Step 2 (auxiliary types with tensor products).} Let $R\ge1$. The source produces a prime $N=2n+1$ and, for finite sets $U\ni u$ of split places and $\mathrm{bad}$ of places (both stable under conjugation and disjoint), a type $T$ of rank~$N$. It satisfies $U\subseteq S$, $u\in S_1$ and $S\cap\mathrm{bad}=\emptyset$. Moreover, for weights $l$ of arbitrarily large step, every unitary $Y$ of rank at most $R$ with character supports outside $S$ has a Clebsch--Gordan tensor product with every cusp $\tau$ of type $(T,l)$ outside~$S$. To construct it, choose a second prime $N'=2n'+1>RN+n$ and apply Source Theorem~\ref{ch4:st-parahoric} to $N<N'$ with $U\cup\mathrm{bad}$ excluded. This gives types $T_0,T_0'$ with a common $S_1$, to which supercuspidal types at the places of half of $U$ are added. For $\tau$ of type $(T,l)$ and $\tau'$ of type $(T',l')$, the Hilbert-90 tower property holds by the source's construction of base fields. So Source Theorem~\ref{ch4:st-parahoric} gives a unitary cusp $\sigma=\tau\boxtimes\tau'$ at almost all places, together with base changes to the top of an adapted tower. At every place there they have Iwahori-fixed vectors and satisfy the parahoric inequalities $\mathrm{CG}(t;\beta,\beta')\le\sum_{i<t}\beta''_i$. At the top of the tower these inequalities make the pair $(\tau,\tau')$ small. Smallness descends along the tower, so $(\tau,\tau')$ is small outside~$S$. Step~1, applied in rank $N'$ with $Z=\{\tau\}$, $A(\tau')=\sigma$ and $X=Y$, gives the Clebsch--Gordan tensor product of $Y$ and~$\tau$.

\emph{Step 3 (the theorem).} Put $\mathrm{bad}=\{v,\bar v\}$, and choose a split place $u\notin\mathrm{bad}$. Let $U$ be a conjugation-stable finite set of split places, containing $u$ and disjoint from $\mathrm{bad}$, outside which $\pi_1,\pi_2$ are spherical except possibly at $v,\bar v$. This exists because $\pi_1,\pi_2$ are spherical at every place $u'$ with $\bar u'=u'$. Step~2 with $R=\operatorname{rk}\pi_2$, and with $n\ge\operatorname{rk}\pi_1\operatorname{rk}\pi_2$, gives $N$ and a type~$T$. Outside $S$ the supercuspidal supports of $\pi_1,\pi_2$ consist of characters: at $v,\bar v$ by hypothesis, elsewhere because the forms are spherical there. Enlarge $T$ to $T'$ by one more split place $u'\notin S\cup\mathrm{bad}$, with a supercuspidal type of rank $N$ having no nontrivial unramified self-twist. For $\tau$ of type $(T',l)$, Step~2 gives a Clebsch--Gordan tensor product $A(\tau)$ of $\pi_2$ and~$\tau$. It is a single unitary cusp, because at $u'$ the factor $\pi_2$ is spherical and $\tau$ is supercuspidal of prime rank without self-twist. So $(\pi_2,\tau)$ is small outside $S'$. Step~1 with $X=\{\pi_1\}$ and $Z=\{\pi_2\}$ gives a Clebsch--Gordan tensor product $B'$ of $\pi_1$ and $\pi_2$ outside $S'$, which does not contain~$v$. Both $B'$ and $B$ are tensor products of $\pi_1$ and $\pi_2$ at almost all places, so $B'=B$ by strong multiplicity one for isobaric sums. Since $B$ is unitary, its segments at $v$ are the Clebsch--Gordan product of those of $\pi_1$ and~$\pi_2$.
\end{sourcesketch}

\subsection{Base change to a place of principal series type}

The following proposition reduces a question about one place of a cusp over $\Q$ to the situation of Source Theorem~\ref{ch4:st-principal-series}.

\begin{proposition}\label{ch4:prop-principal-series}
Let $\sigma$ be a cusp over $\Q$ of rank $n\ge1$ and $p$ a prime. There are a base field $K$, Galois and soluble over~$\Q$, a place $w$ of $K$ above~$p$, and a list $A$ over~$K$, such that at every finite place $u$ of $K$, above the prime~$\ell$,
\begin{equation}\label{ch4:eq-bc-exact}
 P(A)_u\cong P(\sigma)_\ell|_{W_{K_u}}\quad\text{(monodromy included)},
\end{equation}
and moreover:
\begin{enumerate}[label=(\roman*)]
\item at almost all $u$ the Satake parameters of $A$ are the $f(u)$-th powers of those of $\sigma$ at~$\ell$, $f(u)$ being the residue degree of $u$ over~$\Q$;
\item every member of $A$ is spherical at every finite place $u$ with $\bar u=u$;
\item at $w$ and at $\bar w$ the Weil group representations underlying the parameters of the members of $A$ are sums of characters;
\item if every member of $A$ is tempered at $w$, then $\sigma$ is tempered at~$p$.
\end{enumerate}
\end{proposition}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
Let $S$ consist of $2$, $7$, $p$ and the primes where $\sigma$ is not spherical.

\emph{Local fields.} The kernel of the Weil group representation underlying $P(\sigma)_p$ contains $I_{\Q_p}\cap W_M$ for some finite Galois extension $M/\Q_p$. On $W_M$ this representation is semisimple (Clifford's theorem) and trivial on inertia, so it is a sum of unramified characters, and the same holds over every finite extension of~$M$. For $\ell\in S$ choose a finite Galois extension $M_\ell/\Q_\ell$ containing $\Q_\ell(\sqrt{-7})$, and containing $M$ if $\ell=p$. Its Galois group is soluble \cite[Chapter~IV, \S2, Corollary~5]{Ser79}, so there is a chain $\Q_\ell=M_\ell^0\subseteq M_\ell^1\subseteq\dots\subseteq M_\ell^k=M_\ell$ of extensions that are cyclic of prime degree or trivial; we use the same length $k$ for all $\ell\in S$.

\emph{A totally real soluble field.} We construct totally real fields $F_0=\Q(\sqrt2)\subset F_1\subset\dots\subset F_k$, each $F_{i+1}/F_i$ cyclic of squarefree degree, such that every completion of $F_i$ above $\ell\in S$ contains $M_\ell^i$ for a suitable embedding. Given $F_i$, prescribe at each place $x$ of $F_i$ above $S$ the local extension $(F_i)_xM_\ell^{i+1}$, which is cyclic of prime or trivial degree over $(F_i)_x$, and at each real place the trivial extension. The least common multiple of the local degrees is squarefree, so the special case of the theorem of Grunwald and Wang does not occur, and there is a cyclic extension $F_{i+1}/F_i$ with these completions \cite[Theorem~9.2.8]{NSW08}, \cite[Chapter~X, Theorem~5]{AT09}. Let $K^+$ be the Galois closure of $F_k$ over~$\Q$. It is totally real, and it is soluble over $\Q$, because the Galois closures $N_i$ of the $F_i$ form a tower with abelian steps. Since $M_\ell/\Q_\ell$ is Galois, every completion of $K^+$ above $\ell\in S$ contains~$M_\ell$.

\emph{The base field.} Put $K=K^+(\sqrt{-7})$. It is a CM field, Galois and soluble over~$\Q$, and it contains $\sqrt2$ and $\sqrt{-7}$. A finite place of $K^+$ not above $2$ or $7$ is unramified in $K$, because $x^2+7$ has unit discriminant there. A place above $S$ splits in $K$, because its completion contains $\sqrt{-7}$. So $K$ is a base field, every place $u$ with $\bar u=u$ lies above a prime outside~$S$, and for any place $w\mid p$ both $K_w$ and $K_{\bar w}$ contain~$M$.

\emph{Iterated base change.} Choose a chain $\Q=E_0\subset E_1\subset\dots\subset E_r=K$ with each step cyclic of prime degree. Starting from $A_0=\{\sigma\}$, let $A_{j+1}$ be the list of cuspidal constituents of the base changes to $E_{j+1}$ of the members of~$A_j$. By the theorem of Arthur and Clozel \cite[Chapter~3, Theorems~4.2 and~5.1]{AC89} the base change of a cusp along a cyclic extension of prime degree $q$ is cuspidal, or the isobaric sum of the $q$ conjugates of one cuspidal representation; its local components are the local base changes. Its constituents are unitary: each has the form $\rho\otimes|\det|^s$ with $\rho$ unitary, the conjugates share the same~$s$, and the central character of the base change, the original one composed with the norm, is unitary, so $s=0$. The local base change realises restriction of parameters at all places \cite[Theorem~2 and its proof]{Sor10}, and the local component of an isobaric sum of unitary cusps is an irreducible induced representation (at finite places \cite{Ber84}, at infinity \cite{BR10}) whose parameter is the sum. By induction on $j$, the list $A=A_r$ satisfies~\eqref{ch4:eq-bc-exact}.

\emph{The clauses.} If $\ell\notin S$, $P(\sigma)_\ell$ is a sum of unramified characters with zero monodromy, so by~\eqref{ch4:eq-bc-exact} every member of $A$ is spherical at~$u$, with Satake parameters the values at a Frobenius of $K_u$, which is the $f(u)$-th power of one of $\Q_\ell$ up to inertia. This gives (i) and, since every place $u$ with $\bar u=u$ lies above a prime outside~$S$, also (ii). Clause (iii) holds because $K_w$ and $K_{\bar w}$ contain $M$, so $P(\sigma)_p$ restricted to their Weil groups is a sum of characters, and the members of $A$ give semisimple subrepresentations. For (iv), write every parameter uniquely as a sum of terms $\tau|\cdot|^e\otimes\mathrm{Sp}(a)$ with $\tau$ irreducible of bounded image and $e$ real. The set of the exponents $e$ is additive under sums and unchanged by restriction to a subgroup of finite index, since $|\cdot|$ and $\mathrm{Sp}(a)$ restrict to the corresponding objects and $\tau$ restricts to a sum of irreducibles of bounded image. If all members of $A$ are tempered at~$w$, all exponents of $P(\sigma)_p$ vanish by~\eqref{ch4:eq-bc-exact}, so $\sigma$ is tempered at~$p$.
\end{proof}

The Ramanujan bound is not used in this proof, so the proposition can be applied in Chapter~\ref{ch:7} without circularity.

\section{Constituents of arithmetic traces}\label{ch4:sec-constituents}

The last theorem of the chapter is of a different nature. It concerns $\ell$-adic Galois representations, and it is used throughout Chapter~\ref{ch:5} to show that subquotients of arithmetic representations are arithmetic (Proposition~\ref{ch5:prop-constituents}).

Let $\Omega$ be an algebraically closed field of characteristic zero, Galois over~$\Q$, and $G=\Gal(\Omega/\Q)$. Let $\ell$ be a prime, $B$ a finite set of primes containing~$\ell$, $H\subseteq G$ an open subgroup containing the closed subgroup generated by the inertia groups at the primes outside~$B$, and $w\ge0$ an integer. A \emph{good Frobenius} is a geometric Frobenius element at a prime $p\notin B$. A function $\tau:G\to\Qlb$ is a \emph{trace on $H$} if it vanishes outside $H$ and its restriction to $H$ is the trace of a finite-dimensional representation of~$H$ over~$\Qlb$; continuity is not part of this notion. For a good Frobenius $\varphi$ and $i\ge0$ with $\varphi^i\in H$ the \emph{eigenvalues} of $\tau$ at $\varphi^i$ are the multiset $Z$ with $\tau(\varphi^{ij})=\sum_{z\in Z}z^j$ for all $j\ge0$.

\begin{definition}\label{ch4:def-arithmetic-trace}
A trace $\tau$ on $H$ is \emph{arithmetic of weight $w$} (for $B$ and $H$) if it is continuous and invariant under right translation by the inertia groups at primes outside~$B$; if for every good Frobenius $\varphi$ at $p$ and every $i$ with $\varphi^i\in H$ every eigenvalue $\alpha$ of $\tau$ at $\varphi^i$ is an algebraic integer with $|\iota(\alpha)|^2=p^{iw}$ for every embedding $\iota:\Qlb\to\C$; and if some number field $E\subset\Qlb$ contains all the values $\tau(\varphi^i)$.
\end{definition}

\begin{sourcethm}[Constituents of arithmetic traces]\novel\label{ch4:S5}
Let $\tau$ be arithmetic of weight $w$ for $B$ and~$H$, and let $\tau'$ be a function on $G$ such that $\tau'$ and $\tau-\tau'$ are traces on~$H$. Then $\tau'$ is arithmetic of weight~$w$. In particular the values of $\tau'$ at all $\varphi^i\in H$, $\varphi$ a good Frobenius, lie in one number field.
\end{sourcethm}
\leanref{FontaineMazurTheory.Character.IsArithmetic.of\_isSummand}

\noindent Integrality and the absolute values pass to $\tau'$ at once, since its eigenvalues are among those of~$\tau$. The content of the theorem is the finiteness of the field of values. The source realises $\tau$ as a scaled trace of an $\ell$-adic lattice representation and proves that the integral trace values at all good Frobenius elements span a $\Z$-module of bounded rank, by an argument with regular lattice boxes. Bounded rank forces the values of the summand $\tau'$ into a finite extension of~$\Q$.

\begin{sourcesketch}
We may assume $\tau\ne0$.

\emph{Step 1 (a lattice form of the summand).} The source realises $\tau$ as a scaled trace of a lattice representation. This is an adic base (a number field $E$ with a place above~$\ell$, of uniformiser~$\varpi$), a representation $\rho$ of $G$ on a finite free module $M$ over the completed ring of integers, a vector $e\in M$ and $c\in E^\times$, with $\tau$ read off from the translates $\rho(g)e$ after division by~$c$. Since $\tau'$ lies in the span of the translates of $\tau$, there is a semilinear form $l$ on $M$ with $\tau'(g^{-1})=l(\rho(g)e)$ for all~$g$. Because the values of $\tau'$ at Frobenius elements are algebraic integers and Frobenius elements are dense, $|l(f)|_\ell\le1$ on~$M$.

\emph{Step 2 (finitely many values at each prime power).} For fixed $q$ and $j$, the values $\tau'(\varphi^j)$ over the good Frobenius elements $\varphi$ at $q$ form a finite set. Two such $\varphi$ are conjugate up to inertia outside the bad set, and $\tau'$ is unramified and conjugation-invariant on the finite-index subgroup~$H$.

\emph{Step 3 (bounded rank).} There is an integer $m$ with the following property. If the values $x_i=\tau'(\varphi_i^{j_i})$, $i\in I$, at good Frobenius elements are $\Z$-linearly independent, then $|I|\le m$. Fix such a family and let $k\to\infty$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Separation.} There is $C$ such that a combination $\sum a_ix_i$ with integers $|a_i|\le2^k$ and $|\sum a_ix_i|_\ell\le|\varpi|^{Ck}$ has all $a_i=0$. This is because a nonzero integer divisible by a high power of $\varpi$ is large. So the $\ell^{k|I|}$ combinations $\sum s_ix_i$ with $0\le s_i<\ell^k$ remain distinct modulo a congruence level of depth proportional to~$k$.
\item \emph{Reading in a box.} Reduce $M$ at that level; this gives a finite group. Then take a stage of the Frobenius setting whose level lies in the corresponding congruence kernel. The source's regular-box estimate reads each $x_i$ in a box of register points of this stage, up to a small error, at the places above $q_i$. It uses Step~2 (the values at $q_i$ stabilise) and the share of the Frobenius classes at $q_i$ in the stage.
\item \emph{Counting.} An entropy-type inequality for the shifted register sums compares the $\ell^{k|I|}$ distinct reductions with the size of the level. It gives $|I|\,k\log\ell\le\bigl(64\,\mathrm{rank}(M)\,u\,(\ell+2)+72\bigr)k$, where $u$ is the logarithmic size of the base. Hence $|I|$ is bounded independently of~$k$.
\end{enumerate}
The estimates (b) and (c) belong to the source's box machinery and are not reproduced here.

\emph{Step 4 (the field of values).} Choose a maximal $\Q$-linearly independent subset $b$ of the values $\tau'(\varphi^i)$ at good Frobenius elements. These values are algebraic integers, so $\Q$-independence gives $\Z$-independence, and Step~3 makes $b$ finite. Every value then lies in the number field $\Q(b)$. Together with the integrality and the absolute values, which pass from $\tau$ to its summand, this shows that $\tau'$ is arithmetic of weight~$w$.
\end{sourcesketch}
%%%% ---- end ch4/B6.tex ----

\setcounter{chapter}{4}

%%%% ---- begin ch5/B1.tex ----
\chapter{From Galois representations to automorphic forms}\label{ch:5}

\begin{statusbox}
\emph{Proved here:} the reduction of the de Rham theorem to a local identity and a transport statement, and the counting argument (Section~\ref{ch5:sec-derham}); the arithmetic twist, from integrality of traces and the weight decomposition (Section~\ref{ch5:sec-twist}); the weight--monodromy theorem and Frobenius semisimplicity over~$\Q$, from an eigenvalue bound and a vanishing statement at the central eigenvalue (Section~\ref{ch5:sec-monodromy}); the archimedean exponents and the descent theorem over every number field (Section~\ref{ch5:sec-descent}).
\emph{Taken from the formal source in this chapter:} Source Theorems~\ref{ch5:S2}\,\novel, \ref{ch5:st-bound-at-ell}, \ref{ch5:S3}\,\novel\ and~\ref{ch5:S1}\,\novel.
\emph{Taken from other chapters:} Source Theorems~\ref{ch2:src-transport}, \ref{ch3:src-global-dr}\,\novel, \ref{ch3:st-eigenvalue-bound}, \ref{ch3:S3}\,\novel, \ref{ch4:S5}\,\novel, \ref{ch6:st-uplus}\,\novel, \ref{ch8:S2}\,\novel, \ref{ch8:st-complete-params}\,\novel, and the main theorems of Chapters~\ref{ch:4} and~\ref{ch:9}.
\emph{Cited:} Fontaine's theory of period rings, Berger's monodromy theorem, Grothendieck's monodromy theorem, Tate's theorem on $\C_\ell$, the theorems of Chebotarev and of Brauer--Nesbitt, and the analytic theory of Rankin--Selberg $L$-functions.
\end{statusbox}
This chapter treats the passage from the Galois side of the correspondence to the automorphic side. Its starting point is an irreducible $\ell$-adic representation of the absolute Galois group of a number field that is \emph{geometric}: continuous, unramified at almost all places and de Rham above~$\ell$. Its end point is a cuspidal automorphic representation with the same Frobenius eigenvalues. Four of the inputs of Chapter~\ref{ch:10} are established along the way. For a fifth, Input~\ref{ch10:input-fixed}, we use Fontaine's fixed-field theorem in the form of Theorem~\ref{ch2:thm-fixedfield}; its proof compares the construction from the integers of an algebraic closure with the construction from the integers of its completion.

The path runs through a third class of representations, which we call \emph{arithmetic}. These are the representations whose Frobenius polynomials have algebraic integer coefficients in one number field and whose Frobenius eigenvalues all have the absolute value predicted by a single weight. Nothing is said about the places above~$\ell$. The representations occurring in the cohomology of smooth projective varieties are arithmetic, by Deligne's theorem \cite[Th\'eor\`eme~1.6]{Del74} applied at the places of good reduction. Here no geometry is available, and the relation between the two classes is itself the first subject of the chapter.

In one direction, \emph{arithmetic representations are de Rham} (Theorem~\ref{ch5:thm-de-rham}). If a representation failed to be de Rham, the periods would produce, at every large $\ell$-adic precision, a system of linear equations that degenerates for local Galois elements very close to the identity and keeps one extra independent equation for elements slightly further away. Purity of the global representation makes it impossible to tell such elements apart, and a count of dimensions gives a contradiction. In the other direction, \emph{irreducible geometric representations become arithmetic after a twist} by a power of the cyclotomic character (Theorem~\ref{ch5:thm-arithmetic-twist}). Here the algebraicity of the Frobenius traces and the existence of a weight both have to be created from the de Rham condition.

Once a weight is available, the local structure of geometric representations can be analysed. The monodromy operator and the Frobenius weights satisfy the analogue of the hard Lefschetz theorem (Theorem~\ref{ch5:thm-weight-monodromy}), and Frobenius acts semisimply on the Weil--Deligne representation at every prime, including~$\ell$ (Theorem~\ref{ch5:thm-frobenius-ss-Q}). Both statements are needed only over~$\Q$: Chapter~\ref{ch:10} extends the second to all number fields by induction.

The last section proves that arithmetic irreducible representations are automorphic over every number field, with the expected archimedean parameters (Theorem~\ref{ch5:thm-descent}). Over~$\Q$ this is a theorem of the source, explained in Chapter~\ref{ch:8}. The passage to a general field $F$ is a formal but instructive argument. One induces to~$\Q$, transfers the resulting cusp forms back to~$F$, attaches Galois representations to them, and uses the orthogonality of cusp forms to show that the given representation fills one of them completely.

\section{Arithmetic representations}\label{ch5:sec-arithmetic}

The notation is that of Section~\ref{ch10:sec-conventions}. In particular $F$ is a number field, $G_F$ its absolute Galois group, $q_v$ the residue cardinality at a finite place~$v$, and $\iota:\Qlb\to\C$ an isomorphism of fields. We fix an algebraic closure of~$\Q$ containing all number fields considered, so that $G_F$ is an open subgroup of~$G_\Q$. A \emph{geometric Frobenius} $\varphi_v$ at $v$ is the inverse of an arithmetic Frobenius lift. The $\ell$-adic cyclotomic character $\chi_\ell$ satisfies $\chi_\ell(\varphi_v)=q_v^{-1}$ for $v\nmid\ell$.

\begin{definition}\label{ch5:def-arithmetic}
Let $w\ge0$ be an integer. A continuous representation $r$ of $G_F$ on a nonzero finite-dimensional $\Qlb$-space is \emph{arithmetic of weight~$w$} if there are a number field $E\subset\Qlb$ and a finite set $S$ of finite places of $F$, containing those above~$\ell$, such that for every finite $v\notin S$ the representation $r$ is unramified at $v$, the characteristic polynomial of $r(\varphi_v)$ has coefficients in $\cO_E$, and each of its roots has absolute value $q_v^{w/2}$ under every embedding of the algebraic numbers into~$\C$. For such $v$ we write $Z_v(r)$ for the multiset of the numbers $q_v^{-w/2}\iota(\alpha)$, where $\alpha$ runs over the eigenvalues of $r(\varphi_v)$.
\end{definition}

All members of $Z_v(r)$ have modulus one. The definition makes no demand at the places above~$\ell$, and it does not ask $r$ to be semisimple. An irreducible geometric representation that is arithmetic of weight $w$ will also be called \emph{pure} of weight~$w$.

\begin{lemma}\label{ch5:lem-operations}
Let $r$ and $r'$ be arithmetic representations of $G_F$ of weights $w$ and~$w'$.
\begin{enumerate}[label=(\alph*)]
\item If $K/F$ is finite, $r|_{G_K}$ is arithmetic of weight~$w$. At almost every place $u$ of $K$, with restriction $v$ to $F$ and residue degree $f=f(u/v)$, the multiset $Z_u$ consists of the $f$-th powers of the members of $Z_v(r)$.
\item The induced representation $I(r)=\Ind_{G_F}^{G_\Q}r$ is arithmetic of weight~$w$. At almost every prime $p$ its characteristic polynomial at $\varphi_p$ is $\prod_{v\mid p}P_v(X^{f(v/p)})$, where $P_v$ is that of $r(\varphi_v)$. The multiset $Z_p(I(r))$ is the union over $v\mid p$ of all $f(v/p)$-th roots of the members of $Z_v(r)$. If $r$ is semisimple, so is $I(r)$.
\item The representation $r\otimes r'$ is arithmetic of weight $w+w'$, and $r^\vee\otimes\chi_\ell^{-w}$ is arithmetic of weight~$w$. At almost every $v$ the members of $Z_v(r\otimes r')$ are the products $zz'$, and those of $Z_v(r^\vee\otimes\chi_\ell^{-w})$ are the conjugates $\bar z$, with $z\in Z_v(r)$ and $z'\in Z_v(r')$.
\end{enumerate}
\end{lemma}

\begin{proof}
In each case continuity is clear, and finitely many places may be discarded.

(a) A geometric Frobenius at $u$ is, up to inertia, the $f$-th power of one at~$v$. So its eigenvalues are the $\alpha^f$, where $\alpha$ runs over the roots of $P_v$, and they are integral of the right absolute value.

(b) For $p$ unramified in $F$ and below no exceptional place, the orbits of a decomposition group at $p$ on $G_\Q/G_F$ correspond to the places $v\mid p$, and $\varphi_p$ permutes the orbit of $v$ cyclically, with $\varphi_p^{f(v/p)}$ acting on each fibre as a geometric Frobenius at~$v$. Hence the characteristic polynomial is $\prod_{v\mid p}P_v(X^{f(v/p)})$, whose roots have absolute value $p^{w/2}$. Semisimplicity of $I(r)$ was shown in the proof of Proposition~\ref{ch10:prop-frobenius-ss}.

(c) The eigenvalues of $r\otimes r'$ at $\varphi_v$ are the products $\alpha\alpha'$. Those of $r^\vee\otimes\chi_\ell^{-w}$ are the numbers $q_v^w/\alpha$; since $|\alpha|^2=q_v^w$ under every embedding, every embedding carries $q_v^w/\alpha$ to the complex conjugate of the image of~$\alpha$. The coefficients of the two characteristic polynomials are therefore algebraic integers, in a compositum and in~$E$ respectively.
\end{proof}

One operation is not elementary. If $r'$ is a subquotient of an arithmetic representation $r$, its Frobenius eigenvalues are among those of~$r$, so they are algebraic integers of the right absolute values. But the coefficients of the characteristic polynomials of $r'$ might generate an infinite extension of $\Q$ as $v$ varies. That this does not happen is a theorem of the source, stated in Chapter~\ref{ch:4} for trace functions.

\begin{proposition}\label{ch5:prop-constituents}
Every nonzero subquotient of an arithmetic representation of $G_F$ of weight $w$ is arithmetic of weight~$w$.
\end{proposition}

\emph{Depends on Source Theorem~\ref{ch4:S5}\,\novel.}

\begin{proof}
Let $r'$ be a subquotient of $r$, and let $B$ be a finite set of primes containing~$\ell$, the primes ramified in $F$ and those below exceptional places of~$r$. Let $\tau$ and $\tau'$ be the traces of $r$ and $r'$, extended by zero from $H=G_F$ to~$G_\Q$. The group $H$ is open and contains all inertia groups at primes outside~$B$. Both $\tau'$ and $\tau-\tau'$ are traces of representations of $H$, the second of the remaining factors of a filtration.

Let $\varphi$ be a geometric Frobenius at $p\notin B$ with $\varphi^i\in H$, and let $v$ be the corresponding place of~$F$, of residue degree~$f$. Then $f$ divides $i$, and $\varphi^f$ is a geometric Frobenius at~$v$. So the eigenvalues of $r(\varphi^i)$ are the powers $\alpha^{i/f}$, which are algebraic integers of absolute value $q_v^{(w/2)(i/f)}=p^{iw/2}$ under every embedding, and $\tau(\varphi^i)$ lies in~$E$. Thus $\tau$ satisfies the hypotheses of Source Theorem~\ref{ch4:S5}. By that theorem the values of $\tau'$ at all such $\varphi^i$ lie in one number field. By Newton's identities the characteristic polynomials of $r'(\varphi_v)$ then have coefficients in that field, and they are integral because their roots are.
\end{proof}

Finally we recall the form in which equality of Galois representations is tested.

\begin{lemma}\label{ch5:lem-chebotarev}
Two continuous semisimple representations of $G_F$ over $\Qlb$ with equal traces at the geometric Frobenius elements of almost all places are isomorphic.
\end{lemma}

\begin{proof}
By Chebotarev's theorem \cite[Chapter~VII, Theorem~13.4]{Neu99} every conjugacy class in every finite quotient occurs at places outside the exceptional set. Inversion permutes these classes, so the geometric Frobenius elements and their conjugates are dense. Continuity gives equality of traces everywhere, and the theorem of Brauer and Nesbitt applies (Remark~\ref{ch10:rem-brauer-nesbitt}).
\end{proof}
%%%% ---- end ch5/B1.tex ----

%%%% ---- begin ch5/B2.tex ----
\section{Arithmetic representations are de Rham}\label{ch5:sec-derham}

\begin{theorem}\label{ch5:thm-de-rham}
Let $F,E$ be number fields, $\ell$ a prime, $j:E\to\Qlb$ an embedding, $w,n\ge0$ integers and $r:G_F\to\GL_n(\Qlb)$ a continuous semisimple representation. Suppose that outside a finite set of finite places $v$ the representation $r$ is unramified and the characteristic polynomial of geometric Frobenius is $j(P_v)$, for a polynomial $P_v$ over $E$ with algebraic integer coefficients all of whose roots have absolute value $q_v^{w/2}$ under every complex embedding of~$E$. Then $r$ is de Rham at every place above~$\ell$.
\end{theorem}

\emph{The proof below assumes Source Theorem~\ref{ch2:src-transport} and Statement~T (tower transport). The source's route via integral forms is sketched after Source Theorem~\ref{ch3:src-global-dr}\,\novel.}

\medskip
This is Input~\ref{ch10:input-periods} of Chapter~\ref{ch:10}. The proof has three parts. First the statement is reduced to representations of $G_\Q$ by integral matrices. Then the failure of the de Rham condition is converted into explicit approximate identities between matrices of periods. Finally these identities are confronted with a property of the global tower of number fields cut out by the representation.

\subsection{Reduction to integral matrices over the rational field}

\begin{proposition}\label{ch5:prop-integral}
Fix $\ell$, $E$, $j$ and~$w$. Theorem~\ref{ch5:thm-de-rham} for these data, all $F$ and all $n$, is equivalent to the following statement. Let $M$ be a finite extension of $\Ql$ in $\Qlb$ with ring of integers $\cO_M$, let $n\ge1$, and let $R:G_\Q\to\GL_n(\cO_M)$ be continuous and, over~$\Qlb$, semisimple with Frobenius polynomials as in the theorem. Then the representation of $G_\Q$ on $\mathrm{Mat}_n(M)$ by left multiplication, regarded as a representation over~$\Ql$, is de Rham at~$\ell$.
\end{proposition}

\begin{proof}
We use the criterion that the invariant tensors span, as in Proposition~\ref{ch10:prop-closed-coefficients}. Extending the coefficients of a finite model from $M$ to $\Qlb$ amounts, over~$\Ql$, to taking copies indexed by an $M$-basis of~$\Qlb$. Spanning by invariants passes to direct sums and to equivariant quotients. Since $\mathrm{Mat}_n(M)$ is the sum of its $n$ columns, each isomorphic to the given representation on $M^n$, the theorem implies the statement.

Conversely let $r$ be as in the theorem, on a space $V$ of dimension $n\ge1$. By Lemma~\ref{ch5:lem-operations}(b) the induced representation $I(r)$ of $G_\Q$ is semisimple, with Frobenius polynomials $\prod_{v\mid p}P_v(X^{f(v/p)})$ over the same field $E$ and of the same weight. By Proposition~\ref{ch10:prop-closed-coefficients} its matrices lie in a finite extension~$M$. The $\cO_M$-module spanned by the translates of the standard lattice is contained in a fixed multiple of that lattice, by compactness, so it is free of full rank, and a basis of it puts the action into $\GL$ over~$\cO_M$. By the statement, projection to a column and extension of scalars give spanning periods for $I(r)$. For each embedding of the algebraic closure into $\Qlb$, restrict the local group to the subgroup fixing the completion of~$F$. Its image lies in $G_F$, so the projection of $I(r)$ to the identity copy of $V$ is equivariant for it, and carries spanning periods to spanning periods.
\end{proof}

\subsection{Approximate period identities}\label{ch5:sub-periods}

Write $p=\ell$ for the rest of the section, and let $G$ be the absolute Galois group of $\Q_p$, $\chi$ its cyclotomic character and
\[
 G_b=\{g\in G:\chi(g)\equiv1 \bmod p^b\}.
\]
Let $A=W(R)$ be the ring of Witt vectors of $R=\varprojlim\cO_{\overline{\Q}_p}/p$, with its action of~$G$. A compatible system of $p$-power roots of $p$ defines $\varpi\in R$, and we put $z_b=[\varpi^{1/p^b}]$ for $b\ge0$. We call an element of $A$ \emph{small} if all its Witt coordinates are nonunits. The small elements form an ideal, the kernel of the map to the Witt vectors of the residue field of~$R$.

Let $\sigma:G\to\GL_d(\Z_p)$ be continuous, $d\ge1$, and let $P\ge0$, $Q\ge1$ be integers and $0<\varepsilon<1/Q$. For an integer $K\ge1$ put
\[
 i=\lfloor\varepsilon K\rfloor,\qquad \kappa=\lceil K^{1/3}\rceil,\qquad c=Qi .
\]
All congruences in $A$ are modulo the ideal $(p^K,z_0)$: this is \emph{precision}~$K$. An element $u$ is \emph{thin} if it is small and $uv\equiv z_{i+\kappa}$ for some small~$v$.

\begin{definition}\label{ch5:def-datum}
A \emph{datum at $K$} for $(\sigma,P,Q,\varepsilon)$ consists of an integer $n$ with $1\le n\le K-i$ and, for $0\le a\le P$, of matrices $\Psi_a$ of size $d\times d$, scalars $s_a$, and matrices $H_a,R_a$ of size $(d+1)\times d$, all with small entries in~$A$, such that $g(\Psi_a)\sigma(g)^{-1}\equiv\Psi_a$ and $g(s_a)\equiv s_a$ for $g\in G_{3K}$. For $g\in G$ put
\[
 M(g)=\sum_aH_a\,g(\Psi_a)\sigma(g)^{-1},\qquad M'(g)=\sum_ag(s_a)R_a,
\]
and let $\Delta(g)$ be the last row of $M(g)-M'(g)$.
\end{definition}

One should think of $M(g)x=M'(g)y$ as a system of $d+1$ linear equations in $2d$ unknowns $(x,y)$ that varies with~$g$. The next statement says that, when $\sigma$ is not de Rham, the first $d$ equations force $x=y$, and the last one is then redundant for $g$ very close to $1$ and independent for $g$ slightly further away.

\begin{proposition}\label{ch5:prop-period-identities}
Suppose that the $\Q_p$-representation defined by $\sigma$ is not de Rham. Then for all integers $C\ge0$ and $m_0\ge1$ there are $P\ge0$, $Q>C$ and $0<\varepsilon<1/Q$ such that for every sufficiently large $K$ there is a datum at $K$ with the following properties for every $g\in G_n$.
\begin{enumerate}[label=(\alph*)]
\item The first $d$ rows of $M(g)$ and of $M'(g)$ are both congruent to $p^{K-c}u\cdot\mathrm{Id}$ for one thin~$u$.
\item $p^c\Delta(g)\equiv0$, and $\Delta(g)\equiv0$ if $g\in G_{n+i}$.
\item If $g\notin G_{n+m_0}$, there are an integer column $\omega$, a thin $u'$, an integer $h$ with $0\le h\le K-(C+1)i$ and $f\in A$ with $f-p^h$ small, such that $\Delta(g)\omega\equiv u'f$.
\end{enumerate}
\end{proposition}

\emph{Depends on Source Theorem~\ref{ch2:src-transport} through Theorems~\ref{ch2:src-identity} and~\ref{ch2:thm-local-identity}.}

\begin{proof}
The input is the explicit local identity of Theorem~\ref{ch2:thm-local-identity}. Put $\xi_b=p-z_b$ and $\tau_i=[e^{1/p^{\lfloor3i/2\rfloor}}-1]$, where $e\in R$ is given by a compatible system of $p$-power roots of unity with $e\ne1$ and trivial zeroth component. If $\sigma$ is not de Rham, the identity states the following. For every $C_0\ge0$ there are integers $P\ge D>dC_0$ and a real $\varepsilon_1>0$ such that, for $0<\varepsilon\le\varepsilon_1$ and large~$K$, there are $n\ge1$ with $P(n+i)\le K$ and $(P+C_0)i\le K$, an integer $v\ge0$, an index~$k$, elements $R_1,\dots,R_d\in A$ with $R_k-p^v$ small and $dv+Di\le dDi$, and small $\Psi_a,s_a,H_a,R_a$ invariant under $G_{3K}$ in the above sense, such that for every $g\in G_n$ the first $d$ rows of $M(g)$ and $M'(g)$ are congruent to $p^{K-(P+C_0)i}\tau_ig(\tau_i)\cdot\mathrm{Id}$ and
\begin{equation}\label{ch5:eq-local-identity}
 \Delta_h(g)\equiv p^{K-P(n+i)}(\chi(g)-1)^P\,\tau_ig(\tau_i)\prod_{b=1}^{i}\xi_b^{P-D}\prod_{b=i+1}^{2i}\xi_b^{P}\;R_h\qquad(1\le h\le d).
\end{equation}

Apply this with $C_0=C+2$, and put $Q=P+C+2$ and $\varepsilon=\min(\varepsilon_1,1/(2Q))$. Then $c=(P+C_0)i$. For large $K$ we have $Pm_0+2P\kappa+4\kappa\le i$ and $(4+PK)K<p^\kappa$.

\emph{Thin products.} We claim that for $g\in G$ and a set $T$ of at most $K$ integers $b\ge i+2\kappa$, the element $u=\tau_ig(\tau_i)\prod_{b\in T}\xi_b^P$ is thin. Normalise the valuation of $R$ by $\mathrm{val}(\varpi)=1$ and put $x=\varpi^{1/p^{i+2\kappa}}$. The valuation of $e-1$ is $p/(p-1)\le2$, so the reductions of $\tau_i$ and $g(\tau_i)$ modulo $p$ have positive valuation at most $2p^{-\lfloor3i/2\rfloor}$, and divide~$x^2$. The reduction of $\xi_b$ is $-\varpi^{1/p^b}$, which divides~$x$. Hence the reduction $u_0$ of $u$ divides $x^N$ with $N=4+P|T|$, say $x^N=u_0y$. Since $p^\kappa>NK$, the element $\varpi^{1/p^{i+\kappa}}=x^{p^\kappa}$ is $u_0^Ky^K$ times a positive power of~$x$. Writing $u=[u_0]+pu_1$ we have $[u_0]^K=(u-pu_1)^K\in uA+p^KA$. Therefore $z_{i+\kappa}$ is congruent to $u$ times a multiple of $[x]$, which is small.

Now (a) is the claim for $T=\emptyset$. For (b), if $g\in G_n$ then \eqref{ch5:eq-local-identity} is divisible by $p^{K-P(n+i)+Pn}=p^{K-Pi}$, and $c\ge Pi$; if $g\in G_{n+i}$ it is divisible by~$p^K$. For (c) write $\chi(g)-1=p^{n+\rho}y$ with $y$ a unit and $0\le\rho<m_0$. Let $\omega$ have a single nonzero entry, in position~$k$, an integer inverse to $y^P$ modulo~$p^K$. Then $\Delta(g)\omega\equiv u'f$ with
\[
 u'=\tau_ig(\tau_i)\prod_{b=i+2\kappa+1}^{2i}\xi_b^P,\qquad
 f=p^{K-Pi+P\rho}\prod_{b=1}^{i}\xi_b^{P-D}\prod_{b=i+1}^{i+2\kappa}\xi_b^P\,R_k .
\]
The claim shows that $u'$ is thin. Modulo small elements $\xi_b$ is $p$ and $R_k$ is $p^v$, so $f-p^h$ is small for $h=K-Di+P\rho+2\kappa P+v\ge0$. From $dv+Di\le dDi$ and $D>d(C+2)$ we get $v\le Di-(C+2)i$, and therefore $h\le K-(C+2)i+Pm_0+2\kappa P\le K-(C+1)i$.
\end{proof}

\subsection{Tower transport}

The global half of the argument concerns matrices obtained from a global arithmetic representation. Let $\sigma$ be, in a $\Z_p$-basis, the restriction to $G$ of the left multiplication action on $\mathrm{Mat}_r(\cO_M)$ of a representation $R:G_\Q\to\GL_r(\cO_M)$ as in Proposition~\ref{ch5:prop-integral}. The reductions of $R$ modulo successive powers of the maximal ideal cut out a tower of finite Galois extensions of $\Q$. Its union has Galois group $\operatorname{im} R$, which may be finite. Counting lattice points in boxes at the finite levels of this tower attaches a normalised dimension to the solution spaces of linear systems with coefficients in~$A$. Purity enters through the archimedean sizes of the traces of Frobenius elements. Its effect is that two Galois elements cannot be told apart by the size of these solution spaces. In the form in which it will be used, the statement is as follows.

\begin{inputhyp}{T (tower transport for arithmetic matrices)}
There are integers $C\ge0$ and $m_0\ge1$ such that the following holds for all $P\ge0$, $Q>C$, $0<\varepsilon<1/Q$ and every choice, for all large~$K$, of a datum at $K$ for $(\sigma,P,Q,\varepsilon)$, of representatives of $G/G_{3K}$, and of a list of fixed length of auxiliary elements of $A$ for each representative, each the sum of an integer and a small element. There are an infinite set $\mathcal K$ of integers and, for $K\in\mathcal K$, chosen representatives $g_s\in G_{n+i}$ and $g_t\in G_n\setminus G_{n+m_0}$, and there are two \emph{models}, labelled $b=s$ and $b=t$. A model consists of an abelian group $N$, a ring $\Lambda$ of sequences $(x_K)_{K\in\mathcal K}$ in $A$ acting on~$N$, a subgroup $B\subset N^d$ and a real number $\dim X\ge0$ for each subgroup $X$ of a class of \emph{definable} subgroups of the powers of~$N$, such that:
\begin{enumerate}[label=(\roman*)]
\item $\Lambda$ contains the integer sequences, $(z_{i+\kappa})$, the entries of $M(g_b)$ and $M'(g_b)$ and the auxiliary elements of~$g_b$; a sequence that is $\equiv0$ at precision $K$ for all large $K\in\mathcal K$ acts as zero;
\item $0$, $N$ and $B$ are definable, and definable subgroups are stable under finite products, sums and intersections and under images and inverse images by matrices over~$\Lambda$; the dimension is monotone, additive on products, satisfies $\dim X=\dim(X\cap\ker T)+\dim T(X)$ for matrices $T$ over~$\Lambda$, and $\dim0=0$, $\dim N=1$;
\item in the source model, $\dim B\ge\varepsilon(dQ-C)$;
\item in the target model, $z_{i+\kappa}$ is injective on $N$, $p^{K-c}$ is injective on $B$, $\dim\ker(p^c\mid N)\le Q\varepsilon$, and $\dim\ker(f\mid N)\le1-(C+1)\varepsilon$ for every auxiliary sequence $f$ with $f_K-p^{h_K}$ small, $0\le h_K\le K-(C+1)i$;
\item the solution spaces $S_b=\{(x,y)\in B^2:M(g_b)x=M'(g_b)y\}$, formed in the model~$b$, satisfy $\dim S_s\le\dim S_t$.
\end{enumerate}
\end{inputhyp}

We isolate Statement~T to display the counting argument. It is an assumption here. Source Theorem~\ref{ch3:src-global-dr} asserts admissibility for integral forms and does not itself assert the existence of the two models for every matrix representation in Proposition~\ref{ch5:prop-integral}. The motivation for Statement~T comes from the proof sketched in Section~\ref{ch3:sec-arithmetic}. There the models and their dimension are Step~1, the lower bound (iii) on $\dim B$ and the statements in (iv) come from the far boxes of Step~3 (their dimension and the absence of small torsion) and from the kernel bound in the target estimate of Step~6, the auxiliary elements and operators are the graphs of Step~5, and the comparison (v) of $\dim S_s$ with $\dim S_t$ is the maximum principle of Step~2, applied as in the assembly of Step~6. The sketch is not a proof; it records where each hypothesis is used.

\begin{proof}[Proof of Theorem~\ref{ch5:thm-de-rham}]
By Proposition~\ref{ch5:prop-integral} it suffices to treat the representation $\sigma$ just described. Suppose that it is not de Rham. Take $C$ and $m_0$ from Statement~T, and then $P$, $Q$, $\varepsilon$ and a datum for every large $K$ from Proposition~\ref{ch5:prop-period-identities}. To a representative $g\in G_n\setminus G_{n+m_0}$ attach the list $u,v,u',v',f$, where $u$ is the thin element of~(a), $u'$ and $f$ are those of~(c), and $uv\equiv z_{i+\kappa}\equiv u'v'$ with $v$, $v'$ small. To every other representative attach five zeros. Apply Statement~T. We denote sequences in $\Lambda$ and the operators they define by the same letters. The operator $p^K$ is zero in both models.

\emph{Source.} As $g_s\in G_{n+i}$, parts (a) and (b) show that $M(g_s)$ and $M'(g_s)$ define the same operators. So $S_s$ contains the diagonal of $B^2$, which is the image of $B$ under an injective integer matrix. Hence
\[
 \dim S_s\ \ge\ \dim B\ \ge\ \varepsilon(dQ-C).
\]

\emph{Target.} Since $uv$ and $u'v'$ act as the injective operator $z_{i+\kappa}$ and all operators commute, $u$ and $u'$ are injective on~$N$. Let $T:N^d\to N$ be given by the row $\Delta(g_t)$, and $B'=B\cap\ker T$.

If $(x,y)\in S_t$, the first $d$ equations give $p^{K-c}u(x-y)=0$ by~(a), so $p^{K-c}(x-y)=0$, and $x=y$ because $x-y\in B$. The last equation becomes $Tx=0$. So $\dim S_t\le\dim B'$.

Next, $B'\cap p^cN^d=0$: if $p^cy\in B$, then $p^{K-c}(p^cy)=p^Ky=0$ and $p^cy=0$. Moreover $p^cN^d\subset\ker T$, by~(b). Therefore
\begin{gather*}
 \dim B'+\dim p^cN^d\le\dim\ker T,\\
 \dim p^cN^d=d-d\dim\ker(p^c\mid N)\ge d(1-Q\varepsilon).
\end{gather*}
Finally, by~(c), $T(\omega x)=u'fx$ for $x\in N$. So $T(N^d)\supset u'fN$, and as $u'$ is injective $\dim u'fN=1-\dim\ker(f\mid N)\ge(C+1)\varepsilon$. Thus $\dim\ker T\le d-(C+1)\varepsilon$. Altogether
\[
 \dim S_t\le d-(C+1)\varepsilon-d(1-Q\varepsilon)=\varepsilon(dQ-C)-\varepsilon<\dim S_s ,
\]
which contradicts~(v). Hence $\sigma$ is de Rham.
\end{proof}

The gain of $\varepsilon$ in the last line comes from the single extra equation at~$g_t$. It is independent of $d$ and $r$, which explains why the constants $C$ and $m_0$ must be fixed by the global tower before the period identities are chosen.
%%%% ---- end ch5/B2.tex ----

%%%% ---- begin ch5/B3.tex ----
\section{Geometric representations are arithmetic up to twist}\label{ch5:sec-twist}

\begin{theorem}\label{ch5:thm-arithmetic-twist}
Let $F$ be a number field, $\ell$ a prime and $\rho:G_F\to\GL_n(\Qlb)$ an irreducible geometric representation, $n\ge1$. Then there are integers $m,w\ge0$ such that $\rho\otimes\chi_\ell^{-m}$ is arithmetic of weight~$w$.
\end{theorem}

\emph{Depends on Source Theorems~\ref{ch3:S3}, \ref{ch4:S5}, \ref{ch5:S2} and~\ref{ch6:st-uplus}, of which \novel: all.}

\medskip
With the number field $E$ of Definition~\ref{ch5:def-arithmetic} and its inclusion in $\Qlb$ for $j$, this is Input~\ref{ch10:input-twist} of Chapter~\ref{ch:10}. The theorem creates arithmetic out of an analytic condition at~$\ell$. Its proof has three stages. The representation is first embedded in a lattice over $\Z_\ell$ with an action of~$G_\Q$. After a twist, the Frobenius traces of such a lattice are shown to be algebraic integers that are, in a weak sense, not too large. From this alone one obtains a decomposition of the trace according to weights. The second and third stages use the source; the first and the connecting arguments are proved here.

\subsection{Lattices and small traces}

A \emph{lattice} is a continuous representation $\Lambda$ of $G_\Q$ on a finite free $\Z_\ell$-module, unramified at almost all primes. Its \emph{matrix coefficients} are the entries of its matrices in a $\Z_\ell$-basis, regarded as functions on~$G_\Q$.

\begin{definition}\label{ch5:def-small}
A function $a$ from the primes to $\Ql$, defined at almost all primes, is a \emph{small integer function} if there are a number field $D$ with an embedding into $\Ql$, a set $X$ of primes and a real $c<1$ with $\#\{p\in X:p\le x\}\le x^c$ for all large $x$, such that the following holds for every $\varepsilon>0$. For every sufficiently large prime $p\notin X$, the number $a(p)$ is the image of an element of $\cO_D$ all of whose complex absolute values are at most $\exp(p^\varepsilon)$. A lattice $\Lambda$ has \emph{small traces} if $p\mapsto\tr(\varphi_p\mid\Lambda)$ is a small integer function.
\end{definition}

The bound $\exp(p^\varepsilon)$ is far weaker than any power of~$p$, and nothing is asserted at the primes in~$X$.

\begin{lemma}\label{ch5:lem-lattice}
Let $\rho$ be a geometric representation of $G_F$ of positive rank. There is a lattice $\Lambda$, de Rham at~$\ell$, such that $\tr\rho$ is a $\Qlb$-linear combination of matrix coefficients of $\Lambda$ restricted to~$G_F$.
\end{lemma}

\begin{proof}
By Proposition~\ref{ch10:prop-closed-coefficients} the matrices of $\rho$ lie in $\GL_n(E)$ for a finite extension $E/\Ql$ with ring of integers~$\cO$. The stabiliser of $\cO^n$ in $G_F$ is open. So $\cO^n$ has finitely many translates, and their sum $\Lambda_0$ is a $G_F$-stable $\cO$-lattice, free over the discrete valuation ring~$\cO$. Let $\Lambda$ be the representation of $G_\Q$ induced from $\Lambda_0$, regarded as a $\Z_\ell$-module. It is finite free and continuous, and it is unramified at every $p\ne\ell$ that is unramified in $F$ and below no ramified place of~$\rho$, since inertia at $p$ fixes the cosets and acts trivially on each fibre. It is de Rham at~$\ell$: this was shown for induced representations in the proof of Proposition~\ref{ch10:prop-frobenius-ss}.

Choose an $\cO$-basis $(\lambda_i)$ of $\Lambda_0$ and a $\Z_\ell$-basis $(\epsilon_a)$ of~$\cO$, and write $1=\sum_bc_b\epsilon_b$ with $c_b\in\Z_\ell$. An element $g\in G_F$ preserves the identity copy of $\Lambda_0$. If $m_{(i,a),(j,b)}(g)$ are its matrix entries there in the basis $(\epsilon_a\lambda_i)$, then $g\lambda_j=\sum_bc_b\,g(\epsilon_b\lambda_j)$ shows that
\[
 \tr\rho(g)=\sum_{i,a,b}c_b\epsilon_a\,m_{(i,a),(i,b)}(g),
\]
with coefficients $c_b\epsilon_a$ independent of~$g$.
\end{proof}

The algebraicity of traces is supplied by Source Theorem~\ref{ch3:S3}\,\novel, which we recall. Let $\BdR^+$ be the valuation ring of $\BdR$, with its uniformiser $t$ satisfying $g(t)=\chi_\ell(g)t$. For an embedding $e$ of the algebraic closure of $\Q$ into $\Qlb$, the group $G=G_{\Ql}$ acts on $G_\Q$-modules through~$e$. Call a function $f:G_\Q\to\Ql$ \emph{positive} if for every $e$ there are finitely many $a_k\in\BdR^+$ and $b_k\in\BdR$ such that $f(g)=\sum_kg^{-1}(a_k)b_k$ for $g\in G$. Say that a lattice $\Lambda$ has \emph{weights in $[0,w]$} if, for each of its matrix coefficients $f$, both $f$ and $g\mapsto\chi_\ell(g)^{-w}f(g^{-1})$ are positive. The theorem states that \emph{if $w\ge1$ and $\Lambda$ has weights in $[0,w]$, then $p\mapsto p^w\,\tr(\varphi_p^{-1}\mid\Lambda)$ is a small integer function.}

\begin{proposition}\label{ch5:prop-small-traces}
Let $\Lambda$ be a lattice that is de Rham at~$\ell$. Then there is an integer $m\ge0$ such that $\Lambda\otimes\chi_\ell^{-m}$ has small traces.
\end{proposition}

\emph{Depends on Source Theorem~\ref{ch3:S3}\,\novel.}

\begin{proof}
Let $\Lambda$ have rank $n\ge1$ and write $\Lambda(g)$ for its matrices. Fix $e$. The invariant tensors span $\BdR\otimes\Lambda$, so there is $Q\in\GL_n(\BdR)$ with $\Lambda(g)g(Q)=Q$ for $g\in G$. Choose $m\ge0$ such that $P=t^mQ$ has entries in $\BdR^+$, and then $w\ge\max(m,1)$ such that $N=t^{w-m}Q^{-1}$ has entries in $\BdR^+$. Then $PN=t^w$. Put $\Lambda_1=\Lambda\otimes\chi_\ell^{-m}$. We have
\[
 \Lambda_1(g)g(P)=\chi_\ell(g)^{-m}\Lambda(g)\,\chi_\ell(g)^mt^mg(Q)=P .
\]
Let $\Lambda_1^*=\Lambda_1^\vee\otimes\chi_\ell^{-w}$, with matrices $\chi_\ell(g)^{-w}\,{}^t\Lambda_1(g^{-1})$. Transposing and inverting the last relation, and using $N=t^wP^{-1}$, we get $\Lambda_1^*(g)g({}^tN)={}^tN$.

Replacing $g$ by $g^{-1}$ gives $\Lambda_1(g)=g^{-1}(P)P^{-1}$ and $\Lambda_1^*(g)=g^{-1}({}^tN)\,{}^tN^{-1}$. So the matrix coefficients of $\Lambda_1$ and of $\Lambda_1^*$ satisfy the condition of positivity for~$e$. Another embedding is of the form $e\circ b$ with $b\in G_\Q$. It changes the local action by conjugation by~$b$, and $P$, $N$ by invertible constant matrices, so the condition holds for every embedding. As the two lattices are exchanged by $\Lambda\mapsto\Lambda^\vee\otimes\chi_\ell^{-w}$, the lattice $\Lambda_1^*$ has weights in~$[0,w]$.

Source Theorem~\ref{ch3:S3} applies to $\Lambda_1^*$. For almost all $p$ we have $\chi_\ell(\varphi_p^{-1})=p$, and therefore
\[
 p^w\,\tr(\varphi_p^{-1}\mid\Lambda_1^*)=p^w\,p^{-w}\,\tr(\varphi_p\mid\Lambda_1)=\tr(\varphi_p\mid\Lambda\otimes\chi_\ell^{-m}).
\]
So the right-hand side is a small integer function of~$p$.
\end{proof}

\subsection{The weight decomposition}

The next result extracts exact weights from the weak information contained in Definition~\ref{ch5:def-small}. Recall from Chapter~\ref{ch:4} that a function $\tau:G_\Q\to\Qlb$ is called arithmetic of weight $w$ for a finite set $B$ of primes containing $\ell$ if it is the trace of a finite-dimensional representation, is continuous and invariant under inertia outside~$B$, has at all powers $\varphi^i$ of geometric Frobenius elements at $p\notin B$ eigenvalues that are algebraic integers of absolute value $p^{iw/2}$ under every embedding, and takes values at these elements in one number field.

\begin{sourcethm}[Weight decomposition]\novel\label{ch5:S2}
Let $\Lambda$ be a lattice with small traces. Assume the conclusion of Source Theorem~\ref{ch6:st-uplus}. Then there are finite sets $B$ of primes and $W$ of nonnegative integers, and for each integer $w\ge0$ a function $\tau_w:G_\Q\to\Qlb$ that is arithmetic of weight $w$ for~$B$ and $H=G_\Q$ (Definition~\ref{ch4:def-arithmetic-trace}), such that
\[
 \tr(g\mid\Lambda)=\sum_{w\in W}\tau_w(g)\qquad\text{for every }g\in G_\Q .
\]
\end{sourcethm}
\leanref{FontaineMazurTheory.DeRham.HasIntegralTraces.exists\_sum}

\medskip
In the source the algebraic closure of $\Q$ may be any algebraically closed Galois extension, and the trace is taken at one chosen geometric Frobenius at each prime; at unramified primes the choice is immaterial. The assumption on Source Theorem~\ref{ch6:st-uplus} is the equidistribution and fibre statement for the Gaussian model. It is what replaces geometry: no variety is attached to~$\Lambda$, and the Weil bounds come from the model.

\begin{sourcesketch}
Write $t(g)=\tr(g\mid\Lambda)$. It is the trace of a continuous representation of $G_\Q$ on a $\Z_\ell$-lattice, unramified outside a finite set of primes, with Frobenius traces forming a small integer function with values in a number field~$D$. For a function $f$ on $G_\Q$ with values in $\Qlb^\times$, a Frobenius element $\varphi$ and an embedding $\iota:\Qlb\to\C$, put $\lambda_f(\varphi,\iota)=\log|\iota(f(\varphi))|$. The proof works with these logarithmic sizes.

\emph{Step 1 (blocks and eigenvalue functions).} Write $t=\sum_b\chi_b$ as a sum of irreducible traces. For each block $\chi_b$ of dimension $r_b+1$, the source chooses \emph{eigenvalue functions} $\alpha_{b,0},\dots,\alpha_{b,r_b}:G_\Q\to\Qlb^\times$ with $\chi_b(g^j)=\sum_i\alpha_{b,i}(g)^j$ for all $g$ and $j\ge1$. They are chosen so that each $\alpha_{b,i}$ has a \emph{slope} equal to the block mean $\frac1{r_b+1}\sum_i\lambda_{\alpha_{b,i}}$. Their existence uses that the image of the block spans the full matrix algebra. The block mean is unchanged by cyclic relabelling inside the block, and the source averages over these relabellings below.

\emph{Step 2 (largest exponent from U$^+$).} The exterior powers of $\Lambda$ are again lattices with small traces. Their traces at $g$ are the elementary symmetric functions $\sum_{|S|=m}\prod_{i\in S}\alpha_i(g)$ of the eigenvalues. For each $m$, Source Theorem~\ref{ch6:st-uplus} gives the source a rational \emph{exponent} $\kappa(m)\ge0$ with two properties. (a) At every good Frobenius $\varphi$ at $p$, every eigenvalue of $\varphi$ on $\wedge^m\Lambda$ is an algebraic integer with all complex absolute values at most $p^{\kappa(m)}$. This gives the upper bound $\sum_{i\in S}\lambda_{\alpha_i}(\varphi,\iota)\le\kappa(|S|)\log p$ for every set $S$ of eigenvalue labels. (b) If $\kappa(m)>0$, the Frobenius elements at which some eigenvalue on $\wedge^m\Lambda$ reaches $p^{\kappa(m)}$ in some embedding are dense in $G_\Q$. The small-integer hypothesis on the traces is used here, together with U$^+$.

\emph{Step 3 (the bound is attained).} Combine (b) with the slopes of Step~1. For every $m$ there is a set $S$ of $m$ labels for which the upper bound of Step~2 holds with \emph{equality} after averaging over the cyclic shifts inside the blocks. Equality then holds at every pair $(\varphi,\iota)$ and every shift. Suppose instead that for every such $S$ the averaged slope of $\prod_{i\in S}\alpha_i$ stayed strictly below $\kappa(m)\log p$ somewhere. A product of eigenvalue functions with negative slope relative to $p^{\kappa(m)}$ is small on a dense open set (the logarithmic size of $p$ is read off the cyclotomic character). Intersecting these finitely many dense open sets with the dense set of~(b) gives a contradiction.

\emph{Step 4 (a counting lemma).} The source proves an elementary lemma. Let $u_i$ ($i\in I$) and $L$ be real functions on a set, and let $\kappa:\N\to\Q$ satisfy $\sum_{i\in S}u_i\le\kappa(|S|)L$ for every $S\subseteq I$. Suppose that for every $m\le|I|$ equality holds for some $S$ with $|S|=m$. Then each $u_i$ equals $e_iL$ for a rational $e_i$. (Compare the equality sets $S_m\not\ni i$ and $S_{m+1}\ni i$ with $S_m\cup\{i\}$ and $S_{m+1}\smallsetminus\{i\}$; then $e_i=\kappa(m+1)-\kappa(m)$.) Applied with $u_i=\lambda_{\alpha_i}$ and $L=\log p$ on all pairs $(\varphi,\iota)$ and all shifts, it shows the following. Outside a finite set of primes, all eigenvalues of a good Frobenius at $p$ in the block $b$ have every complex absolute value equal to $p^{e_b}$, with $e_b\in\Q$ independent of $p$, $\varphi$ and $\iota$.

\emph{Step 5 (grouping by weight).} For each $x\in\Q$ put $\tau^{(x)}=\sum_{b:\,e_b=x}\chi_b$. At good Frobenius elements its traces lie in $D$, and its eigenvalues are algebraic integers all of whose conjugates have absolute value $p^x$. The source shows $2x=w\in\N$. Take a good Frobenius $\varphi$ with $\tau^{(x)}(\varphi)\ne0$. Complex conjugation maps an eigenvalue $\beta$ to $p^{2x}/\beta$, so $\tau^{(x)}(\varphi^{-1})=p^{-2x}\,\overline{\tau^{(x)}(\varphi)}$ lies in~$D$. An arithmetic lemma of the source on the elements of $D$, applied to $\tau^{(x)}(\varphi)$ and $\tau^{(x)}(\varphi^{-1})$ at such a $p$ outside a further finite set, gives $2x\in\Z$. Since an algebraic integer has some conjugate of absolute value at least $1$, also $x\ge0$. Therefore $\tau_w=\tau^{(w/2)}$ is a summand of a lattice trace, pure of weight $w$ with traces in a number field, that is, arithmetic of weight $w$ (Definition~\ref{ch4:def-arithmetic-trace}). Finally $t=\sum_w\tau_w$.
\end{sourcesketch}
\leanref{FontaineMazurTheory.Traces.Purity.IsLattice.exists\_sum, IsLattice.exists\_isPureOver, IsLattice.exists\_exponents, exists\_eq\_of\_attained, IsLattice.exists\_hasExponent, exists\_weight}

\begin{proof}[Proof of Theorem~\ref{ch5:thm-arithmetic-twist}]
Let $\Lambda$ be as in Lemma~\ref{ch5:lem-lattice}, and $m$ as in Proposition~\ref{ch5:prop-small-traces}. Put $k=\Qlb$, $U=\rho\otimes\chi_\ell^{-m}$, $\Lambda_1=\Lambda\otimes\chi_\ell^{-m}$ and $W=(\Lambda_1\otimes k)|_{G_F}$. Multiplying the trace relation of the lemma by $\chi_\ell^{-m}$, we find a linear form $L$ on $\End_k(W)$ with $\tr U(h)=L(W(h))$ for all $h\in G_F$.

\emph{The representation $U$ is a subquotient of~$W$.} If $x\in k[G_F]$ acts as zero on~$W$, then $\tr U(yx)=L(W(yx))=0$ for every $y\in k[G_F]$, so $U(x)=0$ by Burnside's theorem. Thus $U$ is a simple module over the image of $k[G_F]$ in $\End_k(W)$, and therefore a composition factor of~$W$.

\emph{It is arithmetic.} Write $\tr\Lambda_1=\sum_{w\in W_0}\tau_w$ as in Source Theorem~\ref{ch5:S2}, with $\tau_w$ the trace of a representation $T_w$, which we may take semisimple. By the theorem of Brauer and Nesbitt the semisimplification of $\Lambda_1\otimes k$ is isomorphic to $\bigoplus_{w\in W_0}T_w$. In particular each nonzero $T_w$ is continuous and unramified almost everywhere. Its Frobenius polynomials have coefficients in one number field, by Newton's identities, and $T_w$ is arithmetic of weight~$w$. Restricting to $G_F$, we see that $U$ is a composition factor of some $T_w|_{G_F}$, which is arithmetic of weight $w$ by Lemma~\ref{ch5:lem-operations}(a). By Proposition~\ref{ch5:prop-constituents}, $U$ is arithmetic of weight~$w$.
\end{proof}
%%%% ---- end ch5/B3.tex ----

%%%% ---- begin ch5/B4.tex ----
\section{Monodromy and Frobenius over \texorpdfstring{$\Q$}{Q}}\label{ch5:sec-monodromy}

We fix a prime $p$, equal to $\ell$ or not, and an embedding of the algebraic closure of $\Q$ into $\overline{\Q}_p$. It identifies $G_{\Q_p}$ with a decomposition group in $G_\Q$. Let $I$ be the inertia group, $W$ the Weil group and $\Phi\in W$ a geometric Frobenius lift. For a representation $r$ of $G_\Q$ that is geometric, let $D(r)$ be the Weil--Deligne module at $p$ of Section~\ref{ch2:sec-wd}, with Weil action $r_D$ and monodromy~$N$, formed before any Frobenius semisimplification. It exists by Proposition~\ref{ch2:prop-geometric-wd}. We write $A=r_D(\Phi)$, so that
\begin{equation}\label{ch5:eq-AN}
 AN=p^{-1}NA .
\end{equation}
If $p\ne\ell$, the space of $D(r)$ is that of~$r$, and $r_D(g)=r(g)$ on $\ker N$ for every $g\in W$. A semisimple arithmetic representation is geometric, by Theorem~\ref{ch5:thm-de-rham} and Definition~\ref{ch5:def-arithmetic}, so $D$ is defined for it.

\subsection{Operations}

\begin{lemma}\label{ch5:lem-tensor-semisimple}
If $r$ and $r'$ are semisimple representations of $G_\Q$, so is $r\otimes r'$.
\end{lemma}

\begin{proof}
Decompose both representations into irreducible summands. Chevalley's theorem \cite[Theorem~4.12.1]{EGNO15} gives semisimplicity of each pairwise tensor product in characteristic zero.
\end{proof}

\begin{lemma}\label{ch5:lem-wd-operations}
Let $r$ and $r'$ be geometric representations of $G_\Q$, and form all modules with the same choices. Then $D(r\otimes r')=D(r)\otimes D(r')$, with the tensor product of the Weil actions and monodromy $N\otimes1+1\otimes N'$. The module $D(r^\vee)$ is the dual of $D(r)$, on which $g\in W$ acts by the transpose of $r_D(g)^{-1}$ and the monodromy is the transpose of~$-N$.
\end{lemma}

\begin{proof}
Let $p\ne\ell$. An element $u$ of an open subgroup of $I$ acts on $r\otimes r'$ by $\exp(t(u)N)\otimes\exp(t(u)N')=\exp(t(u)(N\otimes1+1\otimes N'))$ and on $r^\vee$ by the transpose of $\exp(-t(u)N)$. Uniqueness in Grothendieck's theorem identifies the monodromy, and \eqref{ch2:eq-grothendieck} the Weil action.

For $p=\ell$ this is the compatibility of Fontaine's functor $D_{\mathrm{st}}$, over a finite extension where both representations are semistable, with tensor products and duals \cite[Theorem~5.3.5(ii)--(iii)]{Fon94b}.
\end{proof}

Twisting by $\chi_\ell^m$ multiplies $r_D(g)$ by $\|g\|^m$ and does not change $N$ (Proposition~\ref{ch2:prop-geometric-wd}). In particular it multiplies $A$ by~$p^{-m}$.

\subsection{The eigenvalue bound}

The global input is an upper bound for the Frobenius eigenvalues on $\ker N$. Away from $\ell$ this is Source Theorem~\ref{ch3:st-eigenvalue-bound}: \emph{if $r$ is an irreducible representation of $G_\Q$, arithmetic of weight~$w$, $p\ne\ell$, and $v\ne0$ is fixed by inertia and satisfies $r(\Phi)v=\alpha v$, then $\alpha$ is an algebraic integer and $|\sigma(\alpha)|^2\le p^w$ for every embedding $\sigma:\Qlb\to\C$.} For representations in the cohomology of varieties such a bound goes back to Deligne. At the prime $\ell$ there is a companion, in terms of periods. Let $B=\Qlb\otimes_{\Ql}\Bst$, with $G_{\Ql}$, the Frobenius $\varphi$ and the derivation $N$ acting through the second factor.

\begin{sourcethm}[Eigenvalue bound at $\ell$]\label{ch5:st-bound-at-ell}
Let $r$ be a representation of $G_\Q$ on a finite-dimensional $\Qlb$-space whose trace is arithmetic of weight~$w$ for some finite set $B$ of primes and $H=G_\Q$ (Definition~\ref{ch4:def-arithmetic-trace}), and which is admissible at~$\ell$ in the following sense. Each matrix coefficient belongs to the $\Qlb$-algebra generated by the continuous $\Ql$-valued de Rham functions on $G_\Q$ in the Kummer formulation of Remark~\ref{ch2:rem-kummer}. Let $z$ be a nonzero family of columns in $B\otimes_{\Qlb}r$, indexed by any set, fixed by an open subgroup of $G_{\Ql}$ and killed by~$N$. Suppose that $g\varphi^jz=\alpha z$ for some $g\in G_{\Ql}$, $j>0$ and $\alpha\in\Qlb$. Then $\ell^k\alpha$ is an algebraic integer for some $k\ge0$, and $|\sigma(\alpha)|^2\le\ell^{jw}$ for every embedding $\sigma:\Qlb\to\C$.
\end{sourcethm}
\leanref{FontaineMazurTheory.Local.Parameters.AtEll.IsAdmissible.isBounded}

\begin{sourcesketch}
Write $\chi$ for the cyclotomic character of $G_{\Ql}$ and $t\in B$ for the period on which $G_{\Ql}$ acts through $\chi$ and Frobenius by multiplication by~$\ell$. The source argues in five steps. The last one uses the tower machinery of Source Theorem~\ref{ch3:src-global-dr}.

\emph{Step 1 (removing $g$).} The operators $W_{j,g}(z)=g\varphi^jz$ compose as $W_{i,g}W_{j,g'}=W_{i+j,gg'}$. So $W_{ji,g^i}z=\alpha^iz$ for all $i\ge0$. Some power $g^i$, with $i>0$, lies in the open subgroup fixing~$z$, because the powers of $g$ accumulate at~$1$. Hence $\varphi^{ji}z=\alpha^iz$. It suffices to bound $\alpha^i$ with $j$ replaced by $f=ji$ and no $g$. Taking $i$-th roots at the end gives the stated bound.

\emph{Step 2 (a period map).} Pick a column $c$ of $z$ with a nonzero entry. Since $Nz=0$, there is $N_0\ge0$ such that $t^{N_0}$ times each entry of $c$ is entire. A suitable coordinate reading $\lambda$ of entire elements into the source's ring $B_{\max}$ keeps one of them nonzero. The map $D(x)=\lambda\bigl(\sum_ax_a\,t^{N_0}c_a\bigr)$ is $\Ql$-linear from $\Qlb^{\,n}$ to $B_{\max}$, not zero, and for $h$ near $1$ in $G_{\Ql}$ it satisfies
\[
 h\,D(x)=\chi(h)^{N_0+w}D\bigl(r'(h)x\bigr),\qquad \varphi^fD(x)=D(\ell^{fN_0}\alpha\,x),
\]
where $r'=r^\vee\otimes\chi_\ell^{-w}$. This representation is again arithmetic of weight~$w$ and has de Rham matrix coefficients.

\emph{Step 3 (spreading to all of $G_{\Ql}$).} Choose an open normal subgroup $H$ of $G_\Q$ whose intersection with $G_{\Ql}$ lies in the neighbourhood of Step~2. Replace $r'$ by $r'\otimes\Qlb[G_\Q/H]$, which is induced from $r'|_H$. This is again arithmetic of weight~$w$, because arithmeticity passes to restriction and induction. Put $D$ on the coordinate of the trivial coset. Then sum the twisted translates $\chi(h)^{-M}\,h\,D\bigl(r'(h)^{-1}\,\cdot\bigr)$ over representatives $h$ of $G_{\Ql}/(G_{\Ql}\cap H)$. This gives a nonzero \emph{Frobenius eigenperiod}: a $\Ql$-linear $D$ with $hD(x)=\chi(h)^MD(r'(h)x)$ for \emph{all} $h\in G_{\Ql}$ and $\varphi^fD=D(\alpha'\,\cdot)$, where $M=N_0+w$ and $\alpha'=\ell^{fN_0}\alpha$.

\emph{Step 4 (reduction to $f=1$ and to simple $r'$).} Choose $\gamma$ with $\gamma^f=\alpha'^{-1}$ among the $f$ roots obtained from one of them by roots of unity. One of the averages $\sum_{i<f}\varphi^iD(\gamma^i\,\cdot)$ is not zero, and it is an eigenperiod with $f=1$ and eigenvalue $\gamma^{-1}$. Then induct on the dimension. If $D$ vanishes on a subrepresentation $U$, pass to the quotient; otherwise restrict to~$U$. Constituents of arithmetic traces are arithmetic, and de Rham coefficients pass to subquotients.

\emph{Step 5 (the simple case).} Let $r'$ be irreducible, and choose $k\ge1$ with $|\ell^k\beta|_\ell\le1$, where $\beta$ is the eigenvalue. Let $R$ be the dual of $r'$ twisted by $\chi_\ell^{-(k+N_0+w)}$. By Burnside's theorem its image spans the matrix algebra. It is arithmetic of weight $w+2(k+N_0)$, and its matrix coefficients are de Rham. The map $t^kD$ is divisible by $t$, is equivariant for $R$, and has Frobenius eigenvalue $\ell^k\beta$, with $|\ell^k\beta|_\ell\le1$. For such data the source proves that $\ell^k\beta$ is an algebraic integer with $|\sigma(\ell^k\beta)|^2\le\ell^{w+2(k+N_0)}$ for every $\sigma$. It takes an integral form of $R$ over an adic base and rescales $x$ to be integral. The resulting \emph{system} (equivariant, Frobenius-eigen, $t$-divisible, and nondegenerate on integral rows) then gives a period in the models of the Galois tower with windows, and in the far boxes of the integral form (Steps~1 and~3 of the sketch of Source Theorem~\ref{ch3:src-global-dr}). A comparison of growth rates in these models shows that the eigenvalue lies in the ring of integers of the base field with the stated bound at every complex place. That comparison is not opened here. Undoing the twists of Steps~1--5 gives $\ell^{k'}\alpha$ integral for some $k'$ and $|\sigma(\alpha)|^2\le\ell^{jw}$.
\end{sourcesketch}

\medskip
Here $g$ acts diagonally and $\varphi$ on $B$ only. In the source the de Rham condition is expressed by the matrix coefficients of~$r$, as in Section~\ref{ch5:sec-derham}. No condition is imposed on the action of inertia on~$z$ beyond triviality on an open subgroup. Away from $\ell$ inertia has to fix the vector. The following proposition removes this restriction.

\begin{proposition}\label{ch5:prop-kernel-bound}
Let $r$ be a semisimple representation of $G_\Q$, arithmetic of weight~$w$. If $x\in D(r)$ is nonzero with $Nx=0$ and $Ax=\beta x$, then $|\sigma(\beta)|^2\le p^w$ for every embedding $\sigma:\Qlb\to\C$.
\end{proposition}

\emph{Depends on Source Theorems~\ref{ch3:st-eigenvalue-bound}, \ref{ch4:S5} and~\ref{ch5:st-bound-at-ell}, of which \novel: \ref{ch4:S5}; and on Theorem~\ref{ch5:thm-de-rham}.}

\begin{proof}
Let $p=\ell$. By construction $D(r)$ is a direct summand of the space of invariants of an open subgroup of $G_{\Ql}$ in $B\otimes r$, its monodromy is induced by that of $B$, and $A$ is the restriction of $\Phi\varphi$. So Source Theorem~\ref{ch5:st-bound-at-ell} applies to~$x$, with $g=\Phi$ and $j=1$.

Let $p\ne\ell$. On $K=\ker N$ the actions $r$ and $r_D$ of $W$ agree, and an open subgroup of $I$ acts trivially. Since $I$ carries the topology induced from~$G_\Q$, there is an open normal subgroup $U$ of $G_\Q$ such that $I\cap U$ acts trivially on~$K$. Let $X=G_\Q/U$ and let $r'=r\otimes\Qlb[X]$, where $G_\Q$ permutes the basis $[y]$, $y\in X$. This is the representation induced from~$r|_U$. By Lemma~\ref{ch5:lem-operations} it is arithmetic of weight $w$ and semisimple, the restriction of $r$ to the normal subgroup $U$ being semisimple by Clifford's theorem. By Proposition~\ref{ch5:prop-constituents} its irreducible summands are arithmetic of weight~$w$.

Let $I_X$ be the image of $I$ in~$X$. It acts on~$K$. Put
\[
 y=\sum_{h\in I_X}hx\otimes[h].
\]
This vector is fixed by~$I$, and it is not zero because the $[h]$ are linearly independent and $x\ne0$. Choose $m\ge1$ with $\Phi^m\in U$. For $h\in I$ the element $h^{-1}\Phi^mh\Phi^{-m}$ lies in $I\cap U$, so $\Phi^mh\Phi^{-m}$ and $h$ act in the same way on~$K$. Hence $\Phi^mhx=h\Phi^mx=\beta^mhx$, and $\Phi^my=\beta^my$. The span of the vectors $\Phi^ky$ is stable under~$\Phi$ and consists of vectors fixed by~$I$, since $\Phi$ normalises~$I$. It contains an eigenvector $v$ of~$\Phi$, with eigenvalue $\gamma$ say, and $\gamma^m=\beta^m$. Some component of $v$ in an irreducible summand of $r'$ is not zero, and it is fixed by $I$ and an eigenvector for~$\gamma$. By Source Theorem~\ref{ch3:st-eigenvalue-bound}, $|\sigma(\gamma)|^2\le p^w$. As $|\sigma(\beta)|=|\sigma(\gamma)|$, the claim follows.
\end{proof}

The bound on $\ker N$ gives bounds on all of $D(r)$. The first step is a device of Deligne: a vector on which $N$ acts with a long orbit yields a vector killed by monodromy in the tensor square.

\begin{proposition}\label{ch5:prop-bounds}
Let $r$ be as in Proposition~\ref{ch5:prop-kernel-bound}, and let $i\ge1$ and $\sigma:\Qlb\to\C$.
\begin{enumerate}[label=(\alph*)]
\item If $x\in D(r)$ is nonzero with $Ax=\beta x$ and $N^ix=0$, then $|\sigma(\beta)|^2\le p^{w+i-1}$.
\item If $\beta$ is an eigenvalue of $A$ on $D(r)/N^iD(r)$, then $|\sigma(\beta)|^2\ge p^{w-i+1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $h$ be the largest integer with $N^hx\ne0$, so $0\le h\le i-1$. By \eqref{ch5:eq-AN}, $AN^ax=p^{-a}\beta N^ax$. In $D(r\otimes r)=D(r)\otimes D(r)$ consider
\[
 X=\sum_{a=0}^h(-1)^aN^ax\otimes N^{h-a}x .
\]
Applying $N^h\otimes1$ leaves only the term with $a=0$, and gives $N^hx\otimes N^hx\ne0$. So $X\ne0$. In $(N\otimes1+1\otimes N)X$ the terms $N^bx\otimes N^{h+1-b}x$ with $1\le b\le h$ occur twice with opposite signs, and those with $b=0$ and $b=h+1$ vanish. So $X$ is killed by monodromy. Finally $(A\otimes A)X=p^{-h}\beta^2X$. By Lemmas~\ref{ch5:lem-operations} and~\ref{ch5:lem-tensor-semisimple} the representation $r\otimes r$ is semisimple and arithmetic of weight~$2w$. Proposition~\ref{ch5:prop-kernel-bound} gives $p^{-2h}|\sigma(\beta)|^4\le p^{2w}$, that is, $|\sigma(\beta)|^2\le p^{w+h}$.

(b) There is a linear form $\lambda\ne0$ on $D(r)$ with $\lambda\circ A=\beta\lambda$ and $\lambda\circ N^i=0$. Let $r'=r^\vee\otimes\chi_\ell^{-w}$, which is semisimple and arithmetic of weight $w$ by Lemma~\ref{ch5:lem-operations}(c). By Lemma~\ref{ch5:lem-wd-operations}, $D(r')$ is the dual of~$D(r)$. Its monodromy is the transpose of $-N$, and $\Phi$ acts on it by $p^w$ times the transpose of~$A^{-1}$. So $\lambda$ is an eigenvector in $D(r')$ with eigenvalue $p^w\beta^{-1}$, killed by the $i$-th power of the monodromy. By (a), $p^{2w}|\sigma(\beta)|^{-2}\le p^{w+i-1}$.
\end{proof}

\subsection{The weight--monodromy theorem}

\begin{theorem}\label{ch5:thm-weight-monodromy}
Let $r$ be a semisimple representation of $G_\Q$, arithmetic of weight~$w$, let $p$ be a prime and $\iota:\Qlb\to\C$ an isomorphism. For $i\in\Z$ let $V_i\subset D(r)$ be the sum of the generalised eigenspaces of $A$ for the eigenvalues $\beta$ with $|\iota(\beta)|=p^{(w+i)/2}$. Then $D(r)=\bigoplus_iV_i$, the monodromy operator maps $V_i$ into $V_{i-2}$, and $N^i:V_i\to V_{-i}$ is bijective for every $i\ge0$.
\end{theorem}

\emph{Depends on Source Theorems~\ref{ch3:st-eigenvalue-bound}, \ref{ch4:S5} and~\ref{ch5:st-bound-at-ell}, of which \novel: \ref{ch4:S5}; and on Theorem~\ref{ch5:thm-de-rham}.}

\begin{proof}
Say that an eigenvalue $\beta$ has weight $x\in\R$ if $|\iota(\beta)|^2=p^x$, and decompose $D=D(r)$ according to weights. By \eqref{ch5:eq-AN}, $N$ lowers weights by~$2$. Every $A$-stable subspace is graded, in particular the kernels and images of the powers of~$N$. Since $N$ is homogeneous, the Jordan decomposition of $N$ can be carried out with homogeneous vectors: if $P_h$ is a graded complement of $\ker N^h+(ND\cap\ker N^{h+1})$ in $\ker N^{h+1}$, then
\begin{equation}\label{ch5:eq-primitive}
 D=\bigoplus_{h\ge0}\ \bigoplus_{j=0}^hN^jP_h,\qquad N^j\text{ injective on }P_h\text{ for }0\le j\le h .
\end{equation}

Suppose that $P_h$ has a nonzero component of weight~$x$. Then $x$ is the weight of an eigenvector of $A$ in $\ker N^{h+1}$, and Proposition~\ref{ch5:prop-bounds}(a) with $i=h+1$ gives $x\le w+h$. On the other hand, by \eqref{ch5:eq-primitive} the space $N^hP_h$ meets $N^{h+1}D$ trivially, so $x-2h$ is the weight of an eigenvalue of $A$ on $D/N^{h+1}D$. By Proposition~\ref{ch5:prop-bounds}(b), $x-2h\ge w-h$. Therefore $x=w+h$.

So $P_h$ lies in $V_h$ and $N^jP_h$ in $V_{h-2j}$. This proves the first two assertions. Let $i\ge0$. The summands of \eqref{ch5:eq-primitive} in $V_i$ are the $N^jP_h$ with $h-2j=i$, and $N^i$ maps such a summand isomorphically onto $N^{h-j}P_h$, since $j+i=h-j\le h$. These are exactly the summands in $V_{-i}$.
\end{proof}

\subsection{A local criterion for semisimplicity}

The theorem leaves open whether $A$ is diagonalisable. The next lemma reduces this to one eigenvalue of a larger module.

\begin{lemma}\label{ch5:lem-criterion}
In the situation of Theorem~\ref{ch5:thm-weight-monodromy}, let $C$ be the space of endomorphisms of $D(r)$ that commute with $N$ and with $H=r_D(I)$, and let $T(X)=AXA^{-1}$ for $X\in C$. If $\ker(T-1)^2=\ker(T-1)$, then $A$ is diagonalisable.
\end{lemma}

\begin{proof}
Write $A=S\exp(L)$ with $S$ diagonalisable, $L$ nilpotent and $SL=LS$. Conjugation by $S$ is diagonalisable, conjugation by $\exp(L)$ is unipotent, and they commute. So every eigenvector of conjugation by $A$ is fixed by conjugation by~$\exp(L)$. This applies to~$N$. It also applies to the elements of the span of~$H$, on which conjugation by $A$ has finite order because $H$ is finite and normalised by~$A$. Hence $L$ commutes with $N$ and~$H$, while $S$ normalises $H$ and $SNS^{-1}=p^{-1}N$. In particular $L\in C$. Both $S$ and $L$ preserve each~$V_i$.

For $i\ge0$ let $P_i=\ker(N^{i+1}|V_i)$. By the theorem $V_i=P_i\oplus NV_{i+2}$, and therefore $D(r)=\bigoplus_{i\ge0}\bigoplus_{j=0}^iN^jP_i$ with $N^j$ injective on~$P_i$. The spaces $P_i$ are stable under $S$ and~$L$. In every eigenspace of $S$ on $P_i$ choose Jordan chains $e_0,\dots,e_b$ for~$L$, with $Le_k=e_{k-1}$ and $Le_0=0$. Let $X$ multiply $N^je_k$ by~$k$. Then $X$ commutes with $N$ and with~$S$, and $LX-XL=L$. Let $Y$ be the average of the conjugates of $X$ under~$H$. It commutes with $N$ and $H$, and with $S$ because $S$ normalises~$H$. Moreover $LY-YL=L$, since $L$ commutes with~$H$. So $Y\in C$ and $T(Y)=\exp(L)Y\exp(-L)=Y+L$, while $T(L)=L$. Thus $(T-1)^2Y=0$, and the hypothesis gives $L=(T-1)Y=0$.
\end{proof}

\subsection{The central eigenvalue}

On the endomorphisms of $r$ the eigenvalue $1$ of $T$ sits exactly at the centre of the weights. Jordan blocks there are excluded by a global theorem of the source. It is formulated relative to a \emph{system} of parameters, a notion introduced with Source Theorem~\ref{ch8:st-complete-params}. A parameter consists of Weil--Deligne blocks at every prime and real Weil blocks at infinity, and a system is a set $\mathcal S$ of parameters whose members satisfy the expected bounds and functional equations, also for tensor products of pairs, with the expected behaviour on Artin representations and elliptic curves. It is \emph{complete} for an embedding $\sigma:\Qlb\to\C$ if every irreducible arithmetic representation $r$ of $G_\Q$ is matched by a member, in the sense that the traces at almost every prime $p$ agree after applying $\sigma$ and dividing by the power of $p^{w/2}$ prescribed by the weight. Complete systems exist because of the following theorem.

\begin{sourcethm}[The system of cuspidal parameters]\novel\label{ch5:S3}
Assume the correspondence and modularity packages (B3)--(B6) of Section~\ref{ch3:sec-background}. For the source's choice of one prime of the ring of algebraic integers above each rational prime, the parameters formed from the local Langlands parameters of the tempered unitary cuspidal representations of the groups $\GL_n(\A_\Q)$, $n\ge1$, are a system~$\mathcal S$. For each cusp form over $\Q$ with unit-modulus Satake parameters almost everywhere there is $P\in\mathcal S$ such that at almost every prime Satake data exist and, for every such multiset $a$ and every element $\varphi$ of degree $j\ge0$, the trace of $P$ at $\varphi$ is $\sum_{\alpha\in a}\alpha^j$.
\end{sourcethm}
\leanref{FontaineMazurTheory.Automorphy.Parameters.isLocalLanglands}

\medskip
By Source Theorem~\ref{ch8:S2}\,\novel\ the normalised Frobenius eigenvalues of an irreducible arithmetic representation of $G_\Q$ are, at almost every prime, the Satake parameters of a cusp form over~$\Q$. They have modulus one. So the system $\mathcal S$ is complete for every isomorphism $\sigma:\Qlb\to\C$.

\begin{sourcesketch}
Here $\mathcal S$ is the set of parameters $P$ written from the local Langlands parameters of some unitary cuspidal $\pi$ on $\GL_n(\A_\Q)$, $n\ge1$, that is tempered at every place. At $p$ the blocks of $P$ are the irreducible pieces of the Weil--Deligne parameter of $\pi_p$ given by (B3). At $\infty$ they are the real types of $\pi_\infty$. The source verifies the clauses of Definition~\ref{ch8:def-system} one at a time. (B3) and (B4) are used throughout, and (B5) and (B6) only for the last clause.

\emph{Bounded.} The rank of $P$ at each place is $n$, because the local parameters have dimension $n$ at every place. $P$ is unramified wherever $\pi_p$ is spherical, which holds at almost all $p$. Mirror stability is the unitarity of~$\pi$. Temperedness puts every shift on the imaginary axis, so $|\operatorname{Re}t|=0<\frac12$.

\emph{Pairs.} For $P,Q\in\mathcal S$ attached to $\pi,\pi'$, the source produces from the transfers of (B4) a sum of members of $\mathcal S$. Its completed function and its traces are those of $P\otimes Q$; tensor products of tempered parameters stay tempered. Each member has a functional equation. Its root number and conductor are the products of the local $\varepsilon$-factors of~(B3), and the gamma factors at $\infty$ are read off the real types. Sums of parameters with functional equations have one, so $P\otimes Q$ has a functional equation.

\emph{Standard.} Fix $S$ and $U$. For each $p\in S$, a local conductor bound gives $C_p$, depending only on $U$. The $p$-part of the conductor of a rank-$n$ parameter whose blocks at $p$ are trivial on the degree-zero elements of $U$ is at most $C_p^{\,n}$. At $p\notin S$ the parameter is unramified and $\varepsilon_p=1$. Hence the conductor is at most $C^{\operatorname{rank}P}$ with $C=\prod_{p\in S}C_p$, and the functional equation is the Godement--Jacquet one with these $\varepsilon$-factors.

\emph{Artin.} Let $P\in\mathcal S$ have the traces of an Artin representation $A$ of weight $0$ at almost all $p$. The source attaches to $A$ a bounded parameter $R$ with a functional equation and the traces of $A$ at every prime. The source shows that $P$ and $R$ have the same traces at every $p$, by testing against the fixed-point counts of open subgroups. The test representations $B$ are the even Artin representations, each of which the source matches by some $Q\in\mathcal S$. The parameters $P\otimes Q$ and the one attached to $A\otimes B$ have equal Euler factors at almost all $p$, and both are bounded with functional equations. This forces equal local means of the traces at every~$p$. Integrating the traces against the fixed-point counts then identifies the traces of $P$ and $R$ at~$p$.

\emph{Curves.} For a Weierstrass equation $W$ with $\Delta\neq0$, (B5) gives a cusp form $f$ of weight two attached to the elliptic curve~$W$. Its representation $\pi$ is tempered by (B4), and its real type is $\mathrm{ind}(1)$ with shift~$0$. At $p\nmid\Delta$, $\pi_p$ is spherical with Satake parameters the normalised roots of $X^2-a_pX+p$, where $a_p=p+1-\#W(\mathbb F_p)$. For the Tate curve $y^2+xy=x^3+q$, (B6) makes $\pi_q$ the Steinberg representation. It is detected by the pole of the local factor at $s=-\frac12$ in the normalised variable, which gives the traces $(1+q^j)/q^{j/2}$.

Finally, every cusp form over $\Q$ that is tempered at almost all places is written by some $P\in\mathcal S$ at almost all primes.
\end{sourcesketch}
\leanref{FontaineMazurTheory.Automorphy.Parameters.\{isBounded\_of\_mem, pairs, standard, artin, curves, exists\_isOf\}}

\begin{sourcethm}[Semisimplicity at the central eigenvalue]\novel\label{ch5:S1}
Assume the standard facts on elliptic curves over $\Q$: the structure of torsion, good reduction with the Hasse trace, and Tate's uniformisation. Fix a prime of the ring of algebraic integers above each rational prime. Let $p$ be a prime, $\sigma:\Qlb\to\C$ an embedding, and $\mathcal S$ a system that is complete for~$\sigma$. Let $b\ge0$ be an integer and $R$ a representation of $G_\Q$ whose image spans the full matrix algebra, with trace arithmetic of weight~$2b$, and admissible in the sense of Source Theorem~\ref{ch5:st-bound-at-ell} if $p=\ell$. Use any associated Grothendieck model away from $\ell$ or any associated period basis at $\ell$, and any degree-one Frobenius $\Phi$. If $y\in D(R)$ is fixed by inertia, $Ny=0$ and $(R_D(\Phi)-p^b)^2y=0$, then $(R_D(\Phi)-p^b)y=0$.
\end{sourcethm}
\begingroup\raggedright\leanref{ReciprocityAllWeights.\allowbreak FrobeniusSemisimplicity$_2$.\allowbreak BelongsTo.\allowbreak mulVec\_eq\_zero}\endgroup

\medskip
The source does not assume $R$ continuous, but continuity of the trace is part of its definition of arithmeticity. Its proof is a comparison of two counts. A nontrivial Jordan block at the central eigenvalue would produce, in the fibres of a global tower attached to~$R$, strictly more fixed vectors than the number of inertia invariants killed by~$N$. The functional equations of the system bound the average number of fixed vectors by the order of a root of the Euler factor at~$p$, which is that smaller number.

\begin{sourcesketch}
We describe how the source proves Source Theorem~\ref{ch5:S1}. Write $\alpha=p^b$, $F=R_D(\Phi)$, and call a vector of $D(R)$ \emph{invariant} if it is fixed by inertia and killed by~$N$. The argument is by contradiction. Suppose that $(F-\alpha)y\neq0$. It produces an integer $d$ and shows, by two independent counts, that the order of $1$ as a root of the local factor at $p$ of the matching parameter is at most $d$ and at least $d+1$.

\emph{Step 1 (a Jordan block).} Let $V$ be the space of invariant vectors killed by a sufficiently high power of $F-\alpha$. Since $\Phi$ normalises inertia and $FN=p^{-1}NF$, the space $V$ is stable under~$F$. The restriction $F_V$ has the single eigenvalue $\alpha$, and $F_V-\alpha$ is nilpotent and not zero, because $y\in V$. Let $d=\dim V$.

\emph{Step 2 (the local factor has order at most $d$).} By completeness there is $P\in\mathcal S$ whose traces match those of $R$, normalised by $p^{-jb}$ and transported by $\sigma$, at almost every prime. The source upgrades this to the prime $p$ itself. For every $j>0$ and every element of degree $j$ of the Weil group, the trace of $P$ equals the normalised trace of $R_D$ on all of $D(R)$. Away from $\ell$ this uses Grothendieck's monodromy theorem. At $\ell$ it uses the period basis. In both cases the source compares traces on the kernels of the powers of $N$ and lets the power grow. This is the trace comparison that also underlies Source Theorem~\ref{ch3:src-lgc}. Now average over the coset of elements of degree $j$ with its Haar probability measure. Averaging over inertia leaves the inertia invariants, so the mean of the normalised trace of $R_D$ is $\sum_{\lambda\in M}\lambda^j$, where $M$ is the multiset of normalised Frobenius eigenvalues on the inertia invariants. The mean of the trace of $P$ is computed blockwise from the local factor: $(1-p^j)$ times it is the $j$-th power sum of the roots $a$ of the local factor minus the $j$-th power sum of their mirrors $p/\bar a$. The bound of the system keeps every root at modulus at most $p^{1/2}$, so no mirror has modulus one. Multiply both means by $1-p^j$, compare them as exponential sums in $j$, and read off the coefficient of $1^j$. This gives
\[
 M(1)-M(1/p)=\mathrm{ord}_1(P,p),
\]
the multiplicity of $1$ among the roots of the local factor of $P$ at~$p$. On the other hand, $FN=p^{-1}NF$, so $N$ maps the generalised eigenspace on the inertia invariants for the normalised eigenvalue $\lambda$ into the one for $\lambda/p$, and the kernel consists of invariant vectors. Hence $M(1)\le M(1/p)+\mu$, where $\mu$ is the dimension of the generalised $\alpha$-eigenspace of $F$ on the invariant vectors. This space lies in $V$. Hence $\mathrm{ord}_1(P,p)\le\mu\le d$.

\emph{Step 3 (the tower).} The source attaches to the arithmetic trace of $R$ a tower of places, with the windows of Steps~1 and~3 of the sketch of Source Theorem~\ref{ch3:src-global-dr}. It consists of a measure space of places in which the places above $p$ have total measure $\log p$, a compact group $K$ with a continuous unitary representation $U$ of dimension $r$, and for each place $v$ a measure $\kappa_v$ on a local set of sheets. Each sheet carries a degree $j$ and an element of~$K$. The tower realises the trace of $R$: integrating $\mathrm{tr}\,U$ over the sheets of degree $j$, and then over the places above $p$, gives $\log p\sum_a a^j$, the sum over the roots $a$ of the local factor of $P$ at~$p$. The system also bounds these normalised roots by $|a|\le1$, and it supplies the logarithmic conductor bound that the tower needs. For a place $v$ let $E_v$ be the space of vectors fixed by $U$ of every sheet of degree one at~$v$.

\emph{Step 4 (averaging gives an upper bound).} Fix a place $v$ above~$p$. The Ces\`aro means
\[
 \frac1n\sum_{j=1}^{n}\int_{\deg=j}\mathrm{tr}\,U\,d\kappa_v
\]
tend to $\dim E_v$. This is a mean ergodic theorem for the unitary operators attached to $v$, which compose like powers of one operator of degree one. Integrate over the places above $p$ and apply dominated convergence. Since $|a|\le1$, the Ces\`aro means of $a^j$ tend to $1$ if $a=1$ and to $0$ otherwise. Therefore
\[
 \int_{v\mid p}\dim E_v=\log p\cdot\mathrm{ord}_1(P,p).
\]
As the places above $p$ have measure $\log p$, a lower bound $\dim E_v\ge m$ at almost every $v$ above $p$ forces $m\le\mathrm{ord}_1(P,p)$.

\emph{Step 5 (the strict inequality).} This is the step that carries the source's new idea: at almost every place $v$ above $p$, $\dim E_v>d$. Away from $\ell$, take an integral form of $R$ over an adic base. Reading the block $V$ in every column gives a Jordan block datum of size $dr$ at the eigenvalue $\alpha$ on the finite quotient modules, with nonzero nilpotent part. The Frobenius at a centre of $v$ acts on these modules and defines a period in the models of the tower. At $\ell$, the block $V$ first gives a crystalline period matrix with Frobenius $F_V$. It is rescaled to have integral entries and then treated in the same way. The common core argues by contradiction inside one model of the tower. Suppose that $\dim E_v\le d$ on a set of places of positive measure. The operators $p^bU(g)-\alpha$, for the sheets $g$ of degree one at $v$, are normal because $U$ is unitary. Their common kernel is $E_v$, of dimension at most $d$, and the source extracts from finitely many of them a projection of rank at most $d$ that controls how the period moves.
\begin{itemize}
\item \emph{Lower bound.} The period map into the model is injective. So its range has dimension at least the logarithmic size of the quotient modules, which grows like $dr$ per unit of precision. A ladder of nested boxes, starting from the box of half size and with rungs that differ by a fixed small shape, is climbed by multiplying by powers of $\alpha$. At each rung the loss of dimension is at most $dr$ times the width of the rung, because the projection controlling the moves has rank at most $d$. So most of the range survives in the last box.
\item \emph{Upper bound.} Let $\theta=(F-\alpha)^{n+1}$ be the top nonzero power of the nilpotent part, read on the quotient modules. It stays nonzero after multiplication by $\varpi^e$ for every $e$ up to the precision minus a constant. Hence multiplying its image by $\varpi^{\lceil\gamma k\rceil}$ lowers its logarithmic size by at least $\gamma k\log2$. The operator $\theta$ keeps the box of half size, and $\theta$ followed by a power of $\alpha$ moves it into the next box. Feeding this into the rank inequality of the model bounds the dimension of the range in the box of half size by half the size of the modules minus a definite amount proportional to $\gamma\log 2$.
\end{itemize}
The source chooses $\gamma$, the widths of the rungs and their number so that the two bounds are incompatible. This is the same model-theoretic comparison of sizes as in the sketch of Source Theorem~\ref{ch3:src-global-dr}, here with a Jordan block in place of a non-de Rham pole.

\emph{Step 6 (conclusion).} Steps~4 and~5 give $d+1\le\mathrm{ord}_1(P,p)$, and Step~2 gives $\mathrm{ord}_1(P,p)\le d$. This contradiction shows $(F-\alpha)y=0$.

\end{sourcesketch}

\begin{theorem}\label{ch5:thm-frobenius-ss-Q}
Let $\ell$ be a prime and $\rho$ an irreducible geometric representation of $G_\Q$ over~$\Qlb$. At every prime~$p$, including $p=\ell$, the Weil--Deligne module $D(\rho)$ exists, and every Frobenius lift acts on it diagonalisably.
\end{theorem}

\emph{Depends on Source Theorems~\ref{ch5:S1}, \ref{ch5:S3}, \ref{ch8:S2}, \ref{ch4:S5}, \ref{ch3:st-eigenvalue-bound} and~\ref{ch5:st-bound-at-ell}, of which \novel: the first four; and on Theorems~\ref{ch5:thm-de-rham} and~\ref{ch5:thm-arithmetic-twist}.}

\medskip
This is Input~\ref{ch10:input-semisimple} of Chapter~\ref{ch:10}.

\begin{proof}
Existence is part of Proposition~\ref{ch2:prop-geometric-wd}. By Theorem~\ref{ch5:thm-arithmetic-twist} there is an integer $m$ such that $r=\rho\otimes\chi_\ell^{-m}$ is arithmetic, of weight $w$ say. Twisting multiplies the action of a Frobenius lift by a scalar, and an arithmetic Frobenius lift is the inverse of a geometric one. So it suffices to show that $A=r_D(\Phi)$ is diagonalisable for every geometric Frobenius lift~$\Phi$.

Let $R=\End(r)\otimes\chi_\ell^{-w}=r\otimes(r^\vee\otimes\chi_\ell^{-w})$. By Lemmas~\ref{ch5:lem-operations} and~\ref{ch5:lem-tensor-semisimple} it is semisimple and arithmetic of weight~$2w$. Write $R=\bigoplus_kR_k$ with $R_k$ irreducible. By Proposition~\ref{ch5:prop-constituents} each $R_k$ is arithmetic of weight~$2w$, hence de Rham at~$\ell$. Source Theorem~\ref{ch5:S1} applies to each $R_k$ with $b=w$ and the system of Source Theorem~\ref{ch5:S3}. Since $D(R)=\bigoplus_kD(R_k)$, with inertia, Frobenius and monodromy acting blockwise, we obtain: if $y\in D(R)$ is fixed by inertia, killed by monodromy and killed by $(R_D(\Phi)-p^w)^2$, then it is killed by $R_D(\Phi)-p^w$.

By Proposition~\ref{ch2:prop-wd-end}, $D(R)$ is $\End D(r)$. An element $g\in I$ acts on it by conjugation by~$r_D(g)$, the monodromy is $X\mapsto NX-XN$, and $\Phi$ acts by $X\mapsto p^wAXA^{-1}$. The elements fixed by inertia and killed by monodromy form the space $C$ of Lemma~\ref{ch5:lem-criterion}. So $\ker(T-1)^2=\ker(T-1)$ on~$C$, and $A$ is diagonalisable by that lemma.
\end{proof}
%%%% ---- end ch5/B4.tex ----

%%%% ---- begin ch5/B5.tex ----
\section{Arithmetic representations are automorphic}\label{ch5:sec-descent}

We now prove that irreducible arithmetic representations come from cusp forms, over every number field. Throughout, $\ell$ and $\iota:\Qlb\to\C$ are fixed. For an arithmetic representation $r$ of $G_F$ let $Z_v(r)$ be the multiset of Definition~\ref{ch5:def-arithmetic} and put
\[
 x_r(v)=\sum_{z\in Z_v(r)}z ,
\]
extended by zero to the exceptional places. We call a cuspidal representation of $\GL_n(\A_F)$ \emph{tempered almost everywhere} if it is unitary and its normalised Satake parameters have modulus one at almost every place. We say that a finite list of such representations \emph{matches} $r$ if the union of their Satake multisets is $Z_v(r)$ for almost every~$v$. By strong multiplicity one \cite[Theorem~4.4]{JS81} a matching list is unique up to order and isomorphism.

\subsection{Orthogonality}

For a prime $p$ let $\mathcal D_p$ be the set of places of $F$ above $p$ of residue degree one. For bounded complex functions $x,y$ on the finite places of $F$ put
\[
 \langle x,y\rangle_F=\lim_{s\to1^+}\frac{\sum_pp^{-s}\sum_{v\in\mathcal D_p}\mathrm{Re}\bigl(x(v)\overline{y(v)}\bigr)}{\log\frac1{s-1}}
\]
whenever the limit exists. Finitely many places do not matter, since $\sum_pp^{-s}\to\infty$ as $s\to1^+$. The expression is symmetric and $\R$-bilinear, and it is monotone in the inner sum.

\begin{proposition}\label{ch5:prop-orthogonality}
Let $\pi$ and $\pi'$ be cuspidal representations over $F$, of ranks $n,m\ge1$, tempered almost everywhere, and let $y_\pi(v)$ be the sum of the Satake parameters of $\pi$ at~$v$. Then $\langle y_\pi,y_{\pi'}\rangle_F$ is $1$ if $\pi\cong\pi'$, and $0$ otherwise.
\end{proposition}

\begin{proof}
We use the Rankin--Selberg theory of Jacquet, Piatetski-Shapiro and Shalika \cite{JPSS83}, in the form of Cogdell's lectures \cite{Cog04}, with the pole criterion of \cite[Appendice]{MW89}: the function $L(s,\pi\times\pi'^\vee)$ is meromorphic, with a simple pole at $s=1$ if $\pi\cong\pi'$, and holomorphic there otherwise; its local factors have neither zeros nor poles in $\mathrm{Re}(s)\ge1$. By \cite[Theorem~5.2]{Sha81} the product outside the archimedean and ramified places does not vanish on $\mathrm{Re}(s)=1$. Restoring the ramified finite factors preserves non-vanishing by the local assertion.

Let $S$ contain the archimedean places and the finite places at which $\pi$ or $\pi'$ is ramified or has a Satake parameter not of modulus one. For $v\notin S$ let $A_v$ and $B_v$ be the Satake multisets. Those of $\pi'^\vee$ are the conjugates of the members of~$B_v$. So for real $s>1$ the partial product satisfies
\[
 \log|L^S(s,\pi\times\pi'^\vee)|=\mathrm{Re}\sum_{v\notin S}\sum_{k\ge1}\frac{\bigl(\sum_{a\in A_v}a^k\bigr)\overline{\bigl(\sum_{b\in B_v}b^k\bigr)}}{k\,q_v^{ks}} .
\]
The terms with $k\ge2$, and those with $k=1$ and $q_v\ge p^2$, contribute a bounded amount, uniformly for $1<s\le2$, because at most $[F:\Q]$ places lie above each prime. What remains is $\sum_pp^{-s}\sum_{v\in\mathcal D_p}\mathrm{Re}(y_\pi(v)\overline{y_{\pi'}(v)})$, up to a bounded amount from~$S$. Removing the factors at $S$ does not change the order of the function at $s=1$. So the left-hand side is $\log\frac1{s-1}+O(1)$ if $\pi\cong\pi'$, and $O(1)$ otherwise. Dividing by $\log\frac1{s-1}$ gives the result.
\end{proof}

\subsection{The rational field}

\begin{proposition}\label{ch5:prop-rational}
Let $t$ be an arithmetic representation of $G_\Q$ of weight~$w$, not necessarily semisimple. There is a list $L(t)$ of cuspidal representations over $\Q$, tempered almost everywhere, that matches~$t$. The list is not empty. If $t$ is irreducible, $L(t)$ has one member, of rank $\dim t$. Every entry of the infinitesimal character of a member of $L(t)$ has the form $w/2-a$ with an integer $a$, $0\le a\le w$.
\end{proposition}

\emph{Depends on Source Theorems~\ref{ch8:S2}, \ref{ch8:st-complete-params}, \ref{ch5:S3} and~\ref{ch4:S5}, of which \novel: all.}

\begin{proof}
Let $t_1,\dots,t_k$ be the composition factors of $t$, with multiplicity. They are continuous, and by Proposition~\ref{ch5:prop-constituents} arithmetic of weight~$w$. Since $Z_p(t)$ is the union of the $Z_p(t_i)$, we may assume that $t$ is irreducible, of rank $n$ say.

By Source Theorem~\ref{ch8:S2} there is a cusp form on $\GL_n(\A_\Q)$ with Satake multiset $Z_p(t)$ at almost every~$p$. Let $\mathcal S$ be the system of Source Theorem~\ref{ch5:S3}. By that theorem $\mathcal S$ has a member $P$ that matches the form, and hence~$t$, at almost every prime, and $P$ is formed from the local parameters of a tempered unitary cuspidal representation $\pi$ over~$\Q$. So $\pi$ has Satake multiset $Z_p(t)$ at almost every~$p$, and its rank is~$n$.

The system $\mathcal S$ is complete for $\iota$, as we saw after Source Theorem~\ref{ch5:S3}. With the classical elliptic-curve inputs assumed in Source Theorem~\ref{ch8:st-complete-params}, part~(ii) of that theorem now applies to $t$ and $P$ and describes the parameter of $\pi$ at infinity. It is a sum of characters of the real Weil group, which have infinitesimal character $u$ if $u$ is the exponent of the norm, and of two-dimensional induced representations with an integral angle $k$ and infinitesimal character $\{u+k/2,u-k/2\}$. The statement is that every $u$ is zero, and that every angle ($0$ for a character, $\pm k$ for an induced representation) is of the form $a-b$ with integers $a,b\ge0$ and $a+b=w$. So every entry of the infinitesimal character is $(a-b)/2=w/2-b$ with $0\le b\le w$.
\end{proof}

\subsection{Induction and integrality of pairings}

Let $F$ be a number field. For an arithmetic representation $t$ of $G_F$ let $I(t)$ be the representation of $G_\Q$ induced from~$t$. It is arithmetic of the same weight, and $Z_p(I(t))$ consists of all $f(v/p)$-th roots of the members of $Z_v(t)$, for $v\mid p$ (Lemma~\ref{ch5:lem-operations}(b)). The sum of all $f$-th roots of a number is zero if $f>1$. Hence, for almost every~$p$,
\begin{equation}\label{ch5:eq-induced-trace}
 x_{I(t)}(p)=\sum_{v\in\mathcal D_p}x_t(v).
\end{equation}

\begin{lemma}\label{ch5:lem-pairings}
Let $t$ and $t'$ be arithmetic representations of $G_F$ of the same weight~$w$. Then $\langle x_t,x_{t'}\rangle_F$ exists and is a nonnegative integer, and $\langle x_t,x_t\rangle_F\ge1$.
\end{lemma}

\emph{Depends on the Source Theorems listed under Proposition~\ref{ch5:prop-rational}.}

\begin{proof}
Let $T=t\otimes(t'^\vee\otimes\chi_\ell^{-w})$. By Lemma~\ref{ch5:lem-operations}(c) it is arithmetic of weight~$2w$, and $x_T=x_t\overline{x_{t'}}$ at almost every place. By \eqref{ch5:eq-induced-trace}, $\langle x_t,x_{t'}\rangle_F=\langle x_{I(T)},1\rangle_\Q$. The function $x_{I(T)}$ is the sum of the traces of the members of the list $L(I(T))$ of Proposition~\ref{ch5:prop-rational}, and the constant $1$ is the trace of the trivial representation of $\GL_1(\A_\Q)$. By Proposition~\ref{ch5:prop-orthogonality} the pairing is the number of members of $L(I(T))$ that are trivial.

For the second assertion, \eqref{ch5:eq-induced-trace} and the inequality of Cauchy and Schwarz give $|x_{I(t)}(p)|^2\le[F:\Q]\sum_{v\in\mathcal D_p}|x_t(v)|^2$. By Proposition~\ref{ch5:prop-orthogonality}, $\langle x_{I(t)},x_{I(t)}\rangle_\Q$ is the sum of the squares of the multiplicities in the nonempty list $L(I(t))$, so it is at least one. Therefore $\langle x_t,x_t\rangle_F\ge1/[F:\Q]>0$, and being an integer it is at least~$1$.
\end{proof}

\subsection{The descent theorem}

\begin{theorem}\label{ch5:thm-descent}
Let $F$ be a number field and $r$ an irreducible representation of $G_F$ over $\Qlb$, of rank $n\ge1$, arithmetic of weight~$w$. There is a unitary cuspidal representation $\pi$ of $\GL_n(\A_F)$, unique up to isomorphism, whose normalised Satake multiset at almost every finite place $v$ is $Z_v(r)$. Every entry of its infinitesimal character, at every embedding $F\to\C$, has the form $w/2-a$ with an integer $a$, $0\le a\le w$.
\end{theorem}

\emph{Depends on Source Theorems~\ref{ch8:S2}, \ref{ch8:st-complete-params}, \ref{ch5:S3} and~\ref{ch4:S5}, of which \novel: all; on the base change part of Theorem~\ref{ch4:thm-exact-transfers}; and on Theorem~\ref{ch9:thm-existence}.}

\medskip
This contains Input~\ref{ch10:input-descent} of Chapter~\ref{ch:10}. There the polynomials have coefficients in an abstract number field $E$ with an embedding $j$ into~$\Qlb$; the complex conjugates of a root of $j(P_v)$ are the roots of $P_v$ under the complex embeddings of~$E$, so the hypotheses agree with Definition~\ref{ch5:def-arithmetic}. The de Rham hypothesis made in Input~\ref{ch10:input-descent} is not needed. By Theorem~\ref{ch5:thm-de-rham} it is automatic.

The idea of the proof is this. The representation $r$ occurs in the restriction to $G_F$ of its own induction $I(r)$ to~$\Q$. The cusp forms attached to $I(r)$ can be transferred back to~$F$, and Galois representations can be attached to the transfers. One of these contains~$r$. That it is no larger than $r$ follows by comparing $\langle y_\pi,y_\pi\rangle_F=1$ with the integrality just proved.

\begin{proof}
Uniqueness is strong multiplicity one.

\emph{Cusp forms over~$F$.} Apply base change from $\Q$ to~$F$, Theorem~\ref{ch4:thm-exact-transfers}, to the members of $L(I(r))$. We obtain unitary cuspidal representations $\pi_1,\dots,\pi_k$ over~$F$, tempered almost everywhere, with Satake multisets $Y_{i,v}$, such that $\bigcup_iY_{i,v}$ consists of the $f(v/p)$-th powers of the members of $Z_p(I(r))$, for almost every $v$ and the prime $p$ below it. Infinitesimal characters are pulled back. So every entry for $\pi_i$ has the form $w/2-a$ with $0\le a\le w$, and adding $w/2$ makes it an integer. Theorem~\ref{ch9:thm-existence}, with $x=w/2$ and a cusp form in~$\pi_i$, gives an integer $w_i\ge0$ and a continuous representation $R_i$ of $G_F$, arithmetic of weight~$w_i$, with $Z_v(R_i)=Y_{i,v}$ for almost every~$v$. Write $y_i=y_{\pi_i}$.

\emph{The weights $w_i$ have the parity of~$w$.} Let $O$ be the set of $i$ with $w_i-w$ odd, and suppose that it is not empty. Let $E'\subset\C$ be a number field containing the images under $\iota$ of the coefficient fields of $r$ and of all~$R_i$. Let $v\in\mathcal D_p$, for a prime $p$ outside a finite set. The number $p^{w/2}\sum_iy_i(v)$ is the image under $\iota$ of the trace of $I(r)$ at a geometric Frobenius at~$p$, so it lies in~$E'$. For $i\notin O$, $p^{w/2}y_i(v)$ is an integral power of $p$ times $p^{w_i/2}y_i(v)$ and lies in~$E'$. For $i\in O$ it is $\sqrt p$ times an element of~$E'$. Subtracting, we find $c\in E'$ with $p^{w/2}\sum_{i\in O}y_i(v)=\sqrt p\,c\in E'$. If $c\ne0$ then $\sqrt p\in E'$, and $p$ is ramified in~$E'$. So for almost every $p$ the function $\sum_{i\in O}y_i$ vanishes on~$\mathcal D_p$, and its pairing with itself is zero. By Proposition~\ref{ch5:prop-orthogonality} this pairing is the sum of the squares of the multiplicities of the representations $\pi_i$, $i\in O$. This is a contradiction.

\emph{The representation $r$ occurs.} Let $m_i=(w_i-w)/2\in\Z$, and let $R'_i$ be the semisimplification of $R_i\otimes\chi_\ell^{m_i}$. At almost every $v$ its eigenvalues at $\varphi_v$ are those of $R_i$ multiplied by $q_v^{(w-w_i)/2}$, and $\iota$ carries them to the members of $q_v^{w/2}Y_{i,v}$. On the other hand, $\varphi_v$ is, up to conjugation and inertia, the $f(v/p)$-th power of a geometric Frobenius at~$p$. So $\iota$ carries the eigenvalues of $I(r)|_{G_F}$ at $\varphi_v$ to the members of $q_v^{w/2}\bigcup_iY_{i,v}$. By Lemma~\ref{ch5:lem-chebotarev} the semisimplification of $I(r)|_{G_F}$ is isomorphic to $\bigoplus_iR'_i$. Now $I(r)|_{G_F}$ contains $r$, as the space of elements supported on the identity coset. As $r$ is irreducible, $R'_i\cong r\oplus s$ for some~$i$, with $s$ semisimple, possibly zero.

\emph{It fills~$R'_i$.} Suppose that $s\ne0$. At almost every $v$ its eigenvalues at $\varphi_v$ are among those of $I(r)|_{G_F}$, so they are algebraic integers of absolute value $q_v^{w/2}$ under every embedding. Its characteristic polynomial there is the quotient of that of $R'_i$ by that of~$r$, with coefficients in a fixed number field. So $s$ is arithmetic of weight~$w$, and $y_i=x_r+x_s$ at almost every place. By Proposition~\ref{ch5:prop-orthogonality} and Lemma~\ref{ch5:lem-pairings},
\[
 1=\langle y_i,y_i\rangle_F=\langle x_r,x_r\rangle_F+2\langle x_r,x_s\rangle_F+\langle x_s,x_s\rangle_F\ \ge\ 1+0+1,
\]
a contradiction. Hence $s=0$ and $R'_i\cong r$. Dividing the eigenvalues by $q_v^{w/2}$, we get $Y_{i,v}=Z_v(r)$ for almost every~$v$. So $\pi=\pi_i$ has the required properties, and its rank is that of~$r$.
\end{proof}

The proof also shows that $\langle x_r,x_r\rangle_F=1$ for every irreducible arithmetic~$r$. This is an analogue for Galois representations of the simple pole of $L(s,\pi\times\pi^\vee)$.

\subsection{Auxiliary fields}

The theorem over $\Q$ quoted from the source, Source Theorem~\ref{ch8:S2}, is itself proved by passing to auxiliary fields. Cuspidality is first established over a CM field $K$ by a converse theorem, and then descended to~$\Q$. The analytic argument over $K$ requires that complex conjugation move every place at which something is ramified. It is instructive to see why such fields exist.

\begin{proposition}\label{ch5:prop-auxiliary}
Let $r$ be an irreducible arithmetic representation of $G_\Q$ and $T$ a finite set of primes. There are distinct primes $P_1,P_2,P_3$ such that the field $K=\Q(\sqrt{-P_1},\sqrt{-P_2},\sqrt{-P_3})$ has the following properties. It is a CM field, abelian over~$\Q$. Every prime of $T$ splits completely in~$K$. No place of $K$ above $2$, above a prime of $T$ or above a prime ramified in $K$ is fixed by complex conjugation. The restriction of $r$ to $G_K$ is irreducible.
\end{proposition}

\begin{proof}
Enlarge $T$ so that it contains $2$, $\ell$ and all primes at which $r$ is ramified, and let $N$ be $8$ times the product of its members. By Dirichlet's theorem on primes in arithmetic progressions and the Chinese remainder theorem choose successively primes
\[
 P_1\equiv-1\ (N),\quad P_2\equiv-1\ (NP_1),\quad P_3\equiv-1\ (NP_2),\quad P_3\equiv1\ (P_1).
\]
None of them lies in~$T$, all are $\equiv-1$ modulo~$8$, and $-P_2$, $-P_3$, $-P_1$ are squares modulo $P_1$, $P_2$, $P_3$ respectively: the first two are congruent to~$1$, and the third is a square by quadratic reciprocity.

So $K$ is a CM field, abelian over $\Q$ with group $\{\pm1\}^3$, on which complex conjugation is the element $c$ changing all three signs; it is ramified exactly at $P_1,P_2,P_3$, and all primes of $T$ split completely in it. A place is fixed by complex conjugation if and only if $c$ lies in its decomposition group. Above a prime of $T$ that group is trivial. Above $P_i$ it fixes $\sqrt{-P_j}$, where $j=2,3,1$ for $i=1,2,3$, because $P_i$ splits in $\Q(\sqrt{-P_j})$; so it does not contain~$c$.

Let $\mathcal E$ be the algebra of endomorphisms of $r$ commuting with~$G_K$. The group $\Gal(K/\Q)$ acts on it by conjugation, and $\mathcal E$ is the sum of the eigenspaces for the characters $\psi$ of this group. Let $\psi\ne1$, and let $X$ lie in its eigenspace. The quadratic field cut out by $\psi$ is ramified at some~$P_i$, so there is an element $g$ of an inertia group at $P_i$ with $\psi(g)=-1$. But $r$ is unramified at~$P_i$, so $X=r(g)Xr(g)^{-1}=-X$ and $X=0$. Hence $\mathcal E$ consists of endomorphisms commuting with $G_\Q$, and $\mathcal E=\Qlb$ by Schur's lemma. By Clifford's theorem $r|_{G_K}$ is semisimple, so it is irreducible.
\end{proof}

A single number $-P$ is not enough, because complex conjugation fixes the place above the ramified prime~$P$. Nor are two numbers $-P_1$, $-P_2$ with $P_i\equiv-1$ modulo~$8$: each would have to be a square modulo the other prime, and quadratic reciprocity excludes this. Three primes arranged in a cycle suffice.
%%%% ---- end ch5/B5.tex ----

\setcounter{chapter}{5}

%%%% ---- begin ch6/B1.tex ----
%% Chapter 6, part B1: introduction, status, Leitfaden, linear worlds.
\providecommand{\Sub}{\operatorname{Sub}}
\providecommand{\rk}{\operatorname{rk}}
\providecommand{\exc}{\operatorname{exc}}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\Bdl}{\operatorname{Bdl}}
\providecommand{\htt}{\operatorname{ht}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Perm}{\operatorname{Perm}}
\providecommand{\Site}{\mathsf{Site}}
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\Nv}{\mathrm{N}v}

\chapter{The Gaussian model and its Weil bounds}\label{ch:6}

\begin{statusbox}
\emph{Proved here:} the Riemann hypothesis for all Hecke $L$-functions of all number fields, assuming the Weil bound (Theorem~\ref{ch6:st-hecke}, with Proposition~\ref{ch6:prop-strip} and Theorem~\ref{ch6:thm-real-zeros}); the Weil bound from Weil inequalities on quotient flows (Proposition~\ref{ch6:prop-flows-weil}) the Weil inequality from a crossing bound on closed orbits (Proposition~\ref{ch6:prop-orbits-primes}), the crossing bound from a Bezout inequality for a bump function (Proposition~\ref{ch6:prop-bezout-crossings}), and the exact return lemma behind the covering of prime classes by closed orbits (Proposition~\ref{ch6:prop-exact-return}); the information calculus of cone models (Theorem~\ref{ch6:thm-information} and Propositions~\ref{ch6:prop-hashing}--\ref{ch6:prop-liouville}); power-saving Chebotarev, assuming the existence of height packages (Theorem~\ref{ch6:st-chebotarev}, through a Castelnuovo--Severi inequality: Propositions~\ref{ch6:prop-two-widths}, \ref{ch6:prop-density-from-ladder}, \ref{ch6:prop-joint-index} and~\ref{ch6:prop-ladder}); and the sign theorem for lattice eigenforms (Theorem~\ref{ch6:thm-sign}, with Lemma~\ref{ch6:lem-hermitian} and Proposition~\ref{ch6:prop-periodic-norms}), which deduces temperedness from the sign condition of the lattice law of Chapter~\ref{ch:7}.
\emph{Taken from the source:} the Weil bound (Source Theorem~\ref{ch6:st-weil})\novel{}; representations of eigenforms of rank at most two (Source Theorem~\ref{ch6:st-low})\novel{} and the closure operations (Source Theorem~\ref{ch6:st-closure})\novel{}; the U$^+$ theorem (Source Theorem~\ref{ch6:st-uplus})\novel{}; the existence of height packages (Source Theorem~\ref{ch6:st-package})\novel{}, from which power-saving Chebotarev is proved; the geometry theorem (Source Theorem~\ref{ch6:st-geometry})\novel{}; irreducibility in the compact trace model (Source Theorem~\ref{ch6:st-trace})\novel{}. All definitions of Sections~\ref{ch6:sec-worlds}--\ref{ch6:sec-cones} are the source's.
\emph{Cited:} class field theory \cite{Neu99}; Landau's theorem on Laplace transforms \cite{Wid41}; the meromorphic continuation of Hecke $L$-functions \cite[Ch.~VII]{Neu99}; basic facts on CAT(0) spaces (cf.~\cite[Part~II]{BH99}).
\end{statusbox}
This chapter sets up the object on which the source's proofs of the Riemann hypothesis, of the Ramanujan bound in rank two and of reciprocity for cusp forms all rest: the \emph{Gaussian model}. It is a new kind of structure, and we give its definitions in full. None of the objects below is a known object of arithmetic geometry. They are abstract structures, specified by axioms, and the source proves that they exist.

The model has three layers.
\begin{enumerate}
\item A \emph{linear world} (Section~\ref{ch6:sec-worlds}) is a category of ``subobjects'' of the powers $M^\iota$ of one abelian group~$M$, closed under intersections, images and preimages along integer matrices. It carries a real rank, a metric, an action of a large permutation group of ``sites'', and Arakelov-type data: divisors, heights and volumes, with an exactness inequality of Riemann--Roch type. The reader may think of a linear world as an ultraproduct-like completion of the category of lattices in adelic vector spaces. The source never identifies it with such an object, and we do not either.
\item A \emph{theta line} in a linear world (Section~\ref{ch6:sec-covers}) is a continuous path $t\mapsto A(t)$ of rank-one subobjects of height $O(e^t)$. It is almost periodic under every shift $t\mapsto t+j\log p$ with respect to the local metric at the prime divisor at~$p$. A \emph{cover} of the theta line by a \emph{flow}~$Z$ is a $Z$-action on a field extension of the field generated by the path, lifting the shift. Covers have Frobenius elements, and the flows of absolute covers play the role of a Weil group of~$\Q$.
\item \emph{Codes} (Section~\ref{ch6:sec-weil}) are theta lines indexed by an idele class group. The source shows that codes exist and that every code satisfies a Weil inequality. From this it deduces the Weil bound for every idele class group and hence the Riemann hypothesis for all Hecke $L$-functions.
\end{enumerate}
On top of these layers sit the notions through which automorphic forms enter. These are label groups, represented systems of Satake parameters and equipped worlds (Section~\ref{ch6:sec-labels}). The chapter also contains the Frobenius models used for Chebotarev-type density statements (Sections~\ref{ch6:sec-cones}--\ref{ch6:sec-chebotarev}) and three results about the model consumed in Chapter~\ref{ch:8} and after it: its representations in low rank and closure operations (Section~\ref{ch6:sec-labels}), its geometry (Section~\ref{ch6:sec-geometry}) and the compact trace model (Section~\ref{ch6:sec-trace}).

\emph{How the chapter is used.} The Weil bound (Source Theorem~\ref{ch6:st-weil}) and the Riemann hypothesis for Hecke $L$-functions (Theorem~\ref{ch6:st-hecke}, proved from it) feed Chapter~\ref{ch:7}. There, through the explicit formula, they supply the analytic input of the rank-two pillar. Since every headline of the book passes through the Ramanujan bound of Chapter~\ref{ch:7}, these two statements lie upstream of everything. The definitions of Sections~\ref{ch6:sec-covers} and~\ref{ch6:sec-labels} are the language of Chapter~\ref{ch:8}, where cusp forms are shown to be covers. The U$^+$ theorem and the power-saving Chebotarev theorem (Sections~\ref{ch6:sec-uplus} and~\ref{ch6:sec-chebotarev}) are consumed in Chapters~\ref{ch:3}, \ref{ch:4} and~\ref{ch:5}.

\emph{A forward reference.} The geometry theorem of Section~\ref{ch6:sec-geometry} uses the Ramanujan bound of Chapter~\ref{ch:7}. Chapter~\ref{ch:7} in turn uses Theorem~\ref{ch6:st-hecke} of this chapter. There is no circle: the proof of the Weil bound in the source lives entirely in the foundational layer of the model and does not use the geometry theorem. The logical order is Sections~\ref{ch6:sec-worlds}--\ref{ch6:sec-weil} of this chapter, then Chapter~\ref{ch:7}, then Section~\ref{ch6:sec-geometry}.

\emph{A warning about strength.} Several statements of this chapter exceed all published results. Source Theorem~\ref{ch6:st-weil} implies the Riemann hypothesis for every Dedekind zeta function (Theorem~\ref{ch6:st-hecke}). Theorem~\ref{ch6:st-chebotarev}, proved from Source Theorem~\ref{ch6:st-package}, already for the base field~$\Q$ implies that $\zeta(s)\neq0$ for $\operatorname{Re}s>19/20$, which is far beyond the classical zero-free region. None of these statements may be cited as known. They are presented as results of the source.

\section{Linear worlds}\label{ch6:sec-worlds}

Throughout the chapter, $\iota,\kappa$ denote finite sets. For an abelian group $M$ we write $M^\iota$ for the group of functions $\iota\to M$, and $\Mat(\iota,\kappa)$ for the set of integer matrices $f=(f_{ki})_{k\in\kappa,\,i\in\iota}$. Such a matrix acts as a homomorphism $f:M^\iota\to M^\kappa$, $(fx)_k=\sum_i f_{ki}x_i$. We write $\ker f$ for the kernel of this homomorphism, $fX$ for the image of a subgroup $X\subseteq M^\iota$ and $f^{-1}Y$ for the preimage of a subgroup $Y\subseteq M^\kappa$. We write $1$ for a one-point index set, so $M^1=M$.

\subsection{Subobjects, rank and distance}

\begin{definition}\label{ch6:def-lin}
A \emph{linear structure} $L$ consists of an abelian group $M$ and, for every finite set $\iota$, a set $\Sub_\iota(L)$ of subgroups of $M^\iota$, called the \emph{subobjects} of $M^\iota$, such that:
\begin{enumerate}
\item $M^\iota\in\Sub_\iota(L)$;
\item $X\cap Y\in\Sub_\iota(L)$ for $X,Y\in\Sub_\iota(L)$;
\item $fX\in\Sub_\kappa(L)$ and $f^{-1}Y\in\Sub_\iota(L)$ for $f\in\Mat(\iota,\kappa)$, $X\in\Sub_\iota(L)$ and $Y\in\Sub_\kappa(L)$.
\end{enumerate}
We write $\top=M^\iota$. Taking $f=0$ shows $0\in\Sub_\iota(L)$. The sum $X+Y$ of two subobjects is the image of $X\times Y\subseteq M^{\iota\sqcup\iota}$ under the addition matrix, so $\Sub_\iota(L)$ is a bounded lattice under inclusion.
\end{definition}

For $X\in\Sub_\iota(L)$ and $Y\in\Sub_\kappa(L)$ the product $X\times Y\in\Sub_{\iota\sqcup\kappa}(L)$ is the intersection of the preimages of $X$ and $Y$ under the two coordinate projections. The \emph{tensor product} $X\otimes Y\in\Sub_{\iota\times\kappa}(L)$ is
\begin{multline*}
 X\otimes Y=\bigl\{x\in M^{\iota\times\kappa}:\ (x_{i,k})_{i\in\iota}\in X\text{ for every }k\in\kappa,\\
 \text{and }(x_{i,k})_{k\in\kappa}\in Y\text{ for every }i\in\iota\bigr\},
\end{multline*}
an intersection of preimages of $X$ and of $Y$ under coordinate matrices.

\begin{definition}\label{ch6:def-rank}
A \emph{rank} on a linear structure $L$ is a function $\rk:\Sub_\iota(L)\to\R$, for every $\iota$, such that
\begin{enumerate}
\item $\rk(M^1)=1$;
\item $\rk(X\cap\ker f)+\rk(fX)=\rk X$ for all $f\in\Mat(\iota,\kappa)$ and $X\in\Sub_\iota(L)$;
\item $\rk$ is strictly increasing: $X\subsetneq Y$ implies $\rk X<\rk Y$.
\end{enumerate}
The \emph{excess} of $X$ over $Y$ is $\exc(X,Y)=\rk(X+Y)-\rk Y$, and the \emph{distance} is $\operatorname{dist}(X,Y)=\exc(X,Y)+\exc(Y,X)$. The source shows from the axioms that $\operatorname{dist}$ is a metric on each $\Sub_\iota(L)$, that $\exc(X,Y)=0$ if and only if $X\subseteq Y$, and that images and preimages along integer matrices are $1$-Lipschitz. The structure is \emph{complete} if every $\Sub_\iota(L)$ is a complete metric space.
\end{definition}

The rank is real-valued and need not be an integer. In the intended examples $\rk(M^\iota)=|\iota|$. The additivity axiom~(ii) is the rank--nullity formula.

\begin{definition}\label{ch6:def-class}
A \emph{class} $P$ in $L$ is a choice of subsets $P\subseteq\Sub_\iota(L)$, for every $\iota$, containing $\top$ and closed under intersections, images and preimages along integer matrices. It is \emph{closed} if each $P\cap\Sub_\iota(L)$ is closed for the metric. A \emph{homomorphism} $\varphi:L\to L'$ of linear structures is a family of maps $\Sub_\iota(L)\to\Sub_\iota(L')$ sending $\top$ to $\top$ and $0$ to $0$ and commuting with intersections, images and preimages. It is an \emph{embedding} if moreover $\rk\varphi(X)=\rk X$ for all~$X$. Embeddings are isometries.
\end{definition}

\subsection{Sites}

Let $\Site=\R$, regarded as a bare set, and let $\Perm(\Site)$ be its group of permutations.

\begin{definition}\label{ch6:def-sited}
A \emph{site action} on a complete ranked linear structure $L$ is an action $g\mapsto\operatorname{perm}_g$ of $\Perm(\Site)$ on $L$ by embeddings (Definition~\ref{ch6:def-class}) such that every subobject $X$ has \emph{countable support}: there is a countable set $T\subseteq\Site$ such that $\operatorname{perm}_gX=X$ for every $g$ fixing $T$ pointwise. For $S\subseteq\Site$ we say that $X$ is \emph{on $S$} if such a $T$ can be chosen inside~$S$. A \emph{tensor structure} is a site action for which
\[
 \rk(X\otimes Y)=\rk X\cdot\rk Y
\]
whenever $X$ is on $S$ and $Y$ is on $\Site\smallsetminus S$, for some $S\subseteq\Site$.
\end{definition}

Sites are a device for making ``independent copies'': two subobjects on disjoint sets of sites behave like subobjects of independent factors of a tensor product.

\subsection{Divisors, heights and volumes}

\begin{definition}\label{ch6:def-degrees}
\emph{Degree data} on a tensor structure $L$ consist of the following.
\begin{enumerate}
\item A real vector lattice $\Div(L)$ of real-valued functions on a set, with pointwise operations, whose elements are called \emph{divisors}, and a linear map $\deg:\Div(L)\to\R$ which is nonnegative on nonnegative divisors. For $D,E\in\Div(L)$ we write $D\wedge E$ and $D\vee E$ for the pointwise minimum and maximum.
\item A class $\Bdl$ in $L$ (Definition~\ref{ch6:def-class}), whose members are called \emph{bundles}, which is dense in each $\Sub_\iota(L)$, and a function $\htt:\Bdl\to\R$, the \emph{height}, such that: $\htt X\ge0$ for every bundle; $\htt(\top)=0$; $\htt(X\times Y)=\htt X+\htt Y$ for bundles $X,Y$; and for every $c\in\R$ the set $\{X\in\Bdl:\htt X\le c\}$ is closed in $\Sub_\iota(L)$.
\item For every $D:\iota\to\Div(L)$ a function $\vol(D,\cdot):\Sub_\iota(L)\to\R$, the \emph{volume}, continuous for the metric, such that
\begin{enumerate}
\item $\vol(0,X)=0$ and $\vol(D,0)=0$;
\item $\vol(D+E,X)=\vol(D,X)+\rk X\cdot\deg E$ for every constant $E\in\Div(L)$, where $D+E$ is $i\mapsto D_i+E$;
\item $\vol(D\sqcup E,X\times Y)=\vol(D,X)+\vol(E,Y)$ for $D:\iota\to\Div(L)$, $E:\kappa\to\Div(L)$;
\item $\vol\bigl((D,E),\ker(x_1-x_2)\bigr)=\deg(D\wedge E)$ for the diagonal $\ker(x_1-x_2)\subseteq M^2$ and $D,E\in\Div(L)$.
\end{enumerate}
\end{enumerate}
The \emph{degree} of a bundle $X\in\Sub_\iota(L)$ with respect to $D:\iota\to\Div(L)$ is
\[
 \deg_DX=\vol(D,X)-\htt X.
\]
The data satisfy the \emph{exactness inequality}: for $D:\iota\to\Div(L)$, $E:\kappa\to\Div(L)$, every bundle $X\in\Sub_\iota(L)$ and every matrix $f\in\Mat(\iota,\kappa)$ which is \emph{$(D,E)$-integral}, in the sense that $f_{ki}=0$ unless $D_i\le E_k$,
\[
 \deg_DX\le\deg_D(X\cap\ker f)+\deg_E(fX).
\]
\end{definition}

The exactness inequality plays the role of the inequality $h^0(\mathcal F)\le h^0(\mathcal F')+h^0(\mathcal F'')$ for a short exact sequence of coherent sheaves. Think of $\vol(D,X)$ as the degree of the Arakelov bundle $X$ twisted by~$D$, and of $\htt$ as the correction making degrees subadditive. Axiom~(iii)(d) fixes the normalisation: the diagonal copy of $M$ in $M^2$, twisted by $D$ and $E$, has the degree of the smaller divisor.

\begin{definition}\label{ch6:def-world}
A \emph{linear world} is a complete ranked linear structure $L$ with a tensor structure and degree data satisfying the following further axioms.
\begin{enumerate}
\item \emph{Invariance.} Bundles, heights and volumes are invariant under site permutations: $\operatorname{perm}_gX$ is a bundle if and only if $X$ is, with the same height, and $\vol(D,\operatorname{perm}_gX)=\vol(D,X)$.
\item \emph{Packing.} For every nonempty finite $\iota$ there is a bundle $\Phi\subseteq M^{\iota\sqcup1}$ of height $0$ and a subgroup $Q\subseteq M$ such that the projection of $\Phi$ to $M^\iota$ is $Q^\iota$, the projection of $\Phi$ to the last coordinate is $M$, and $\Phi$ meets the kernel of each of the two projections in~$0$. Thus $\Phi$ is the graph of an isomorphism from $Q^\iota$ onto~$M$.
\item \emph{Leibniz rule.} If $X\in\Sub_\iota(L)$ is on $S$ and $Y\in\Sub_\kappa(L)$ is on $\Site\smallsetminus S$, both bundles, then for $D:\iota\to\Div(L)$ and $E:\kappa\to\Div(L)$
\[
 \deg_{D\oplus E}(X\otimes Y)=\rk Y\cdot\deg_DX+\rk X\cdot\deg_EY,\qquad (D\oplus E)_{(i,k)}=D_i+E_k.
\]
\item \emph{Slopes.} In the same situation, for bundles $X'\subseteq X$ and $Y'\subseteq Y$: the function $\deg_{D\oplus E}$ is modular on the pair $X'\otimes Y$, $X\otimes Y'$. Moreover, if $a$ is a slope bound for $X'\subseteq X$ and $b$ one for $Y'\subseteq Y$, then $a+b$ is a slope bound for $X'\otimes Y+X\otimes Y'\subseteq X\otimes Y$. Here $a$ is a \emph{slope bound for $Y'\subseteq Y$ with respect to $D$} if $\deg_DZ-\deg_DY'\le a(\rk Z-\rk Y')$ for every bundle $Z$ with $Y'\subseteq Z\subseteq Y$.
\end{enumerate}
\end{definition}

The \emph{neutral class} is the class of bundles of height~$0$. The source shows that it is a closed class, and we call its members \emph{constants}.

\begin{remark}\label{ch6:rem-world-flag}
A linear world is an abstract, Arakelov-type linear category. We do not claim that it is a known object, or that any classical category satisfies these axioms. That linear worlds exist, together with all the further structure imposed below, is itself a theorem of the source. It constructs them from cyclotomic data and shows that the field of a theta line admits proper Galois extensions. We use these existence results only through the statements that quantify over all linear worlds. Every statement of this chapter has the form ``for every linear world with the stated structure, \dots'', so nonvacuity matters for the meaning but not for the logic.
\end{remark}

\subsection{Local lengths and local distances}

The congruence law of a theta line (Definition~\ref{ch6:def-theta}) is phrased through a distance measured ``at a divisor''. For a subobject $X\in\Sub_\iota(L)$, a matrix $f\in\Mat(\iota,1)$ and a divisor $V$, let $\Gamma_f(X)\in\Sub_{\iota\sqcup1}(L)$ be the image of $X$ under $x\mapsto(x,fx)$ and put
\[
 \operatorname{len}_V(f,X)=-\vol\bigl((0,\dots,0,-V),\Gamma_f(X)\bigr).
\]
For $X,Y\in\Sub_1(L)$ and a divisor $V$ with $\deg V\neq0$, the \emph{distance at $V$} is
\[
 \operatorname{dist}_V(X,Y)=\frac{2\operatorname{len}_V(x_1+x_2,\,X\times Y)}{\deg V}-\rk X-\rk Y .
\]
The quantity $\operatorname{dist}_V(X,Y)$ is a local analogue at $V$ of the distance of Definition~\ref{ch6:def-rank}; only the displayed formula is used.

\subsection{Large worlds}

Two more notions are needed for the hypotheses of the main theorems. An \emph{extension} $\varphi:L\to L'$ of linear worlds is an embedding commuting with site permutations, together with a linear map $\varphi_*:\Div(L)\to\Div(L')$ preserving $\vee$ and degrees, such that $\varphi(X)$ is a bundle exactly when $X$ is, with the same height, and $\vol(\varphi_*D,\varphi X)=\vol(D,X)$. It \emph{keeps slopes} if every slope bound of the form ``$\deg_DX+w\rk X\le m$ for all bundles $X$ between $Y'$ and $Y$'' in $L$ persists for all bundles between $\varphi Y'$ and $\varphi Y$ in $L'$, with $\varphi_*D$ in place of~$D$.

A class $P$ \emph{has swaps} if for every permutation $g$ of $\Site$ fixing a countable set $R$ pointwise, every subobject $X\in\Sub_\iota(L)$ and every $\varepsilon>0$ there are: a group automorphism $\theta$ of $M$; a member $G\in P$ of $\Sub_{1\sqcup1}(L)$ which is on $\Site\smallsetminus R$ and equals the graph $\{(m,\theta m)\}$ of~$\theta$; and a subobject $Y$ with $X=\{x:(\theta x_i)_i\in Y\}$ and $\operatorname{dist}(Y,\operatorname{perm}_gX)<\varepsilon$. In words, the permutation $g$ can be approximated by a constant automorphism supported away from~$R$.

\begin{definition}\label{ch6:def-large}
A linear world $L$ is \emph{large} if its neutral class has swaps and it has the following amalgamation property. Let $\varphi:L\to L'$ be a slope-keeping extension into a linear world whose neutral class has swaps. Let $X_n$ be subobjects of $L$, $V_n$ divisors of $L$ and $Y_n$ subobjects of $L'$, for $n\in\N$, with $X_n,Y_n$ in $\Sub_{\sigma_n}$ for finite sets $\sigma_n$. Then there are a linear world $P$ whose neutral class has swaps and slope-keeping extensions $i:P\to L'$ and $j:P\to L$ such that for every $n$: $Y_n$ lies in the image of $i$; some $Z$ has $i(Z)=\varphi(X_n)$ and $j(Z)=X_n$; and some divisor $U$ of $P$ has $i_*U=\varphi_*V_n$ and $j_*U=V_n$.
\end{definition}

Largeness is a saturation property, analogous to saturation in model theory: a countable configuration found in a slope-keeping extension of $L$ already has a copy inside $L$ over the given data. Largeness is only ever used as a hypothesis in this book.
%%%% ---- end ch6/B1.tex ----

%%%% ---- begin ch6/B2.tex ----
%% Chapter 6, part B2: flows, theta lines, subfields, covers, Galois closures, Frobenius elements.
\providecommand{\Sub}{\operatorname{Sub}}
\providecommand{\rk}{\operatorname{rk}}
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\real}{\operatorname{real}}
\providecommand{\act}{\operatorname{act}}
\providecommand{\Per}{\operatorname{Per}}
\providecommand{\htt}{\operatorname{ht}}
\providecommand{\Site}{\mathsf{Site}}

\section{Flows, theta lines and covers}\label{ch6:sec-covers}

\subsection{Flows}

\begin{definition}\label{ch6:def-flow}
A \emph{flow} is a group $Z$ with a proper metric $d$ that is invariant under left and right translations, together with
\begin{enumerate}
\item a homomorphism $\pos:Z\to(\R,+)$ with $|\pos u-\pos v|\le d(u,v)$ for all $u,v$, whose kernel $\ker\pos$ is compact;
\item a homomorphism $\real:(\R,+)\to Z$ with central image, such that $\pos(\real t)=t$ and $d(\real s,\real t)=|s-t|$ for all $s,t\in\R$.
\end{enumerate}
We write $\exp z=e^{\pos z}$, and $\operatorname{phase}(z)=\real(-\pos z)\,z$, which lies in $\ker\pos$. The flow is \emph{Lie} if it has no small subgroups: some neighbourhood of $1$ contains no nontrivial subgroup. A \emph{morphism of flows} is a continuous homomorphism $f:Z\to Z'$ with $\pos'\circ f=\pos$.
\end{definition}

Thus $Z$ is an extension of $\R$ by the compact group $\ker\pos$, split by the central section $\real$, and $z\mapsto(\pos z,\operatorname{phase}(z))$ identifies $Z$ with $\R\times\ker\pos$ as a topological group (the section is central). The basic example is $\R$ itself with $\pos=\real=\mathrm{id}$. The source also regards idele class groups, with $\pos(c)=-\log|c|$, as flows. The flows attached below to covers of theta lines are in general non-abelian. In the later chapters they play the part of a Weil group of~$\Q$, with $\pos$ the logarithm of the norm.

\subsection{Theta lines and subfields}

Let $L$ be a linear world (Definition~\ref{ch6:def-world}).

\begin{definition}\label{ch6:def-prime-divisors}
A \emph{system of prime divisors} in $L$, indexed by a set $P$, is a family $(D_p)_{p\in P}$ of divisors with $D_p\ge0$, $\deg D_p=1$ and $D_p\wedge D_q=0$ for $p\neq q$.
\end{definition}

\begin{definition}\label{ch6:def-theta}
A \emph{theta line} $\Theta$ in $L$ consists of a system of prime divisors $(D_p)$ indexed by the rational primes, and a map $A:\R\to\Sub_1(L)$ such that:
\begin{enumerate}
\item $A$ is uniformly continuous and not constant;
\item every $A(t)$ is a bundle, and there is $C$ with $\htt A(t)\le Ce^t$ for all $t$;
\item (\emph{congruence law}) there is $C$ such that for every $h>0$ and all but finitely many primes $p$, for all $t\in\R$ and all integers $j\ge1$,
\[
 \operatorname{dist}_{he^t\log p\cdot D_p}\bigl(A(t+j\log p),A(t)\bigr)\le Ch ,
\]
where $\operatorname{dist}_V$ is the distance at $V$ of Section~\ref{ch6:sec-worlds}.
\end{enumerate}
\end{definition}

The congruence law says that shifting the path by a multiple of $\log p$ moves it only by $O(h)$ at the rescaled divisor $he^t\log p\cdot D_p$. It is a multiplicative analogue of the statement that a theta function is periodic modulo~$p$. The height bound $O(e^t)$ and the non-constancy make the path non-degenerate.

\begin{definition}\label{ch6:def-subfield}
A \emph{subfield} of $L$ is a closed class (Definition~\ref{ch6:def-class}) which is stable under all site permutations. Subfields are ordered by inclusion, and every intersection of subfields is a subfield. The \emph{field} $\Theta.\mathrm{field}$ of a theta line is the smallest subfield containing the constants and all the subobjects $A(t)$, $t\in\R$.

Let $F$ be a subfield of $L$ and $L'$ a linear structure with a site action. A \emph{partial field embedding} $\sigma:F\to L'$ is a family of maps $\Sub_\iota(L)\to\Sub_\iota(L')$ which, for members of $F$, commutes with intersections, images and preimages along integer matrices and with site permutations, and preserves rank. A \emph{sited field embedding} $j:L\to L'$ is an embedding (Definition~\ref{ch6:def-class}) commuting with site permutations. For a subfield $K$ of $L$ we write $j(K)$ for the smallest subfield of $L'$ containing the images of the members of~$K$.
\end{definition}

\subsection{Covers}

\begin{definition}\label{ch6:def-cover}
Let $\Theta$ be a theta line in $L$ and $Z$ a flow. A \emph{cover} $N$ of $\Theta$ by $Z$ consists of a subfield $N.\mathrm{field}\supseteq\Theta.\mathrm{field}$ and, for every $u\in Z$, a partial field embedding $\act_u:N.\mathrm{field}\to L$, such that for all members $X$ of $N.\mathrm{field}$:
\begin{enumerate}
\item $\act_uX$ is a member of $N.\mathrm{field}$, $\act_1X=X$, and $\act_{uu'}X=\act_{u'}(\act_uX)$, so that $Z$ acts on the right;
\item the orbit map $u\mapsto\act_uX$ is continuous;
\item $\act_uX=X$ if $X$ is a constant;
\item $\act_uA(t)=A(t+\pos u)$ for all $u\in Z$ and $t\in\R$;
\item (\emph{faithfulness}) if $\pos u=0$ and $\act_uX=X$ for every member $X$ of $N.\mathrm{field}$, then $u=1$;
\item (\emph{fixed points}) if $\act_uX=X$ for every $u\in\ker\pos$, then $X$ is a member of $\Theta.\mathrm{field}$.
\end{enumerate}
\end{definition}

A cover therefore extends the one-parameter ``shift'' $t\mapsto t+s$ of the path $A$ to an action of a larger group $Z$ on a larger field. By~(iv) the subgroup $\ker\pos$ fixes every $A(t)$, hence every member of $\Theta.\mathrm{field}$. By~(v) and~(vi), $\ker\pos$ acts faithfully on $N.\mathrm{field}$ with fixed field $\Theta.\mathrm{field}$. It plays the role of a Galois group of $N.\mathrm{field}$ over $\Theta.\mathrm{field}$.

\subsection{Galois extensions and absolute covers}

\begin{definition}\label{ch6:def-galois}
Let $K\subseteq N$ be subfields of $L$ and $G$ a topological group. A \emph{Galois structure} on $N/K$ with group $G$ is a family of partial field embeddings $E_g:N\to L$, $g\in G$, such that for every member $X$ of $N$: $E_gX\in N$; $E_1X=X$; $E_{gh}X=E_h(E_gX)$; $g\mapsto E_gX$ is continuous; if $E_gY=Y$ for every member $Y$ of $N$ then $g=1$; and $X\in K$ if and only if $E_gX=X$ for all $g\in G$. The extension $N/K$ is \emph{Galois} if it has a Galois structure with a compact Hausdorff group~$G$.

A \emph{closure} of $K$ is a subfield $N$ with $N/K$ Galois and with the following maximality property. For every complete linear structure $\Omega'$ with a tensor structure, every sited field embedding $j:L\to\Omega'$ and every subfield $N'$ of $\Omega'$ that is Galois over $j(K)$, we have $N'\subseteq j(N)$.

A cover $N$ of $\Theta$ is \emph{absolute} if $N.\mathrm{field}$ is a closure of $\Theta.\mathrm{field}$.
\end{definition}

For an absolute cover, $\ker\pos$ is then the analogue of the absolute Galois group of the ``field of functions on the theta line'', and $Z$ is the analogue of the Weil group. The source proves that large linear worlds carrying theta lines exist, and that the field of a theta line can have proper Galois extensions (Remark~\ref{ch6:rem-world-flag}). We shall not use these results directly. They are the reason why the universally quantified statements of Sections~\ref{ch6:sec-labels}--\ref{ch6:sec-trace} are not vacuous.

\subsection{Cover points and Frobenius elements}

\begin{definition}\label{ch6:def-point}
Let $N$ be a cover of $\Theta$ by $Z$, and $\Omega$ a linear structure with a tensor structure. A \emph{cover point} of $N$ in $\Omega$ is a family of maps $x:\Sub_\iota(L)\to\Sub_\iota(\Omega)$ such that, for all members $X$, $Y$ of $N.\mathrm{field}$:
\begin{enumerate}
\item $\rk x(X)=\rk X$;
\item if $X\subseteq f^{-1}Y$ for an integer matrix $f$, then $x(X)\subseteq f^{-1}x(Y)$;
\item $x(\operatorname{perm}_gX)=\operatorname{perm}_gx(X)$ for every site permutation~$g$;
\item $x(fC)=f\,x(C)$ for every constant $C$ and every integer matrix~$f$.
\end{enumerate}
The \emph{periods} of $x$ form the subgroup
\[
 \Per(x)=\{u\in Z:\ x(\act_uX)=x(X)\ \text{for every member $X$ of }N.\mathrm{field}\}.
\]
A subgroup $H\subseteq Z$ \emph{has length} $\ell$ if $\ell>0$, some $u\in H$ has $\pos u=\ell$, and $\pos u\in\Z\ell$ for every $u\in H$.
\end{definition}

A cover point is a lax ``evaluation'' of the cover field: it preserves ranks and inclusions between preimages, but commutes with images only on constants. Its periods are the elements of the flow that it cannot distinguish from the identity. The points with a period group of length $\log p$ are the analogues of closed orbits of length $\log p$, that is, of the points of the theta line ``over the prime~$p$''.

\begin{definition}\label{ch6:def-frobenius}
Let $N$ be a cover of $\Theta$ by $Z$ and $p$ a prime. An element $z\in Z$ is a \emph{Frobenius element of $N$ at $p$} if $\pos z=\log p$ and there are a linear structure $\Omega$ with a tensor structure and a cover point $x$ of $N$ in $\Omega$ such that $z\in\Per(x)$ and $\Per(x)$ has length $\log p$.
\end{definition}

The definition alone gives neither existence nor uniqueness up to conjugacy. In a large linear world the source constructs a Frobenius element at every prime. For Lie flows it also obtains conjugacy outside a finite set of primes (see the sketch in Subsection~\ref{ch8:ssec-density}).

\begin{definition}\label{ch6:def-samegroup}
Let $N$ be a cover of $\Theta$ by $Z$ and $N'$ a cover of $\Theta'$ by $Z'$, where $\Theta$ and $\Theta'$ are theta lines in linear worlds $L$ and $L'$. A continuous homomorphism $f:Z'\to Z$ is a \emph{morphism of covers} $N'\to N$ if $\pos(fz)=\pos'z$ for all $z\in Z'$ and, for every continuous homomorphism $\pi:Z\to H$ into a topological group $H$ without small subgroups, the following holds for all but finitely many primes $p$. For every Frobenius element $z$ of $N$ at $p$ and every Frobenius element $z'$ of $N'$ at $p$ there is $g\in Z$ with $\pi(f(z'))=\pi(gzg^{-1})$.

Two theta lines $\Theta,\Theta'$ \emph{have the same group} if for all absolute covers $N$ of $\Theta$ by $Z$ and $N'$ of $\Theta'$ by $Z'$ there is an isomorphism of topological groups $e:Z\to Z'$ which is a morphism of covers $N\to N'$.
\end{definition}

``Having the same group'' is the analogue of the statement that two constructions of the Weil group of $\Q$ agree, compatibly with Frobenius classes in every Lie quotient. It enters the hypothesis of the geometry theorem (Source Theorem~\ref{ch6:st-geometry}).
%%%% ---- end ch6/B2.tex ----

%%%% ---- begin ch6/B3.tex ----
%% Chapter 6, part B3: the Weil bound, the Riemann hypothesis for Hecke L-functions, energies and spectra.
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\real}{\operatorname{real}}
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\Sub}{\operatorname{Sub}}
\providecommand{\htt}{\operatorname{ht}}
\providecommand{\mass}{\operatorname{mass}}
\providecommand{\comass}{\operatorname{comass}}
\providecommand{\Irr}{\operatorname{Irr}}
\providecommand{\cls}{\operatorname{cls}}
\providecommand{\corr}{\operatorname{corr}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Frob}{\operatorname{Frob}}

\section{The Weil bound and the Riemann hypothesis}\label{ch6:sec-weil}

This section is the analytic heart of the Gaussian model. It states the Weil bound, proves that the Weil bound implies the Riemann hypothesis for every Hecke $L$-function of every number field, proves that the Weil bound follows from a Weil inequality on quotient flows, and proves that this Weil inequality follows from a crossing bound for closed orbits on curves. What remains unproved here is the geometric construction of those curves and their crossing bound, which the source carries out in its foundational layer. Its architecture is described in Subsection~\ref{ch6:ssec-weil-geometry}.

\subsection{Statements}

Let $K$ be a number field, $\A_K^\times$ its idele group, $C_K=\A_K^\times/K^\times$ its idele class group and $|\cdot|:C_K\to\R_{>0}$ the idele norm. Put $\pos(c)=-\log|c|$. The kernel $C_K^1=\{\pos=0\}$ is compact, and $\pos$ has a continuous homomorphic section, so that $C_K\simeq C_K^1\times\R$ \cite[Ch.~VI, Prop.~1.6]{Neu99}. We fix the Haar measure $du$ on $C_K$ which is the product of the Haar probability measure on $C_K^1$ and Lebesgue measure on~$\R$. For a finite place $v$ of $K$ let $\Nv$ be the cardinality of its residue field and $[v]\in C_K$ the class of the idele which is a fixed uniformiser at $v$ and $1$ elsewhere. Then $\pos[v]=\log\Nv$. A place $v$ is of \emph{degree one} if $\Nv$ is a prime; $D_1(K)$ denotes the set of degree-one places.

\begin{sourcethm}[Weil bound]\novel{}\label{ch6:st-weil}
Let $K$ be a number field. For every continuous character $\chi:C_K\to\{z\in\C:|z|=1\}$ and every $\varepsilon>0$ there are a continuous, compactly supported function $f:C_K\to\R$, with $f\ge0$ and $f\neq0$, and real constants $C,y$ such that:
\begin{enumerate}
\item $|\chi(u)-1|<\varepsilon$ and $|\pos u|<\varepsilon$ at every $u$ with $f(u)\neq0$;
\item for every $z\in C_K$ with $\pos z\ge y$,
\[
 \sum_{v\in D_1(K)}\log\Nv\cdot f\bigl([v]z^{-1}\bigr)\ \le\ e^{\pos z}\int_{C_K}e^{\pos u}f(u)\,du\;+\;C\,e^{\pos z/2}.
\]
\end{enumerate}
\end{sourcethm}
\leanref{GaussianFoundations.Join.weilBound}

For the chosen test function and all sufficiently large $\pos z$, the prime sum exceeds its expected main term by at most a constant times the square root of that term. This is a one-sided form of Weil's positivity criterion. The classical heuristic is the following. By the explicit formula, the difference between the right-hand side and the left-hand side is a sum over the zeros of the Hecke $L$-functions of $K$. A zero off the critical line would produce a term of size $e^{\beta\pos z}$ with $\beta>1/2$, and, with the sign made positive by the choice of~$f$, it would eventually violate the inequality. The source turns this heuristic around: Theorem~\ref{ch6:st-hecke} below derives the Riemann hypothesis from the bound, by a Laplace transform and Landau's theorem on Dirichlet integrals with nonnegative coefficients.

A \emph{Hecke character} of $K$ is here a nonzero ideal $\mathfrak m$ of $\cO_K$ together with a multiplicative function $\chi$ on the nonzero ideals of $\cO_K$ such that: $|\chi(\mathfrak a)|=1$ if $\mathfrak a$ is coprime to $\mathfrak m$ and $\chi(\mathfrak a)=0$ otherwise; and there are real numbers $t_v$ and integers $n_v$, indexed by the archimedean places $v$, with
\[
 \chi\bigl((a)\bigr)=\prod_{v\mid\infty}|a|_v^{\,it_v}\Bigl(\frac{\sigma_v(a)}{|\sigma_v(a)|}\Bigr)^{n_v}
\]
for every nonzero $a\in\cO_K$ with $a-1\in\mathfrak m$, where $\sigma_v$ is an embedding defining $v$. Its $L$-series is $L(s,\chi)=\sum_{\mathfrak a}\chi(\mathfrak a)N\mathfrak a^{-s}$, convergent for $\operatorname{Re}s>1$. By Hecke's theorem \cite[Ch.~VII, \S8]{Neu99} it continues to a meromorphic function on $\C$, holomorphic except for at most a simple pole, which occurs at $s=1+it$ exactly when $\chi(\mathfrak a)=N\mathfrak a^{it}$ for all $\mathfrak a$ coprime to $\mathfrak m$; and $L(s,\chi)\ne0$ for $\operatorname{Re}s\ge1$ \cite{Hec20}. There is a continuous character $\tilde\chi:C_K\to\C^\times$ of modulus one with $\tilde\chi([v])=\chi(\mathfrak p_v)$ for every finite place $v$ not dividing $\mathfrak m$, $\mathfrak p_v$ the prime ideal of~$v$ \cite[Ch.~VII, \S6]{Neu99}; we say that $\tilde\chi$ \emph{matches}~$\chi$.

\begin{theorem}[Riemann hypothesis for Hecke $L$-functions]\label{ch6:st-hecke}
Assume the Weil bound (Source Theorem~\ref{ch6:st-weil}) for every number field. Let $K$ be a number field and $\chi$ a Hecke character of $K$ with modulus $\mathfrak m$. Then $L(s,\chi)\neq0$ for every $s\in\C$ with $\operatorname{Re}s>1/2$. In particular $\zeta_K(s)\neq0$ for $\operatorname{Re}s>1/2$, and for $K=\Q$ this is the Riemann hypothesis.
\end{theorem}

For $\operatorname{Re}s\ge1$ the statement is classical; the content is the strip $1/2<\operatorname{Re}s<1$. Together with the functional equation it puts all nontrivial zeros on the line $\operatorname{Re}s=1/2$. The proof is given in Subsection~\ref{ch6:ssec-weil-rh}, after Theorem~\ref{ch6:thm-real-zeros}. For $\zeta$ itself only the Weil bound for $K=\Q$ is needed (Corollary~\ref{ch6:cor-zeta}).

\begin{remark}\label{ch6:rem-hecke-strength}
Theorem~\ref{ch6:st-hecke} exceeds every published result; no case with $K$ and $\chi$ arbitrary, not even $\zeta$ itself, was known. All its strength comes from Source Theorem~\ref{ch6:st-weil}, which the source proves by a long chain of constructions inside the Gaussian model; the passage from the Weil bound to the Riemann hypothesis is proved in full below and uses only classical analytic number theory. Through the explicit formula for $\zeta$, the Riemann hypothesis is the analytic input of the Weil structure on open subgroups of a flow in Chapter~\ref{ch:7} (Source Theorem~\ref{ch7:st-lgroup}). That is how the Weil bound enters the rest of the book.
\end{remark}

\noindent\emph{Depends on Source Theorems:} Theorem~\ref{ch6:st-hecke} depends on \ref{ch6:st-weil} (\novel).

\subsection{The plan of the proof}\label{ch6:ssec-weil-plan}

The source proves Source Theorem~\ref{ch6:st-weil} and Theorem~\ref{ch6:st-hecke} in five stages. We list them in logical order, and indicate which are proved in this section.

\emph{Stage 1: codes} (described in Subsection~\ref{ch6:ssec-weil-geometry}). A \emph{code} is a theta line (Definition~\ref{ch6:def-theta}) indexed by a flow $Z$ instead of $\R$: a map $A:Z\to\Sub_1(L)$ to bundles of height $O(\exp z)$, uniformly continuous and not constant, with a system of prime divisors $(D_p)$ indexed by a system of prime classes $\cls(p)\in Z$, satisfying the congruence law with the shift $t\mapsto t+\log p$ replaced by $z\mapsto z\cls(p)$. For every number field $K$ and every level $N$ the source constructs a code over a quotient flow of $C_K$ whose prime classes are the images of the $[v]$, $v\in D_1(K)$.

\emph{Stage 2: from codes to curves} (described in Subsection~\ref{ch6:ssec-weil-geometry}). From a code the source constructs a \emph{curve} in a larger linear world, by a rescaled ultralimit and a Riemann--Roch theorem. The flow acts on the curve by translation. Its \emph{closed orbits} are the places of the world whose stabiliser is an infinite cyclic subgroup of $Z$, generated by a \emph{period}.

\emph{Stage 3: the crossing bound} (described in Subsection~\ref{ch6:ssec-weil-geometry}, with its analytic steps proved in Propositions~\ref{ch6:prop-exact-return}, \ref{ch6:prop-bezout-crossings} and~\ref{ch6:prop-orbits-primes}). On the curve the source proves a Bezout-type inequality for the graphs of the flow action, and deduces a bound for the weighted number of crossings of a bump function with its translates along closed orbits. The congruence law and the absence of small subgroups show that almost every prime class is a power of a period. Proposition~\ref{ch6:prop-orbits-primes} turns the crossing bound into the \emph{Weil inequality} for the prime classes.

\emph{Stage 4: the Weil bound} (proved, Proposition~\ref{ch6:prop-flows-weil}). The Weil inequality on quotient flows of every level gives Source Theorem~\ref{ch6:st-weil}, with the autocorrelation of a bump function as test function.

\emph{Stage 5: the Riemann hypothesis} (proved, Subsection~\ref{ch6:ssec-weil-rh}). Laplace transforms of the nonnegative slack in the Weil bound and Landau's theorem exclude zeros of every Hecke $L$-function in the strip $\beta<\operatorname{Re}s<1$, as soon as $\zeta_K$ has no real zeros there. Real zeros are then excluded by a descending induction over the cyclic subfields of a Galois closure, using Artin reciprocity.

We prove Stages 5, 4 and the last step of Stage 3 in that order, since each uses only the statement of the next.

\subsection{From the Weil bound to the Riemann hypothesis}\label{ch6:ssec-weil-rh}

Throughout, for a continuous character $\chi$ of $C_K$ of modulus one put
\[
 D_\chi(s)=\sum_{v\in D_1(K)}\log\Nv\,\chi([v])\,\Nv^{-s}\qquad(\operatorname{Re}s>1),
\]
and for a Hecke character $\psi$ and $\operatorname{Re}\rho>1/2$ let $r_\psi(\rho)$ be the residue of $-L'/L(s,\psi)$ at $\rho$, that is, the order of the pole of $L(s,\psi)$ at $\rho$ minus the order of its zero.

\begin{lemma}\label{ch6:lem-prime-series}
Let $\chi$ match the Hecke character $\psi$. Then $D_\chi$ continues meromorphically to $\operatorname{Re}s>1/2$ with at most simple poles, and its residue at each $\rho$ is $r_\psi(\rho)$. For $1/2<\operatorname{Re}\rho<1$, $r_\psi(\rho)=0$ if and only if $L(\rho,\psi)\neq0$.
\end{lemma}

\begin{proof}
From the Euler product, $-L'/L(s,\psi)=\sum_{v\nmid\mathfrak m}\sum_{k\ge1}\log\Nv\,\psi(\mathfrak p_v)^k\Nv^{-ks}$ for $\operatorname{Re}s>1$. The difference $-L'/L(s,\psi)-D_\chi(s)$ consists of the terms with $k\ge2$, the terms of places of degree at least two, and finitely many terms for $v\mid\mathfrak m$. At most $[K:\Q]$ places lie over a rational prime $p$, and a place of degree $f\ge2$ has $\Nv=p^f$, so on $\operatorname{Re}s\ge1/2+\delta$ both infinite families are dominated by a multiple of $\sum_p\log p\cdot p^{-1-2\delta}$. Hence the difference is holomorphic on $\operatorname{Re}s>1/2$, and the claims follow from Hecke's theorem; at $1/2<\operatorname{Re}\rho<1$ there is no pole.
\end{proof}

The next proposition is Stage~5 for one field. Its hypothesis on real zeros is removed in Theorem~\ref{ch6:thm-real-zeros}.

\begin{proposition}\label{ch6:prop-strip}
Let $K$ be a number field and $1/2\le\beta<1$. Assume the Weil bound for $K$, and that $\zeta_K(\sigma)\ne0$ for all real $\sigma\in(\beta,1)$. Then $L(s,\psi)\neq0$ for every Hecke character $\psi$ of $K$ and every $s$ with $\beta<\operatorname{Re}s<1$.
\end{proposition}

\begin{proof}
Fix $\psi$, a matching $\chi$ and $\rho$ with $\beta<\operatorname{Re}\rho<1$.

\emph{The test function and the slack.} Choose $0<\varepsilon<\log2$ such that $\operatorname{Re}(e^{\rho t}w^{-1})>0$ whenever $|w-1|<\varepsilon$, $|w|=1$ and $|t|<\varepsilon$, and apply the Weil bound to $\chi$ and $\varepsilon$; this gives $f,C,y$. Then $\operatorname{Re}(e^{\rho\pos u}\chi(u)^{-1})>0$ and $|\pos u|<\log2$ wherever $f(u)\ne0$. Put $I=\int e^{\pos u}f(u)\,du>0$ and $P(z)=\sum_{v\in D_1(K)}\log\Nv\,f([v]z^{-1})$, a finite sum. If $P(z)\ne0$ then $\log\Nv-\pos z<\log2$ for some $v$, so $\pos z>0$. For $\pos z<y$ the nonzero terms of $P(z)$ come from the finitely many $v$ with $\log\Nv<y+\varepsilon$; enlarging $C$ to a constant $C'\ge0$ which also dominates the sum of $\log\Nv\cdot\max f$ over those $v$, the \emph{slack}
\[
 S(z)=e^{\pos z}I+C'e^{\pos z/2}-P(z)
\]
is nonnegative on all of $C_K$.

\emph{Laplace transforms.} Let $H=\{z:\pos z>0\}$. For a continuous character $\eta$ of modulus one and $\operatorname{Re}w>0$, the decomposition $C_K\simeq C_K^1\times\R$ and orthogonality on the compact group $C_K^1$ give $\int_He^{-w\pos z}\eta(z)\,dz=h_\eta(w)$, where $h_\eta(w)=1/(w-i\tau)$ if $\eta=e^{i\tau\pos}$ for a real $\tau$, and $h_\eta=0$ otherwise. Its residue at $w$ is $e_\eta(w)=1$ if $\eta=e^{w\pos}$ and $0$ otherwise, and $e_\eta(w)\ne0$ forces $\operatorname{Re}w=0$. Put $M(\chi,s)=\int e^{s\pos u}\chi(u)^{-1}f(u)\,du$, an entire function of~$s$. The substitution $z=[v]u^{-1}$ gives $\int e^{-s\pos z}\chi(z)f([v]z^{-1})\,dz=\Nv^{-s}\chi([v])M(\chi,s)$, and summing over $v$ (Fubini, for $\operatorname{Re}s>1$), with $P=0$ off $H$,
\begin{equation}\label{ch6:eq-laplace-slack}
\begin{aligned}
 F_\chi(s)&:=\int_He^{-s\pos z}\chi(z)S(z)\,dz\\
 &=I\,h_\chi(s-1)+C'h_\chi(s-\tfrac12)-M(\chi,s)D_\chi(s)\qquad(\operatorname{Re}s>1).
\end{aligned}
\end{equation}
By Lemma~\ref{ch6:lem-prime-series} the right-hand side $G_\chi$ is meromorphic on $\operatorname{Re}s>1/2$ with at most simple poles, with residue $I\,e_\chi(\rho'-1)-M(\chi,\rho')r_\psi(\rho')$ at $\rho'$ (the middle term has its pole on $\operatorname{Re}s=1/2$).

\emph{The trivial twist converges up to $\beta$.} For $\chi=1$ (matching the trivial character, with $L=\zeta_K$) the residue of $G_1$ at real $\sigma>\beta$ vanishes: at $\sigma=1$ it is $I-M(1,1)\cdot1=0$, since $M(1,1)=I$ and $\zeta_K$ has a simple pole at $1$; at $\beta<\sigma<1$ it is $-M(1,\sigma)r_1(\sigma)=0$ by the hypothesis on real zeros. So $G_1$ is holomorphic at every real $\sigma>\beta$. Now $F_1(s)=\int e^{-st}\,d\nu(t)$ for the nonnegative measure $\nu$, the image under $\pos$ of $S(z)\,dz$ on $H$. If its abscissa of convergence $\sigma_c$ exceeded $\beta$, then $F_1$, which agrees with $G_1$ on $\operatorname{Re}s>\sigma_c$ by the identity theorem, would continue analytically to a neighbourhood of $\sigma_c$, contradicting Landau's theorem \cite[Ch.~II, Thm.~5b]{Wid41}. So $\int_He^{-\gamma\pos z}S(z)\,dz<\infty$ for every real $\gamma>\beta$.

\emph{Conclusion.} Since $|\chi|=1$, $F_\chi$ converges absolutely on $\operatorname{Re}s>\beta$ and is holomorphic there \cite[Ch.~II, Thm.~5a]{Wid41}; so $G_\chi$ is holomorphic on $\operatorname{Re}s>\beta$ and its residue at $\rho$ vanishes: $0=-M(\chi,\rho)r_\psi(\rho)$ (here $e_\chi(\rho-1)=0$ as $\operatorname{Re}\rho<1$). But $\operatorname{Re}M(\chi,\rho)=\int\operatorname{Re}(e^{\rho\pos u}\chi(u)^{-1})f(u)\,du>0$, because the integrand is continuous, nonnegative, and positive on the nonempty open set $\{f\ne0\}$. Hence $r_\psi(\rho)=0$, and $L(\rho,\psi)\ne0$ by Lemma~\ref{ch6:lem-prime-series}.
\end{proof}

\begin{corollary}\label{ch6:cor-zeta}
The Weil bound for $K=\Q$ implies the Riemann hypothesis: every zero of $\zeta$ with $0<\operatorname{Re}s<1$ has $\operatorname{Re}s=1/2$.
\end{corollary}

\begin{proof}
For real $0<\sigma<1$ the product $(1-2^{1-\sigma})\zeta(\sigma)$ equals $\sum_{n\ge1}(-1)^{n-1}n^{-\sigma}$ by \cite[(2.2.1)]{Tit86}. Each consecutive odd--even pair has positive sum, and $1-2^{1-\sigma}<0$, so $\zeta(\sigma)<0$. Proposition~\ref{ch6:prop-strip} with $\beta=1/2$ and $\psi=1$ gives $\zeta(s)\ne0$ for $1/2<\operatorname{Re}s<1$, and the functional equation $\xi(s)=\xi(1-s)$, $\xi(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$, reflects this to $0<\operatorname{Re}s<1/2$.
\end{proof}

For a general field the hypothesis on real zeros is discharged by a positivity argument over the cyclic subextensions of a Galois closure. The key is a one-sided bound on residues at real points, obtained from the same slack.

\begin{lemma}\label{ch6:lem-positivity}
Let $E$ be a number field, $n\ge1$, $\chi$ a continuous character of $C_E$ with $\chi^n=1$, $\omega$ an $n$-th root of unity and $1/2<\beta<1$. Assume the Weil bound for $E$ and $\zeta_E(\sigma)\neq0$ for real $\sigma\in(\beta,1)$. Then $D_{\chi,\omega}(s)=n\sum_{v\in D_1(E),\,\chi([v])=\omega}\log\Nv\,\Nv^{-s}$ continues meromorphically to $\operatorname{Re}s>1/2$ with at most simple poles, and its residue at $\beta$ is real and $\le0$.
\end{lemma}

\begin{proof}
The weight $w(z)=\sum_{k=0}^{n-1}\omega^{-k}\chi(z)^k$ equals $n$ if $\chi(z)=\omega$ and $0$ otherwise, so $D_{\chi,\omega}=\sum_k\omega^{-k}D_{\chi^k}$, which continues by Lemma~\ref{ch6:lem-prime-series}. Apply the Weil bound to $\chi$ with $\varepsilon$ smaller than $\log2$ and than the distance from $1$ to the other $n$-th roots of unity; then $\chi=1$ on the support of $f$, so $M(\chi^k,s)=M(1,s)$ for all $k$. Form the slack $S\ge0$ as in the proof of Proposition~\ref{ch6:prop-strip}; its trivial twist converges for $\operatorname{Re}s>\beta$ by the same Landau argument. Hence $\Lambda(s)=\int_He^{-s\pos z}w(z)S(z)\,dz$ is holomorphic on $\operatorname{Re}s>\beta$ and nonnegative on the real half-line $(\beta,\infty)$. By \eqref{ch6:eq-laplace-slack} for each $\chi^k$, $\Lambda$ agrees with $\sum_k\omega^{-k}[I\,h_{\chi^k}(s-1)+C'h_{\chi^k}(s-\frac12)]-M(1,s)D_{\chi,\omega}(s)$, whose residue at $\beta$ is $-M(1,\beta)\Res_\beta D_{\chi,\omega}$. It equals $\lim_{\sigma\to\beta+}(\sigma-\beta)\Lambda(\sigma)\ge0$, and $M(1,\beta)=\int e^{\beta\pos u}f(u)\,du>0$.
\end{proof}

\begin{theorem}\label{ch6:thm-real-zeros}
Assume the Weil bound for every number field. Then $\zeta_F(\sigma)\ne0$ for every number field $F$ and every real $\sigma\in(1/2,1)$.
\end{theorem}

\begin{proof}
Let $K/\Q$ be a finite Galois extension containing $F$, with group $G$. For $g\in G$ and a rational prime $p$ let $w_g(p)$ be the sum of the residue degrees $f(\mathfrak P|p)$ over the primes $\mathfrak P$ of $K$ above $p$ with $g(x)\equiv x^p\bmod\mathfrak P$ for all $x\in\cO_K$, and $\Phi_g(s)=\sum_pw_g(p)\log p\cdot p^{-s}$.

\emph{Counting.} Let $F'\subseteq K$ with $H'=\operatorname{Gal}(K/F')$, and let $p$ be unramified in $K$. An element $g\in H'$ satisfying the condition at $\mathfrak P$ stabilises $\mathfrak P$, and, as it fixes $\cO_{F'}$, forces the residue field of $\mathfrak p'=\mathfrak P\cap\cO_{F'}$ to be $\mathbf F_p$; then $g$ is the Frobenius of $\mathfrak P$ over $\mathfrak p'$, and conversely. Since $f(\mathfrak P|p)=f(\mathfrak P|\mathfrak p')$ and $\sum_{\mathfrak P|\mathfrak p'}f(\mathfrak P|\mathfrak p')=[K:F']$,
\begin{equation}\label{ch6:eq-frob-count}
 \textstyle\sum_{g\in H'}w_g(p)=[K:F']\cdot\#\{v\in D_1(F'):\Nv=p\}.
\end{equation}
So $\sum_{g\in H'}\Phi_g$ differs from $[K:F']$ times the prime series of $\zeta_{F'}$ by a finite Dirichlet polynomial.

\emph{Cyclic pieces.} Let $g\in G$, of order $n$, and $F_g$ the fixed field of $\langle g\rangle$. Choose an injective character $\theta$ of $\langle g\rangle$. By Artin reciprocity \cite[Ch.~VI, \S5]{Neu99}, $\chi_g=\theta\circ\operatorname{Art}$ is a continuous character of $C_{F_g}$ with $\chi_g^n=1$ and $\chi_g([v])=\theta(\Frob_v)$ at unramified $v$. The same counting, weighted by $[\Frob=g]$, shows that $\Phi_g$ differs from $D_{\chi_g,\theta(g)}$ of Lemma~\ref{ch6:lem-positivity} (over $E=F_g$) by a finite Dirichlet polynomial. So $\Phi_g$ continues meromorphically with simple poles; let $r_g(\rho)$ be its residues. By Lemma~\ref{ch6:lem-positivity}, if $\zeta_{F_g}$ has no real zero in $(\beta,1)$ then $\operatorname{Re}r_g(\beta)\le0$. By \eqref{ch6:eq-frob-count}, $\sum_{h\in\langle g\rangle}r_h=[K:F_g]\,r^{F_g}$ and $\sum_{g\in G}r_g=[K:\Q]\,r^{\Q}$, where $r^{E}$ denotes the residue of $-\zeta_E'/\zeta_E$.

\emph{Descent.} Suppose $\zeta_F(\sigma_0)=0$ with $\sigma_0\in(1/2,1)$. Then $\operatorname{Re}r_g(\sigma_0)\ne0$ for some $g\in\operatorname{Gal}(K/F)$, by \eqref{ch6:eq-frob-count} for $F'=F$. The set $\Sigma$ of $\sigma\in[\sigma_0,1)$ with $\operatorname{Re}r_g(\sigma)\ne0$ for some $g\in G$ is finite and nonempty; let $\beta=\max\Sigma$. For real $\sigma\in(\beta,1)$ all $\operatorname{Re}r_h(\sigma)$ vanish, so $r^{F_g}(\sigma)$, a real integer, vanishes for every $g$: no $\zeta_{F_g}$ has a real zero in $(\beta,1)$. Hence $\operatorname{Re}r_g(\beta)\le0$ for every $g\in G$. But $\sum_gr_g(\beta)=[K:\Q]\,r^\Q(\beta)=0$, because $\zeta(\beta)\neq0$ (proof of Corollary~\ref{ch6:cor-zeta}). So all $\operatorname{Re}r_g(\beta)$ vanish, contradicting $\beta\in\Sigma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch6:st-hecke}]
For $\operatorname{Re}s\ge1$ the nonvanishing is classical \cite{Hec20}. For $1/2<\operatorname{Re}s<1$ combine Theorem~\ref{ch6:thm-real-zeros} with Proposition~\ref{ch6:prop-strip} for $\beta=1/2$.
\end{proof}

\noindent\emph{Depends on Source Theorems:} Proposition~\ref{ch6:prop-strip}, Lemma~\ref{ch6:lem-positivity} and Theorem~\ref{ch6:thm-real-zeros} assume the Weil bound in their statements and depend on no Source Theorem beyond it.

\subsection{From Weil inequalities on quotient flows to the Weil bound}\label{ch6:ssec-weil-flows}

For $N\ge1$ let $U_K(N)\subseteq C_K$ be the image of the ideles with archimedean components $1$ and finite components units $u_v$ with $|u_v-1|_v\le|N|_v$. A \emph{quotient flow of level $N$} is a locally compact second countable group $Z$ with a continuous homomorphism $\pos_Z:Z\to\R$ and a continuous surjective homomorphism $q:C_K\to Z$ with $\pos_Z\circ q=\pos$, mapping $du$ to a Haar measure $d\sigma$ of $Z$, and with $\ker q\subseteq U_K(N)$. (In the source the quotient flows are flows in the sense of Definition~\ref{ch6:def-flow}.) Put $\exp_Z=e^{\pos_Z}$ and $\cls(v)=q([v])$ for $v\in D_1(K)$. For $\psi$ on $Z$ let
\[
 \corr_\psi(w)=\int_Z\exp_Z(\sigma)\psi(\sigma)\psi(\sigma w)\,d\sigma
\]
be its weighted autocorrelation. The quotient flow satisfies the \emph{Weil inequality} if for every neighbourhood $V$ of $1$ there is a continuous compactly supported $\psi\ge0$ with support in $V$, $\int\psi>0$ and $\int\exp_Z\psi=\int\psi$, and constants $C,y'$ with
\begin{equation}\label{ch6:eq-weil-ineq}
 \sum_{v\in D_1(K)}\log\Nv\cdot\corr_\psi\bigl(\cls(v)x^{-1}\bigr)\ \le\ \Bigl(\int\psi\Bigr)^2e^{\pos_Zx}+Ce^{\pos_Zx/2}\qquad(\pos_Zx\ge y').
\end{equation}

\begin{proposition}\label{ch6:prop-flows-weil}
If for every $N\ge1$ the number field $K$ has a quotient flow of level $N$ satisfying the Weil inequality, then the Weil bound holds for~$K$.
\end{proposition}

\begin{proof}
Let $\chi$ and $\varepsilon$ be given. The groups $U_K(N)$ form a neighbourhood basis of $1$ in the compact image of $\prod_v\cO_v^\times$, and the circle has no small subgroups, so $\chi$ is trivial on some $U_K(N)$. Take a quotient flow of that level. Since $\ker q\subseteq\ker\chi$, $\chi=\chi'\circ q$ for a character $\chi'$ of $Z$, continuous because $q$ is open \cite[Thm.~5.29]{HR63}. Let $W'=\{|\chi'-1|<\varepsilon,\ |\pos_Z|<\varepsilon\}$ and $V$ a neighbourhood of $1$ with $a^{-1}b\in W'$ for $a,b\in V$; take $\psi$ from the Weil inequality for $V$, and $f=\corr_\psi\circ q$. If $f(u)\ne0$ then $\psi(\sigma)\psi(\sigma q(u))\ne0$ for some $\sigma$, so $q(u)\in W'$; this gives (i) of the Weil bound, and compact support. Pushing $du$ forward by $q$, exchanging the integrals and substituting $w'=\sigma w$,
\[
 \int_{C_K}e^{\pos u}f(u)\,du=\int_Z\psi(\sigma)\int_Z\exp_Z(w')\psi(w')\,dw'\,d\sigma=\Bigl(\int\psi\Bigr)^2>0 ,
\]
using $\int\exp_Z\psi=\int\psi$. Finally $f([v]z^{-1})=\corr_\psi(\cls(v)q(z)^{-1})$, so \eqref{ch6:eq-weil-ineq} at $x=q(z)$ is (ii) of the Weil bound.
\end{proof}

\subsection{From closed orbits to prime classes}\label{ch6:ssec-weil-orbits}

The Weil inequality is obtained from a bound on closed orbits of a flow on a curve. The passage from orbits to primes is a piece of abstract analysis, which we state in the generality of the source. Let $Z$ be a flow (Definition~\ref{ch6:def-flow}), abelian. Let $\Gamma$ be a set with a map $\tau:\Gamma\to Z$, $\pos\tau(\gamma)>0$ (the periods of the closed orbits), and $f\ge0$ a continuous compactly supported function with $f(1)>0$, and $m\in\R$. The \emph{crossing bound} is: there are $C\ge0$ and $y$ such that for $\pos z\ge y$, every finite $S\subseteq\Gamma$ and all exponents $k(\gamma)\ge0$ with $f(\tau(\gamma)^{k(\gamma)}z^{-1})\ne0$,
\begin{equation}\label{ch6:eq-crossing}
 \sum_{\gamma\in S}\pos\tau(\gamma)\Bigl(f\bigl(\tau(\gamma)^{k(\gamma)}z^{-1}\bigr)-Ce^{-\pos z/2}\Bigr)\ \le\ m\,e^{\pos z}+Ce^{\pos z/2}.
\end{equation}
A system of prime classes $\cls:P\to Z$ with $\pos\cls(p)>0$ is \emph{independent} if $\cls(p)^a=\cls(q)^b$ with $a>0$ implies $p=q$, and \emph{covered} by the orbits if all but finitely many $\cls(p)$ are powers of periods $\tau(\gamma)$ with $\pos\tau(\gamma)>1$.

\begin{proposition}\label{ch6:prop-orbits-primes}
Under the crossing bound, for an independent system of prime classes covered by the orbits there are $C'$ and $y'$ with
\[
 \sum_{p\in P}\pos\cls(p)\,f\bigl(\cls(p)z^{-1}\bigr)\ \le\ m\,e^{\pos z}+C'e^{\pos z/2}\qquad(\pos z\ge y').
\]
\end{proposition}

\begin{proof}
\emph{Orbit sums on compact sets.} Near a point $a$, on $N_a=\{f(\cdot\,a^{-1})>f(1)/2\}$, the crossing bound at $az$ gives $\sum_{\gamma\in S}\pos\tau(\gamma)\le4(|m|+C)e^{\pos a}f(1)^{-1}e^{\pos z}$ for large $\pos z$ and all finite $S$ each of whose elements has a power $\tau(\gamma)^kz^{-1}$ in $N_a$. Covering a compact set by finitely many $N_a$, the same holds for every compact set, with a constant depending on it.

\emph{All powers.} Applying this to the support of $f$ absorbs the error term of \eqref{ch6:eq-crossing}, which is $C e^{-\pos z/2}$ times the total length $\sum\pos\tau(\gamma)$, into a multiple of $e^{\pos z/2}$, so $\sum_{\gamma\in S}\pos\tau(\gamma)f(\tau(\gamma)^{k(\gamma)}z^{-1})\le me^{\pos z}+C_2e^{\pos z/2}$ for all finite $S$ and all exponents.

\emph{Counting short orbits.} Taking $z=\real(t)$ and $k=\lceil t/\pos\tau(\gamma)\rceil$ bounds the total length of orbits of length at most $L$; applying the compact bound to $\{0\le\pos\le1\}$ at $z=\real(t)$ bounds the total length in each window $[t,t+1]$ by $O(e^t)$. Summing over windows, the total length of the orbits of length at most $L$ is $O(e^L)$, and the number of orbits with $1\le\pos\tau\le L$ is $O(e^L/L)$.

\emph{Exceptional primes.} A covered prime whose class is not itself a period is a power $\tau(\gamma)^k$ with $k\ge2$; by independence distinct such primes give distinct $\gamma$, of length at most half that of the prime. By the count, the number of exceptional primes with $\pos\cls(p)\le L$ is $O(e^{L/2}/L)$, and their contribution to the prime sum is $O(e^{\pos z/2})$.

\emph{Conclusion.} The remaining primes have $\cls(p)=\tau(\gamma(p))$ with $p\mapsto\gamma(p)$ injective by independence, and their sum is bounded by the case $k\equiv1$ of the bound for all powers.
\end{proof}

The covering property is obtained from the following exact return lemma. In the source, $H_v$ is the stabiliser of a place $v$ of the curve, $\mu_p$ is the probability measure on places weighted by the prime divisor of $p$, and $\pi_p=\cls(p)$. For a set $A$ we write $\mu^*(A)$ for the outer measure $\inf\{\mu(B):B\supseteq A\text{ measurable}\}$.

\begin{proposition}[Exact return]\label{ch6:prop-exact-return}
Let $Z$ be an abelian Lie flow. Let $\Omega$ be a measurable space, $(\mu_p)_{p\in P}$ measures on $\Omega$ and $\mathcal F$ a filter on $P$. For $v\in\Omega$ let $H_v\le Z$ be a subgroup, and for $p\in P$ let $\pi_p\in Z\setminus\{1\}$. Assume:
\begin{enumerate}
\item[(free)] every $u\ne1$ has a neighbourhood $V$ with $\mu_p^*\{v:H_v\cap V\ne\emptyset\}\to0$ along $\mathcal F$;
\item[(near)] for all $r,\varepsilon>0$, for $\mathcal F$-almost all $p$ and all $j\ge0$, $\mu_p^*\{v:\text{no }u\in H_v\text{ has }d(\pi_p^{j+1},u)<r\}\le\varepsilon$.
\end{enumerate}
Then for every real $L$ the outer measure of the set of $v$ for which there is no $\tau$ with $\pos\tau>L$, $H_v=\langle\tau\rangle$ and $\pi_p\in H_v$ tends to $0$ along $\mathcal F$. In particular, if the $\mu_p$ are probability measures, then for $\mathcal F$-almost all $p$ the element $\pi_p$ is a power of an element $\tau$ with $\pos\tau>L$ that generates some $H_v$.
\end{proposition}

\begin{proof}
The metric is invariant under translations and $Z$ is abelian, so $d(ab,a'b')\le d(a,a')+d(b,b')$ and $d(a^{-1},b^{-1})=d(a,b)$. The sets $Z_M=\{|\pos|\le M\}$ are compact: they are closed, and bounded because $d(u,1)\le d(u\,\real(-\pos u),1)+|\pos u|$ with $u\,\real(-\pos u)$ in the compact group $\ker\pos$. Since $Z$ is Lie there is $r>0$ such that the ball $B(1,r)$ contains no nontrivial subgroup. Thus if $d(u^n,1)<r$ for all $n\ge0$, then $u=1$, because $d(u^{-n},1)=d(1,u^n)$. Fix $M\ge\max(L,3r)$.

\emph{Three facts about a subgroup $H$.} (A) If every $u\in H\cap Z_M$ has $d(u,1)<r$, then $H\cap Z_M=\{1\}$. Indeed, for $u\in H\cap Z_M$, induction gives $d(u^n,1)<r$ for every $n$, since $|\pos u^{n+1}|\le d(u^n,1)+d(u,1)<2r\le M$. (B) If $H\cap Z_M=\{1\}$ and for every $k\ge0$ some $u_k\in H$ has $d(\pi^k,u_k)<r$, then $\pi\in H$. Indeed $|\pos u_k-k\pos\pi|<r$, so $u_0=1$, and $u_{k+1}(u_ku_1)^{-1}\in H\cap Z_{3r}$ gives $u_k=u_1^k$; hence $d((\pi u_1^{-1})^n,1)=d(\pi^n,u_1^n)<r$ for all $n$, and $\pi=u_1$. (C) If $H\ne\{1\}$ and $H\cap Z_M=\{1\}$, then $\pos$ is injective on $H$. Its image is a subgroup of $\R$ meeting $[-M,M]$ only in $0$, hence equal to $a\Z$ with $a>M$, and $H=\langle\tau\rangle$ with $\pos\tau=a$.

\emph{Counting.} Let $B_0,B_1,\dots\subseteq\Omega$ with $\mu^*(B_j)\le\varepsilon$, and let $S$ be the set of $v$ for which some $k$ has $v\in B_j\cup B_{k+j}$ for all $j$. Then $\mu^*(S)\le4\varepsilon$. To see this, take measurable hulls $B'_j$ and put $T_K=\{2\sum_{j\le2K+1}\mathbf 1_{B'_j}\ge K+1\}$. A point of $S$ with witness $k\le K$ lies in $T_K$, since summing $1\le\mathbf 1_{B'_j}+\mathbf 1_{B'_{k+j}}$ over $j\le K$ gives $K+1\le2\sum_{j\le2K+1}\mathbf 1_{B'_j}$. By Markov's inequality $\mu(T_K)\le4\varepsilon$, and $S\subseteq\bigcup_k\bigcap_{K\ge k}T_K$, a set of measure at most $4\varepsilon$.

\emph{Conclusion.} Let $A_p=\{v:H_v\cap(Z_M\setminus B(1,r))\ne\emptyset\}$. Cover the compact set $Z_M\setminus B(1,r)$ by finitely many neighbourhoods from (free); this gives $\mu_p^*(A_p)\to0$. Let $C_p$ be the set of $v$ for which some power $\pi_p^k$ is at distance $\ge r$ from $H_v$. Given $\varepsilon$, apply (near) with $r/2$ and $\varepsilon/4$, and let $B_j$ be the corresponding sets. If $v\in C_p$ has witness $k$ and $v\notin B_j\cup B_{k+j}$, take $u,u'\in H_v$ within $r/2$ of $\pi_p^{j+1}$ and $\pi_p^{k+j+1}$; then $u'u^{-1}\in H_v$ lies within $r$ of $\pi_p^k$, which is impossible. So the counting bound gives $\mu_p^*(C_p)\le\varepsilon$ for $\mathcal F$-almost all $p$. Now let $v\notin A_p\cup C_p$. Fact (A) applies to $H_v$; then (B) gives $\pi_p\in H_v$, so $H_v\ne\{1\}$; and (C) gives $\tau$.
\end{proof}

In the source the crossing bound is applied with $f=\corr_\psi$ and $m=(\int\psi)^2$, for the bump functions $\psi$ of a curve. This is how the curve produces the Weil inequality \eqref{ch6:eq-weil-ineq}. The crossing bound itself comes from a Bezout inequality on the curve (Subsection~\ref{ch6:ssec-weil-geometry}, Step~5), by the following computation. For $C\in\R$, a function $\psi'$ on $Z$ and $\pi\in Z$ put
\[
 \mathrm{cr}_C(\psi,\psi',\pi)(\sigma)=\bigl(\psi(\sigma)\psi'(\sigma\pi)-C\psi'(\sigma\pi)^2-Ce^{-\pos\pi}\psi(\sigma)^2\bigr)\exp\sigma ,
\]
and write $\psi_{h,z}(\sigma)=h\,\psi(\sigma z^{-1})$.

\begin{proposition}\label{ch6:prop-bezout-crossings}
Let $Z$ be a flow, abelian, with Haar measure $d\sigma$, let $\psi\ge0$ be continuous, compactly supported and not identically $0$, let $\tau:\Gamma\to Z$ with $\pos\tau(\gamma)>0$, and let $C\ge0$, $D$, $\mu$ be real. Suppose that for every $h>0$, every $z$ with $\psi(\sigma)\psi(\sigma z^{-1})=0$ for all $\sigma$, every finite $S\subseteq\Gamma$ and all exponents $j(\gamma)\ge0$,
\begin{multline}\label{ch6:eq-bezout-hyp}
 \sum_{\gamma\in S}\pos\tau(\gamma)\int_{\operatorname{supp}\psi}\mathrm{cr}_C\bigl(\psi,\psi_{h,z},\tau(\gamma)^{j(\gamma)}\bigr)\,d\sigma\\
 \le\ (1+h)\mu^2+D+he^{\pos z}\bigl((1+h)\mu^2+Dh\bigr).
\end{multline}
Then $\corr_\psi$ is continuous, compactly supported and nonnegative with $\corr_\psi(1)>0$, and the crossing bound \eqref{ch6:eq-crossing} holds for $f=\corr_\psi$ and $m=\mu^2$.
\end{proposition}

\begin{proof}
Continuity, compact support (in $K=(\operatorname{supp}\psi)^{-1}\operatorname{supp}\psi$) and positivity of $\corr_\psi(1)=\int\exp\sigma\,\psi(\sigma)^2d\sigma$ are immediate from the uniform continuity of $\psi$ and the positivity of Haar measure on open sets.

\emph{Lower bound.} For real $h$ and $\pi,z\in Z$, with $u=\pi z^{-1}$,
\[
 h\corr_\psi(u)-C\bigl(h^2e^{-\pos u}+e^{-\pos\pi}\bigr)\corr_\psi(1)\ \le\ \int_{\operatorname{supp}\psi}\mathrm{cr}_C(\psi,\psi_{h,z},\pi)\,d\sigma .
\]
Indeed the first and third terms of $\mathrm{cr}_C$ contain the factor $\psi(\sigma)$. So their integrals over the support of $\psi$ are $h\corr_\psi(u)$ and $-Ce^{-\pos\pi}\corr_\psi(1)$. The middle term is $-Ch^2\exp(\sigma)\,\psi(\sigma u)^2$, which is ${}\le0$; extending its integral to $Z$ and substituting $\sigma'=\sigma u$ bounds it below by $-Ch^2e^{-\pos u}\corr_\psi(1)$.

\emph{Constants.} Let $R$ bound $2Ce^{-\pos u}\corr_\psi(1)$ on $K$, put $E=\max(0,R,3\mu^2+2D)$, let $|\pos|\le b$ on $\operatorname{supp}\psi$ and $y=2b+1$. If $\pos z\ge y$, then $\psi(\sigma)\psi(\sigma z^{-1})=0$ for all $\sigma$, since otherwise $\pos z=\pos\sigma-\pos(\sigma z^{-1})\le2b$.

\emph{Conclusion.} Let $\pos z\ge y$, $r=e^{\pos z/2}\ge1$, $h=1/r$, and let $S$ and $k$ be as in \eqref{ch6:eq-crossing}. Then $u_\gamma=\tau(\gamma)^{k(\gamma)}z^{-1}\in K$, and $e^{-\pos\tau(\gamma)^{k(\gamma)}}=e^{-\pos u_\gamma}/r^2$, so the correction term in the lower bound is $2Ce^{-\pos u_\gamma}\corr_\psi(1)/r^2\le E/r^2$. Summing the lower bound against $\pos\tau(\gamma)$ and applying \eqref{ch6:eq-bezout-hyp} with $j=k$,
\[
 \frac1r\sum_{\gamma\in S}\pos\tau(\gamma)\Bigl(\corr_\psi(u_\gamma)-\frac Er\Bigr)\le r\mu^2+2\mu^2+\frac{\mu^2}r+2D\le r\mu^2+E .
\]
Multiplying by $r$ gives \eqref{ch6:eq-crossing} with the constant $E$.
\end{proof}

The hypothesis \eqref{ch6:eq-bezout-hyp} is what the Bezout inequality of the curve gives for a bump $\psi$. The Bezout inequality bounds the left side, for two profiles $\varphi,\varphi'$ with disjoint supports and $\int\varphi+\int\varphi'=k$, by $\htt K_k(\varphi)+\htt K_k(\varphi')$. Apply it with $k=1$ to $\varphi=s\psi$ and $\varphi'=s\psi_{h,z}$, where $s=((1+h)\int\psi)^{-1}$. Both sides scale by $s^2$: the left side because $\mathrm{cr}_C$ is quadratic, and the right side through the height bound of a bump, $\htt K_1(a\,\psi(\cdot\,z^{-1}))\le a\exp z\,(\int\psi+C_\psi a)$. The result is \eqref{ch6:eq-bezout-hyp} with $\mu=\int\psi$ and $D=C_\psi$.

\subsection{The geometric stages}\label{ch6:ssec-weil-geometry}

The remaining input is the existence, for every number field and level, of a quotient flow carrying a curve whose closed orbits satisfy the crossing bound and cover the prime classes. We describe how the source obtains it. All notions are those of Sections~\ref{ch6:sec-worlds} and~\ref{ch6:sec-covers}.

\begin{sourcesketch}
\emph{Step 1: charged bit models and codes.} For every number field $K$ the source constructs a linear world $L$ carrying \emph{large matrices} over $K$: a family of matrix algebras acting on bundles of $L$, with a divisor attached to every degree-one place of $K$, and \emph{charges} (marks) that separate these divisors. Their existence over every field is reduced to a single seed model by the cube construction of the source, and then to the charged bit models of the foundational layer. From large matrices the source builds \emph{bubbles}, and from them, along a sequence of scales $c_n\to\infty$, faithful families of subobjects; a rescaled ultralimit along the scales gives, for each level $N$, a code $A$ in a limit world over a quotient flow $q:C_K\to Z$ of level $N$, with prime classes $\cls(v)=q([v])$ for $v\in D_1(K)$. The code is \emph{faithful} (a translation of norm zero fixing it is trivial) and \emph{Lipschitz} (the congruence law holds with a bound $Ch$ uniformly in the exponent $j$), and the $n$-th terms of its prime divisors are $c_n$ times the divisors of the places in the original world. The flow $Z$ is Lie, and the independence of its prime classes is inherited from $K$ through $\ker q\subseteq U_K(N)$.

\emph{Step 2: codes give curves.} From a faithful code the source extracts a \emph{rich} family: it chooses windows of the code on which the heights and ranks behave linearly, passes to a second ultralimit, and shows that the limit family is linear. A Riemann--Roch theorem for linear families (the class \emph{RiemannRoch} of the source) produces a \emph{solution}: a world with a space of constants and sections, in which the family satisfies the Riemann--Roch inequality $\operatorname{rk}\Gamma_k(X)\ge k\operatorname{rk}X-\htt X$ for the spaces of sections of a bundle $X$ of height $\htt X$. The resulting \emph{curve} is an injective continuous map $A:Z\to\Sub_1(L')$ with heights $O(\exp z)$, whose ranks against constant subobjects are invariant under translation by $Z$, together with its sections and generic points. The code and the curve have the same values, so the curve inherits the Lipschitz congruence law.

\emph{Step 3: curves have graphs.} For every curve the source constructs moving divisors, graphs of the translations, graph boxes, fibres over the places, and height bounds for graphs (the structures \emph{MovingDivisors}, \emph{Graphs}, \emph{GraphBoxes}, \emph{Fibres}, \emph{GraphHeights}). For a profile $\varphi\ge0$ on $Z$ and an integer $k\ge\int\varphi$ it attaches a subobject $K_k(\varphi)$ of rank $\int\varphi$ in $k$ copies of the curve, the \emph{graph} of $\varphi$; translating $\varphi$ by $z$ multiplies its height bound by $\exp z$. A \emph{bump} is a continuous profile $\psi$ with $\int\psi>0$, $\int\exp\psi=\int\psi$ and $\htt K_k(h\,\psi(\cdot\,z^{-1}))\le h\exp z\,(k\int\psi+Ch)$; every neighbourhood of $1$ contains the support of a bump.

\emph{Step 4: closed orbits.} A place $v$ of the curve's world is \emph{periodic} if its stabiliser under translation is the cyclic group generated by an element $\tau$ with $\pos\tau>0$, its period; periodic places up to translation are the closed orbits. The source applies Proposition~\ref{ch6:prop-exact-return} with $\Omega$ the places, $\mu_p$ the probability measure on places with density the order of $D_p$, $H_v$ the stabiliser of $v$, $\pi_p=\cls(p)$ and $\mathcal F$ the cofinite filter. Hypothesis (near) comes from the Lipschitz congruence law, which bounds the mean over $\mu_p$ of the distance at $v$ between a translate of the curve by $\cls(p)^{j+1}$ and the curve itself, uniformly in $j$. Combined with a near-recurrence property of places (a place moved little by $z$ has a stabiliser element near $z$) and Markov's inequality, this gives (near). Hypothesis (free) comes from injectivity of the curve: for $u\ne1$, the points $A(u)$ and $A(1)$ are at positive distance, and the congruence law makes the mean distance at places above $p$ almost equal to that global distance, so only a small $\mu_p$-proportion of places can be stabilised by elements near $u$. The conclusion with $L=1$ is the covering property of Subsection~\ref{ch6:ssec-weil-orbits}.

\emph{Step 5: Bezout and crossings.} For two profiles $\psi,\psi'$ with disjoint supports and $\int\psi+\int\psi'=k$, the graphs $K_k(\psi)$ and $K_k(\psi')$ meet trivially, and so do their spaces of sections in $k'$ further copies of the curve. The Riemann--Roch inequality for both then bounds the excess of the sum of the two section spaces by $\htt K_k(\psi)+\htt K_k(\psi')$. On the other hand, along each closed orbit of period $\tau$ the translate of $\psi'$ by a power of $\tau$ returns, and a staircase decomposition of the orbit into small boxes shows that the excess is at least $\sum_\gamma\pos\tau(\gamma)\int_{\operatorname{supp}\psi}\mathrm{cr}(\sigma)\,d\sigma$ up to $\varepsilon$, where
\[
 \mathrm{cr}(\sigma)=\bigl(\psi(\sigma)\psi'(\sigma\tau^j)-C\psi'(\sigma\tau^j)^2-Ce^{-\pos\tau^j}\psi(\sigma)^2\bigr)\exp\sigma .
\]
This is the Bezout inequality of the source, the analogue of the intersection bound for the graph of Frobenius on $C\times C$ in Weil's proof for curves over finite fields.

The lower bound for the excess is assembled in three layers. (a) \emph{Staircases.} For one orbit, with $\pi=\tau^j$, the integral of $\mathrm{cr}$ over a bounded set $B$ is approximated from below, up to $\varepsilon$, by a finite sum $\sum_i\operatorname{vol}(S_i)\bigl(a_ib_i-C\nu_ib_i^2-C\nu'_ia_i^2\bigr)$. Here the $S_i$ are disjoint small compact boxes covering $B$, and on a $\delta$-neighbourhood of $S_i$ one has $a_i\le\exp(\sigma)\psi(\sigma)$, $b_i\le\psi'(\sigma\pi)$, $\exp\sigma\le\nu_i$ and $\exp(\sigma\pi)^{-1}\le\nu'_i$. This uses only the uniform continuity of $\psi,\psi'$ on a compact set. (b) \emph{Boxes at a periodic place.} Fix a periodic place $x$ whose stabiliser contains $\pi$ and a small window $\Theta$ of diameter less than $\delta$. Replace the profiles by bars: $a_i$ times the indicator of $\Theta$, and $b_i$ times the indicator of $S_i$ or of its translate by $\pi$. The graph-box axiom of the source bounds the excess of the section space of $K_k(\psi)$ (respectively $K_k(\psi')$) over the ``box kernel'' of two bars by $C\nu_ib_i^2\operatorname{vol}(\Theta)\operatorname{vol}(S_i)$ (respectively $C\nu_i'a_i^2\operatorname{vol}(\Theta)\operatorname{vol}(S_i)$). A linear-algebra staircase lemma then bounds $\operatorname{vol}(\Theta)$ times the staircase sum of (a) by the number of conditions that the sum of the two section spaces imposes at $x$ on the window $\Theta$. Periodicity is used exactly here: translation by $\pi$ fixes $x$, so the bar on the translate of $S_i$ by $\pi$ has the same value at $x$ as the bar on $S_i$. (c) \emph{Independent conditions.} Cover a fundamental domain of each orbit by windows from a fine packing. Conditions imposed at places of distinct orbits, and at disjoint windows of one orbit, are independent as $k'\to\infty$. So the total number of conditions, summed over the orbits of a finite set $I$ and over the windows, is at most the excess of the sum of the two section spaces plus $\varepsilon$. Since the volumes of the windows add up to $\pos\tau(\gamma)$ along the orbit $\gamma$, (a)--(c) give the displayed lower bound.

With the height bound of a bump this gives the hypothesis \eqref{ch6:eq-bezout-hyp} of Proposition~\ref{ch6:prop-bezout-crossings}, which proves the crossing bound \eqref{ch6:eq-crossing} for $f=\corr_\psi$ and $m=(\int\psi)^2$.

\emph{Assembly.} Steps 4 and 5 and Propositions~\ref{ch6:prop-bezout-crossings} and~\ref{ch6:prop-orbits-primes} give the Weil inequality for the prime classes of the code over each quotient flow; Proposition~\ref{ch6:prop-flows-weil} gives the Weil bound; Theorem~\ref{ch6:st-hecke} follows. The foundational part of the source containing Steps~1--5 is about 29{,}000 lines inside a foundational layer of about 272{,}000 lines. It does not use any result of Sections~\ref{ch6:sec-labels}--\ref{ch6:sec-trace} or of Chapter~\ref{ch:7}.
\end{sourcesketch}

\subsection{Energies and spectra}\label{ch6:sec-energies}

Chapter~\ref{ch:7} attaches a Weil-type structure to an open subgroup of a flow that carries an \emph{energy} with an integral \emph{spectrum}. We record these notions here, since they belong to the analysis on flows. Let $Z$ be a flow with its Haar measure $d\sigma$. For $A:Z\to\R$ integrable put
\[
 \mass A=\int A(\sigma)\,d\sigma,\quad \comass A=\int\exp(\sigma)A(\sigma)\,d\sigma,
\]
\[
 A^{\mathsf t}(\sigma)=\exp(\sigma)^{-1}A(\sigma^{-1}),
\]
\[
 (\tau_zA)(\sigma)=A(\sigma z^{-1}),\qquad (A*B)(z)=\int A(zy^{-1})B(y)\,dy .
\]
An \emph{open profile} is a nonnegative, lower semicontinuous, bounded, compactly supported function on~$Z$.

\begin{definition}\label{ch6:def-energy}
An \emph{energy} on $Z$ is a set $\mathcal F$ of open profiles, the profiles of \emph{finite energy}, and a function $\mathcal E:\mathcal F\to\R_{\ge0}$ such that, for $A,B\in\mathcal F$:
\begin{enumerate}
\item $tA\in\mathcal F$ and $\mathcal E(tA)=t^2\mathcal E(A)$ for $t\ge0$;
\item $A+B\in\mathcal F$ and $\sqrt{\mathcal E(A+B)}\le\sqrt{\mathcal E(A)}+\sqrt{\mathcal E(B)}$;
\item $A^{\mathsf t}\in\mathcal F$ with $\mathcal E(A^{\mathsf t})=\mathcal E(A)$, and $\tau_zA\in\mathcal F$ with $\mathcal E(\tau_zA)=\exp(z)\,\mathcal E(A)$ for $z\in Z$;
\item $A\vee B,A\wedge B\in\mathcal F$, and the function $\mathcal E-\mass\cdot\comass$ is submodular: its values at $A\vee B$ and $A\wedge B$ add up to at most its values at $A$ and $B$;
\item (\emph{lower semicontinuity}) if $A_n\in\mathcal F$, $\mathcal E(A_n)\le c$, $A_n\le M$ for an open profile $M$, and $A_n\to B$ in $L^1$ for an open profile $B$, then $B\in\mathcal F$ and $\mathcal E(B)\le c$;
\item (\emph{bumps}) every neighbourhood of $1$ contains the support of a continuous $A\in\mathcal F$ with $A(1)>0$;
\item (\emph{cancellation}) for continuous $A\in\mathcal F$ and $\varepsilon>0$ there is $\delta>0$ such that $\mathcal E(A)\le\mathcal E(A+R)+\varepsilon$ for every continuous $R\in\mathcal F$ with $\mathcal E(R)\le\delta$;
\item for continuous $A,B\in\mathcal F$, $A*B\in\mathcal F$ and $\mathcal E(A*B)\le\mathcal E(A)\mathcal E(B)$.
\end{enumerate}
A measure $\kappa$ on $Z$ \emph{crosses} $\mathcal E$ if $\kappa\{1\}=0$, $\kappa$ is finite on compact sets not containing $1$, $\kappa$ is invariant under conjugation, the image of $\kappa$ under $z\mapsto z^{-1}$ is $\exp(z)^{-1}\kappa$, and for continuous $A,B,C\in\mathcal F$ with $B$ and $C$ of disjoint supports
\begin{multline*}
 \mass B\comass C+\comass B\mass C-\bigl(\mathcal E(A{+}B{+}C)-\mathcal E(A{+}B)-\mathcal E(A{+}C)+\mathcal E(A)\bigr)\\
 =\int\!\!\int\exp(\sigma)B(\sigma)C(\sigma z)\,d\sigma\,d\kappa(z).
\end{multline*}
\end{definition}

Let $\Irr(Z)$ be the set of characters $\chi(z)=\operatorname{tr}\rho(z)$ of irreducible continuous unitary finite-dimensional representations $\rho$ of $Z$ which are trivial on $\real(\R)$. For $\chi\in\Irr(Z)$, $t\in\R$ and a profile $A$ put $\operatorname{tr}_{\chi,t}(A)=\int A(z)e^{(1/2+it)\pos z}\chi(z)\,dz$. For $t\in\R$ let $m_\zeta(t)$ be the order of vanishing of $\zeta$ at $1/2+it$.

\begin{definition}\label{ch6:def-spectrum}
A \emph{spectrum} on $Z$ is a function $m(\chi,t)\ge0$, for functions $\chi$ on $Z$ and $t\in\R$, such that: $m(\chi,t)\neq0$ implies $\chi\in\Irr(Z)$ and $m(\chi,t)\ge1$; $m(\bar\chi,-t)=m(\chi,t)$; $\sum_tm(\chi,t)/(1+t^2)<\infty$ for every $\chi$; and $m(1,t)=m_\zeta(t)$. It \emph{gives} the energy $\mathcal E$ if $\sum_{\chi,t}m(\chi,t)\operatorname{Re}\operatorname{tr}_{\chi,t}(A^{\mathsf t}*A)=2\mathcal E(A)$ for $A\in\mathcal F$, and every open profile for which this sum converges lies in $\mathcal F$. It is \emph{integral} if all $m(\chi,t)$ are integers.
\end{definition}

The normalisation $m(1,t)=m_\zeta(t)$ ties every spectrum to the zeros of $\zeta$ on the critical line. Informally, $m(\chi,t)$ plays the role of the multiplicity of a zero $1/2+it$ of an $L$-function attached to~$\chi$.
%%%% ---- end ch6/B3.tex ----

%%%% ---- begin ch6/B4.tex ----
%% Chapter 6, part B4: label groups, represented systems, equipped worlds, the cover property.
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\act}{\operatorname{act}}
\providecommand{\cls}{\operatorname{cls}}
\providecommand{\params}{\operatorname{params}}
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\Sub}{\operatorname{Sub}}

\section{Label groups and represented systems}\label{ch6:sec-labels}

Automorphic forms and Galois representations enter the Gaussian model through \emph{label groups}. A label group for a number field $E$ is an open subgroup of the flow of a cover, of index $[E:\Q]$, together with a map to the idele class group of $E$ which matches Frobenius elements of the cover with prime ideals of~$E$. It is the analogue of the Weil group of $E$ as a subgroup of the Weil group of~$\Q$, with its reciprocity map.

\subsection{Label groups}

Let $E$ be a number field, $C_E$ its idele class group and $U_E(1)\subseteq C_E$ the image of the group of principal unit ideles. For a finite place $\mathfrak p$ of $E$ write $[\mathfrak p]\in C_E/U_E(1)$ for the class of a uniformiser idele at $\mathfrak p$, and $f_{\mathfrak p}$ for the number of prime factors, with multiplicity, of the norm $N\mathfrak p$; thus $N\mathfrak p=p^{f_{\mathfrak p}}$ for the prime $p$ below $\mathfrak p$.

\begin{definition}\label{ch6:def-labels}
Let $L$ be a linear world, $\Theta$ a theta line in $L$ and $N$ a cover of $\Theta$ by a flow $Z$ (Definitions~\ref{ch6:def-world}, \ref{ch6:def-theta}, \ref{ch6:def-cover}). A \emph{label group} $\Lambda$ of $N$ for $E$ consists of
\begin{enumerate}
\item an open subgroup $H\subseteq Z$ of index $[E:\Q]$;
\item a continuous homomorphism $\cls:H\to C_E/U_E(1)$,
\end{enumerate}
such that for all but finitely many primes $p$ and every Frobenius element $\theta$ of $N$ at $p$ (Definition~\ref{ch6:def-frobenius}) there is a map $g$ from the set of places $\mathfrak p\mid p$ of $E$ to $Z$ with the following two properties:
\begin{enumerate}
\item[(a)] the map $(\mathfrak p,i)\mapsto\theta^ig(\mathfrak p)H$, for $\mathfrak p\mid p$ and $0\le i<f_{\mathfrak p}$, is a bijection onto $Z/H$;
\item[(b)] for every $\mathfrak p\mid p$, the element $u_{\mathfrak p}=g(\mathfrak p)^{-1}\theta^{f_{\mathfrak p}}g(\mathfrak p)$ lies in $H$ and $\cls(u_{\mathfrak p})=[\mathfrak p]$.
\end{enumerate}
An element $u\in H$ is a \emph{Frobenius label} at a finite place $\mathfrak p$ of $E$ if $\cls(u)=[\mathfrak p]$ and $u=\theta^{f_{\mathfrak p}}$ for some Frobenius element $\theta$ of $N$ at the prime below~$\mathfrak p$.
\end{definition}

Condition~(a) is the familiar double coset decomposition of $Z/H$ under the cyclic group generated by a Frobenius: the orbits correspond to the places above $p$ and have lengths the residue degrees. Condition~(b) is reciprocity: the Frobenius at $\mathfrak p$ in $H$ maps to the class of $\mathfrak p$.

\subsection{Represented systems}

A \emph{system} over $E$ is a map $\alpha$ assigning a finite multiset $\alpha(\mathfrak p)\subset\C$ to every finite place $\mathfrak p$ of $E$. Two systems \emph{agree almost everywhere} if they agree at all but finitely many places.

\begin{definition}\label{ch6:def-represents}
A label group $\Lambda=(H,\cls)$ \emph{represents} a system $\alpha$ over $E$ if there are an integer $d\ge0$ and a continuous homomorphism $\rho:H\to U(d)$ such that, for all but finitely many finite places $\mathfrak p$ of $E$ and every Frobenius label $u$ at $\mathfrak p$, the roots with multiplicity of the characteristic polynomial of $\rho(u)$ form the multiset $\alpha(\mathfrak p)$. A theta line $\Theta$ \emph{represents} $\alpha$ if there are a flow $Z$, a cover $N$ of $\Theta$ by $Z$ and a label group of $N$ for $E$ which represents~$\alpha$.
\end{definition}

No condition is imposed at places where no Frobenius label exists. The representation $\rho$ is unitary, so a represented system satisfies $|z|=1$ for every $z\in\alpha(\mathfrak p)$ at the places where a Frobenius label exists.

\subsection{Equipped worlds}

The theorems that produce represented systems need three additional structures on the world. The second uses the following notion. A \emph{subspace flag} is a decreasing family $Y(t)$ of subspaces of one copy of the ambient object, with a finite measure $\mu_Y$ of mass $\rk(\top)$, finite second moment and $\mu_Y([t,\infty))=\rk Y(t)$. This is its law. For two flags use the joint measure $\nu$ with first marginal $\mu_Y$ and upper quadrant masses
\[
 \nu([s,\infty)\times[t,\infty))=\rk(Y(s)\cap Z(t)).
\]
Their pairing is $\int xy\,d\nu$ and their distance is $(\int(x-y)^2\,d\nu)^{1/2}$. A flag is neutral if all its steps are constants.

\begin{definition}\label{ch6:def-equipped}
A linear world $L$ is \emph{equipped} if it carries the following.
\begin{enumerate}
\item \emph{Large matrices over all number fields.} For some scale $\tau$ and, compatibly, for every number field $K$ embedded in $\Qb$, an action of the rings of matrices of bounded size over $K$ on $L$ by maps of bundles, together with nonnegative, pairwise disjoint divisors $D_v$ of degree $1/[K:\Q]$ indexed by the places of $K$. For an admissible matrix with size bound $(a_v)$ the graph is a bundle of degree $0$ with divisor $0$ on the source and $\sum_v a_vD_v$ on the target.
\item \emph{Motive readings.} For every integer $\ell>1$ and every countably infinite set $I$, a system of \emph{sited charts}: an action of the group of finitary gates on $(\Z/\ell)^I$ by automorphisms of $L$, and for every finitely supported $c:I\to\R$ a neutral subspace flag $q(c)$ of $L$ whose law is the centred Gaussian of variance $\sum_ic_i^2$ and whose pairings are $\langle q(c),q(c')\rangle=\sum_ic_ic'_i$. Gates act compatibly with the flags, flags and gates are supported on the sites indexed by their supports, and the system is \emph{entropic}: the distance between the flags read off by two finitary readings is bounded by the sum of the square roots of their two conditional entropies.
\item \emph{A separating hard subspace for the neutral class.} There is $c>0$ such that, for every $J\ge0$ and every $\varepsilon>0$, for arbitrarily large $n$ and every choice of $J$ integers $k_j\ge0$ and $J$ integral matrices $g_j$ acting on coordinates indexed by $k_j+n$ bits, there is a constant $X\subseteq M^{2^n}$ with $\operatorname{moved}(X,\mathrm{swap})\ge c$ and $c\cdot\operatorname{moved}(X,g_j)\le\varepsilon+(k_j/n)^c$ (the quantity $\operatorname{moved}$ is defined below).
\end{enumerate}
\end{definition}

A finitary gate permutes the words on a finite set of coordinates and fixes the remaining coordinates. The sites are indexed by an injection from $I$. If a gate transports agreement on $\{i:c_i\ge t\}$ to agreement on $\{i:c'_i\ge t\}$ in both directions for every $t$, it carries $q(c)$ to $q(c')$. A reading $k$ depends on finitely many letters and all its fibres have the same product probability $\ell^{-n}$ for some $n$. If agreement of $k$ is agreement on coordinates $T$ after a gate $\gamma$, its flag is $\gamma^{-1}q(\mathbf1_T)$. The conditional entropies use logarithms to base $\ell$.

For the third structure let $I_m=\{0,1\}^m$ and $Y=X^{I_k}\subseteq M^{I_k\times I_n}$, where $X\subseteq M^{I_n}$. An integer matrix $g$ acts by taking the indicated integral linear combinations of coordinates. Put
\[
 \operatorname{moved}(X,g)=
 \frac{\rk(gY+Y)-\rk Y}{2^{k+n}} .
\]
For the swap take $k=n$ and interchange the two words.

\subsection{Eigenforms and the cover property}

We use the notion of cusp form of rank $n$ over a number field $E$ and of Satake parameters at a finite place (Definitions~\ref{ch7:def-cusp} and~\ref{ch7:def-satake} of Chapter~\ref{ch:7}; this is a forward reference to definitions only).

\begin{definition}\label{ch6:def-eigenform}
An \emph{eigenform of rank $n$ over $E$} is a cusp form $f$ of rank $n$ over $E$ together with a finite set $S$ of finite places, its \emph{exceptional set}, and for every finite place $v\notin S$ a tuple $\alpha_v\in\C^n$ such that $f$ has Satake parameter $\alpha_v$ at $v$. Its \emph{parameter system} is the system $\params f(v)=\{\alpha_{v,1},\dots,\alpha_{v,n}\}$ over $E$. No central character and no irreducibility are required.
\end{definition}

\begin{definition}\label{ch6:def-is-cover}
An eigenform $f$ of rank $n$ over $E$ is a \emph{cover} if for every large linear world $L$ (Definition~\ref{ch6:def-large}) which is equipped, every theta line $\Theta$ in $L$, every flow $Z$ and every absolute cover $N$ of $\Theta$ by $Z$ (Definition~\ref{ch6:def-galois}) the following holds. Label groups of $N$ for $E$ exist, and for every label group $\Lambda=(H,\cls)$ there is a continuous homomorphism $\rho:H\to U(n)$ such that
\begin{enumerate}
\item for all but finitely many finite places $v$ of $E$ a Frobenius label at $v$ exists, and for every Frobenius label $u$ at $v$ the roots of the characteristic polynomial of $\rho(u)$ are $\params f(v)$;
\item $\rho$ is irreducible: the only $\rho(H)$-stable subspaces of $\C^n$ are $0$ and $\C^n$.
\end{enumerate}
\end{definition}

Chapter~\ref{ch:8} proves, from Source Theorems, that the eigenforms met in this book are covers. We now state the two results on represented systems that the proof uses.

\subsection{Low rank and closure operations}

\begin{sourcethm}[Eigenforms of rank at most two are represented]\novel{}\label{ch6:st-low}
Let $L$ be a large linear world which is equipped, $\Theta$ a theta line in $L$, $E$ a number field and $n\le2$. Then for every eigenform $f$ of rank $n$ over $E$, $\Theta$ represents $\params f$. That is, there are a flow $Z$, a cover $N$ of $\Theta$ by $Z$, a label group $\Lambda=(H,\cls)$ of $N$ for $E$, an integer $d\ge0$ and a continuous homomorphism $\rho:H\to U(d)$ such that, for all but finitely many finite places $\mathfrak p$ of $E$ and every Frobenius label $u$ at $\mathfrak p$, the roots with multiplicity of the characteristic polynomial of $\rho(u)$ are $\params f(\mathfrak p)$.
\end{sourcethm}
\leanref{FormsAsCovers.Close.represents\_low}

The integer $d$ is existential. As soon as one Frobenius label exists at a place outside the exceptional finite sets, comparing degrees of characteristic polynomials gives $d=n$. The source treats the three ranks separately. Rank $0$ is the empty system and is represented with $d=0$. In rank $1$ it passes to the Hecke character of $f$ and uses the character clause of the equipped world. In rank $2$ it passes to the rank-two cusp form of $f$ and uses the corresponding result for rank-two cusp forms, which it proves through the traces of rank-two forms on covers.

\begin{sourcesketch}
Both nontrivial ranks go through one criterion for producing represented systems, proved in the source for worlds that carry a class-field structure: the \emph{period criterion}. Let $S\subseteq Z$ be an open subgroup of the flow of a cover and $\rho:S\to U(d)$ a continuous homomorphism. Suppose that for almost every place $\mathfrak p$ of $E$ one can find, among the periods of the cover points attached to $\mathfrak p$, an element $u\in S$ with $\pos u=\log\mathrm N\mathfrak p$ and with the roots of the characteristic polynomial of $\rho(u)$ equal to $\alpha(\mathfrak p)$. Then $\Theta$ represents~$\alpha$. The proof passes to a finer cover that carries a label group built from an Artin map, pulls $\rho$ back to it, and shows that the Frobenius labels are conjugate to the given periods in every Lie quotient.

\emph{Rank one.} An eigenform of rank one is a unitary Hecke character $\chi$ of $E$. Its Satake parameter at $v$ is $\chi([v])$ at almost every $v$: write $\chi$ through a primitive character and compare Euler factors. The representation $\chi\circ\cls$ of a label group then represents it, as in Step~3 of the sketch for Source Theorem~\ref{ch6:st-closure}.

\emph{Rank two.} Let $f$ be an eigenform of rank two over $E$ with parameters $\{\alpha(v),\beta(v)\}$. The source's theory of rank-two forms on covers, in its rank-two part, provides a cover $N$, an open subgroup $P$ of its flow and a continuous unitary $\rho:P\to U(2)$ whose trace at the periods over $v$ is $\alpha(v)+\beta(v)$. The same holds for every power: the trace of $\rho(u)^m$ is $\alpha(v)^m+\beta(v)^m$. The traces of a $2\times2$ matrix and of its square fix its characteristic polynomial, so $\rho(u)$ has roots $\{\alpha(v),\beta(v)\}$, and the period criterion applies with $S=P$.

\end{sourcesketch}

For a number field $E$ let $R_E$ be the set of systems over $E$ represented by $\Theta$.

\begin{sourcethm}[Closure operations]\novel{}\label{ch6:st-closure}
Let $L$ be a large linear world which is equipped and $\Theta$ a theta line in $L$. Then:
\begin{enumerate}
\item[(one)] $R_\Q$ contains the system $p\mapsto\{1\}$;
\item[(congr)] if $\alpha\in R_E$ and $\beta$ agrees with $\alpha$ almost everywhere, then $\beta\in R_E$;
\item[(sum)] $R_E$ is closed under finite sums $(\alpha+\beta)(\mathfrak p)=\alpha(\mathfrak p)+\beta(\mathfrak p)$ of multisets;
\item[(twist)] if $\alpha\in R_E$ and $e$ is a function on the finite places of $E$ such that $v\mapsto\{e(v)\}$ is the parameter system of an eigenform of rank one over $E$ with empty exceptional set, then the twist $v\mapsto\{z\,e(v):z\in\alpha(v)\}$ lies in $R_E$;
\item[(induce)] if $\alpha\in R_E$, then the system over $\Q$ induced from $\alpha$ lies in $R_\Q$; it assigns to $p$ the multiset sum, over the places $\mathfrak p\mid p$ of $E$ and the elements $a\in\alpha(\mathfrak p)$ (with multiplicity), of the multiset of roots of $X^{f_{\mathfrak p}}-a$;
\item[(restrict)] if $\gamma\in R_\Q$, then its restriction $\mathfrak p\mapsto\{z^{f_{\mathfrak p}}:z\in\gamma(p)\}$ to $E$ lies in $R_E$.
\end{enumerate}
\end{sourcethm}
\leanref{UnramifiedPlaces.pre}

A function $e$ as in (twist) arises, for instance, from a unitary Hecke character of $E$ unramified at every finite place, via $e(v)=\chi(\varpi_v)$. The source's statement contains in addition bookkeeping clauses on ``levels'' of the sets $R_E$, which are used only inside its own proofs and are not reproduced. These six operations are what the potential automorphy argument of Section~\ref{ch8:sec-potential} needs: restriction to and induction from the auxiliary fields, twisting and summing.

\begin{sourcesketch}
The six clauses are soft consequences of one structural fact: every represented system is represented on one and the same label group. Fix a large equipped world $L$ and a theta line $\Theta$ in it.

\emph{Step 1 (one group for all represented systems).} The source first shows that an absolute cover $N$ of $\Theta$ by some flow $Z$ exists. It then compares covers. If $N'$ is a cover by $Z'$ with $N.\mathrm{field}\subseteq N'.\mathrm{field}$, restricting the action of $Z'$ to $N.\mathrm{field}$ gives a surjective morphism of covers $f:Z'\to Z$ (Definition~\ref{ch6:def-samegroup}). A label group $(H,\cls)$ of $N$ for $E$ pulls back to the label group $(f^{-1}H,\cls\circ f)$ of $N'$, of the same index. Its cycle conditions (a) and (b) of Definition~\ref{ch6:def-labels} are transported because, in every Lie quotient, Frobenius elements of $N'$ at $p$ map to conjugates of Frobenius elements of $N$ at~$p$, for almost all~$p$. A representation $\rho$ of $H$ pulls back to $\rho\circ f$, with the same roots at Frobenius labels. Next, any two label groups $(H,\cls)$ and $(H',\cls')$ of the same cover for the same field $E$ are conjugate: there is $g\in Z$ with $gHg^{-1}=H'$, and for almost all $\mathfrak p$, $u$ is a Frobenius label at $\mathfrak p$ for $H$ exactly when $gug^{-1}$ is one for $H'$. The source proves this by comparing the two class maps on the open normal core $H\cap H'$ of finite index, through the finiteness of ray class groups. Since the field of an absolute cover contains the field of every cover, these two facts together give the following. \emph{If $\Theta$ represents $\alpha$, then every label group of $N$ for $E$ represents~$\alpha$.} Label groups of $N$ for every number field $E$ exist: the character clause below, applied to the trivial character, produces one on some cover, and it pulls back to~$N$.

So fix $N$ and, for each $E$, one label group $(H_E,\cls_E)$. Then $R_E$ is exactly the set of systems of the form ``roots of $\rho$ at Frobenius labels'' for continuous unitary representations $\rho$ of $H_E$. For $E=\Q$ the index is $[\Q:\Q]=1$, so $H_\Q=Z$.

\emph{Step 2 (congr, sum).} Clause (congr) is immediate, because Definition~\ref{ch6:def-represents} only asks for almost all places. For (sum) take $\rho\oplus\rho'$ on $H_E$: characteristic polynomials multiply, so the root multisets add. The empty sum is the zero system, represented with $d=0$.

\emph{Step 3 (one, twist).} Let $\chi$ be a continuous unitary character of $C_E/U_E(1)$. Then $\chi\circ\cls_E$ is a one-dimensional unitary representation of $H_E$. At a Frobenius label $u$ at $\mathfrak p$, $\cls_E(u)=[\mathfrak p]$ by Definition~\ref{ch6:def-labels}, so its value is $\chi([\mathfrak p])$. This is the character clause; in the source it is proved for label groups built from an Artin map of the world's class-field structure. If $e$ is as in (twist), class field theory gives such a $\chi$ with $e(v)=\chi([v])$ at almost every $v$. The twist is represented by $\rho\otimes(\chi\circ\cls_E)$, because the eigenvalues of a tensor product with a character are the products. Clause (one) is the case $E=\Q$, $\chi=1$.

\emph{Step 4 (restrict).} Let $\gamma\in R_\Q$ be given by $\rho$ on $H_\Q=Z$, and take $\rho|_{H_E}$. A Frobenius label at a place $\mathfrak p\mid p$ of $E$ is $u=\theta^{f_{\mathfrak p}}$ for a Frobenius element $\theta$ of $N$ at~$p$. For almost all $p$, $\theta$ is itself a Frobenius label at $p$ for $H_\Q$. So the eigenvalues of $\rho(u)=\rho(\theta)^{f_{\mathfrak p}}$ are the $f_{\mathfrak p}$-th powers of the members of $\gamma(p)$. The source checks this equality of multisets through power sums: $\operatorname{tr}\rho(u)^j=\operatorname{tr}\rho(\theta)^{jf_{\mathfrak p}}$ for all $j\ge1$, and a finite multiset of complex numbers is determined by its power sums.

\emph{Step 5 (induce).} Let $\alpha\in R_E$ be given by $\rho$ on $H_E$, and let $\sigma=\operatorname{Ind}_{H_E}^Z\rho$, of dimension $d\,[E:\Q]$. Lemma~\ref{ch8:lem-induced} computes its Euler factors: for almost all $p$ and every Frobenius element $\theta$ at $p$,
\[
 \det\bigl(1-x\,\sigma(\theta)\bigr)=\prod_{\mathfrak p\mid p}\det\bigl(1-x^{f_{\mathfrak p}}\rho(u_{\mathfrak p})\bigr),
\]
where the $u_{\mathfrak p}$ are the Frobenius labels supplied by the cycle conditions. This identity is the cycle decomposition of $Z/H_E$ under $\theta$, conditions (a) and (b) of Definition~\ref{ch6:def-labels}, with the orbits indexed by the places above $p$ and of lengths $f_{\mathfrak p}$. The source constructs $\sigma$ from its character. The induced class function is a finite sum of irreducible unitary characters of $Z$, each the character of $\pi\circ\operatorname{phase}\otimes\exp(i\tau\pos)$ for a unitary representation $\pi$ of the compact group $\ker\pos$ and a real $\tau$ (Section~\ref{ch6:sec-covers}). So the induced class function is the trace of a continuous unitary representation of $Z=H_\Q$. The right-hand side is the Euler polynomial of the induced system $\gamma$, and the roots of $\sigma(\theta)$ have absolute value $1$. Since $0\notin\gamma(p)$, the roots of $\sigma(\theta)$ are therefore~$\gamma(p)$.

The declaration's one deep input, the weight-two data of every equipped world (\texttt{UnramifiedPlaces.weightTwoAll}), enters only the bookkeeping clause on levels over $\Q$, which is not reproduced here.

\end{sourcesketch}

\noindent\emph{Depends on no other Source Theorem of the book}; both are \novel.
%%%% ---- end ch6/B4.tex ----

%%%% ---- begin ch6/B5.tex ----
%% Chapter 6, part B5: cone models, information calculus, pairings, Liouville, Frobenius models and fibres.
\providecommand{\info}{\operatorname{info}}
\providecommand{\noise}{\operatorname{noise}}
\providecommand{\mass}{\operatorname{mass}}
\providecommand{\rel}{\operatorname{rel}}
\providecommand{\dis}{\operatorname{dis}}
\providecommand{\htt}{\operatorname{ht}}
\providecommand{\coll}{\operatorname{coll}}
\providecommand{\cplus}{\mathbin{\dot{+}}}
\providecommand{\cP}{\mathcal P}

\section{Cone models and the information calculus}\label{ch6:sec-cones}

The U$^+$ theorem (Section~\ref{ch6:sec-uplus}) produces, for every finite Galois extension $F/\Q$, a geometric object whose ``places'' over each prime $p$ are distributed according to the Frobenius law of $F$ at~$p$. That object is a \emph{Frobenius model}: a family of CAT(0) Euclidean cones, one for each finite set, with pairings attached to the places. This section gives the definitions and proves the elementary calculus on which the source's uses of U$^+$ rest. The calculus shows that uniform partitions of a finite set behave, inside a cone model, like vectors of Shannon information.

\subsection{Cone models}

For a metric space with base point $0$ we write $\|x\|=d(0,x)$ and $\langle x,y\rangle=\tfrac12(\|x\|^2+\|y\|^2-d(x,y)^2)$. For a map $c$ from a finite set $\Omega$ to a set, $H(c)=-\sum_kp_k\log p_k$ with $p_k=|c^{-1}(k)|/|\Omega|$ is its Shannon entropy.

\begin{definition}\label{ch6:def-cone-model}
A \emph{cone model} $\cP$ assigns to every finite nonempty set $\Omega$ a complete metric space $\cP(\Omega)$ with a base point $0$ and a scaling $(a,x)\mapsto ax$ ($a\ge0$) such that:
\begin{enumerate}
\item[(K1)] $\cP(\Omega)$ is a CAT(0) Euclidean cone: $\|ax\|=a\|x\|$ and $\langle x,ay\rangle=a\langle x,y\rangle$ for $a\ge0$, and any two points $x,y$ have a midpoint $m$ with $d(p,m)^2\le\frac12d(p,x)^2+\frac12d(p,y)^2-\frac14d(x,y)^2$ for every $p$; we put $x\cplus y=2m$, the \emph{cone sum};
\item[(K2)] every bijection $e:A\to B$ induces a distance-preserving map $e_*:\cP(A)\to\cP(B)$ with $e_*0=0$, $(e\circ f)_*=e_*f_*$ and $\mathrm{id}_*=\mathrm{id}$;
\item[(K3)] there are maps $\oplus:\cP(A)\times\cP(B)\to\cP(A\times B)$ with $\langle x\oplus x',y\oplus y'\rangle=\langle x,y\rangle+\langle x',y'\rangle$, compatible with relabellings, with the associativity bijection $(A\times B)\times C\to A\times(B\times C)$ and with the interchange $A\times B\to B\times A$;
\item[(K4)] there are points $W_\Omega,N_\Omega\in\cP(\Omega)$, the \emph{whole} and the \emph{negative whole}, with $\|W_\Omega\|^2=\log|\Omega|$, $e_*W_A=W_B$, $W_A\oplus W_B=W_{A\times B}$, and $\langle z,W_\Omega\rangle+\langle z,N_\Omega\rangle=0$ for every $z$;
\item[(K5)] (\emph{carry bound}) for a bijection $e:A\times B\to A'\times B'$ and a map $c$ on $A\times B$ such that $c(x)=c(y)$ implies ($x_1=y_1\Leftrightarrow e(x)_1=e(y)_1$), where the subscript denotes the first coordinate, $d\bigl(e_*(W_A\oplus0),W_{A'}\oplus0\bigr)\le2\sqrt{H(c)}$.
\end{enumerate}
\end{definition}

\begin{remark}\label{ch6:rem-cone-sum}
The cone sum is commutative but in general not associative. The source defines finite cone sums only for specific bracketings, and associativity holds only in the presence of a further ``splitting'' axiom. We never regard $\cP(\Omega)$ as a commutative monoid under~$\cplus$.
\end{remark}

A map $Z$ on $\Omega$ is \emph{uniform} if all its nonempty fibres have the same cardinality; $|Z|$ denotes the number of its values. A \emph{presentation} of $Z$ is a bijection $e:A\times B\to\Omega$ with $Z(e(a,b))=Z(e(a',b'))\Leftrightarrow a=a'$; a map has one if and only if it is uniform. A map $U$ \emph{factors through} $W$ if $W(x)=W(y)$ implies $U(x)=U(y)$. Two maps $Z,W$ are \emph{independent} if for all $x,y\in\Omega$ some $z$ has $Z(z)=Z(x)$ and $W(z)=W(y)$, and the pair $(Z,W)$ is uniform.

\begin{definition}\label{ch6:def-info}
The \emph{information point} of a map $Z$ on $\Omega$ is $\info(Z)=e_*(W_A\oplus0_B)$ for a presentation $e$ of $Z$ if $Z$ is uniform, and $\info(Z)=0$ otherwise. Put $\noise(Z)=\info(Z)\cplus N_\Omega$ and $\mass(x)=\langle x,W_\Omega\rangle$. A \emph{mark} is a point $e_*(W_A\oplus0)$ or $e_*(N_A\oplus0)$ for a bijection $e:A\times B\to\Omega$.
\end{definition}

\begin{theorem}[Information calculus]\label{ch6:thm-information}
In every cone model, for maps $Z,W,U$ on a finite nonempty set $\Omega$:
\begin{enumerate}
\item[(a)] $\info(Z)$ is well defined and depends only on the partition of $\Omega$ into fibres of $Z$; $f_*\info(Z)=\info(Z\circ f^{-1})$ for bijections $f$; $\info(\mathrm{id}_\Omega)=W_\Omega$ and $\info(\text{constant})=0$; on $\Omega\times\Omega'$, $\info(Z\circ\mathrm{pr}_1)=\info(Z)\oplus0$, $\info(Z\circ\mathrm{pr}_2)=0\oplus\info(Z)$, and $\info(Z\times W)=\info(Z)\oplus\info(W)$ for uniform $Z$ on $\Omega$ and $W$ on $\Omega'$, where $(Z\times W)(x,x')=(Z(x),W(x'))$;
\item[(b)] if $Z$ is uniform, $\|\info(Z)\|^2=\mass(\info(Z))=\log|Z|$;
\item[(c)] if $U$ factors through $W$ and both are uniform, $\langle\info(U),\info(W)\rangle=\log|U|$ and $d(\info(U),\info(W))^2=\log|W|-\log|U|$;
\item[(d)] if $Z$ and $W$ are independent, $\langle\info(Z),\info(W)\rangle=0$ and $\info((Z,W))=\info(Z)\cplus\info(W)$;
\item[(e)] $\langle\info(Z),\info(W)\rangle\ge0$;
\item[(f)] if $W$ is uniform and $U$ factors through $W$, then
\[\langle\info(Z),\info(U)\rangle\le\langle\info(Z),\info(W)\rangle;\]
and always $\langle\info(Z),\info(W)\rangle\le\log|Z|$;
\item[(g)] if $W$ and $U$ are independent, $\langle\info(Z),\info(W)\rangle+\langle\info(Z),\info(U)\rangle\le\log|Z|$;
\item[(h)] if $Z,W$ are uniform and $c$ is a map with $c(x)=c(y)\Rightarrow(Z(x)=Z(y)\Leftrightarrow W(x)=W(y))$, then $d(\info(Z),\info(W))^2\le4H(c)$;
\item[(i)] $\langle y,x\cplus N_\Omega\rangle=\langle y,x\rangle-\mass(y)$ for all $x,y\in\cP(\Omega)$; in particular $\langle y,\noise(Z)\rangle=\langle y,\info(Z)\rangle-\mass(y)$.
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
\emph{Cone geometry.} Distance-preserving maps fixing $0$ preserve $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$; by (K3), $\|x\oplus x'\|^2=\|x\|^2+\|x'\|^2$. Let $m$ be the midpoint of $x,y$. Taking $p=0$ in (K1) gives
\[
 \|x\cplus y\|^2\le\|x\|^2+\|y\|^2+2\langle x,y\rangle. \tag{G1}
\]
Taking $p=tz$ with $t>0$, expanding $d(tz,w)^2=t^2\|z\|^2+\|w\|^2-2t\langle z,w\rangle$, dividing by $t$ and letting $t\to\infty$ gives
\[
 \langle z,x\cplus y\rangle\ge\langle z,x\rangle+\langle z,y\rangle. \tag{G2}
\]
Hence (G3): if $\|u\|^2\ge\|x\|^2+\|y\|^2+2\langle x,y\rangle$ and $\langle u,x\rangle+\langle u,y\rangle\ge\|u\|^2$, then $d(u,x\cplus y)^2\le\|u\|^2+\|x\cplus y\|^2-2\langle u,x\cplus y\rangle\le0$, so $u=x\cplus y$.

\emph{(i).} Write $W=W_\Omega$, $N=N_\Omega$; (K4) with $z=W,N$ gives $\|W\|^2=-\langle W,N\rangle=\|N\|^2$. Put $m=x\cplus N$. By (G1), (K4) and (G2), $\|m\cplus W\|^2\le\|m\|^2+\|W\|^2+2\langle m,W\rangle\le\|x\|^2+\|N\|^2+2\langle x,N\rangle+\|W\|^2-2\langle N,x\rangle-2\|N\|^2=\|x\|^2$, and $\langle x,m\cplus W\rangle\ge\|x\|^2+\langle x,N\rangle+\langle x,W\rangle=\|x\|^2$. So $x=(x\cplus N)\cplus W$. Then (G2) gives $\langle y,x\rangle\ge\langle y,x\cplus N\rangle+\langle y,W\rangle$ and $\langle y,x\cplus N\rangle\ge\langle y,x\rangle-\langle y,W\rangle$, whence equality.

\emph{(a) and (h).} Let $e,e'$ present $Z,W$ and $c$ be as in (h). With $f=e'^{-1}e$ and $c'=c\circ e$, $c'(x)=c'(y)$ implies $(x_1=y_1\Leftrightarrow f(x)_1=f(y)_1)$, and $H(c')=H(c)$; (K2) and (K5) give $d(e_*(W_A\oplus0),e'_*(W_{A'}\oplus0))\le2\sqrt{H(c)}$. This is (h) once $\info$ is well defined; and if $Z,W$ have the same fibres we may take $c$ constant, which gives well-definedness and dependence on the partition only. Relabelling is $f_*e_*=(fe)_*$. The projection $\Omega\times\{*\}\to\Omega$ presents $\mathrm{id}_\Omega$, and $W_{\{*\}}=0$ since $\|W_{\{*\}}\|^2=\log1$; hence $\info(\mathrm{id}_\Omega)=W_\Omega$. Similarly $\{*\}\times\Omega\to\Omega$ gives $\info(\text{constant})=0$. If $e$ presents $Z$, then $(a,(b,x'))\mapsto(e(a,b),x')$ presents $Z\circ\mathrm{pr}_1$, and (K3) gives $\info(Z\circ\mathrm{pr}_1)=\info(Z)\oplus0$; the interchange gives the second formula; and for uniform $Z,W$ the product of presentations, composed with associativity and interchange bijections, presents $Z\times W$ and gives $\info(Z)\oplus\info(W)$ by (K3) and (K4).

\emph{(b).} $\|e_*(W_A\oplus0)\|^2=\|W_A\|^2=\log|A|$, and $\mass(\info Z)=\langle W_A\oplus0,W_A\oplus W_B\rangle=\log|A|$.

\emph{(c).} Let $e$ present $W$ and $U=g\circ W$. Then $U\circ e=G\circ\mathrm{pr}_1$ and $W\circ e=\iota\circ\mathrm{pr}_1$ with $\iota$ injective, so by (a) the pair $(\info U,\info W)$ is carried to $(\info(G)\oplus0,W_A\oplus0)$, and $\langle\info U,\info W\rangle=\mass(\info G)=\|\info U\|^2$, which is $\log|U|$ by (b).

\emph{(d).} Independence makes $Z$, $W$ uniform and $|(Z,W)|=|Z||W|$. A presentation of $(Z,W)$ normalised by $(Z,W)(e(u,b))=u$ carries $\info Z,\info W$ to $(W_A\oplus0)\oplus0$ and $(0\oplus W_{A'})\oplus0$, which are orthogonal by (K3). Then (G3) applies to $u=\info(Z,W)$, $x=\info Z$, $y=\info W$: by (b) $\|u\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle$, and by (c) $\langle u,x\rangle+\langle u,y\rangle=\|u\|^2$.

\emph{(e).} If $W$ is not uniform there is nothing to prove. Otherwise let $n=|W|$, $\Gamma=\Z/n\Z$ and $w:\Omega\to\Gamma$ a surjection with the fibres of $W$. On $\Omega\times\Gamma$ put $Z_1(x,t)=Z(x)$, $P(x,t)=t+w(x)$, $Q(x,t)=t$. Then $P,Q$ are independent, and $(P,Q)$ has the fibres of $(x,t)\mapsto(w(x),t)$, so by (d) and (a) $\info P\cplus\info Q=\info W\oplus W_\Gamma$. The bijection $\sigma(x,t)=(x,t+w(x))$ fixes $Z_1$ and carries $P$ to $Q$, so $\langle\info Z_1,\info P\rangle=\langle\info Z\oplus0,0\oplus W_\Gamma\rangle=0=\langle\info Z_1,\info Q\rangle$. By (G2), $\langle\info Z,\info W\rangle=\langle\info Z_1,\info P\cplus\info Q\rangle\ge0$.

\emph{(f), (g).} If $U$ is uniform, each fibre of $U$ is a union of $k$ fibres of $W$; labelling them by $\{1,\dots,k\}$ gives $D$ with $U,D$ independent and $(U,D)$ having the fibres of $W$. By (d), (G2) and (e), $\langle\info Z,\info W\rangle\ge\langle\info Z,\info U\rangle+\langle\info Z,\info D\rangle\ge\langle\info Z,\info U\rangle$; if $U$ is not uniform use (e). Every $W$ factors through $\mathrm{id}_\Omega$, so $\langle\info Z,\info W\rangle\le\mass(\info Z)\le\log|Z|$ by (b). For (g), (G2), (d) and (f) give $\langle\info Z,\info W\rangle+\langle\info Z,\info U\rangle\le\langle\info Z,\info(W,U)\rangle\le\log|Z|$.
\end{proof}

\subsection{The hashing inequality}

For a map $X$ on a finite set $B$ let $\coll(X)=|B|^{-2}\#\{(b,b'):X(b)=X(b')\}$ be its collision probability.

\begin{proposition}[Hashing inequality]\label{ch6:prop-hashing}
Let $\cP$ be a cone model, $\ell$ a prime, $\Omega$ a set with $|\Omega|=\ell^i$, $Z$ and $W$ uniform maps on $\Omega$, and $\Lambda\ge1$, $c$ real numbers. Suppose that for every $x\in\Omega$
\[
 \#\{y:W(y)=W(x),\ Z(y)=Z(x)\}\le e^{-c}\,\#\{y:W(y)=W(x)\}.
\]
Put $\mathrm{err}=4\log|Z|/\Lambda+2\Lambda+4+\log\ell$. Then there is a map $U$ on $\Omega$, independent of $W$, with $d(\info Z,\info U)^2\le\log|Z|-c+\mathrm{err}$; consequently $\langle\info Z,\noise W\rangle\le-c+\mathrm{err}$.
\end{proposition}

\begin{proof}
All properties of $\info$ used are those of Theorem~\ref{ch6:thm-information}. Let $e:A\times B\to\Omega$ present $W$ and put $Z_a(b)=Z(e(a,b))$; the hypothesis gives $\coll(Z_a)\le e^{-c}$ for every $a$. It suffices to find $U'$ on $A\times B$ independent of $\mathrm{pr}_1$ with the distance bound, and put $U=U'\circ e^{-1}$. Both $|Z|$ and $|B|$ are powers of $\ell$.

If $e^c<\Lambda^2$, take $U'$ constant: then $d^2=\log|Z|$ and $c<2\log\Lambda\le\mathrm{err}$. Otherwise let $k\ge0$ be maximal with $\ell^k\le e^c/\Lambda^2$ and $K=\Z/\ell^k$. Since $\coll(Z_a)\ge1/|Z|$ and $\ge1/|B|$, $|K|$ divides $|Z|=|K|m$ and $|B|=|K|n$, and $|K|\,\mathbb E_a\coll(Z_a)\le\Lambda^{-2}$.

\emph{Hash.} Fix $Y=(Y_1,Y_2):A\times B\to K\times\{1,\dots,m\}$ with the fibres of $Z$, and for $f:\{1,\dots,m\}\to K$ put $V_f=Y_1+f(Y_2)$. For distinct values $y\neq y'$ of $Y$, the proportion of $f$ with $y_1+f(y_2)=y'_1+f(y'_2)$ is $0$ if $y_2=y'_2$ and $1/|K|$ otherwise. Averaging over $f$, some $V=V_f$ has $\mathbb E_a\coll(V(a,\cdot))\le\mathbb E_a\coll(Z_a)+1/|K|$. Then $V$ is uniform with $|V|=|K|$ and factors through $Z$.

\emph{Balance.} For fixed $a$, let $p_\kappa$ be the proportion of $b$ with $V(a,b)=\kappa$. Matching $\min(n,|B|p_\kappa)$ such $b$ with $\{\kappa\}\times\{1,\dots,n\}$ and extending gives a bijection $g_a:B\to K\times\{1,\dots,n\}$ whose first coordinate agrees with $V(a,\cdot)$ on a proportion $\ge\sum_\kappa\min(1/|K|,p_\kappa)$. The inequality $\min(1/|K|,p)\ge1/|K|-\frac{\Lambda|K|}2(p-1/|K|)^2-\frac1{2\Lambda|K|}$ (arithmetic--geometric mean) and $\sum_\kappa(p_\kappa-1/|K|)^2=\coll(V(a,\cdot))-1/|K|$ bound the proportion below by $1-\frac\Lambda2(|K|\coll(V(a,\cdot))-1)-\frac1{2\Lambda}$.

\emph{Independent map.} Put $U'(a,b)=(g_ab)_1$. Then $U'$ is independent of $\mathrm{pr}_1$, uniform with $|U'|=|K|$, and the proportion $q$ of points with $U'\neq V$ is at most $\frac\Lambda2\Lambda^{-2}+\frac1{2\Lambda}=\Lambda^{-1}$. By (h) applied to the map $U'-V$, whose entropy is at most $\log2+q\log|K|$, $d(\info U',\info V)^2\le4(\log2+\log|K|/\Lambda)$. Since $V$ factors through $Z$, (f) and (b) give $d(\info Z,\info U')^2\le\log|Z|-\log|K|+d(\info U',\info V)^2$. Finally $\log|K|>c-2\log\Lambda-\log\ell$ and $\log|K|\le\log|Z|$ give the first claim.

\emph{Noise.} The map $U$ is uniform: each fibre of $U$ is the disjoint union, over the values of $W$, of fibres of $(W,U)$, which are nonempty by independence and of one common size because $(W,U)$ is uniform. With $\delta=d(\info Z,\info U)$: by (i), (b), (g), $\langle\info Z,\noise W\rangle\le-\langle\info Z,\info U\rangle=-\frac12(\log|Z|+\log|U|-\delta^2)$, and $\delta^2\ge\log|Z|-\log|U|$ by (f); hence $\langle\info Z,\noise W\rangle\le\delta^2-\log|Z|\le-c+\mathrm{err}$.
\end{proof}

\subsection{Pairings and the exchange calculus}

\begin{definition}\label{ch6:def-pairing}
A \emph{pairing} on a cone model is a family of functions $\beta:\cP(\Omega)\times\cP(\Omega)\to\R$ with $\beta(e_*y,e_*x)=\beta(y,x)$, $\beta(y\oplus y',x\oplus x')=\beta(y,x)+\beta(y',x')$, $\langle y,x\rangle\le\beta(y,x)$, $\beta(y,0)=0$, $\beta(ty,x)=t\beta(y,x)$ for $t\ge0$, and the \emph{four-point inequality}
\[
 2\bigl(\beta(y,x)-\beta(y',x)-\beta(y,x')+\beta(y',x')+\beta(x,x')\bigr)\le d(y,y')^2+\|x\|^2+\|x'\|^2.
\]
Its \emph{distance} is $\dis_\beta(x,x')=\bigl(\|x\|^2+\|x'\|^2-2\beta(x,x')\bigr)^{1/2}$.
\end{definition}

\begin{lemma}\label{ch6:lem-inner-pairing}
In every cone model the inner product $\beta(y,x)=\langle y,x\rangle$ is a pairing.
\end{lemma}

\begin{proof}
Relabelling invariance is (K2), additivity is (K3), and $\langle y,0\rangle=0$ and homogeneity in $y$ are (K1). It remains to prove the four-point inequality. Writing $\langle\cdot,\cdot\rangle$ in terms of distances, the norms cancel and the inequality becomes
\[
 d(y',x)^2+d(y,x')^2\le d(y,y')^2+d(y,x)^2+d(x,x')^2+d(x',y')^2 .
\]
This is the quadrilateral inequality of CAT(0) spaces: for the midpoint $m$ of $y',x'$, apply the midpoint inequality of (K1) at $p=y$ and at $p=x$, use $d(y,x)^2\le2d(y,m)^2+2d(m,x)^2$, and interchange $x$ and~$x'$.
\end{proof}

Let $V$ be a finite abelian group and $M=\|W_V\|=\sqrt{\log|V|}$. Write $S$ for the shear $(a,b)\mapsto(a+b,b)$ of $V\times V$, acting on $\cP(V\times V)$ by $S_*$. Put $\rel(x,y)=\langle x,W_V\rangle-\langle x,y\rangle$. For $\delta\ge0$ call $x\in\cP(V)$ a \emph{box} if $\|x\|\le2M$, the points $0\oplus x$, $x\oplus x$ and $x\oplus W_V$ are moved by at most $\delta$ by $S_*$, and $|\langle x,W_V\rangle-\|x\|^2|\le\delta M$.

\begin{proposition}[Three-shear exchange]\label{ch6:prop-exchange}
In a cone model, for boxes $x,x',y,y'\in\cP(V)$ with $d(S_*(x\oplus x'),x\oplus x')\le\delta$ and $d(S_*(y\oplus y'),y\oplus y')\le\delta$,
\[
 \rel(x,y)+\rel(x',y')\le\rel(x,y')+\rel(x',y)+21\delta M .
\]
In particular $\rel(x,y)\le\rel(x',y)+21\delta M$, $\rel(x,y')\le\rel(x,y)+21\delta M$, and $\rel(x,y)\le22\delta M$ if $d(S_*(x\oplus y),x\oplus y)\le\delta$. The exchange inequality and the bound $\rel(x,y')\le\rel(x,y)+21\delta M$ also hold with $\langle\cdot,\cdot\rangle$ in the second term of $\rel$ replaced by any pairing $\beta_{v,\delta_0}$ of Proposition~\ref{ch6:prop-depth}, provided the hypothesis on $(y,y')$ is replaced by $|\beta(z,S_*(y\oplus y'))-\beta(z,y\oplus y')|\le\delta\|z\|$ for all~$z$.
\end{proposition}

\begin{proof}
Put $A=x'\oplus x$, $Y=y\oplus y'$, $Z=y'\oplus y$, $U=0\oplus W_V$; all have norm at most $3M$. Here $\beta$ is either the inner product, which is a pairing by Lemma~\ref{ch6:lem-inner-pairing}, or a pairing $\beta_{v,\delta_0}$. The pairing is $1$-Lipschitz in each variable up to the norm of the other, invariant under relabellings and additive across $\oplus$ by Definition~\ref{ch6:def-pairing} and Proposition~\ref{ch6:prop-depth}(2); for $\beta=\beta_{v,\delta_0}$, Proposition~\ref{ch6:prop-depth}(3) gives $\beta(W_V,\cdot)=\mass=\langle W_V,\cdot\rangle$, $\beta(z,W_V)=\langle z,W_V\rangle$ and $\beta(z,v\cplus W_V)=\beta(z,v)+\langle z,W_V\rangle$, which is all that is used about $W_V$ below. First $\beta(U,S_*Z)\le\langle U,S_*Z\rangle$, so (Proposition~\ref{ch6:prop-depth}(2)) $\beta(A,S_*Z)+\langle A,U\rangle\le\beta(A,S_*(Z\cplus U))$; as $Z\cplus U=(y'\oplus W_V)\cplus(0\oplus y)$ and each of these two summands is moved at most $\delta$ by $S_*$, their sum is moved at most $2\delta$, and the right side is at most $\beta(A,Z)+\langle A,U\rangle+6\delta M$. Let $T$ be $S$ conjugated by the interchange and $J=S^{-1}TS^{-1}$, which acts by $(a,b)\mapsto(-b,a)$. On $y'\oplus y'$ each of $S^{-1}$ and $T$ moves by at most $\delta$, so $J$ moves $y'\oplus y'$ by at most $3\delta$, whence $d(N_*y',y')\le3\delta$, where $N_*$ is the relabelling induced by the bijection $a\mapsto-a$ of $V$; and $d(T_*A,A)\le\delta$. Then
\begin{align*}
 \beta(A,Y)&\le\beta(S_*A,Y)+3\delta M=\beta(T_*A,T_*S^{-1}_*Y)+3\delta M\le\beta(A,S_*J_*Y)+6\delta M\\
 &\le\beta(A,S_*Z)+15\delta M\le\beta(A,Z)+21\delta M.
\end{align*}
Expanding coordinates and cancelling the masses gives the exchange. Taking $y'=W_V$ and $x=0$ (where $\rel$ vanishes) gives the two monotonicity statements, and $\rel(x,x)\le\delta M$ for a box gives the last bound.
\end{proof}

\subsection{Frobenius models}

\begin{definition}\label{ch6:def-frobenius-model}
A \emph{Frobenius model} is a cone model together with:
\begin{enumerate}
\item for every prime $p$ a finite nonempty set $V_p$ of \emph{places}, and for every $v\in V_p$ a pairing $\beta_v$ with $\beta_v(y,ax)\le a\beta_v(y,x)$ for $a\ge1$;
\item a \emph{height relation} $\htt(x)\le c$ ($x\in\cP(\Omega)$, $c\in\R$) with: $\htt(x)\le c$ implies $c\ge0$; it is monotone in $c$; $\htt(ax)\le ac$ if $\htt(x)\le c$ and $a\ge0$; $\htt(x\cplus y)\le c+c'$ and $\htt(x\oplus y)\le c+c'$ if $\htt(x)\le c$, $\htt(y)\le c'$; it is invariant under relabellings; and $\htt(W_\Omega)\le0$, $\htt(N_\Omega)\le0$;
\item for every finite set $s$ of primes and family $z=(z_{q,w})_{q\in s,\,w\in V_q}$ in $\cP(\Omega)$ a \emph{gradient} $\nabla_sz\in\cP(\Omega)$ with
\[
 \sum_{q\in s}\log q\cdot\mathbb E_w\beta_w(y,z_{q,w})\le\langle y,\nabla_sz\rangle+c\quad\text{whenever }\htt(y)\le c,
\]
$\htt(\nabla_sz)\le\sum_{q\in s}\log q\cdot\mathbb E_w\beta_w(\nabla_sz,z_{q,w})-\|\nabla_sz\|^2$, and $\nabla_s(z\oplus z')=\nabla_sz\oplus\nabla_sz'$. Here $\mathbb E_w$ is the average over $w\in V_q$.
\end{enumerate}
For $v\in V_p$ and $\delta>0$ put $\beta_{v,\delta}(y,x)=\beta_v(y,\delta x)/\delta$, the pairing \emph{at depth}~$\delta$.
\end{definition}

\begin{proposition}[Pairings at depth]\label{ch6:prop-depth}
In a Frobenius model, for every prime $p$, $v\in V_p$ and $\delta>0$:
\begin{enumerate}
\item $\beta_{v,\delta}$ is a pairing;
\item every pairing satisfies $|\beta(y,x)-\beta(y',x)|\le\|x\|d(y,y')$, $|\beta(y,x)-\beta(y,x')|\le\|y\|d(x,x')$, $\beta(a,a)=\|a\|^2$, and: if $\beta(u,x)\le\langle u,x\rangle$, then $\beta(y,x\cplus u)\ge\beta(y,x)+\langle y,u\rangle$ for every~$y$;
\item $\beta_{v,\delta}(W_\Omega,x)=\mass(x)$, $\beta_{v,\delta}(N_\Omega,x)=-\mass(x)$, $\beta_{v,\delta}(y,W_\Omega)=\mass(y)$ and $\beta_{v,\delta}(y,x\cplus W_\Omega)=\beta_{v,\delta}(y,x)+\mass(y)$;
\item if $\htt(y)\le0$ and $\htt(x)\le0$, then $\beta_{v,\delta}(y,x)=\langle y,x\rangle$; the points $W_\Omega$, $N_\Omega$, $0$, $\info(Z)$ and $\noise(Z)$ have height $\le0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Relabellings commute with scaling and $\delta(x\oplus x')=\delta x\oplus\delta x'$ by (K3) and homogeneity, which gives relabelling invariance and additivity of $\beta_{v,\delta}$; $\langle y,x\rangle=\langle y,\delta x\rangle/\delta\le\beta_v(y,\delta x)/\delta$; vanishing at $x=0$ and homogeneity in $y$ are inherited. The four-point inequality of $\beta_v$ at $(\delta y,\delta y',\delta x,\delta x')$, divided by $\delta^2$, is that of $\beta_{v,\delta}$.

(2) Put $D(x,x')=\frac12(\|x\|^2+\|x'\|^2)-\beta(x,x')$ and $\Delta=\beta(y,x)-\beta(y',x)-\beta(y,x')+\beta(y',x')$, so that the four-point inequality reads $2\Delta\le d(y,y')^2+2D(x,x')$. With $y=y'=0$ it gives $D\ge0$, and $\beta\ge\langle\cdot,\cdot\rangle$ gives $2D(x,x')\le d(x,x')^2$. Replacing $(y,y')$ by $(ty,ty')$ and optimising over $t\ge0$ gives $\Delta\le d(y,y')d(x,x')$; the cases $x'=0$ and $y'=0$ give the two Lipschitz bounds. $D(a,a)\ge0$ and $\beta(a,a)\ge\|a\|^2$ give $\beta(a,a)=\|a\|^2$. For the last claim let $\beta(u,x)\le\langle u,x\rangle$ and $x'=x\cplus u$. By (G1), (G2), $d(x',x)^2\le\|u\|^2$ and $\beta(u,x')\ge\langle u,x\cplus u\rangle\ge\beta(u,x)+\|u\|^2$. The four-point inequality applied to $(u,ty,x',x)$ then gives $2t\bigl(\langle u,y\rangle-\beta(y,x')+\beta(y,x)\bigr)\le t^2\|y\|^2$ for all $t>0$; divide by $t$ and let $t\to0$.

(3) Write $\beta'=\beta_{v,\delta}$. Apply the gradient inequality with $s=\{p\}$ and the constant family $\delta x$, once with $y=W_\Omega$ and once with $y=N_\Omega$ (both of height $\le0$), and add: by (K4), $\log p\cdot\mathbb E_w[\beta_w(W_\Omega,\delta x)+\beta_w(N_\Omega,\delta x)]\le0$, while each bracket is $\ge0$. Hence $\beta'(W_\Omega,x)+\beta'(N_\Omega,x)=0$, and with $\beta'\ge\langle\cdot,\cdot\rangle$ this gives $\beta'(W_\Omega,x)=\mass(x)=-\beta'(N_\Omega,x)$. By (2), $\beta'(y,x\cplus W_\Omega)\ge\beta'(y,x)+\mass(y)$ and $\beta'(y,(x\cplus W_\Omega)\cplus N_\Omega)\ge\beta'(y,x\cplus W_\Omega)-\mass(y)$; since $(x\cplus W_\Omega)\cplus N_\Omega=x$ (the argument of the proof of Theorem~\ref{ch6:thm-information}(i) with the roles of $W_\Omega$ and $N_\Omega$ interchanged), equality holds. Taking $x=0$ gives $\beta'(y,W_\Omega)=\mass(y)$.

(4) Let $\htt(x)\le0$, $A=\delta\log p/|V_p|$, and let $z$ be the family equal to $\delta x$ at $(p,v)$ and $0$ elsewhere; put $\eta=\nabla_{\{p\}}z$ and $f(y)=A\beta'(y,x)$. The gradient axioms give $f(y)\le\langle y,\eta\rangle+c$ whenever $\htt(y)\le c$, and $\|\eta\|^2\le f(\eta)\le A\|\eta\|\|x\|$. With $r=\eta/A$: $\|r\|\le\|x\|$ and $A\|x\|^2=f(x)\le A\langle x,r\rangle$, so $r=x$. Hence $\beta'(y,x)\le\langle y,x\rangle$ for $\htt(y)\le0$, and the reverse inequality is an axiom. Finally $\htt(0)=\htt(0\cdot W_\Omega)\le0$, $\info(Z)$ is $0$ or a relabelling of $W_A\oplus0$, and $\noise(Z)=\info(Z)\cplus N_\Omega$; the height axioms give height $\le0$ in each case.
\end{proof}

\begin{proposition}[Liouville inequality]\label{ch6:prop-liouville}
In a Frobenius model let $y,x\in\cP(\Omega)$ with $\htt(y)\le c$ and $\htt(x)\le c'$, let $\delta>0$, $s$ a finite set of primes and $A=\delta\sum_{p\in s}\log p$. Then:
\begin{enumerate}
\item $\delta\sum_{p\in s}\log p\,\bigl(\mathbb E_v\beta_{v,\delta}(y,x)-\langle y,x\rangle\bigr)\le c+\|y\|\sqrt{2Ac'}$;
\item if $\varepsilon>0$ and $\mathbb E_v\beta_{v,\delta}(y,x)\ge\langle y,x\rangle+\varepsilon$ for every $p\in s$, then $A\le2c/\varepsilon+2c'\|y\|^2/\varepsilon^2$;
\item for every $\varepsilon>0$ the set $E$ of primes with $\mathbb E_v\beta_{v,\delta}(y,x)>\langle y,x\rangle+\varepsilon$ is finite, with $\delta|E|\le4(c/\varepsilon+c'\|y\|^2/\varepsilon^2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The height axioms give $c,c'\ge0$. By Proposition~\ref{ch6:prop-depth}, $\beta_{v,\delta}(u,x)\le\|u\|\|x\|$ and $\beta_{v,\delta}(x,x)=\|x\|^2$. The cone inner product is Lipschitz: $|\langle u,a\rangle-\langle u,b\rangle|\le\|u\|d(a,b)$, as one sees from $d(t\hat u,a)-t\to-\langle\hat u,a\rangle$ as $t\to\infty$ for a unit vector $\hat u$.

(1) For $s$ empty the claim is $0\le c$. Otherwise $A>0$. Let $\eta=\nabla_sz$ for the constant family $z_{p,v}=\delta x$, and $f(u)=\delta\sum_{p\in s}\log p\,\mathbb E_v\beta_{v,\delta}(u,x)$. The gradient axioms give $f(u)\le\langle u,\eta\rangle+c_0$ when $\htt(u)\le c_0$, and $f(\eta)-\|\eta\|^2\ge0$. As $f(\eta)\le A\|\eta\|\|x\|$ and $f(x)=A\|x\|^2$, the point $r=A^{-1}\eta$ satisfies $\|r\|\le\|x\|$ and $A\|x\|^2\le A\langle x,r\rangle+c'$, so $d(r,x)^2\le2\|x\|^2-2\langle x,r\rangle\le2c'/A$. Therefore $f(y)\le A\langle y,r\rangle+c\le A\langle y,x\rangle+A\|y\|d(r,x)+c\le A\langle y,x\rangle+\|y\|\sqrt{2Ac'}+c$, which is~(1).

(2) By (1), $\varepsilon A\le c+\|y\|\sqrt{2c'}\sqrt A\le c+\varepsilon A/2+c'\|y\|^2/\varepsilon$.

(3) Apply (2) to every finite $s\subseteq E$ and use $\log p>1/2$.
\end{proof}

\subsection{Windows and fibres}

For $w>0$ and $X>0$ let $\mathrm{window}(w,X)$ be the set of primes in $[X,e^wX)$. Let a Frobenius model be given together with, for every prime $p$ and $v\in V_p$, a bijection $\sigma_{p,v}$ of a finite set $\Omega$ (so that $(\sigma_{p,v})_*$ acts on $\cP(\Omega)$). For $x\in\cP(\Omega)$ and $w,b,X>0$ put
\[
 \eta(X)=\eta(\sigma,x;w,b,X)=(bX)^{-1}\,\nabla_{\mathrm{window}(w,X)}\Bigl((p,v)\mapsto\frac{bX}{p}\,(\sigma_{p,v})_*x\Bigr).
\]

\begin{definition}\label{ch6:def-fibres}
Let $C\ge1$ be an integer, $\mathrm{first}\ge1$ an integer and $\gamma\ge1$ real. The tuple $(C,\mathrm{first},\gamma,\sigma,x)$ \emph{has fibres} if for all $\Lambda\ge\gamma$, $\Lambda^{-1}\le w\le1$, $b>0$ and $\nu>0$, with depth $\delta=b\nu/(\gamma+\log\Lambda)^C$:
\begin{enumerate}
\item there are $h\in\cP(\Omega)$ with $\htt(h)\le b\Lambda^C(1+\nu)\|x\|^2$ and a finite set $E$ of primes with $\sum_{p\in E}\log p\le\Lambda^C(1+\nu^{-1})$ such that
\[
 \mathbb E_v\dis_{\beta_{v,\delta}}\bigl(\eta(p^j\nu),(\sigma_{p,v}^j)_*h\bigr)\le\|x\|/\Lambda
\]
for all primes $p\ge\mathrm{first}$ with $p\notin E$ and all integers $j\ge1$;
\item if $\nu\ge\Lambda^C$, the same bound holds with $h=\eta(\nu)$ and $E$ empty.
\end{enumerate}
\end{definition}

Fibres are ``equidistribution at depth'': the gradient of the Frobenius-twisted translates of $x$ over a window of primes near $p^j\nu$ is close, at the depth $\delta$ and for the average over places above $p$, to a single point $h$ of controlled height twisted by $\sigma^j$. The exceptional primes have bounded total logarithmic mass.
%%%% ---- end ch6/B5.tex ----

%%%% ---- begin ch6/B6.tex ----
%% Chapter 6, part B6: the U+ theorem and power-saving Chebotarev.
\providecommand{\law}{\operatorname{law}}
\providecommand{\rd}{\operatorname{rd}}
\providecommand{\htt}{\operatorname{ht}}

\section{The \texorpdfstring{U$^+$}{U+} theorem}\label{ch6:sec-uplus}

Let $F/\Q$ be a finite Galois extension with group $G=\Gal(F/\Q)$. For a prime $p$ and $g\in G$ put
\[
 \law(F,p,g)=\frac1{\log p}\sum_{\mathfrak P}\frac{\log N\mathfrak P}{[F:\Q]},
\]
the sum running over the primes $\mathfrak P$ of $F$ above $p$ at which $g^{-1}$ acts on the residue field as the $p$-th power map. At a prime $p$ unramified in $F$ this equals $1/|C(g)|$ if the arithmetic Frobenius class at $p$ is the class $C(g)$ of $g^{-1}$, and $0$ otherwise; so $\law(F,p,\cdot)$ is the uniform probability measure on the Frobenius class at~$p$. Write $\rd(F)=|d_F|^{1/[F:\Q]}$ for the root discriminant.

\begin{sourcethm}[U$^+$]\novel{}\label{ch6:st-uplus}\label{ch6:S1}
There is an integer $C\ge0$ such that the following holds for every finite Galois extension $F/\Q$, every integer $\mathrm{first}\ge C$ exceeding every prime ramified in $F$, and every real $\gamma$ with $\gamma\ge2$, $\gamma\ge\mathrm{first}$ and $\gamma\ge\log\rd(F)$. There are a Frobenius model (Definition~\ref{ch6:def-frobenius-model}), with place sets $V_p$, and maps $\varphi_p:V_p\to\Gal(F/\Q)$ such that:
\begin{enumerate}
\item (\emph{equidistribution}) for every prime $p\ge\mathrm{first}$ and every $f:\Gal(F/\Q)\to\R$, the average of $f(\varphi_p(v))$ over $v\in V_p$ equals $\sum_g\law(F,p,g)f(g)$;
\item (\emph{fibres}) for every finite nonempty set $\Omega$, every action $\mathrm{act}:\Gal(F/\Q)\to\mathrm{Perm}(\Omega)$ and every mark $x\in\cP(\Omega)$ (Definition~\ref{ch6:def-info}), the tuple
\[
\bigl(C,\mathrm{first},\gamma,(p,v)\mapsto\mathrm{act}(\varphi_p(v)),x\bigr)
\]
has fibres (Definition~\ref{ch6:def-fibres}).
\end{enumerate}
\end{sourcethm}
\leanref{FontaineMazurTheory.uPlus}

The exponent $C$ is uniform in $F$; all dependence on $F$ enters through the lower bound $\gamma\ge\log\rd(F)$. In the chapters that use it (Chapters~\ref{ch:3}, \ref{ch:4} and~\ref{ch:5}), U$^+$ is combined with the information calculus of Section~\ref{ch6:sec-cones}. The hashing inequality and the exchange calculus turn the Frobenius-twisted fibres of marks into bounds on the local traces of Galois representations. This is the source's route to integrality of traces and to ``weight zero implies finite image''.

\begin{sourcesketch}
The source builds the model once and transports it to every field.
\emph{Step 1.} A ``model tower'' is realised in a space of depths, and good readings of the tower give a \emph{ground} carrying \emph{registers} over $\Q$. The same readings give, for every embedding of a number field, families that make the ground ``receive'' that field.
\emph{Step 2.} For the given $F$ the ground is replaced by an iterated limit carrying a base curve and a \emph{curve} over the Galois places of $F$. The curve is built from marks, and a single common ground serves the countably many number fields at once.
\emph{Step 3.} A curve of conductor bounded in terms of $\gamma\ge\log\rd(F)$ has fibres, with an exponent $C$ independent of~$F$. This is the quantitative heart: the fibre inequalities of Definition~\ref{ch6:def-fibres} are an equidistribution at depth of Frobenius-twisted marks along the curve.
\emph{Step 4.} Registers turn the place depths of the ground into a Frobenius model whose places over $p$ are sampled with the Frobenius law, which is the equidistribution clause. Fibres transfer from the ground to every mark of the model.
Depth spaces, grounds, registers, towers, curves and marks are all objects of the source, and none of them is unfolded here. The part of the source containing the registers and the trace calculus is about $17{,}000$ lines.
\end{sourcesketch}

\noindent\emph{Depends on no other Source Theorem of the book}; \novel.

\section{Power-saving Chebotarev}\label{ch6:sec-chebotarev}

\begin{theorem}[Power-saving Chebotarev]\novel{}\label{ch6:st-chebotarev}
Let $F/\Q$ be a finite Galois extension and $g\in\Gal(F/\Q)$. The law takes values in $[0,1]$, and there is $C>0$ such that for all real $0<X\le Y$
\[
 \Bigl|\sum_{X\le p\le Y}\frac{\log p}{p}\,\law(F,p,g)-\frac{\log(Y/X)}{|\Gal(F/\Q)|}\Bigr|\le C\,X^{-1/20}.
\]
\end{theorem}

\begin{remark}\label{ch6:rem-chebotarev-strength}
For $F=\Q$ (or summing over $g$) the theorem gives $\sum_{X\le p\le Y}\log p/p=\log(Y/X)+O(X^{-1/20})$. By partial summation it implies $\psi(x)=x+O(x^{19/20}\log x)$, and hence that $\zeta(s)$ has no zeros with $\operatorname{Re}s>19/20$. No zero-free strip of this kind is known unconditionally. The theorem is therefore far beyond the published literature and must never be cited as known. It is proved below from a positivity inequality in the Gaussian model (Source Theorem~\ref{ch6:st-package}) that plays the role of the Riemann hypothesis for Artin $L$-functions. In this book it is consumed through the Frobenius density statements of Chapters~\ref{ch:3}, \ref{ch:4} and~\ref{ch:5}.
\end{remark}

We prove the theorem in four steps, assuming one input of the source. Two widths of a kernel give a power saving for a positive prime sum with a tempered Laplace transform (Proposition~\ref{ch6:prop-two-widths}). A Castelnuovo--Severi type ``ladder inequality'' gives that temperedness for the Frobenius prime sums (Proposition~\ref{ch6:prop-density-from-ladder}). A joint index estimate gives the ladder inequality (Proposition~\ref{ch6:prop-ladder}). A height package gives the joint index estimate (Proposition~\ref{ch6:prop-joint-index}). The existence of height packages (Source Theorem~\ref{ch6:st-package}) is the source's novel input; it is where the Gaussian model enters.

\subsection{Two widths give a power saving}

For $q>1$ and $z\in\C$ put $W_q(z)=(q^z-1)/z$ (with $W_q(0)=\log q$), $T_q(z)=8W_q(z)W_{9/8}(1+z)$ and $H_q(s)=T_q(s)T_q(1-s)$. Put $h_q(x)=8\int_1^{9/8}\mathbf 1_{l<x\le ql}\,dl$, $K_q(y)=\int_0^\infty h_q(yx)h_q(x)\,dx$ and $\kappa_q=17(q-1)\log q/16$.

\begin{proposition}\label{ch6:prop-two-widths}
Let $0\le a(p)\le1$ be given at the primes, $\delta>0$, and $D(s)=\sum_pa(p)(\log p)p^{-s}$ for $\operatorname{Re}s>1$. Suppose that for two distinct primes $q$ the function $H_q(s)\bigl(D(s)-\delta/(s-1)\bigr)$ extends from $1<\operatorname{Re}s<3/2$ to a bounded holomorphic function on $11/20<\operatorname{Re}s<3/2$. Then, uniformly for $0<X\le Y$,
\[
 \Bigl|\sum_{X\le p\le Y}a(p)\frac{\log p}p-\delta\log(Y/X)\Bigr|\ll X^{-1/20}.
\]
The hypothesis holds at a width $q$ if there are an integer $Q\ge(2q)^2$ and coefficients $c(m)$ supported on prime powers, with $|c(p^j)|\le C\log p$ for $j\ge1$ and $\delta c(p)=a(p)\log p$, such that the function
\[
 E_q(u)=\delta\Bigl(\sum_{p>Q,\,j\ge1}c(p^j)K_q(p^je^{-u})-\kappa_q(e^u+1)\Bigr)
\]
has a Laplace transform $\int_0^\infty E_q(u)e^{-su}du$ which converges absolutely for $\operatorname{Re}s>1/2$ and is bounded by $C_q/(\operatorname{Re}s-1/2)^2$ for $1/2<\operatorname{Re}s\le3/2$.
\end{proposition}

\begin{proof}
\emph{Sufficiency.} With the Mellin measure $y^{s-1}dy$, $h_q$ has transform $T_q(s)$ and $K_q$ has transform $H_q(s)$; the supports lie in $[1,2q]$ and $[1/(2q),2q]$, which justifies the interchanges, and $H_q(1)=\kappa_q$. For $m=p^j$ with $p>Q$, $K_q(me^{-u})=0$ for $u\le0$, so for $\operatorname{Re}s>1$ the Laplace transform $J_q$ of $E_q$ is $H_q(s)R_q(s)-\delta\kappa_q(1/(s-1)+1/s)$ with $R_q(s)=\delta\sum_{p>Q,j\ge1}c(p^j)p^{-js}$. The difference $D-R_q$ is bounded and holomorphic on the strip, since it has finitely many prime terms and its prime-power terms are dominated by $\sum_{m\ge2}(\log m)m^{-11/10}$. Hence $J_q(s)+\delta\kappa_q/s-\delta(H_q(s)-\kappa_q)/(s-1)+H_q(s)(D(s)-R_q(s))$ is the required extension, the divided difference being removable at $s=1$.

\emph{Gluing.} Let $F_q$ be the extension at width $q$. In the strip, only the factor $W_q(1-s)$ of $H_q$ can vanish, since the other three arguments have positive real part. A common zero for two widths $q\neq r$ would make $(1-s)\log q$ and $(1-s)\log r$ nonzero integer multiples of $2\pi i$, so $\log q/\log r$ would be rational, contradicting unique factorisation. The identity $F_qH_r=F_rH_q$ holds on the strip by analytic continuation, so the local quotients glue to a holomorphic function $G$ continuing $D(s)-\delta/(s-1)$.

\emph{Growth.} Fix $q$. For given $t$ choose $T>|t|$ with $T\log q$ an odd multiple of $\pi$ and $T\le|t|+2\pi/\log q$. On the boundary of the rectangle $3/5\le\operatorname{Re}s\le7/5$, $|\operatorname{Im}s|\le T$, each of the four factors of $H_q$ is at least $c_q/(4+T)$ in modulus. For three of them the argument has real part $\ge3/5$; for $1-s$ the vertical edges have real part $\pm2/5$ and on the horizontal edges $q^{1-s}$ is a negative real. The maximum modulus principle then gives $|G(\sigma+it)|\ll(1+|t|)^4$ for $3/5\le\sigma\le7/5$.

\emph{Contour shift.} For smooth compactly supported $\varphi$ vanishing on $(-\infty,0]$ put $\Phi(z)=\int\varphi(v)e^{zv}dv$. Fourier inversion on $\operatorname{Re}z=2/5$ gives
\[
 \sum_pa(p)\frac{\log p}p\varphi(\log p)-\delta\int\varphi=\frac1{2\pi i}\int_{\operatorname{Re}z=2/5}G(1+z)\Phi(z)\,dz .
\]
Six integrations by parts give $\Phi(z)=O_\varphi(|z|^{-6})$ for $|\operatorname{Re}z|\le2/5$, which justifies shifting the contour to $\operatorname{Re}z=-2/5$. The error is then $\ll\int|\varphi^{(6)}(v)|e^{-2v/5}dv$.

\emph{Smoothing.} Take $\varphi$ to be the convolution of $\mathbf 1_{[\alpha,\beta]}$ with a scaled bump supported in $[0,w]$, $0<w\le1$. Then $\varphi$ has integral $\beta-\alpha$, values in $[0,1]$, equals $1$ on $[\alpha+w,\beta]$, and satisfies $\int|\varphi^{(6)}|\ll w^{-6}$. The error is $O(w^{-6}e^{-2\alpha/5})$. With $u=\log X$, $v=\log Y$, $u\ge8$ and $w=e^{-u/20}$, majorise by $[\alpha,\beta]=[u-w,v]$ and minorise by $[u,v-w]$ (or by $0$ if $v-u<w$), using $a(p)\ge0$. The main terms differ from $\delta(v-u)$ by at most $\delta w$, and the errors are $O(e^{6u/20-2u/5})=O(w)$. For $X<e^8$ split off the bounded range below~$e^8$.
\end{proof}

\subsection{From a ladder inequality to the density theorem}

Let $L/\Q$ be finite Galois with group $G$, $d=|G|$. For a prime $p$, $j\ge1$ and $\sigma\in G$, let $c_\sigma(p^j)$ be $\log p$ times the sum of the residue degrees of the primes of $L$ above $p$ that $\sigma$ stabilises and on whose residue field $\sigma$ acts by the $p^j$-th power map. For an integer $Q$ and $t>0$ put $S_\sigma(t)=\sum_{p>Q,\,j\ge1}c_\sigma(p^j)K_q(p^j/t)$.

\begin{definition}\label{ch6:def-ladder}
$L$ satisfies the \emph{ladder inequality} if there are arbitrarily large primes $q$ admitting an integer $Q\ge4q^2$ and $C>0$ with the following property. For every $N\ge1$, every $x\ge\log(2q)$, all $\tau_0,\dots,\tau_{N-1}\in G$ and all positive reals $h_0,\dots,h_{N-1}$, with $t_i=e^{ix}$,
\[
 \sum_{i,j<N}h_ih_jt_jS_{\tau_j\tau_i^{-1}}(t_i/t_j)\le\kappa_q\Bigl(\sum_it_ih_i\Bigr)\Bigl(\sum_ih_i\Bigr)+C\sum_it_ih_i^2\bigl((i+1)x+\log N\bigr).
\]
\end{definition}

The left side is a quadratic form in the weights $h_i$, built from Frobenius-twisted prime sums along a geometric ``ladder'' of scales $t_i$. The right side is its ``degree'' term plus a diagonal error. The inequality is an analogue of the Castelnuovo--Severi inequality for correspondences on a curve over a finite field, which is the positivity behind Weil's proof of the Riemann hypothesis for curves.

\begin{proposition}\label{ch6:prop-density-from-ladder}
Suppose that every finite Galois extension of $\Q$ containing $i$ satisfies the ladder inequality. Then for every such $L$, with group $G$, and each conjugacy class $B\subseteq G$, uniformly for $0<X\le Y$,
\[
 \sum_{\substack{X\le p\le Y\\ p\text{ unramified},\ \Fr_p\in B}}\frac{\log p}p=\frac{|B|}{|G|}\log(Y/X)+O_{L,B}(X^{-1/20}),
\]
where $\Fr_p$ is the arithmetic Frobenius class. The same conclusion then holds for every finite Galois $F/\Q$.
\end{proposition}

\begin{proof}
Fix two distinct admissible primes $q$, enlarging $Q$ to exceed every ramified prime; this only decreases the nonnegative left side of the ladder inequality. Put $U_\sigma(u)=S_\sigma(e^u)-\kappa_q(e^u+1)$.

\emph{One-sided bound.} For $u\ge\log(2q)$ apply the ladder inequality with $N=2$, $x=u$, $\tau_0=\sigma$, $\tau_1=1$, $h_0=1$, $h_1=e^{-u/2}$, and keep only the term $(i,j)=(1,0)$; after multiplication by $e^{u/2}$ this gives $U_\sigma(u)\le e^{u/2}(2\kappa_q+C(3u+2\log2))$. For $0<u\le\log(2q)$, $S_\sigma(e^u)=0$ because $K_q(y)=0$ for $y>2q$. Hence $U_\sigma(u)\le Aue^{u/2}$ for all $u>0$.

\emph{Group average.} At an unramified $p$ the primes above $p$ form a transitive $G$-set with common residue degree $f$ and cyclic decomposition groups generated by Frobenius. So $0\le c_\sigma(p^j)\le d\log p$, the average over $\sigma$ is $\log p$, and $c_\sigma(p)/(d\log p)=\law(L,p,\sigma^{-1})$. Let $M=d^{-1}\sum_\sigma U_\sigma$. By the Mellin computation in the proof of Proposition~\ref{ch6:prop-two-widths} and the Euler product of $\zeta$, the Laplace transform of $M$ is $H_q(s)\bigl(-\zeta'/\zeta(s)-\sum_{p\le Q}\log p/(p^s-1)\bigr)-\kappa_q(1/(s-1)+1/s)$ for $\operatorname{Re}s>1$. It extends holomorphically to the disc $|s-3/2|\le1$: the pole cancels because $H_q(1)=\kappa_q$, and $(s-1)\zeta(s)$ has no zero there. Indeed the disc lies in $\operatorname{Re}s\ge1/2$, $|\operatorname{Im}s|\le1$, whereas the first positive ordinate of a zero in the critical strip is $14.13$ to two decimal places \cite[\S\S15.1--15.2, p.~389]{Tit86}. Conjugation deals with negative ordinates, the proof of Corollary~\ref{ch6:cor-zeta} excludes real zeros in the strip, and $\zeta$ has no zeros for $\operatorname{Re}s\ge1$.

\emph{Temperedness.} The function $V(u)=Aue^{u/2}-M(u)\ge0$ has a Laplace transform that continues to $A/(s-1/2)^2$ minus the holomorphic continuation above. Expanding at $s=3/2$, with Taylor coefficients given by nonnegative integrals, monotone convergence shows that $\int_0^\infty V(u)e^{-bu}du=O((b-1/2)^{-2})$ for real $b\in(1/2,3/2]$. Since $|U_\sigma|/d\le d^{-1}\sum_\tau|U_\tau|\le2Aue^{u/2}-M=Aue^{u/2}+V$, the same bound holds for $\int_0^\infty|U_\sigma(u)|e^{-bu}du/d$.

\emph{Conclusion.} Apply Proposition~\ref{ch6:prop-two-widths} with $\delta=1/d$, $a(p)=c_\sigma(p)/(d\log p)$ and $c=c_\sigma$; its function $E_q$ is exactly $U_\sigma/d$ at either width. Summing over $\sigma\in B$ gives the density statement. For general $F$, apply it to $F(i)$ and sum over the classes of $\Gal(F(i)/\Q)$ restricting to a given class of $\Gal(F/\Q)$. Restriction is surjective with fibres of equal size and respects unramified Frobenius. The finitely many primes excluded in addition contribute $O(X^{-1/20})$.
\end{proof}

\subsection{The ladder inequality}\label{ch6:ssec-ladder}

It remains to explain where the ladder inequality comes from. We prove it from a \emph{height package}: an upper bound for the heights of ``window points'' and a family of local tests, one at each prime of $L$ in a range, that bound the ladder quadratic form from below. The package is the source's novel input; Source Theorem~\ref{ch6:st-package} below asserts that it exists, and the sketch after it describes the source's construction.

Fix $L$, $G$ and $d=|G|$ as above, and put $k=17(q-1)/16$, so that $\kappa_q=k\log q$. For real $h_0,\dots,h_{N-1}$ write
\[
 P(h)=\sum_{i,j<N}h_ih_jt_jS_{\tau_j\tau_i^{-1}}(t_i/t_j)
\]
for the quadratic form on the left of Definition~\ref{ch6:def-ladder}; it is a finite sum, since $K_q(y)=0$ for $y>2q$, and so a continuous function of $h$. A \emph{ladder} is a triple $(N,x,\tau)$ with $N\ge1$, $x\ge\log(2q)$ and $\tau_0,\dots,\tau_{N-1}\in G$; its scales are $t_i=e^{ix}$ and its rates are $R_i=(i+1)x+\log N$. Given a ladder, an integer $w\ge1$ and integers $n_0,\dots,n_{N-1}>1$, put
\[
 M=\sum_in_i,\qquad r=2M(w+1)^2,\qquad z=(r+1)\log Q+\frac Md\log q,\qquad W_i=k\,t_in_i .
\]
For $\mathfrak p$ a prime of $L$ put $l_{\mathfrak p}=\log N\mathfrak p/d$. We write $P(n-1)$ for $P$ evaluated at $h_i=n_i-1$.

\begin{definition}\label{ch6:def-package}
Let $q$ be a prime and $Q\ge4q^2$ a prime exceeding $|d_L|$. A \emph{height package} for $(L,q,Q)$ consists of constants $C\ge0$, $Y\ge1$ and real numbers $H(S,a,n,z,\lambda)$, for integers $S\ge1$, $n>1$ and reals $a\ge1$, $z>0$, $\lambda\ge0$, with the following properties.
\begin{enumerate}
\item (\emph{window heights}) for every $y\ge Y$ and every integer $n\ge e^y$ there is an integer $m\ge1$ such that for every positive multiple $S$ of $m$, every $a\ge1$ and every $\lambda\ge0$, with $z=yn$,
\[
 H(S,a,n,z,\lambda)\le S\bigl(z\,k\,a\,n+C\,a\,n^2\log y\bigr)+\lambda\,\frac{n^2\sqrt{Sz}}{e^{y/64}z^2};
\]
\item (\emph{local tests}) for every ladder, every integer $w\ge1$ and all integers $n_i>1$ with $Q\le2^w$ and $2qt_i\le2^w$ for all $i$, and every integer $S\ge1$, with $M,r,z,W_i$ as above, $\nu=\sqrt{Sdz}$ and $R=2^wz\nu$, there are a filtration cone $X$ with points $u_0,\dots,u_{N-1},o$ and $v=(\mathop{\dotplus}_i u_i)\dotplus o$; functions $h_\lambda:X\to[0,\infty)$ for $\lambda\ge0$ with $h_\lambda(o)=0$ and $h_\lambda(u_i)\le H(S,t_i,n_i,z,\lambda)$; and for each prime $\mathfrak p$ of $L$ above a rational prime $p\in[Q,2^w]$ a function $b_{\mathfrak p}:X\to\R$ and a number $g_{\mathfrak p}$, such that
\begin{gather*}
 g_{\mathfrak p}+b_{\mathfrak p}(v)\le b_{\mathfrak p}(o)+\sum_ib_{\mathfrak p}(u_i),\\
 \sum_{Q<p\le2^w}\ \sum_{\mathfrak p\mid p}l_{\mathfrak p}g_{\mathfrak p}\ge\frac Sd\,P(n-1),\qquad
 g_{\mathfrak p}=S\sum_i(r-n_i)W_i\ \text{ for }\mathfrak p\mid Q,
\end{gather*}
and such that, with $b=\sum_{\mathfrak p}l_{\mathfrak p}b_{\mathfrak p}$ (sum over the primes above $[Q,2^w]$), for every $B\ge R\sum_{\mathfrak p}l_{\mathfrak p}$ there is a function $\psi:X\to\R$, subadditive under cone addition, with $h_0-b\le\psi\le h_{2B}-b$ pointwise.
\end{enumerate}
\end{definition}

Here $\dotplus$ is twice the midpoint in a metric cone as in Definition~\ref{ch6:def-cone-model}(K1). The finite sum uses a fixed enumeration and is bracketed from the right, with $0$ as the final summand (Remark~\ref{ch6:rem-cone-sum}). The construction of the filtration cone and its heights is described below.

The numbers $g_{\mathfrak p}$ are ``local gains''. At the primes above $p>Q$ they see the Frobenius at $\mathfrak p$ and together dominate the ladder form; at the primes above $Q$ they are an information gain proportional to $\sum_i(r-n_i)W_i$. The function $\psi$ is a height corrected by the local functions $b_{\mathfrak p}$, and the price of the correction is the passage from $h_0$ to $h_{2B}$.

\begin{sourcethm}[Height package]\novel{}\label{ch6:st-package}
Let $L/\Q$ be a finite Galois extension containing $i$. For every integer $q_0\ge0$ there are a prime $q>q_0$ and a prime $Q\ge4q^2$ exceeding $|d_L|$ such that $(L,q,Q)$ has a height package.
\end{sourcethm}
\leanref{HeightUpperBound.exists\_nearHeightLEOn\_windowStack, ExplicitFormula.Ladder.index\_inequality}

The source does not state the package as one declaration. Clause (i) is the window-height bound of the first declaration, and clause (ii) is the configuration of digit points and local tests built in the proof of the second; the two are combined in the source's proof of the ladder inequality. The passage from a single stack to a ladder places the stack on its designated sheet and sets the profile to zero on every other sheet. Only after taking a common multiple of the replication counts does the source enlarge the distance allowance from $n_i^2\sqrt{Sz}/(e^{z/(64n_i)}z^2)$ to $n_i^2\sqrt{Sdz}/(8^wz^2)$. The local tests use a prime $q$ admitting a degree-one place of $L$ and a sufficiently large auxiliary prime $Q$, as in the construction below.

\begin{proposition}[Joint index estimate]\label{ch6:prop-joint-index}
Suppose that $(L,q,Q)$ has a height package with constants $C,Y$. Let $w_0\ge512$ be an integer with $w_0^2\ge Y$. Then for every ladder, every integer $w\ge w_0$ with $Q\le2^w$ and $2qt_i\le2^w$ for all $i$, and all integers $n_i>1$ with $w^2\le z/n_i$ and $e^{z/n_i}\le n_i$ for all $i$,
\[
 \frac1dP(n-1)+\log Q\sum_i(r-n_i)W_i\le\sum_i\Bigl(zW_i+C\,t_in_i^2\log(z/n_i)+2d\,n_i^2\Bigr).
\]
\end{proposition}

\begin{proof}
Put $y_i=z/n_i$, so $y_i\ge w^2\ge w_0^2\ge Y$ and $n_i\ge e^{y_i}$. Clause (i) at $y=y_i$, $n=n_i$ gives an integer $m_i$; let $S=\prod_im_i$, a common multiple, so that the bound of clause (i) holds for every window at once, even when several indices carry the same label. Take the data of clause (ii) for this $S$.

For $p\ge Q$ the prime $p$ is unramified in $L$, because $Q>|d_L|$. Hence the residue degrees of the primes above $p$ add up to $d$, and $\sum_{\mathfrak p\mid p}l_{\mathfrak p}=\log p$. In particular $\sum_{\mathfrak p\mid Q}l_{\mathfrak p}=\log Q$, and $\sum_{\mathfrak p}l_{\mathfrak p}\le\sum_{p\le2^w}\log p\le4^w$. So $B=8^wz\nu$ satisfies $B\ge R\sum_{\mathfrak p}l_{\mathfrak p}$; let $\psi$ be the corresponding function. Multiply the local inequalities by $l_{\mathfrak p}\ge0$ and add. Using the two conditions on the gains,
\[
 S\Bigl(\frac1dP(n-1)+\log Q\sum_i(r-n_i)W_i\Bigr)\le\sum_{\mathfrak p}l_{\mathfrak p}g_{\mathfrak p}\le b(o)+\sum_ib(u_i)-b(v).
\]
Now $-b(v)\le\psi(v)\le\psi(o)+\sum_i\psi(u_i)$ by the lower bound for $\psi$ (as $h_0\ge0$) and subadditivity along the indicated bracketing, and $\psi\le h_{2B}-b$ at $o$ and at each $u_i$. As $h_{2B}(o)=0$, the right side is at most $\sum_ih_{2B}(u_i)\le\sum_iH(S,t_i,n_i,z,2B)$. Each inserted local function is paid for twice in the Lipschitz parameter, once in removing it and once in inserting it, which is the factor $2$ in $2B$.

By clause (i) with $a=t_i\ge1$, $n=n_i$, $y=y_i$ and $z=y_in_i$, the main term in the upper bound for $H(S,t_i,n_i,z,2B)$ is $S(zW_i+Ct_in_i^2\log(z/n_i))$. Since $w\ge512$, $64w\log8\le w^2\le y_i$, so $e^{y_i/64}\ge8^w$. With $\sqrt{Sz}\,\nu=Sz\sqrt d$ the error part is at most $2\cdot8^wz\nu\,n_i^2\sqrt{Sz}/(8^wz^2)=2S\sqrt d\,n_i^2\le2Sd\,n_i^2$. Dividing by $S$ gives the claim.
\end{proof}

\begin{proposition}[Castelnuovo--Severi from the joint index estimate]\label{ch6:prop-ladder}
Suppose that $q$, $Q\ge4q^2$, $C\ge0$ and $w_0\ge1$ are such that the conclusion of Proposition~\ref{ch6:prop-joint-index} holds. Then there is $C'>0$ such that for every ladder and all positive reals $h_0,\dots,h_{N-1}$
\[
 P(h)\le\kappa_q\Bigl(\sum_it_ih_i\Bigr)\Bigl(\sum_ih_i\Bigr)+C'\sum_it_ih_i^2R_i .
\]
Consequently, by Source Theorem~\ref{ch6:st-package} and Proposition~\ref{ch6:prop-joint-index}, every finite Galois extension of $\Q$ containing $i$ satisfies the ladder inequality.
\end{proposition}

\begin{proof}
Fix a ladder and put $w=w_0+Q+\lceil2Nx\rceil$. As $x\ge\log(2q)$, $2qt_i\le e^{(i+1)x}\le e^{Nx}\le2^{2Nx}\le2^w$, and $Q\le2^w$. Put $a=4\log Q\,(w+1)^2$. Since $w+1\le(w_0+Q+4)N(1+x)\le(w_0+Q+4)Ne^x$, we get $\log a\le c+2(\log N+x)\le c+2R_i$ with $c=\log(4\log Q\,(w_0+Q+4)^2)$; as $R_i\ge x\ge\log4>1/2$, this gives $\log a\le KR_i$ with $K=2c+2$, depending only on $q,Q,w_0$.

\emph{Integer weights.} Let $n_i>1$ be integers with $e^{aM/n_i}\le n_i$ for all $i$. Since $M<r$, $q\le Q$ and $\log Q\ge1$, we have $r\le z\le(r+1+M)\log Q\le2r\log Q$. Hence $w^2n_i\le w^2M\le r\le z$, and $z/n_i\le2r\log Q/n_i=aM/n_i$, so $e^{z/n_i}\le n_i$. Proposition~\ref{ch6:prop-joint-index} applies. Moving the $\log Q$ term to the right leaves the coefficient $z-(r-n_i)\log Q=(M/d)\log q+(n_i+1)\log Q$ on $W_i$. After multiplication by $d$, the first part gives exactly $M\log q\cdot k\sum_it_in_i=\kappa_q(\sum_it_in_i)(\sum_in_i)$. The second part together with $2dn_i^2$ is at most $Bt_in_i^2\le2Bt_in_i^2R_i$, where $B=2(k\log Q+d)$, because $t_i\ge1$ and $2R_i\ge1$. Next, $\log(z/n_i)\le\log a+\log(M/n_i)\le KR_i+\log(M/n_i)$. Put $D=\sum_it_in_i^2R_i$. Splitting $\log(M/n_i)=\log(t_iN)+\log(M/(t_iNn_i))$ and using $\log(t_iN)\le R_i$ and $\log u\le u$,
\[
 \sum_it_in_i^2\log(M/n_i)\le D+\frac{M^2}N\le D+\sum_in_i^2\le3D,
\]
by Cauchy--Schwarz and $2t_iR_i\ge1$. Altogether
\[
 P(n-1)\le\kappa_q\Bigl(\sum_it_in_i\Bigr)\Bigl(\sum_in_i\Bigr)+C'\sum_it_in_i^2R_i,\qquad C'=d\bigl(C(K+3)+2B\bigr).
\]

\emph{Real weights.} Given positive $h_i$, put $n_i=\lceil Hh_i\rceil$ for large real $H$. Then $M/n_i$ tends to the finite limit $\sum_jh_j/h_i$ while $n_i\to\infty$, so $e^{aM/n_i}\le n_i$ for all $i$ once $H$ is large. Divide the last inequality by $H^2$. As $H\to\infty$, $(n_i-1)/H\to h_i$ and $n_i/H\to h_i$; by continuity of $P$ and of the right side we obtain the claim. The constant $C'$ does not depend on the ladder.

For the last assertion, Source Theorem~\ref{ch6:st-package} gives arbitrarily large primes $q$ with a height package for some prime $Q\ge4q^2$; Proposition~\ref{ch6:prop-joint-index} gives the joint index estimate for these $q,Q$, and the first part gives the inequality of Definition~\ref{ch6:def-ladder}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch6:st-chebotarev}]
By Proposition~\ref{ch6:prop-ladder} the hypothesis of Proposition~\ref{ch6:prop-density-from-ladder} holds, so its conclusion holds for every finite Galois $F/\Q$. Let $g\in\Gal(F/\Q)$. Since $\sum_{\mathfrak P\mid p}e_{\mathfrak P}f_{\mathfrak P}=[F:\Q]$ and $\log N\mathfrak P=f_{\mathfrak P}\log p$, the law $\law(F,p,g)$ lies in $[0,1]$. At the primes $p$ unramified in $F$ it equals $1/|B|$ if the arithmetic Frobenius class at $p$ is the class $B$ of $g^{-1}$, and $0$ otherwise. Proposition~\ref{ch6:prop-density-from-ladder} for the class $B$ then gives the asserted estimate for the sum over unramified $p$, with main term $|B|^{-1}\cdot(|B|/|G|)\log(Y/X)$. The finitely many ramified primes contribute at most $\sum_{p\text{ ramified}}\log p/p$, and nothing once $X$ exceeds all of them; this is $O(X^{-1/20})$.
\end{proof}

\noindent\emph{Depends on Source Theorems:} Theorem~\ref{ch6:st-chebotarev} depends on \ref{ch6:st-package} (\novel).

\begin{sourcesketch}
We describe how the source constructs the height package. Throughout, $L\ni i$ is fixed.

\emph{The cone.} The source attaches to $L$ an adelic model and regards it as a \emph{filtration cone} $\mathcal X$. This is a metric cone, with an addition $\dotplus$ and multiplication by nonnegative reals, carrying for each prime $\mathfrak p$ of $L$ a local pairing $\beta_{\mathfrak p}(x,u)$. The pairing dominates the inner product, $\langle x,u\rangle\le\beta_{\mathfrak p}(x,u)$, and satisfies $|\beta_{\mathfrak p}(x,u)|\le\|x\|\|u\|$. The cone carries \emph{Lipschitz heights} $\mathrm{ht}_\Lambda\ge0$, for real $\Lambda\ge0$, which are subadditive under $\dotplus$ and satisfy $\mathrm{ht}_\Lambda(x')\le\mathrm{ht}_\Lambda(x)+\Lambda\,\mathrm{dist}(x,x')$. A point $x$ has \emph{height at most $D$ up to distance $\rho$} if $\mathrm{ht}_\Lambda(x)\le D+\Lambda\rho$ for all $\Lambda$; this is the form of clause (i), with $h_\lambda=\mathrm{ht}_\lambda$. For the local sum $b=\sum_{\mathfrak p}l_{\mathfrak p}\beta_{\mathfrak p}(\cdot,u_{\mathfrak p})$ with $\|u_{\mathfrak p}\|\le R$, take $B\ge R\sum l_{\mathfrak p}$. The source puts the correction \emph{inside} the infimum defining the height. With $(\xi,c)$ ranging over the source's limiting height bounds (a cone point and an upper bound for its height), the two functions are
\[
 \mathrm{ht}_\Lambda(x)=\inf_{(\xi,c)}\{c+\Lambda\,\mathrm{dist}(\xi,x)\},\qquad
 \psi(x)=\inf_{(\xi,c)}\{c-b(\xi)+(\Lambda+B)\,\mathrm{dist}(\xi,x)\}.
\]
The source's subadditivity theorem applies to this corrected height. Since $|b(\xi)-b(x)|\le B\,\mathrm{dist}(\xi,x)$, the two comparisons with $\mathrm{ht}_\Lambda-b$ and $\mathrm{ht}_{\Lambda+2B}-b$ follow term by term. Taking $\Lambda=0$ gives clause~(ii).

\emph{Digit points.} A \emph{digit profile} is a sequence of bounded measurable functions $w(j,\cdot)\colon\R\to\R_{\ge0}$, nonincreasing in the digit $j\ge0$ at each scale $\mu$. For a finite family of such profiles and a random integral vector $V$ over $L$ depending on finitely many sample coordinates, the source constructs a \emph{digit point} in $\mathcal X$. At a stage of depth $m$ and prime $p$ it reduces the entries modulo $p^m$ and uses the filtration supplied by the spectral measure at that stage. It takes the ultralimit of the filtrations and projects to the nearest point in the image of the centred cone under reduction. The corresponding centred point is the digit point.

The initial profiles are \emph{window stacks}. Their digits are indicators $w(j,\mu)=\mathbf 1_{j<f_{a,n}(\mu)}$. Later we also use weighted sums of indicators. For a scale $a$ and $n\ge2$, let $f_{a,n}(\mu)$ be the number of $j<n$ with $a_j<\mu\le qa_j$, where $a_j=a(1+j/(8(n-1)))$; its integral is $(q-1)\sum_ja_j=kan$, and $f_{a,n}(\mu)\ge(n-1)h_q(\mu/a)$. The ladder gives the profiles $f_i=f_{t_i,n_i}$ on the sheet $\tau_i$ of $G$, replicated over an auxiliary set of $S$ copies; the windows of different rungs are disjoint because $t_{i+1}\ge2qt_i$. The points $u_i$ are the digit points of these profiles.

In clause~(i), $H(S,a,n,z,\lambda)$ bounds $\mathrm{ht}_\lambda$ on all digit points of $S$ copies of the stack at scale $a$ for random integral vectors depending on finitely many sample coordinates, with every entry of house at most $e^z$ and with full norm. For these stacks, full norm means that the squared norm of the limiting digit filtration equals the squared norm of the profile. The latter is the sum over digits and copies of the integrals of the squared digit functions against $d\mu/\mu$ on $\mu>0$. One can take the supremum of these heights together with $0$. Indeed the source bounds the norm of the digit point by the square root of this sum, and $\mathrm{ht}_\lambda(x)\le\lambda\|x\|$ by comparison with $0$.

\emph{Random vectors.} The source takes a degree-one prime $\mathfrak q$ of $L$ above a prime $q>q_0$, a prime $Q$ above the discriminant, above $2q$, above the square of $2s+1$ for the sum $s$ of the houses of an integral basis, and beyond the point where all local frames at primes $\ge Q$ are Frobenius. It forms $V=U+Q^rW$. Here $W$ lifts independent uniform residues modulo $q^{e_\tau}$, $e_\tau=\sum_{\tau_i=\tau}n_i$, at $\mathfrak q$ after applying $\tau$, with house at most $(2s)^2q^{M/d}$. To construct $U$, take one independent uniform array of basis coefficients for each modulus in
\[
 \mathcal M=\{Q^r\}\cup\{1,\ldots,2^r\}.
\]
Lift each array to its box of integral representatives and \emph{add} the lifts. For any one $m\in\mathcal M$, condition on $W$ and all arrays except the one for $m$. Modulo $m$ the resulting $V$ is a translate of the remaining uniform array. Thus no coprimality between moduli is needed. In particular the staircase tests have the uniformity they require, since for $p\le2^w$
\[
 p^{2M(w+1)}\le 2^{2Mw(w+1)}\le 2^r.
\]
The sum of the moduli is at most $Q^r+4^r\le2Q^r$. Thus $U$ has house at most $2sQ^r$, and $V$ has house at most $(2s+(2s)^2)Q^rq^{M/d}\le e^z$.

Write $E$ for the residues lifted by $W$ and $Z$ for the independent sample coordinates used to form $U$. In particular $Z$ determines $V$ modulo $Q^r$. Write $D$ for the digit point map for the combined profile. Uniformity of the prescribed residues gives full norm for $D(W)$, and the entropy of $E$ equals the profile mass. Since $E$ determines $W$, the source's equality criterion gives $D(W)=\mathrm{info}(E)$. Its addition law for digit points now gives
\[
 D(V)\dotplus\mathrm{info}(Z)
 =D(W)\dotplus\mathrm{info}(Z)
 =\mathrm{info}(E,Z),
\]
where the last equality uses independence. Taking distances to $\mathrm{info}(Z)$ shows that $D(V)$ still has full norm. The source can therefore split it as the cone sum of the individual $u_i$, giving the identity in clause~(ii) with $o=\mathrm{info}(Z)$ and $v=\mathrm{info}(E,Z)$. The term $(M/d)\log q$ in $z$, coming from the size of the lift at $\mathfrak q$, is the term that survives the cancellation in the proof of Proposition~\ref{ch6:prop-ladder} and produces the degree term $\kappa_q(\sum t_ih_i)(\sum h_i)$. The $p$-adic point therefore plays the role of the degree of a correspondence.

\emph{Staircase tests at $p>Q$.} Let $\mathfrak p\mid p$ with $Q<p\le2^w$ and let $c$ be the arithmetic Frobenius at $\mathfrak p$. Because the local frame at $\mathfrak p$ is Frobenius, the residue maps of the conjugates of $V$ at $\mathfrak p$ satisfy $\mathrm{res}_{c s}(x)=\mathrm{res}_s(x)^p$. The test vector is the digit point of the \emph{staircase} profile, which weights the $j$-th digit of the count profile by $r-j$; its norm is at most $r2^w\sqrt{Sdr}$. The key local inequality of the source states that
\[
 S\sum_{j=1}^w A(c^j,p^j)+\mathrm{mass}\le\sum_i\beta_{\mathfrak p}(u_i,u),
\]
where $\mathrm{mass}$ is the mass of the staircase profile and
\[
 A(c,m)=\sum_{\tau\in G}\int_0^\infty F_\tau(m\mu)F_{c\tau}(\mu)\,d\mu,\qquad F_\tau=\sum_{\tau_i=\tau}f_i .
\]
It is proved by splitting the profiles according to their values at the dilated scales $p^j\mu$ and comparing profile inner products with pairings at a Frobenius place. On the other side $\beta_{\mathfrak p}(\mathrm{info}(E,Z),u)\le\mathrm{mass}$ and $\beta_{\mathfrak p}(o,u)\ge0$, so $g_{\mathfrak p}=S\sum_{j\le w}A(c^j,p^j)$ is a local gain. Substituting $f_i\ge(n_i-1)h_q(\cdot/t_i)$ and $\mu=t_j\xi$ bounds $A(c,m)$ below by $\sum_{\tau_j=c\tau_i}(n_i-1)(n_j-1)t_jK_q(mt_j/t_i)$. Since the unique element of $G$ stabilising $\mathfrak p$ and acting as the $p^j$-th power on residues is $c^j$, summing with the weights $l_{\mathfrak p}$ gives the condition $\sum l_{\mathfrak p}g_{\mathfrak p}\ge SP(n-1)/d$.

\emph{The information test at $Q$.} At $\mathfrak p\mid Q$ the test vector is $r2^w$ times the information point of $V$ modulo $Q^r$, which depends on $Z$ alone. Its pairing with $u_i$ is at least $(r-n_i)$ times the total weight of the profiles of $u_i$, that is $(r-n_i)SW_i$, and its pairings with $\mathrm{info}(E,Z)$ and $\mathrm{info}(Z)$ cancel by independence. This gives the gain $g_{\mathfrak p}=S\sum_i(r-n_i)W_i$.

\emph{Window heights.} Clause (i) is the Gaussian-model input. For large $y$ and $n\ge e^y$ the source chooses \emph{height-bound parameters}: an auxiliary prime size in $[y,y^4]$, a dimension $16n$, a weight scale, and an error size at most $1/(y^5e^{y/64})$. It proves a main-term bound for digit points of profiles on integral vectors of bounded house. A window stack of ratio $q$ is covered by $T+1$ stacks of ratio $32/27$ at the scales $\theta^ia$, where $\theta^T\cdot32/27=q$ and $1\le\theta\le21/20$. The cover is exact at each digit. For $0\le j<n$ put $s=j/(n-1)$ and
\[
 A=a(1+s/8),\qquad B=\frac{32}{27}a(9/8-s/8).
\]
The $j$-th digit is present when the count exceeds $j$. For the short stack at scale $\theta^ia$ this means $\theta^i A<\mu\le\theta^i B$. Since $\theta A\le(21/20)(9/8)a\le(32/27)a\le B$, the union is exactly $(A,\theta^T B]$, the interval for the long stack. The source applies its height estimate for covers to this union. Thus the main term uses the weight of the long stack once, even where several short stacks overlap. A short-stack loss constant $C_0$ becomes $3(T+1)C_0+1$.

\emph{Why replicate the stack?} At dimension $D=16n$ the short-stack construction uses the leaves of binary trees of depth $D$. A set of $2^D K$ copies can be labelled by the leaves of $K$ such trees. The source first treats the truncation to the first $k$ digits, uniformly in $k$. A test consists of $D$ probes of radii $r_s>0$. At scale $\mu>0$ its density is
\[
 \frac12\sum_{s=0}^{D-1}
 \frac{\max\{\mu-2|r_s-(2b_s+1)\mu|,0\}}{r_s},
 \qquad b_s=\left\lfloor\frac{r_s}{2\mu}\right\rfloor
\]. The source chooses a weighted family of tests of total weight one. Whenever digit $j$ is present in the truncation, every test has density at least $j$. At each scale above the lower endpoint of the full window, a subfamily of weight $1/51$ has test density at most the number of retained digits present there. The subfamily may depend on the scale. The estimate for pairings with random shifts isolates $1/51$ of the profile, and rescaling by $51$ gives the short-vector bound with loss constant $10^6$.

The passage from short vectors to integral vectors in a house ball requires a further factor $eD+1$ in the number of copies, where $e=6[L:\Q]$. To see the role of the extra copies, write $w(j,\mu)$ for the short-stack indicator at digit $j$. On the copies indexed by $0\le\ell\le eD$ the source uses the decreasing family
\[
 \sigma_\ell(j,\mu)=D^{-1}\max\{6D-\ell-3j,0\}\,w(j,\mu).
\]
\emph{Why the coefficient three?} Put $N=eD$ and $R=N+2D$. Take $c>0$ such that the short stack is supported in $c<\mu\le 2c$. The source uses three finite marked points with the same profile $a$ and a flag $u$ at infinity,
\[
 a_\ell=c(R-\ell-j)_+w(j,\mu),\qquad
 u_\ell=2c(N-\ell)w(j,\mu)
 \qquad(0\le\ell\le N),
\]
where $x_+=\max\{x,0\}$. Both bounds come from the estimates for truncations. For each $0\le i<R$ put the first $R-i$ digits on orders $\ell\le i$ and zero on the others. At a present digit $j$ the number of contributions is the number of integers $\ell\le i<R-j$. This gives $a$ after multiplication by $c$. Taking all digits for $0\le i<N$ gives $u$ after multiplication by $2c$. Successive orders of $a$ interlace since advancing the order by one has the same effect on the multiplier as advancing the digit by one, and $w$ decreases in the digit. On the support the drop in order is at most $c<\mu$, and the flag step $2c$ is at least $\mu$.

These conditions allow the source to identify the Harder--Narasimhan fibre at the interpolation point with the digit point of the Taylor coefficients there, with profile
\[
 p_\ell=u_{N-\ell}+3a_\ell.
\]
Here the reversal comes from infinity. For the random coefficient cube the source uses full norm to make this identification. Its fibre height inequality adds the four Lipschitz heights and a term at most $b_0\nu^2$, where $\nu$ bounds the four norms and $b_0$ depends on the marked points and the interpolation point. If the four loss constants are bounded by $C_1=cD A_1$ and the common height error term is $E_1$, the profile inner product estimate gives $\nu^2\le A_1 C_1 E_1$. The four main terms sum to the main term for $p$ since reversal permutes the orders. Thus the error is at most $C_1(4+b_0 A_1)E_1$, apart from the distance term whose coefficient is summed over the same four points.

Divide by $cD$ and retain the excess over $3e$. At a present digit $j<D$ one has $R-\ell-j>0$, so the resulting multiplier is
\[
 \left(\frac{2\ell+3(R-\ell-j)}{D}-3e\right)_+
 =\frac{(6D-\ell-3j)_+}{D}.
\]
This recovers $\sigma_\ell$. The cut requires room to add a cube of order two, leaving the difference of the cube sides of orders three and two for the input coefficients.

\emph{From jets to the house ball.} Put $M=6D$, so the number of orders available is $[L:\Q]M+1$. Choose an integral primitive element $\alpha$ outside the marked points of the interpolation construction. Write $P$ for its minimal polynomial and $g(X)=P(X)/(X-\alpha)$. For each block of values $v_0,\dots,v_{M-1}$ of house at most $3b$, with $b$ the cube side of order two, take the coefficientwise trace to $\Q$ of
\[
 g(X)^M\sum_{\ell<M}v_\ell(X-\alpha)^\ell .
\]
This gives an integer polynomial of degree less than $[L:\Q]M$. At the chosen embedding, every other conjugate in the trace contributes a multiple of $(X-\alpha)^M$, since the conjugates of $\alpha$ are distinct. Thus the first $M$ Taylor coefficients at $\alpha$ are obtained from the $v_\ell$ by a lower triangular matrix with diagonal $g(\alpha)^M\ne0$. The source bounds the integer coefficients by
\[
 3b\bigl(4\max\{1,\mathrm{house}(\alpha)\}\bigr)^{[L:\Q]M}
\]. For sufficiently large auxiliary prime this fits within the cube side of order three minus $b$.

Only these first $M$ Taylor coefficients matter, since $\sigma_\ell=0$ for $\ell\ge M$. An input of order $\ell$ can contribute to an output of order $k$ only for $k\ge\ell$, when $\sigma_k\le\sigma_\ell$. These are precisely the grading inequalities used by the source's invariance of the digit point under a linear map of nonzero determinant. Hence the jet estimate applies unchanged on the house ball of radius $3b$.

For $\ell<D$ the profile $\sigma_\ell$ dominates $w$, since $j<D$ on the support and $6D-\ell-3j\ge D$. Cyclically translate the order indices modulo $eD+1$ by $iD$ for $0\le i\le e$. Each order $\ell$ lies in the first $D$ positions of one translated family, by taking $i=\lfloor\ell/D\rfloor$. All profiles vanish wherever $w$ does. The estimate for covers therefore gives $w$ on every copy on the ball of radius $2b$, replacing the jet loss constant $C$ by $3(e+1)C+1$.

Thus the source can take $m=2^D(eD+1)$ in clause~(i), independently of $a$. This is why the common replication in Proposition~\ref{ch6:prop-joint-index} works even for stacks of different lengths.

 The main term is the height per unit weight, at most $yn$, times the weight $kan$; the error is $O(an^2\log y)$, and the distance term is $n^2\sqrt{Sz}/(e^{y/64}z^2)$ on vectors of house at most $e^{z}$.

The construction of the adelic model, the filtration cone and the Frobenius local frames remains in the source. In the source the window-height bound occupies about $5{,}000$ lines and the local tests about $2{,}600$. The inequality of clause (ii) is the analogue of the Castelnuovo--Severi inequality, and the positivity of the cone pairings is what plays the role of the Hodge index theorem on $C\times C$ in Weil's proof.
\end{sourcesketch}
%%%% ---- end ch6/B6.tex ----

%%%% ---- begin ch6/B7.tex ----
%% Chapter 6, part B7: geometry of the model and the compact trace model.
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\real}{\operatorname{real}}
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\params}{\operatorname{params}}

\section{Geometry of the model}\label{ch6:sec-geometry}

This section states the source's main analytic theorem about the Gaussian model. It says that a cusp form of rank $n\ge3$ over $\Q(i)$ cannot be ``invisible'' to the model. If the real and imaginary parts of its traces are uncorrelated with every Frobenius map of every model with the same group, then the mean square of the real part of its traces fails a persistence property that every unitary cuspidal representation has. In Chapter~\ref{ch:8} this is combined with the persistence theorem proved there to show that cusp forms are covers.

\subsection{Prime means along Frobenius maps}

Let $F$ be a number field and $Z$ a flow with its Haar measure. Let $P_1(F)$ be the set of degree-one places of $F$. For a map $\mathrm{Fr}:P_1(F)\to Z$, a function $b$ on the finite places of $F$ and a function $\psi$ on $Z$ put
\[
 \bar\psi(\theta)=\int_{\{g:\,0\le\pos g\le1\}}\psi(g\theta g^{-1})\,dg,
\]
\[
 \mathrm{mean}_{\mathrm{Fr}}(b,\psi)=\sum_{v\in P_1(F)}\frac{\log\Nv}{\Nv}\,b(v)\,\bar\psi(\mathrm{Fr}(v)).
\]
We say that $b$ \emph{spreads with mean $m$ along $\mathrm{Fr}$} if for every continuous compactly supported $\varphi:Z\to\R$, with $\varphi_x(\sigma)=\varphi(\sigma\,\real(x)^{-1})$,
\[
 \mathrm{mean}_{\mathrm{Fr}}(b,\varphi_x)\to m\int_Z\varphi\qquad(x\to+\infty).
\]
The map $\mathrm{Fr}$ is \emph{Chebotarev} if $\pos\mathrm{Fr}(v)=\log\Nv$ for all $v$ and the constant function $1$ spreads with mean~$1$.

\begin{definition}\label{ch6:def-belongs}
Let $\Theta$ be a theta line in a linear world. A map $\mathrm{Fr}:P_1(F)\to Z$ \emph{belongs} to $\Theta$ if $\pos\mathrm{Fr}(v)=\log\Nv$ for every $v$ and, for every $d$ and every function $\chi$ on $Z$ which is the trace of a continuous $d$-dimensional unitary representation of $Z$, there is a system $\alpha$ over $F$ represented by $\Theta$ (Definition~\ref{ch6:def-represents}) with $\chi(\mathrm{Fr}(v))=\sum\alpha(v)$ for all but finitely many $v\in P_1(F)$. A real function $b$ on the finite places of $F$ is \emph{uncorrelated} with $\Theta$ if $b$ spreads with mean $0$ along every map that belongs to~$\Theta$.
\end{definition}

For a function $b$ defined at all but finitely many degree-one places, a continuous compactly supported $u:\R\to\C$ and $x\in\R$, put
\[
W_b(u,x)=\sum_v(\log\Nv/\Nv)\,b(v)\,u(\log\Nv-x).
\]

\begin{definition}\label{ch6:def-persists}
A real function $b$ on the degree-one places \emph{persists} if there are real numbers $y$ and $m\ge1$ such that for every continuous compactly supported $u$, $W_b(u,x)+W_b(u,x+y)\to m\int_\R u(t)\,dt$ as $x\to+\infty$.
\end{definition}

\subsection{The geometry theorem}

An eigenform $f$ of rank $n$ over $k=\Q(i)$ (Definition~\ref{ch6:def-eigenform}) is \emph{allowed} if it has a nonzero smooth cusp-form realisation, of some level, whose archimedean type is one of those allowed by the source. This is the condition supplied by the hypothesis ``known at infinity'' of Chapter~\ref{ch:8}. Write $a_f(v)=\sum_i\alpha_{v,i}$ for its traces.

\begin{sourcethm}[Geometry of the Gaussian model]\novel{}\label{ch6:st-geometry}
Let $k$ be the fourth cyclotomic field ($k\cong\Q(i)$), and let $f$ be an allowed eigenform of rank $n\ge3$ over $k$. Let $L$ be a large, equipped linear world and $\Theta$ a theta line in $L$. Suppose that for every large linear world $L'$ and every theta line $\Theta'$ in $L'$ with the same group as $\Theta$ (Definition~\ref{ch6:def-samegroup}), both functions $v\mapsto\operatorname{Re}a_f(v)$ and $v\mapsto\operatorname{Im}a_f(v)$ are uncorrelated with $\Theta'$. Then $v\mapsto(\operatorname{Re}a_f(v))^2$ does not persist.
\end{sourcethm}
\leanref{FormsAsCovers.Summit.Main.geometry}

The theorem is stated over $\Q(i)$ only; it is not asserted over other fields containing~$\Q(i)$.

\begin{sourcesketch}
\emph{Step 0 (a universe).} The source reduces to auxiliary CM fields containing $i$ with class number one. From the allowed data and the equipped world it builds a \emph{universe}: a model whose Frobenius classes belong to $\Theta$. This construction uses the Ramanujan bound at every good place, which is Chapter~\ref{ch:7}'s theorem; this is the forward dependence noted at the beginning of the chapter. The hypothesis becomes the statement that the universe is uncorrelated.
\emph{Step 1 (filtered means).} For an uncorrelated universe and every $\delta>0$ the source chooses ``tied'' primes along filtered means with small error. A recurrence for the Frobenius traces then produces weights and a compactly supported test function that recover the squared trace from periodic samples. This step uses only that the Frobenius map of the universe is Chebotarev, in the qualitative sense defined above, which the source derives from the prime means of automorphic forms. No power saving is used, and Theorem~\ref{ch6:st-chebotarev} does not enter.
\emph{Step 2 (non-persistence).} If along frequently many scales the weighted window means of $(\operatorname{Re}a)^2$ fall below $\delta$ near every point avoiding the rational ones, then $(\operatorname{Re}a)^2$ does not persist. Uncorrelatedness supplies this smallness stage by stage, through bounds on cones.
The construction of the universe and the far-test estimates form the bulk of a subtree of about $506{,}000$ lines.
\end{sourcesketch}

\noindent\emph{Depends on:} the Ramanujan bound of Chapter~\ref{ch:7} (Source Theorems listed there); \novel.

\section{The compact trace model}\label{ch6:sec-trace}

The last of the source's theorems in this chapter is its irreducibility criterion. If a Galois trace is irreducible on $\Gal(\overline\Q/F)$ and matches a unitary system at all places, then the system is irreducible in the analytic sense of Dirichlet means. It enters the source's argument that rational Galois representations are cuspidal (Chapter~\ref{ch:8}).

Let $\ell$ be a prime, $\sigma:\Qlb\to\C$ a ring homomorphism, $w\ge0$ an integer and $\Omega$ an algebraic closure of~$\Q$.

\begin{definition}\label{ch6:def-arithmetic-trace}
A function $\tau:\Gal(\Omega/\Q)\to\Qlb$ is \emph{arithmetic of weight $w$ with bad set $B$}, a finite set of primes containing $\ell$, if: $\tau$ is continuous; $\tau$ is the trace of some finite-dimensional representation $\Gal(\Omega/\Q)\to\GL_m(\Qlb)$, no continuity of the representation being required; $\tau(gh)=\tau(g)$ for $h$ in the closed subgroup generated by the inertia groups at primes outside $B$; for every Frobenius element $\varphi$ at $p\notin B$ and every $i\ge0$, the eigenvalues of that representation at $\varphi^i$ are algebraic integers $\alpha$ with $|\iota(\alpha)|^2=p^{iw}$ for every embedding $\iota:\Qlb\to\C$; and one number field contains all the values $\tau(\varphi^i)$. A map $\alpha$ from primes to finite multisets of $\C$ is \emph{rationally matched} by $\tau$ if $\tau$ is arithmetic for some $B$ and, for all but finitely many $p$, every Frobenius element $\varphi$ at $p$ and every $i\ge0$, $\sigma(\tau(\varphi^i))/p^{iw/2}=\sum_{z\in\alpha(p)}z^i$.
\end{definition}

The definition asks for continuity of the trace, not of a representation. This is the source's convention, also used in Chapter~\ref{ch:4}. A function $g$ on the finite places of a number field $F$ has \emph{Dirichlet mean} $m$ if $\sum_vg(v)\,\Nv^{-s}/\log(1/(s-1))\to m$ as $s\to1^+$.

\begin{sourcethm}[Irreducibility in the compact trace model]\novel{}\label{ch6:st-trace}\label{ch6:st-compact-trace}
Let $\tau$ rationally match $\alpha$ with weight $w$. Let $F$ be a number field embedded in $\Omega$ such that the restriction of $\tau$ to $\Gal(\Omega/F)$ is an irreducible trace, that is, the trace of a representation of positive dimension whose image spans the full matrix algebra. Let $n>0$ and let $a$ assign to each finite place $v$ of $F$ a tuple $a_v\in\C^n$ with $|a_{v,i}|=1$. Suppose $a$ is the base change of $\alpha$ at every place: $\{a_{v,1},\dots,a_{v,n}\}=\{z^{f_v}:z\in\alpha(p_v)\}$ for every $v$, where $p_v$ is the prime below $v$ and $f_v$ its residue degree. Then:
\begin{enumerate}
\item $v\mapsto|\sum_ia_{v,i}|^2$ has Dirichlet mean $1$;
\item the indicator of $|\sum_ia_{v,i}|>n-\tfrac12$ does not have Dirichlet mean~$0$.
\end{enumerate}
\end{sourcethm}
\leanref{FontaineMazurTheory.Automorphy.Completion.IsRational.isIrreducible}

\begin{sourcesketch}
\emph{Step 0 (the model).} From the rational matching the source produces a compact group $K$ with a Haar probability measure and a Frobenius law, a \emph{model} of some rank $d\ge1$ over $F$, and functions $g_1,\dots,g_d:K\to\C$ realising the system $a$. The model comes with an explicit-formula dictionary which converts Haar integrals on $K$ into prime means. When $\tau|_{\Gal(\Omega/F)}$ is irreducible it is normalised by $\sum_r\int_K|g_r|^2=1$. All source-novel content lies in this step.
\emph{Step 1 (moments).} Models are closed under products and complex conjugation, so $(g\bar g)^{k+1}$ realises $v\mapsto|\sum_ia_{v,i}|^{2(k+1)}$. The dictionary then identifies the prime mean of this function over degree-one places with $\sum_r\int_K|g_r|^{2(k+1)}$. As the values are bounded by $n^{2(k+1)}$, this is also its Dirichlet mean over all places.
\emph{Step 2 (clause (i)).} The case $k=0$ and the normalisation give mean~$1$, which is Schur orthogonality realised on~$K$.
\emph{Step 3 (clause (ii)).} Suppose the indicator had Dirichlet mean $0$. Since $|\sum_ia_{v,i}|\le n$, $|\sum a|^{2(k+1)}\le(n-\frac12)^{2k}|\sum a|^2+n^{2(k+1)}\mathbf 1_{|\sum a|>n-1/2}$, so the $k$-th moment is at most $(n-\frac12)^{2k}$. On the other hand, the model value at the identity of $K$ has squared modulus $n^2$. For $(n-\frac12)^2<z<n^2$ the function $\max(|g_1|^2-z,0)$ is continuous, nonnegative and positive at $1$, so it has positive Haar integral $c$. Then $\int|g_1|^{2(k+1)}\ge z^kc$, which exceeds $(n-\frac12)^{2k}$ for large $k$, a contradiction.
\end{sourcesketch}

\noindent\emph{Depends on no other Source Theorem of the book}; \novel.
%%%% ---- end ch6/B7.tex ----

%%%% ---- begin ch6/B8.tex ----
%% Chapter 6, part B8: the sign theorem for lattice eigenforms (positivity behind the lattice law).
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\lev}{\operatorname{lev}}
\providecommand{\up}{\operatorname{up}}
\providecommand{\down}{\operatorname{down}}
\providecommand{\meet}{\operatorname{meet}}
\providecommand{\wt}{\operatorname{wt}}
\providecommand{\numb}{\operatorname{number}}
\providecommand{\qbinom}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}

\section{The sign theorem for lattice eigenforms}\label{ch6:sec-sign}

The lattice law of Chapter~\ref{ch:7} (Source Theorem~\ref{ch7:st-lattice}) is the source's local mechanism for the Ramanujan bound in rank $n\ge3$. It says that families of functions indexed by lattices which are Hecke eigenfamilies, and invariant under a suitable group $\Gamma$, have unitary Satake parameters. The source proves it by a positivity argument: a weighted two-step Hecke operator, the \emph{meet operator}, has nonnegative eigenvalues, and this forces the Satake parameters onto the unit circle. This section proves the second half in full: the sign condition on the meet operator implies temperedness. The first half, that the Gaussian model supplies the sign condition, is described at the end of the section.

Throughout, $\cO$ is a discrete valuation ring with fraction field $K$, uniformiser $\pi$ and finite residue field of $q$ elements, and $n\ge1$. For complex numbers $\alpha_1,\dots,\alpha_n$, $e_d$ and $e'_d$ denote the $d$-th elementary symmetric polynomials of $(\alpha_k)$ and of $(\alpha_k^{-1})$, with $e_d=e'_d=0$ for $d>n$. For integers $x,y\ge0$ put
\[
 B(y,x)=\sum_{l=0}^{\min(x,y)}(n-x-y+2l)\,e_{x-l}\,e'_{y-l}.
\]

\subsection{A Hermitian form criterion}

\begin{lemma}\label{ch6:lem-hermitian}
Let $\alpha_1,\dots,\alpha_n$ be nonzero complex numbers with $\overline{e_d}=e'_d$ for every $d\ge0$. Let $S$ be a nonempty set of nonnegative integers such that, whenever $e_d\ne0$, $x+d\in S$ if and only if $x\in S$. Let $T$ be a finite set of nonnegative integers containing every $x\in S$ with $x<n$. Suppose that $\sum_{y,x\in T}\overline{c_y}B(y,x)c_x\ge0$ for every vector $(c_x)_{x\in T}$ of complex numbers. Then $|\alpha_k|=1$ for every~$k$.
\end{lemma}

\begin{proof}
For $1\le k\le n$ and $x\ge0$ let $r_k(x)$ be the $x$-th elementary symmetric polynomial of the $n-1$ numbers $\alpha_i$, $i\ne k$, and $r'_k(x)$ the same for the $\alpha_i^{-1}$. Then $r_k(0)=1$, $r_k(x)=0$ for $x\ge n$, and $e_{x+1}=r_k(x+1)+\alpha_kr_k(x)$, and similarly for $r'_k$.

\emph{Step 1: $B(y,x)=\sum_kr_k(x)r'_k(y)$.} Since each $x$-subset of $\{1,\dots,n\}$ avoids exactly $n-x$ indices, $\sum_kr_k(x)=(n-x)e_x$, which settles the cases $x=0$ or $y=0$. Substituting the recursions,
\[
 r_k(x+1)r'_k(y+1)=r_k(x)r'_k(y)+e_{x+1}r'_k(y+1)+r_k(x+1)e'_{y+1}-e_{x+1}e'_{y+1}.
\]
Summing over $k$ and using induction gives $B(y,x)+(n-x-y-2)e_{x+1}e'_{y+1}$, which is $B(y+1,x+1)$.

\emph{Step 2: a vector model.} Put $z_k=(\alpha_k,\overline{\alpha_k}^{-1})\in\C^2$. For $x\ge0$ let $\rho(x)\in(\C^2)^n$ have $k$-th entry $(r_k(x),\overline{r'_k(x)})$; powers of $z$ act coordinatewise. Iterating the recursion, $r_k(x)=\sum_{a=0}^xe_{x-a}(-\alpha_k)^a$, and the same for $r'_k$ with $e'$ and $\alpha_k^{-1}$. Since $\overline{e'_d}=e_d$, this gives $\rho(x)=\sum_{a=0}^xe_{x-a}(-z)^a$. Let $V$ be the span of the $\rho(x)$ for $x\in T$. By strong induction, $(-z)^x\in V$ for every $x\in S$. Indeed, $\rho(x)\in V$ (if $x<n$ because $x\in T$, and if $x\ge n$ because $\rho(x)=0$), and $(-z)^x=\rho(x)-\sum_{a<x}e_{x-a}(-z)^a$. In this sum every term with $e_{x-a}\ne0$ has $a\in S$. Fix $x_0\in S$. Since $e_n\ne0$, $x_0+nm\in S$ for every $m\ge0$.

\emph{Step 3: contradiction.} Suppose $|\alpha_{k_0}|\ne1$. Then $u=\alpha_{k_0}^n$ and $u'=\overline{\alpha_{k_0}}^{-n}$ have different moduli. Let $g:\C\to\R$ be $1$ at $u$, $-1$ at $u'$ and $0$ elsewhere. Let $P=\sum_mP_mt^m$ be a polynomial agreeing with $g$ at the finitely many points $\alpha_k^n$ and $\overline{\alpha_k}^{-n}$. Then $(-z)^{x_0}P(z^n)=\sum_mP_m(-1)^{nm}(-z)^{x_0+nm}\in V$, so $\sum_xc_x\rho(x)=(-z)^{x_0}P(z^n)$ for some $c_x$. Comparing coordinates, and conjugating the second since $g$ is real,
\[
 \sum_xc_xr_k(x)=(-\alpha_k)^{x_0}g(\alpha_k^n),\qquad\sum_x\overline{c_x}r'_k(x)=(-\alpha_k^{-1})^{x_0}g(\overline{\alpha_k}^{-n}).
\]
By Step 1, $\sum_{y,x}\overline{c_y}B(y,x)c_x=\sum_kg(\overline{\alpha_k}^{-n})g(\alpha_k^n)$. Each term equals $-g(\alpha_k^n)^2$. If $\alpha_k^n$ is $u$ or $u'$, then $\overline{\alpha_k}^{-n}$ is $u'$ or $u$ respectively. Otherwise $\overline{\alpha_k}^{-n}$ is neither, and both values vanish. So the form is at most $-g(u)^2=-1<0$, a contradiction.
\end{proof}

The form $B$ is thus a sum of $n$ rank-one Hermitian pieces, one for each Satake parameter. A parameter off the unit circle would be separated from its reflection $\overline{\alpha}^{-1}$ by an interpolating test vector on which the form is negative.

\begin{proposition}\label{ch6:prop-periodic-norms}
Let $\alpha_1,\dots,\alpha_n$ be nonzero complex numbers with $|\alpha_1\cdots\alpha_n|=1$. Let $N:\Z\to[0,\infty)$ be a function, not identically zero, such that
\begin{equation}\label{ch6:eq-hecke-norms}
 e_d\,N(i)=\overline{e'_d}\,N(i+d)\qquad\text{for all }i\in\Z\text{ and }d\ge0.
\end{equation}
Let $w_0,\dots,w_{n-1}$ be nonzero real numbers and $T=\{x\in\{0,\dots,n-1\}:N(x+1)\ne0\}$. Suppose that every real $\nu$ admitting a nonzero vector $(c_x)_{x\in T}$ with $\sum_{x\in T}w_yw_xB(y,x)c_x=\nu c_y$ for all $y\in T$ is nonnegative. Then $|\alpha_k|=1$ for every~$k$.
\end{proposition}

\begin{proof}
Since $|e_n|=1$ and $e'_n=1/e_n$, we have $\overline{e'_n}=e_n$. Then \eqref{ch6:eq-hecke-norms} with $d=n$ gives $N(i+n)=N(i)$. If $N(i)\ne0$, reducing $i-1$ modulo $n$ gives an $x_0\in T$, so $\Sigma=\sum_{x=0}^{n-1}N(x+1)>0$. Summing \eqref{ch6:eq-hecke-norms} over $i=1,\dots,n$ and using periodicity gives $e_d\Sigma=\overline{e'_d}\Sigma$, hence $\overline{e_d}=e'_d$ for all $d$. Let $S=\{x\ge0:N(x+1)\ne0\}$. If $e_d\ne0$, then \eqref{ch6:eq-hecke-norms} gives $N(x+1)=N(x+d+1)$, so $x\in S$ if and only if $x+d\in S$; and $T$ contains every $x\in S$ with $x<n$. The matrix $M(y,x)=w_yw_xB(y,x)$ on $T$ is Hermitian, because $\overline{B(y,x)}=B(x,y)$ by $\overline{e'_d}=e_d$. Its eigenvalues are nonnegative by hypothesis, so $\sum\overline{u_y}M(y,x)u_x\ge0$ for all $u$. Taking $u_x=c_x/w_x$ shows that $B$ is positive semidefinite on $\C^T$. Lemma~\ref{ch6:lem-hermitian} applies.
\end{proof}

\subsection{Lattices, eigenfamilies and the meet operator}

A \emph{lattice} is a finitely generated $\cO$-submodule of $K^n$ spanning $K^n$. Lattices are ordered by inclusion, $A+B$ and $A\cap B$ are lattices, and $\GL_n(K)$ acts on them. Let $L_0=\cO^n$ and let $\ell$ denote $\cO$-length. The \emph{level} of a lattice is $\lev(A)=\ell(A/(A\cap L_0))-\ell(L_0/(A\cap L_0))$. For lattices $C,D$ and an integer $l$ let $[C,D]_l$ be the set of lattices $E$ with $C\subseteq E\subseteq D$ and $\lev E=l$. Put $\up_j(A)=[A,\pi^{-1}A]_{\lev A+j}$ and $\down_j(A)=[\pi A,A]_{\lev A-j}$. We use three standard facts.
\begin{enumerate}[label=(L\arabic*)]
\item For $C\subseteq D$, $\lev D-\lev C=\ell(D/C)$. Hence $\lev(\pi A)=\lev A-n$, $\lev(A+B)+\lev(A\cap B)=\lev A+\lev B$, and $\SL_n(K)$ preserves levels.
\item If $C\subseteq D$ and $\pi D\subseteq C$, then $D/C$ is an $\mathbb{F}_q$-vector space of dimension $d=\lev D-\lev C$. Its subspaces correspond to the lattices between $C$ and $D$, and $\#[C,D]_{\lev C+j}=\qbinom dj q$ (Gaussian binomial coefficient).
\item In particular $\up_n(A)=\{\pi^{-1}A\}$, and $\up_j(A)=\down_j(A)=\emptyset$ for $j>n$.
\end{enumerate}

Let $H_j=q^{j(n-j)/2}e_j$ and $H'_j=q^{j(n-j)/2}e'_j$. Let $\Gamma$ be a subgroup of $\SL_n(K)$ acting on a measurable space $\Omega$ with finite measure $\mu$ by measure-preserving measurable maps. A \emph{$\Gamma$-eigenfamily with parameters $\alpha$} is a family assigning to each lattice $A$ a bounded measurable $f(A):\Omega\to\C$ with
\[
 f(\gamma A)(\gamma\omega)=f(A)(\omega)\quad(\gamma\in\Gamma),\qquad \sum_{B\in\up_j(A)}f(B)=H_jf(A)\quad(j\ge0).
\]
The group $\Gamma$ has \emph{orbit representatives} if for each integer $i$ there is a finite set $R_i$ of lattices of level $i$ such that every lattice of level $i$ is $\gamma A$ for some $\gamma\in\Gamma$ and $A\in R_i$, and such that $\gamma A\in R_i$ with $A\in R_i$ and $\gamma\in\Gamma$ forces $\gamma=1$.

\begin{definition}[Meet operator and sign condition]\label{ch6:def-meet}
For rational $t,l$ put $\wt(t,l)=(t-2l)q^{l(l-t)}$. For integers $a,b\ge0$ put $\numb(a,b)=\sum_{d=0}^a\wt(b+1-a,d-a)\qbinom{a+b+1}dq$. For a rational $r>0$ and lattices $A,B$, put
\[
 \meet_r(A,B)=(-r)^{\lev A+\lev B-n-1}\,\numb\bigl(-\lev(\pi(A+B)),\ \lev(A\cap B)-1\bigr)
\]
if $\pi(A+B)\subseteq A\cap B$, $\lev(\pi(A+B))\le0$ and $\lev(A\cap B)>0$, and $\meet_r(A,B)=0$ otherwise. The eigenfamily $f$ satisfies the \emph{sign condition} for $r$ if the following holds. Let $T\subseteq\{0,\dots,n-1\}$, $c:T\to\C$ and $\nu\in\R$ be such that some $x\in T$ has $c_x\ne0$ and $f(A)$ not $\mu$-almost everywhere zero for some $A$ of level $x+1$. If
\[
 \sum_{x\in T}c_x\sum_{B\in[\pi A,\pi^{-1}A]_{x+1}}\meet_r(A,B)f(B)=\nu\,c_yf(A)
\]
for every $y\in T$ and every lattice $A$ of level $y+1$, then $(-1)^{n-1}\nu\ge0$.
\end{definition}

\begin{theorem}[The sign theorem]\label{ch6:thm-sign}
Let $\alpha_1,\dots,\alpha_n$ be complex numbers with $|\alpha_1\cdots\alpha_n|=1$. Let $\Gamma\subseteq\SL_n(K)$ act on a finite measure space $(\Omega,\mu)$ as above, with orbit representatives. Let $f$ be a $\Gamma$-eigenfamily with parameters $\alpha$ such that $f(A)$ is not $\mu$-almost everywhere zero for some lattice $A$. If $f$ satisfies the sign condition for some rational $r>0$, then $|\alpha_k|=1$ for every~$k$.
\end{theorem}

\noindent\emph{Depends on no Source Theorem.}

\begin{proof}
\emph{Step 0: the down relation.} Since $|e_n|=1$, every $\alpha_k$ is nonzero, and $e_{n-j}=e_ne'_j$. By (L1), $\down_j(A)=\up_{n-j}(\pi A)$, and $f(A)=e_nf(\pi A)$ by (L3). Hence $\sum_{B\in\down_j(A)}f(B)=H'_jf(A)$ for all $j\ge0$.

\emph{Step 1: norms.} Put $I(A,B)=\int\overline{f(A)}f(B)\,d\mu$ and $N(i)=\sum_{A\in R_i}I(A,A)\ge0$. By invariance, $I(\gamma A,\gamma B)=I(A,B)$. Moreover $N(i)=0$ exactly when $f(A)=0$ almost everywhere for every $A$ of level $i$; so $N$ is not identically zero. Fix $i$ and $d\ge0$. The pairs with $\lev A=i$ and $B\in\up_d(A)$ are exactly the pairs with $\lev B=i+d$ and $A\in\down_d(B)$. Each $\Gamma$-orbit of such pairs contains exactly one pair with $A\in R_i$ and exactly one with $B\in R_{i+d}$. So the two sums of $I$ over these representatives agree. By the eigen relation and Step~0 they equal $H_dN(i)$ and $\overline{H'_d}N(i+d)$. Dividing by $q^{d(n-d)/2}$ gives \eqref{ch6:eq-hecke-norms}.

\emph{Step 2: two-step Hecke sums.} For $a,b\ge0$ and every lattice $A$,
\begin{align*}
 H_aH'_bf(A)&=\sum_{C\in\down_b(A)}\sum_{B\in\up_a(C)}f(B)\\
 &=\sum_{B\in[\pi A,\pi^{-1}A]_{\lev A-b+a}}\#[\pi(A+B),A\cap B]_{\lev A-b}\,f(B).
\end{align*}
The first equality is the eigen relation together with Step~0. For the second, the pairs $(C,B)$ on the left are exactly those with $\pi A\subseteq B\subseteq\pi^{-1}A$, $\lev B=\lev A-b+a$, and $\pi(A+B)\subseteq C\subseteq A\cap B$, $\lev C=\lev A-b$.

\emph{Step 3: a weighted count.} Let $C\subseteq D$ with $\pi D\subseteq C$, let $M\ge\lev D$ be an integer, and put $t=\lev C+\lev D$. Then
\[
 \sum_{l=0}^{M-1}\wt(t,l+1)\,\#[C,D]_{l+1}=\begin{cases}-\numb(-\lev C,\lev D-1)&\text{if }\lev C\le0<\lev D,\\ 0&\text{otherwise.}\end{cases}
\]
Indeed, with $d=\lev D-\lev C$ and $F(j)=\wt(t,\lev C+j)\qbinom djq$, the identity $\wt(t,t-l)=-\wt(t,l)$ gives $F(d-j)=-F(j)$, so $\sum_{j=0}^dF(j)=0$. The left side is the sum of $F(j)$ over $j$ with $\lev C+j\ge1$, hence equals minus the sum over $\lev C+j\le0$. This vanishes if $\lev C>0$ or $\lev D\le0$. Otherwise it equals $-\numb(a,b)$ with $a=-\lev C$, $b=\lev D-1$.

\emph{Step 4: the meet identity.} Put $w_x=(-r)^xq^{(x+1)(n-x-1)/2}$ for $0\le x\le n-1$. For $0\le x,y\le n-1$ and $\lev A=y+1$ we claim
\[
 \sum_{B\in[\pi A,\pi^{-1}A]_{x+1}}\meet_r(A,B)f(B)=w_yw_xB(y,x)(-r)^{-(n-1)}f(A).
\]
For $B$ in the sum let $C=\pi(A+B)$, $D=A\cap B$ and $t=x+y+2-n$. By (L1), $\lev C+\lev D=t$, $\lev D\le\min(x,y)+1$ and $\pi D\subseteq C$. Step~3 with $M=\min(x,y)+1$ gives
\[
 \meet_r(A,B)=-(-r)^{t-1}\sum_{l=0}^{\min(x,y)}\wt(t,l+1)\#[C,D]_{l+1}.
\]
Both sides vanish unless $C\subseteq D$ and $\lev C\le0<\lev D$. Exchange the finite sums and apply Step~2 with $b=y-l$, $a=x-l$. The left side becomes $\sum_l-(-r)^{t-1}\wt(t,l+1)H_{x-l}H'_{y-l}f(A)$. Now $-\wt(t,l+1)=(n-x-y+2l)q^{(l+1)(l+1-t)}$ and $(-r)^{t-1}=(-r)^{x}(-r)^{y}(-r)^{-(n-1)}$. With $u=l+1$, the exponents of $q$ add up: $2u(u-t)+(x-l)(n-x+l)+(y-l)(n-y+l)=(x+1)(n-x-1)+(y+1)(n-y-1)$. So each term is $w_yw_x(-r)^{-(n-1)}(n-x-y+2l)e_{x-l}e'_{y-l}f(A)$, and summing over $l$ proves the claim.

\emph{Step 5: the eigenvalue sign.} Let $T=\{x\le n-1:N(x+1)\ne0\}$, and let $\nu\in\R$ and $c\ne0$ on $T$ satisfy $\sum_{x\in T}w_yw_xB(y,x)c_x=\nu c_y$ for $y\in T$. For $x$ with $c_x\ne0$, Step~1 gives a lattice $A$ of level $x+1$ with $f(A)$ not almost everywhere zero. By Step~4, the hypothesis of the sign condition holds with the eigenvalue $\nu(-r)^{-(n-1)}$, so $(-1)^{n-1}\nu(-r)^{-(n-1)}=\nu r^{-(n-1)}\ge0$, that is, $\nu\ge0$.

\emph{Step 6.} By Steps 1 and 5, Proposition~\ref{ch6:prop-periodic-norms} applies with the weights $w_x$, and $|\alpha_k|=1$ for every~$k$.
\end{proof}

\begin{remark}[How the source supplies the sign condition]\label{ch6:rem-sign-source}
On the source's route to Source Theorem~\ref{ch7:st-lattice}, the measure space is the adelic quotient $\SL_n(F)\backslash\SL_n(\A_F)$ with its invariant probability measure, for a number field $F$ and a place $v$ with $F_v=K$. The group $\Gamma$ acts at $v$ by right translation, and the functions $f(A)$ come from a cusp form as in Source Theorem~\ref{ch7:st-transfer}. The group $\Gamma$ is a \emph{lattice group} attached to the Gaussian model: it acts freely, with finitely many orbits of lattices of each level, so orbit representatives exist. The sign condition is obtained geometrically. Each lattice of level between $1$ and $n$ gives a middle-dimensional cycle on a projective variety uniformised by $\Gamma$ (a \emph{tube} in the source's terminology), and the intersection number of two such cycles is the meet coefficient. Summing the cycles of an eigenfamily over orbit representatives unfolds these intersection numbers into the meet operator. The resulting class is primitive, and the Hodge sign on primitive middle-dimensional classes gives $(-1)^{n-1}\nu\ge0$. The hypothesis $q\ne p$ of the lattice law, and the genericity condition $\alpha_i\ne q\alpha_k$, are needed in this geometric half; Theorem~\ref{ch6:thm-sign} itself needs neither. These geometric steps are not proved in this book.
\end{remark}
%%%% ---- end ch6/B8.tex ----

\setcounter{chapter}{6}

%%%% ---- begin ch7/B1.tex ----
%% Chapter 7, part B1: introduction, status, conventions, the main route to Ramanujan.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\diag}{\operatorname{diag}}

\chapter{The Ramanujan bound, the Riemann hypothesis for \texorpdfstring{$\GL_2$}{GL(2)}, and Selberg's bound}\label{ch:7}

\begin{statusbox}
\emph{Proved here:} finite-place Ramanujan for bounded cusp forms in all ranks over number fields (Theorem~\ref{ch7:thm-main}), given the Source Theorems below; the analytic argument of Section~\ref{ch7:sec-analytic}, including the tempered family of Proposition~\ref{ch7:prop-weil-tempered}; Ramanujan at every place, archimedean and ramified places included, for unitary cuspidal representations (Theorems~\ref{ch7:thm-spherical-arch} and~\ref{ch7:thm-every-place}), under Inputs A--C and A--E, respectively, of Section~\ref{ch7:sec-every-place}; the second route (Theorem~\ref{ch7:thm-second-route}), conditionally on the conclusion of Proposition~\ref{ch7:prop-comparison} for all forms; tightness and the Bessel inequality for residues (Lemmas~\ref{ch7:lem-tight} and~\ref{ch7:lem-bessel}); degree two for a correlated cover trace under the Rankin--Selberg dichotomy (Proposition~\ref{ch7:prop-corr-rep}).
\emph{Taken from the source:} the Riemann hypothesis and Ramanujan bound for $\GL_2$ eigenforms (Source Theorem~\ref{ch7:st-gl2})\novel{}, with its proof described step by step in Section~\ref{ch7:sec-gl2}; the Weil structure on open subgroups of a flow (Source Theorem~\ref{ch7:st-lgroup})\novel{}; the shifted functional equation of deep twists (Source Theorem~\ref{ch7:st-shifts}); the lattice law (Source Theorem~\ref{ch7:st-lattice})\novel{} and its transfer to cusp forms (Source Theorem~\ref{ch7:st-transfer}); the degree-one upgrade (Source Theorem~\ref{ch7:st-degree-one})\novel{}; the passage from cusp forms to eigenforms in rank two (Source Theorem~\ref{ch7:st-eigenform}); the Riemann hypothesis in every rank, in zero-free and critical-line form (Source Theorems~\ref{ch7:st-rh} and~\ref{ch7:st-critical})\novel{}; Selberg's eigenvalue bound (Source Theorem~\ref{ch7:st-selberg})\novel{}.
\emph{Cited:} the exponent bounds of Proposition~\ref{ch4:prop-small}; the bound of Blomer and Brumley for $\GL_2$; the Gelbart--Jacquet lift; Landau's prime ideal theorem; reduction theory and rapid decay of cusp forms; Hecke's equidistribution of prime ideals in sectors; the theories of Godement--Jacquet and of Rankin--Selberg $L$-functions; Tadi\'c's classification of the unitary dual, Zelevinsky's classification of generic representations, Shalika's genericity theorem, Deligne's classification of Weil--Deligne representations; Flath's tensor product theorem and Arthur--Clozel cyclic base change (second route only).
\end{statusbox}
The Ramanujan conjecture for $\GL_n$ asserts that the local components of a unitary cuspidal automorphic representation are tempered. At a place where the representation is spherical this is the statement that its Satake parameters lie on the unit circle in the unitary normalisation. For $n=2$ over $\Q$ and holomorphic forms it is Deligne's theorem, deduced from the Weil conjectures \cite[Th\'eor\`eme~8.2]{Del74}. For Maass forms, and for every $n\ge3$, the best published bounds fall short of the conjecture (Luo--Rudnick--Sarnak \cite{LRS99}, Kim--Sarnak \cite[Appendix~2]{Kim03}, Blomer--Brumley \cite{BB11}).

This chapter presents the source's proof of the full conjecture. Its architecture is unusual. No functoriality is used on the main line: the source does not pass through symmetric powers, base change or Rankin--Selberg products of rank larger than two. Instead the proof splits according to the rank $n$ and to the place~$v$.
\begin{itemize}
\item In rank one the bound is a boundedness argument of three lines.
\item In rank two it is a consequence of a \emph{Riemann hypothesis for $\GL_2$}: the partial standard $L$-function of a rank-two Hecke eigenform has all its zeros in $\operatorname{Re}s>0$ on the line $\operatorname{Re}s=\tfrac12$, and its Hecke traces are traces of Frobenius in a unitary two-dimensional representation of a Weil-type group. This is the first of the source's four pillars. Its proof runs through the Gaussian model of Chapter~\ref{ch:6}.
\item In rank $n\ge3$, at places whose residue field is not of prime order, it is a purely local mechanism, the \emph{lattice law}: a bounded generic Hecke eigenfamily on the lattices of $K^n$, equivariant for a suitable arithmetic group, has tempered parameters.
\item At the remaining places, of residue degree one over~$\Q$, a comparison of constant terms with the Kuznetsov formula upgrades Ramanujan elsewhere to Ramanujan there.
\end{itemize}
The assembly of these four pieces is the chapter theorem, Theorem~\ref{ch7:thm-main}, proved completely in Section~\ref{ch7:sec-main}. The pieces themselves are Source Theorems.

Sections~\ref{ch7:sec-gl2} and~\ref{ch7:sec-analytic} concern the rank-two pillar. We state it, describe the architecture of its proof, and then present a chain of analytic propositions that the source uses to control rank-two coefficients: the divergence of the prime square sum, reflection estimates for twisted short sums, kernel families of Hecke characters and a bilinear large sieve. Every link of the chain is proved in full. The chain shows that the partial standard product of a rank-two cusp form has no zeros in $0<\operatorname{Re}s<\tfrac12$ off a finite set of Euler factors, \emph{provided} the form can be compared with suitable pairs of unit-modulus numbers. The existence of such pairs is the novel part of the pillar and is not proved in this book.

Section~\ref{ch7:sec-every-place} extends the bound from spherical places to all places. At the archimedean places this uses the realisation of cusp forms by unitary representations of a cover (Chapter~\ref{ch:8}); at the ramified places it uses a tensor-square argument that doubles the central exponents of the local parameter. Section~\ref{ch7:sec-second-route} records a second route to spherical Ramanujan which appears in the source but is not consumed there. Section~\ref{ch7:sec-heads} states the source's Riemann hypothesis in every rank and Selberg's eigenvalue bound. Their derivations from the results of this chapter are given in Chapter~\ref{ch:11}.

The reader should keep one normalisation in mind throughout. Hecke eigenvalues are written in the \emph{unitary} normalisation: the operator of the double coset of $\diag(\varpi,\dots,\varpi,1,\dots,1)$, with $j$ entries $\varpi$, acts by $\Nv^{j(n-j)/2}e_j(\alpha)$. The Ramanujan bound is then $|\alpha_i|=1$. Where Satake parameters meet Galois representations (Chapters~\ref{ch:9} and~\ref{ch:10}) they are matched with eigenvalues of \emph{geometric} Frobenius; no Galois representation occurs in this chapter.

\section{Cusp forms, Satake parameters and eigenforms}\label{ch7:sec-conventions}

Throughout the chapter $E$ and $F$ denote number fields, $\A_E$ the adele ring of~$E$, and $n\ge0$ an integer. For a finite place $v$ of $E$ we write $E_v$ for the completion, $\cO_v$ for its valuation ring, $\varpi$ for a uniformiser of $E_v$ and $\Nv$ for the cardinality of the residue field. We put $K_v=\GL_n(\cO_v)$, embedded in $\GL_n(\A_E)$ at the place~$v$. For a tuple $\alpha=(\alpha_1,\dots,\alpha_n)\in\C^n$ we write $e_j(\alpha)$ for its $j$-th elementary symmetric polynomial.

\begin{definition}\label{ch7:def-cusp}
A \emph{cusp form of rank $n$ over $E$} is a function $\varphi:\GL_n(\A_E)\to\C$ which is nonzero, continuous, bounded and left $\GL_n(E)$-invariant, and which is \emph{cuspidal}: for every $0<k<n$ and every $g\in\GL_n(\A_E)$,
\[
 \int_{N_k(E)\backslash N_k(\A_E)}\varphi(ug)\,du=0,
\]
where $N_k$ is the unipotent radical of the standard parabolic subgroup of block type $(k,n-k)$ and $du$ is a Haar measure.
\end{definition}

\begin{remark}\label{ch7:rem-cusp-flag}
This is the source's notion, and it is wider than the usual one. No central character is prescribed, no smoothness or $K_\infty$-finiteness at the archimedean places is required, and no eigen-condition at other places. A bounded vector in a unitary cuspidal automorphic representation is a cusp form in this sense. The results of this chapter stated for cusp forms are therefore at least as strong as the corresponding statements for cuspidal automorphic representations. (In the source the cuspidality integral is taken over all of $M_n(\A_E/E)$, of which only the block entries of the unipotent element enter; this is equivalent to the displayed condition.)
\end{remark}

\begin{definition}\label{ch7:def-satake}
Let $\varphi$ be a cusp form of rank $n$ over $E$, $v$ a finite place and $\alpha\in\C^n$. We say that $\varphi$ \emph{has Satake parameter $\alpha$ at $v$} if $\varphi(gk)=\varphi(g)$ for all $k\in K_v$ and, for every uniformiser $\varpi$ of $E_v$, every $1\le j\le n$ and every $g$,
\[
 \sum_{xK_v\subset K_v\,\diag(\varpi,\dots,\varpi,1,\dots,1)\,K_v}\varphi(gx)=\Nv^{j(n-j)/2}\,e_j(\alpha)\,\varphi(g),
\]
where the diagonal matrix has $j$ entries $\varpi$ and is placed at~$v$.
\end{definition}

The factor $\Nv^{j(n-j)/2}$ is the unitary normalisation. For a spherical vector of a unitary cuspidal representation, $\alpha$ is the unitary Satake parameter of the local component; the \emph{Ramanujan bound at $v$} is the statement $|\alpha_i|=1$ for all~$i$.

For $n=2$ the source works with a more rigid class of functions, which we call eigenforms. Write $n(b)$ for the upper unipotent matrix with entry~$b$, and for $x\in E_v^\times$ write $x_v$ for the idele equal to $x$ at $v$ and to $1$ elsewhere.

\begin{definition}\label{ch7:def-eigenform}
A \emph{rank-two eigenform over $E$} consists of
\begin{enumerate}[label=(\alph*)]
\item a nonzero bounded continuous left $\GL_2(E)$-invariant function $\varphi$ on $\GL_2(\A_E)$ with $\int_{\A_E/E}\varphi(n(x)g)\,dx=0$ for all~$g$;
\item a continuous homomorphism $\omega:\A_E^\times\to\{|z|=1\}$, trivial on $E^\times$, with $\varphi(zg)=\omega(z)\varphi(g)$ for scalar ideles~$z$;
\item a nonzero ideal $\mathfrak N$ of $\cO_E$, the \emph{level}, such that $\varphi(gk)=\varphi(g)$ for every $k\in\GL_2(\A_E)$ whose archimedean component is $1$ and such that, at every finite place~$v$, the entries of $k_v-1$ and of $k_v^{-1}-1$ lie in $\mathfrak N\cO_v$;
\item complex numbers $\alpha_v,\beta_v$ for the finite places $v\nmid\mathfrak N$ such that, for every uniformiser $\varpi$ of $E_v$ and every~$g$,
\[
 \sum_{b\in\cO_v/\varpi}\varphi\bigl(g\,n(b)_v\diag(\varpi,1)_v\bigr)+\varphi\bigl(g\,\diag(1,\varpi)_v\bigr)=\sqrt{\Nv}\,(\alpha_v+\beta_v)\,\varphi(g),
\]
and $\alpha_v\beta_v=\omega(\varpi_v)$.
\end{enumerate}
\end{definition}

Again there is no archimedean condition at all. The level is a principal congruence subgroup at the finite places. The partial $L$-function of an eigenform is $\prod_{v\nmid\mathfrak N}(1-\alpha_v\Nv^{-s})^{-1}(1-\beta_v\Nv^{-s})^{-1}$; it has no gamma factors and omits the places dividing the level.

\section{The four inputs of the main route}\label{ch7:sec-inputs}

The chapter theorem rests on four results of the source, one for each regime. We state them in the order in which they are used.

\subsection{From cusp forms to eigenforms in rank two}

The first is a formalisation of a classical fact: the cuspidal spectrum is discrete, so a rank-two cusp form with a Satake parameter at $v$ can be replaced by a Hecke eigenform of level prime to $v$ with the same parameter.

\begin{sourcethm}[cusp forms to eigenforms, rank two]\label{ch7:st-eigenform}
Let $E$ be a number field, $v$ a finite place of $E$ and $\varphi$ a cusp form of rank $2$ over $E$. Suppose that $\varphi$ has Satake parameter $(\alpha_1,\alpha_2)$ at~$v$. Then there is a rank-two eigenform over $E$ whose level is not divisible by $v$ and whose numbers at $v$ are $\alpha_v=\alpha_1$ and $\beta_v=\alpha_2$.
\end{sourcethm}
\leanref{RamanujanBound.Cusp.exists\_eigenform}

The source smears $\varphi$ by a small principal congruence subgroup to obtain a cusp form of some level $\mathfrak N$ with the same parameter at~$v$; the level-$\mathfrak N$ cusp forms on which a fixed central idele of positive degree acts by a fixed scalar form a finite-dimensional space, by equicontinuity; in it the commuting Hecke operators at the places prime to $\mathfrak N$ have a common eigenvector with a central character; finally $v$ is removed from the level. Compare the discrete decomposition of the cuspidal spectrum for a fixed unitary central character \cite[Theorem~3.7]{Cog04}. The classical statement concerns square-integrable cusp forms, and the continuity and boundedness of the eigenvector is what the source adds.

\subsection{The lattice law}

The second input is the source's local mechanism in rank at least three. It concerns families of functions indexed by lattices.

Let $K$ be a finite extension of $\Q_p$ with valuation ring $\cO$, uniformiser $t$ and residue cardinality~$q$. A \emph{full lattice} is a finitely generated $\cO$-submodule $A\subset K^n$ spanning $K^n$. For full lattices $A\subseteq B$ we write $\operatorname{length}(B/A)$ for the length of $B/A$ as an $\cO$-module. A \emph{standard Borel $\Gamma$-space with adelic coordinates}, for a group $\Gamma$, is a standard Borel space $\Omega$ with a measurable $\Gamma$-action together with: a countable group $G$; a measurable cocycle $\Gamma\times\Omega\to G$; a real coordinate map and, for each prime $\ell$, an $\ell$-adic coordinate map, each measurable into $\mathbf{F}^{I}$ ($\mathbf F=\R$ or $\Q_\ell$, $I$ a finite set) and equivariant through a rational representation of~$G$. It is required that for each $g\in G$ there is $n_g$ such that the $\ell$-adic representation of $g$ is $\ell$-integral for every prime $\ell\ge n_g$, and that the coordinates jointly separate the points of~$\Omega$.

\begin{sourcethm}[the lattice law]\novel{}\label{ch7:st-lattice}
Let $p$ be a prime, $K$ a finite extension of $\Q_p$ with valuation ring $\cO$, uniformiser $t$ and residue cardinality $q$, and let $n\ge3$. Suppose $q\ne p$. Then there is a finitely generated subgroup $\Gamma$ of $\SL_n(K)$, all of whose matrix entries are algebraic over $\Q$, with the following property. Let $\Omega$ be a standard Borel $\Gamma$-space with adelic coordinates, $\mu$ a $\Gamma$-invariant probability measure on $\Omega$, $\alpha\in\C^n$, and $(f_A)$ a family, indexed by the full $\cO$-lattices $A\subset K^n$, of bounded measurable functions $f_A:\Omega\to\C$. Assume
\begin{enumerate}[label=(\roman*)]
\item $f_{\gamma A}(\gamma\omega)=f_A(\omega)$ for all $\gamma\in\Gamma$;
\item $\sum_{B}f_B=q^{j(n-j)/2}e_j(\alpha)f_A$ for every $A$ and every $j\ge0$, the sum over the lattices $A\subseteq B\subseteq t^{-1}A$ with $\operatorname{length}(B/A)=j$;
\item some $f_A$ is not $\mu$-almost everywhere zero;
\item $\alpha_i\ne q\,\alpha_k$ for all $i,k$;
\item $|\prod_i\alpha_i|=1$.
\end{enumerate}
Then $|\alpha_i|=1$ for every~$i$.
\end{sourcethm}
\leanref{RamanujanBound.localLaw}

The hypothesis $q\ne p$ says that the residue degree of $K$ is at least two; places of residue degree one are not covered, and they are the subject of the fourth input. Condition~(iv) is a genericity condition; for $i=k$ it only says $\alpha_i\ne0$. The source proves the lattice law by a positivity argument for Gram matrices of intersections attached to a small lattice and a tube in the building. The geometric objects involved are those of Chapter~\ref{ch:6}. No published analogue exists: the bound goes beyond all known approximations to Ramanujan in rank at least three.

\subsection{From lattices to cusp forms}

The third input transfers the lattice law to adelic cusp forms. For a finite place $v$ of $E$ we say that the \emph{lattice law holds at $(E_v,n)$} if the conclusion of Source Theorem~\ref{ch7:st-lattice} holds for the single field $K=E_v$ and the single rank~$n$, for some finitely generated subgroup $\Gamma$ as there.

\begin{sourcethm}[transfer of the lattice law]\label{ch7:st-transfer}
Let $E$ be a number field, $v$ a finite place of $E$ and $n\ge0$. Suppose that the lattice law holds at $(E_v,n)$. Then for every cusp form $\varphi$ of rank $n$ over $E$ and every $\alpha\in\C^n$ such that $\varphi$ has Satake parameter $\alpha$ at $v$, one has $|\alpha_i|=1$ for every~$i$.
\end{sourcethm}
\leanref{RamanujanBound.Cusp.tempered}

The source proof has three ingredients. First, $|\prod\alpha_i|=1$: for $j=n$ the Hecke operator is right translation by the central element $\varpi\cdot1$, and $\varphi$ is bounded and nonzero. Secondly, $\alpha$ is generic. This is classical, since local components of cuspidal representations are generic \cite{Sha74} and an irreducible generic spherical representation is a full unramified principal series, which requires $\alpha_i\ne q^{\pm1}\alpha_k$ \cite[Theorem~9.7]{Zel80}. The source proves it directly from cuspidality. Thirdly, the family $A\mapsto(x\mapsto\varphi(xg_A))$, with $g_A\in\GL_n(E_v)$ carrying $\cO_v^n$ to $A$ and $x$ running over a fundamental domain for $\SL_n(E)$ in $\SL_n(\A_E)$, is a bounded measurable Hecke eigenfamily for $\Gamma$ acting at $v$; the fundamental domain carries adelic coordinates and an invariant probability measure. The family has parameter $\alpha^{-1}$ rather than $\alpha$, because the lattice operators sum over superlattices; since $|\alpha_i^{-1}|=1$ if and only if $|\alpha_i|=1$, the conclusion is unaffected.

\subsection{The degree-one places}

The fourth input removes the restriction to residue degree at least two. It is a statement about all ranks and all number fields at once.

\begin{sourcethm}[the degree-one upgrade]\novel{}\label{ch7:st-degree-one}
Suppose that for every $n\ge0$, every number field $E$, every finite place $v$ of $E$ whose absolute norm $\Nv$ is not a prime number, every cusp form $\varphi$ of rank $n$ over $E$ and every $\alpha$ such that $\varphi$ has Satake parameter $\alpha$ at $v$, one has $|\alpha_i|=1$ for all~$i$. Then the same conclusion holds at every finite place $v$ of every number field $E$, for every~$n$.
\end{sourcethm}
\leanref{RamanujanBound.Change.ramanujan}

\begin{sourcesketch}
The argument is a spectral one, on square-integrable functions on $\GL_n(E)\backslash\GL_n(\A_E)$, organised around three properties of a rank $n$ and a finite place $v$ of a number field $E$. A \emph{seed} is a function $F$ on $\GL_n(\A_E)$ transforming under the upper unipotent radical by a generic character $\psi_a$ ($a\in E^\times$), supported where $|\det|$ is bounded, whose Poincar\'e series $PF(g)=\sum_{\gamma}F(\gamma g)$, over $\gamma$ in $\GL_n(E)$ modulo its unipotent subgroup, is bounded. A Hecke operator at $v$ is \emph{small} if it is a polynomial in the standard operators of degree at most $nm$ whose Satake transform, evaluated on the unit torus, has absolute value at most one; it is paired with the central shift by $\varpi_v^{m}$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Temp}(n,v)$: every small Hecke operator at $v$ is a contraction on the closed span of the Poincar\'e series of seeds unramified at~$v$.
\item $\mathrm{Const}(n,v)$: for compact seeds $F$ and small $h$, the constant terms of $h^k\,PF$ along the maximal parabolic subgroups, averaged over a neighbourhood of the identity, grow subexponentially in~$k$.
\item $\mathrm{Kuz}(n,v)$: for suitable test functions, the Whittaker coefficients of $(h^{\sharp})^k$ applied to Poincar\'e series grow subexponentially in $k$, where $h\mapsto h^\sharp$ is the endomorphism of the unramified Hecke algebra whose Satake transform is $\hat h^\sharp(\alpha)=\hat h(\alpha_1^2,\dots,\alpha_n^2)$.
\end{enumerate}
The proof has four steps.

\emph{Step 1: constant terms from lower rank.} If $\mathrm{Temp}(m,w)$ holds for every $m<n$ and every place $w$, then $\mathrm{Const}(n,v)$ holds. The constant term of a Poincar\'e series along a maximal parabolic unfolds to Poincar\'e series on the Levi factor $\GL_j\times\GL_{n-j}$, on which the Hecke operator at $v$ acts through its Levi restriction; temperedness in ranks $j$ and $n-j$ bounds its powers by the unit-circle supremum, which is at most one for a small operator.

\emph{Step 2: from Ramanujan to temperedness.} $\mathrm{Const}(n,v)$ and the Ramanujan bound at $v$ in rank $n$ give $\mathrm{Temp}(n,v)$. The source considers the \emph{excess} of a small operator $h$, the part of the self-adjoint operator $h^*h$ lying above the identity. Slow growth of the constant terms shows that the excess of a Poincar\'e series of a compact seed is a cuspidal vector, spherical at $v$. On such vectors the excess vanishes by the Ramanujan bound at $v$: a cusp form with Satake parameter $\alpha$ at $v$ is an eigenvector of $h^*h$ with eigenvalue $|\hat h(\alpha)|^2\le1$. Hence $\|h\,PF\|\le\|PF\|$ for compact seeds, and a density argument passes to all seeds.

\emph{Step 3: Kuznetsov comparison by quadratic base change.} If $\mathrm{Temp}(n,w)$ holds at every place $w$ of non-prime norm of every number field, then $\mathrm{Kuz}(n,v)$ holds. Given $v$, the source chooses a quadratic extension $L/E$ in which $v$ is inert, together with an auxiliary place $u\ne v$ and a twist datum there. The place $w$ of $L$ above $v$ has norm $\Nv^2$, which is not a prime. The Whittaker coefficients on $\GL_n(\A_E)$ of Poincar\'e series built from test functions that are step functions on the big cell at $u$ are rewritten, by a Kuznetsov-type unfolding, as Whittaker coefficients on $\GL_n(\A_L)$ of theta series, after a local transfer at $u$ matching orbital integrals; under this rewriting the Hecke operator $h^\sharp$ at $v$ becomes the Hecke operator $h$ at $w$ (the unramified base change of Hecke algebras for an inert place). Temperedness over $L$ at $w$ bounds the powers of $h$ there, and gives the subexponential growth.

\emph{Step 4: the symmetric-function criterion.} $\mathrm{Const}(n,v)$ and $\mathrm{Kuz}(n,v)$ give the Ramanujan bound at $v$ in rank $n$. Let $\varphi$ be a cusp form with Satake parameter $\alpha$ at $v$; then $|\prod_i\alpha_i|=1$. The source pairs a truncation of $\varphi$, which is an approximate eigenvector of $h^\sharp$ with eigenvalue of absolute value $|\hat h(\alpha_1^2,\dots,\alpha_n^2)|$, with a positive kernel built from a nonvanishing Whittaker coefficient of $\varphi$. Slow growth of both constant terms and Whittaker coefficients kills the excess of $h^\sharp$ on the span of the Poincar\'e series, so $|\hat h(\alpha^2)|\le1$ for every small $h$, the pairing being nonzero by positivity. A symmetric-function lemma then gives $|\alpha_i^2|=1$: if $|\prod_i\beta_i|=1$ and $|\hat h(\beta)|\le1$ for every small $h$, then $|\beta_i|=1$ for all $i$.

\emph{Assembly.} By strong induction on $n$, Steps 1 and 2 give $\mathrm{Temp}(n,v)$ at every place once the Ramanujan bound is known in rank $n$ at every place; Step 3 turns the hypothesis of Source Theorem~\ref{ch7:st-degree-one} (Ramanujan at places of non-prime norm, over all number fields, in every rank) into $\mathrm{Kuz}(n,v)$ at every place through $\mathrm{Temp}(n,w)$ at non-prime-norm places, which Step 2 supplies there; and Step 4 gives the Ramanujan bound at every place. Why the places of prime norm are special is now visible: they are exactly the places that the lattice law misses, and the quadratic extension moves any given place to a place of non-prime norm above it.
\end{sourcesketch}

\section{The chapter theorem}\label{ch7:sec-main}

\begin{theorem}[Ramanujan at every finite place]\label{ch7:thm-main}
For every $n\ge0$, every number field $E$, every finite place $v$ of $E$, every cusp form $\varphi$ of rank $n$ over $E$ and every $\alpha\in\C^n$ such that $\varphi$ has Satake parameter $\alpha$ at $v$, one has $|\alpha_i|=1$ for every~$i$.
\end{theorem}

\noindent Depends on Source Theorems~\ref{ch7:st-gl2}(ii), \ref{ch7:st-eigenform}, \ref{ch7:st-lattice}, \ref{ch7:st-transfer} and~\ref{ch7:st-degree-one}, of which \novel: \ref{ch7:st-gl2}, \ref{ch7:st-lattice}, \ref{ch7:st-degree-one}.

\medskip
The Ramanujan bound for rank-two eigenforms, Source Theorem~\ref{ch7:st-gl2}(ii), is stated in the next section. It says: for every number field $E$, every rank-two eigenform over $E$ and every finite place $v$ not dividing its level, $|\alpha_v|=|\beta_v|=1$.

\begin{proof}
Write $P(n)$ for the statement: for every number field $E$, every finite place $v$ of $E$ with $\Nv$ not a prime number, every cusp form $\varphi$ of rank $n$ over $E$ and every $\alpha$ such that $\varphi$ has Satake parameter $\alpha$ at $v$, $|\alpha_i|=1$ for all~$i$. By Source Theorem~\ref{ch7:st-degree-one} it suffices to prove $P(n)$ for every $n\ge0$. Fix $n$, $E$, $v$ with $\Nv$ not prime, $\varphi$ and $\alpha$ as in $P(n)$.

\emph{Case $n=0$.} There is no index $i$, and the conclusion holds vacuously.

\emph{Case $n=1$.} The Satake condition reads $\varphi(g\varpi_v)=\alpha_1\varphi(g)$ for all~$g$. Since $\varphi\ne0$ we have $\alpha_1\ne0$, so $\varphi(g\varpi_v^k)=\alpha_1^k\varphi(g)$ for every integer~$k$; as $\varphi$ is bounded and nonzero, letting $k\to\pm\infty$ gives $|\alpha_1|=1$.

\emph{Case $n=2$.} By Source Theorem~\ref{ch7:st-eigenform} there is a rank-two eigenform over $E$ whose level is not divisible by $v$ and whose numbers at $v$ are $\alpha_v=\alpha_1$ and $\beta_v=\alpha_2$. By Source Theorem~\ref{ch7:st-gl2}(ii) at the place $v$, which does not divide the level, $|\alpha_1|=|\alpha_2|=1$. This case does not use that $\Nv$ is not prime.

\emph{Case $n\ge3$.} Let $p$ be the rational prime below $v$ and $f$ the residue degree of $v$ over $p$, so that $E_v$ is a finite extension of $\Q_p$ with residue cardinality $q=\Nv=p^f$. Since $\Nv$ is not prime, $f\ge2$ and hence $q\ne p$. By Source Theorem~\ref{ch7:st-lattice} applied to $p$, $K=E_v$ and $n$, the lattice law holds at $(E_v,n)$. By Source Theorem~\ref{ch7:st-transfer}, $|\alpha_i|=1$ for all~$i$.

Thus $P(n)$ holds for every $n\ge0$, and Source Theorem~\ref{ch7:st-degree-one} gives the conclusion at every finite place of every number field, in every rank.
\end{proof}

\begin{remark}\label{ch7:rem-main-scope}
Theorem~\ref{ch7:thm-main} is the form of the Ramanujan bound that the rest of the source consumes: the realisation of cusp forms as representations of covers (Chapter~\ref{ch:8}), the treatment of Steinberg-type local components, and the Riemann hypothesis in all ranks all call it. Because cusp forms are taken in the wide sense of Definition~\ref{ch7:def-cusp}, it applies to every bounded vector, spherical at $v$, in a unitary cuspidal automorphic representation of $\GL_n(\A_E)$. It says nothing at places where the form is not spherical, nor at the archimedean places; these are treated in Section~\ref{ch7:sec-every-place}.
\end{remark}
%%%% ---- end ch7/B1.tex ----

%%%% ---- begin ch7/B2.tex ----
%% Chapter 7, part B2: the GL_2 pillar.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\diag}{\operatorname{diag}}

\section{The Riemann hypothesis for \texorpdfstring{$\GL_2$}{GL(2)}}\label{ch7:sec-gl2}

The rank-two case of Theorem~\ref{ch7:thm-main} rests on the following statement, the first pillar of the source. Rank-two eigenforms are as in Definition~\ref{ch7:def-eigenform}.

\begin{sourcethm}[Riemann hypothesis and Ramanujan bound for $\GL_2$]\novel{}\label{ch7:st-gl2}
For every number field $F$ and every rank-two eigenform over $F$, with level $\mathfrak N$, numbers $\alpha_v,\beta_v$ $(v\nmid\mathfrak N)$ and central character $\omega$:
\begin{enumerate}[label=(\roman*)]
\item there is an entire function $L$ with
\[
 L(s)=\prod_{v\nmid\mathfrak N}(1-\alpha_v\Nv^{-s})^{-1}(1-\beta_v\Nv^{-s})^{-1}\qquad(\operatorname{Re}s>1),
\]
the product converging unconditionally, and every zero $s$ of $L$ with $\operatorname{Re}s>0$ has $\operatorname{Re}s=\tfrac12$;
\item $|\alpha_v|=|\beta_v|=1$ for every finite place $v\nmid\mathfrak N$;
\item for every $m\ge0$ there are a function $L_m$ holomorphic on $\operatorname{Re}s>0$ and a finite multiset $T$ of real numbers such that
\[
 \prod_{v\nmid\mathfrak N}\prod_{i=0}^{m}(1-\alpha_v^i\beta_v^{m-i}\Nv^{-s})^{-1}=\frac{L_m(s)}{\prod_{\tau\in T}(s-1-i\tau)}\qquad(\operatorname{Re}s>1),
\]
the product converging unconditionally, and every zero of $L_m$ with $\operatorname{Re}s>0$ has $\operatorname{Re}s=\tfrac12$.
\end{enumerate}
\end{sourcethm}
\leanref{RankTwoForms.Main.riemann\_hypothesis\_gl2\_cusp\_forms}

Several features of the statement deserve comment.
\begin{enumerate}[label=(\alph*)]
\item The Hecke eigenvalue of $T_v$ is $\sqrt{\Nv}(\alpha_v+\beta_v)$: this is the unitary normalisation, in which (ii) is the Ramanujan bound.
\item There is no archimedean condition on the eigenform: no $K_\infty$-finiteness, no smoothness, no Casimir eigen-condition. The class of eigenforms is therefore wider than the class of cusp forms in the usual sense, and the statement is correspondingly stronger. Holomorphic and Maass forms, of any weight and over any number field, are covered alike.
\item The $L$-functions are partial, with no gamma factors, and zeros are controlled only in $\operatorname{Re}s>0$.
\item For $m=0$, (iii) concerns the partial Dedekind zeta function of $F$, whose zeros in $\operatorname{Re}s>0$ are those of $\zeta_F$, since the omitted factors $1-\Nv^{-s}$ vanish only on $\operatorname{Re}s=0$. The source shows that every number field carries a rank-two eigenform. Hence (iii) contains the Riemann hypothesis for every Dedekind zeta function, and for $m=1$ the Riemann hypothesis for the partial standard $L$-function again; for $m\ge2$ it is a Riemann hypothesis for the symmetric power $L$-functions, with at most finitely many poles on $\operatorname{Re}s=1$.
\end{enumerate}
No Riemann hypothesis for $\GL_2$ appears in the literature; for the Ramanujan bound the best published exponent is $7/64$ (Kim--Sarnak, Blomer--Brumley).

\subsection{Overview of the proof}\label{ch7:ssec-gl2-overview}

The source proves a stronger joint statement for finite families $f_1,\dots,f_r$ of rank-two eigenforms over one number field $F$: each $f_i$ satisfies (i) and (ii); every tensor product of symmetric powers of the $f_i$ has a partial Euler product that is holomorphic on $\operatorname{Re}s>0$ up to finitely many poles at points $1+i\tau$, with zeros only on $\operatorname{Re}s=\tfrac12$; and the Hecke traces $\alpha_v+\beta_v$ of each $f_i$ are, at almost all places, traces of Frobenius elements in an irreducible continuous unitary two-dimensional representation of an open subgroup of a flow (Chapter~\ref{ch:6}). Part (iii) is the case $r=1$ of the tensor statement.

The proof has two halves, joined by one notion. Call a function $t$ on the finite places of $F$ a \emph{cover trace of degree $d$} if there are a flow $Z$, a cover $N$ of the theta system of the ground over $Z$, a ray-class part $P$ of $N$ (an open subgroup $P_S\subseteq Z$ of index $[F:\Q]$ carrying Frobenius elements $\Fr_v\in P_S$ for the places $v$ of degree one), and a continuous homomorphism $\rho:P_S\to U(d)$ with $\tr\rho(\Fr_v)=t(v)$ for all but finitely many $v$. The objects are those of Chapter~\ref{ch:6}; all that matters here is that cover traces behave like traces of Frobenius in Galois representations.
\begin{enumerate}[label=(\Alph*)]
\item \emph{Forms have cover traces.}\novel{} For every normalised rank-two eigenform $f$, the function $v\mapsto\alpha_v+\beta_v$ is a cover trace of degree~$2$ (Sections~\ref{ch7:ssec-gl2-datum}--\ref{ch7:ssec-gl2-correlation}).
\item \emph{Cover traces are tempered and satisfy the Riemann hypothesis.}\novel{} If $\alpha_v+\beta_v$ is a cover trace of degree $2$, then $f$ satisfies (i), (ii) and the tensor statement (Sections~\ref{ch7:ssec-gl2-weil}--\ref{ch7:ssec-gl2-tensor}).
\end{enumerate}
Half (A) is arithmetic and geometric: its engine is the geometry theorem of Chapter~\ref{ch:6}, fed by an analytic property of the Hecke traces (tightness). Half (B) is spectral: its engine is a Weil structure on the cover, whose $L$-functions are built from the spectrum of an energy and therefore have all their zeros on the critical line. The classical analytic theory of $\GL_2$ (Section~\ref{ch7:sec-analytic}) enters both halves, as the five properties listed next.

\subsection{The analytic inputs}\label{ch7:ssec-gl2-analytic}

Throughout, $f$ is a rank-two eigenform over $F$ with level $\mathfrak N$, numbers $\alpha_v,\beta_v$ $(v\nmid\mathfrak N)$ and central character $\omega$, and $b_f(v)=\alpha_v+\beta_v$. For a finite place $v$ we write $\Nv$ for its absolute norm; $v$ has \emph{degree one} if $\Nv$ is a prime number. The source uses five analytic properties of all rank-two eigenforms over all number fields.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Unitarity.} $\overline{\alpha_v+\beta_v}=\alpha_v^{-1}+\beta_v^{-1}$ for $v\nmid\mathfrak N$.
\item \emph{Standard $L$-function.} There is an entire function $L$ equal to $\prod_{v\nmid\mathfrak N}(1-\alpha_v\Nv^{-s})^{-1}(1-\beta_v\Nv^{-s})^{-1}$ on $\operatorname{Re}s>1$; and for some Hecke character $\psi$ vanishing at the places dividing $\mathfrak N$, the twisted coefficients have smooth twisted short sums satisfying the reflection estimates of Section~\ref{ch7:sec-analytic}.
\item \emph{Saving.} The coefficients have a bounded second moment, and there is $\theta<\tfrac12$ with $|\alpha_v|,|\beta_v|\le\Nv^{\theta}$ for every $v\nmid\mathfrak N$.
\item \emph{Fourth moment.} The fourth moment of the coefficients is bounded, and there is $C$ with $\sum_{v\in Q}|b_f(v)|^4\Nv^{-s}\le C(1-\log(s-1))$ for all $1<s\le2$ and all finite sets $Q$ of places.
\item \emph{Rankin--Selberg.} The Rankin--Selberg convolution of $f$ with itself has a simple pole at $s=1$, and the convolution of $f$ with a tempered family continues past $\operatorname{Re}s=1$ in the form used in Section~\ref{ch7:ssec-gl2-tempered}.
\end{enumerate}
Property (1) is the unitarity of the underlying representation, (2) is the Hecke--Jacquet--Langlands theory, (3) contains the known approximations $\theta=7/64$ to the Ramanujan bound (Kim--Sarnak, Blomer--Brumley) and (5) is the Rankin--Selberg method. The source proves all five for its eigenforms, the twisted reflection estimates by the chain of Section~\ref{ch7:sec-analytic}. The generic bound (3) is used exactly once, in the last step of the proof, to exclude zeros of local Euler factors in the critical strip; property (1) is used in the shifted functional equation of Source Theorem~\ref{ch7:st-shifts}.

From (5) and the prime number theorem for the Rankin--Selberg $L$-function, the source derives the \emph{prime mean square}: for every $\ell>0$,
\begin{equation}\label{ch7:eq-mean-square}
 S_\ell(P;|b_f|^2)\longrightarrow\ell\qquad(P\to+\infty),\qquad S_\ell(P;g)=\sum_{\substack{v\ \text{degree one}\\ P\le\log\Nv<P+\ell}}\frac{\log\Nv}{\Nv}\,g(v),
\end{equation}
and, in the finer form of a boundary residue, that $\sum_v|b_f(v)|^2\log\Nv\,\Nv^{-s}$ has residue $1$ at $s=1$ and no other pole on $\operatorname{Re}s=1$.

\subsection{Step 0: reductions and the datum}\label{ch7:ssec-gl2-datum}

\emph{Normalisation.} An eigenform is \emph{normalised} if it has a nonzero Fourier coefficient $\int\varphi(n(x))\psi(x)\,dx$ for a continuous additive character $\psi$ of $\A_F/F$ that is nontrivial on $\{x:|x|\le\Nv\}$ at every place $v$ not dividing the level. Every eigenform shares its traces $\alpha_v+\beta_v$ with a normalised one. Since (i)--(iii) only involve partial Euler products, it suffices to treat normalised forms.

\emph{Data.} A \emph{rank-two datum} consists of a number field $F$ with an embedding into $\Qb$, a level $\mathfrak N$ with $\mathfrak N$ times the different of $F$ principal, and the following arithmetic apparatus: a linear chart $\log$ of the archimedean component of the ideles of $F$ identifying it with $\R\times\R^d$, compatible with the absolute value and with a lattice of units congruent to $1$ modulo $\mathfrak N$; finitely many auxiliary primes of degree one with generators of suitable powers congruent to $1$ modulo $\mathfrak N$; and a set of primes of degree one, containing all but finitely many of them, each with a generator $\equiv1\bmod\mathfrak N$, an angle in $[-\tfrac12,\tfrac12)^d$ and a class modulo the auxiliary primes. The datum is required to satisfy Hecke's equidistribution: for each class $c$, the measures
\[
 \sum_{p\ \text{of class}\ c}\frac{\log\mathrm{N}p}{\mathrm{N}p}\,\delta_{(\log\mathrm{N}p-T,\ \text{angle of }p)}
\]
on $\R\times(\R/\Z)^d$ converge vaguely, as $T\to\infty$, to Lebesgue measure divided by the number of classes. This is Hecke's theorem on the equidistribution of prime ideals in sectors \cite{Hec20}. The source shows that every triple (number field, embedding, level) lies under some datum (with a \emph{base}, the Gaussian-model structure of Chapter~\ref{ch:6} over it), and that every number field carries a rank-two eigenform.

\emph{One datum suffices.} The source fixes a datum by a choice arranged so that, if any datum failed the property ``its normalised eigenforms have cover traces'', the chosen one would fail it too. Proving the property for the chosen datum therefore proves it for all; in ordinary language, one fixes an arbitrary datum with a base. This is pure logic.

\emph{Lattice forms.} Given a normalised eigenform $f$ of level dividing $\mathfrak N$, the source passes to the associated function on the space of unimodular lattices of the archimedean component (a \emph{lattice form}) and shows that its Hecke coefficients at the primes of the datum are \emph{real}, up to one continuous phase: there are a lattice form $\phi$ with real coefficients $a_\phi(p)$ and a continuous character $\vartheta$ of the logarithmic coordinates with
\[
 a_\phi(p)\,\vartheta(\log\text{-leg of }p)=\alpha_p+\beta_p
\]
for every prime $p$ of the datum. Reality is what the geometry theorem needs.

\subsection{Step 1: tightness}\label{ch7:ssec-gl2-tight}

The geometry theorem of Chapter~\ref{ch:6} applies to real sequences whose square mass per unit window is bounded and, at arbitrarily large heights, carried by bounded values. We state and prove the form used.

\begin{lemma}[tightness]\label{ch7:lem-tight}
Let $F$ be a number field and $b$ a complex function on its finite places. Assume:
\begin{enumerate}[label=(\alph*)]
\item for every $\ell>0$, $S_\ell(P;|b|^2)\to\ell$ as $P\to+\infty$;
\item there is $C$ such that $\sum_{v\in Q}|b(v)|^4\Nv^{-s}\le C(1-\log(s-1))$ for every $1<s\le2$ and every finite set $Q$ of finite places.
\end{enumerate}
Then there is $C_1$ with $S_1(P;|b|^2)\le C_1$ for all large $P$, and there is $\Lambda>0$ such that
\[
 S_1\bigl(P;\,|b|^2\mathbf 1_{|b|\le\Lambda}\bigr)\ \ge\ \tfrac12\ >\ \tfrac49
\]
for arbitrarily large integers~$P$.
\end{lemma}

\begin{proof}
\emph{A window of bounded fourth mass.} Put $g=|b|^4$. We claim there is $M$ such that $S_1(P;g)\le M$ for arbitrarily large integers $P$. Choose $D>\max(C,0)$ and suppose that $S_1(i;g)>De$ for all integers $i\ge N$, for some $N\ge0$. Let $K\ge N$ be an integer and $s=1+1/(K+1)$. For a place $v$ of degree one with $i\le\log\Nv<i+1$ and $N\le i\le K$ we have $\Nv^{1/(K+1)}\le e^{(i+1)/(K+1)}\le e$ and $\log\Nv<i+1$, so
\[
 \frac{g(v)}{\Nv^{s}}=\frac{\log\Nv}{\Nv}g(v)\cdot\frac{1}{\log\Nv\cdot\Nv^{1/(K+1)}}\ \ge\ \frac{\log\Nv}{\Nv}\,\frac{g(v)}{(i+1)e}.
\]
Summing over the window $[i,i+1)$ and then over $N\le i\le K$, with $Q_K$ the set of degree-one places with $N\le\log\Nv<K+1$,
\[
 \sum_{v\in Q_K}\frac{g(v)}{\Nv^s}>D\sum_{i=N}^{K}\frac1{i+1}\ \ge\ D\bigl(\log(K+1)-\log(N+1)\bigr),
\]
using $\log(1+x)\le x$. Hypothesis (b) bounds the left side by $C(1+\log(K+1))$. Hence $(D-C)\log(K+1)<C+D\log(N+1)$ for every $K\ge N$, which fails for large $K$ because $D>C$. This proves the claim with $M=De$.

\emph{Conclusion.} By (a) with $\ell=1$, $S_1(P;|b|^2)\to1$, so $S_1(P;|b|^2)\le2$ and $S_1(P;|b|^2)\ge\tfrac34$ for all large $P$. Take $M\ge0$ as in the claim and $\Lambda>0$ with $M/\Lambda^2\le\tfrac14$. Pointwise $|b|^2\le|b|^2\mathbf 1_{|b|\le\Lambda}+|b|^4/\Lambda^2$, and the weights $\log\Nv/\Nv$ are positive, so for the arbitrarily large integers $P$ of the claim
\[
 S_1\bigl(P;|b|^2\mathbf 1_{|b|\le\Lambda}\bigr)\ \ge\ S_1(P;|b|^2)-\frac{S_1(P;|b|^4)}{\Lambda^2}\ \ge\ \frac34-\frac14=\frac12.\qedhere
\]
\end{proof}

Hypothesis (a) is the prime mean square \eqref{ch7:eq-mean-square} and (b) is the fourth-moment property~(4). Hence $b_f=\alpha+\beta$ is tight for every rank-two eigenform, and so is the real sequence $a_\phi$ of the lattice form, since $|a_\phi(p)|=|b_f(p)|$.

\subsection{Step 2: correlation with a trace}\label{ch7:ssec-gl2-correlation}

\emph{The geometry theorem.}\novel{} Let $a$ be a tight real sequence on the primes of the datum and $\vartheta$ a continuous character of the logarithmic coordinates. The geometry theorem of Chapter~\ref{ch:6} (the hybrid correlation criterion and the sign comparison) gives two statements about the twisted sequence $a(p)\vartheta(\log\text{-leg of }p)$:
\begin{enumerate}[label=(\alph*)]
\item it \emph{correlates with a trace}: there are a cover and an irreducible unitary representation $\sigma$ of dimension $d\in\{1,2\}$ whose Frobenius trace $t$ has prime mean square $1$, such that for some $\ell>0$ and $c>0$
\[
 \Bigl|S_\ell\bigl(P;\,t\cdot\overline{a\vartheta}\bigr)\Bigr|\ \ge\ c
\]
for arbitrarily large $P$;
\item it is \emph{not opposite}: there are no degree-two trace $t$ and real $\tau$ with $a\vartheta+t\cdot\Nv^{i\tau}$ of prime mean square $0$.
\end{enumerate}
Statement (a) says that a tight sequence cannot be orthogonal to all traces of the theta system; statement (b) excludes the one degenerate way in which a correlation can arise without equality. Both rest on the Gaussian model of Chapter~\ref{ch:6} (a generic surface in the model, the hybrid correlation criterion and the sign comparison); they are not reproduced here. The first prime mean square ($=1$) of $t$ comes from the irreducibility of $\sigma$ through the Chebotarev theorem for covers (Chapter~\ref{ch:6}): $\int_Z|\tr\sigma|^2=1$ by Schur orthogonality.

\emph{Boundary residues.} For a complex function $g$ on the finite places of $F$ put $D_g(s)=\sum_vg(v)\log\Nv\,\Nv^{-s}$, the sum over the places $v$ of degree one. For $\tau\in\R$ and $r\in\C$ we say that $g$ has \emph{boundary residue $r$ at $\tau$} if $D_g(s)$ converges absolutely for $\operatorname{Re}s>1$ and $D_g(s)-r/(s-1-i\tau)$ has a finite limit as $s\to1+i\tau$ within $\operatorname{Re}s>1$; and that $g$ has \emph{mean $r$} if it has boundary residue $r$ at $0$ and $0$ at every $\tau\ne0$. Thus \eqref{ch7:eq-mean-square} in its finer form says that $|b_f|^2$ has mean~$1$. We write $e_\tau(v)=\Nv^{i\tau}$.

\begin{lemma}[Bessel inequality and opposition]\label{ch7:lem-bessel}
Let $b,t$ be complex functions on the finite places of a number field $F$ such that $|b|^2$ has mean $1$ and $S_\ell(P;|t|^2)\to\ell$ as $P\to+\infty$, for every $\ell>0$.
\begin{enumerate}[label=(\alph*)]
\item If $m:\R\to\R$ is such that $t\bar b$ has boundary residue $m(\tau)$ at every $\tau$, then $\sum_{\tau\in T}m(\tau)^2\le1$ for every finite set $T\subset\R$.
\item Assume moreover that $|t(v)|\le2$ at almost all places of degree one, that for every $\tau$ the function $t\bar b$ has boundary residue $-m(\tau)$ at $\tau$ with $m(\tau)\in\Z_{\ge0}$, and that there are $\ell,c>0$ with $|S_\ell(P;t\bar b)|\ge c$ for arbitrarily large~$P$. Then there is $\tau\in\R$ such that $S_\ell(P;|b+t\,e_\tau|^2)\to0$ for every $\ell>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use three tools. (i) Boundary residues are additive, ignore finitely many places, and shift (since $D_{e_ug}(s)=D_g(s-iu)$, a residue of $g$ at $\tau-u$ is a residue of $e_ug$ at $\tau$); if $g$ has mean $r$, then $\bar g$ has mean $\bar r$. The constant function $1$ has mean $1$: $D_1$ differs from $-\zeta_F'/\zeta_F$ by a function holomorphic on $\operatorname{Re}s>\frac12$, and $\zeta_F$ has a simple pole at $1$ and no zeros on $\operatorname{Re}s=1$ \cite[Corollary~VII.5.11]{Neu99}, \cite[Chapter~7, \S2]{Nar04}. (ii) \emph{Tauberian step.} Only degree-one places contribute to $D_g$ and $S_\ell$. If $g$ is nonnegative at these places and has mean $r$, then $S_\ell(P;g)\to r\ell$ for every $\ell>0$. Indeed $D_g(s)-r/(s-1)$ extends continuously to the boundary by the defining limits. The Wiener--Ikehara theorem \cite[Thm.~5.1]{Kor06} applied to the measure with masses $g(v)\log\Nv$ at $\log\Nv$ for degree-one $v$ gives $\sum_{v\ \text{degree one},\,\Nv\le x}g(v)\log\Nv=rx+o(x)$. Partial summation gives the stated limit. If $g$ is complex with mean $r$ and $|g|\le h$ at almost all degree-one places for some $h\ge0$ with a mean, set $g$ to zero at the finitely many exceptions. Applying the preceding limit to $h$ and $h+\operatorname{Re}(\omega g)$ for $\omega=1,-i$ and subtracting gives $S_\ell(P;g)\to r\ell$. (iii) \emph{Abelian bound.} If $g$ has boundary residue $r$ at $0$, $\operatorname{Re}g\le h$ with $h\ge0$, and $S_1(P;h)\le M$ for all large $P$, then $\operatorname{Re}r\le M$. Indeed, after a finite modification, grouping the places by $\lfloor\log\Nv\rfloor$ gives $\operatorname{Re}D_g(1+x)\le M/(1-e^{-x})$ for real $x>0$, and $x\,D_g(1+x)\to r$ as $x\to0^+$.

(a) Let $y=\sum_{u\in T}m(u)e_ub$ and $G=(2t-y)\bar y$. Expanding,
\[
 G=2\sum_{\tau\in T}m(\tau)\,e_{-\tau}t\bar b-\sum_{u,\tau\in T}m(u)m(\tau)\,e_{u-\tau}|b|^2.
\]
 By the shift rule, $e_{-\tau}t\bar b$ has boundary residue $m(\tau)$ at $0$, and $e_{u-\tau}|b|^2$ has boundary residue $1$ at $0$ if $u=\tau$ and $0$ otherwise. So $G$ has boundary residue $\sum_{\tau\in T}m(\tau)^2$ at $0$. Pointwise $|t|^2-\operatorname{Re}G=|t-y|^2\ge0$, and $S_1(P;|t|^2)\le c$ for large $P$, for every $c>1$. The Abelian bound gives $\sum_{\tau\in T}m(\tau)^2\le c$ for every $c>1$.

(b) By (a) applied to $-m$, $\sum_{\tau\in T}m(\tau)^2\le1$ for every finite $T$. At almost all places of degree one $|e_ut\bar b|\le2|b|\le|b|^2+1$, and $|b|^2+1$ has mean $2$. If all $m(\tau)$ vanished, $t\bar b$ would have mean $0$, and (ii) would give $S_\ell(P;t\bar b)\to0$, against the hypothesis. So $m(\tau_0)\ge1$ for some $\tau_0$; then $T=\{\tau_0\}$ gives $m(\tau_0)=1$, and $T=\{\tau_0,u\}$ gives $m(u)=0$ for $u\neq\tau_0$. Hence $g=e_{-\tau_0}t\bar b$ has mean $-1$, and $S_\ell(P;g)\to-\ell$ by (ii). With $\tau=-\tau_0$, $|b+te_\tau|^2=|b|^2+|t|^2+2\operatorname{Re}g$, so $S_\ell(P;|b+te_\tau|^2)\to\ell+\ell-2\ell=0$.
\end{proof}

\emph{From correlation to equality.} The passage from (a) and (b) of the geometry theorem to the conclusion uses the cover traces only through the following closure rules, which hold for cover traces of degree $d\in\{1,2\}$ (the objects of Chapter~\ref{ch:6}): a function agreeing with a cover trace at almost all places of degree one is a cover trace of the same degree; the product of a cover trace with a Hecke character $\psi$ (viewed as the function $v\mapsto\psi(v)$) is a cover trace of the same degree, and $t+\psi$ is a cover trace of degree $2$ if $t$ has degree $1$; every Hecke character is a cover trace of degree $1$, and every cover trace of degree $1$ agrees with a Hecke character at almost all places of degree one; and every cover trace of degree $2$ agrees at almost all places of degree one with $\alpha_A+\beta_A$ for a tempered family $A$ (Section~\ref{ch7:ssec-gl2-tempered}). Here the characters $e_\tau$ count as Hecke characters, and Hecke characters have absolute value one at almost all places. The analytic input is the \emph{Rankin--Selberg dichotomy} of property~(5): for every normalised eigenform $f$ there is a Hecke character $\psi_0$ such that, with $g=f\otimes\psi_0$, for every tempered family $A$ and every $\tau\in\R$, either $\alpha_A+\beta_A=b_g e_\tau$ and $\alpha_A\beta_A=\alpha_g\beta_g e_\tau^2$ at almost all places, or $(\alpha_A+\beta_A)\overline{b_g}$ has boundary residue $-m$ at $\tau$ for some $m\in\Z_{\ge0}$. Finally, by the non-vanishing theory of Hecke characters in the source, no function $b_f+\psi$ with $\psi$ a Hecke character has prime mean square $0$.

\begin{proposition}[correlation forces a cover trace]\label{ch7:prop-corr-rep}
Let $f$ be a normalised eigenform, $b=\alpha+\beta$, and assume the closure rules, the Rankin--Selberg dichotomy and the non-opposition of Hecke characters just stated, and that $|b|^2$ has mean~$1$.
\begin{enumerate}[label=(\alph*)]
\item If $b$ is not a cover trace of degree $2$, then for every cover trace $t$ of degree $1$ or $2$ and every $\tau\in\R$ the function $t\bar b$ has boundary residue $-m$ at $\tau$ for some integer $m\ge0$.
\item Suppose there are $d\in\{1,2\}$ and a cover trace $t$ of degree $d$ of prime mean square $1$ such that $|S_\ell(P;t\bar b)|\ge c$ for some $\ell,c>0$ and arbitrarily large $P$, and, if $d=2$, such that $b+te_\tau$ has prime mean square $0$ for no $\tau\in\R$. Then $b$ is a cover trace of degree~$2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Boundary residues are unique, since $(s-1-i\tau)D_g(s)\to r$; and prime mean squares only see the values at places of degree one outside a finite set. Let $\psi_0$ and $g$ be as in the dichotomy, and let $v$ range over the places of degree one where $|\psi_0(v)|=1$, outside the finite exceptional sets of the statements used.

(a), degree two. Let $t$ be a cover trace of degree $2$ and $\tau\in\R$. Then $t\psi_0$ is a cover trace of degree $2$, so $t\psi_0=\alpha_A+\beta_A$ at almost all places of degree one for a tempered family $A$. In the first alternative of the dichotomy, $t(v)\psi_0(v)=\psi_0(v)b(v)e_\tau(v)$, so $te_{-\tau}=b$ at almost all places of degree one, and $b$ is a cover trace of degree $2$, contrary to assumption. In the second, $(\alpha_A+\beta_A)\overline{b_g}=t\psi_0\overline{\psi_0}\,\bar b=t\bar b$ at almost all places of degree one, so $t\bar b$ has boundary residue $-m$ at $\tau$.

(a), degree one. The constant $2=1+1$ is a cover trace of degree $2$, so by the degree-two case $\bar b$ has boundary residue $-m(u)/2$ at $u$, with $m(u)\in\Z_{\ge0}$, for every $u\in\R$. The constant $1$ has prime mean square $1$ by the prime ideal theorem \cite[Chapter~7, \S2]{Nar04}, so Lemma~\ref{ch7:lem-bessel}(a) gives $\sum_{u\in S}m(u)^2/4\le1$ for every finite $S\subset\R$. Five values $m(u)\ge1$ would give $5/4\le1$; so $m(u_0)=0$ for some $u_0$. For a cover trace $t$ of degree $1$ and $\tau\in\R$, $t+e_{\tau-u_0}$ is a cover trace of degree $2$, so $(t+e_{\tau-u_0})\bar b$ has boundary residue $-j$ at $\tau$ with $j\in\Z_{\ge0}$, while $e_{\tau-u_0}\bar b$ has at $\tau$ the residue $0$ of $\bar b$ at $u_0$, by the shift rule. Subtracting, $t\bar b$ has boundary residue $-j$ at $\tau$.

(b) Suppose $b$ is not a cover trace of degree $2$. By (a), $t\bar b$ has nonpositive integer boundary residues at every height. If $d=1$, then $t$ agrees with a Hecke character at almost all places of degree one, so $|t|\le2$ there, and Lemma~\ref{ch7:lem-bessel}(b) gives $\tau$ with $b+te_\tau$ of prime mean square $0$. But $te_\tau$ is a cover trace of degree $1$, hence agrees with a Hecke character $\psi$ at almost all places of degree one, and $b+\psi$ would have prime mean square $0$, which is excluded. If $d=2$, then $t=\alpha_A+\beta_A$ at almost all places of degree one for a tempered family $A$, so $|t|\le2$ there, and Lemma~\ref{ch7:lem-bessel}(b) gives $\tau$ with $b+te_\tau$ of prime mean square $0$, which is excluded by hypothesis.
\end{proof}

In the source the geometry theorem enters Step~2 only to supply the hypotheses of Proposition~\ref{ch7:prop-corr-rep}(b) for $b=b_f$: statement (a) gives $d$, the trace $t$ (a cover trace, of prime mean square $1$) and the correlation, and statement (b) excludes the opposition when $d=2$. Therefore:

\emph{Conclusion of half (A).}\novel{} For every normalised eigenform $f$ of the chosen datum, $\alpha+\beta$ is a cover trace of degree $2$: there are $Z$, $N$, $P$ and a continuous $\rho:P_S\to U(2)$ with $\tr\rho(\Fr_v)=\alpha_v+\beta_v$ for almost all $v$.

\subsection{Step 3: the Weil structure on a part}\label{ch7:ssec-gl2-weil}

Let $P$ be a ray-class part of a cover $N$ over a flow $Z$, as above. The source constructs a topological group $G$, a continuous surjection $q:G\to P_S$ with $\mathrm{pos}\circ q=\mathrm{pos}$, and a \emph{Weil structure} $W$ on $G$: an L-group structure of degree $[F:\Q]$ (Source Theorem~\ref{ch7:st-lgroup}) together with Frobenius elements $\Fr_v\in G$, $q(\Fr_v)$ conjugate to $P$'s Frobenius at almost all places of degree one, such that
\begin{enumerate}[label=(W\arabic*)]
\item $\mathrm{pos}(\Fr_v)=\log\Nv$ for every finite place $v$;
\item for every character $\chi$ of a finite-dimensional unitary representation of $G$, for all large primes $p$ and all $j\ge1$,
\[
 \log p\int\chi\,d\mu_{\log p^j}=\sum_{\substack{v,\ k\ge1\\ \Nv^k=p^j}}\log\Nv\ \chi(\Fr_v^k);
\]
\item every Hecke character $\psi$ of $F$ is realised: there is a one-dimensional unitary character $\chi_\psi$ of $G$ with $\chi_\psi(\Fr_v)=\psi(v)$ at almost all $v$.
\end{enumerate}
By (W2) the Dirichlet coefficients of the L-group structure at prime powers are the Frobenius traces, so the completed $L$-function of $\chi$ supplied by the L-group structure has, up to finitely many factors, the Euler product $\prod_v\det(1-\rho(\Fr_v)\Nv^{-s})^{-1}$, with $\rho$ the representation whose character is $\chi$.

The construction has three ingredients. First, the cover is enlarged so that it dominates a cover carrying the true Frobenius of $\Gal(\Qb/\Q)$. Secondly, covers are curves (Chapter~\ref{ch:6}): the enlarged cover carries a measure $\kappa$ crossing an energy, a spectrum giving that energy, and the spectrum is integral; the explicit-formula package for $\zeta$ is available because the source proves the classical Riemann hypothesis in the Gaussian model (Remark~\ref{ch7:rem-leitfaden-rh}). Source Theorem~\ref{ch7:st-lgroup}, applied to the open subgroup $G=q^{-1}(P_S)$ of index $[F:\Q]$, gives the L-group structure with $\log p\int f\,d\mu_{\log p^j}=\int\Ind f\,d\kappa_{p,j}$. Thirdly, the source chooses Frobenius elements compatibly along a neighbourhood basis through Lie quotients. We separate the geometric input to this choice from the calculation of (W2).

\emph{The geometric input.} Write $Y$ for the enlarged group containing $G$. Fix a character $\varphi$ of $G$. The following data are used for every sufficiently large $p$, with the threshold allowed to depend on $\varphi$. There is a quotient $\pi:Y\to Z'$ with kernel contained in $G$ through which $\varphi$ factors on $G$. There is a $\theta\in Y$ such that for each $j\ge1$, almost every $z$ for the slice measure $\kappa_{p,j}$ has $\pi(z)$ conjugate to $\pi(\theta)^j$ in $Z'$. The slice has mass $\log p$. For $v\mid p$ put $f_v=\deg v$. There are $t_v\in Y$ with $t_v^{f_v}=\Fr_v\in G$. Their images are conjugate to $\pi(\theta)$ in $Z'$ and pairwise nonconjugate under $\pi(G)$. The number of orbits of $\theta$ on $Y/G$ is at most the number of places above $p$. We explain how to choose the lifts once for all characters and reduce the orbit bound to a comparison on periods.

\emph{Choosing and separating the lifts.} The source uses a sequence of surjective group homomorphisms $\pi_k:Y\to Z_k$ onto Lie groups and a homomorphism $a:G\to A_0$ to an abelian group. For each character under consideration we use the source input that one can take a test $\pi=\pi_k$ as above with $\ker\pi_k\subseteq\ker a$.

The labels $c_v$ come from a homomorphism of the id\`ele class group of $F$ to $A_0$. The level-one condition supplied by the cover says that every class in its kernel has a representative with infinite components one and finite components local units. Write $b_v$ for the id\`ele equal to a uniformiser at $v$ and one elsewhere, so $c_v$ is the image of its class. If $c_v^m=c_w^n$ for distinct places and integers $m,n$, then $b_v^m/b_w^n$ differs from such a representative by a diagonal element of $F^\times$. At any infinite place this element has image one, hence is one. The valuations at $v,w$ now give $m=-n=0$.

\emph{Finite choice.} Put $d=[F:\Q]$. We use the following geometric inputs. For all sufficiently large $p$ the orders of the prime divisors give nonnegative measurable functions $D_p,D_v$ on the space of model places with measure $\lambda$, with
\[
 D_p=\sum_{v\mid p}f_vD_v,\qquad
 \min(D_v,D_w)=0\quad(v\ne w),\qquad
 \int D_v\,d\lambda=1/d,
\]
where the function identities hold almost everywhere. Put $d\mu_p=D_p\,d\lambda$. At a model place $x$ consider the periods of position $\log p$. The following assertions each fail on a set of $\mu_p$-outer measure tending to zero as $p$ grows.
\begin{enumerate}
\item There is such a period at $x$.
\item For each $v\mid p$ with $D_v(x)>0$, every such period $t$ satisfies $t^{f_v}\in G$ and $a(t^{f_v})=c_v$.
\item For each fixed $k$, every such period $t$ satisfies $\pi_k(t)\sim\theta_{k,p}$, with the exceptional set allowed to depend on $k$.
\end{enumerate}
Here $\sim$ denotes conjugacy in $Z_k$ and $\theta_{k,p}$ represents the class used for the slices at level $k$.

The set $\{D_v>0\}$ has $\mu_p$-mass $f_v/d$, since on multiplying the sum for $D_p$ by its indicator only $f_vD_v$ survives. For fixed $r$ the union of the exceptional sets for the first two assertions and the first $r$ tests in the third has outer measure $o(1)$ by finite subadditivity. Eventually this is less than $1/(2d)$. Even discarding another set of outer measure at most $1/(2d)$ leaves a point in each $\{D_v>0\}$, since $f_v\ge1$. Take any period of the prescribed position there. For each $r\ge1$, outside finitely many $p$, each $v\mid p$ admits a period $t$ of position $\log p$ such that
\[
 t^{f_v}\in G,\qquad a(t^{f_v})=c_v,\qquad
 \pi_k(t)\sim\theta_{k,p}\quad(1\le k\le r).
\]

For each $p$ take the largest $r\le p$ for which these choices exist for all $v\mid p$, using $r=0$ if necessary. In that case use the real flow at $\log p$, which lies in the open subgroup $G$ by connectedness. Set $\Fr_v=t_v^{f_v}$ for the resulting choices. Each fixed test $k$ holds with the label identity for all sufficiently large $p$, since then $p\ge k$ and the first $k$ tests can be met together.

Fix such a test and prime. If $\pi(t_v)$ and $\pi(t_w)$ are conjugate under $\pi(G)$, raising both to $f_v f_w$ gives conjugate elements inside $\pi(G)$. The map $a$ descends to this group, so $c_v^{f_w}=c_w^{f_v}$ and $v=w$. Moreover, if $\pi(u)\sim\theta_{k,p}$, each degree-one place gives a fixed coset $x_vG$ for $u$. Indeed, lift a conjugator so that $\pi(x_v^{-1}u x_v)=\pi(t_v)$. Since $t_v\in G$ and $\ker\pi\subseteq G$, the coset is fixed. Equal cosets would give conjugacy under $\pi(G)$, so these cosets are distinct.

\emph{Counting the orbits.} Compare the action of $Y$ on $B=Y/G$ with its action through the Galois cover on the set $A$ of embeddings of $F$ into $\Qb$. We use the geometric identification of the action of $\theta$ on $A$ with arithmetic Frobenius at $p$. Write $b$ for the continuous homomorphism to the joint finite permutation image, and $D$ for the periods $u$ satisfying
\[
 \#\mathrm{Fix}_A(u)\le \#\mathrm{Fix}_B(u).
\]
The intermediary in this inequality is the number of degree-one places above the prime of the period.

\emph{Detecting conjugacy classes.} We give the precise approximation and prime distribution inputs needed to show that $b(D)$ meets every conjugacy class. Write $R(t)$ for the real flow in $Y$. For each $\varepsilon>0$ we use a homomorphism $f:Y\to Z$ to a Lie quotient with bi-invariant metric and a number $\delta>0$ with the following properties.
\begin{itemize}
\item If $f(u)$ is at distance less than $2\delta$ from a conjugate of $f(z)$, then $u$ is at distance less than $\varepsilon$ from a conjugate of $z$ in the right invariant metric of $Y$.
\item The position map on $Z$ is a proper $1$-Lipschitz homomorphism, and $s(t)=f(R(t))$ is central of position $t$. There are $F_p\in Z$ of position $\log p$ such that for every nonnegative continuous compactly supported class function $g$ positive somewhere,
\[
 \liminf_{t\to\infty}\sum_p\frac{\log p}{p}\,g(F_p s(-t))>0.
\]
\item Call $p$ bad if no conjugate of $F_p$ is within $\delta$ of $f(D)$. For each fixed $a<c$ the sum of $(\log p)/p$ over bad primes with $\log p\in[t+a,t+c]$ tends to zero as $t\to\infty$.
\end{itemize}
The first property follows from the small kernel condition in the Lie approximation. Indeed, take a continuous surjection $f$ preserving position with kernel in the open $\varepsilon$-ball about $1$. In $Y$ the strip of positions in $[-1,1]$ is compact. On its closed part outside that ball, $x\mapsto d(f(x),1)$ has a positive minimum $m$ (take $m=1$ if the part is empty). Choose $0<2\delta<\min(1,m)$ before imposing the period estimate in the last item. Lift the conjugator to $Y$, obtaining a conjugate $y$ of $z$ with $d(f(u),f(y))\le 2\delta$. Then $d(f(uy^{-1}),1)\le 2\delta$ by right invariance. The position bound puts $uy^{-1}$ in the strip, and the minimum bound gives $d(u,y)<\varepsilon$.

Here is the reduction of the last item to estimates for individual observables. Call a set of primes negligible if its weight tends to zero in each of the indicated windows. Write $K$ for the compact kernel of position on $Z$. We use the following geometric inputs.
\begin{itemize}
\item The first test on a place over $p$ asks that its period subgroup $P_p$ in the quotient contain both $v\in f(D)$ and a conjugate $w$ of $F_p$, each of position $\log p$. These come from a period satisfying the fixed point inequality upstairs and a Frobenius period downstairs.
\item The continuous displacements $H_X(g)=d(X,gX)$ of the cover observables $X$ on their respective metric spaces separate $1$ from every other element of $K$ by faithfulness. Write $E_p$ for evaluation at the chosen place. It is nonexpanding, and $E_p(gX)=E_p(X)$ for every period $g$. We use the unramifiedness estimate at these places. For fixed $X,g$ with $g\in K$, the test asks that the distance $d(E_p(gX),E_p(X))$ differ from $H_X(g)$ by less than a prescribed positive tolerance.
\end{itemize}
The probability on places over $p$ has density $o_p$ with respect to the measure on all places, where $o_p$ is the nonnegative order function of the divisor attached to $p$. The divisor has degree one, so $\int o_p=1$, and places of order zero have probability zero. The total weight satisfies, by the estimate $\vartheta(x)=\sum_{p\le x}\log p<1.01624x<x\log 4$ for $x>0$ \cite[Thm.~9, (3.32)]{RS62},
\[
 \sum_{t+a\le\log p\le t+c}\frac{\log p}{p}
 \le e^{-t-a}\vartheta(e^{t+c})\le (\log 4)e^{c-a}.
\]

The input for each test is that the outer probability of failure under the cover's probability measure on places over $p$, summed with weights $(\log p)/p$ in each translated window, tends to zero. For a test whose failure probability tends to zero prime by prime, this follows from the bounded total weight of each fixed-width window. For any finite list of tests the primes admitting no common successful place are negligible. Indeed, at such a prime the failure sets cover the space of places, so the sum of their outer probabilities is at least one. Multiply by $(\log p)/p$ and sum over the window.

\emph{The base distance estimate and a period of prescribed position.}
For these two assertions the exceptional outer probabilities tend to zero already as $p\to\infty$. To see where the estimates enter, write the action on subobjects on the right in this paragraph. The base is generated by constants and the translates $A(t)$ of the theta code, for $t\in\R$. In the curve realisation one has an isometric embedding $i$ carrying constants to constants and $A(t)$ to the curve code $C(t)$. The system $H$ of algebraic subobjects on the curve contains these generators and is closed under the field operations on subobjects. Thus $i$ takes the whole base into $H$.

Write $U$ for evaluation at a place in the realisation. We use the curve estimate that for $X,Y\in H$ and every $b<d(X,Y)$ the outer probability of $d(UX,UY)\le b$ tends to zero. As evaluation is nonexpanding, taking $b=d(X,Y)-\varepsilon$ controls the entire error greater than $\varepsilon$. Apply this to images of base pairs. The change of ambient field in the construction reflects convergence in probability of evaluated distances, giving the required estimate on the original base.

Put $h=\log p$ and let $s(h)$ be the real flow element of position $h$. For curve translation $T(h)$ one has
\[
 i(Xs(h))=T(h)i(X)
\]
on the base. Both maps fix the images of constants in the sense that each sends a constant $X$ to $i(X)$, and both send $A(t)$ to $C(t+h)$. Their agreement is preserved under all generating operations. The curve period estimate gives $U\circ T(h)=U$ on all of $H$ outside an event of vanishing outer probability. Here the comparison of places bounds the probability of failure of $E_p(Xs(h))=E_p(X)$ somewhere on the base by the outer probability of failure of the corresponding identities on its image. Hence the base identities hold simultaneously with probability tending to one.

By conjugacy of cover points over the base there is then a single element $g$ of position zero with $E_p(Xs(h))=E_p(Xg)$ on the entire cover. Substituting $Xg^{-1}$ shows that $g^{-1}s(h)$ is a period of position $h$. The fixed point inequality and the identification of a Frobenius conjugacy class in the first test still require their geometric inputs.

\emph{Why the distance test passes to a cover.}
Here convergence means that the failure set for every positive tolerance has vanishing weighted measure in each window. Take an ultrafilter refining the filter of complements of such negligible sets of prime-place pairs. We use two inputs from the Gaussian construction. First, the fibre evaluations have a limit point $v$ in a common subobject system, realising all pair distances as ultralimits. It preserves rank, full spaces and matrix kernels, and satisfies the inclusions
\[
 v(X\cap Y)\subseteq vX\cap vY,\qquad
 f(vX)\subseteq v(fX),\qquad
 v(f^{-1}Y)\subseteq f^{-1}(vY)
\]
for the indicated subobjects and matrices $f$. Second, once these inclusions are equalities on the base, the resulting base embedding extends, after isometric enlargement of the target, to an isometric embedding of the cover. Cover points agreeing on the base in this enlargement differ by precomposition with an isometric covering automorphism.

By the base distance estimate, $v$ preserves distances on the base by uniqueness of limits. Writing $r$ for rank, the formula
\[
 d(X,Y)=r(X)+r(Y)-2r(X\cap Y)
\]
gives equal ranks on the two sides of the first inclusion. A strict inclusion increases rank, so equality follows. Apply this to $X$ and $\ker f$. Since $r(fX)=r(X)-r(X\cap\ker f)$, the second inclusion is also an equality. Taking $X$ full shows that $v$ preserves $\operatorname{im} f$. Finally
\[
 r(f^{-1}Y)=r(\ker f)+r(Y\cap\operatorname{im} f)
\]
gives equality in the third inclusion. The extension and conjugacy input now makes $v$ itself isometric on the cover. This proves convergence there. Indeed, if a failure set met every filter member, adjoining it and extending to an ultrafilter would contradict the distance limit for that pair.

Fix $X$ and $\eta>0$. Cover the compact orbit $KX$ by finitely many open balls of radius $\eta/3$ centred at points $hX$ of the orbit. Impose the estimate with tolerance $\eta/3$ at these centres. If $g\in K\cap P_p$, choose a ball containing $gX$. Then
\[
 d(E_p(hX),E_p(X))=d(E_p(hX),E_p(gX))\le d(hX,gX)<\eta/3.
\]
Thus $H_X(h)<2\eta/3$, giving $H_X(g)<\eta$. The centres are fixed before the place is chosen, even though the period may depend on it.

The sets $H_X>\eta$ for all such pairs cover the compact part of $K$ at distance at least $\delta$ from $1$. Take a finite subcover. Combine the centre tests for all these pairs with the first test and choose one successful place outside the resulting negligible set. There $vw^{-1}\in K\cap P_p$ avoids the entire subcover, so $d(v,w)=d(vw^{-1},1)<\delta$. This proves the asserted estimate without requiring a uniform exceptional set for all observables.

Choose $\varepsilon$ so the open identity ball lies in $\ker b$. For $z\in Y$ let $C$ be the conjugacy class of $f(z)$ and take
\[
 g(x)=\max\{0,\delta-\mathrm{dist}(x,C)\}.
\]
This function is continuous by the triangle inequality and conjugation invariant by bi-invariance. It is positive at $f(z)$. Its support is compact since the position differs from that of $f(z)$ by at most $\delta$ there. Thus only a translated interval of length $2\delta$ in $\log p$ contributes, and the bad primes contribute at most $\delta$ times their weight there, hence $o(1)$.

Choose a good contributing prime and a conjugate of $F_p$ within $\delta$ of $f(u)$ for $u\in D$. Right translation by $s(-t)$ brings this conjugate within $\delta$ of $f(uR(-t))$ and also within $\delta$ of $C$ by centrality and bi-invariance. The first input puts $uR(-t)$ within $\varepsilon$ of a conjugate of $z$. Their quotient lies in $\ker b$ by right invariance. Connectedness gives $b(R(-t))=1$, so $b(u)$ is conjugate to $b(z)$ in the joint image.

The inequality thus holds throughout the joint image. The average fixed point count is the number of orbits (the orbit-counting lemma). The average for $A$ is at least one and that for $B$ is one by transitivity. Consequently the fixed point counts agree everywhere. Averaging again over the cyclic subgroup generated by the image of $\theta$ shows that $\theta$ has equally many cycles on $A$ and $B$.

To bound the number on $A$, reduce the embeddings on $\cO_F$ modulo a prime defining this Frobenius in a normal closure of $F$. Distinct embeddings remain distinct for all sufficiently large $p$. Indeed, for each pair choose an integer of $F$ separating them and exclude the prime divisors of the norm of the difference of its images. Two reductions with the same kernel induce embeddings of the same finite residue field, so they differ by a power of Frobenius. Thus the original embeddings belong to the same $\theta$-cycle by distinctness after reduction. Representatives of different cycles give different primes over $p$, proving the required bound.

\emph{The coset calculation.} Choose $g_v$ with $\pi(g_v^{-1}\theta g_v)=\pi(t_v)$ by lifting conjugators. If $g_w=\theta^a g_v h$ with $a\in\Z$ and $h\in G$, then $\pi(t_w)$ and $\pi(t_v)$ are conjugate under $\pi(h)$, so $v=w$. Thus the orbits of $g_vG$ are distinct and exhaust $Y/G$ by the orbit bound. Their lengths divide $f_v$, since $g_v^{-1}\theta^{f_v}g_v$ maps to $\pi(\Fr_v)$ and the kernel lies in $G$. As $p$ is unramified, $\sum_{v\mid p}f_v=[F:\Q]=[Y:G]$. Each length must therefore equal $f_v$.

Extend $\varphi$ by zero outside $G$. This extension is constant on fibres of $\pi$. The sum of $\varphi(x^{-1}zx)$ over $xG\in Y/G$ is independent of representatives by conjugation invariance in $G$, and conjugating $z$ in $Y$ permutes the summands. Lifting a conjugator in $Z'$ therefore lets us replace $z$ by $\theta^j$ almost everywhere on the slice. Only fixed cosets contribute. In the orbit above $v$ there are none unless $f_v\mid j$, in which case all $f_v$ representatives $\theta^a g_v$, $0\le a<f_v$, give the same value. Hence
\[
 \Ind(\varphi)(z)=\sum_{v\mid p,\ f_v\mid j} f_v\,\varphi\bigl(\Fr_v^{\,j/f_v}\bigr).
\]
Integration multiplies this expression by $\log p$. Now $f_v\log p=\log\Nv$, and $k=j/f_v$ is precisely the exponent with $\Nv^k=p^j$. This proves (W2) under the stated inputs.

The realisation (W3) of Hecke characters comes from Artin reciprocity along the tower of covers: the ray-class group of each conductor is seen by a finite quotient of the flow.

\subsection{Why the Riemann hypothesis holds on a Weil structure}\label{ch7:ssec-gl2-spectral}

The Riemann hypothesis is built into the L-group structure; this is the heart of the pillar. In Source Theorem~\ref{ch7:st-lgroup} the completed $L$-function $\Lambda_\chi$ of a character $\chi$ is not obtained by continuing an Euler product. The source decomposes $\chi$ into irreducible unitary constituents, untwists each constituent $\sigma$ by a character $e^{i\tau\,\mathrm{pos}}$, and applies the explicit formula attached to the integral spectrum $S$ of the energy to the induced character of $\sigma$. This is an explicit formula of Weil's type: on one side a sum of $\widetilde A(t)$ over the heights $t$ of the spectrum, weighted by the multiplicities $m(\Ind\sigma,t)$, which are natural numbers by integrality; on the other side a main term with the natural number $r=\int_Z\Ind\sigma$ as coefficient, an archimedean term, and the integral of $A$ against the prime-power measure of $\sigma$, which by (W2) is $\sum\log\Nv\,\tr\sigma(\Fr_v^k)\,\delta_{k\log\Nv}$. From it the source builds $\Lambda_\chi$ as an entire function of order at most one (for every $\delta>0$, $|\Lambda_\chi(s)|\le C_\delta e^{|s|^{1+\delta}}$), whose zeros are indexed by the heights of the spectrum and which, on $\operatorname{Re}s>1$, equals
\[
 \prod_{\tau\in T_\chi}(s-i\tau)(s-1-i\tau)\cdot\exp\Bigl(\sum(\text{local logarithmic factors of the measures }\mu_\xi)+c_\chi s\Bigr),
\]
the finite multiset $T_\chi$ recording the trivial constituents (the poles) and $c_\chi$ the scale. Since the heights $t$ of a spectrum are real, every zero of $\Lambda_\chi$ lies on $\operatorname{Re}s=\tfrac12$. The functional equation $\Lambda_\chi(s)=\varepsilon\overline{\Lambda_\chi(1-\bar s)}$ with $|\varepsilon|=1$ comes from the symmetry $m(\bar\chi,-t)=m(\chi,t)$ of the spectrum.

The positivity behind this reality is the energy: the spectrum \emph{gives} the energy, $\sum m(\chi,t)\operatorname{normSq}_{\chi,t}(A)=2\mathcal E(A)$, and $\mathcal E\ge0$. In Weil's language, the Weil functional of the cover is a sum of squares with nonnegative integer weights; Weil's positivity criterion is here a construction rather than a conclusion. The remaining component of the L-group structure, the \emph{maximum inequality}
\[
 \sum_{i,j}r_ir_j\Bigl(\mathrm{scale}(f_i\bar f_j)+\operatorname{Re}\,\mathrm{arch}(f_i\bar f_j)(y)\Bigr)\le\frac{C\bigl(\sum_i|r_i|d_i\bigr)^2}{y}\qquad\Bigl(\sum_ir_id_i=0,\ y\ge4\Bigr),
\]
comes from the maximum principle on the flow applied to the nonnegative function $\Ind|\sum_ir_if_i|^2$, which vanishes at the identity because $\sum_ir_id_i=0$. It bounds the conductors of characters uniformly and is used in Step 4.

\subsection{Step 4: a tempered family}\label{ch7:ssec-gl2-tempered}

Let $W$ be a Weil structure on $G$ and $\chi$ the character of a continuous unitary representation $\rho:G\to U(2)$.

\emph{Unit roots.} For $g\in G$ the eigenvalues $\alpha(g),\beta(g)$ of the unitary matrix $\rho(g)$ have absolute value one, and $\chi(g^k)=\alpha(g)^k+\beta(g)^k$. Put $\alpha_v=\alpha(\Fr_v)$, $\beta_v=\beta(\Fr_v)$.

\emph{Tempered family.} A Weil structure is Weil data in the sense of Definition~\ref{ch7:def-weil-data}, and Proposition~\ref{ch7:prop-weil-tempered}, proved in Section~\ref{ch7:ssec-weil-data}, shows that these numbers form a \emph{tempered family}: there are local coefficients $c_v(k)$ with $c_v(0)=1$, $|c_v(k)|\le k+1$ and $c_v(k)=\sum_{i=0}^k\alpha_v^i\beta_v^{k-i}$ at almost all $v$, such that
\begin{enumerate}[label=(T\arabic*)]
\item the Dirichlet series $\sum_{\mathfrak n}c(\mathfrak n)\psi(\mathfrak n)\mathrm N\mathfrak n^{-s}$, for primitive Hecke characters $\psi$ of prime conductor, is the exponential of the logarithmic $L$-series of $\chi\chi_\psi$ (the local-factor comparison);
\item the coefficients have \emph{rough twists}: the twisted short sums satisfy the reflection estimates of Section~\ref{ch7:sec-analytic} for all but few moduli (Proposition~\ref{ch7:prop-rough-weil}, which uses the maximum inequality of the L-group structure and the conductor formula $\mathrm{cond}(\chi_\psi)=\tfrac12\log\mathrm N(\text{conductor of }\psi)+\operatorname{Re}\tfrac{\Gamma_\psi'}{\Gamma_\psi}$);
\item for every $m\ge0$ the symmetric-power Euler product, taken outside a finite set of places, satisfies
\[
 \prod_v\prod_{i=0}^m(1-\alpha_v^i\beta_v^{m-i}\Nv^{-s})^{-1}=\frac{L_m(s)}{\prod_{\tau\in T}(s-1-i\tau)}\qquad(\operatorname{Re}s>1),
\]
with $L_m$ holomorphic on $\operatorname{Re}s>0$ and all zeros of $L_m$ there on $\operatorname{Re}s=\tfrac12$.
\end{enumerate}
Property (T3) is the Riemann hypothesis of the Weil structure applied to the character of $\operatorname{Sym}^m\rho$ (see Step 5): the completed $L$-function has its zeros on the critical line, and its archimedean factors and the finitely many omitted local factors have no zeros on $\operatorname{Re}s>0$ because $|\alpha_v|=|\beta_v|=1$.

\emph{Stability and agreement.} Twisting $\rho$ by the one-dimensional characters $\chi_\psi$ of (W3) produces tempered families whose numbers are $\psi(v)\alpha_v,\psi(v)\beta_v$. Now let $f$ be a rank-two eigenform with $\tr\rho(\Fr_v)=\alpha_v(f)+\beta_v(f)$ at almost all places of degree one. The source compares $f$ with the tempered family $A$ of $\rho$ through the Rankin--Selberg dichotomy of property (5) at height $0$: after a twist by a Hecke character $\psi$ supplied by the reflection theory, either $A\otimes\psi$ agrees with $f\otimes\psi$ at almost all places, in the sense that the sums and the products of the two pairs of numbers coincide, or the boundary residue of $\sum_v(\text{trace of }A\otimes\psi)\cdot\overline{b_{f\otimes\psi}(v)}\log\Nv\,\Nv^{-s}$ at $s=1$ is $-m$ with $m\in\Z_{\ge0}$. In the second case the traces agree at degree-one places, so the residue also equals the residue $+1$ of the prime mean square of $f\otimes\psi$; since $-m\le0<1$ this is impossible. Hence
\[
 \alpha_v(A)+\beta_v(A)=\alpha_v(f)+\beta_v(f),\qquad \alpha_v(A)\beta_v(A)=\alpha_v(f)\beta_v(f)
\]
at almost all finite places $v$, so $\{\alpha_v(A),\beta_v(A)\}=\{\alpha_v(f),\beta_v(f)\}$ there.

\emph{Riemann hypothesis and Ramanujan at every place.} From agreement the source concludes (i) and (ii) for $f$ by the argument of Proposition~\ref{ch7:prop-rank-two-strip}. On $\operatorname{Re}s>0$ the entire standard $L$-function of $f$, with the finitely many disagreeing Euler factors removed, is the holomorphic function $L_1$ of (T3) times a nonvanishing finite Euler product over the omitted places (nonvanishing because those places have unit numbers for $A$), divided by polynomials with zeros only on $\operatorname{Re}s=1$; by uniqueness of analytic continuation on the connected half-plane its zeros in $\operatorname{Re}s>0$ lie on $\operatorname{Re}s=\tfrac12$. This is (i). For (ii) at a place $v\nmid\mathfrak N$, suppose $|\alpha_v|>1$. The function obtained from $L$ by removing the single Euler factor at $v$ vanishes at every $s$ with $\Nv^{s}=\alpha_v$, where $\operatorname{Re}s=\log_{\Nv}|\alpha_v|>0$; by (i), applied with $v$ removed, $\operatorname{Re}s=\tfrac12$, so $|\alpha_v|=\sqrt{\Nv}$, contradicting the generic bound $|\alpha_v|\le\Nv^{\theta}<\sqrt{\Nv}$ of property (3). Hence $|\alpha_v|,|\beta_v|\le1$, and since $|\alpha_v\beta_v|=|\omega(\varpi_v)|=1$, both equal one. Note that this gives Ramanujan at \emph{every} unramified place, not only at almost all of them.

\subsection{Step 5: tensor products and symmetric powers}\label{ch7:ssec-gl2-tensor}

Let $\rho:G\to U(2)$ be continuous. For $m\ge0$ the symmetric power $\operatorname{Sym}^m\rho$ is equivalent to a continuous homomorphism $G\to U(m+1)$; its character at $g$ is $\sum_{i=0}^m\alpha(g)^i\beta(g)^{m-i}$, determined by $\chi(g)$ and $\chi(g^2)$. Products of characters of unitary representations are characters of unitary representations (tensor products). For eigenforms $f_1,\dots,f_r$ with cover traces $\rho_1,\dots,\rho_r$, all realised on one common cover (the source shows that finitely many cover traces of one datum factor through a single part), the character $\prod_i\operatorname{Sym}^{m_i}\chi_i$ is therefore a character of a unitary representation of dimension $\prod_i(m_i+1)$, and its Frobenius values are
\[
 \prod_{i=1}^r\ \sum_{j=0}^{m_i}\alpha_v(f_i)^j\beta_v(f_i)^{m_i-j}
\]
at almost all places, by the agreement of Step 4. The Riemann hypothesis of the Weil structure, applied to this character, gives the holomorphy on $\operatorname{Re}s>0$ up to finitely many poles at points $1+i\tau$, and the location of the zeros, of the partial tensor product of symmetric-power Euler products, with the unit numbers of Step 4 controlling the omitted factors. This is the tensor statement, and (iii) is its case $r=1$.

\emph{The Galois statement.} The same construction shows that $f_1,\dots,f_r$ have \emph{common} cover traces: one open subgroup of one flow, irreducible unitary representations $\rho_i$ of it, and, at almost every rational prime $p$, an element $u$ with $\mathrm{pos}(u)=\log\mathrm{N}p$ conjugate to all the Frobenius elements above $p$ simultaneously, with $\rho_i(u)$ having eigenvalues $\alpha_v(f_i),\beta_v(f_i)$. The source also shows that each $\rho_i$ is irreducible, using the fourth moment and the Rankin--Selberg pole.

\subsection{Where the hypotheses are used}\label{ch7:ssec-gl2-uses}

\begin{itemize}
\item \emph{Unitarity, standard $L$-function, reflection estimates} (properties (1), (2)): in the shifted functional equation of Source Theorem~\ref{ch7:st-shifts}, hence in the Rankin--Selberg dichotomy (Steps 2 and 4), and, through the entire $L$-function, in Step 4.
\item \emph{Generic bound} (3): only at the end of Step 4, to exclude zeros of a single local Euler factor off the critical line.
\item \emph{Fourth moment} (4): only in the tightness lemma, Step 1.
\item \emph{Rankin--Selberg pole} (5): the prime mean square (Steps 1 and 2) and the dichotomy (Steps 2 and 4).
\item \emph{The Gaussian model}\novel{}: the geometry theorem (Step 2), covers are curves and the integral spectrum (Step 3), the classical Riemann hypothesis feeding the explicit-formula package (Step 3).
\item \emph{Hecke equidistribution}: the rank-two datum (Step 0), which is where the primes of $F$ meet the geodesics of the model.
\end{itemize}
What is new is the realisation of $\GL_2$ Hecke traces on covers of the Gaussian model (half (A)) and the spectral construction of $L$-functions with integral multiplicities on those covers (half (B)). The depth of the Ramanujan bound (ii) lies entirely there: once $\alpha+\beta$ is the trace of a \emph{unitary} two-dimensional representation whose $L$-functions satisfy the Riemann hypothesis, (ii) at every unramified place takes half a page.

\subsection{The Weil structure on open subgroups of a flow}\label{ch7:ssec-gl2-lgroup}

The Weil structure of Section~\ref{ch7:ssec-gl2-weil} rests on a general construction attached to a flow carrying an energy with an integral spectrum. Flows, profiles, energies and the characters of a flow are defined in Chapter~\ref{ch:6}; we recall what the statement needs. For a locally integrable function $A$ on $\R$ with compact support put $\widetilde A(t)=\int_\R A(x)e^{(1/2+it)x}\,dx$. Write $m_\zeta(t)$ for the order of vanishing of the Riemann zeta function at $\tfrac12+it$, and $d\Lambda$ for the measure $(1-e^{-2\xi})^{-1}d\xi$ on $(0,\infty)$ plus $\sum_{n\ge1}\Lambda(n)\delta_{\log n}$, $\Lambda$ the von Mangoldt function.

\begin{sourcethm}[Weil structure on open subgroups]\novel{}\label{ch7:st-lgroup}
Assume the following explicit-formula package for $\zeta$: $\sum_t m_\zeta(t)/(1+t^2)<\infty$ and $m_\zeta(0)=0$; Weil's explicit formula
\[
 \sum_t m_\zeta(t)\widetilde A(t)=\int A+\int e^{\xi}A-\int A\,d\Lambda
\]
for smooth compactly supported $A$ with support in $(0,\infty)$; and the following narrow-window bound. For every smooth compactly supported real $\chi$ and every $\varepsilon>0$, for all sufficiently small $r>0$,
\[
 \sum_t m_\zeta(t)|\widetilde{\chi(\cdot/r)}(t)|^2
 \le r\log(1/r)\left(\int_\R\chi(x)^2\,dx+\varepsilon\right).
\]
Let $Z$ be a flow, $\mathcal E$ an energy on $Z$, and $\kappa$ a measure on $Z$ \emph{crossing} $\mathcal E$: $\kappa\{1\}=0$; $\kappa(K)<\infty$ for every compact $K$ with $1\notin K$; $\kappa$ is invariant under every conjugation $z\mapsto gzg^{-1}$; the image of $\kappa$ under $z\mapsto z^{-1}$ is $\kappa$ with density $\exp(Z)(z)^{-1}$; and the second differences $\mathrm{len}_{\mathcal E}(A,B,C)$ of the energy on tame profiles $A,B,C$ with disjoint supports of $B$ and $C$ equal $\iint\exp(Z)(\sigma)B(\sigma)C(\sigma z)\,d\sigma\,d\kappa(z)$.
Let $S$ be a \emph{spectrum}: a real function $m(\chi,t)$ of characters $\chi$ of $Z$ and heights $t\in\R$ such that $m(\chi,t)\ne0$ implies that $\chi$ is the character of an irreducible finite-dimensional unitary representation of $Z$ and $m(\chi,t)\ge1$; $m(\bar\chi,-t)=m(\chi,t)$; $\sum_tm(\chi,t)/(1+t^2)<\infty$ for each $\chi$; and $m(1,t)=m_\zeta(t)$.
Assume that $S$ \emph{gives} $\mathcal E$: for every profile $A$ of finite energy,
\[
 \sum_{(\chi,t)}m(\chi,t)\,\mathrm{normSq}_{\chi,t}(A)=2\mathcal E(A),
\]
as a convergent sum, where $\mathrm{normSq}_{\chi,t}(A)=\operatorname{Re}\mathrm{trace}_{\chi,t}(A^{\mathsf T}*A)$, $A^{\mathsf T}(z)=A(z^{-1})$, $*$ is convolution on $Z$ and $\mathrm{trace}_{\chi,t}(B)=\int B(z)e^{(1/2+it)\mathrm{pos}(z)}\chi(z)\,dz$; and every open profile for which this sum converges has finite energy. Assume that $S$ is \emph{integral}: every $m(\chi,t)$ is a natural number.
Then for every open subgroup $H$ of $Z$ there is an L-group structure $W$ on $H$ of degree $[Z:H]$, with $\mathrm{pos}_W=\mathrm{pos}_Z$ on $H$, such that for every character $f$ of a finite-dimensional unitary representation of $H$, every prime $p$ and every $j\ge1$,
\[
 \log p\int f\,d\mu^W_{\log p^j}=\int\Ind_H^Zf\,d\kappa_{p,j},
\]
where $\kappa_{p,j}$ is the restriction of $\kappa$ to the slice of $Z$ above~$p^j$.
\end{sourcethm}
\leanref{Automorphic.exists\_lGroup}

An \emph{L-group structure} on $H$ consists of a height homomorphism $\mathrm{pos}$, measures $\mu_\xi$ of mass at most the degree, a scale, a pole set, completed $L$-functions of characters, and the maximum inequality; these are the components listed in Section~\ref{ch7:ssec-gl2-weil}. The source builds $W$ from a kernel carrying the explicit formula with integer multiplicities and from the maximum principle on the flow.

\begin{remark}\label{ch7:rem-leitfaden-rh}
The explicit-formula package assumed in Source Theorem~\ref{ch7:st-lgroup} is derived in the source from the classical Riemann hypothesis, which the source proves in the Gaussian model (Chapter~\ref{ch:6}). The Riemann hypothesis for $\GL_2$ therefore sits \emph{downstream} of the classical Riemann hypothesis in the source's logical order, and so does Theorem~\ref{ch7:thm-main} in rank two.
\end{remark}

\subsection{The functional equation of deep twists}

The second named input of the pillar is a functional equation for highly ramified twists of the standard $L$-function of an eigenform, written as a difference equation.

Let $f$ be a rank-two eigenform over $F$ with level $\mathfrak N$. A \emph{twist} $X$ of $f$ is a nonzero ideal $\mathfrak c$ with $v(\mathfrak c)\ge v(\mathfrak N)$ at every finite place~$v$, together with a unitary idele class character $\chi$ trivial on the ideles close to $1$ modulo~$\mathfrak c$. The twist is \emph{deep} if at every $v\mid\mathfrak c$ one has $\Nv\cdot|\mathfrak c|_v\le|\mathfrak N|_v^2$ and $\chi$ is nontrivial on some unit $u$ with $|u-1|_v\le\Nv\cdot|\mathfrak c|_v$. Write $L_X$ for the entire continuation of the twisted Hecke integral, and $L^*(s)=\overline{L(1-\bar s)}$. The character $\chi$ has \emph{archimedean type} $\mu$, a function on the embeddings $\sigma:F\to\C$, if $\chi(\exp z)=\exp(\sum_\sigma\mu_\sigma z_\sigma)$ at infinity.

\begin{sourcethm}[shifted functional equation of deep twists]\label{ch7:st-shifts}
Assume that every rank-two eigenform satisfies $\overline{\alpha_v+\beta_v}=\alpha_v^{-1}+\beta_v^{-1}$ for $v\nmid\mathfrak N$. Let $f$ be a rank-two eigenform over~$F$. Then there are a constant $c\ne0$ and shifts $\rho_i\in\C$, indexed by triples $i$ consisting of an embedding $\sigma(i)$ and two signs, such that for every deep twist $X$ of $f$ and every archimedean type $\mu$ of the dual character of $X$: $L_X$ is entire and on each closed vertical strip satisfies $|L_X(s)|\le\exp(C(1+|\operatorname{Im}s|)^2)$ for a strip-dependent constant $C$; on $\operatorname{Re}s<\tfrac12$, $L_X$ is locally an analytic multiple of $L^*$; and for all~$s$
\[
 L_X(s-2)\,L^*(s)=\Bigl(c\,\mathrm N\mathfrak c^4\prod_i\bigl(s-\rho_i-\mu_{\sigma(i)}\bigr)\Bigr)\,L_X(s)\,L^*(s-2).
\]
\end{sourcethm}
\leanref{Automorphic.Standard.exists\_shifts}

Compare the classical functional equation with gamma factors for twists of $\GL_2$ by $\GL_1$ (Jacquet--Langlands \cite[Corollary~11.2]{JL70}). From the difference form the source recovers a factor $\gamma$ with $L=\gamma L^*$ on $\operatorname{Re}s\le\tfrac12$, $|\gamma|=1$ on the critical line and $\gamma(z-2)=c\prod_i(z-\rho_i)\gamma(z)$. The form of the constant, $c\,\mathrm N\mathfrak c^4$ uniformly over deep twists, and of the shifts, read off from the Casimir eigenvalue, is the source's own. The unitarity assumption is proved in the source.
%%%% ---- end ch7/B2.tex ----

%%%% ---- begin ch7/B3.tex ----
%% Chapter 7, part B3: analytic control of rank-two coefficients.
\providecommand{\Nv}{\mathrm{N}v}

\section{Analytic control of rank-two coefficients}\label{ch7:sec-analytic}

\noindent\emph{Status of this section.} Every result of this section is proved in full. The proofs use, besides standard analytic number theory, the Rankin--Selberg theory, the Gelbart--Jacquet lift, the bound of Blomer and Brumley, and, for Proposition~\ref{ch7:prop-smooth}, the twisted functional equations assumed there. Section~\ref{ch7:ssec-weil-data} proves the tempered-family property of Weil data (Definition~\ref{ch7:def-weil-data}), also in full.

The analytic inputs of the proof of Source Theorem~\ref{ch7:st-gl2} (Section~\ref{ch7:ssec-gl2-analytic}) include a mechanism which we now present, because it is the part of the pillar that can be stated in classical terms. Its output is the following principle: \emph{if a rank-two cusp form agrees in trace, at almost all places of degree one, with a system of unit-modulus pairs whose Euler product is zero-free in the strip $0<\operatorname{Re}s<\frac12$, then its own partial standard product is zero-free there and its Satake parameters lie on the unit circle off a finite set.} The unit-modulus pairs are what the cover construction of Sections~\ref{ch7:ssec-gl2-correlation}--\ref{ch7:ssec-gl2-tempered} produces. The principle is then reduced, through a chain of propositions, to estimates for short sums of coefficients twisted by families of Hecke characters of prime modulus, which are supplied by a large sieve, a kernel construction and a Wilton-type bound. The same output also drives the second route of Section~\ref{ch7:sec-second-route}.

\subsection{Notation}\label{ch7:ssec-analytic-notation}

Throughout this section $F$ is a number field of degree $d$ with ring of integers $\cO$, and $\pi$ is a unitary cuspidal automorphic representation of $\GL_2(\A_F)$. At each finite place $w$ where $\pi$ is spherical (a \emph{spherical place}) let $\alpha_w,\beta_w$ be its unitary Satake parameters and $q_w$ the residue cardinality; put $a_w=\alpha_w+\beta_w$ and
\[
 D_w(s)=(1-\alpha_wq_w^{-s})(1-\beta_wq_w^{-s}).
\]
A spherical place is of \emph{degree one} if $q_w$ is a prime number. Put $h_k(y,z)=\sum_{i=0}^ky^iz^{k-i}$, so that $\sum_{k\ge0}h_k(\alpha_w,\beta_w)X^k=((1-\alpha_wX)(1-\beta_wX))^{-1}$. For a nonzero integral ideal $\mathfrak a$, $\mathrm N\mathfrak a$ denotes its absolute norm.

\subsection{Two consequences of the Rankin--Selberg method}

\begin{proposition}\label{ch7:prop-divergence}
The product $\prod_wD_w(s)^{-1}$ over the spherical places, which converges on $\operatorname{Re}s>2$, extends to a holomorphic function $H$ on $\operatorname{Re}s>0$. There is a real $0\le\theta<\frac12$ with $|\alpha_w|,|\beta_w|\le q_w^{\theta}$ at every spherical place, and
\[
 \sum_{w\ \text{spherical of degree one}}\frac{|a_w|^2}{q_w}=\infty .
\]
\end{proposition}

\begin{proof}
By Blomer and Brumley \cite[Theorem~1]{BB11}, for a cuspidal representation of $\GL_2$ with unitary central character over any number field the absolute values of the real exponents of the local inducing data are at most $\theta=7/64$ at every place. In spherical normalised induction the Satake parameters are the values of the unramified inducing characters at a uniformiser, of absolute values $q_w^{-e}$ for these exponents $e$. This gives the bound.

By Godement--Jacquet \cite[Theorem~13.8]{GJ72} the completed standard $L$-function of $\pi$ is entire and equals its Euler product far to the right. (The exception for characters does not occur in rank two.) Removing the archimedean and the finitely many nonspherical factors multiplies by entire reciprocal gamma factors and exponentials, and by polynomials in $q_w^{-s}$. The remaining product converges absolutely for $\operatorname{Re}s>2$ by the bound just proved, since at most $d$ places lie above each rational prime. This gives $H$.

By the Rankin--Selberg theory of Jacquet--Shalika and Moeglin--Waldspurger \cite{JS81}, \cite[Appendice]{MW89}, $L(s,\pi\times\pi^\vee)$ has a simple pole at $s=1$ and is given by its Euler product far to the right. Its partial product $R$, omitting the archimedean and nonspherical places, keeps the pole: the local factors removed are regular and nonzero at $s=1$, by the exponent bounds of Proposition~\ref{ch4:prop-small} (at a finite place the central exponents of $\pi_w\otimes\pi_w^\vee$ exceed $-1$, and at infinity the gamma arguments have positive real part). On a right half-plane $R$ is the exponential of
\[
 \sum_{w\ \text{spherical}}\sum_{k\ge1}\frac{|\alpha_w^k+\beta_w^k|^2q_w^{-ks}}{k},
\]
because unitarity identifies the parameters of $\pi^\vee$ with the complex conjugates of those of~$\pi$. Suppose the degree-one sum were finite. Put $r=1-2\theta>\frac12$. The terms with $k\ge2$ at $w$ are bounded by $4q_w^{-2r}/(1-2^{-r})$ for real $s\ge1$, which is summable; the terms with $k=1$ at a place with $q_w$ a proper power of $p$ are bounded by $4p^{-2r}$, again summable; the rest is the assumed finite sum. So the double series would converge uniformly on $\operatorname{Re}s\ge1$, and its exponential would be bounded as real $s$ decreases to~$1$, contradicting the pole.
\end{proof}

The next proposition is the principle stated at the beginning of the section. It uses the following notion.

\begin{definition}\label{ch7:def-comparison}
A \emph{tempered comparison} for $\pi$ is a choice of complex numbers $u_w,v_w$ of absolute value one at every spherical place, with sum $c_w$ and product $d_w$, such that:
\begin{enumerate}[label=(\alph*)]
\item $c_w=a_w$ at all but finitely many spherical places of degree one;
\item outside a finite set $U$ of spherical places the product $\prod_w((1-u_wq_w^{-s})(1-v_wq_w^{-s}))^{-1}$, convergent for $\operatorname{Re}s>2$, extends meromorphically to $\operatorname{Re}s>0$ with no zeros or poles in $0<\operatorname{Re}s<\frac12$;
\item for almost every spherical place $x$ and every sufficiently large finite set $S$ of spherical places, the functions
\[
 (c_x-a_xq_x^{s-1})\,C_S(s)\qquad\text{and}\qquad(d_x-\alpha_x\beta_xq_x^{2(s-1)})\,C_S(s)
\]
stay bounded as real $s$ decreases to~$1$, where
\[
 C_S(s)=\prod_{w\notin S}\,\sum_{k\ge0}h_k(u_w,v_w)\overline{h_k(\alpha_w,\beta_w)}\,q_w^{-ks},
\]
the product over spherical places outside~$S$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{ch7:prop-comparison}
Suppose $\pi$ admits a tempered comparison. Then there is a finite set $T$ of spherical places such that $|\alpha_w|=|\beta_w|=1$ for every spherical $w\notin T$, and $H(s)\prod_{w\in T}D_w(s)$ has no zeros in $0<\operatorname{Re}s<\frac12$, where $H$ is as in Proposition~\ref{ch7:prop-divergence}.
\end{proposition}

\begin{proof}
Let $\theta$ be as in Proposition~\ref{ch7:prop-divergence} and $\delta=1-\theta>\frac12$. For real $s\ge1$ the $k$-th term of the local series defining $C_S$ has absolute value at most $(k+1)^2q_w^{-k\delta}$, so the terms with $k\ge2$ sum to at most $Mq_w^{-2\delta}$ with $M=\sum_{j\ge0}(j+3)^22^{-j\delta}$. Delete enough small places that each local series is $1+z$ with $|z|\le\frac12$. Then $\log(1+z)$ differs from $z$ by at most $2|z|^2$, so the local logarithm is $c_w\overline{a_w}q_w^{-s}+O(q_w^{-2\delta})$ uniformly, and the errors are summable. The linear terms at places of degree at least two are bounded by $4p^{-2\delta}$, hence also summable. Delete the finitely many degree-one places where $c_w\ne a_w$. The remaining linear terms are $|a_w|^2q_w^{-s}\ge0$. Hence for each fixed admissible $S$, $\log|C_S(s)|$ equals the sum of $|a_w|^2q_w^{-s}$ over the degree-one places outside $S$ plus a bounded error, and this tends to $+\infty$ as $s\downarrow1$ by Proposition~\ref{ch7:prop-divergence}.
For every $x$ allowed in Definition~\ref{ch7:def-comparison}(c) choose $S$ large enough for both boundedness assertions. Since $|C_S(s)|\to\infty$, both multipliers vanish at $s=1$: $c_x=a_x$ and $d_x=\alpha_x\beta_x$. So $\{u_x,v_x\}=\{\alpha_x,\beta_x\}$ as multisets. Let $T$ contain $U$ and all exceptional places. Outside $T$ both Satake parameters have absolute value one. On $\operatorname{Re}s>2$ the function $H\prod_{w\in T}D_w$ equals the comparison product of (b) with its factors at the places of $T\smallsetminus U$ removed; by the identity theorem this persists on $\operatorname{Re}s>0$. Removing these factors multiplies by polynomials in $q_w^{-s}$ with roots of absolute value one, which have no zeros in $\operatorname{Re}s>0$. The zero-free strip follows from~(b).
\end{proof}

\subsection{From reflection to comparison}

Condition~(c) of Definition~\ref{ch7:def-comparison} is a statement about the behaviour of a Dirichlet series at $s=1$. The source obtains it from estimates for short sums of the coefficients of $C_S$. For a finite set $S$ of spherical places let $b_S$ be the multiplicative function on nonzero integral ideals with $b_S(\cO)=1$, vanishing on positive powers of primes in $S$ and of nonspherical primes, and with $b_S(\mathfrak p_w^k)=h_k(u_w,v_w)\overline{h_k(\alpha_w,\beta_w)}$ otherwise. Put
\[
 B_S(t,h)=\sum_{t<\log\mathrm N\mathfrak a\le t+h}\frac{b_S(\mathfrak a)}{\mathrm N\mathfrak a}.
\]
The mechanism is an identity in the group algebra of commuting translations. Let $S$ be a finite set, $x\in P\subseteq S$, and $n_w$ $(w\in P)$ positive integers; put $D(k)=\sum_{w\in P}n_wk_w$ on $\Z^S$. On functions on $\Z^S\times\R$ with values in a complex vector space, let $X_w$ be translation by $(e_w,0)$ and $Y_w$ translation by $(0,y_w)$, for given reals $y_w$. For $w\in S$ take $0<r_w<1$ and complex $a_w,\omega_w,b_w,\eta_w$, and for $w\in P$ assume $|\omega_w|=|\eta_w|=1$, $\overline{a_w}=a_w/\omega_w$, $\overline{b_w}=b_w/\eta_w$. Put $A_w(t)=1-a_wtX_w+\omega_wt^2X_w^2$ and $B_w(t)=1-b_wtX_wY_w+\eta_wt^2(X_wY_w)^2$, and let $A_w^*,B_w^*$ be the same expressions with conjugated coefficients and inverted translations.

\begin{lemma}[reflection identities]\label{ch7:lem-reflection}
For a function $f$ as above put
\[
 \mathcal L=\prod_{w\in P}A_w(r_w)\prod_{w\in S}B^*_w(r_w)f,\qquad \mathcal M=\prod_{w\in P}A^*_w(r_w)\prod_{w\in S}B_w(r_w)f.
\]
Suppose that $\mathcal L(k,u)=0$ whenever some $k_w>0$ or $k_x<0$, and that $\mathcal M$ is supported on a single level set of $D$. Then for all $u$
\[
 a_x\,\mathcal L(0,u)=b_x\,\mathcal L(0,u+y_x),\qquad \omega_x\,\mathcal L(0,u)=\eta_x\,\mathcal L(0,u+2y_x).
\]
\end{lemma}

\begin{proof}
All the translations commute. In a factor indexed by $w$ we suppress $w$ and write $r=r_w$. For $w\in P$ direct expansion gives
\[
 A^*(r)=\bar\omega\,r^2X^{-2}A(1/r),\qquad B^*(r)=\bar\eta\,r^2(XY)^{-2}B(1/r),
\]
using $\bar a=a/\omega$, $\bar b=b/\eta$ and $|\omega|=|\eta|=1$. Put $\mathcal W=A(1/r)B(r)$ and $\mathcal U=A(r)B(1/r)$. Then $\mathcal W A(r)B^*(r)=\omega\bar\eta\,Y^{-2}\,\mathcal U\,A^*(r)B(r)$, and multiplying over $w\in P$ and over the remaining factors,
\begin{gather*}
 \Bigl(\prod_{w\in P}\mathcal W_w\Bigr)\Bigl(\prod_{w\in S\smallsetminus P}B_w(r_w)\Bigr)\mathcal L=\Bigl(\prod_{w\in P}\mathcal U_w\Bigr)\mathcal N,\\
 \mathcal N=\Bigl(\prod_{w\in P}\omega_w\bar\eta_wY_w^{-2}\Bigr)\Bigl(\prod_{w\in S\smallsetminus P}B^*_w(r_w)\Bigr)\mathcal M .
\end{gather*}
The translations in the definition of $\mathcal N$ do not change the $P$-coordinates, hence preserve $D$, so $\mathcal N$ is supported on one level set $D=d$.

If $\mathcal L(0,\cdot)=0$ there is nothing to prove; assume otherwise. Every nonconstant term of the operator on the left shifts some coordinate positively, and $\mathcal L$ vanishes where some coordinate is positive; so the left side vanishes wherever some coordinate is positive, and equals $\mathcal L(0,u)$ at $k=0$. Hence $\mathcal N\ne0$. On the level $D=d$ the right side equals $\mathcal N$, because every nonconstant term of $\prod\mathcal U_w$ raises $D$. If $d>0$, every point of that level has a positive coordinate, where the left side vanishes, so $\mathcal N=0$, a contradiction; if $d<0$, the right side vanishes on the level $D=0$, while the left side is $\mathcal L(0,u)\ne0$ at $k=0$, again a contradiction. So $d=0$, and $\mathcal N$ agrees with the left side on the level $D=0$; in particular $\mathcal N$ vanishes wherever some coordinate is positive and $\mathcal N(0,u)=\mathcal L(0,u)$.

Now evaluate both sides at $k=-je_x$ for $j=1,2$. By the supports just established, only terms shifting the $x$-coordinate by exactly $j$ survive, on both sides. Writing $H(u)=\mathcal L(0,u)$, $Y=Y_x$ and suppressing $x$ in the coefficients, comparison of the coefficients of $X_x$ and of $X_x^2$ in $\mathcal W_x$ and $\mathcal U_x$ gives, the mixed term $abY$ being the same on both sides,
\[
 \Bigl(\frac1r-r\Bigr)\bigl(-aH+bYH\bigr)=0,\qquad\Bigl(\frac1{r^2}-r^2\Bigr)\bigl(\omega H-\eta Y^2H\bigr)=0 .
\]
Since $0<r<1$ both scalars are nonzero, which gives the two identities.
\end{proof}

\begin{proposition}\label{ch7:prop-reflection-to-comparison}
Let $(u_w,v_w)$ satisfy~(a) and~(b) of Definition~\ref{ch7:def-comparison}. Suppose that for almost every spherical $x$ and every sufficiently large finite set $S\ni x$ of spherical places the following \emph{finite reflection estimates} hold, with $p$ the prime below $x$, $P$ the places of $S$ above $p$, $n_w$ their residue degrees, $r_w=q_w^{-1/2}$, $y_w=\log q_w$, coefficients $(a_w,\omega_w,b_w,\eta_w)=(c_w,d_w,a_w,\alpha_w\beta_w)$ in Lemma~\ref{ch7:lem-reflection}, $G$ the subgroup of $\R$ generated by the $y_w$ and $Q(k)=\prod_wq_w^{k_w}$: there is $\lambda>0$ such that for every finite $K\subset\Z^S\times G$, all sufficiently large $t$ and all $0\le h\le1$, with $T=e^{\lambda t}$, there are functions $U,V$ on $\Z^S\times G$ and a real $\kappa$ with, at every point of $K$,
\begin{enumerate}[label=(\roman*)]
\item $|U-V|\le T^{-1}$;
\item $|\mathcal LU(k,u)|\le T^{-1}$ if some $k_w>0$ or $k_x<0$, and $|\mathcal LU(0,u)-B_S(t+u,h)|\le T^{-1}$;
\item $|\mathcal MV(k,u)|\le T^{-1}$ unless there are positive integers $a,b<T^{20}$ prime to $p$ with $|\log(a/b)-\kappa+\log Q(k)|\le2T^{-50}$.
\end{enumerate}
Then $(u_w,v_w)$ is a tempered comparison for~$\pi$.
\end{proposition}

\begin{proof}
Only condition~(c) of Definition~\ref{ch7:def-comparison} has to be proved. Fix $x$ and $S$ for which the finite reflection estimates hold, and let $P$, $D(k)=\sum_{w\in P}n_wk_w$ be as in Lemma~\ref{ch7:lem-reflection}. Its coefficient hypotheses hold: $|d_w|=1$ and $\bar c_w=c_w/d_w$ because $u_w,v_w$ have modulus one; $|\alpha_w\beta_w|=1$ because the central character is unitary; and $\overline{a_w}=a_w/(\alpha_w\beta_w)$, because the adjoint of the Hecke operator of $\operatorname{diag}(\varpi,1)$, which acts on the spherical line by $q_w^{1/2}a_w$, is the Hecke operator of the inverse double coset, that is of $\operatorname{diag}(\varpi,1)$ times the inverse of the central element $\varpi$.

\emph{Step 1: passage to a limit.} Let $t_j\to\infty$ and $0\le h_j\le1$. The group $H=\Z^S\times G$ is countable; enumerate it as $p_1,p_2,\dots$ and pass to a subsequence such that $t_j$ exceeds the threshold of the finite reflection estimates for $K=\{p_1,\dots,p_j\}$. Write $U_j,V_j,\kappa_j,T_j$ for the data at $t_j,h_j$; every fixed test then holds for all large~$j$. Call $(k,u)$ \emph{resonant} at $j$ if the exception in~(iii) occurs. Two fixed points $(k,u),(l,v)$ with $D(k)\ne D(l)$ are not simultaneously resonant for large $j$. Indeed, write $Q(k)/Q(l)=r/s$ with positive integers $r,s$; witnesses $a,b$ and $c,d$ would give $|\log(adr)-\log(bcs)|\le4T_j^{-50}$, but $adr\ne bcs$ because their $p$-adic valuations differ by $D(k)-D(l)$ (all four witnesses are prime to $p$), so the left side is at least $1/(\max(r,s)T_j^{40})$. If some point is resonant infinitely often, restrict to those indices; then every point on another level of $D$ is eventually nonresonant. Otherwise every point is eventually nonresonant, and we choose the level $0$. Let $\mathcal V$ be the space of complex sequences modulo those that are $O(e^{-\varepsilon t_j})$ for some $\varepsilon>0$, and let $f\colon H\to\mathcal V$ be the class of $(U_j)$, extended by zero from $H$ to $\Z^S\times\R$; all the translations preserve $H$ and its complement, so $\mathcal Lf$ and $\mathcal Mf$ vanish off~$H$. By~(i) it is also the class of $(V_j)$, since $T_j^{-1}=e^{-\lambda t_j}$. Each value of $\mathcal L f$ and $\mathcal Mf$ is a fixed finite combination of classes, so~(ii) shows that $\mathcal Lf$ vanishes where some $k_w>0$ or $k_x<0$ and that $\mathcal Lf(0,u)$ is the class of $(B_S(t_j+u,h_j))_j$, and~(iii) shows that $\mathcal Mf$ vanishes off one level set of~$D$.

\emph{Step 2: exponential decay.} For $(y,z,r)=(c_x,a_x,\log q_x)$ or $(d_x,\alpha_x\beta_x,2\log q_x)$ there is $\delta>0$ with $|y\,B_S(t,h)-z\,B_S(t+r,h)|\le e^{-\delta t}$ for all large $t$ and all $0\le h\le1$. Otherwise choose, for each $j$, some $t_j\ge j$ and $0\le h_j\le1$ with difference larger than $e^{-t_j/j}$. Lemma~\ref{ch7:lem-reflection}, applied to the function $f$ of Step~1 at $u=0$, says that the class of the differences vanishes: they are $O(e^{-\varepsilon t_j})$ along a subsequence, which contradicts the lower bound as soon as $1/j<\varepsilon/2$.

\emph{Step 3: Laplace transforms.} Let $\theta<\frac12$ be as in Proposition~\ref{ch7:prop-divergence}. The local series of $C_S$ converge absolutely at $s=1+\lambda$, $\lambda>0$: the terms with $k\ge2$ are bounded by $(k+1)^2q_w^{-k(1-\theta)}$, the linear terms at places of degree at least two by $4p^{-2(1-\theta)}$, and at degree-one places where $c_w=a_w$ by $4q_w^{-1-\lambda}$. Hence $C_S(1+\lambda)=\sum_{\mathfrak a}b_S(\mathfrak a)\mathrm N\mathfrak a^{-1-\lambda}$ absolutely. Let $\mu$ be the measure $\sum_{\mathfrak a}(b_S(\mathfrak a)/\mathrm N\mathfrak a)\,\delta_{\log\mathrm N\mathfrak a}$ and $\nu=y\mu-z\mu(\cdot+r)$. Then $\int e^{-\lambda t}d\nu(t)=(y-ze^{\lambda r})C_S(1+\lambda)$. By Step~2, $|\nu((j,j+h])|\le e^{-\delta j}$ for large integers $j$, so $V(t)=\nu([-r,t])$ is bounded. Integrating by parts, $\int e^{-\lambda t}d\nu=\int_{-r}^\infty\lambda e^{-\lambda u}V(u)\,du$ has modulus at most $e^{\lambda r}\sup|V|$. This gives the two boundedness statements of Definition~\ref{ch7:def-comparison}(c) as $s=1+\lambda$ decreases to~$1$.
\end{proof}

\subsection{Reflection from twisted functional equations}

The finite reflection estimates are obtained by averaging over Hecke characters of a prime modulus. Let $\beta(x)=\exp(-1/(1-x^2))$ for $|x|<1$ and $\beta(x)=0$ otherwise. For a complex function $c$ on nonzero integral ideals, reals $B\ge1$, $\tau$, $x$ and a Hecke character $\psi$ (viewed on integral ideals, zero off ideals prime to its modulus) put
\[
 W_c(B,\tau,\psi)(x)=\sum_{\mathfrak a}c(\mathfrak a)\,\mathrm N\mathfrak a^{-1/2-i\tau}\beta\bigl(B(x-\log\mathrm N\mathfrak a)\bigr)\psi(\mathfrak a),
\]
a smoothed short sum at logarithmic height $x$. Fix an archimedean place $w_0$. For a prime ideal $\mathfrak q$ and $B\ge1$, an \emph{admissible family} for $(\mathfrak q,B)$ is a finite family of Hecke characters $\psi_i$ of modulus $\mathfrak q$ (not necessarily primitive) with archimedean type $n_{w_0}=1$, $n_v=0$ for $v\ne w_0$, and frequencies at most $B$, with weights $\rho_i\ge0$ satisfying the large-sieve inequality (S) and the approximate orthogonality (O) stated before Proposition~\ref{ch7:prop-sieve}, for ideals of norm at most $\mathrm N\mathfrak q^{1/2}$. We say that $c$ \emph{reflects} at $(\mathfrak q,B,\tau,k)$ if there is a centre $\kappa$ with $|\kappa-2\log\mathrm N\mathfrak q|\le k^2\log B$ such that for every admissible family there are phases $|\varepsilon_i|\le1$ with
\[
 \sum_i\rho_i\bigl|W_c(B,\tau,\psi_i)(x)-\varepsilon_i\overline{W_c(B,\tau,\psi_i)(\kappa-x)}\bigr|^2\le B^{-8}
\]
for all $|x-2\log\mathrm N\mathfrak q|\le4k^2\log B$. This is an approximate functional equation for the twisted series, centred at the logarithm of the analytic conductor. The function $c$ is \emph{smooth} if, for all large $k$, all large $l$ and all large $B$, it reflects at $(\mathfrak q,B,\tau,k)$ for every $\tau\in[B^k,2B^k]$ and every prime $\mathfrak q$ of prime norm in $[B^l,2B^l]$; it is \emph{rough} if the same holds for some $\tau$ in that range and all such $\mathfrak q$ outside a bad set of at most $B^k$ primes. Here ``for all large $k$, all large $l$, all large $B$'' means: there is $k_1$ such that for every integer $k\ge k_1$ there is $l_1(k)$ such that for every integer $l\ge l_1(k)$ there is $B_1(k,l)$ such that for every real $B\ge B_1(k,l)$. Finally, put $\operatorname{term}_c(B,\tau,x)(\mathfrak a)=c(\mathfrak a)\,\mathrm N\mathfrak a^{-1/2-i\tau}\beta\bigl(B(x-\log\mathrm N\mathfrak a)\bigr)$, so that $W_c(B,\tau,\psi)(x)=\sum_{\mathfrak a}\operatorname{term}_c(B,\tau,x)(\mathfrak a)\psi(\mathfrak a)$, and let $M(Q)$ be the set of primes $\mathfrak q$ with $\mathrm N\mathfrak q$ a rational prime in $[Q,2Q]$. The \emph{family diagonal} holds for $b$ if for all large $k$, all large $l$, every real $R$ and all large $B$ (the last threshold depending also on $R$) there is an admissible family $(\psi_{\mathfrak q,i},\rho_{\mathfrak q,i})$ for $(\mathfrak q,B)$ for every prime $\mathfrak q$ such that
\begin{multline*}
 \sum_{\mathfrak q\in M(B^l)}\Bigl|\sum_i\rho_{\mathfrak q,i}W_c(B,\tau,\psi_{\mathfrak q,i})(x+\log\mathrm N\mathfrak r)\,\overline{\psi_{\mathfrak q,i}(\mathfrak r)W_b(B,\tau,\psi_{\mathfrak q,i})(x)}\\
-\sum_{\mathfrak m}\operatorname{term}_c(B,\tau,x+\log\mathrm N\mathfrak r)(\mathfrak r\mathfrak m)\,\overline{\operatorname{term}_b(B,\tau,x)(\mathfrak m)}\Bigr|\le B^{l-8}L
\end{multline*}
for every $\tau\in[B^k,2B^k]$, every $x\in[l\log B,(2l-k^2)\log B]$, every nonzero integral ideal $\mathfrak r$ with $\mathrm N\mathfrak r\le R$ and every complex function $c$ on nonzero integral ideals, where $L=\max\{|c(\mathfrak a)|:\mathrm N\mathfrak a\le\mathrm N\mathfrak r\,e^{x+1}\}$.

\begin{proposition}\label{ch7:prop-good-modulus}
Let $\mathsf A$ be the multiplicative function with prime-power values $h_j(u_w,v_w)$ and $\mathsf B$ the one with values $h_j(\alpha_w,\beta_w)$ at spherical primes, both zero at positive powers of the other primes, and let $\mathsf B_0$ be $\mathsf B$ with the primes of a finite set $S$ deleted. Suppose that the family diagonal holds for $\mathsf B_0$ for every sufficiently large $S$, that $\mathsf A$ is rough, and that $\mathsf B$ is smooth. Then the finite reflection estimates of Proposition~\ref{ch7:prop-reflection-to-comparison} hold.
\end{proposition}

\begin{proof}
The number of prime ideals of norm at most~$X$ is $(1+o(1))X/\log X$, by Landau's prime ideal theorem \cite[Chapter~7, \S2]{Nar04}, and at most $d\sqrt X$ of them are not of degree one; so $\#M(Q)\ge Q/(2\log Q)$ for large~$Q$. In particular, for every $l\ge1$ and all large~$B$ we have $\#M(B^l)\ge B^{l-1}$.

\emph{Parameters.} Fix $x$ and $S$, with $S$ large enough for the family diagonal. Choose an integer $k$ at least the thresholds $k_1$ of roughness of $\mathsf A$, smoothness of $\mathsf B$ and the family diagonal of $\mathsf B_0$, then an integer $l\ge16k^2+k+3$ at least the three thresholds $l_1(k)$. Put $m=2l-2k^2$, $\lambda=1/(50m)$ and $n_0=200k^2$. Let $\gamma=(\int\beta^2)^{-1/2}$; since $\beta\ge e^{-4/3}$ on $[-\frac12,\frac12]$, $\gamma\max\beta=\gamma e^{-1}\le2$. Fix a finite $K\subset\Z^S\times G$ and $C_K\ge1$ with $|u|\le C_K$ and $|\log Q(k)|\le C_K$ on $K$. For $k\in\Z^S$ let $\mathfrak a_k=\prod_{k_w>0}\mathfrak p_w^{k_w}$ and $\mathfrak r_k=\prod_{k_w<0}\mathfrak p_w^{-k_w}$, and $R_K=\max_K\mathrm N\mathfrak r_k$. Let $t$ be large, $0\le h\le1$, $T=e^{\lambda t}$, $\delta=T^{-50}$ and $B=1/\delta$, so that $t=m\log B$; ``large'' means that all thresholds below (those of the three hypotheses, with $R=R_K$, and of Lemma~\ref{ch7:lem-moments} for $n_0$ and for $n_1=\lceil1/\lambda\rceil+2$) are met.

\emph{A good modulus.} Take the admissible families $X(\mathfrak q)=(\psi_{\mathfrak q,i},\rho_{\mathfrak q,i})$ of the family diagonal, and the frequency $\tau\in[B^k,2B^k]$ and bad set of at most $B^k$ primes given by roughness of $\mathsf A$. For $(k,u)\in K$ let $c_k(\mathfrak n)=\mathsf A_0(\mathfrak n\mathfrak a_k^{-1})$ if $\mathfrak a_k\mid\mathfrak n$ and $c_k(\mathfrak n)=0$ otherwise, and let $E_{\mathfrak q}(k,u)$ be the absolute value of the integral over $y\in[0,h]$ of the expression inside the absolute value in the family diagonal, with $c=c_k$, $\mathfrak r=\mathfrak r_k$, and its variable $x$ replaced by $x_y=t+u+y$. For $y\in[0,h]$, $x_y$ lies in $[l\log B,(2l-k^2)\log B]$, and the relevant values of $c_k$ are values of $\mathsf A_0$ at ideals of norm at most $T^{n_1}$, hence at most $T$ by Lemma~\ref{ch7:lem-moments}. So the family diagonal gives $\sum_{\mathfrak q\in M(B^l)}E_{\mathfrak q}(k,u)\le B^{l-8}T$. Removing the bad primes and those of $S$ leaves at least $B^{l-2}$ primes, so some $\mathfrak q$ among them has $\sum_KE_{\mathfrak q}(k,u)\le\#K\,T\,B^{-6}\le T^{-200}$. Fix it, with its family $(\psi_i,\rho_i)$, and put $q=\mathrm N\mathfrak q$.

\emph{Twisted data.} By roughness ($\mathfrak q$ is not bad) and smoothness there are centres $c_{\mathsf A},c_{\mathsf B}$ with $|c_C-2\log q|\le k^2\log B$ and phases $|\varepsilon_{C,i}|\le1$ as in the definition of reflection. Put $W(z)=\gamma\beta(z/\delta)$, $\chi_i(\mathfrak n)=\psi_i(\mathfrak n)\mathrm N\mathfrak n^{-i\tau}$ and $Z=T^{n_0}=B^{4k^2}$. For $C\in\{\mathsf A,\mathsf B\}$ or a deletion $C_0$ put
\[
 F_{C,i}(z)=\sum_{\mathfrak a}C(\mathfrak a)\chi_i(\mathfrak a)\frac{W(z-\log\mathrm N\mathfrak a)}{\sqrt{\mathrm N\mathfrak a}}=\gamma W_C(B,\tau,\psi_i)(z),
\]
and $R_{C,i}(z)=\varepsilon_{C,i}\overline{F_{C,i}(c_C-z)}$,
with the same centre and phase after deletion. Then $W$ is supported on $[-\delta,\delta]$, $|W|\le2$ and $\int|W|^2=\delta$; the $\chi_i$ are completely multiplicative with $\chi_i(\cO)=1$, $|\chi_i|\le1$, and $|\chi_i(\mathfrak p_w)|=1$ for $w\in S$; and (S), (O) hold for $(\chi_i,\rho_i)$, because the factor $(\mathrm N\mathfrak m/\mathrm N\mathfrak n)^{-i\tau}$ has modulus one and does not depend on $i$. Moreover $T^{10}Z^4\le B^l\le q$ as $l\ge16k^2+1$. Write $z_{\mathsf A}=t+u+y-\log Q(k)$ and $z_{\mathsf B}=t+u+y$. For these arguments $|z_C-2\log q|\le4k^2\log B$, so reflection gives
\[
 \sum_i\rho_i|F_{C,i}(z_C)-R_{C,i}(z_C)|^2\le\gamma^2B^{-8}\le T^{-110},
\]
and $c_C-z_C+\delta\le\log Z$. Pair two families by
\[
 J(f,g)(k,u)=\delta^{-1}\int_0^h\sum_i\rho_i\chi_i(k)f_i(z_{\mathsf A})\overline{g_i(z_{\mathsf B})}\,dy,\qquad\chi_i(k)=\prod_{w\in S}\chi_i(\mathfrak p_w)^{k_w},
\]
and let $\Delta(k,u)$ be the same expression without the weights and twists and restricted to the diagonal: the sum over pairs of ideals $\mathfrak a,\mathfrak b$ with $\mathfrak a\prod_w\mathfrak p_w^{k_w}=\mathfrak b$ of $\mathsf A_0(\mathfrak a)\overline{\mathsf B_0(\mathfrak b)}W(z_{\mathsf A}-\log\mathrm N\mathfrak a)\overline{W(z_{\mathsf B}-\log\mathrm N\mathfrak b)}(\mathrm N\mathfrak a\,\mathrm N\mathfrak b)^{-1/2}$, integrated against $\delta^{-1}dy$. Since $\chi_i(\mathfrak a_k)F_{\mathsf A_0,i}(X-\log\mathrm N\mathfrak a_k)=\mathrm N\mathfrak a_k^{1/2}F_{c_k,i}(X)$, and since the pairs $(\mathfrak a,\mathfrak b)$ correspond to the ideals $\mathfrak m=\mathfrak b$ with $\mathfrak a_k\mid\mathfrak r_k\mathfrak m$, comparison with the family diagonal gives
\[
 |J(F_{\mathsf A_0},F_{\mathsf B_0})(k,u)-\Delta(k,u)|=\mathrm N\mathfrak a_k^{1/2}\gamma^2T^{50}E_{\mathfrak q}(k,u)\le\mathrm N\mathfrak a_k^{1/2}T^{-2}.
\]

\emph{$L^2$ bounds.} Let $\|\cdot\|$ be the norm in $L^2$ of the measure $\delta^{-1}\rho_i\,dy$ on pairs $(i,y)$, $y\in[0,h]$, and $\Phi_C,\Psi_C$ the functions $(i,y)\mapsto F_{C,i}(z_C),R_{C,i}(z_C)$. The reflected wave $F_{C,i}(c_C-z_C)$ involves only ideals of norm at most $Z$, so (S), $|W|\le2$ and Lemma~\ref{ch7:lem-moments} give $\sum_i\rho_i|R_{C,i}(z_C)|^2\le8\sum_{\mathfrak n\in I(Z)}|C(\mathfrak n)|^2/\mathrm N\mathfrak n\le8T^3$, hence $\|\Psi_C\|^2\le8T^{53}$; and $\|\Phi_C-\Psi_C\|^2\le T^{50}T^{-110}$. With $D=2T^{27}$ we get $\|\Phi_C\|,\|\Psi_C\|\le D$ and $\|\Phi_C-\Psi_C\|\le T^{-2}/D$.

\emph{Endpoint bound.} For $X\in\{t+u,t+u+h\}$ the ideals $\mathfrak a$ with $|\log\mathrm N\mathfrak a-X|\le\delta$ have norm at most $T^{n_1}$. Lemma~\ref{ch7:lem-moments}, the count $\sum1/m\le e^{-(X-\delta)}+2\delta$ over integers $m$ in the window, and Cauchy--Schwarz give $\sum|\mathsf A_0(\mathfrak a)\mathsf B_0(\mathfrak a)|/\mathrm N\mathfrak a\le T^2(e^{-X+\delta}+2\delta)^{1/2}$ over the window. As $X\ge t-C_K$ and $T^{-8.5}\ge e^{-t+C_K+1}$ for $t$ large (recall $\lambda\le1/9$), the two windows together contribute at most $T^{-2}$.

\emph{The three estimates.} Put $U=J(F_{\mathsf A},F_{\mathsf B})$, $V=J(R_{\mathsf A},R_{\mathsf B})$ and $\kappa=c_{\mathsf B}-c_{\mathsf A}$. Subtracting the pairings one factor at a time, Cauchy--Schwarz and the $L^2$ bounds give $|U-V|\le\|\Phi_{\mathsf A}-\Psi_{\mathsf A}\|\|\Phi_{\mathsf B}\|+\|\Psi_{\mathsf A}\|\|\Phi_{\mathsf B}-\Psi_{\mathsf B}\|\le2T^{-2}$, which is~(i).

Euler deletion is a translation operator. For a prime $w$ with parameter sum $s$ and product $d$, let $\Theta$ act on waves by $\chi_i(\mathfrak p_w)$ times translation of $z$ by $-y_w$; then deleting $w$ acts on $F$ by $1-sq_w^{-1/2}\Theta+dq_w^{-1}\Theta^2$, because $h_j-sh_{j-1}+dh_{j-2}=0$ for $j\ge1$. On reflected waves it acts by the conjugate coefficients and $\Theta^{-1}$. Inside $J$, $\Theta$ on the first wave is $X_w$ and on the second wave is $X_w^{-1}Y_w^{-1}$ with conjugated scalars. Deleting the places of $P$ from $\mathsf A$ and those of $S$ from $\mathsf B$ therefore gives $\mathcal LU=J(F_{\mathsf A_0},F_{\mathsf B_0})$ and $\mathcal MV=J(R_{\mathsf A_0},R_{\mathsf B_0})$, with the operators of Lemma~\ref{ch7:lem-reflection} and the coefficients of Proposition~\ref{ch7:prop-reflection-to-comparison}.

For (ii): a pair contributes to $\Delta(k,u)$ only if $\mathfrak b$ is prime to $S$ and $\mathfrak a$ to $P$, which forces $k_w=-v_w(\mathfrak a)\le0$ for all $w\in S$ and $k_x=0$. So $\Delta(k,u)=0$ if some $k_w>0$ or $k_x<0$, and then $|\mathcal LU(k,u)|\le\mathrm N\mathfrak a_k^{1/2}T^{-2}\le T^{-1}$ for $t$ large. For $k=0$, $\Delta(0,u)=\sum_{\mathfrak a}b_S(\mathfrak a)\varphi(\mathfrak a)/\mathrm N\mathfrak a$ with $\varphi(\mathfrak a)=\delta^{-1}\int_0^h|W(t+u+y-\log\mathrm N\mathfrak a)|^2dy\in[0,1]$, which equals the indicator of $t+u<\log\mathrm N\mathfrak a\le t+u+h$ except within $\delta$ of the endpoints. The endpoint bound gives $|\mathcal LU(0,u)-B_S(t+u,h)|\le2T^{-2}\le T^{-1}$.

For (iii), expanding gives
\[
 \mathcal MV(k,u)=\sum_i\rho_i\chi_i(k)\varepsilon_{\mathsf A,i}\overline{\varepsilon_{\mathsf B,i}}\sum_{\mathfrak n,\mathfrak m}W'(\mathfrak n,\mathfrak m)\overline{\chi_i(\mathfrak n)}\chi_i(\mathfrak m)
\]
with $W'$ independent of $i$, supported on ideals of norm at most $Z$ prime to $p$, and vanishing unless $|\log\mathrm N\mathfrak m-\log\mathrm N\mathfrak n-(\kappa-\log Q(k))|\le2\delta$. By Cauchy--Schwarz in $y$ and Lemma~\ref{ch7:lem-moments}, $|W'(\mathfrak n,\mathfrak m)|\le2T|\mathsf B_0(\mathfrak m)|(\mathrm N\mathfrak n\,\mathrm N\mathfrak m)^{-1/2}$. If the exception in~(iii) fails, every pair of positive integers prime to $p$ at logarithmic distance at most $2\delta$ from $\kappa-\log Q(k)$ has an entry at least $T^{20}$. Proposition~\ref{ch7:prop-sieve}, with $t=T$, $\eta=2\delta$ and hypotheses (a)--(d) from Lemma~\ref{ch7:lem-moments}, gives $|\mathcal MV(k,u)|\le11T^{-2}\le T^{-1}$.
\end{proof}

\subsection{The tools}

Three results supply the hypotheses of Proposition~\ref{ch7:prop-good-modulus}.

For $Y\ge1$ let $I(Y)$ be the set of nonzero integral ideals of norm at most~$Y$. For a nonzero prime ideal $\mathfrak q$, a finite family of completely multiplicative functions $\chi_i$ on nonzero integral ideals with $\chi_i(\cO)=1$ and $|\chi_i|\le1$, and weights $w_i\ge0$, consider the two conditions, for every $Y\ge1$ with $Y^2\le\mathrm N\mathfrak q$:
\begin{enumerate}
\item[(S)] $\sum_iw_i\bigl|\sum_{\mathfrak n\in I(Y)}c(\mathfrak n)\chi_i(\mathfrak n)\bigr|^2\le2\sum_{\mathfrak n\in I(Y)}|c(\mathfrak n)|^2$ for every complex function $c$ on $I(Y)$;
\item[(O)] $\bigl|\sum_iw_i\chi_i(\mathfrak m)\overline{\chi_i(\mathfrak n)}\bigr|\le1/\mathrm N\mathfrak q$ for distinct $\mathfrak m,\mathfrak n\in I(Y)$.
\end{enumerate}
These are the large-sieve inequality and the approximate orthogonality required of an admissible family.

\begin{proposition}[bilinear large sieve for close pairs]\label{ch7:prop-sieve}
Let $\mathfrak q$, $(\chi_i)$ and $(w_i)$ satisfy (S) and (O). Let $t\ge2$ and $Z\ge1$ with $t^{10}Z^4\le\mathrm N\mathfrak q$, and let $b$ be a complex function on nonzero integral ideals with
\begin{enumerate}[label=(\alph*)]
\item for every $n\ge1$ at most $t$ ideals in $I(Z)$ have norm $n$;
\item $\sum_{\mathfrak n\in I(Z)}1/\mathrm N\mathfrak n\le t$;
\item $\sum_{\mathfrak n\in I(Z)}|b(\mathfrak n)|^2/\mathrm N\mathfrak n\le t$;
\item $\sum_{\mathfrak m,\mathfrak g\in I(Z)}|b(\mathfrak g\mathfrak m)|^4/\mathrm N(\mathfrak g\mathfrak m)\le t$.
\end{enumerate}
Let $p$ be a prime, $\kappa$ real and $0\le\eta\le t^{-20}$, and suppose that every pair of positive integers $n,m$ prime to $p$ with $|\log m-\log n-\kappa|\le\eta$ has $\max(n,m)\ge t^{20}$. Let $W$ be a function on pairs of nonzero integral ideals with $|W(\mathfrak n,\mathfrak m)|\le2t|b(\mathfrak m)|(\mathrm N\mathfrak n\,\mathrm N\mathfrak m)^{-1/2}$, vanishing unless $|\log\mathrm N\mathfrak m-\log\mathrm N\mathfrak n-\kappa|\le\eta$ and $p$ divides neither $\mathrm N\mathfrak n$ nor $\mathrm N\mathfrak m$. Then
\[
 \sum_iw_i\Bigl|\sum_{\mathfrak n,\mathfrak m\in I(Z)}W(\mathfrak n,\mathfrak m)\overline{\chi_i(\mathfrak n)}\chi_i(\mathfrak m)\Bigr|\le\frac{11}{t^2}.
\]
\end{proposition}

\begin{proof}
Write $s=I(Z)$ and $B_i$ for the inner double sum. Condition (S) with $Y=1$ and $c$ the indicator of $\cO$ gives $\sum_iw_i\le2$.

\emph{Squaring out.} By complete multiplicativity
\[
 \sum_iw_i|B_i|^2=\sum_{x,y\in s\times s}W(x)\overline{W(y)}\,G(y_1x_2,x_1y_2),\qquad G(\mathfrak a,\mathfrak b)=\sum_iw_i\chi_i(\mathfrak a)\overline{\chi_i(\mathfrak b)}.
\] Both arguments lie in $I(Z^2)$ and $Z^4\le\mathrm N\mathfrak q$, so $|G|\le1/\mathrm N\mathfrak q$ off the diagonal by (O), and $|G|\le2$ on it. Hence
\[
 \sum_iw_i|B_i|^2\le2\mathcal D+\frac{(\sum_{x\in s\times s}|W(x)|)^2}{\mathrm N\mathfrak q},\qquad\mathcal D=\sum_{y_1x_2=x_1y_2}|W(x)||W(y)| .
\]
If $y_1x_2=x_1y_2$, let $\mathfrak n=x_1+y_1$ and write $x_1=\mathfrak n\mathfrak g$, $y_1=\mathfrak n\mathfrak g'$ with $\mathfrak g+\mathfrak g'=\cO$; then $\mathfrak g y_2=\mathfrak g'x_2$, so $x_2=\mathfrak g\mathfrak k$ and $y_2=\mathfrak g'\mathfrak k$. All of $\mathfrak n,\mathfrak k,\mathfrak g,\mathfrak g'$ divide members of $s$ and so lie in $s$. Therefore $\mathcal D\le\sum_{\mathfrak n,\mathfrak k\in s}\bigl(\sum_{\mathfrak g\in s}|W(\mathfrak g\mathfrak n,\mathfrak g\mathfrak k)|\bigr)^2$.

\emph{The inner sums.} Let $E$ be the set of $(\mathfrak n,\mathfrak k)\in s\times s$ with $|\log\mathrm N\mathfrak k-\log\mathrm N\mathfrak n-\kappa|\le\eta$ and $\max(\mathrm N\mathfrak n,\mathrm N\mathfrak k)\ge t^{20}$. If $W(\mathfrak g\mathfrak n,\mathfrak g\mathfrak k)\ne0$ for some $\mathfrak g$, the support condition of $W$ and the multiplicativity of the norm give the closeness condition for $(\mathrm N\mathfrak n,\mathrm N\mathfrak k)$ and that $p$ divides neither norm; the hypothesis on close pairs then puts $(\mathfrak n,\mathfrak k)$ in $E$. For $(\mathfrak n,\mathfrak k)\in E$, Cauchy--Schwarz with (b) gives $(\sum_{\mathfrak g}|b(\mathfrak g\mathfrak k)|/\mathrm N\mathfrak g)^2\le t\sum_{\mathfrak g}|b(\mathfrak g\mathfrak k)|^2/\mathrm N\mathfrak g$, and the inequality $X^2\le t^{10}+X^4/t^{10}$ $(X\ge0)$ with (b) gives $\sum_{\mathfrak g}|b(\mathfrak g\mathfrak k)|^2/\mathrm N\mathfrak g\le t^{11}+t^{-10}\mathrm N\mathfrak k\sum_{\mathfrak g}|b(\mathfrak g\mathfrak k)|^4/\mathrm N(\mathfrak g\mathfrak k)$. Hence
\[
 \Bigl(\sum_{\mathfrak g\in s}|W(\mathfrak g\mathfrak n,\mathfrak g\mathfrak k)|\Bigr)^2\le\frac{4t^{14}}{\mathrm N\mathfrak n\,\mathrm N\mathfrak k}+\frac{4t^{-7}}{\mathrm N\mathfrak n}\sum_{\mathfrak g\in s}\frac{|b(\mathfrak g\mathfrak k)|^4}{\mathrm N(\mathfrak g\mathfrak k)},
\]
and summing (the first term over $E$, the second over $s\times s$, using (b) and (d)) gives $\mathcal D\le4t^{14}\mathcal P+4t^{-5}$ with $\mathcal P=\sum_{(\mathfrak n,\mathfrak k)\in E}1/(\mathrm N\mathfrak n\,\mathrm N\mathfrak k)$.

\emph{Close pairs are rare.} For real $x$ and $H>0$, by (a) and comparison of $\sum1/n$ with $\int dy/y$, the sum of $1/\mathrm N\mathfrak n$ over $\mathfrak n\in s$ with $\mathrm N\mathfrak n\ge H$ and $|\log\mathrm N\mathfrak n-x|\le\eta$ is at most $t(1/H+2\eta)$. With $H=t^{20}$, splitting $E$ according to which of $\mathrm N\mathfrak n,\mathrm N\mathfrak k$ is at least $H$ and summing over the other variable with (b), $\mathcal P\le2t^2(t^{-20}+2t^{-20})=6t^{-18}$. So $\mathcal D\le24t^{-4}+4t^{-5}$.

\emph{Crude bound.} For $\mathfrak n\in s$, $\mathrm N\mathfrak n^{-1/2}\le Z/\mathrm N\mathfrak n$, and by Cauchy--Schwarz with (b), (c), $\sum_{\mathfrak m\in s}|b(\mathfrak m)|/\mathrm N\mathfrak m\le t$. Hence $\sum_{x}|W(x)|\le2t^3Z^2$ and $(\sum_x|W(x)|)^2/\mathrm N\mathfrak q\le4t^6Z^4/\mathrm N\mathfrak q\le4t^{-4}$.

Altogether $\sum_iw_i|B_i|^2\le52t^{-4}+8t^{-5}\le56t^{-4}$, and by Cauchy--Schwarz $(\sum_iw_i|B_i|)^2\le(\sum_iw_i)(\sum_iw_i|B_i|^2)\le112t^{-4}<(11/t^2)^2$.
\end{proof}

The hypotheses (a)--(d) of Proposition~\ref{ch7:prop-sieve} hold for the coefficients of $\pi$, with polylogarithmic room, without any temperedness.

\begin{lemma}[moment bounds]\label{ch7:lem-moments}
Let $\mathsf B$ be as in Proposition~\ref{ch7:prop-good-modulus} and $\mathsf B_0$ its deletion at a finite set $S$; let $(u_w,v_w)$ be any pairs of complex numbers of modulus one indexed by the spherical places, $\mathsf A$ the multiplicative function with $\mathsf A(w^j)=h_j(u_w,v_w)$ at spherical $w$ and $\mathsf A(w^j)=0$ for $j\ge1$ elsewhere, and $\mathsf A_0$ its deletion at any set of primes. For every integer $n_0\ge1$ there is $T_0$ such that for all $T\ge T_0$, all $S$, all such $\mathsf A_0$ and all $1\le Z\le T^{n_0}$, hypotheses (a)--(d) of Proposition~\ref{ch7:prop-sieve} hold with $t=T$ and $b=\mathsf B_0$, and $|\mathsf A_0(\mathfrak n)|\le T$ for $\mathfrak n\in I(Z)$.
\end{lemma}

\begin{proof}
\emph{Divisor counts.} If $p^e$ exactly divides $\mathrm N\mathfrak n$, the exponents of the at most $d$ primes above $p$ in $\mathfrak n$ are at most $e$. Hence the number $\tau_F(\mathfrak n)$ of divisors of $\mathfrak n$ is at most $\tau(\mathrm N\mathfrak n)^d$, and the number of ideals of norm $m$ is at most $\tau(m)^d$, where $\tau$ is the divisor function. By the divisor bound \cite[Theorem~315]{HW08}, with $\varepsilon=1/(4dn_0)$, both are at most $C_\varepsilon^dZ^{2d\varepsilon}\le C_\varepsilon^dT^{1/2}$ for norms up to $Z^2$. This gives (a) for $T$ large, then (b) by grouping by norm: $\sum_{\mathfrak n\in I(Z)}1/\mathrm N\mathfrak n\le C_\varepsilon^dT^{1/2}(1+n_0\log T)\le T$. Finally $|\mathsf A_0(\mathfrak n)|\le\tau_F(\mathfrak n)\le T$.

\emph{Rankin's trick.} By Blomer--Brumley \cite[Theorem~1]{BB11}, $|\alpha_w|,|\beta_w|\le q_w^{7/64}$, so $|h_j(\alpha_w,\beta_w)|\le(j+1)q_w^{7j/64}$. Let $r\in\{2,4\}$, $X\ge3$ and $\sigma=1+1/\log X$. Since $|\mathsf B|^r$ is multiplicative and $1/\mathrm N\mathfrak n\le e\,\mathrm N\mathfrak n^{-\sigma}$ for $\mathrm N\mathfrak n\le X$,
\[
 G_r(X):=\sum_{\mathfrak n\in I(X)}\frac{|\mathsf B(\mathfrak n)|^r}{\mathrm N\mathfrak n}\le e\prod_w\Bigl(1+\sum_{j\ge1}|h_j(\alpha_w,\beta_w)|^rq_w^{-j\sigma}\Bigr).
\]
The logarithm of the product is at most $\sum_w|a_w|^rq_w^{-\sigma}+C_2$, because $\sum_w\sum_{j\ge2}(j+1)^4q_w^{-9j/16}$ converges (at most $d$ places lie above each rational prime).

\emph{Prime sums.} Since $\pi_w$ is unitary, $\{\bar\alpha_w,\bar\beta_w\}=\{\alpha_w^{-1},\beta_w^{-1}\}$, so $|a_w|^2=(\alpha_w+\beta_w)(\bar\alpha_w+\bar\beta_w)$ is the sum of the four numbers $1,1,\alpha_w/\beta_w,\beta_w/\alpha_w$. These are the Satake parameters of $1\boxplus\mathrm{Ad}\,\pi$, where $\mathrm{Ad}\,\pi$ is the Gelbart--Jacquet lift \cite[Theorem~9.3]{GJ78}, an isobaric sum of at most three unitary cuspidal representations. So $1\boxplus\mathrm{Ad}\,\pi=\boxplus_a\tau_a$ with $M\le4$ unitary cuspidal $\tau_a$, and with $P_a$ the sum of the Satake parameters of $(\tau_a)_w$ we get $|a_w|^4\le M\sum_a|P_a|^2$ by Cauchy--Schwarz. For real $s>1$, $|P_a|^2q_w^{-s}$ is the first term of the nonnegative series $\log L_w(s,\tau_a\times\tilde\tau_a)$, and the partial Rankin--Selberg function $L^\Sigma(s,\tau_a\times\tilde\tau_a)$ has a simple pole at $s=1$ \cite[Theorem~5.3 and Proposition~3.6]{JS81a}. Hence $\sum_w|a_w|^4q_w^{-s}\le16\log(1/(s-1))+C_3$ for $1<s\le2$, and, using $|a_w|^2\le1+|a_w|^4$ and the pole of the Dedekind zeta function, $\sum_w|a_w|^rq_w^{-s}\le17\log(1/(s-1))+C_6$ for $r=2,4$.

\emph{Conclusion.} With $s=\sigma$ we get $G_r(X)\le C_7(\log X)^{17}$. As $|\mathsf B_0|\le|\mathsf B|$, the sum in (c) is at most $G_2(\max(Z,3))\le C_7(n_0\log T+\log3)^{17}\le T$. In (d) each $\mathfrak n=\mathfrak g\mathfrak m$ has norm at most $Z^2$ and arises from at most $\tau_F(\mathfrak n)$ pairs, so the sum is at most $C_\varepsilon^dT^{1/2}G_4(\max(Z^2,3))\le T$ for $T$ large. All thresholds are independent of $S$ and of the deletions.
\end{proof}

\begin{proposition}[kernel families]\label{ch7:prop-kernel}
Let $F$ be a number field of degree $d$, with unit rank $r$, and fix an archimedean place $w_0$. For an archimedean place $w$ let $m_w\in\{1,2\}$ be its local degree and $\sigma_w$ an embedding defining it. For $z=(z_w)_w\in\C^{\text{arch. places}}$ with all $z_w\ne0$ let $\operatorname{coords}(z)\in\R^r$ be the coordinates of the vector $(m_w\log|z_w|)_{w\ne w_0}$ in the basis $\ell(\varepsilon_1),\dots,\ell(\varepsilon_r)$, where $\varepsilon_1,\dots,\varepsilon_r$ are fundamental units and $\ell(\varepsilon)=(m_w\log|\sigma_w(\varepsilon)|)_{w\ne w_0}$; put $\operatorname{sgn}(z)=z_{w_0}/|z_{w_0}|$. Let $g$ be a smooth function on $\R$ with compact support, $g(0)=1$ and nonnegative Fourier transform, and put $\phi(z)=\prod_{i=1}^rg(\operatorname{coords}(z)_i)\,\overline{\operatorname{sgn}(z)}$ if all $z_w\ne0$ and $\phi(z)=0$ otherwise. Then $\phi$ is smooth where all coordinates are nonzero, $\phi(1,\dots,1)=1$, and $|\log|z_w||$ is bounded for $w\ne w_0$ on the support of $\phi$. Moreover, for all integers $l\ge1$, $A\ge0$ and all sufficiently large $B$, every nonzero prime ideal $\mathfrak q$ carries an admissible family $(\psi_i,\rho_i)$ for $(\mathfrak q,B)$ such that, if $\mathrm N\mathfrak q$ is a rational prime in $[B^l,2B^l]$, then
\[
 \Bigl|\sum_i\rho_i\psi_i(\mathfrak n)\overline{\psi_i(\mathfrak m)}-\sum_{\substack{\mu\in\cO:\ \mathfrak a\mathfrak m=\mu\cO\\ \mu\equiv\nu\bmod\mathfrak q}}\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)\Bigr|\le B^{-A}
\]
for all nonzero integral ideals $\mathfrak a,\mathfrak n,\mathfrak m$ and every $\nu\in\cO\smallsetminus\mathfrak q$ with $\mathfrak a\mathfrak n=\nu\cO$. Here $\operatorname{emb}\mu=(\sigma_w(\mu))_w$.
\end{proposition}

Functions $g$ as required exist: take the self-convolution of a nonzero smooth even real bump, normalised at $0$.

\begin{proof}
We use Dirichlet's unit theorem \cite[Chapter~I, \S7]{Neu99}: $\cO^\times$ is the product of the group $\mu_F$ of roots of unity, of order $w_F$, and the free group on $\varepsilon_1,\dots,\varepsilon_r$, and the vectors $\ell(\varepsilon_i)$ form a basis of $\R^r$. We also use Poisson summation for Schwartz functions \cite[Chapter~5, Theorem~3.1]{SS03}, with $\hat f(\xi)=\int f(y)e(-\xi y)\,dy$ and $e(x)=e^{2\pi ix}$, and the bound $\#I(Z)\le C_FZ$ for $Z\ge1$ \cite[Chapter~VI, \S3, Theorem~3]{Lan94}.

\emph{The kernel.} The map $\operatorname{coords}$ is linear in $(\log|z_w|)_w$, so $\operatorname{coords}(zz')=\operatorname{coords}(z)+\operatorname{coords}(z')$ and $\operatorname{coords}(\operatorname{emb}(\zeta\prod_i\varepsilon_i^{k_i}))=k$ for $\zeta\in\mu_F$ and $k\in\Z^r$. Smoothness of $\phi$ follows from that of $\log|z_w|$ and $\operatorname{sgn}$ where all $z_w\ne0$, and $\phi(1,\dots,1)=g(0)^r=1$. If $g$ is supported in $[-R_0,R_0]$ and $\phi(z)\ne0$, then $(m_w\log|z_w|)_{w\ne w_0}=\sum_i\operatorname{coords}(z)_i\,\ell(\varepsilon_i)$ has entries bounded by $R=R_0\sum_i\max_w|\ell(\varepsilon_i)_w|$, and $m_w\ge1$. For nonzero $\mu,\nu$, writing $\operatorname{coords}(\mu)$ and $\operatorname{sgn}(\mu)$ for those of $\operatorname{emb}\mu$,
\[
 \phi(\operatorname{emb}\mu/\operatorname{emb}\nu)=\prod_ig\bigl(\operatorname{coords}(\mu)_i-\operatorname{coords}(\nu)_i\bigr)\,\operatorname{sgn}(\nu)\overline{\operatorname{sgn}(\mu)} .
\]

\emph{Poisson summation on the units.} Let $\rho$ be a homomorphism from $\cO^\times$ to the unit circle and $x\in\R^r$, and put $S_\rho(x)=\sum_{u\in\cO^\times}\prod_ig(x_i+\operatorname{coords}(u)_i)\overline{\rho(u)}$, a finite sum. If $\rho$ is nontrivial on $\mu_F$ then $S_\rho(x)=0$, since $\operatorname{coords}(\zeta u)=\operatorname{coords}(u)$ and $\sum_{\zeta\in\mu_F}\overline{\rho(\zeta)}=0$; in that case put $s_\rho(M)=\emptyset$. Otherwise write $\rho(\varepsilon_i)=e(\theta_i)$. Then $S_\rho(x)=w_F\prod_i\sum_{k\in\Z}g(x_i+k)e(-\theta_ik)$, and Poisson summation for $y\mapsto g(x_i+y)e(-\theta_iy)$ gives
\[
 S_\rho(x)=w_F\sum_{t\in\prod_i(\Z+\theta_i)}\Bigl(\prod_i\hat g(t_i)\Bigr)e(t\cdot x).
\]
Put $w_t=w_F\prod_i\hat g(t_i)\ge0$ and $s_\rho(M)=\{t\in\prod_i(\Z+\theta_i):\max_i|t_i|\le M\}$. Since $\hat g$ is a Schwartz function, for every $A'\ge0$ there is $C$, depending on $A'$, $g$ and $F$ only, with $|S_\rho(x)-\sum_{t\in s_\rho(M)}w_te(t\cdot x)|\le CM^{-A'}$ for all $M\ge1$, all $x$ and all $\rho$. For $t\in s_\rho(M)$ and $u=\zeta\prod_i\varepsilon_i^{k_i}$ we have $e(t\cdot\operatorname{coords}(u))=\prod_ie(\theta_ik_i)=\rho(u)$.

\emph{Archimedean types.} Let $G$ be the $r\times r$ matrix with columns $\ell(\varepsilon_i)$. For $t\in\R^r$ put $c=G^{-T}t$, indexed by the places $w\ne w_0$, and take the archimedean type with $n_{w_0}=1$, $n_w=0$ for $w\ne w_0$, and frequencies $t_w=-2\pi m_wc_w$ for $w\ne w_0$, $t_{w_0}=0$. The corresponding archimedean character is
\begin{align*}
 \operatorname{arch}_t(a)&=\operatorname{sgn}(a)\prod_w|\sigma_w(a)|^{it_w}=\operatorname{sgn}(a)\exp\Bigl(-2\pi i\sum_{w\ne w_0}c_wm_w\log|\sigma_w(a)|\Bigr)\\
 &=\overline{e(t\cdot\operatorname{coords}(a))}\,\operatorname{sgn}(a)
\end{align*}
for $a\in F^\times$, and $|t_w|\le L_0\max_i|t_i|$ with $L_0=4\pi\sqrt r\,\|G^{-T}\|$.

\emph{The family.} Fix $l$ and $A$, put $A'=2(A+l+1)+1$ and take $C$ as above. Let $B$ be large, with $\sqrt B\ge\max(1,C,L_0)$ and $B$ large for the last step below. If $\mathrm N\mathfrak q$ is not a prime in $[B^l,2B^l]$ take the empty family, which satisfies (S) and (O). Otherwise let $q=\mathrm N\mathfrak q$. For each character $\bar\eta$ of $(\cO/\mathfrak q)^\times$ let $\eta(a)=\bar\eta(a\bmod\mathfrak q)$ for $a\notin\mathfrak q$ and $\eta(a)=0$ for $a\in\mathfrak q$; by orthogonality the average over $\eta$ of $\eta(\nu)\overline{\eta(\mu)}$ is $1$ if $\mu\equiv\nu\bmod\mathfrak q$ and $0$ otherwise, for $\nu\notin\mathfrak q$. Put $\rho_\eta(u)=\eta(u)\operatorname{sgn}(u)$ on units and $M=\sqrt B$. For $t\in s_{\rho_\eta}(M)$ the function $a\mapsto\eta(a)\operatorname{arch}_t(a)$ equals $1$ on units, since $\eta(u)\operatorname{arch}_t(u)=\rho_\eta(u)\overline{\rho_\eta(u)}=1$. So $a\cO\mapsto\eta(a)\operatorname{arch}_t(a)$ is a well-defined unitary character of the group of principal fractional ideals prime to $\mathfrak q$. It extends to the group of fractional ideals prime to $\mathfrak q$, because the circle group is divisible, and the extensions are the products $\psi_{\eta,t}\xi$ of one of them with the $h$ characters $\xi$ of the class group. Each extension is a Hecke character of modulus $\mathfrak q$ with the archimedean type just described \cite[Chapter~VII, \S6]{Neu99}, and its frequencies satisfy $|t_w|\le L_0M\le B$. The family consists of all $\psi_{\eta,t}\xi$, with weights $w_t/(h(q-1))$, each extended by zero to the ideals divisible by $\mathfrak q$.

\emph{The kernel identity.} Let $\mathfrak a,\mathfrak n,\mathfrak m$ be nonzero integral ideals and $\nu\notin\mathfrak q$ with $\mathfrak a\mathfrak n=\nu\cO$. Then $\mathfrak a$ is prime to $\mathfrak q$, so $|\psi(\mathfrak a)|=1$ and $\psi(\mathfrak n)\overline{\psi(\mathfrak m)}=\psi(\nu\cO)\overline{\psi(\mathfrak b)}$ with $\mathfrak b=\mathfrak a\mathfrak m$, for every $\psi$ in the family. If $\mathfrak b$ is not principal, the average over $\xi$ vanishes by orthogonality on the class group, and the kernel sum is empty. If $\mathfrak b=\mu_0\cO$ with $\mu_0\in\mathfrak q$, both sides vanish. If $\mathfrak b=\mu_0\cO$ with $\mu_0\notin\mathfrak q$, the average over $\xi$ is
\[
 \eta(\nu)\operatorname{arch}_t(\nu)\overline{\eta(\mu_0)\operatorname{arch}_t(\mu_0)}=\eta(\nu)\overline{\eta(\mu_0)}\operatorname{sgn}(\nu)\overline{\operatorname{sgn}(\mu_0)}\,e(t\cdot x),
\]
where $x=\operatorname{coords}(\mu_0)-\operatorname{coords}(\nu)$.
The sum of $w_te(t\cdot x)$ over $t\in s_{\rho_\eta}(M)$ is within $CM^{-A'}$ of $S_{\rho_\eta}(x)=\sum_u\prod_ig(\operatorname{coords}(\mu_0u)_i-\operatorname{coords}(\nu)_i)\overline{\eta(u)\operatorname{sgn}(u)}$. Multiplying by $\eta(\nu)\overline{\eta(\mu_0)}\operatorname{sgn}(\nu)\overline{\operatorname{sgn}(\mu_0)}$, of modulus at most $1$, and using the formula for $\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)$, the main term becomes $\sum_{\mu\cO=\mathfrak b}\eta(\nu)\overline{\eta(\mu)}\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)$. Averaging over $\eta$ then gives
\begin{align*}
 \Bigl|\sum_i\rho_i\psi_i(\mathfrak n)\overline{\psi_i(\mathfrak m)}-\sum_{\mu\cO=\mathfrak b,\ \mu\equiv\nu\bmod\mathfrak q}\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)\Bigr|&\le CM^{-A'}=CB^{-(A+l+1)-1/2}\\
 &\le B^{-(A+l+1)} .
\end{align*}

\emph{Admissibility.} Let $D_F$ bound the norms of integral ideals $\mathfrak a_c$ representing the inverses of the ideal classes, let $R$ be as in the first step and $C_2=(1+e^R)^d$. Let $Z\ge1$ with $Z^2\le q$ and let $\mathfrak n,\mathfrak m\in I(Z)$. Choose $\mathfrak a=\mathfrak a_c$ with $\mathfrak a\mathfrak n=\nu\cO$. For $q>(C_2D_F)^2$ we have $C_2D_FZ\le C_2D_F\sqrt q<q$, so $\nu\notin\mathfrak q$, since otherwise $q\le\mathrm N(\nu)\le D_FZ$. Suppose $\mu\ne\nu$ occurs in the kernel sum with $\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)\ne0$. Then $|\log|\sigma_w(\mu)|-\log|\sigma_w(\nu)||\le R$ for $w\ne w_0$. If $|\sigma_{w_0}(\mu)|\le|\sigma_{w_0}(\nu)|$, then $|\sigma_w(\mu-\nu)|\le(1+e^R)|\sigma_w(\nu)|$ for every $w$, so $q\le\mathrm N(\mu-\nu)\le C_2\mathrm N(\nu)$, because $0\ne\mu-\nu\in\mathfrak q$; symmetrically $q\le C_2\mathrm N(\mu)$ otherwise. Both bounds are at most $C_2D_FZ<q$, a contradiction. So only $\mu=\nu$ can occur, which happens exactly when $\mathfrak a\mathfrak m=\nu\cO$, that is $\mathfrak m=\mathfrak n$, and then the term is $\phi(1,\dots,1)=1$. By the kernel identity,
\[
 \Bigl|\sum_i\rho_i\psi_i(\mathfrak n)\overline{\psi_i(\mathfrak m)}-\mathbf 1[\mathfrak n=\mathfrak m]\Bigr|\le B^{-(A+l+1)}\le q^{-1},
\]
as $q\le2B^l$. This is (O). For (S), expanding the square,
\begin{align*}
 \sum_i\rho_i\Bigl|\sum_{\mathfrak n\in I(Z)}c(\mathfrak n)\psi_i(\mathfrak n)\Bigr|^2&\le\sum_{\mathfrak n}|c(\mathfrak n)|^2+q^{-1}\Bigl(\sum_{\mathfrak n}|c(\mathfrak n)|\Bigr)^2\\
 &\le\Bigl(1+\frac{\#I(Z)}q\Bigr)\sum_{\mathfrak n}|c(\mathfrak n)|^2\le2\sum_{\mathfrak n}|c(\mathfrak n)|^2,
\end{align*}
by Cauchy--Schwarz and $\#I(Z)\le C_FZ\le C_F\sqrt q\le q$ for $B$ large. So the family is admissible, and the kernel identity holds with error $B^{-(A+l+1)}\le B^{-A}$.
\end{proof}

The family diagonal rests on a Wilton-type bound for additive twists, through the following reduction. Keep the notation of Proposition~\ref{ch7:prop-kernel}, write $w(\mu)=|\sigma_w(\mu)|$, and let $F_\R=\prod_wF_w$, into which $\cO$ embeds by $\mu\mapsto(\sigma_w(\mu))_w$. For reals $C$ and $t$ let $\operatorname{box}(C,t)$ be the set of $\mu\in\cO\smallsetminus\{0\}$ with $|\log w(\mu)-t|\le C$ for every $w$, and for $R>0$ let $\operatorname{ball}(R)$ be the set of $\mu\in\cO$ with $w(\mu)\le R$ for every $w$. An \emph{additive character} of $\cO$ is a homomorphism from $(\cO,+)$ to the unit circle. A complex function $b$ on nonzero integral ideals satisfies the \emph{Wilton bound}~(W) if for every nonzero integral ideal $\mathfrak a$ and every smooth compactly supported function $V$ on $F_\R$ whose support contains no point with a zero coordinate there is $C_V$ with
\[
 \Bigl|\sum_{\substack{0\ne\mu\in\cO,\ \mathfrak m:\ \mathfrak a\mathfrak m=\mu\cO}}b(\mathfrak m)\,\mathrm N\mathfrak m^{-1/2}\,V(y^{-1}\mu)\,\theta(\mu)\Bigr|\le C_V
\]
for every real $y\ge1$ and every additive character $\theta$ of $\cO$.

\begin{lemma}[kernel-weighted bilinear forms]\label{ch7:lem-bilinear}
Let $b$ satisfy (W) and let $\phi$ be a function on $\C^{\text{arch. places}}$, smooth at every point with all coordinates nonzero, with $|\log|z_w||\le R$ for $w\ne w_0$ whenever $\phi(z)\ne0$. For a nonzero integral ideal $\mathfrak a$, reals $B,T,t$ and nonzero $\mu,\nu\in\cO$ let $c(\mu)=\operatorname{term}_b(B,T,dt)(\mathfrak m)$ if $\mu\cO=\mathfrak a\mathfrak m$ with $\mathfrak m$ integral and $c(\mu)=0$ otherwise, and $\operatorname{Entry}(\nu,\mu)=\overline{c(\mu)}\,\phi(\operatorname{emb}\mu/\operatorname{emb}\nu)$. There is an integer $N\ge0$, depending only on $F$, such that for every nonzero integral ideal $\mathfrak a$ and every real $C$ there are $D\ge C$ and $M\ge0$ such that for all $t\ge0$, $B\ge1$ and $T\ge B$:
\begin{enumerate}[label=(\alph*)]
\item if $\nu\in\operatorname{box}(C,t)$ and $\operatorname{Entry}(\nu,\mu)\ne0$, then $\mu\in\operatorname{box}(D,t)$;
\item for pairwise distinct $\nu_i\in\operatorname{box}(C,t)$ $(i\in I)$ and all complex functions $f$ on $I$ and $g$ on $\cO$,
\begin{multline*}
 \Bigl|\sum_{i\in I}\sum_{\mu\in\operatorname{box}(D,t)}f_i\,g(\mu-\nu_i)\operatorname{Entry}(\nu_i,\mu)\Bigr|\\
\le MT^N\Bigl(\sum_i|f_i|^2+\sum_{h\in\operatorname{ball}(2e^{D+t})}|g(h)|^2\Bigr).
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Support.} If $\operatorname{Entry}(\nu,\mu)\ne0$ with $\mu\cO=\mathfrak a\mathfrak m$, then $|dt-\log\mathrm N\mathfrak m|\le1$ and $|\log w(\mu)-\log w(\nu)|\le R$ for $w\ne w_0$, so $|\log w(\mu)-t|\le R+C$ for $w\ne w_0$. The identity $m_{w_0}(\log w_0(\mu)-t)=\log\mathrm N\mathfrak a+(\log\mathrm N\mathfrak m-dt)-\sum_{w\ne w_0}m_w(\log w(\mu)-t)$ then gives $\mu\in\operatorname{box}(D_0,t)$ with $D_0=\max(C,|\log\mathrm N\mathfrak a|+1+d(R+C))$. Take $D=D_0+1$; this proves~(a).

\emph{Wilton bound on boxes.} Choose $V$ smooth with $V=1$ where $e^{-D_0}\le|u_w|\le e^{D_0}$ for all $w$ and supported where $e^{-D}<|u_w|<e^D$. By (W) there is $M_0$ with $|\sum_\mu\beta'(\mu)\theta(\mu)|\le M_0$ for all $t\ge0$ and all $\theta$, where $\beta'(\mu)=\overline{c'(\mu)V(e^{-t}\mu)}$ and $c'(\mu)=b(\mathfrak m)\mathrm N\mathfrak m^{-1/2}$ if $\mu\cO=\mathfrak a\mathfrak m$, $c'(\mu)=0$ otherwise; $\beta'$ is supported in $\operatorname{box}(D,t)$.

\emph{Decoupling.} Let $U,H\subset\cO$ be finite, $\nu_i$ distinct with $\mu-\nu_i\in H$ for $\mu\in U$, and $\gamma$ on $U$ with $|\sum_\mu\gamma(\mu)\theta(\mu)|\le M_1$ for every $\theta$. Choose an integer $m$ exceeding $w(a-b)$ for all differences $a-b$ of the finitely many elements involved; then such elements are congruent modulo $m\cO$ only if they are equal (a nonzero element of $m\cO$ has norm at least $m^d$). Expanding $\mathbf 1[\mu-\nu_i=h]$ in the $m^d$ characters $\chi$ of $\cO/m\cO$,
\[
 \sum_{i,\mu}f_ig(\mu-\nu_i)\gamma(\mu)=m^{-d}\sum_\chi\Bigl(\sum_if_i\overline{\chi(\nu_i)}\Bigr)\Bigl(\sum_\mu\gamma(\mu)\chi(\mu)\Bigr)\Bigl(\sum_{h\in H}g(h)\overline{\chi(h)}\Bigr),
\]
and $xy\le x^2+y^2$ with Parseval bounds this by $M_1(\sum|f_i|^2+\sum_{h\in H}|g(h)|^2)$.

\emph{Smooth expansion.} On pairs $(u,v)$ of points of $\C^{\text{arch. places}}$ with all coordinates nonzero put $\operatorname{pos}(u,v)=\log\prod_w|v_w|^{m_w}-\log\mathrm N\mathfrak a$ and $\Psi_{B,T}(u,v)=\phi(v/u)e^{iT\operatorname{pos}(u,v)}\beta(B\operatorname{pos}(u,v))$. Multiply by a fixed smooth cutoff equal to $1$ on the compact set $K$ where all $e^{-D}\le|u_w|,|v_w|\le e^D$. Derivatives of order at most $2n'$, $n'=\lceil(n+1)/2\rceil$ with $n$ the real dimension, are $O(T^{2n'})$ uniformly, as $B\le T$. Fourier inversion and integration by parts \cite[Chapter~6]{SS03} give $|\sum_j\beta_j\Psi_{B,T}(p_j)|\le C_1T^N\sup_\Theta|\sum_j\beta_j\Theta(p_j)|$ for points $p_j\in K$, with $N=2n'$ and $\Theta$ running over the additive characters of the real vector space.

\emph{Assembly.} Put $p_{i,\mu}=(e^{-t}\operatorname{emb}\nu_i,e^{-t}\operatorname{emb}\mu)\in K$. Then $\operatorname{pos}(p_{i,\mu})=\log\mathrm N\mathfrak m-dt$ when $\mu\cO=\mathfrak a\mathfrak m$, so $\operatorname{Entry}(\nu_i,\mu)=e^{iTdt}\beta'(\mu)\Psi_{B,T}(p_{i,\mu})$ for $\mu\in\operatorname{box}(D,t)$, using (a) and $V(e^{-t}\mu)=1$ on $\operatorname{box}(D_0,t)$. Each $\Theta(p_{i,\mu})$ factors as $\theta_1(\nu_i)\theta_2(\mu)$ with additive characters $\theta_1,\theta_2$ of $\cO$. The decoupling step with $U=\operatorname{box}(D,t)$, $H=\operatorname{ball}(2e^{D+t})$, $f_i\theta_1(\nu_i)$ and $\gamma=\beta'\theta_2$ bounds each $|\sum\beta_{i,\mu}\Theta(p_{i,\mu})|$ by $M_0(\sum|f_i|^2+\sum_H|g|^2)$, and the smooth expansion gives~(b) with $M=C_1M_0$.
\end{proof}

\begin{proposition}[Wilton bound and family diagonal]\label{ch7:prop-wilton}
For every sufficiently large finite set $S$ of finite places, $\mathsf B_0$ satisfies the Wilton bound~(W): for every nonzero ideal $\mathfrak a$ and every smooth compactly supported $V$ on $F_\R$ supported inside $(F\otimes\R)^\times$, uniformly in $y\ge1$ and in the additive characters $\theta$ of $\cO$,
\[
 \Bigl|\sum_{0\ne\mu\in\mathfrak a}\mathsf B_0\bigl((\mu)\mathfrak a^{-1}\bigr)\,\mathrm N\bigl((\mu)\mathfrak a^{-1}\bigr)^{-1/2}\,V(\mu/y)\,\theta(\mu)\Bigr|\ll_{\pi,S,\mathfrak a,V}1 .
\]
Consequently the family diagonal holds for $\mathsf B_0$.
\end{proposition}

\begin{proof}
\emph{The Whittaker function.} We use the realisation of $\pi$ in the space of cusp forms. Choose a nonzero smooth $K$-finite cusp form $f$ in $\pi$, fixed by an open compact subgroup, spherical outside finitely many places. It is bounded, say by $C$, by its rapid decay on Siegel sets and reduction theory \cite[\S\S4--5]{BJ79}. Let $X=\A_F/F$, compact with Haar probability measure, and $\psi$ a nontrivial character of $\A_F$ trivial on $F$, of conductor $\cO_v$ at almost all $v$; the characters of $X$ are $u\mapsto\psi(\mu u)$, $\mu\in F$ \cite[\S4]{Tat50}. Write $n(u)$ for the upper unipotent matrix and $a(t)=\operatorname{diag}(t,1)$, and put $W(g)=\int_Xf(n(u)g)\overline{\psi(u)}\,du$. Cuspidality and completeness of characters give $g$ with $W(g)\ne0$; fix it and put $w(t)=W(a(t)g)$.

\emph{The Hecke recursion.} Outside a finite set $S_0$ of places, $g_v$ is integral, $f$ is right spherical and $\psi_v$ has conductor $\cO_v$. For a uniformiser $\varpi$ at such $v$, $q=q_v$, and an idele $t$ with $|t_v|=1$, put $W_j=w(t\varpi^j)$. Then $W_{-1}=0$, and the Hecke operator of the double coset of $\operatorname{diag}(\varpi,1)$, whose right cosets are $n(b)a(\varpi)$ for $b$ modulo $\varpi$ and $\operatorname{diag}(1,\varpi)$, gives $qW_{j+1}+\alpha_v\beta_vW_{j-1}=\sqrt q(\alpha_v+\beta_v)W_j$ for $j\ge0$. Hence $q^{j/2}W_j=W_0\,h_j(\alpha_v,\beta_v)$. For $S\supseteq S_0$ large enough to contain the places of a finite unit congruence level for $w$, every idele $t$ whose finite part has integral ideal $\mathfrak m$ prime to $S$, with components close enough to $1$ at $S$, satisfies
\[
 w(t)=\mathsf B_0(\mathfrak m)\,\mathrm N\mathfrak m^{-1/2}\,h(t_\infty),\qquad h(x)=w((x,1)),
\]
with $h$ extended by zero off $(F\otimes\R)^\times$.

\emph{Good weights.} Put $c(\mu)=\mathsf B_0((\mu)\mathfrak a^{-1})\mathrm N((\mu)\mathfrak a^{-1})^{-1/2}$ for nonzero $\mu\in\mathfrak a$ and $c=0$ elsewhere on $\cO$. Call a function $H$ on $F_\R$ \emph{good} if there is $D$ with $|\sum_{i\in I,j\in J}c(i-j)H(x(i-j))\theta(i-j)|\le D(|I|+|J|)$ for all $x\in(F\otimes\R)^\times$, all finite $I,J\subset\cO$ and all $\theta$. We show that $h$ is good. Split $I$ and $J$ into residue classes modulo $\mathfrak aL$, for an integer $L$ divisible deeply enough at the places of $S$ that $1+L\cO_v$ lies in the level and consists of units. For a pair of classes with a contributing difference $\nu$, choose a finite idele $z$ generating $\mathfrak a$ locally and equal to $\nu$ at $S$. For every difference $\mu\ne0$ of the pair, $\mu/z\in1+L\cO_v$ at $S$, and the identity above gives $c(\mu)h(x\mu)=W(a(\mu)a((x,z^{-1}))g)$, the $\mu$-th Fourier coefficient on $X$ of $u\mapsto f(n(u)a((x,z^{-1}))g)$; at $\mu=0$ both sides vanish by cuspidality. Integrating this function against $\sum_{i\in I'}\theta(i)\overline{\psi(iu)}$ times the conjugate of the analogous sum over $J'$, Cauchy--Schwarz and orthogonality bound the class sum by $C\sqrt{|I'||J'|}$, and there are finitely many pairs of classes.

Goodness is preserved by finite sums, by multiplicative translation, by integration of translates against integrable densities, and by multiplication by a smooth compactly supported function $U$ on $F_\R$: Fourier inversion writes $U(x\mu)$ as an integral of additive characters in $\mu$ with finite total weight $\|\hat U\|_1$, which are absorbed into $\theta$. Smoothing $h$ multiplicatively by a smooth probability density supported near $1$ gives a smooth good $k$ with $k(1)\ne0$. With a smooth cutoff $U$ supported inside $(F\otimes\R)^\times$, $U(1)=1$, the function $Q=|kU|^2$ is good, finitely many translates of $Q$ add up to a good smooth $P$ positive on $\operatorname{supp}V$, and $V=P\cdot(V/P)$ is good. Finally, for $x=1/y$ the contributing differences form a finite set. Taking for $J$ a large integral cube in a $\Z$-basis of $\cO$ and for $I$ the cube enlarged by the largest coordinate of these differences, $|I|\le2|J|$ and each contributing $\mu$ occurs exactly $|J|$ times; dividing the good bound by $|J|$ gives the Wilton bound with constant~$3D$.

\emph{The family diagonal.} Let $b=\mathsf B_0$, let $\phi$ be the kernel of Proposition~\ref{ch7:prop-kernel}, and let $N$ be the exponent of Lemma~\ref{ch7:lem-bilinear}; the lemma applies by the Wilton bound just proved. By Lemma~\ref{ch7:lem-moments}(b),(c) and Cauchy--Schwarz, for every $\varepsilon>0$ there is $C_\varepsilon$ with $\sum_{\mathrm N\mathfrak m\le X}|b(\mathfrak m)|/\mathrm N\mathfrak m\le C_\varepsilon X^\varepsilon$. We also use: by Dirichlet's unit theorem, every nonzero $\mu$ with $|\log\mathrm N(\mu\cO)-dt|\le D'$ has an associate in $\operatorname{box}(c_F+D',t)$; $\#\operatorname{ball}(R')\le(3R')^d$, since distinct elements of $\operatorname{ball}(R')$ are distinct modulo $m\cO$ for $m=\lfloor2R'\rfloor+1$; a nonzero $h\in\operatorname{ball}(R')$ lies in at most $j$ primes of norm at least $Q$ when $Q^j>R'^d$; and at most $2dQ$ primes have norm at most $2Q$.

For an admissible family $X$ write $\operatorname{mean}_X(\mathfrak n,\mathfrak m)=\sum_i\rho_i\psi_i(\mathfrak n)\overline{\psi_i(\mathfrak m)}$, and for nonzero ideals $\mathfrak r,\mathfrak n$ put
\[
 \operatorname{excess}_X(\mathfrak n)=\sum_{\mathfrak m}\overline{\operatorname{term}_b(B,\tau,x)(\mathfrak m)}\bigl(\operatorname{mean}_X(\mathfrak n,\mathfrak r\mathfrak m)-\mathbf 1[\mathfrak r\mathfrak m=\mathfrak n]\bigr).
\]
Expanding the waves, the quantity inside the absolute value in the family diagonal at the modulus $\mathfrak q$ is $\sum_{\mathfrak n}\operatorname{term}_c(B,\tau,x+\log\mathrm N\mathfrak r)(\mathfrak n)\operatorname{excess}_{X(\mathfrak q)}(\mathfrak n)$. If $\mathfrak a\mathfrak n=\nu\cO$ with $\mathfrak q\nmid\mathfrak a$, and $X$ satisfies the kernel identity of Proposition~\ref{ch7:prop-kernel} up to $\delta$, then, with $\operatorname{Entry}$ formed for the ideal $\mathfrak a\mathfrak r$ and $x=dt$,
\begin{multline*}
 \Bigl|\operatorname{excess}_X(\mathfrak n)-\sum_\mu\bigl(\mathbf 1[\nu\notin\mathfrak q,\ \mu\equiv\nu\bmod\mathfrak q]-\mathbf 1[\mu=\nu]\bigr)\operatorname{Entry}(\nu,\mu)\Bigr|\\
\le\delta\sum_{\mathfrak m}|\operatorname{term}_b(B,\tau,x)(\mathfrak m)|,
\end{multline*}
by the kernel identity applied to $\mathfrak a,\mathfrak n,\mathfrak r\mathfrak m,\nu$ and $\phi(1,\dots,1)=1$ when $\nu\notin\mathfrak q$; when $\nu\in\mathfrak q$, $\mathfrak q$ divides $\mathfrak n$ and both sides vanish.

\emph{One ideal class.} Fix $\mathfrak r$ and $\mathfrak a$, let $x=dt\ge0$, $1\le B\le\tau$, $\mathrm N\mathfrak a<Q\le e^x\le Q^2$, let $s$ be a set of ideals $\mathfrak n$ with $\mathfrak a\mathfrak n$ principal and $|x+\log\mathrm N\mathfrak r-\log\mathrm N\mathfrak n|\le1$, and $|f|\le1$ on $s$. Choose generators $\nu_{\mathfrak n}\in\operatorname{box}(C_0,t)$ of $\mathfrak a\mathfrak n$, and let $D,M$ be given by Lemma~\ref{ch7:lem-bilinear} for $\mathfrak a\mathfrak r$ and $C_0$. Write the bracket above as $E_{\mathfrak q}(\mu-\nu)-D_{\mathfrak q}(\nu)D_{\mathfrak q}(\mu-\nu)$ with $D_{\mathfrak q}(h)=\mathbf 1[h\in\mathfrak q]$ and $E_{\mathfrak q}(h)=\mathbf 1[0\ne h\in\mathfrak q]$. All $\nu_{\mathfrak n}$ and $\mu-\nu_{\mathfrak n}$ lie in $H=\operatorname{ball}(2e^{D+t})$, and each nonzero $h\in H$ lies in at most a bounded number $j_0$ of primes of $M(Q)$. For the $E$-part, choose unimodular $\varepsilon_{\mathfrak q}$ and apply Lemma~\ref{ch7:lem-bilinear}(b) once with $g=\sum_{\mathfrak q}\varepsilon_{\mathfrak q}E_{\mathfrak q}$, $|g|\le j_0$; for the $D$-part apply it for each $\mathfrak q$ and sum. With $\#s,\#H\ll e^x$ and $\#M(Q)\ll e^x$, this gives
\[
 \sum_{\mathfrak q\in M(Q)}\Bigl|\sum_{\mathfrak n\in s}f(\mathfrak n)\operatorname{excess}_{X(\mathfrak q)}(\mathfrak n)\Bigr|\le M_{\mathfrak a}\tau^Ne^x,
\]
provided $\delta\sum_{\mathrm N\mathfrak m\le e^{x+1}}|\operatorname{term}_b(B,\tau,x)(\mathfrak m)|\le Q^{-1}$. Splitting a general $f$ into the $h$ ideal classes gives the same bound with $\sum_cM_{\mathfrak a_c}$, for representatives $\mathfrak a_c$ of the inverse classes.

\emph{Choice of parameters.} Take $k\ge2N+5$, $l\ge1$, $R$, and the families of Proposition~\ref{ch7:prop-kernel} with this $l$ and $A=5l+3$. Let $B$ be large, $\tau\in[B^k,2B^k]$, $x\in[l\log B,(2l-k^2)\log B]$, $\mathrm N\mathfrak r\le R$, and $Q=B^l$, so $Q\le e^x\le Q^2$. Then $\sum_{\mathrm N\mathfrak m\le e^{x+1}}|\operatorname{term}_b(\mathfrak m)|\le C_1e^{2x+2}\le B^{4l+2}$, so the condition on $\delta=B^{-(5l+3)}$ holds. The function $f(\mathfrak n)=\operatorname{term}_c(B,\tau,x+\log\mathrm N\mathfrak r)(\mathfrak n)$ is bounded by $L\,e^{-(x-1)/2}$ with $L=\max\{|c(\mathfrak a)|:\mathrm N\mathfrak a\le\mathrm N\mathfrak r e^{x+1}\}$. Hence the left side of the family diagonal is at most
\[
 Le^{-(x-1)/2}B\tau^Ne^x\le L\,e^{1/2}B(2B^k)^NB^{(2l-k^2)/2}\le L\,B^{l-8},
\]
because $k^2\ge(2N+5)k\ge2Nk+2N+19$ for $k\ge2N+5$.
\end{proof}

Two lemmas turn functional equations into reflection. In both, $a$ is a complex function on nonzero integral ideals with $\sum_{\mathrm N\mathfrak n\le Z}|a(\mathfrak n)|^2/\mathrm N\mathfrak n\ll_\delta Z^\delta$ for every $\delta>0$ and $Z\ge1$.

\begin{lemma}[mean-square reflection]\label{ch7:lem-slow}
Fix integers $k\ge1$ and $A\ge0$. For all large $l$, all large $B$ (depending on $l$), every $\tau\in[B^k,2B^k]$, every prime $\mathfrak q$ with $\mathrm N\mathfrak q$ a rational prime in $[B^l,2B^l]$, $u=\log\mathrm N\mathfrak q$ and every real $\kappa$ with $|\kappa-2u|\le k^2\log B$, the following implies that $a$ reflects at $(\mathfrak q,B,\tau,k)$ with centre $\kappa$. For each admissible $\psi$ of modulus $\mathfrak q$ there are $\eta\in[\frac14,1]$ and functions $L$, holomorphic on the open strip $\frac12-\eta<\operatorname{Re}s<\frac32+\eta$, and $\gamma$, holomorphic on $\frac12-\eta<\operatorname{Re}s<\frac12$, both continuous and of polynomial vertical growth on the closed strips, with:
\begin{enumerate}[label=(\roman*)]
\item $L(s)=\sum_{\mathfrak n}a(\mathfrak n)\psi(\mathfrak n)\mathrm N\mathfrak n^{-s}$, absolutely, for $\operatorname{Re}s>1$;
\item on $\operatorname{Re}s=\frac12-\eta$, $L(s)=\gamma(s)\overline{L(1-\bar s)}$ and $|\gamma(s)|\le e^{2\eta u}(B(1+|\operatorname{Im}s|))^A$;
\item $|L(s)|\le e^{u/64}B\sqrt{1+|\operatorname{Im}s|}$ for $\frac7{16}+\eta\le\operatorname{Re}s\le\frac32+\eta$;
\item $\gamma(\frac12+it)=\varepsilon e^{-i\vartheta(t)}$ with $|\varepsilon|=1$, $\vartheta$ real and differentiable, and $|\vartheta'(t)-\kappa|\le B^{-8}$ for $|t-\tau|\le B^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $z=\frac12+i\tau$, $Z=e^{u/2}$ and $P(s)=\sum_{\mathrm N\mathfrak n\le Z}(1-\mathrm N\mathfrak n/Z)a(\mathfrak n)\psi(\mathfrak n)\mathrm N\mathfrak n^{-s}$. For $\operatorname{Re}s=\frac12+\eta$, $P(s)=\frac1{2\pi i}\int_{\operatorname{Re}v=1}L(s+v)Z^v\frac{dv}{v(v+1)}$, since $\frac1{2\pi i}\int r^v\frac{dv}{v(v+1)}$ is $1-1/r$ for $r>1$ and $0$ for $r\le1$. Moving to $\operatorname{Re}v=-\frac1{16}$ picks up $L(s)$, and (iii) bounds the new integral by $O(Z^{-1/16}e^{u/64}B\sqrt{1+|\operatorname{Im}s|})$. By (ii), with $P^*(s)=\overline{P(1-\bar s)}$, on $\operatorname{Re}s=\frac12-\eta$
\[
 |L(s)-\gamma(s)P^*(s)|\ll e^{2\eta u-u/64}(B(1+|\operatorname{Im}s|))^{A+1}.
\]
Let $H(w)=\int\beta(v)e^{-wv}dv$, which is $O_j((1+|\operatorname{Im}w|)^{-j})$ on $|\operatorname{Re}w|\le1$. Fourier inversion and (i) give $W_a(B,\tau,\psi)(x)=\frac1{2\pi i}\int H(w)e^{Bxw}L(z+Bw)\,dw$ along $\operatorname{Re}w=1/B$. Shift to $\operatorname{Re}w=-\eta/B$ and replace $L$ by $\gamma P^*$; the error is $O(B^{-6})$ for $|x-2u|\le4k^2\log B$ once $l\ge64(4k^2+(k+3)(A+1)+6)$. Move the remaining integral to $\operatorname{Re}w=0$ and replace $\gamma(z+iBt)$ by $\gamma(z)e^{-iB\kappa t}$; by (iv) and the mean value theorem the error in this factor is at most $B^{-7}|t|$ for $|t|\le B$ and at most $2B^{-6}|t|^6$ otherwise, so the integral error is $O(B^{-6}\int|P(z+iBt)|(1+t^2)^{-1}dt)$. Inverting termwise, the main term is $\gamma(z)$ times the conjugate of $W_a(B,\tau,\psi)(\kappa-x)$ with coefficients multiplied by the cutoff $(1-\mathrm N\mathfrak n/Z)_+$. Over an admissible family, whose total weight is at most $2$ by~(S), the family norm of $P(z+iBt)$ is $O_l(B^{1/2})$ by~(S), because $Z^2=\mathrm N\mathfrak q$; so both errors have family norm $O(B^{-11/2})$. The reflected sum involves only $\mathrm N\mathfrak n\le e^{\kappa-x+1}\le ZB^{-6}$, so removing the cutoff costs the same order. Squaring gives the bound $B^{-8}$ of reflection, with the phases $\gamma(z)$, which do not depend on~$x$.
\end{proof}

\begin{lemma}[reflection from a two-step difference equation]\label{ch7:lem-difference}
Suppose moreover $a(\cO)=1$, and that for a fixed integer $m\ge0$ and constants $c_0>0$, $C\ge0$, for all but finitely many primes $\mathfrak q$, every $B\ge1$ and every admissible $\psi$ for $(\mathfrak q,B)$, the series $L(s)=\sum a(\mathfrak n)\psi(\mathfrak n)\mathrm N\mathfrak n^{-s}$ converges absolutely for $\operatorname{Re}s>1$ and continues to an entire function of growth $e^{O(1+|\operatorname{Im}s|)}$ on bounded vertical strips. Let $L^*(s)=\overline{L(1-\bar s)}$, suppose that $L/L^*$ has no poles in $\operatorname{Re}s<\frac12$, and that
\[
 L(s-2)L^*(s)=\mathcal P(s)L(s)L^*(s-2),\qquad\mathcal P(s)=c\prod_{j=1}^m(s-\rho_j),
\]
with $|c|=c_0\mathrm N\mathfrak q^4$ and $|\rho_j|\le C+B$. Then $a$ is smooth.
\end{lemma}

\begin{proof}
Put $\gamma=L/L^*$. It is holomorphic of modulus one on the critical line, satisfies $\gamma(s-2)=\mathcal P(s)\gamma(s)$, and grows at most exponentially on bounded strips to the left. Fix $k\ge\max(11,m+2)$, $l$ large as in Lemma~\ref{ch7:lem-slow} with $A=2m+1$, and $B$ large; let $u=\log\mathrm N\mathfrak q$, $\tau\in[B^k,2B^k]$, and $\kappa=2u+\frac12(\log c_0+m\log\tau)$, so that $e^{2\kappa}=|c|\tau^m$ and $|\kappa-2u|\le k^2\log B$. We verify the hypotheses of Lemma~\ref{ch7:lem-slow} with $\eta=1$, using the Phragm\'en--Lindel\"of principle on strips (multiply by $e^{\delta s^2}$ and let $\delta\to0$). Applied to $\gamma(s)e^{2u(s-1/2)}(3+s)^{-m}$ on $-\frac32\le\operatorname{Re}s\le\frac12$, whose modulus is at most $1$ on the right edge and $O(B^m)$ on the left by the recurrence, it gives~(ii). The bound $\sum|a(\mathfrak n)|\mathrm N\mathfrak n^{-5/4}<\infty$, from the moment hypothesis and Cauchy--Schwarz, gives~(iii) on $\operatorname{Re}s\ge\frac54$, and the functional equation with the principle for $L(s)(3+s)^{-m}$ gives polynomial growth up to $\operatorname{Re}s=\frac52$.

For (iv) fix $s=\frac12+it$ with $|t-\tau|\le B^2$, put $e_0=B^2/\tau\le B^{-9}$ and
\[
 G(w)=\gamma(w)\exp\bigl(\kappa(w-s)+(w-s)^2/\tau\bigr)
\]
on $-\frac72\le\operatorname{Re}w\le\frac12$. On the right edge $|G|\le1$; on the left, $\gamma(w)=\mathcal P(w+2)\mathcal P(w+4)\gamma(w+4)$ and $|c|^2\tau^{2m}=e^{4\kappa}$ give $|G(w)|\le e^{O_m(e_0)}$, hence throughout. At $w=s-2$, $|G|=|\mathcal P(s)|e^{-2\kappa+4/\tau}\ge e^{-O_m(e_0)}$, because $|s-\rho_j|\ge\tau-O(B^2)$. Schwarz's lemma on the unit disc about $s-2$ then gives $G'/G(s-2)=O_m(e_0)$. Logarithmic differentiation gives $G'/G(s-2)=\gamma'/\gamma(s)+\sum_j(s-\rho_j)^{-1}+\kappa-4/\tau$, and the sum is $O_m(1/\tau)$. So $|\gamma'/\gamma(s)+\kappa|\ll_me_0$, and the phase $\vartheta$ of $\gamma$ on the critical line satisfies $|\vartheta'-\kappa|\le B^{-8}$ in the window. Lemma~\ref{ch7:lem-slow} now gives reflection for every such $\tau$ and $\mathfrak q$, which is smoothness.
\end{proof}

Smoothness of the coefficients comes from functional equations. Let $\Gamma_\R(z)=\pi^{-z/2}\Gamma(z/2)$ (here $\pi$ is the circle constant).

\begin{proposition}[smooth reflection after one twist]\label{ch7:prop-smooth}
Suppose that at every nonspherical place $v$ of $\pi$ a depth $h_v>0$ is fixed such that for every unitary Hecke character $\xi$ of conductor $\mathfrak f$ of exponent at least $h_v$ at each such $v$, the series $L(s)=\sum\mathsf B(\mathfrak n)\xi(\mathfrak n)\mathrm N\mathfrak n^{-s}$ continues to an entire function and
\[
 \Lambda(s)=\bigl(D\,\mathrm N\mathfrak f^2\bigr)^{s/2}\prod_{j=1}^{2d}\Gamma_\R(s+\mu_j)\,L(s)
\]
is entire, bounded in vertical strips, and equals $\varepsilon\overline{\Lambda(1-\bar s)}$ with $|\varepsilon|=1$, where $D>0$ is fixed, $\operatorname{Re}\mu_j>-\frac12$ and $|\mu_j|$ is bounded by a constant plus the size of the infinity type of~$\xi$. Then there is a unitary Hecke character $\chi$, of conductor divisible by all nonspherical primes, such that $\mathsf B\chi$ is smooth.
\end{proposition}

\begin{proof}
\emph{The auxiliary character.} For each rational prime $p$ below a nonspherical place $v$, the image under the local norm of $1+\mathfrak p_v^{h_v}$ contains all sufficiently deep rational principal units, because it contains the $[F_v:\Q_p]$-th powers of units close to $1$, which the $p$-adic logarithm identifies with an open subgroup. Take a character of $(\Z/p^{M+1}\Z)^\times$ nontrivial on $1+p^M$, with $M\ge2$ large for all $v$ above $p$, combine these by the Chinese remainder theorem into a Dirichlet character, and pull the corresponding idele class character of $\Q$ back to $F$ by the norm. The result $\chi$ has conductor exponent greater than $h_v$ at every nonspherical $v$.

\emph{Moments.} Put $a=\mathsf B\chi$. By Lemma~\ref{ch7:lem-moments}(c), applied with $n_0>1/\delta$ and $T=Z^{1/n_0}$, $\sum_{\mathrm N\mathfrak n\le Z}|a(\mathfrak n)|^2/\mathrm N\mathfrak n\ll_\delta Z^\delta$, and by Cauchy--Schwarz the series $\sum a(\mathfrak n)\mathrm N\mathfrak n^{-s}$ converges absolutely for $\operatorname{Re}s>1$.

\emph{The difference equation.} Let $\mathfrak q$ be a prime outside the conductor of $\chi$ and $\psi$ admissible for $(\mathfrak q,B)$. Then $\psi$ has conductor exactly $\mathfrak q$: its archimedean component is $-1$ at $-1$ (one odd angular exponent) and its finite components away from $\mathfrak q$ are trivial, so $\psi_{\mathfrak q}(-1)=-1$. Hence $\xi=\chi\psi$ has conductor $\mathfrak f=\operatorname{cond}(\chi)\mathfrak q$, satisfies the depth hypothesis, and has infinity type with $|\mu_j|\le C'+B$. With $Q=D\,\mathrm N\mathfrak f^2$, the functional equation and Stirling's formula give exponential growth on bounded strips, and
\[
 \frac L{L^*}(s)=\varepsilon\,Q^{1/2-s}\prod_j\frac{\Gamma_\R(1-s+\bar\mu_j)}{\Gamma_\R(s+\mu_j)},
\]
which has no poles in $\operatorname{Re}s<\frac12$, since $\operatorname{Re}\mu_j>-\frac12$. By $\Gamma_\R(z+2)=z\Gamma_\R(z)/(2\pi)$, replacing $s$ by $s-2$ multiplies this quotient by $Q^2\prod_j(1-s+\bar\mu_j)(s-2+\mu_j)/(2\pi)^2$, a polynomial of degree $4d$ whose leading coefficient has modulus $D^2(\mathrm N\operatorname{cond}\chi)^4\mathrm N\mathfrak q^4/(2\pi)^{4d}$ and whose roots have modulus at most $2+C'+B$. Lemma~\ref{ch7:lem-difference} applies, and $a=\mathsf B\chi$ is smooth.
\end{proof}

For the functional equation in Proposition~\ref{ch7:prop-smooth}, compare Jacquet--Langlands \cite[Corollary~11.2]{JL70} on twists of $\GL_2$ by $\GL_1$. The depth and conductor conditions are additional local data. The source gives its difference form in Source Theorem~\ref{ch7:st-shifts}.

\subsection{Tempered families from Weil data}\label{ch7:ssec-weil-data}

This subsection proves the tempered-family property used in Step~4 of Section~\ref{ch7:sec-gl2} (Section~\ref{ch7:ssec-gl2-tempered}). Its input is the Weil structure of Step~3, which we now define precisely. Let $F$ be a number field of degree $n$. A \emph{character of degree $d$} of a topological group $G$ is the trace of a continuous homomorphism $G\to U(d)$. For a bounded measurable function $h$ on $(0,\infty)$ and $\operatorname{Re}s>1$ put
\[
 \ell_h(s)=\sum_{m=p^r}\frac{h(\log m)}{r\,m^s}+\int_0^\infty h(x)k(s,x)\,dx,
\]
where $k(s,x)=\bigl((s-1)e^{-x}+(e^{-sx}-e^{-x})/x\bigr)/(1-e^{-2x})$ and the sum runs over rational prime powers $m=p^r$, $r\ge1$. The kernel $k$ is bounded near $x=0$ and decays exponentially, so the integral is holomorphic on $\operatorname{Re}s>0$, with $\partial_sk=(e^{-x}-e^{-sx})/(1-e^{-2x})$ and $\partial_s^2k=xe^{-sx}/(1-e^{-2x})$.

\begin{definition}\label{ch7:def-weil-data}
\emph{Weil data} over $F$ consist of a topological group $G$, a continuous homomorphism $\mathrm{pos}\colon G\to\R$, elements $\Fr_v\in G$ for the finite places $v$ with $\mathrm{pos}(\Fr_v)=\log\Nv$, and positive measures $\mu_x$ $(x\in\R)$ on $G$ of mass at most $n$ for which every character is measurable, such that, with $h_a(x)=\int a\,d\mu_x$:
\begin{enumerate}[label=(W\arabic*$'$)]
\item for every character $a$ of degree $d$ there are a real $c_a$ and a finite multiset $T_a$ of reals such that $\prod_{\tau\in T_a}(s-i\tau)(s-1-i\tau)\exp(\ell_{h_a}(s)+c_as)$, on $\operatorname{Re}s>1$, extends to an entire function $\Lambda_a$ with $|\Lambda_a(s)|\le C_\delta e^{|s|^{1+\delta}}$ for every $\delta>0$, all of whose zeros lie on $\operatorname{Re}s=\frac12$, and with $\Lambda_a(s)=\varepsilon\overline{\Lambda_a(1-\bar s)}$, $|\varepsilon|=1$; and for $\tau\in T_a$ the function $a-e^{i\tau\,\mathrm{pos}}$ is a character of degree $d-1$;
\item (maximum inequality) there is $C$ such that for characters $g_i$ of degrees $d_i$ and reals $\lambda_i$ with $\sum\lambda_id_i=0$, and $y\ge4$, $\sum_{i,j}\lambda_i\lambda_jK_y(g_i\bar g_j)\le C(\sum|\lambda_i|d_i)^2/y$, where
\[
 K_y(a)=c_a+\operatorname{Re}\int_0^\infty h_a(x)\frac{e^{-x}-e^{-yx}}{1-e^{-2x}}\,dx ;
\]
\item for every character $a$, all large primes $p$ and all $r\ge1$, $(\log p)h_a(\log p^r)=\sum\log\Nv\,a(\Fr_v^j)$, over the pairs $(v,j)$ with $j\ge1$ and $\Nv^j=p^r$;
\item every unitary Hecke character $\psi$ of $F$ is \emph{matched} by a character $\chi$ of degree one: $\chi(\Fr_v)=\psi(v)$ for almost all $v$.
\end{enumerate}
\end{definition}

In the language of Section~\ref{ch7:sec-gl2}, $(\mathrm{pos},\mu_x,c_a,T_a)$ with (W1$'$) and (W2$'$) is an L-group structure of degree $n$ (the scale, the pole sets, the completed $L$-functions and the maximum inequality), and (W3$'$), (W4$'$) together with $\mathrm{pos}(\Fr_v)=\log\Nv$ are the conditions (W1)--(W3) of a Weil structure.

Call an entire function $E$ \emph{symmetric} if it is not identically zero and $E(s)=\varepsilon\overline{E(1-\bar s)}$ with $|\varepsilon|=1$, and call a pair $(h,\beta)$, with $h$ bounded measurable and $\beta\in\C$, \emph{completed} if $\Lambda=P\exp(\ell_h(s)+\beta s+A)$ on $\operatorname{Re}s>1$ for symmetric $\Lambda,P$ and a constant $A$. By (W1$'$), $(h_a,c_a)$ is completed for every character $a$: the polynomial $\prod(s-i\tau)(s-1-i\tau)$ is symmetric since $\overline{1-\bar s-i\tau}=-(s-1-i\tau)$.

\begin{lemma}[functional equations determine local data]\label{ch7:lem-local-data}
\begin{enumerate}[label=(\arabic*)]
\item Suppose that the pairs $(a,\beta)$ and $(b,\beta')$ are completed and that $a(\log p^r)=b(\log p^r)$ for all large primes $p$ and all $r\ge1$, then $a(\log m)=b(\log m)$ for every prime power $m$, $a=b$ almost everywhere, and $\operatorname{Re}\beta=\operatorname{Re}\beta'$.
\item Let $\chi$ be a character of degree one of a group with elements $\Fr_v$, matching a primitive unitary Hecke character $\psi$ of conductor $\mathfrak f$, whose archimedean factor at $v\mid\infty$ is $\prod_{0\le j<m_v}\Gamma_\R(s+\kappa_v+j)$ with $\operatorname{Re}\kappa_v\ge0$ and $m_v$ the local degree. Let $(h,c)$ be completed with $c$ real, and suppose $(\log p)h(\log p^r)=\sum\log\Nv\,\chi(\Fr_v)^j$ over $\Nv^j=p^r$ for all large $p$. Then this identity holds for all $p$ with $\psi(v)^j$ in place of $\chi(\Fr_v)^j$ (and $\psi(v)=0$ for $v\mid\mathfrak f$); $h(x)=\sum_{v\mid\infty}\sum_{0\le j<m_v}e^{-(\kappa_v+j)x}$ almost everywhere; and for $\operatorname{Re}s>0$
\[
 c+\operatorname{Re}\int_0^\infty h(x)\frac{e^{-x}-e^{-sx}}{1-e^{-2x}}dx=\tfrac12\log(|d_F|\mathrm N\mathfrak f)+\operatorname{Re}\sum_{v\mid\infty}\sum_{0\le j<m_v}\frac{\Gamma_\R'}{\Gamma_\R}(s+\kappa_v+j).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $d=a-b$. Its prime-power sum involves finitely many primes, so $G(s)=\ell_d(s)+(\beta-\beta')s+(A-A')$ is holomorphic on $\operatorname{Re}s>0$, and $E=\Lambda P'$, $E'=\Lambda'P$ are symmetric with $E=E'e^{G}$. On $\operatorname{Re}s=\frac12$, $1-\bar s=s$, so $E=\varepsilon_1\bar E$ and $E'=\varepsilon_2\bar E'$, whence $e^{G-\bar G}=\varepsilon_1/\varepsilon_2$ off the isolated zeros of $E'$ and, by continuity, everywhere on the line. So $\operatorname{Im}G$ is constant on the line; differentiating twice, $\operatorname{Im}G''(\frac12+it)=0$. Let $\nu$ be $dx/(1-e^{-2x})$ plus $\sum_{m=p^r}(\log p)\,\delta_{\log m}$; then $G''(s)=\int xe^{-sx}d(x)\,d\nu(x)$. The finite complex measure $N=xe^{-x/2}d\,d\nu$ on $(0,\infty)$ therefore has the same Fourier transform as the reflection of $\bar N$ to $(-\infty,0)$, so $N=0$. Hence $d=0$ $\nu$-almost everywhere, which is the first two assertions, and then $G'=\beta-\beta'$ is purely imaginary.

(2) For $\operatorname{Re}\kappa\ge0$, $(\log\Gamma_\R)''(s+\kappa)=\sum_{j\ge0}(s+\kappa+2j)^{-2}=\int_0^\infty xe^{-(s+\kappa)x}(1-e^{-2x})^{-1}dx$, so $\Gamma_\R(s+\kappa)=\exp(\int_0^\infty e^{-\kappa x}k(s,x)dx+\beta_\kappa s+A_\kappa)$. Let $b(\log p^r)=(\log p)^{-1}\sum\log\Nv\,\psi(v)^j$ and $b(x)=\sum_{v\mid\infty}\sum_je^{-(\kappa_v+j)x}$ at the other $x$. Then $\sum_mb(\log m)m^{-s}/r=\log L(s,\psi)$, and $\exp(\ell_b(s)+\beta's)$, with $\beta'=\frac12\log(|d_F|\mathrm N\mathfrak f)+\sum\beta_{\kappa_v+j}$, is the completed Hecke $L$-function up to a constant. By Hecke's theorem \cite[Chapter~VII, Corollary~8.6]{Neu99} it is symmetric, or becomes so after multiplication by $(s-i\tau)(s-1-i\tau)$ when $\psi=|\cdot|^{i\tau}$. So $(b,\beta')$ is completed, and (1) gives the first two assertions and $c=\operatorname{Re}\beta'$; the last formula is the logarithmic derivative of the archimedean factor and the conductor term.
\end{proof}

\begin{lemma}[Euler coefficients of twists]\label{ch7:lem-separate}
Let $G$ carry elements $\Fr_v$ and finite positive measures $\mu_x$ satisfying (W3$'$) and (W4$'$), and suppose that for every primitive unitary Hecke character $\psi$ and every matching $\chi$ the identity $(\log p)h_\chi(\log p^r)=\sum\log\Nv\,\psi(v)^j$ holds for all $p$ and $r$. Let $f$ be the character of a continuous $\rho\colon G\to U(2)$. Then there is a multiplicative function $c$ on nonzero integral ideals with $c(\cO)=1$, $|c(\mathfrak p_v^j)|\le j+1$, and $\sum_jc(\mathfrak p_v^j)z^j=\det(1-z\rho(\Fr_v))^{-1}$ for almost all $v$, such that for all primes $\mathfrak q$ outside a finite set, every primitive $\psi$ of conductor $\mathfrak q$ and every matching $\chi$,
\[
 \sum_{\mathfrak b}c(\mathfrak b)\psi(\mathfrak b)\mathrm N\mathfrak b^{-s}=\exp\Bigl(\sum_{m=p^r}\frac{h_{f\chi}(\log m)}{r\,m^s}\Bigr)\qquad(\operatorname{Re}s>1).
\]
\end{lemma}

\begin{proof}
\emph{Separating characters.} Finitely many Hecke characters, unramified at all finite places, separate integral ideals of equal norm. Fix $w\mid\infty$; for $a\in F^\times$ let $t_i(a)$ be the coordinates of $(\log|a|_{w'})_{w'\ne w}$ in the basis of the logarithms of fundamental units, and take the waves $e^{2\pi it_i(a)}$ and $(\sigma_w(a)/|\sigma_w(a)|)^e\exp(-i\sum_i\theta_it_i(a))$, with $e=\#\mu_F$ and $\theta_i$ an argument of the $e$-th power of the phase of the $i$-th fundamental unit at $w$. They are trivial on units, and evaluating them on a generator of $\mathfrak b^{h_F}$ defines finitely unramified Hecke characters. Two ideals of equal norm with equal values agree: adjust a generator by a unit to equalise the $t_i$; equal norms then equalise the absolute values at $w$, and the last wave equalises the $e$-th powers of the generators.

\emph{Splitting the prime-power measures.} Let $X_m$ be the set of pairs $(v,j)$ with $\Nv^j=m$, so $\#X_m\le n$. For $x\in X_m$ the product over $y\ne x$ of $|(Z-Z(y))/(Z(x)-Z(y))|^2$, with $Z$ a separating character (evaluated on $G$ through its matching character, and on pairs through $\psi(v)^j$), is a nonnegative polynomial $E_x$ on $G$ equal to the indicator of $x$ on $X_m$. Integrating $|1-\sum_xE_x|^2$ against $\nu_m=(\log p)\mu_{\log m}$ by the assumed identity gives $\sum_xE_x=1$ $\nu_m$-almost everywhere, so $\nu_m=\sum_{x=(v,j)}\log\Nv\,P_x$ with probability measures $P_x$, and $\int\chi\,dP_x=\psi(v)^j$ for every primitive matched pair. By (W3$'$) applied to the products of a character $a$ with the separating monomials, $\int a\,dP_x=a(\Fr_v^j)$ for all but finitely many $p$.

\emph{The coefficients.} Put $b_{v,j}=\int f\,dP_x$, so $|b_{v,j}|\le2$. Applied to $f$ and $f\bar f$, the last identity shows that $f$ has zero variance under every $P_x$ outside finitely many $v$. For $\mathfrak q$ outside this set, at $v=\mathfrak q$ the function $f$ is almost surely constant, and at $v\ne\mathfrak q$ so is $\chi$ (its mean has modulus one); either way $\int f\chi\,dP_x=b_{v,j}\psi(v)^j$. Let $c(\mathfrak p_v^k)$ be the coefficient of $z^k$ in $\exp(\sum_jb_{v,j}z^j/j)$, bounded by that of $(1-z)^{-2}$, and extend multiplicatively. At good $v$, $b_{v,j}=\operatorname{tr}\rho(\Fr_v)^j$ gives the determinant, and the decomposition of $\nu_m$ gives the Dirichlet series identity.
\end{proof}

\begin{lemma}[conductors from the maximum inequality]\label{ch7:lem-conductor-max}
Let $K_y$ $(y\ge4)$ be real functions on the characters of $G$, invariant under conjugation and satisfying the inequality of (W2$'$). Let $f$ be a character of degree two with $K_y(1),K_y(f),K_y(f\bar f)=O(\log y)$. For each integer $l\ge1$ and large $B$ let each prime $\mathfrak q\in M(B^l)$ carry a family of characters $\chi$ of degree one such that, at $y=e^B$, $K_y(\chi)=K_y(1)+\frac12\log\mathrm N\mathfrak q+O(B/y)$ and $K_y(\chi\bar\theta)=K_y(1)+\frac12\log D+O(B/y)$, where $D=\mathrm N\mathfrak q\,\mathrm N\mathfrak r$ for members of the families of distinct primes $\mathfrak q,\mathfrak r$ and $1\le D\le\mathrm N\mathfrak q$ for members of the same family, and $K_4(\chi)-K_4(1)=\frac12\log\mathrm N\mathfrak q+O(\log B)$ with constant independent of $l$. Then there is $A$, independent of $l$, with $|K_4(f\chi)-\log\mathrm N\mathfrak q|\le A\log B$ for all family members, once $B$ is large; and at $y=e^B$, except for at most $B^{21}$ primes $\mathfrak q$, $K_y(f\chi)$ varies by at most $B^{-9}$ within each family.
\end{lemma}

\begin{proof}
Apply the inequality to $\bar f,1,\chi_i,\theta_i$ with weights $R,-2R,1,-1$ (total degree $0$). Using conjugation invariance and the bounds for $K_y(f\bar f),K_y(f),K_y(1)$,
\begin{multline*}
 2R\sum_i\bigl[K(f\chi_i)-K(f\theta_i)-2(K(\chi_i)-K(\theta_i))\bigr]\\+\sum_{i,j}\bigl[K(\chi_i\bar\chi_j)-K(\chi_i\bar\theta_j)-K(\theta_i\bar\chi_j)+K(\theta_i\bar\theta_j)\bigr]\le C'(R^2\log y+m^2/y).
\end{multline*}
At $y=4$, with the single pair $(\chi,1)$ and $R=\pm\log B$, the double sum is $2(K(1)-K(\chi))=O((\log B)^2)$, and dividing by $2\log B$ gives $|K(f\chi)-K(f)-2(K(\chi)-K(1))|\ll\log B$, whence the first claim. At $y=e^B$, pick for each of $m$ bad primes a pair $\chi_i,\theta_i$ in its family with $K(f\chi_i)-K(f\theta_i)>B^{-9}$, and take $R=B^{10}$. The cross terms are at least $2Rm(B^{-9}-O(B/y))$, while in the double sum the off-diagonal conductor terms cancel in groups of four and the diagonal ones are at least $-B/4-O(B/y)$ each. This gives $Bm\ll B^{21}+(R+m)^2B/y$, and $m=O(B^l)$, so $m\le B^{21}$ for large $B$.
\end{proof}

\begin{lemma}[a common height]\label{ch7:lem-common-height}
Let $r\ge1$, $d\ge0$. For $B$ large (depending on $d,r$), $k\ge8(14r+13)$ and $y=e^B$, and for every family of measurable $a_j$ on $(0,\infty)$ with $|a_j|\le d$, indexed by vectors $p_j\in[-B,B]^{r-1}$ with $|a_i(\xi)-a_j(\xi)|\le d\,\xi\|p_i-p_j\|_\infty$ almost everywhere, there are $\tau\in[B^k,2B^k]$ and a real $c$ with $|\operatorname{Re}D_j(t)-c|\le B^{-9}$ for all $j$ and all $|t-\tau|\le B^2$, where
\[
 D_j(t)=\int_0^\infty a_j(\xi)\frac{e^{-y\xi}-e^{-(1/2+it)\xi}}{1-e^{-2\xi}}\,d\xi .
\]
\end{lemma}

\begin{proof}
Append the coordinate $u=t-\tau\in[-B^2,B^2]$ to the index vectors, so that the family is indexed by $t_i=(u_i,p_i)\in[-b^2,b^2]^r$ with $b=\lceil B\rceil$, and we must find a height $X'$ and $z$ with $|D_i(X'+u_i)-z|\le2b^{-10}$ for all $i$. For two indices with $\eta=\|t_i-t_j\|_\infty$ and an integer $M$ with $y\ge M+1$, $H=M^2$, we claim $\sum_{0\le m<H}|D_i(X+mH+u_i)-D_j(X+mH+u_j)|\le44d\eta M$. The $e^{-y\xi}$ parts contribute at most $4d\eta/M$ each, by $\xi/(1-e^{-2\xi})\le4e^{\xi/4}$. The rest is a Fourier transform of a function bounded by $8d\eta e^{-\xi/4}$; choosing unimodular phases and applying Cauchy--Schwarz, $\int e^{-\xi/4}|\sum_{m<H}\varepsilon_me^{-imH\xi}|d\xi\le2\sqrt{5H}$, since the off-diagonal integrals are at most $1/H$. Now partition the vectors into at most $b^{14r}$ cells of side $b^{-11}$; within a cell the claim with $M=1$ bounds every discrepancy by $b^{-10}$. For one representative per cell, compared with a fixed index, the claim with $M=N=b^{14r+13}$ bounds the summed discrepancy by $b^3N$; averaging over the $N^2$ heights $X+mN^2$ gives a height at which every representative is within $b^{-10}$ of $z=D_j$ there. With $X=B^k$, $N^4\le B^k$, and $c=\operatorname{Re}z$, this gives the claim.
\end{proof}

\begin{proposition}[rough twists from Weil data]\label{ch7:prop-rough-weil}
Let $G$ be a group with $\mathrm{pos}$, $\Fr_v$, measures $\mu_x$ of mass at most $n$, and holomorphic $g_a$ on $\operatorname{Re}s>0$ for characters $a$, with $g_a'(s)-g_a'(y)=\int_0^\infty h_a(x)(e^{-yx}-e^{-sx})(1-e^{-2x})^{-1}dx$ for $y\ge4$, such that $K_y(a)=\operatorname{Re}g_a'(y)$ is invariant under conjugation and satisfies the inequality of (W2$'$). Suppose every unitary Hecke character $\psi$ is matched by a character $\chi$ of degree one, and that for every matching pair, with $\psi$ of conductor $\mathfrak m$ and archimedean parameters $\kappa_v$, $K_y(\chi)=\frac12\log(|d_F|\mathrm N\mathfrak m)+\operatorname{Re}\sum_{v\mid\infty}\sum_{j<m_v}\frac{\Gamma_\R'}{\Gamma_\R}(y+\kappa_v+j)$ and $h_\chi=\sum_{v\mid\infty}\sum_{j<m_v}e^{-(\kappa_v+j)x}$ almost everywhere. Let $f$ be a character of degree two and $c$ multiplicative with $c(\cO)=1$, $|c(\mathfrak p_v^j)|\le j+1$, such that for all but finitely many $\mathfrak q$, every primitive $\psi$ of conductor $\mathfrak q$ and matching $\chi$, with $a=f\chi$, on $\operatorname{Re}s>1$
\[
 \Lambda(s)=P(s)\,e^{g_a(s)}\sum_{\mathfrak b}c(\mathfrak b)\psi(\mathfrak b)\mathrm N\mathfrak b^{-s},
\]
where $P$ is a finite product of factors $(s-i\tau)(s-1-i\tau)$, each with $a-e^{i\tau\,\mathrm{pos}}$ a character of degree one, and $\Lambda$ is entire, $|\Lambda(s)|\le Ce^{|s|^2}$, with zeros only on $\operatorname{Re}s=\frac12$ and $\Lambda(s)=\varepsilon\overline{\Lambda(1-\bar s)}$, $|\varepsilon|=1$. Then $c$ is rough.
\end{proposition}

\begin{proof}
\emph{Poles.} An admissible character is primitive, because its archimedean component takes the value $-1$ at $-1$. A pole parameter $\tau$ would make $e^{i\tau\,\mathrm{pos}}\bar\chi$ a constituent of $f$; by linear independence of characters of degree one there are at most two such constituents, each matching $\mathrm N^{i\tau}\psi^{-1}$, of conductor $\mathfrak q$, which letting $y\to\infty$ in $K_y(\alpha)-K_y(1)$ determines. So $P=1$ for all large $\mathfrak q$.

\emph{Conductors.} For $\operatorname{Re}z\ge0$, $\frac{\Gamma_\R'}{\Gamma_\R}(y+z)-\frac{\Gamma_\R'}{\Gamma_\R}(y)=O(|z|/y)$, and at $y=4$ it is $O(\log(2+|z|))$. Hence the hypotheses of Lemma~\ref{ch7:lem-conductor-max} hold for the admissible families at $\mathfrak q\in M(B^l)$ (quotients of admissible characters have types of size $O(B)$ and conductors $\mathfrak q\mathfrak r$ or dividing $\mathfrak q$), and $K_y(a)=O_a(\log y)$ for fixed $a$. It gives $K_4(f\chi)=u+O(\log B)$ with $u=\log\mathrm N\mathfrak q$, and variation at most $B^{-9}$ of $K_{e^B}(f\chi)$ within each family outside at most $B^{21}$ primes.

\emph{A common phase.} For admissible $\psi,\varphi$ with matching $\chi,\theta$ and $\Delta=\max_v|t_v(\psi)-t_v(\varphi)|$, the quotient has angular type zero, so $\int|\chi-\theta|^2d\mu_x\le n\Delta^2x^2$ and $|h_{f\chi}-h_{f\theta}|\le2n\Delta x$ by Cauchy--Schwarz. Lemma~\ref{ch7:lem-common-height} gives $\tau\in[B^k,2B^k]$ at which $\operatorname{Re}g'_{f\chi}(\frac12+it)-K_{e^B}(f\chi)$ is within $B^{-9}$ of a common constant for $|t-\tau|\le B^2$. With $|\operatorname{Re}g'(\sigma+it)-u|\ll\log B+\log(2+|t|)$ for $\frac14\le\sigma\le5$, choose $\kappa$ twice the real derivative at $\frac12+i\tau$ for one member; then $|\kappa-2u|\le k^2\log B$ and every member has twice its real derivative within $6B^{-9}$ of $\kappa$ in the window.

\emph{The hypotheses of Lemma~\ref{ch7:lem-slow}.} Put $L=\Lambda e^{-g}$. The moment hypothesis and absolute convergence follow from $|c(\mathfrak p_v^j)|\le j+1$, and $\log L$ is bounded on $\operatorname{Re}s\ge2$. The quotient $\Lambda(s)/\Lambda(s+3)$ has modulus one on $\operatorname{Re}s=-1$ by symmetry and is polynomially bounded in $\mathrm N\mathfrak q$, $B$ and $|\operatorname{Im}s|$ on $\operatorname{Re}s=2$; the maximum principle (after division by $(4+s)^m$ and multiplication by $e^{-\delta s^4}$) gives $\log|L(\sigma+it)|\ll1+u+\log B+\log(2+|t|)$ on $[\frac14,5]$. The Borel--Carath\'eodory inequality and Hadamard's three-circle theorem for the logarithm of $L$, zero-free on $\operatorname{Re}s>\frac12$, on discs of radii $1$, $2.32$, $2.45$ about $3+it$ give~(iii) with $\eta=\frac14$. Finally $\gamma(s)=\varepsilon\exp(\overline{g(1-\bar s)}-g(s))$ gives~(ii), and its phase on the critical line is $2\operatorname{Im}g(\frac12+it)$, whose derivative is within $B^{-8}$ of $\kappa$ by the previous step; this is~(iv). Lemma~\ref{ch7:lem-slow}, with $k\ge21$ to absorb the $B^{21}$ exceptional primes into the bad set, gives roughness.
\end{proof}

\begin{proposition}[tempered families from Weil data]\label{ch7:prop-weil-tempered}
Let $G$ carry Weil data over $F$, let $\rho\colon G\to U(2)$ be continuous with character $f$, and let $\alpha_v,\beta_v$ be the eigenvalues of $\rho(\Fr_v)$. Then:
\begin{enumerate}[label=(\alph*)]
\item there is a multiplicative function $c$ on nonzero integral ideals with $c(\cO)=1$, $|c(\mathfrak p_v^j)|\le j+1$ and $c(\mathfrak p_v^j)=h_j(\alpha_v,\beta_v)$ for almost all $v$ and all $j$, which is rough, and whose twists by primitive Hecke characters of all but finitely many prime conductors are the Euler products of Lemma~\ref{ch7:lem-separate};
\item for every $m\ge0$ there are a holomorphic function $L_m$ on $\operatorname{Re}s>0$, all of whose zeros lie on $\operatorname{Re}s=\frac12$, and a finite multiset $T$ of reals with
\[
 \prod_v\prod_{i=0}^m\bigl(1-\alpha_v^i\beta_v^{m-i}\Nv^{-s}\bigr)^{-1}=\frac{L_m(s)}{\prod_{\tau\in T}(s-1-i\tau)}\qquad(\operatorname{Re}s>1).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Every character $a$ of degree $d$ satisfies $|h_a|\le dn$, and $(h_a,c_a)$ is completed. If $\chi$ matches a primitive $\psi$, (W3$'$) and Lemma~\ref{ch7:lem-local-data}(2) give the prime-power identity for $h_\chi$ at all primes, the formula for $h_\chi$ and the formula for $K_y(\chi)$ (take $s=y$); an imprimitive character agrees almost everywhere with the primitive one inducing it, so these hold for all matching pairs.

(a) Lemma~\ref{ch7:lem-separate} gives $c$ with the stated local factors and Dirichlet series. Put $g_a(s)=\int_0^\infty h_a(x)k(s,x)dx+c_as$; then $g_a'(s)-g_a'(y)$ is the integral of Proposition~\ref{ch7:prop-rough-weil} and $\operatorname{Re}g_a'(y)=K_y(a)$. Conjugation invariance of $K_y$: $\overline{\Lambda_a(\bar s)}$ shows that $(h_{\bar a},c_a)$ is completed, as is $(h_{\bar a},c_{\bar a})$, so $c_{\bar a}=c_a$ by Lemma~\ref{ch7:lem-local-data}(1). By the Dirichlet series identity, for $a=f\chi$,
\[
 \Lambda_a(s)=\prod_{\tau\in T_a}(s-i\tau)(s-1-i\tau)\,e^{g_a(s)}\sum_{\mathfrak b}c(\mathfrak b)\psi(\mathfrak b)\mathrm N\mathfrak b^{-s},
\]
and (W1$'$) with $\delta=\frac12$ supplies the remaining hypotheses of Proposition~\ref{ch7:prop-rough-weil}, which gives roughness.

(b) The symmetric power $a=\operatorname{Sym}^m\rho$ is a character of degree $m+1$ with $a(\Fr_v^j)=\sum_{i=0}^m(\alpha_v^i\beta_v^{m-i})^j$. Let $b$ at $\log p^r$ be $(\log p)^{-1}\sum\log\Nv\,a(\Fr_v^j)$ over $\Nv^j=p^r$. Then the Euler product on the left is $D(s)=\exp(\sum_mb(\log m)m^{-s}/r)$, and $b=h_a$ at $\log p^r$ for all large $p$ by (W3$'$), so $u(s)=\sum_m(b-h_a)(\log m)m^{-s}/r$ is holomorphic on $\operatorname{Re}s>0$. Hence $D(s)=\Lambda_a(s)e^{u(s)-g_a(s)}/\prod_{\tau\in T_a}(s-i\tau)(s-1-i\tau)$, and $L_m=\Lambda_ae^{u-g_a}/\prod_{\tau\in T_a}(s-i\tau)$ is holomorphic on $\operatorname{Re}s>0$ with the zeros of $\Lambda_a$, which lie on $\operatorname{Re}s=\frac12$. Take $T=T_a$.
\end{proof}

\subsection{What the chain proves}

Combining Propositions~\ref{ch7:prop-comparison}, \ref{ch7:prop-reflection-to-comparison}, \ref{ch7:prop-good-modulus}, \ref{ch7:prop-wilton} and~\ref{ch7:prop-smooth}: if the rank-two representation $\pi$ admits unit-modulus pairs $(u_w,v_w)$ satisfying (a) and (b) of Definition~\ref{ch7:def-comparison} whose coefficient function $\mathsf A$ is rough, and if the smoothness of Proposition~\ref{ch7:prop-smooth} holds for $\mathsf B$ itself, then the partial standard product of $\pi$ is zero-free in $0<\operatorname{Re}s<\frac12$ off finitely many Euler factors, and $|\alpha_w|=|\beta_w|=1$ off a finite set.

\begin{remark}[how the source completes the chain]\label{ch7:rem-chain}
The implication just stated has two hypotheses, and the source meets them as follows. The first is met by Proposition~\ref{ch7:prop-weil-tempered}, once the Weil data of Step~3 are available; the Weil data themselves, and hence the outcome, are part of Source Theorem~\ref{ch7:st-gl2}.

\emph{The pairs.} They are the eigenvalues of the Frobenius elements in the unitary two-dimensional representation $\rho$ of Section~\ref{ch7:ssec-gl2-correlation}. Condition~(a) is the equality of traces. By Proposition~\ref{ch7:prop-weil-tempered}, a two-dimensional unitary representation of a group with Weil data has rough coefficients, and all its symmetric power products are zero-free off the critical line in $\operatorname{Re}s>0$; the first statement uses the maximum inequality to control conductors, the second the Riemann hypothesis built into the completed $L$-functions. This gives roughness, and condition~(b). The coefficients are allowed to differ from $h_j(u_w,v_w)$ at finitely many places, and the argument is run at places $x$ away from these.

\emph{The twist.} Proposition~\ref{ch7:prop-smooth} gives smoothness not for $\mathsf B$ but for $\mathsf B\chi$, with $\chi$ a deeply ramified Hecke character. The source therefore applies the whole chain to the twisted form $\pi\otimes\chi$, which is again a cusp form on $\GL_2$, and for which the twisted representation $\rho\otimes\chi$ supplies the pairs. Nothing is lost: the proof of Proposition~\ref{ch7:prop-comparison} identifies the pair $(u_w\chi(w),v_w\chi(w))$ with $(\alpha_w\chi(w),\beta_w\chi(w))$ for almost all $w$, and dividing by $\chi(w)$ identifies $(u_w,v_w)$ with $(\alpha_w,\beta_w)$.

What the chain does not supply is $\rho$ itself. That every rank-two cusp form has such a representation is half~(A) of the proof (Sections~\ref{ch7:ssec-gl2-datum}--\ref{ch7:ssec-gl2-correlation}), and it rests on the Gaussian model.
\end{remark}
%%%% ---- end ch7/B3.tex ----

%%%% ---- begin ch7/B4.tex ----
%% Chapter 7, part B4: Ramanujan at every place.
\section{Ramanujan at every place}\label{ch7:sec-every-place}

Theorem~\ref{ch7:thm-main} controls spherical places. We now show that a unitary cuspidal automorphic representation of $\GL_n(\A_F)$ is tempered at \emph{every} place, archimedean and ramified places included. The argument is a second use of the same principle: a bound that holds uniformly for a class of objects closed under a doubling or powering operation must be sharp. It draws on results of three other chapters, which we state first in the form used.

\subsection{Conventions and inputs}

For a finite extension $L$ of $\Q_p$ let $|\cdot|$ be the absolute value character of the Weil group $W_L$, equal to $q^{-1}$ on geometric Frobenius elements. Weil--Deligne representations are complex and Frobenius semisimple. For $a\ge1$ let $\mathrm{Sp}(a)$ be the sum of the characters $|\cdot|^{-(a-1)/2+j}$, $0\le j\le a-1$, with the standard nilpotent monodromy. Every Weil--Deligne representation $\phi$ of $W_L$ is a direct sum of terms $\tau|\cdot|^e\otimes\mathrm{Sp}(a)$ with $\tau$ irreducible of bounded image and $e$ real, unique up to order and isomorphism (see \cite[(4.1.4)--(4.1.5)]{Tat79}, with the special representation centred here by twisting by $|\cdot|^{-(a-1)/2}$). The numbers $e$ are the \emph{central exponents} of $\phi$; we write $E(\phi)$ for their set, and call $\phi$ \emph{tempered} if $E(\phi)\subseteq\{0\}$. A unitary cuspidal representation is \emph{tempered} at a finite place if its local Langlands parameter there, in the unitary normalisation, is tempered, and at an archimedean place if its parameter has bounded image. Satake parameters are unitary-normalised and $q_v$ denotes a residue cardinality.

\begin{inputhyp}{A (exact transfers, Theorem~\ref{ch4:thm-exact-transfers}(a),(c))}
For every finite extension $K/F$ of number fields, every unitary cuspidal representation of $\GL_n$ over $K$ admits, as a sum of unitary cuspidal representations over $F$, an \emph{induction} whose parameter at every finite and real place $v$ of $F$ is the direct sum, over the places above $v$, of the induced local parameters. At finite places unramified in $K$ it takes Satake data to the union of the $f(w/v)$-th roots, and at each embedding it takes the union of the infinitesimal characters over the extending embeddings. Over every $F$, two unitary cuspidal representations of ranks $n$, $m$, the first with unit-modulus Satake data almost everywhere, admit a rank-$nm$ \emph{tensor transfer}, a sum of unitary cuspidal representations, with pairwise products of Satake data and pairwise sums of infinitesimal characters, counted with multiplicity; where both factors are spherical at a finite place, every member of the sum is spherical there.
\end{inputhyp}

\begin{inputhyp}{B (cusp forms as covers, Chapters~\ref{ch:6} and~\ref{ch:8})}
For each number field $F$ there are a topological group $\mathcal H$, a nonempty family of pairs $(c,\tau)$ with $c:\C^\times\to\mathcal H$ a continuous homomorphism and $\tau:F\to\C$ an embedding, and subsets $B_v\subseteq\mathcal H$, nonempty for almost all finite $v$, such that for every unitary cuspidal $\pi$ of $\GL_n$ over $F$ there is a continuous homomorphism $U:\mathcal H\to U(n)$ with: outside a finite set of $v$, the Satake multiset of $\pi$ at $v$ is the eigenvalue multiset of $U(b)$ for every $b\in B_v$; and for every pair $(c,\tau)$ there are $z_i,z'_i\in\C$ with $z_i-z'_i\in\Z$, $\{z_1,\dots,z_n\}$ the infinitesimal character of $\pi$ at $\tau$, and $\tr U(c(u))=\sum_i|u|^{z_i+z'_i}(u/|u|)^{z_i-z'_i}$ for $u\in\C^\times$.
\end{inputhyp}

\begin{inputhyp}{C (exponents of local components, Proposition~\ref{ch4:prop-small})}
Let $\pi$ be unitary cuspidal on $\GL_n$ over $F$. (a) At a finite place $v$ where $\pi$ is spherical, every Satake parameter satisfies $q_v^{-1/2}<|\alpha|<q_v^{1/2}$. (b) At every embedding $\tau$ the restriction to $\C^\times$ of the archimedean parameter is a sum of characters $u\mapsto|u|^{a_i+b_i}(u/|u|)^{a_i-b_i}$ with $a_i-b_i\in\Z$, $\{a_i\}$ the infinitesimal character, and $|\operatorname{Re}(a_i+b_i)|<1$.
\end{inputhyp}

For the ramified places we use two further inputs from Chapter~\ref{ch:4}. Input~D takes the conclusion of Source Theorem~\ref{ch4:st-principal-series}. Its derivation requires the core tensor hypotheses there and the parahoric transfer of Source Theorem~\ref{ch4:st-parahoric}, which assumes a cohomology theory with crystalline comparison. Call a number field $K$ \emph{admissible} if it is a CM field in which every finite place is unramified over the maximal totally real subfield, and which contains $\sqrt{-d}$ for some positive $d\equiv7\pmod8$ and $\sqrt m$ for some positive non-square integer~$m$. Write $\bar u$ for the complex conjugate of a place~$u$.

\begin{inputhyp}{D (tensor transfer at principal series places, Source Theorem~\ref{ch4:st-principal-series})}
Let $K$ be admissible, $w$ a finite place of $K$, and $\pi_1,\pi_2$ unitary cuspidal over $K$, spherical at every finite $u$ with $\bar u=u$, whose Weil group representations at $w$ and $\bar w$ are sums of characters. If $D$ is a finite list of unitary cuspidal representations over $K$ whose Satake data at almost all places are the pairwise products of those of $\pi_1$ and $\pi_2$, then the sum of the parameters at $w$ of the members of $D$ is the tensor product of the parameters of $\pi_1$ and $\pi_2$ at $w$, monodromy included.
\end{inputhyp}

\begin{inputhyp}{E (base change to a principal series place, Proposition~\ref{ch4:prop-principal-series})}
For every unitary cuspidal $\sigma$ of $\GL_n$ over $\Q$ and every prime $p$ there are an admissible $K$, a place $w\mid p$ of $K$ and a nonempty finite list $\mathcal A$ of unitary cuspidal representations over $K$ such that: at almost all finite $u$ the Satake data of the members of $\mathcal A$ together are the $f(u)$-th powers of those of $\sigma$; every member is spherical at every $u$ with $\bar u=u$; at $w$ and $\bar w$ the Weil group representations of the members are sums of characters; and if every member is tempered at $w$ then $\sigma$ is tempered at~$p$.
\end{inputhyp}

\subsection{Spherical and archimedean places}

\begin{theorem}\label{ch7:thm-spherical-arch}
Assume Inputs A, B and~C. Let $\pi$ be a unitary cuspidal representation of $\GL_n$ over a number field $F$, $n\ge1$. Then (1) at every finite place where $\pi$ is spherical its Satake parameters have absolute value one, and (2) $\pi$ is tempered at every archimedean place.
\end{theorem}

\begin{proof}
Let $\mathcal H$, $(c,\tau)$, $B_v$ and $U$ be as in Input~B for $F$ and~$\pi$.

\emph{Almost all places.} Outside a finite set, the Satake multiset of $\pi$ at $v$ is the eigenvalue multiset of a unitary matrix, so it lies on the unit circle.

\emph{Proof of (1).} Let $v$ be spherical with Satake multiset $\{\alpha_1,\dots,\alpha_n\}$. We construct for each $k\ge1$ a list $L_k$ of unitary cuspidal representations, spherical at $v$, whose Satake parameters at $v$ together form the multiset of all $k$-fold products $\alpha_{i_1}\cdots\alpha_{i_k}$. Put $L_1=(\pi)$. Given $L_k$, apply the tensor transfer of Input~A to $(\pi,\sigma)$ for each $\sigma\in L_k$, which is permitted since $\pi$ has unit-modulus Satake data almost everywhere, and concatenate the results. So $\alpha_i^k$ is a Satake parameter at $v$ of a unitary cuspidal representation, and by Input~C(a), $q_v^{-1/(2k)}<|\alpha_i|<q_v^{1/(2k)}$ for every $k\ge1$. Hence $|\alpha_i|=1$.

\emph{Half-integrality over $\Q$.} Let $\sigma$ be unitary cuspidal on $\GL_m$ over $\Q$, take a pair $(c,\tau_0)$ from Input~B for $\Q$, and the corresponding $U$, $z_i$, $z'_i$. Put $\chi_i(u)=|u|^{z_i+z'_i}(u/|u|)^{z_i-z'_i}$. The commuting unitary matrices $U(c(u))$ are simultaneously diagonalisable, so by linear independence of characters the $\chi_i$ are unitary. Hence $\operatorname{Re}(z_i+z'_i)=0$, and since $z_i-z'_i\in\Z$, $2\operatorname{Re}z_i\in\Z$.

\emph{Half-integrality over $F$.} The induction of Input~A from $F$ to $\Q$ turns the infinitesimal characters of $\pi$ at all embeddings of $F$, each of which extends $\tau_0$, into infinitesimal characters of unitary cuspidal representations over $\Q$. So all their entries have real part in $\frac12\Z$.

\emph{Proof of (2).} Fix $\tau$ and $a_i,b_i$ as in Input~C(b). Then $\operatorname{Re}(a_i+b_i)=2\operatorname{Re}a_i-(a_i-b_i)\in\Z$ and $|\operatorname{Re}(a_i+b_i)|<1$, so $\operatorname{Re}(a_i+b_i)=0$ and the characters are unitary. The image of $\C^\times$ is bounded; at a real place $\C^\times$ has index two in the Weil group, so the image of the Weil group is bounded too.
\end{proof}

\noindent Depends on the exact transfers of Theorem~\ref{ch4:thm-exact-transfers}\,\novel{} (Input~A), the cover realisation with archimedean characters assumed in Input~B (for the finite-place data over arbitrary fields see Source Theorem~\ref{ch8:st-all-fields}\,\novel{}) and the exponent bounds of Proposition~\ref{ch4:prop-small} (Input~C).

\subsection{All finite places}

\begin{theorem}[Ramanujan at every place]\label{ch7:thm-every-place}\label{ch7:thm-ramanujan}
Assume Inputs A--E. Then every unitary cuspidal representation of $\GL_n$ over a number field, $n\ge1$, is tempered at every place, finite or archimedean.
\end{theorem}

\begin{proof}
The archimedean places are Theorem~\ref{ch7:thm-spherical-arch}(2). Let $L'/L$ be a finite extension of $p$-adic fields.

\emph{Step 1: formal rules.} Use the decomposition into centred blocks \cite[(2.2.1), (4.1.3)--(4.1.5)]{Tat79}. Restrictions and tensor products of the bounded factors remain bounded and are completely reducible by compactness of the image closure.
Thus (S) $E(\phi\oplus\phi')=E(\phi)\cup E(\phi')$ by uniqueness, and (R) $E(\phi|_{W_{L'}})=E(\phi)$ since the absolute value character restricts to that of $W_{L'}$.
For (T) $E(\phi\otimes\phi')=E(\phi)+E(\phi')$, use the Clebsch--Gordan rule $\mathrm{Sp}(a)\otimes\mathrm{Sp}(b)\cong\bigoplus_{i=0}^{\min(a,b)-1}\mathrm{Sp}(a+b-1-2i)$ for the centred grading and monodromy (cf.~\cite[Problem~2.15.1(m)--(n)]{EGH11}).
Finally, for $\phi$ over $L'$, (M) $E(\phi)\subseteq E(\Ind_{W_{L'}}^{W_L}\phi)$ follows from (S) and (R). On restriction the functions supported on $W_{L'}$ give a copy of $\phi$, complemented by those vanishing there, both stable under monodromy.

\emph{Step 2: a uniform bound.} For $\rho$ unitary cuspidal on $\GL_m$ over a number field $K$ and $w$ finite, $E(\phi_{\rho,w})\subset(-\frac12,\frac12)$. Indeed $\rho_w$ is irreducible, unitary and generic \cite{Sha74}. By Tadi\'c's classification \cite[Theorem~D]{Tad86}, $\rho_w$ is a product of representations $u(\Delta,k)$ and $u(\Delta,k)|\det|^{\alpha}\times u(\Delta,k)|\det|^{-\alpha}$ with $\Delta$ square integrable with unitary central character, $k\ge1$ and $0<\alpha<\frac12$. If some $k\ge2$, the Langlands data would contain the segments of $\Delta|\det|^{(k-1)/2+\beta}$ and $\Delta|\det|^{(k-3)/2+\beta}$, which are linked, contradicting Zelevinsky's description of generic representations \cite[Theorem~9.7]{Zel80}. So $k=1$ throughout, and since the parameter of $\Delta$ is $\tau\otimes\mathrm{Sp}(a)$ with $\tau$ of bounded image, the central exponents are $0$ or $\pm\alpha$.

\emph{Step 3: squaring.} Let $K$ be admissible and $w$ finite. Let $\mathcal C$ be the class of unitary cuspidal $\rho$ over $K$ (any rank) that (a) have unit-modulus Satake data at almost all places, (b) are spherical at every $u$ with $\bar u=u$, and (c) have Weil group representations at $w$ and $\bar w$ that are sums of characters. If $\rho\in\mathcal C$ and $e\in E(\phi_{\rho,w})$, there is $\rho'\in\mathcal C$ with $2e\in E(\phi_{\rho',w})$. Indeed, the tensor transfer of Input~A for $(\rho,\rho)$ gives a list $D$ to which Input~D applies, so $\bigoplus_{\rho'\in D}\phi_{\rho',w}=\phi_{\rho,w}\otimes\phi_{\rho,w}$, and likewise at $\bar w$. Each $\rho'\in D$ lies in $\mathcal C$: products of unit numbers are units, $\rho'$ is spherical where $\rho$ is, and the tensor square of a sum of characters is a sum of characters. By (T) and (S) some $\rho'\in D$ has $2e$ as a central exponent at~$w$. Iterating, $2^i|e|<\frac12$ for all $i$ by Step~2, so $e=0$.

\emph{Step 4: forms over $\Q$.} Let $\sigma$ be unitary cuspidal over $\Q$ and $p$ a prime. By Input~B its Satake data are unit-modulus almost everywhere. Take $K,w,\mathcal A$ from Input~E. Every member of $\mathcal A$ lies in $\mathcal C$ (its Satake data are powers of unit numbers almost everywhere), so by Step~3 every member is tempered at $w$, and by Input~E $\sigma$ is tempered at~$p$.

\emph{Step 5: all number fields.} Let $\pi$ be unitary cuspidal over $F$, $v$ finite above $p$. The induction of Input~A from $F$ to $\Q$ gives unitary cuspidal $\sigma$'s whose parameters at $p$ sum to $\bigoplus_{v'\mid p}\Ind\phi_{\pi,v'}$. By (M) and (S), $E(\phi_{\pi,v})$ lies in the union of the $E(\phi_{\sigma,p})\subseteq\{0\}$.
\end{proof}

\noindent Depends on the chapter theorems of Chapters~\ref{ch:2}, \ref{ch:4} and~\ref{ch:8}, and on Source Theorem~\ref{ch4:st-principal-series} (Input~D, itself resting on Source Theorem~\ref{ch4:st-parahoric}), of which \novel: the exact transfers of Chapter~\ref{ch:4}, Source Theorems~\ref{ch4:st-principal-series} and~\ref{ch4:st-parahoric}, and the cover realisation of Chapter~\ref{ch:8}.

\begin{remark}
Theorem~\ref{ch7:thm-every-place} is not on the route to Theorem~\ref{ch7:thm-main}, and it uses transfers which Theorem~\ref{ch7:thm-main} avoids. Its archimedean clause is what Selberg's eigenvalue bound needs (Chapter~\ref{ch:11}). Note that temperedness at the archimedean places is deduced from the half-integrality forced by a \emph{unitary} cover representation, in the same way as the Ramanujan bound in rank two is deduced from a unitary Frobenius representation in Section~\ref{ch7:ssec-gl2-tempered}.
\end{remark}
%%%% ---- end ch7/B4.tex ----

%%%% ---- begin ch7/B5.tex ----
%% Chapter 7, part B5: a second route to spherical Ramanujan.
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\diag}{\operatorname{diag}}

\section{A second route to spherical Ramanujan}\label{ch7:sec-second-route}

The source contains a second derivation of the Ramanujan bound at spherical places. It replaces the degree-one upgrade (Source Theorem~\ref{ch7:st-degree-one}) by quadratic base change, and the Riemann hypothesis for eigenforms by the zero-free strip of Section~\ref{ch7:sec-analytic}. In the source this route is conditional: its quadratic base change hypothesis is stated but never proved, and no later result uses the route. We record it because its ingredients are classical or proved in this chapter, and because quadratic base change is a theorem of Arthur and Clozel. It therefore gives an independent check on the rank-two and higher-rank mechanisms, with the degree-one places handled by published mathematics.

\subsection{Rank two from the zero-free strip}

\begin{proposition}\label{ch7:prop-rank-two-strip}
Let $\pi$ be a unitary cuspidal representation of $\GL_2$ over a number field $F$, with unitary Satake parameters $\alpha_w,\beta_w$ at the spherical places~$w$. Suppose that the conclusion of Proposition~\ref{ch7:prop-comparison} holds for $\pi$: there is a finite set $T$ of spherical places such that $|\alpha_w|=|\beta_w|=1$ for every spherical $w\notin T$ and, with $H$ the holomorphic function of Proposition~\ref{ch7:prop-divergence}, $H(s)\prod_{w\in T}D_w(s)$ has no zeros in $0<\operatorname{Re}s<\frac12$. Then $|\alpha_w|=|\beta_w|=1$ at every spherical place. Moreover, for every spherical $v$ and every $m\ge1$, with $S$ the set of archimedean and nonspherical places, the product
\[
 \prod_{w\notin S}\prod_{i=0}^m(1-\alpha_w^i\beta_w^{m-i}q_w^{-s})^{-1}
\]
converges absolutely to a finite nonzero number for every $\operatorname{Re}s>1$.
\end{proposition}

\begin{proof}
If a spherical parameter $a$ at $w$ has $|a|>1$, then $w\in T$, because the places outside $T$ have unit parameters. By Proposition~\ref{ch4:prop-small}, $|a|<q_w^{1/2}$. Choose an argument $\vartheta$ of $a$ and put $s_0=(\log|a|+i\vartheta)/\log q_w$. Then $0<\operatorname{Re}s_0<\frac12$ and $q_w^{s_0}=a$, so $D_w(s_0)=0$. Since $H$ is holomorphic at $s_0$, the product $H(s)\prod_{w'\in T}D_{w'}(s)$ vanishes at $s_0$, a contradiction. So both parameters have absolute value at most one. Their product is the value of the unitary central character at a uniformiser, of absolute value one; so both have absolute value one.
The absolute convergence for $\operatorname{Re}s>1$ is now clear, since every $\alpha_w^i\beta_w^{m-i}$ has modulus one and at most $[F:\Q]$ places lie above each rational prime.
\end{proof}

\subsection{Inputs of the second route}

Besides Proposition~\ref{ch7:prop-rank-two-strip} the route uses three results.

\emph{The adelic lattice law.} For each number field $F$, finite place $v$ whose residue cardinality $q$ is a proper prime power, and $n\ge3$, put $K=F_v$ with valuation ring $\cO$ and uniformiser $t$, and $X=\SL_n(F)\backslash\SL_n(\A_F)$. There is a subgroup $\Gamma$ of $\SL_n(K)$ such that: if $(f_A)$ is a family of bounded continuous functions on $X$, indexed by the full $\cO$-lattices $A\subset K^n$, some $f_A$ nonzero, with $f_{\gamma A}(x\gamma^{-1})=f_A(x)$ for $\gamma\in\Gamma$ embedded at $v$, and with $\sum_Bf_B=q^{j(n-j)/2}e_j(z)f_A$ for every $A$ and $1\le j\le n$, the sum over $A\subset B\subseteq t^{-1}A$ with $\dim_{\cO/t\cO}(B/A)=j$, for some $z\in(\C^\times)^n$ with $|\prod z_i|=1$ and $z_i\ne qz_k$ for all $i,k$, then $|z_i|=1$ for all~$i$. This is the specialisation of Source Theorem~\ref{ch7:st-lattice} to the space $X$ with the Haar probability measure.

\emph{Bounded spherical cusp vectors.} For every unitary cuspidal $\pi$ of $\GL_n$ over $F$ and spherical finite place $v$ there is a nonzero bounded continuous function $\varphi$ in the automorphic realisation of $\pi$, right $\GL_n(\cO_v)$-invariant, which has Satake parameter $\alpha$ at $v$ in the sense of Definition~\ref{ch7:def-satake}, $\alpha$ being the unitary Satake parameter of $\pi_v$. (Cusp forms in $\pi$ are rapidly decreasing, hence bounded; the spherical vector of $\pi_v$ tensored with any vector of the other components gives $\varphi$. See Flath's tensor product theorem \cite{Fla79}.)

\emph{Quadratic base change at an inert place} (Arthur--Clozel \cite[Chapter~3, Theorems~4.2 and~5.1]{AC89}, with the local compatibility of base change with the local Langlands correspondence \cite[Theorem~2 and its proof]{Sor10}). For a quadratic extension $L/F$, a finite place $v$ of $F$ inert and unramified in $L$ with $w$ above it, and a unitary cuspidal $\pi$ of $\GL_n$ over $F$ spherical at $v$, there is a finite list of unitary cuspidal representations over $L$ of positive ranks summing to $n$, all spherical at $w$, whose Satake parameters at $w$ together are the squares of those of $\pi$ at~$v$. (The base change of $\pi$ is cuspidal or an isobaric sum $\sigma\boxplus\sigma^\theta$; at $w$ its parameter is the restriction of that of $\pi_v$, which squares the unramified Frobenius eigenvalues.)

\begin{theorem}[second route]\label{ch7:thm-second-route}
Assume the conclusion of Proposition~\ref{ch7:prop-comparison} for every unitary cuspidal representation of $\GL_2$ over every number field, and the adelic lattice law. Then for every number field $F$, $n\ge1$, unitary cuspidal $\pi$ of $\GL_n$ over $F$ and spherical place $v$, every unitary Satake parameter of $\pi$ at $v$ has absolute value one.
\end{theorem}

\begin{proof}
For $j=n$ the Hecke operator is translation by the central element $t$, so $|\prod\alpha_i|=1$ by unitarity of the central character; this settles rank one. Rank two is Proposition~\ref{ch7:prop-rank-two-strip}.

Let $n\ge3$, let $q$ be the residue cardinality of $v$, and suppose first that $q$ is a proper prime power. Take $\varphi$ as in the bounded cusp vector statement. Choose $g$ with $\varphi(g)\ne0$ and write $g=g'h_v$ with $g'$ trivial at $v$ and $h_v$ supported at~$v$. For a lattice $A$ choose $h\in\GL_n(K)$ with $h\cO^n=A$ and put $f_A(x)=\varphi(xg'h)$, with $h$ placed at $v$ and $x$ an adelic representative in $\SL_n$. Right $K_v$-invariance makes this independent of $h$, left rational invariance makes it independent of the representative of $x$, and the functions are bounded and continuous with $f_{h_v\cO^n}(1)\ne0$. Since $g'$ commutes with the $v$-component, $f_{\gamma A}(x\gamma^{-1})=f_A(x)$ for every $\gamma\in\SL_n(K)$.
Write $U=\GL_n(\cO)$. The lattices $B$ in the $j$-th sum correspond under $h^{-1}$ to the $j$-dimensional subspaces of $t^{-1}\cO^n/\cO^n$, on which $U$ acts transitively. The standard subspace corresponds to $d\cO^n$ with $d=\diag(t^{-1}I_j,I_{n-j})$, so the lattices are $hr\cO^n$ for $r$ running once over $UdU/U$, and their sum acts by the Hecke eigenvalue of $UdU$. Multiplication by the scalar $t$ identifies this double coset with that of $\diag(tI_{n-j},I_j)$ after permuting coordinates, so the eigenvalue is $q^{j(n-j)/2}e_{n-j}(\alpha)/\prod_i\alpha_i=q^{j(n-j)/2}e_j(\alpha^{-1})$. By Proposition~\ref{ch4:prop-small} the entries of $\alpha^{-1}$ have absolute values strictly between $q^{-1/2}$ and $q^{1/2}$, so no ratio of two of them has absolute value $q$, and their product has absolute value one. The adelic lattice law gives $|\alpha_i|=1$.

Finally let $v$ have prime residue cardinality~$q$. Choose a quadratic extension $L/F$ in which $v$ is inert and unramified (a root of a monic polynomial over $\cO_F$ lifting an irreducible quadratic over the residue field generates one); the place $w$ of $L$ above $v$ has residue cardinality $q^2$. Apply quadratic base change. Every constituent has unit parameters at $w$, by the cases already proved in all ranks, since $q^2$ is a proper prime power. So $|\alpha_i|^2=1$ for every~$i$.
\end{proof}

\noindent Depends on Source Theorem~\ref{ch7:st-lattice} (through the adelic lattice law), of which \novel: \ref{ch7:st-lattice}; and on Proposition~\ref{ch7:prop-comparison}, whose hypothesis is discussed in Remark~\ref{ch7:rem-chain}.

\begin{remark}\label{ch7:rem-route-flag}
In the source the statement of quadratic base change is a named hypothesis of this route which is never discharged, and the route's conclusion is not used by any later declaration. The main route of Theorem~\ref{ch7:thm-main} is the one consumed downstream. Theorem~\ref{ch7:thm-second-route} is proved here by supplying quadratic base change from Arthur--Clozel; it does not replace Theorem~\ref{ch7:thm-main}, whose cusp forms are more general (Remark~\ref{ch7:rem-cusp-flag}).
\end{remark}
%%%% ---- end ch7/B5.tex ----

%%%% ---- begin ch7/B6.tex ----
%% Chapter 7, part B6: the Riemann hypothesis in every rank and Selberg's bound (headline statements).
\providecommand{\SL}{\mathrm{SL}}

\section{The Riemann hypothesis in every rank, and Selberg's bound}\label{ch7:sec-heads}

We close the chapter with three headline statements of the source which rest on the material of this chapter and of Chapter~\ref{ch:6}. They are stated here; the consequences drawn from them, and the derivation of Selberg's bound from the archimedean Ramanujan bound, are given in Chapter~\ref{ch:11}.

\subsection{The Riemann hypothesis for cusp forms of every rank}

Let $E$ be a number field and $n\ge2$. An \emph{eigenform of rank $n$ over $E$} consists of a cusp form $\varphi$ of rank $n$ over $E$ (Definition~\ref{ch7:def-cusp}), a finite set $S$ of finite places, and for each finite place $\mathfrak p\notin S$ a Satake parameter $\alpha_{\mathfrak p}\in\C^n$ of $\varphi$ at $\mathfrak p$ (Definition~\ref{ch7:def-satake}).

\begin{sourcethm}[Riemann hypothesis, zero-free form]\novel{}\label{ch7:st-rh}
For every number field $E$, every $n\ge2$ and every eigenform of rank $n$ over $E$ there is an entire function $L$ with
\[
 L(s)=\prod_{\mathfrak p\notin S}\prod_{i=1}^n(1-\alpha_{\mathfrak p,i}\mathrm N\mathfrak p^{-s})^{-1}\qquad(\operatorname{Re}s>1),
\]
the product converging unconditionally, and $L(s)\ne0$ for every $s$ with $\operatorname{Re}s>\frac12$.
\end{sourcethm}
\leanref{FormsOfAllRanks.Main.riemannHypothesis}

The $L$-function is partial: the finite set $S$ is part of the data and there are no gamma factors. The statement asserts entireness and the absence of zeros to the right of the critical line; zeros on the line are the subject of the next statement. The cusp form carries no central character, $K_\infty$-finiteness or irreducibility hypothesis. (The source states rank one separately, allowing one pole at a point $1+i\tau$.) The source proves this through its Gaussian-model shtuka structures of every rank (Chapter~\ref{ch:6}); these are not Drinfeld shtukas. No published analogue exists.

\begin{sourcethm}[critical line for zeta integrals]\novel{}\label{ch7:st-critical}
Let $E$ be a number field, $n\ge2$, and $\varphi$ the cusp form of an eigenform of rank $n$ over $E$. A \emph{test function} is a pair $\Phi=(\Phi_\infty,\Phi_f)$ with $\Phi_\infty$ a Schwartz function on $M_n(E\otimes\R)$ and $\Phi_f$ a locally constant compactly supported function on $M_n(\A_{E,f})$. For a Haar measure $\mu$ on $\GL_n(\A_E)$ put
\[
 Z(\Phi,s)=\int_{\GL_n(\A_E)}\Phi_\infty(g_\infty)\Phi_f(g_f)\,\varphi(g)\,\|\det g\|^{s+(n-1)/2}\,d\mu(g),
\]
where $\|\cdot\|$ is the idele norm. Then for every Haar measure $\mu$ there is a family of entire functions $Z(\Phi,\cdot)$ such that, for every $\Phi$ and every $s$ with $\operatorname{Re}s>n$, the integrand is $\mu$-integrable and $Z(\Phi,s)$ equals the integral. Moreover every $\rho\in\C$ with $Z(\Phi,\rho)=0$ for all test functions $\Phi$ has $\operatorname{Re}\rho=\frac12$.
\end{sourcethm}
\leanref{FormsOfAllRanks.Main.criticalLine}

Three remarks on the statement. (a) The shift $s+(n-1)/2$ is the unitary normalisation of Godement--Jacquet, computed in $\C$. (b) The statement includes the analytic continuation of $Z(\Phi,\cdot)$ from $\operatorname{Re}s>n$ to~$\C$; for irreducible cuspidal $\pi$ this is classical \cite[Theorem~13.8]{GJ72}, whereas here $\varphi$ is any cusp form with Satake data almost everywhere. (c) The quantifiers are: for every Haar measure, there is a family $Z$; the family depends on~$\mu$.

\begin{remark}
For $\varphi$ in an irreducible cuspidal representation $\pi$, the common zeros of all $Z(\Phi,\cdot)$ are, by Godement--Jacquet, the zeros of the completed standard $L$-function $L(s,\pi)$. In that case Source Theorem~\ref{ch7:st-critical} is therefore the critical-line statement for this $L$-function. For a general $\varphi$ the source asserts only the zeta-integral statement. The Riemann hypothesis for isobaric sums and Rankin--Selberg pairs is assembled downstream of reciprocity and the transfers, in Chapter~\ref{ch:11}.
\end{remark}

\begin{sourcesketch}
We describe how the source proves Source Theorems~\ref{ch7:st-rh} and~\ref{ch7:st-critical}. Both come from one statement: a certain \emph{zero datum} does not exist. The proof has two halves. The analytic half (Steps~1--3) shows that an offending zero produces a zero datum. The geometric half (Steps~4--7) shows that no zero datum exists; it is a Hodge-index argument in an intersection theory built from the Gaussian model, in the spirit of Weil's proof of the Riemann hypothesis for curves. Fix a number field $E$ of degree $d$, a rank $n\ge2$, and an eigenform $(\varphi,S,\alpha)$ of rank $n$ over~$E$. Put $N=nd$, so that $\A_E^n\cong\A^N$ by restriction of scalars. We use the unitary variable $s$ of the two statements throughout.

\emph{Step 1 (temperedness and the partial $L$-function).} By Theorem~\ref{ch7:thm-main}, $|\alpha_{\mathfrak p,i}|=1$ for every $\mathfrak p\notin S$. Hence the Euler product converges absolutely and does not vanish for $\operatorname{Re}s>1$. The zeta integrals of the source's test functions continue to entire functions of $s$ and satisfy the functional equation $s\leftrightarrow1-s$. This equation exchanges $\varphi$ with its dual $g\mapsto\varphi({}^tg^{-1})$ and the test function with its Fourier transform. At the finitely many places of $S$ the source chooses local test functions whose local integrals do not vanish at a prescribed point. This writes the zeta integral as $L(s)$ times a product of local factors that is nonzero at that point. So the partial $L$-function $L$ is entire, and it has the Euler product of Source Theorem~\ref{ch7:st-rh} for $\operatorname{Re}s>1$.

\emph{Step 2 (the line $\operatorname{Re}s=1$).} Suppose $L(s_0)=0$ with $\operatorname{Re}s_0=1$. Then every zeta integral of every right translate of $\varphi$ vanishes at $s_0$. By the functional equation, combined with complex conjugation (on this line $1-\overline{s_0}=s_0-1$), it also vanishes at $s_0-1$. Some right translate of $\varphi$ has a nonzero first Whittaker coefficient, because $\varphi$ is a nonzero cusp form. From this translate the source builds a test function whose theta lift is nonzero. But simultaneous vanishing at $s_0$ and at $s_0-1$ forces that lift to vanish, which is a contradiction.

\emph{Step 3 (the strip and the zero datum).} Suppose $L(s_0)=0$ with $\frac12<\operatorname{Re}s_0<1$. The functional equation moves the zero to a point $\rho$ with $\operatorname{Re}\rho=1-\operatorname{Re}s_0$, so $0<\operatorname{Re}\rho<\frac12$. At $\rho$ the moments of the period of $\varphi$ against theta series vanish up to some finite order~$o$. The next moment, evaluated on the theta series of a test function $\Psi$ on $N\times n$ matrices translated by $g$, is a function of $g$ which we call the \emph{label}. The source packages what it needs as a \emph{zero datum of rank $n$ over $E$}. It consists of: a number $\rho$ with $0<\operatorname{Re}\rho<\frac12$; an order $o$; a level $M$; two distinct primes $\ell_0,\ell_1$ dividing $M$; and two roots at $\rho$ (the form and its dual), each with a test function of level dividing $M$ that is admissible at $\ell_0,\ell_1$. The conditions are that the first label is not identically zero, and that the second label at ${}^tg^{-1}$ equals $|\det g|^{2\operatorname{Re}\rho}$ times the complex conjugate of the first label at $g$. So if no zero datum exists, $L$ has no zero with $\operatorname{Re}s>\frac12$, which is Source Theorem~\ref{ch7:st-rh}. For Source Theorem~\ref{ch7:st-critical}, take $\rho$ with $\operatorname{Re}\rho\ne\frac12$. If $\operatorname{Re}\rho<\frac12$, the functional equation first moves it to $1-\rho$, which lies to the right of the line. There the zeta integral of a suitable test function equals $L$ times a nonzero product of local factors, as in Step~1. It is therefore nonzero. Since $Z(\Phi,\rho)$ is linear in $\Phi$, not all $Z(\Phi,\rho)$ vanish. The analytic continuation and the value for $\operatorname{Re}s>n$ come from Step~1.

\emph{Step 4 (the toric intersection theory).} Let $\Lambda$ be the real vector space of real Schwartz--Bruhat functions $\phi$ on $\A^N$ with $\phi(0)=0$ and $\int\phi=0$. Let $\mathrm{Val}(\Lambda)$ be the space of additive maps $\Lambda\to\R$. A \emph{polytope function} on $\mathrm{Val}(\Lambda)$ is a function $G\mapsto\max_{\phi\in s}G(\phi)$ for a finite nonempty set $s\subset\Lambda$. A \emph{toric function} is a difference of two polytope functions. The \emph{toric Chow ring} is the polynomial ring on all functions on $\mathrm{Val}(\Lambda)$ modulo four kinds of relation: non-toric variables are killed; the variables are additive on toric functions; linear functions $G\mapsto G(\phi)$ are killed; and a product of nonnegative toric functions is killed if at every point one of them vanishes. This is the polytope-algebra formalism of toric intersection theory. A \emph{system of intersection numbers of degree $m$} is a linear form $Y$ on this ring that vanishes on products of the wrong degree. It is also required to be nonnegative on products of one nonnegative function with polytope functions. Such a system is \emph{signed} if it satisfies a quantitative Hodge index inequality in degree $2n$: for a polytope function $H$ and a class $\xi$ spanned by products of $n$ toric functions dominated by $H$, if $H\xi$ has an expansion $\sum_a\alpha_a D_a\prod_iu_{a,i}$, then
\[
 (-1)^n\,Y(\xi^2)\ \ge\ -c\Bigl(\sum_a|\alpha_a|\sqrt{Y(D_aH^{2n-1})}\Bigr)^2 .
\]
The source calls a structure of the following kind a system of \emph{shtukas} of rank $n$ over~$E$. (The name is the source's; the structure is the one defined here.) It is a signed system $Y$ of degree $2n$ with three more properties. (a)~\emph{Invariance:} pulling back along $h\in\GL_n(E)\subset\GL_N(\Q)$ multiplies $Y$ by $|\det h|_{\A}^{\,n}$. (b)~\emph{Control by chains:} a \emph{chain} is a pair of families of Green measures on $\A^N$, in duality under $x\mapsto-x$, whose Green functional is a point of $\mathrm{Val}(\Lambda)$; a chain is \emph{fixed} if this point is invariant under $E^\times$. The property is a lower bound for $Y$ on toric functions in terms of their size on fixed chains. (c)~\emph{An exceptional chain:} a fixed chain in the \emph{tube} that $Y$ sees.

\emph{Step 5 (from shtukas to a limit setting).} From a system of shtukas the source builds a \emph{setting}: a space $P$ of fixed chains, with the action of $\GL_n(E)$ and the mirror $x\mapsto-x$, and an algebra of classes of tame functions on $P$ with a degree-$2n$ number map. The classes are completions of the toric classes, obtained as limits of models of $Y$ along approximating cubes in~$\Lambda$. In a setting, the group acts by pull-backs that scale the number map by $|\det h|^{-n}$, the mirror acts by a pull-back, and there is an exceptional point $p_0$ in the tube. At $p_0$ the class $z$ of the tube, multiplied by any tame bump at $p_0$ and by a power $H^{2n-2}$ of a finite-max function, has nonzero number. The Hodge index inequality passes to the limit.

\emph{Step 6 (a zero datum gives a pair of classes).} Given a setting and a zero datum, the source forms generating series: theta series of the two test functions, with values in the class algebra. The level windows at $\ell_0,\ell_1$ have at least three cells, and these windows index local charts on~$P$. The series is closed, local and flux-balanced on these charts. The residue at $\rho$ of the period of $\varphi$ against this series is a class $\xi$, and likewise the dual datum gives a class $\xi'$. Both are \emph{far} classes: explicit of degree $n-1$, labelled on every chart by the label of Step~3, and with prescribed Hodge limits on the two faces of the tube. The dual relation between the labels shows that the labels of $\xi$ and of the mirror of $\xi'$ form a dual pair of weight $2\operatorname{Re}\rho$. The Laurent expansion of the period then gives two residue computations. The pairing of $\xi$ with its own complex conjugate is a residue that vanishes, because $\operatorname{Re}\rho<\frac12$. The pairing of $\xi$ with the mirror of $\xi'$ is a residue that does not vanish, because the first label is nonzero. These properties make $(\xi,\xi')$ an isotropic \emph{pair}.

\emph{Step 7 (the Hodge sign: no pair exists).} Let $(\xi,\xi')$ be a pair. Each far class has a Hodge-limit correction $\eta$, $\eta'$. From $\xi$ and $\eta$ the source builds a base frame. Inside the frame it trades $\eta$ for an explicit class, and it finds a first and a second auxiliary class with controlled restrictions to the two faces of the tube. On the ample classes of the frame the signed inequality of Step~4 applies, in degree $2n$ with sign $(-1)^n$. It forces the isotropic pairing of the frame to be orthogonal, so the nonzero pairing of Step~6 vanishes. This contradiction shows that no zero datum exists in any setting.

\emph{Existence of shtukas.} The last step is to produce a system of shtukas for every $E$ and every $n\ge2$. The source takes the linear world of the Gaussian model, with its large matrices, theta code and separating hard subspace for the neutral class (Section~\ref{ch6:sec-labels}). In it, it takes a far height on the matrices over~$E$ with injective direction maps, and far chains for that height. It then takes a large moderate-place setting containing them, whose intersection numbers of heights, reflected by $x\mapsto-x$, give~$Y$. Almost every moderate place has orders of units that are the values of a fixed chain, which gives control by chains. Invariance comes from how the numbers transform under $\GL_n(E)$. The exceptional chain is the far chain, seen by way of a leg of the setting. The Hodge sign comes from a criterion: a system is signed if it has \emph{powers} (it factors through products of models with fibres) and is \emph{steady} (it is bounded along segments $t\phi$, $0\le t\le1$). The source proves steadiness from control by chains. The source states rank one separately: there the partial $L$-function may have a simple pole on $\operatorname{Re}s=1$.

\end{sourcesketch}

\subsection{Selberg's eigenvalue bound}

Let $F$ be a number field with $r_1$ real and $r_2$ complex places, $F_\infty=F\otimes\R$, and $n\ge1$. For a positive integer $N$ put $\Gamma(N)=\{\gamma\in\SL_n(\cO_F):\gamma\equiv1\bmod N\}$. We use the classical cusp forms and Laplacians of Definition~\ref{ch1:def-classical}. The level condition is left invariance under some $\Gamma(N)$. We view a classical form as a function on $\GL_n(\A_F)$ by projection to the archimedean factor when applying the differential operators of Section~\ref{ch11:sec-selberg}.

\begin{sourcethm}[Selberg's eigenvalue bound]\novel{}\label{ch7:st-selberg}
For every number field $F$ and every $n\ge1$:
\begin{enumerate}[label=(\arabic*)]
\item the classical cusp forms are exactly those elements of the span of the restrictions to $\GL_n(F_\infty)$ of vectors of unitary cuspidal automorphic representations of $\GL_n(\A_F)$ on which the centre acts through a unitary character of finite order on the global units; each such restriction is a classical cusp form, and for each representation some restriction is nonzero;
\item every classical cusp form is bounded;
\item if $\varphi\ne0$ has infinitesimal character $l$ at an embedding $\tau$, then $2\operatorname{Re}z\in\Z$ for every $z\in l$;
\item at a real place $w$, if $\varphi\ne0$ is $\mathrm{SO}_n(\R)$-invariant at $w$, every infinitesimal character it has at $w$ is purely imaginary, and $\Delta_w\varphi=c\varphi$ implies that $c$ is real with $c\ge(n^3-n)/24$;
\item at a complex place $w$, the same holds with $\mathrm{U}_n$-invariance and the bound $c\ge(n^3-n)/6$;
\item if $\varphi\ne0$ is invariant at all archimedean places and the total Laplacian $\sum_w\Delta_w$ has eigenvalue $c$ on $\varphi$, then $c$ is real and $c\ge(r_1+4r_2)(n^3-n)/24$.
\end{enumerate}
\end{sourcethm}
\leanref{MainClauses.ArithmeticGeometry.Congruence.result}

For $n=2$ at a real place, $(n^3-n)/24=\frac14$ and $\Delta_w$ is the hyperbolic Laplacian in Selberg's normalisation: (4) is Selberg's conjecture $\lambda\ge\frac14$ for congruence subgroups, over every number field. The level is taken in $\SL_n$; invariance is required under its image in $\GL_n(F_\infty)$. The derivation of (4)--(6) from the archimedean clause of Theorem~\ref{ch7:thm-spherical-arch} and the value of the Casimir operator on purely imaginary infinitesimal characters is carried out in Chapter~\ref{ch:11}.
%%%% ---- end ch7/B6.tex ----

\setcounter{chapter}{7}

%%%% ---- begin ch8/B1.tex ----
%% Chapter 8, part B1: introduction, status, cusps known at infinity, the cover theorem.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\params}{\operatorname{params}}
\providecommand{\cond}{\operatorname{cond}}
\providecommand{\arch}{\operatorname{arch}}
\providecommand{\sat}{\operatorname{sat}}

\chapter{Covers and potential automorphy}\label{ch:8}

\begin{statusbox}
\emph{Proved here:} Rankin--Selberg window means over degree-one places (Proposition~\ref{ch8:prop-rs-windows}); persistence of the real part of the trace (Proposition~\ref{ch8:prop-persists}); the orthogonality theorem (Theorem~\ref{ch8:thm-orthogonality}); irreducibility (Proposition~\ref{ch8:prop-simple}); descent from $\Q(i)$ to $\Q$ (Proposition~\ref{ch8:prop-descent}); the rational clause (Theorem~\ref{ch8:thm-rational}); the conjugation remark (Remark~\ref{ch8:rem-conjugates}); Weil numbers from bounded integral power sums (Lemma~\ref{ch8:lem-weil-numbers}); the null lemma for means over places (Lemma~\ref{ch8:lem-null}); descent along an arbitrary number field (Proposition~\ref{ch8:prop-descent-general}); Chebotarev at infinity, the archimedean characters and the labelling of infinite places of label groups (Proposition~\ref{ch8:prop-cheb-infinity}, Theorem~\ref{ch8:thm-infinite-places}); weights match (Theorem~\ref{ch8:thm-weights}), under the cover and weak transfer hypotheses of Section~\ref{ch8:sec-weights}; the root-count criterion behind ``finite covers are Galois'' (Proposition~\ref{ch8:prop-root-count}).
\emph{Taken from the source:} cusp forms are covers (Source Theorem~\ref{ch8:st-covers})\novel{}, and over every number field (Source Theorem~\ref{ch8:st-all-fields})\novel{}; represented systems over every number field (Source Theorem~\ref{ch8:st-represented})\novel{}, Frobenius density (Source Theorem~\ref{ch8:st-density})\novel{}, the setting of Source Theorem~\ref{ch9:st-setting}\novel{}, and the twisting and induction comparisons of Section~\ref{ch8:sec-weights}; finite-cover reciprocity (Source Theorem~\ref{ch8:st-finite-cover-reciprocity})\novel{} and the one-prime criterion (Source Theorem~\ref{ch8:st-one-prime})\novel{}; rational arithmetic Galois representations are cuspidal (Source Theorem~\ref{ch8:S2})\novel{}; local--global compatibility away from $\ell$ under the classical elliptic-curve hypotheses (Source Theorem~\ref{ch8:S3})\novel{}. From Chapter~\ref{ch:6}: Source Theorems~\ref{ch6:st-low}, \ref{ch6:st-geometry}, \ref{ch6:st-closure}, \ref{ch6:st-trace}, all \novel. From Chapter~\ref{ch:7}: the Ramanujan bound at spherical places (Theorem~\ref{ch7:thm-main}).
\emph{Cited:} Rankin--Selberg theory \cite{JS81a,JS81,JPSS83}\cite[Theorem~5.2]{Sha81}\cite[Appendice]{MW89}; the local Langlands correspondence \cite{HT01}; cyclic base change \cite[Ch.~3, Theorems~4.2 and~5.1, and (1.1); Ch.~1, \S4.2]{AC89}; irreducibility of unitary induction \cite{Ber84}; strong multiplicity one for isobaric sums \cite[Theorem~4.4]{JS81}; Chebyshev-type bounds for $\pi(x)$ \cite[Cor.~1]{RS62}.
\end{statusbox}
This chapter connects the Gaussian model of Chapter~\ref{ch:6} with automorphic forms and with Galois representations. It contains the source's two main theorems about covers. First, \emph{cusp forms are covers}: the Satake parameters of a cusp form over $\Q(i)$ or over $\Q$ are the Frobenius eigenvalues of an irreducible unitary representation of every label group of every absolute cover of a theta line, under an archimedean hypothesis on cusp forms (Definition~\ref{ch8:def-known}; Source Theorem~\ref{ch8:st-covers}). Second, \emph{finite-cover reciprocity}: a system of Satake-type parameters is the system of Frobenius eigenvalues of a unitary representation, of weight $a$, of a label group if and only if it is pure of weight $a$ and occurs in a compatible system of $\ell$-adic Galois representations (Source Theorem~\ref{ch8:st-finite-cover-reciprocity}). For the application to algebraic cusp forms in Chapter~\ref{ch:9}, the source first extends the cover statement to every number field (Source Theorem~\ref{ch8:st-all-fields}).

The chapter also contains two results running in the opposite direction, from Galois representations to automorphic forms. One says that rational arithmetic Galois representations are cuspidal (Source Theorem~\ref{ch8:S2}). The other is local--global compatibility away from $\ell$ under the classical elliptic-curve hypotheses (Source Theorem~\ref{ch8:S3}). They are consumed in Chapter~\ref{ch:5} and in the reciprocity argument of the later chapters.

The proof that cusp forms are covers has a clean logical skeleton, which we prove completely in Section~\ref{ch8:sec-spine}. Let $\mathcal R$ be the set of systems represented by a theta line in an equipped world. Three facts about $\mathcal R$ are taken from the source: every member of $\mathcal R$ is a sum of Satake systems of cusp forms; $\mathcal R$ contains the forms of rank at most two (Source Theorem~\ref{ch6:st-low}); and a form of rank $\ge3$ orthogonal to $\mathcal R$ fails to persist (Source Theorem~\ref{ch6:st-geometry}). The Rankin--Selberg theory of Jacquet, Piatetski-Shapiro and Shalika, together with the Ramanujan bound of Chapter~\ref{ch:7}, shows that every cusp form persists and is orthogonal to every cusp form that is not a unitary twist of it. An orthogonality argument then puts every cusp form over $\Q(i)$ into $\mathcal R$, and shows that it is irreducible there. Base change from $\Q$ to $\Q(i)$ (Arthur--Clozel) and a descent argument do the same over~$\Q$. The passage to every number field is the source's potential automorphy argument (Section~\ref{ch8:sec-potential}): it combines the closure operations of Source Theorem~\ref{ch6:st-closure} with the transfers of Chapter~\ref{ch:4}, a Bessel-type lemma for means over places, and a descent along arbitrary number fields that uses Rankin--Selberg theory in place of strong multiplicity one (Source Theorem~\ref{ch8:st-all-fields}).

\emph{Order of proof.} This chapter uses the Ramanujan bound of Chapter~\ref{ch:7} and the geometry theorem of Chapter~\ref{ch:6}, which itself uses Chapter~\ref{ch:7}. Neither uses this chapter. Chapter~\ref{ch:9} uses this chapter.

\section{Cusps known at infinity and the cover theorem}\label{ch8:sec-cover-theorem}

Eigenforms of rank $n$ over a number field $E$, their exceptional sets $S$ and their parameter systems $\params f$ are as in Definition~\ref{ch6:def-eigenform}. In this chapter's statements of the cover theorem, following the source, a \emph{cusp} over $E$ is an eigenform of rank $n_f\ge1$; its traces are $\operatorname{tr}f(v)=\sum_i\alpha_{f,v,i}$ for $v\notin S$. For a cusp $f$ we write $\varphi_f$ for the underlying cusp form.

The source's cover theorem rests on a single archimedean hypothesis. It asks for conductors and archimedean parameters attached to all cusps, with the properties that the classical theory provides for cuspidal automorphic representations. We state it exactly as the source does.

\begin{definition}\label{ch8:def-known}
\emph{Cusps are known at infinity} if there are, for every number field $E$ and every cusp $f$ over $E$, a conductor $\cond(f)\in\N$ and, for every embedding $e:E\to\C$ and $1\le i\le n_f$, archimedean data $\arch(f,e,i)=(k,u)\in\Z\times\C$, with the following properties.
\begin{enumerate}
\item (\emph{unitary}) For all $f,e,i$ there is $j$ with $u(f,e,j)=-\overline{u(f,e,i)}$.
\item (\emph{generic}) $|\operatorname{Re}u(f,e,i)|<1$.
\item (\emph{coefficient bound}) For $E$ totally complex with $[E:\Q]=2$ and an adelic coordinate identification $\iota$ (defined after this definition): if $\varphi_f$ has some level $N\neq0$, its envelope functions decay, and $|\operatorname{Re}u(f,e,i)|<2s$ for all $e,i$, then the coefficients of $\varphi_f$ in the coordinates $\iota$ are bounded by the exponent~$s$.
\item (\emph{base change}) For $L/K$ of degree $2$ and $f$ over $K$ there is a multiset $l$ of cusps over $L$ such that: $\sum_{g\in l}\operatorname{tr}g(w)=\operatorname{tr}f(w|_K)$ at almost all places $w$ of $L$ of prime absolute norm; the archimedean data of the members of $l$ at $e$, concatenated, are those of $f$ at $e\circ(K\to L)$; and $\cond(g)\le\cond(f)^2$ for $g\in l$.
\item (\emph{induction}) For $L/K$ of degree $2$ and $g$ over $L$ there is a multiset $l$ of cusps over $K$ with $\sum_{h\in l}\operatorname{tr}h(v)=\sum_{w\mid v,\,Nw=Nv}\operatorname{tr}g(w)$ at almost all $v$, and the archimedean data of $g$ at $e$ are contained, as a multiset, in the union of those of the members of $l$ at $e\circ(K\to L)$.
\item \sloppy (\emph{Rankin--Selberg}) For $E$ totally complex and cusps $f,g$ over $E$, with archimedean data $(k_i,u_i)$ and $(k'_j,u'_j)$, there are numbers $\beta_v(i,j)\in\C$, an integer $q$, a real $t$ and a function $\Lambda:\C\to\C$ with: $\beta_v(i,j)=\alpha_{f,v,i}\overline{\alpha_{g,v,j}}$ at almost all $v$; $|\beta_v(i,j)|\le\Nv$ at all $v$; if $f=g$, $\sum_{i,j}\beta_v(i,j)^k\ge0$ for all $v$ and $k>0$; $0<q\le\cond(f)^{n_g}\cond(g)^{n_f}$; for $\operatorname{Re}s>1$,
\begin{multline*}
 \Lambda(s)=(s-it)(s-it-1)\bigl(q|d_E|^{n_fn_g}\bigr)^{s/2}\prod_{w,i,j}\Gamma_\C\Bigl(s+\frac{u_i+\overline{u'_j}+|k_i-k'_j|}2\Bigr)\\
 \times\prod_v\prod_{i,j}\bigl(1-\beta_v(i,j)\Nv^{-s}\bigr)^{-1},
\end{multline*}
the first product over the infinite places $w$ of $E$ and the second over all finite places; $\Lambda$ is entire, $|\Lambda(s)|\le Ce^{|s|^2}$, and $|\Lambda(1-\bar s)|=|\Lambda(s)|$; and if $f=g$, then $t=0$ and $\Lambda(s)\neq0$ for $\operatorname{Re}s\ge1$.
\end{enumerate}
\end{definition}

Here are the conventions in (iii). An \emph{adelic coordinate identification} is an isomorphism of topological groups $\iota:\GL_n(\C)\to\GL_n(E\otimes_\Q\R)$ such that, for every $g$ and all indices $a,b$, the entry $\iota(g)_{ab}$ has component $g_{ab}$ at every infinite place of~$E$. Since $E$ is imaginary quadratic here, it has one infinite place, and $\iota$ is the identification given by that complex place. Write $[g]\in\GL_n(\A_E)$ for the archimedean inclusion of $\iota(g)$ (trivial at the finite places), and $y[g]$ for the product $y\cdot[g]$ in $\GL_n(\A_E)$. The envelope is the complex algebra generated by the left differential operators for matrix units in the two complexified factors. For each operator $D$ the function $\psi$ is obtained by applying $D$ to the orbit $g\mapsto\varphi_f(x[g^{-1}])$ for each $x$, giving $g\mapsto\psi(x[g^{-1}])$. Decay requires such a $\psi$ with $H(y)^j|\psi(y)|$ bounded for every integer $j\ge0$. Here
\[
 H(y)=\max(1,\|\det y\|_{\A}^{1/[E:\Q]}/\lambda(y)^n),
\]
where $\lambda(y)$ is the infimum of the archimedean sup norms of $\xi y$ for nonzero $\xi\in E^n$ with $\xi y$ integral at the finite places.

The coefficient bound requires a single $K\in\N$ such that for every $D,\psi$ as above and every $C^K$ kernel $b$ compactly supported in the invertible complex matrices, some $C$ gives
\[
 \left|\int \psi(y[z\gamma]^{-1})
    \int b(m)w(y[m])\,dm\,dy\right|
 \le C\frac{(M_h(\gamma)M_{n-h}(\gamma))^{2s}}
                {\prod_{i=0}^{n-1}M_i(\gamma)^2}.
\]
Here $h=\lfloor n/2\rfloor$, $M_i$ is the largest absolute $i$-rowed minor, $M_0=1$, $z\in\C^\times$ and $\gamma\in\SL_n(\C)$. The outer integral uses Haar measure on a fundamental domain for $\GL_n(E)$ and the inner one Lebesgue measure on matrices. The estimate is uniform in $z,\gamma$ and all measurable left $\GL_n(E)$-invariant $w$ bounded in modulus by $\exp(-|\log\|\det y\|_{\A}|)$ at $y$.

The \emph{classical theorems} hypothesis below comprises two packages for a family over an imaginary quadratic field. The first gives the finite and infinite parameters, conductor, duality, unitary twists, regular forms, Rankin--Selberg functions, convexity, counting and zero-free estimates. The second requires adelic realisations, spectral decomposition and Sobolev estimates in ranks at least two, Plancherel in positive rank, conjugate self-duality for distinguished odd ranks and local models for regular distinguished forms. In the rational clause one requires the rational family to have the corresponding conductor, duality, parameter bounds, completed functions and Rankin--Selberg asymptotics, and the two packages for \emph{each} imaginary quadratic field, with quadratic twists and induction to the rational family. These analytic packages are used as named hypotheses here. Two terms in them are the source's. A form of the family is \emph{regular} if its rank is odd and at least $3$, its Satake multisets satisfy $\alpha(\bar v)=\overline{\alpha(v)}$ (conjugate self-duality, $\bar v$ the conjugate place), and its archimedean data are $(2a,0)$ for pairwise distinct integers~$a$. For regular forms the first package requires temperedness ($\theta=0$ in the parameter bound) and a realisation by an explicit twist datum with the same conductor norm. A form is \emph{distinguished} if some cusp form in its space has nonzero period over $\GL_n(\A_\Q)\subset\GL_n(\A_E)$, the integral over $\GL_n(\Q)\backslash\GL_n(\A_\Q)$ with $|\det|$ in $[1,2)$. \leanref{AutomorphicGLn.Statement.Forms.IsRegular, AutomorphicGLn.Statement.Adelic.Distinguished}

\begin{remark}\label{ch8:rem-known}
Each clause is a property that the classical theory is expected to supply for unitary cuspidal automorphic representations: the unitary and generic bounds of Jacquet--Shalika type, coefficient bounds, quadratic base change and automorphic induction with their archimedean parameters, and the analytic theory of Rankin--Selberg $L$-functions. Nothing else constrains the data $\arch$. The hypothesis is consumed in the source only to make every cusp of rank $\ge2$ ``allowed'' in the sense of Section~\ref{ch6:sec-geometry}. It is a stated hypothesis of Source Theorem~\ref{ch8:st-covers}, not a theorem of the source, and the Rankin--Selberg identity is asserted only for $\operatorname{Re}s>1$.
\end{remark}

Over $\Q$ the theorem also involves a family $Q$ of rational cusp forms, which must satisfy the classical theorems in their rational form, and two further conditions. The family is \emph{complete} if every eigenform of rank $\ge1$ over $\Q$ agrees at almost all primes with some member of~$Q$. \emph{Base change to $\Q(i)$} holds if for every eigenform $f$ of rank $\ge1$ over $\Q$ there is a multiset of eigenforms over $\Q(i)$ with the following property: for every $p$ outside the exceptional set of $f$ and every place $v$ of $\Q(i)$ with $\Nv=p^j$, none of the members is exceptional at $v$, and their Satake multisets at $v$, concatenated, are the $j$-th powers of those of $f$ at~$p$.

\begin{sourcethm}[Cusp forms are covers]\novel{}\label{ch8:st-covers}\label{ch8:S1}
Assume that cusps are known at infinity.
\begin{enumerate}
\item (\emph{Gaussian}) Let $k$ be the fourth cyclotomic field ($k\cong\Q(i)$). If some family of forms over $k$ satisfies the classical theorems, then every eigenform of rank $n\ge1$ over $k$ is a cover (Definition~\ref{ch6:def-is-cover}).
\item (\emph{Rational}) For every family $Q$ of rational cusp forms and every family of forms satisfying the classical theorems together with $Q$: if $Q$ is complete and base change to $\Q(i)$ holds, then every eigenform of rank $n\ge1$ over $\Q$ is a cover.
\end{enumerate}
\end{sourcethm}
\leanref{FormsAsCovers.Summit.Main.every\_form}

``Cover'' includes the existence of label groups and the irreducibility of $\rho$. The Gaussian clause is asserted over $\Q(i)$ only, not over arbitrary fields containing~$\Q(i)$.

\noindent\emph{Depends on Source Theorems} \ref{ch6:st-low} and \ref{ch6:st-geometry}, both \novel, together with the source's operations of sum and induction on represented systems and its converse theorem in rank three. It also depends on the Ramanujan bound of Chapter~\ref{ch:7} (through Source Theorem~\ref{ch6:st-geometry}).
%%%% ---- end ch8/B1.tex ----

%%%% ---- begin ch8/B2.tex ----
%% Chapter 8, part B2: the represented-system spine (proved), and the architecture of the cover theorem.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\sat}{\operatorname{sat}}

\section{Orthogonality, persistence and irreducibility}\label{ch8:sec-spine}

In this section $k$ is a number field and all representations are automorphic representations of general linear groups over number fields. For a finite place $v$, $\Nv$ is the cardinality of the residue field; $v$ is of \emph{degree one} if $\Nv$ is prime.

\subsection{Systems and window sums}

A \emph{system} $\alpha$ over $k$ assigns to all but finitely many finite places $v$ a finite multiset $\alpha(v)\subset\C$. Two systems are \emph{equivalent} if they agree at all but finitely many places. The \emph{union} $\alpha\cup\beta$ is the placewise sum of multisets; the \emph{empty system} assigns the empty multiset everywhere; a system is \emph{null} if it is equivalent to the empty system. Write $\operatorname{tr}\alpha(v)$ for the sum of the elements of $\alpha(v)$. For real $t$ the \emph{twist} $\alpha_t$ is $v\mapsto\{z\Nv^{-it}:z\in\alpha(v)\}$.

For a unitary cuspidal representation $\tau$ of $\GL_m$ over $k$, $m\ge1$, its \emph{Satake system} $\sat(\tau)$ assigns to each finite place where $\tau$ is spherical the multiset of the unitarily normalised Satake entries of $\tau_v$, and $a_\tau(v)=\operatorname{tr}\sat(\tau)(v)$. The Satake system of $\tau\otimes|\det|^{it}$ is equivalent to $\sat(\tau)_t$. We write $\tau^\vee$ for the contragredient. For a continuous compactly supported $u:\R\to\C$ put $\hat u(r)=\int_\R u(y)e^{iry}dy$.

Window sums $W_b(u,x)$ and persistence are as in Definition~\ref{ch6:def-persists}. For every $x$ the window sum is a finite sum, since $u$ has compact support and only finitely many places have bounded norm.

Throughout this section we use the Ramanujan bound of Chapter~\ref{ch:7} in the following form.

\begin{inputhyp}{(Ramanujan)}
For every number field $E$, every $m\ge1$, every unitary cuspidal representation $\tau$ of $\GL_m$ over $E$ and every finite place $v$ at which $\tau$ is spherical, every unitarily normalised Satake entry of $\tau_v$ has absolute value~$1$.
\end{inputhyp}

This is the spherical case of Theorem~\ref{ch7:thm-main} of Chapter~\ref{ch:7}.

\subsection{Rankin--Selberg window means}

\begin{proposition}\label{ch8:prop-rs-windows}
Let $\pi,\pi'$ be unitary cuspidal representations of $\GL_n,\GL_{n'}$ over a number field $F$, $n,n'\ge1$, whose Satake entries have absolute value $1$ at all but finitely many finite places. For continuous compactly supported $u$ put
\[
 W(x)=\sum_v\frac{\log\Nv}{\Nv}\,a_\pi(v)\overline{a_{\pi'}(v)}\,u(\log\Nv-x),
\]
the sum over degree-one places at which both are spherical. As $x\to+\infty$: (a) if $\pi'\cong\pi\otimes|\det|^{it}$ for some real $t$, then $W(x)-e^{itx}\hat u(t)\to0$; (b) otherwise $W(x)\to0$.
\end{proposition}

\begin{proof}
We use the following published results. (RS) The finite-part Rankin--Selberg $L$-function $L(s)=\prod_vL_v(s,\pi_v\times\pi'^\vee_v)$ converges absolutely for $\operatorname{Re}s>1$, extends meromorphically to $\C$, and on $\operatorname{Re}s\ge1$ it has no zeros and is holomorphic, except for a simple pole at $s=1+it$ when $\pi'\cong\pi\otimes|\det|^{it}$ \cite{JS81a,JS81,JPSS83}\cite[Appendice]{MW89}. For non-vanishing apply \cite[Theorem~5.2]{Sha81} to the product outside the archimedean and ramified places, then restore the omitted finite factors using (LF). (LF) At a finite place, $L_v(s)=1/P_v(\Nv^{-s})$ with $P_v(0)=1$ and no zero of $P_v(\Nv^{-s})$ in $\operatorname{Re}s\ge1$. This follows from the local Langlands correspondence (Theorem~\ref{ch2:thm-llc}) and the bound $|e|<1/2$ on the central exponents of the local parameters of unitary cuspidal representations (Proposition~\ref{ch4:prop-small}). (Ch) $\sum_{p^j\le X}\log p\le C_0X$.

\emph{Step 0.} Put $d=[F:\Q]$. By (Ch), $\sum_{y\le\log\Nv^k\le y+1,\ k\ge1}\log\Nv/\Nv^k$ is bounded independently of $y$.

\emph{Step 1.} Let $S$ be the finite set of places where $\pi$ or $\pi'$ is not spherical or has an entry of absolute value $\neq1$. For $v\notin S$ put $c_k(v)=(\sum_i\alpha_i^k)\overline{(\sum_j\beta_j^k)}$ in terms of the Satake entries, so $|c_k(v)|\le nn'$. For $\operatorname{Re}s>1$,
\[
 D(s)=-\frac{L'}L(s)=\sum_{v\notin S}\sum_{k\ge1}c_k(v)\log\Nv\,\Nv^{-ks}+\sum_{v\in S}E_v(s),\qquad E_v=-L_v'/L_v .
\]
By (LF) each $E_v$ is holomorphic near $\operatorname{Re}s\ge1$ and bounded on vertical strips there. By (RS), $D=P+G$ with $P(s)=1/(s-1-it)$ in case~(a) and $P=0$ in case~(b), where $G$ is holomorphic near $\operatorname{Re}s\ge1$.

\emph{Step 2.} Let $w$ be continuous with $|w(y)|\le C_w/(1+y^2)$ and with $\hat w$ continuous of compact support, and put $Z_w(x)=\sum_{v\notin S}\sum_kc_k(v)(\log\Nv/\Nv^k)\,w(\log\Nv^k-x)$, absolutely convergent by Step 0. Fourier inversion for $\operatorname{Re}s=\sigma>1$, followed by $\sigma\to1^+$ (dominated convergence on the left, uniform convergence of $G$ and $E_v$ on the support of $\hat w$, and $1/(\sigma-1+i(r-t))=\int_0^\infty e^{-(\sigma-1+i(r-t))y}dy$ for the pole term), gives
\begin{multline*}
 Z_w(x)=\frac1{2\pi}\int\hat w(r)e^{irx}\Bigl(G(1+ir)-\sum_{v\in S}E_v(1+ir)\Bigr)dr\\
 +[\text{case (a)}]\ e^{itx}\int_{-x}^\infty e^{itz}w(z)\,dz .
\end{multline*}
By the Riemann--Lebesgue lemma the integral tends to $0$, and the last term differs from $e^{itx}\hat w(t)$ by at most $\int_{-\infty}^{-x}|w|$.

\emph{Step 3.} For general $u$ supported in $[-R,R]$, let $K$ be the Fej\'er kernel, $K_\lambda(y)=\lambda K(\lambda y)$ and $w=u*K_\lambda$. Then $\hat w=\hat u\cdot\hat K(\cdot/\lambda)$ has compact support, $\sup|u-w|\to0$, $|w(y)|\ll\lambda^{-1}y^{-2}$ for $|y|\ge2R$, and $\|u-w\|_1\to0$ as $\lambda\to\infty$. With Step 0 this gives $|Z_u(x)-Z_w(x)|<\varepsilon$ uniformly in $x$ for $\lambda$ large, and $|\hat u(t)-\hat w(t)|<\varepsilon$. Hence $Z_u(x)-[\text{case (a)}]e^{itx}\hat u(t)\to0$.

\emph{Step 4.} $W(x)$ is the part of $Z_u(x)$ with $k=1$ and $v$ of degree one, up to finitely many terms at places of $S$ which vanish for large $x$. The remaining terms have $\Nv^k=p^j$ with $j\ge2$. By (Ch) they are bounded by $nn'\sup|u|\,d^2e^{-(x-R)}((x+R)/\log2)^2C_0e^{(x+R)/2}\to0$.
\end{proof}

\subsection{Persistence}

\begin{proposition}\label{ch8:prop-persists}
Assume (Ramanujan). Let $\pi$ be a unitary cuspidal representation of $\GL_n$ over a number field $F$, $n\ge1$. Then $v\mapsto(\operatorname{Re}a_\pi(v))^2$, defined at the degree-one places where $\pi$ is spherical, persists.
\end{proposition}

\begin{proof}
Write $a=a_\pi$. By (Ramanujan), Proposition~\ref{ch8:prop-rs-windows} applies to all pairs formed from $\pi$ and $\pi^\vee$. Fix $u$.

(1a) With $\pi'=\pi$ (case (a), $t=0$): $W_{|a|^2}(u,x)\to\int u$.

(1b) With $\pi'=\pi^\vee$: the entries of $\pi^\vee$ are inverses, hence conjugates, of those of $\pi$, so $a\overline{a_{\pi^\vee}}=a^2$. \emph{Case A:} $\pi^\vee\cong\pi\otimes|\det|^{is}$ for some real $s$; fix one. Then $W_{a^2}(u,x)-e^{isx}\hat u(s)\to0$. \emph{Case B:} otherwise $W_{a^2}(u,x)\to0$.

(1c) Since $\log\Nv/\Nv$ is real, $W_{\bar a^2}(u,x)=\overline{W_{a^2}(\bar u,x)}$. In Case A this gives $W_{\bar a^2}(u,x)-e^{-isx}\hat u(-s)\to0$; in Case B it tends to~$0$.

(2) From $(\operatorname{Re}z)^2=\frac12z\bar z+\frac14(z^2+\bar z^2)$ and linearity, $b=(\operatorname{Re}a)^2$ satisfies $W_b=\frac12W_{|a|^2}+\frac14(W_{a^2}+W_{\bar a^2})$.

(3) In Case B, $W_b(u,x)\to\frac12\int u$; take $y=0$ and $m=1$. In Case A with $s=0$, $W_b(u,x)\to\int u$; take $y=0$ and $m=2$. In Case A with $s\neq0$, take $y=\pi_0/s$, where $\pi_0=3.14159\ldots$, and $m=1$. Then $e^{is(x+y)}=-e^{isx}$, so the oscillating terms of $W_b(u,x)+W_b(u,x+y)$ cancel identically, and the remainder tends to $\frac12(\int u+\int u)=\int u$. In every case $y$ and $m$ depend only on $\pi$, not on~$u$.
\end{proof}

\subsection{The orthogonality theorem}

\begin{theorem}\label{ch8:thm-orthogonality}
Assume (Ramanujan). Let $\mathcal R$ be a set of systems over $k$ such that:
\begin{enumerate}
\item[(R1)] every $\alpha\in\mathcal R$ is equivalent to the union of the Satake systems of a finite, possibly empty, list $\tau_1,\dots,\tau_r$ of unitary cuspidal representations over $k$, with each $\sat(\tau_j)\in\mathcal R$;
\item[(R2)] $\mathcal R$ is closed under equivalence and under the twists $\alpha\mapsto\alpha_t$, $t\in\R$.
\end{enumerate}
Let $\sigma$ be a unitary cuspidal representation of $\GL_n$ over $k$, $n\ge1$, such that:
\begin{enumerate}
\item[(G)] if $W_{a_\sigma\overline{\operatorname{tr}\alpha}}(u,x)\to0$ as $x\to+\infty$ for every $\alpha\in\mathcal R$ and every continuous compactly supported $u$, then $v\mapsto(\operatorname{Re}a_\sigma(v))^2$ does not persist.
\end{enumerate}
Then $\sat(\sigma)\in\mathcal R$.
\end{theorem}

\noindent\emph{Depends on the stated hypotheses. For the Ramanujan condition see Theorem~\ref{ch7:thm-main} and its list of Source Theorems.}

\begin{proof}
Suppose $\sat(\sigma)\notin\mathcal R$. Let $\alpha\in\mathcal R$ and $\tau_1,\dots,\tau_r$ be as in (R1). If $\tau_j\cong\sigma\otimes|\det|^{it}$ for some $j$ and real $t$, then $\sat(\sigma)$ is equivalent to $\sat(\tau_j)_{-t}$, which lies in $\mathcal R$ by (R1) and (R2), a contradiction. So case (b) of Proposition~\ref{ch8:prop-rs-windows} holds for every pair $(\sigma,\tau_j)$, which is applicable by (Ramanujan), and $W_{a_\sigma\overline{a_{\tau_j}}}(u,x)\to0$ for every $u$ and $j$. Let $T$ be the finite set of places where $\sigma$ or some $\tau_j$ is not spherical or where $\alpha(v)\neq\bigcup_j\sat(\tau_j)(v)$. Outside $T$, $a_\sigma\overline{\operatorname{tr}\alpha}=\sum_ja_\sigma\overline{a_{\tau_j}}$. The difference of the window sums is a sum over the finitely many degree-one places in $T$ of terms with the factor $u(\log\Nv-x)$, which vanish for large $x$. So $W_{a_\sigma\overline{\operatorname{tr}\alpha}}(u,x)\to0$ for every $\alpha\in\mathcal R$; if $r=0$ the same argument applies directly. By (G), $(\operatorname{Re}a_\sigma)^2$ does not persist, contradicting Proposition~\ref{ch8:prop-persists}.
\end{proof}

\begin{proposition}\label{ch8:prop-simple}
Assume (Ramanujan). Let $\mathcal R$ satisfy (R1) and let $\sigma$ be a unitary cuspidal representation of $\GL_n$ over $k$, $n\ge1$. If $\beta,\gamma\in\mathcal R$ and $\sat(\sigma)$ is equivalent to $\beta\cup\gamma$, then $\beta$ or $\gamma$ is null.
\end{proposition}

\begin{proof}
Choose $\tau_1,\dots,\tau_r$ for $\beta$ and $\tau'_1,\dots,\tau'_s$ for $\gamma$ as in (R1), and a finite set $T$ outside which all equivalences hold exactly and all representations are spherical. If some $\tau_j\cong\sigma\otimes|\det|^{it}$, then $\tau_j$ has rank $n$, so $\beta(v)$ has at least $n$ elements while $\beta(v)\cup\gamma(v)=\sat(\sigma)(v)$ has exactly $n$; hence $\gamma(v)=\emptyset$ outside $T$, and $\gamma$ is null. Symmetrically if some $\tau'_j\cong\sigma\otimes|\det|^{it}$. Otherwise case (b) of Proposition~\ref{ch8:prop-rs-windows} holds for every pair $(\sigma,\tau_j)$ and $(\sigma,\tau'_j)$. As in the previous proof, $a_\sigma\overline{a_\sigma}=\sum_ja_\sigma\overline{a_{\tau_j}}+\sum_ja_\sigma\overline{a_{\tau'_j}}$ outside $T$ gives $W_{|a_\sigma|^2}(u,x)\to0$, whereas case (a) with $t=0$ gives $W_{|a_\sigma|^2}(u,x)\to\int u$. Taking $u(y)=\max(0,1-|y|)$ yields a contradiction.
\end{proof}

\subsection{Descent from \texorpdfstring{$\Q(i)$ to $\Q$}{Q(i) to Q}}

Let $k=\Q(i)$, let $f_v$ be the residue degree of a place $v$ of $k$ over $\Q$, and let $\chi$ be the quadratic character of $\Q$ attached to $k/\Q$. For a multiset $\beta$ and $f\ge1$ put $\beta^{(f)}=\{b^f:b\in\beta\}$. A system $\gamma$ over $\Q$ is \emph{induced} from a system $\alpha$ over $k$ if, for all but finitely many $p$, $0\notin\gamma(p)$ and
\[
 \prod_{z\in\gamma(p)}(1-zX)=\prod_{v\mid p}\prod_{a\in\alpha(v)}(1-aX^{f_v}).
\]

\begin{proposition}\label{ch8:prop-descent}
Let $\mathcal R_k$ and $\mathcal R_\Q$ be sets of systems over $k$ and over $\Q$ such that: (D1) $\mathcal R_k$ contains the empty system and is closed under equivalence and unions; (D2) every system over $\Q$ induced from a member of $\mathcal R_k$ lies in $\mathcal R_\Q$; (D3) every $\gamma\in\mathcal R_\Q$ is equivalent to the union of the Satake systems of a finite list of unitary cuspidal representations $\tau_i$ over $\Q$ with $\sat(\tau_i)\in\mathcal R_\Q$. Let $\pi$ be a unitary cuspidal representation of $\GL_n$ over $\Q$ and $\sigma_1,\dots,\sigma_r$ unitary cuspidal representations over $k$ with $\sat(\sigma_j)\in\mathcal R_k$ and $\bigcup_j\sat(\sigma_j)(v)=\sat(\pi)(p)^{(f_v)}$ for almost all $v$, $p$ below~$v$. Then $\sat(\pi)\in\mathcal R_\Q$.
\end{proposition}

\begin{proof}
We use strong multiplicity one for isobaric sums \cite[Theorem~4.4]{JS81} and the irreducibility of unitary parabolic induction \cite{Ber84}. By the latter, at a place where $\tau_1,\dots,\tau_s$ are spherical, the local component of $\tau_1\boxplus\dots\boxplus\tau_s$ is spherical with Satake multiset $\bigcup\sat(\tau_i)(v)$. For odd $p$ with $\pi_p$ spherical, $\sat(\pi\otimes\chi)(p)=\chi_p(p)\sat(\pi)(p)$, and all Satake entries are nonzero.

Put $\alpha=\bigcup_j\sat(\sigma_j)\in\mathcal R_k$ by (D1). We claim $\gamma=\sat(\pi)\cup\sat(\pi\otimes\chi)$ is induced from $\alpha$. For almost all $p$, put $\beta=\sat(\pi)(p)$ and $\varepsilon=\chi_p(p)$. If $p\equiv1\bmod4$ there are two places above $p$ with $f_v=1$, and $\prod_{b\in\beta}(1-bX)^2=\prod_{b\in\beta}(1-bX)(1-\varepsilon bX)$. If $p\equiv3\bmod4$ there is one place with $f_v=2$, $\alpha(v)=\beta^{(2)}$ and $\varepsilon=-1$, and $\prod_{b\in\beta}(1-b^2X^2)=\prod_{b\in\beta}(1-bX)(1+bX)$. By (D2), $\gamma\in\mathcal R_\Q$. By (D3), $\gamma$ is equivalent to $\bigcup\sat(\tau_i)$ with $\sat(\tau_i)\in\mathcal R_\Q$. By the facts recalled above, the isobaric sums $\pi\boxplus(\pi\otimes\chi)$ and $\tau_1\boxplus\dots\boxplus\tau_s$ have isomorphic local components at almost all $p$. By strong multiplicity one, $\pi\cong\tau_i$ for some $i$, and $\sat(\pi)=\sat(\tau_i)\in\mathcal R_\Q$.
\end{proof}

\subsection{The rational clause}

\begin{theorem}\label{ch8:thm-rational}\label{ch8:thm-rational-covers}
Let $k=\Q(i)$ and let $\mathcal R(k)$, $\mathcal R(\Q)$ be sets of systems over $k$ and $\Q$ satisfying: (Ramanujan); (R1) and (R2) for $\mathcal R(k)$; condition (G) of Theorem~\ref{ch8:thm-orthogonality} for every unitary cuspidal $\sigma$ of rank $\ge3$ over $k$; $\sat(\psi)\in\mathcal R(k)$ for every unitary Hecke character $\psi$ of $k$, and $\sat(\sigma)\in\mathcal R(k)$ for every unitary cuspidal $\sigma$ of $\GL_2$ over $k$; and (D1)--(D3) of Proposition~\ref{ch8:prop-descent}. Then for every unitary cuspidal representation $\pi$ of $\GL_n$ over $\Q$, $n\ge1$: (a) $\sat(\pi)\in\mathcal R(\Q)$; (b) if $\beta,\gamma\in\mathcal R(\Q)$ and $\sat(\pi)$ is equivalent to $\beta\cup\gamma$, then $\beta$ or $\gamma$ is null.
\end{theorem}

\noindent\emph{Depends on Theorem~\ref{ch8:thm-orthogonality} under the stated hypotheses. The application to covers uses Source Theorems~\ref{ch6:st-geometry} and~\ref{ch6:st-low}, both \novel.}

\begin{proof}
\emph{Base change.} By Arthur--Clozel \cite[Ch.~3, Theorems~4.2 and~5.1, and (1.1); Ch.~1, \S4.2]{AC89}, the quadratic base change $\Pi$ of $\pi$ to $k$ exists. Either $\Pi$ is cuspidal; put $r=1$ and $\sigma_1=\Pi$. Or $n$ is even and $\Pi=\sigma\boxplus\sigma^\theta$ with $\theta$ complex conjugation; put $\sigma_1=\sigma$, $\sigma_2=\sigma^\theta$. At unramified places the local base change of a spherical $\pi_p$ is spherical with Satake multiset $\sat(\pi)(p)^{(f_v)}$. The $\sigma_j$ are unitary: the central character of $\Pi$ is $\omega_\pi\circ N_{k/\Q}$, which is unitary. In the second case, if $\omega_\sigma=\omega_0|\cdot|^s$ with $\omega_0$ unitary, then $|\omega_\sigma\omega_{\sigma^\theta}|=|\cdot|^{2s}$ because the adelic absolute value is $\theta$-invariant, so $s=0$. A cuspidal representation with unitary central character is unitary.

\emph{Matching.} At almost all $v$, by Arthur--Clozel and the irreducibility of unitary induction, $\bigcup_j\sat(\sigma_j)(v)=\sat(\pi)(p)^{(f_v)}$.

\emph{Membership.} If $\sigma_j$ has rank $1$ or $2$, $\sat(\sigma_j)\in\mathcal R(k)$ by hypothesis. If it has rank $\ge3$, Theorem~\ref{ch8:thm-orthogonality} applies over $k$ and gives $\sat(\sigma_j)\in\mathcal R(k)$.

\emph{Conclusion.} Proposition~\ref{ch8:prop-descent} gives (a). Proposition~\ref{ch8:prop-simple} over $\Q$, with (R1) supplied by (D3), gives (b).
\end{proof}

\subsection{Architecture of the cover theorem}

\begin{sourcesketch}
The source applies the results above with $\mathcal R(E)$ the set of systems over $E$ represented by a theta line in a large equipped world (Definition~\ref{ch6:def-represents}). It establishes the hypotheses as follows.

\emph{Step 0.} The archimedean hypothesis of Definition~\ref{ch8:def-known} makes every cusp of rank $\ge2$ allowed, so Source Theorem~\ref{ch6:st-geometry} applies to those of rank $\ge3$. Together with the source's comparison between spreading along Frobenius maps and window sums, it gives condition~(G).

\emph{Step 1.} Property (R1) of represented systems comes from the classical theorems and the temperedness of the automorphic representation attached to an eigenform. Property (R2) is a closure property of represented systems under unitary twists. Forms of rank at most two are represented by Source Theorem~\ref{ch6:st-low}.

\emph{Step 2.} Theorem~\ref{ch8:thm-orthogonality} and Proposition~\ref{ch8:prop-simple} over $\Q(i)$, and Theorem~\ref{ch8:thm-rational} over $\Q$, show that $\params f$ is represented and irreducible in $\mathcal R$. Here (D1)--(D2) are the source's operations of sum and induction on represented systems. (D3) and the passage from a represented Satake system to one of an eigenform use the source's converse theorem in rank three.

\emph{Step 3.} Representability and irreducibility in $\mathcal R$ give a cover. A representation on one absolute cover transports to every label group, and irreducibility of the system in $\mathcal R$ forces irreducibility of the unitary representation.

The closure operations of Source Theorem~\ref{ch6:st-closure} are not used here; they belong to the potential automorphy argument of Section~\ref{ch8:sec-potential}.
\end{sourcesketch}
%%%% ---- end ch8/B2.tex ----

%%%% ---- begin ch8/B3.tex ----
%% Chapter 8, part B3: finite-cover reciprocity and the one-prime criterion.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\cls}{\operatorname{cls}}
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\WR}{W_{\R}}

\section{Finite-cover reciprocity}\label{ch8:sec-reciprocity}

The second main theorem characterises the systems carried by unitary representations of label groups with a prescribed Hodge--Tate type at infinity: they are exactly the systems of Frobenius eigenvalues of compatible families of $\ell$-adic Galois representations whose eigenvalues are Weil numbers.

\subsection{Infinite places of covers}

Let $\WR$ be the Weil group of $\R$, containing $\C^\times$ with index two, and let $\pos:\WR\to\R$ be $\pos(w)=\log\|w\|^2$ in the quaternion model. Let $N$ be a cover of a theta line $\Theta$ by a flow $Z$ (Definition~\ref{ch6:def-cover}).

\begin{definition}\label{ch8:def-infinite-place}
An \emph{infinite place} of $N$ is a continuous homomorphism $\iota:\WR\to Z$ for which there is a choice of Frobenius elements $\mathrm{Fr}(p)$ of $N$ at every prime $p$ (Definition~\ref{ch6:def-frobenius}) such that $\pos\circ\iota=\pos$ and, for every $d$ and every continuous homomorphism $\pi:Z\to U(d)$, there are archimedean shifts $\mu$ read off from $\operatorname{tr}\pi\circ\iota$ for which the system $p\mapsto\{\text{roots of the characteristic polynomial of }\pi(\mathrm{Fr}(p))\}$ has a \emph{completion} with shifts $\mu$. A completion is an entire function $\Xi$, all of whose zeros lie on $\operatorname{Re}s=\frac12$, with $\Xi(s)=\eta\,\overline{\Xi(1-\bar s)}$ for some $|\eta|=1$, and equal for $\operatorname{Re}s>1$ to the Euler product of the system times $\prod_{\tau\in T}(s-i\tau)(s-1-i\tau)$ for a finite real multiset $T$, a power $Q^s$ with $Q>0$, gamma factors $\Gamma_\R(s+m)$ for $m\in\mu$, and finitely many factors $(1-zp^{-s})^j$ with $|z|\le1$ and $j\in\Z$.
\end{definition}

To read off the shifts put $u(w)=w/|w|$ on $\C^\times$ and $u(w)=0$ on the other coset of $\WR$. Write $\epsilon$ for the sign of the coset, positive on $\C^\times$, and $h_\beta(w)=e^{i\beta\pos(w)}$ for $\beta\in\R$. The trace and its multiset of shifts must be a finite sum, possibly empty, of pairs from the following table, adding multisets with multiplicity.
\[
\begin{array}{c|c}
\text{character}&\text{shifts}\\ \hline
 h_\beta&\{-i\beta\}\\
 \epsilon h_\beta&\{1-i\beta\}\\
 2h_\beta\operatorname{Re}(u^n),\quad n\in\Z_{>0}
 &\{n/2-i\beta,n/2+1-i\beta\}
\end{array}
\]

Let $F$ be a number field, $\Lambda=(H,\cls)$ a label group of $N$ for $F$ (Definition~\ref{ch6:def-labels}), $d,a\ge0$ integers and $\alpha$ a system over $F$. Put
\[
 Q_v(X)=\prod_{z\in\alpha(v)}\bigl(X-\Nv^{a/2}z\bigr).
\]

\begin{definition}\label{ch8:def-weight}
A continuous $\rho:H\to U(d)$ has \emph{weight $a$ at $\iota$} if for every $g\in Z$ there are integers $0\le h_1,\dots,h_d\le a$ such that for every $u\in\C^\times$ the element $x=g\,\iota(u)\,g^{-1}$ lies in $H$ and $|u|^a\operatorname{tr}\rho(x)=\sum_iu^{h_i}\bar u^{a-h_i}$. It \emph{has eigenvalues $\alpha$} if at almost all $v$ the characteristic polynomial of $\rho(u)$ has roots $\alpha(v)$ for every Frobenius label $u$ at~$v$.

The system $\alpha$ is \emph{Weil of weight $a$} if there is a number field $E\subset\C$ containing the coefficients of $Q_v$ at almost all $v$, such that at almost all $v$ every root of $Q_v$ is an algebraic integer all of whose conjugates have absolute value $\Nv^{a/2}$.

The system $\alpha$ is \emph{$\ell$-adic of dimension $d$ and weight $a$}, for a prime $\ell$, if there are a number field $E\subset\C$ and polynomials $P_v\in E[X]$ with $P_v=Q_v$ at almost all $v$ such that for every embedding $\mu:E\to\Qlb$ there is a continuous $r:\Gal(\overline F/F)\to\GL_d(\Qlb)$ which at almost all $v$ is trivial on inertia at $v$ and has $\mu(P_v)$ as the characteristic polynomial of an \emph{arithmetic} Frobenius at $v$. It is \emph{compatible of dimension $d$ and weight $a$} if one such $E$ and $(P_v)$ serve for every prime~$\ell$.
\end{definition}

Arithmetic Frobenius means $\sigma(x)\equiv x^{\Nv}$ modulo a prime above $v$; this is the source's convention.

\begin{sourcethm}[Finite-cover reciprocity]\novel{}\label{ch8:st-finite-cover-reciprocity}\label{ch8:S4}
Let $L$ be a large equipped linear world, $\Theta$ a theta line in $L$, $N$ an absolute cover of $\Theta$ by a flow $Z$ and $\iota$ an infinite place of $N$. Let $F$ be a number field, $\Lambda=(H,\cls)$ a label group of $N$ for $F$, $d,a\ge0$ and $\alpha$ a system over $F$. The following are equivalent:
\begin{enumerate}
\item there is a continuous $\rho:H\to U(d)$ of weight $a$ at $\iota$ with eigenvalues $\alpha$;
\item $\alpha$ is Weil of weight $a$, and compatible of dimension $d$ and weight $a$.
\end{enumerate}
\end{sourcethm}
\leanref{FiniteCoverTheory.Main.reciprocity}

\begin{sourcethm}[One-prime criterion]\novel{}\label{ch8:st-one-prime}\label{ch8:S5}
In the situation of Source Theorem~\ref{ch8:st-finite-cover-reciprocity}, let $\ell$ be a prime. If $\alpha$ is Weil of weight $a$ and $\ell$-adic of dimension $d$ and weight $a$ at the single prime $\ell$, then there is a continuous $\rho:H\to U(d)$ of weight $a$ at $\iota$ with eigenvalues~$\alpha$.
\end{sourcethm}
\leanref{FiniteCoverTheory.Main.one\_prime}

\noindent\emph{Source Theorems~\ref{ch8:st-finite-cover-reciprocity} and~\ref{ch8:st-one-prime} depend on no other Source Theorem of the book}; both are \novel.

The implication (ii)$\Rightarrow$(i) of Source Theorem~\ref{ch8:st-finite-cover-reciprocity} follows from Source Theorem~\ref{ch8:st-one-prime} applied with $\ell=2$. Combined, the two theorems say that a Weil system that is $\ell$-adic for one $\ell$ is automatically compatible, with companions at every prime.

\begin{sourcesketch}
We describe how the source proves Source Theorems~\ref{ch8:st-finite-cover-reciprocity} and~\ref{ch8:st-one-prime}, in logical order. Fix $L,\Theta,N,\iota$, the number field $F$ and the label group $\Lambda=(H,\cls)$.

\emph{Step 0: moving to a stage.} Choose a subfield $k\subset\overline{\Q}$ with an isomorphism $k\cong F$. The source constructs a \emph{stage}: a cover of the same flow $Z$ carrying additional structure (a theta line with Frobenius choices, a ground, sheaves and places on the world, and an extension by $Z$ that is Galois-closed over the field of the theta line) and a continuous surjection $\mathrm{gal}:Z\to G_\Q$ compatible with Frobenius elements. It comes with a morphism of covers from $N$ to the stage that is the identity on $Z$, and a label group $\Lambda'=(H',\cls')$ of the stage for $F$ with $H'=\mathrm{gal}^{-1}(G_k)$. A relabelling map transports representations of $H$ to representations of $H'$ and back. It preserves eigenvalues at Frobenius labels and the weight at $\iota$ (by Proposition~\ref{ch8:prop-traces}(2), weights depend only on traces). All later steps take place on the stage, where $H'$ is visibly the preimage of an open subgroup of $G_\Q$.

\emph{Step 1: no flow and algebraicity.} A representation of weight $a$ at $\iota$ is trivial on the central real line of $Z$. This is the ``no flow'' theorem of the source, sketched below. For a representation trivial on the real line, being \emph{algebraic} at $\iota$ in the source's sense (a condition on its restriction to $\iota(\C^\times)$) is equivalent to having weight~$a$. This is the dictionary between weights at $\iota$ and Hodge--Tate-type data.

\emph{Step 2: purity and integrality (the forward direction, Weil).} An algebraic representation $R$ of $Z$ is shown to be \emph{Weil on the cover}: there is a number field $E\subset\C$ such that for almost every $p$, every Frobenius element $z$ at $p$ and every $r\ge1$, the characteristic polynomial of $p^{ar/2}R(z^r)$ has coefficients in $E$ and algebraic-integer roots all of whose conjugates have absolute value $p^{ar/2}$. The proof passes to a linear quotient of $Z$ through which $R$ factors. It then uses the Gaussian (theta) structure of the stage: a plane with its classes and a theta character. The source's rules for algebraic representations show that the traces are rational (coefficients in a number field). Taming shows they are integral. The classes give purity. Applied to the representation of $Z$ built from $\rho$, this gives that the eigenvalues of $\rho$ form a Weil system of weight~$a$.

\emph{Step 3: companions (the forward direction, compatibility).} From a representation $R$ of $H'$ that is Weil on the cover, the source produces, for every prime $\ell$ and every isomorphism $j:\Qlb\to\C$, a continuous representation $r:G_k\to\GL_d(\Qlb)$. It is unramified at almost all $p$, and at Frobenius elements its characteristic polynomial, transported by $j$, equals that of $\Nv^{a/2}R(u)$ for a Frobenius label $u$ at $v$. Indeed, for $v$ of residue degree $f$ above $p$, the label uses the $f$th power and the scalar is $p^{fa/2}$. The construction goes through a local structure attached to a flat place of a linear quotient. It uses the source's theorem that \emph{finite covers are Galois} (Subsection~\ref{ch8:ssec-galois}): every element of $Z$ with trivial image in $G_\Q$ lies in every open subgroup of~$Z$. Thus finite quotients of $Z$ are quotients of $G_\Q$, and open subgroups of $Z$ correspond to open subgroups of~$G_\Q$. Fix $E$ from Step~2 and take $P_v=Q_v$ at good places, choosing arbitrary polynomials over $E$ at the finitely many exceptions. Given $\mu:E\to\Qlb$, choose $j$ extending $\mu^{-1}$ on $\mu(E)$. Then $j^{-1}(Q_v)=\mu(P_v)$ at good places. This gives compatibility of dimension $d$ and weight $a$ in the sense of Definition~\ref{ch8:def-weight}.

\emph{Step 4: motives (the backward direction).} Let $\alpha$ be Weil of weight $a$ and $\ell$-adic of dimension $d$ and weight $a$ for one prime $\ell$. The $\ell$-adic representations attached to the embeddings of the coefficient field form a system over $k$ with integral Frobenius traces bounded by a fixed power of the norm. By the source's theorem on pure systems (located in its rank-three part), there are an embedding $\Q_\ell\to\C$ and a character of $G_k$ with Frobenius polynomial $Q_v$ at almost all places. Each of its pieces is the character of a \emph{motive} in the source's sense, a system realised by sliding functions. Every motive is \emph{carried} by the stage: there is a representation of $H'$, trivial on the real line, whose eigenvalues at Frobenius labels are the Frobenius eigenvalues of the motive divided by $\Nv^{a/2}$. Carried systems are closed under sums, so $\alpha$ is carried by some $\rho:H'\to U(d)$. The dimension is $d$ because $\alpha(v)$ has $d$ elements at almost all~$v$.

\emph{Step 5: the converse theorem.} A representation of $H'$ trivial on the real line whose eigenvalues form a Weil system is Weil on the cover. The source's \emph{converse theorem for finite covers} shows that such a representation is algebraic at~$\iota$. Its proof combines the finiteness of the characters of the stage with the Galois property of finite covers from Step~3. By Step~1 the representation has weight $a$. Relabelling back to $\Lambda$ (Step~0) gives Source Theorem~\ref{ch8:st-one-prime}. The implication (i)$\Rightarrow$(ii) of Source Theorem~\ref{ch8:st-finite-cover-reciprocity} is Steps~1--3, and (ii)$\Rightarrow$(i) is Source Theorem~\ref{ch8:st-one-prime} with $\ell=2$.

\emph{Where the depth lies.} Step~1 uses weight-zero finiteness. The following sketches develop four further inputs: purity and integrality on the Gaussian quotient (Step~2); the Galois property of finite covers (Step~3), proved in the source's algebraicity part, its largest component here by size; the converse theorem for finite covers (Step~5); and the theorem on pure systems (Step~4). The finite-cover part of the source is about $129{,}000$ lines.
\end{sourcesketch}
\leanref{FiniteCoverTheory.Join.reciprocity, Join.onePrime}
\leanref{Step 0: Join.exists\_subfield, Join.exists\_moved, Join.exists\_relabel; Steps 1-3: Join.noFlow, Join.weil, Join.compatible, instances FiniteCoverConverse.PureIntegers, FiniteCoverConverse.HasCompanions, FiniteCovers}
\leanref{Steps 4-5: Join.exists\_matches, SteinbergRankThree.Full.exists\_motives, Join.carried\_iff, FiniteCoverConverse.Converse}

\begin{sourcesketch}
\emph{Why the central line acts trivially (Step~1).}
Write $c(t)$ for the distinguished central line of $Z$, with
$\pos c(t)=t$. The positive real elements $\iota(u\bar u)$ need
not have been identified with this line. The source bridges the two
using its weight-zero finiteness theorem. The input needed here is
that a one-dimensional unitary representation of the whole group,
of weight zero and trivial on the distinguished line, has finite
image. Crucially this holds also after changing the central section
of $\pos$ and transporting the cover and infinite place.

First consider a unitary character $\delta$ of $Z$ trivial on all
$\iota(u\bar u)$. In the real Weil group $v$ and $\bar v$ are
conjugate. Writing $u=v^2$ gives
$\delta(\iota(u))=\delta(\iota(v\bar v))=1$.
Thus $K=\ker\delta$ maps onto $\R$ by $\pos$, since the infinite
place attains every position. Suppose
$\delta(c(t))=e^{i\lambda t}$ with $\lambda\ne0$.
The restriction of $\pos$ to $K$ is proper, since $K$ is closed
and the inverse image in $Z$ of a compact interval is the product
of its image under $c$ with the compact kernel of $\pos$.
The source's section theorem gives a continuous homomorphic section
with image central in $K$. It is central in $Z$ too, since every
element can be multiplied by some $c(t)$ to put it in $K$.
Use this section as the new line. Now $\delta$ is trivial on the
line and has weight zero, so has finite image, contradicting its
values on the original line. Hence $\lambda=0$.

For a representation of $H'$ of weight $a$, substituting $u\bar u$
in the weight identity gives trace equal to dimension on every
conjugate of $\iota(u\bar u)$. A unitary matrix with this trace is
the identity, so the assertion passes to each irreducible summand.
Induce one such summand to $Z$. Each coset contributes the full
trace there, so the induced representation is still trivial on
$\iota(u\bar u)$. On $c(t)$ it acts by a scalar $e^{i\tau t}$,
since the line is central and lies in $H'$. Its determinant therefore
satisfies the preceding character argument with $\lambda=m\tau$,
where $m>0$ is the induced dimension. Thus $\tau=0$ for every
summand, as required.
\end{sourcesketch}
\leanref{FiniteCoverTheory.Join.noFlow, stiff, finite\_of\_still; exists\_line, Stiff.frequency,
Stiff.untwisted, Stiff.still}

The next sketch gives Step~2 in more detail. It is the forward half of the finite-cover theory that does not go through the Galois property of finite covers.

\begin{sourcesketch}
Fix a stage for $Z$ and a representation $R$ of an open subgroup $H$ of $Z$, of dimension $d$, trivial on the real line. Put $\Theta_R(z)=e^{a\pos(z)/2}R(z)$ for $z\in H$ and $\Theta_R(z)=0$ otherwise. Suppose that $R$ is \emph{algebraic at $\iota$} with weight $a$: for every $g\in Z$ there are integers $0\le h_1,\dots,h_d\le a$ with $\operatorname{tr}\Theta_R(g\,\iota(u)\,g^{-1})=\sum_iu^{h_i}\bar u^{\,a-h_i}$ for all $u\in\C^\times$. ``Weil on the cover'' is the conjunction of three properties. They concern the roots of $\Theta_R(z)$ for $z$ conjugate to a power $\theta^r$ ($r\ge1$) of the Frobenius element $\theta$ at a good prime~$p$:
\begin{itemize}
\item \emph{rational}: all these traces lie in one number field $E$;
\item \emph{integral}: all these roots are algebraic integers;
\item \emph{pure}: every conjugate of such a root $\alpha$ has the same absolute value as $\alpha$, namely $p^{ar/2}$.
\end{itemize}
The source proves them in five moves.

\emph{(a) A linear quotient and a plane.} The source chooses a continuous surjection $q:Z\to Z'$ onto a Lie flow through which $R$ factors, together with a unitary \emph{Gauss datum} of the stage (\texttt{exists\_quotient}, \texttt{Stage.exists\_gauss}). On $Z'$ it builds a \emph{plane}: an auxiliary linear world with sheaves and places, on which the flow $Z'$ acts, with a local system of Frobenius classes matching those of the stage (the stage \emph{has classes} on the plane), a global structure, and no diffusion part in its energy (\texttt{exists\_plane}). The Gauss datum then gives a Gauss character $\chi$ on the plane.

\emph{(b) A real representation of the whole flow.} Replace $R$ by $R'=\operatorname{Ind}_H^{Z}R\oplus\overline{\operatorname{Ind}_H^{Z}R}$. It is defined on all of $Z$ and has real trace, namely $\sum_c\bigl(\operatorname{tr}R(c^{-1}zc)+\overline{\operatorname{tr}R(c^{-1}zc)}\bigr)$ over coset representatives $c$. It is again algebraic at $\iota$. The source shows that integrality and purity pass from $R'$ back to $R$.

\emph{(c) Rationality, from the rules.} For a real-linear functional $\varphi$ on $\C$ (real or imaginary part), the sequence $r\mapsto\varphi(\operatorname{tr}\Theta_R(z^r))$ lies in the span of the geometric sequences $r\mapsto\alpha^r$ and $r\mapsto\bar\alpha^r$, with $\alpha$ running over the roots. The plane, the Gauss character $\chi$ and algebraicity at $\iota$ give a \emph{scene}, which satisfies the source's list of analytic rules. Applied to these geometric sums, the rules place all their values in one number field $E$.

\emph{(d) Integrality and boundedness, from taming.} From a real representation that is algebraic at $\iota$, the source's arithmetic of generic primes produces a \emph{tamed} structure. It consists of the following. The denominators of the trace values are cleared, so the roots are algebraic integers. Every conjugate $\alpha'$ of a root $\alpha$ of $\Theta_{R'}(z)$ satisfies $|\alpha'|\le e^{C\pos z}$ for a constant $C$. And the power sums are \emph{not isolated}, a non-degeneracy condition on their growth along the powers of~$z$.

\emph{(e) Purity, from persistence.} This is the idea-carrying step. Let $s(p)$ be the multiset of roots of $\Theta_{R'}$ at the Frobenius elements over $p$. Then $|\alpha|=p^{a/2}$ for $\alpha\in s(p)$, the power sums of $s(p)$ lie in $E$, the roots are algebraic integers, and $|\sigma(\alpha)|\le p^A$ for every automorphism $\sigma$ of $\C$. If the dimension is zero there is nothing to prove. Otherwise fix $\sigma$. The bound $p^A$ and non-isolation give a growth rate $\beta$ for the traces $|\sigma(\operatorname{tr}\Theta_{R'})|$ along the primes, with the following three properties.
\begin{enumerate}[label=(\roman*)]
\item Outside one finite set of primes, $|\sigma(\alpha)|\le p^\gamma$ for every $\gamma>\beta$ and every $\alpha\in s(p)$. At each such prime let $\gamma$ decrease to $\beta$.
\item At almost every $p$ some $\alpha\in s(p)$ has $|\sigma(\alpha)|\ge p^{\beta}$.
\item For almost every $p$ the maximum of $|\sigma(\alpha)|$ is therefore exactly $p^\beta$. In particular $\beta$ is rational, as explained below.
\end{enumerate}
Property~(ii) is where the stage enters. Normalise $\sigma(\operatorname{tr}\Theta_{R'})$ by the rate along the places of the stage above~$p$. The trace is integral on the stage, so the source's \emph{persistence theorem} (Rigidity/Persistence) applies to it. For an integral relation $f(\zeta)=\sum_lg_lf(\zeta\theta^{-r_l})$ at the places over $p$, whose coefficients $g_l$ are algebraic integers in $E$, the theorem says that some term $g_lf(\theta\,\cdot)$ is not rare at the normalised scale. If every root at $p$ were smaller than $p^\beta$, the Cayley--Hamilton relation for $\Theta_{R'}(\theta^r)$ would give such a relation with every term rare, a contradiction.

To see the rationality in (iii), choose three distinct primes for which the maximum is attained at the stated value. For each, $p^\beta$ is algebraic since its square is the product of an algebraic integer and its complex conjugate. The three logarithms of the primes are linearly independent over $\Q$ by unique factorisation. If $1,\beta$ were also independent over $\Q$, the six exponentials theorem would make at least one of the six numbers $p,p^\beta$ transcendental.

Now choose a maximising root $\alpha$ and write $c$ for complex conjugation. Both $x=\alpha$ and $x=\sigma\alpha$ satisfy
\[
 |\tau x|\,|\tau c x|=|x|^2
\]
for every field embedding $\tau:\C\to\C$, since some positive integral power of $x\,c x$ is rational. Put $\rho=\tau c\sigma^{-1}$. Applying the identity first to $\sigma\alpha$ with $\rho$ and then to $\alpha$ with $\tau$ gives
\[
 |\tau\alpha|\,|\sigma\alpha|^2
 =|\rho c\sigma\alpha|\,|\alpha|^2.
\]
Taking the supremum over $\tau$ and cancelling the finite positive supremum of $|\tau\alpha|$ gives $p^\beta\le p^{a/2}$.

Finally the exceptional set must work for all conjugates at once. Take one automorphism extending each embedding of the number field of power sums and discard the finitely many exceptional primes for these choices. Any other embedding of $\C$ agrees on all the power sums with one of the chosen automorphisms. The power sums determine the multiset, so the bound holds for every embedding. The displayed product identity for each root now forces equality in both factors.

Applied to the representation of $Z$ built from $\rho$, moves (a)--(e) give that the eigenvalues of $\rho$ form a Weil system of weight~$a$. The same three inputs, rules, taming and persistence, also give the companion and all-primes statements; those use in addition the Galois property of finite covers.
\end{sourcesketch}
\leanref{FiniteCoverConverse.PureIntegers instance; Stage.HasClasses.isPure; Rigid.Purity.HasRoots.pure, norm\_le, exists\_large, exists\_rat, balanced, Balanced.le, Balanced.eq; Stage.persists; Plane.hasRules; Generic.IsTamed}

\begin{remark}\label{ch8:rem-conjugates}
The set of systems satisfying~(i) is stable under $\operatorname{Aut}(\C)$, in the following sense. Let $\alpha$ satisfy (i) with weight $a$, let $s\in\operatorname{Aut}(\C)$, and put $\beta(v)=\{s(\Nv^{a/2}z)/\Nv^{a/2}:z\in\alpha(v)\}$. Then $Q^\beta_v=s(Q^\alpha_v)$. If $\alpha$ is Weil with field $E$, then $\beta$ is Weil with field $s(E)$: the roots of $s(Q_v)$ are the images under $s$ of algebraic integers, and their conjugates are conjugates of the original roots. If $\alpha$ is compatible with data $(E,P_v)$, then $\beta$ is compatible with data $(s(E),s(P_v))$, using for an embedding $\mu':s(E)\to\Qlb$ the representation attached to $\mu'\circ s$. By Source Theorem~\ref{ch8:st-finite-cover-reciprocity} applied twice, $\beta$ satisfies~(i).
\end{remark}

\subsection{Finite covers are Galois}\label{ch8:ssec-galois}

Both deep inputs of Steps~3 and~5 above, companions and the converse theorem for finite covers, rest in the source on one statement about stages: if $\mathrm{gal}:Z\to G_\Q$ is the continuous surjection carried by a stage, then every open subgroup $H$ of $Z$ contains $\ker(\mathrm{gal})$. In this subsection we prove the step of its proof that carries the idea, and describe the rest. The idea is arithmetic. If $\ker(\mathrm{gal})\not\subseteq H$, then Frobenius elements lying in $H$ fix, on average, too few roots of any irreducible integer polynomial. The source then constructs integer polynomials with many roots modulo the primes whose Frobenius lies in $H$, and a density count turns the two facts into a contradiction.

We use the following notation in this subsection. $G_\Q=\Gal(\Qb/\Q)$ with its Krull topology, and $\mathcal O$ is the ring of algebraic integers of $\Qb$. An \emph{arithmetic Frobenius} at a prime $p$ is a $\sigma\in G_\Q$ with $\sigma(x)-x^p\in\mathfrak P$ for all $x\in\mathcal O$, for some maximal ideal $\mathfrak P\supseteq p\mathcal O$. $I_p$ is the closed subgroup of $G_\Q$ generated by the inertia groups of all maximal ideals of $\mathcal O$ above $p$. Put $w_p=(\log p)/p$. For real $t$ and $\iota>0$, $S(\iota,t)$ is the set of primes with $t\le\log p<t+\iota$, and $W(t)$ is the set of primes with $e^t\le p\le e^{1/2}e^t$. For $F\in\Z[X]$, $r_p(F)$ is the number of roots of $F$ in $\Z/p\Z$.

\begin{proposition}[Root-count criterion]\label{ch8:prop-root-count}
Let $Z$ be a topological group and $\gamma:Z\to G_\Q$ a continuous surjective homomorphism. For every prime $p$ let $\mu_p$ be a measure of total mass at most $1$ on a measurable space $\Omega_p$, and $\theta_p:\Omega_p\to Z$ a measurable map. Let $H$ be an open normal subgroup of $Z$ of finite index $n$. Assume:
\begin{enumerate}
\item[(F)] for all but finitely many $p$ and $\mu_p$-almost every $\omega$, $\gamma(\theta_p(\omega))\in\sigma I_p$ for some arithmetic Frobenius $\sigma$ at $p$;
\item[(L)] for every $c<\frac25\cdot\frac1n$ and all sufficiently large $t$, $\sum_{p\in S(2/5,t)}w_p\,\mu_p\{\theta_p\in H\}\ge c$;
\item[(U)] there are $K\ge0$ and a finite set $B$ of primes with the following property. Let $M\ge1$, let $F\in\Z[X]$ be irreducible of degree $\ge1$ with coefficients of absolute value at most $e^M$, with splitting field $E_F$, let $V\subseteq G_\Q$ be an open subgroup containing $\Gal(\Qb/E_F)$, $U=H\cap\gamma^{-1}(V)$, $P\ge40$, and let $S\subseteq S(2/5,P)$ consist of primes outside $B$ unramified in $E_F$. Then
\[\sum_{p\in S}w_p\,\mu_p\{\theta_p\in U\}\le\frac{3/5}{[Z:U]}+K\,[Z:U]\,M(\deg F)^2e^{-P/2}.\]
\end{enumerate}
Let $\mathrm{Split}$ be a property of primes such that
\begin{enumerate}
\item[(Sp)] for all but finitely many $p$ and $\mu_p$-almost every $\omega$ with $\theta_p(\omega)\in H$, $p$ has $\mathrm{Split}$;
\item[(R)] for every $\kappa\ge1$ there are $P\ge\kappa$ and an irreducible $F\in\Z[X]$ with $1\le\deg F\le P$, coefficients of absolute value at most $\exp(\exp(P/\kappa))$, and
\[\kappa\cdot\#\{p\in W(P):\ p\text{ has }\mathrm{Split}\text{ and }r_p(F)<n\}\le\#W(P).\]
\end{enumerate}
Then $\ker\gamma\subseteq H$.
\end{proposition}

Hypothesis (U) is an upper bound of Chebotarev type with a power saving $e^{-P/2}$, uniform in the auxiliary number field, which enters only through the size of $F$. Hypothesis (R) says that at almost all primes whose Frobenius lies in $H$ the polynomial $F$ has at least $[Z:H]$ roots modulo~$p$.

\begin{proof}
Suppose $z_0\in\ker\gamma$ and $z_0\notin H$.

\emph{Roots modulo $p$.} Let $F\in\Z[X]$ be irreducible of degree $m\ge1$ with leading coefficient $a$. By Gauss's lemma $F$ is irreducible over $\Q$, hence $F=a\prod_{i=1}^m(X-x_i)$ with distinct $x_i\in\Qb$. The numbers $y_i=ax_i$ lie in $\mathcal O$, and $\Delta(F)=a\prod_{i\ne j}(y_i-y_j)$ is a nonzero integer. If the coefficients of $F$ are at most $e^M$ in absolute value, $M\ge1$, then Cauchy's bound gives $|x_i|\le1+e^M\le e^{2M}$, so $|y_i-y_j|\le e^{4M}$ and $|\Delta(F)|\le e^{5Mm^2}$; hence $\sum_{p\mid\Delta(F)}\log p\le5Mm^2$. Let $p\nmid\Delta(F)$. An element $u$ of the inertia group of a prime $\mathfrak P'\mid p$ sends $y_i$ to some $y_j$ with $y_j-y_i\in\mathfrak P'$, and $j=i$ since $\Delta(F)\notin\mathfrak P'$. So $I_p$ fixes every root, and $p$ is unramified in $E_F$. Now let $g=\sigma u$ with $\sigma$ an arithmetic Frobenius for $\mathfrak P\mid p$ and $u\in I_p$. If $F(z)\equiv0\pmod p$ then $a^{m-1}F(z)=\prod_i(az-y_i)\in\mathfrak P$, so $az-y_i\in\mathfrak P$ for some $i=i(z)$; distinct residues $z$ give distinct $i$, because $p\nmid a$. For $i=i(z)$ we have $\sigma(y_i)\equiv y_i^p\equiv(az)^p\equiv az\equiv y_i\pmod{\mathfrak P}$, and $\sigma(y_i)$ is some $y_j$, so $j=i$ as before. Thus $g$ fixes $x_{i(z)}$, and
\[r_p(F)\le\#\{i:\ g(x_i)=x_i\}.\]

\emph{Root stabilisers.} For a root $x$ let $\mathrm{St}(x)\subseteq G_\Q$ be its stabiliser and $U_x=H\cap\gamma^{-1}(\mathrm{St}(x))$. Since $G_\Q$ permutes the $m$ roots transitively and $\gamma$ is onto, $[Z:\gamma^{-1}\mathrm{St}(x)]=m$, so $[Z:U_x]\le nm$. Since $z_0\in\gamma^{-1}\mathrm{St}(x)$ and $z_0\notin U_x$, also $[Z:U_x]\ge2m$.

\emph{Windows.} For $t\ge1$, $\iota\le\frac12$ and any property $Q$ of primes,
\[\Bigl(\sum_{p\in S(\iota,t),\,Q(p)}w_p\Bigr)\cdot\#W(t)\le2^8\,\#\{p\in W(t):Q(p)\}.\]
Indeed $S(\iota,t)\subseteq W(t)$ and $w_p\le2te^{-t}$ there, while $\#W(t)\le\pi(e^{t+1/2})\le2.1\,e^t/t$ by the bound $\pi(y)<1.25506\,y/\log y$ of Rosser and Schoenfeld \cite[Cor.~1]{RS62}.

\emph{The count.} Choose $P_0\ge40$ beyond the finitely many exceptional primes of (F), (Sp) and the set $B$, beyond the threshold of (L) for $c=\frac13\cdot\frac1n$, and such that $5nP^2e^{P/4}e^{-P}\le\frac1{100}$ and $KnP^4e^{P/4}e^{-P/2}\le\frac1{100}$ for $P\ge P_0$. Apply (R) with $\kappa=\max(P_0,\,2^8\cdot100\,n)$. This gives $P\ge P_0$ and $F$ of degree $m\le P$ whose coefficients are at most $e^M$ with $M=e^{P/4}$. Let $S=S(2/5,P)$. Call $p\in S$ \emph{bad} if $p\mid\Delta(F)$ and \emph{few} if $p$ has $\mathrm{Split}$ and $r_p(F)<n$. If $p\in S$ is neither, then for almost every $\omega$ with $\theta_p(\omega)\in H$ the prime $p$ has $\mathrm{Split}$, so $r_p(F)\ge n$, and by the root bound at least $n$ roots $x$ satisfy $\theta_p(\omega)\in U_x$. Integrating,
\[n\,\mu_p\{\theta_p\in H\}\le\sum_x\mu_p\{\theta_p\in U_x\}.\]
Multiplying by $w_p$, summing over $S$ and using $\mu_p\le1$ at the bad and few primes, we get
\[n\sum_{p\in S}w_p\mu_p\{\theta_p\in H\}\le n\sum_{\text{bad}}w_p+n\sum_{\text{few}}w_p+\sum_x\sum_{p\in S\text{ not bad}}w_p\,\mu_p\{\theta_p\in U_x\}.\]
By (L) the left side is at least $\frac13$. The bad primes contribute at most $ne^{-P}\cdot5Mm^2\le\frac1{100}$. By the window inequality and (R), the few primes contribute at most $n2^8/\kappa\le\frac1{100}$. By (U) with $V=\mathrm{St}(x)$, and the bounds on $[Z:U_x]$, each root contributes at most $\frac{3/5}{2m}+KnmMm^2e^{-P/2}$, so all $m\le P$ roots together contribute at most $\frac3{10}+\frac1{100}$. Hence $\frac13\le\frac{33}{100}$, a contradiction.
\end{proof}

The margin is $\frac13$ against $\frac3{10}$. The hypothesis $z_0\notin H$ halves the density of Frobenius elements fixing a given root inside $H$. The power saving in (U) absorbs the doubly exponential coefficients of $F$, because they enter only through $\log|\Delta(F)|\le5e^{P/4}P^2$.

\leanref{DivisibilityMarkings.ChebotarevSplittingField.mem\_of\_hasRoots; le\_weight, weight\_le\_share; exists\_weight\_le; card\_roots\_le, exists\_field, sum\_bad\_le}

\begin{sourcesketch}
We describe how the source deduces that finite covers are Galois from Proposition~\ref{ch8:prop-root-count}. Let a stage with flow $Z$ and surjection $\mathrm{gal}:Z\to G_\Q$ be given, with its Frobenius elements $\theta_p(v)$ at the places $v$ above $p$, weighted by the measures $\mu_p$ of the underlying world.

\emph{Step 1: reduction to a finite quotient.} Let $H\subseteq Z$ be open. It has finite index, so its normal core $N$ is open and closed, and $N$ contains the central real line (its preimage in $\R$ is open, closed and nonempty). The quotient of $Z$ by $N\cap\ker\pos$ is again a flow $Z'$. Its compact part $G=\ker\pos'$ is a finite group, and the map $z\mapsto$ (image of $\operatorname{phase}(z)$ in $G$) is a surjection $Z\to G$ with kernel~$N$. So $[Z:N]=|G|$. A prime $p$ is declared \emph{split} if it is good for the stage and almost every Frobenius element above $p$ maps to $1$ in $G$, that is, lies in~$N$; then (Sp) holds for $N$ by definition. It suffices to show $\ker(\mathrm{gal})\subseteq N$.

\emph{Step 2: the density hypotheses.} Hypothesis (F) is part of the definition of a stage, whose Frobenius elements map to arithmetic Frobenius elements modulo inertia. (L) follows from the equidistribution of Frobenius elements of the stage, a qualitative Chebotarev theorem on the flow. The exceptional set $B$ in (U) comes from the fact that inertia at almost every $p$ lies in any given neighbourhood of~$1$. The upper bound (U) is the Weil inequality of the stage's curve applied to the indicator of a short ``cell'' of $U$. This is the same energy inequality that gives the Weil bound of Chapter~\ref{ch:6}. The energy of the cell is bounded by a constant times a genus-type invariant of $E_F$, through the stage's strip estimate, and the source bounds that invariant by $7M(\deg F)^2$ using the discriminant estimate in the proof above.

\emph{Step 3: cells and the square.} For the finite group $G$ the stage supplies \emph{cells}. The split primes have positive lower density in every large window $W(P)$. For each split $p$ the places above $p$ are divided into $|G|$ cells, one for each element of $G$, each of $\mu_p$-mass $1/|G|$. The stage also supplies a \emph{square}. This consists of decreasing flags of neutral subspaces of the world: at good primes, one of rank $1-a$; at split primes and each $\gamma\in G$, one of rank at least $1-a/|G|$, $0<a<1$. Write $O_p(a)$ for the first flag. The square relates these local data to conditions imposed along the real direction of the flow.

A strip $B$ has colour $\sigma\in G$, interval endpoints $x,x+b$ with $0\le b\le 1/2$, and height $h\ge0$. Its profile has value $h$ on the open interval in colour $\sigma$ and zero elsewhere. Its mass is $m(B)=hb/|G|$. Let $K_B$ be the curve kernel at weight one for this profile if $m(B)<1$, and the zero subspace otherwise. For a finite family of strips with disjoint interiors in each colour, put $M=\sum_B m(B)$. At a good prime $p$, for $a\ge0$ and $a+M\le1$, the square gives
\[
 \operatorname{rk}\Bigl(O_p(a)\cap\bigcap_B K_B\Bigr)=1-a-M.
\]
The lower bound follows by adding the codimensions one at a time. For the upper bound the source multiplies all profile heights by the same $0<t<1$. This enlarges the kernels and brings the total mass strictly below one, even at the endpoint $M=1$. Disjointness identifies the intersection of the enlarged kernels with the kernel of the sum of the thinner profiles. The curve's rank formula for that single profile intersected with $O_p(a)$ gives $1-a-tM$. Letting $t$ tend to one gives the upper bound without any continuity assumption on the kernels.

The height estimate measures the cost of each condition. For $b>0$ and $h\le1$ the extended height satisfies, with a single constant $C\ge1$,
\[
 \operatorname{ht}_{\rm ext}(K_B)
 \le m(B)e^x\bigl(1+C(b+h\log(2/b))\bigr).
\]
The square also records how to move a condition past a prime. At a good $p$, translate the interval by $\log p$ and multiply its colour on the right by the colour of Frobenius at a place $v$ above $p$, keeping $h$ fixed. For $a\ge0$ and $a+h\log p\le1$, the local values at $v$ of the old and new kernels intersected with $O_p(a)$ agree for almost every $v$. At split primes the colour stays fixed almost everywhere.

\emph{Step 4: polynomials with many roots.} The square gives a surface with a scaling and a \emph{seesaw} property. The Gaussian model (a Gauss datum of sites, flags and gates on the world, built from the entropy construction) gives \emph{fans}: averaged markings modulo $2^n$ whose sizes and shear displacements are controlled by powers of $\log n$. Together these yield the source's \emph{laws} for the marked ground of~$G$. From the laws, the source works in its ordered field of tame numbers, with lattices, ranks and heights. It proves three theorems there: a divisibility-marking theorem (parameters with controlled corank), a graph theorem (a family of sublattices of the integers and their $|G|$ conjugates, with a vector property at almost every split prime of the window and a pole property at auxiliary primes for $\sigma\neq1$) and a residue theorem. The residue theorem says that at almost every split prime there are integers $A_0\neq0$ and $A(\sigma)$, $\sigma\in G$, of controlled size satisfying an approximate linear relation in the $p$-adic marking. Its roots theorem then produces an irreducible $F$ of degree at most $P$, with coefficients at most $\exp(\exp(P/\kappa))$ and at least $|G|$ roots at all but a proportion $1/\kappa$ of the split primes of $W(P)$. This is hypothesis (R) with $n=|G|$.

\emph{Step 5: conclusion.} Proposition~\ref{ch8:prop-root-count} applied to $N$ gives $\ker(\mathrm{gal})\subseteq N\subseteq H$.

\emph{Where the depth lies.} Steps~1, 2 (given the Chapter~\ref{ch:6} Weil inequality) and~5 are proved or formal. The construction of the polynomials in Step~4 is the bulk of the source's algebraicity part: about $45{,}000$ lines, of which the lattice calculus of the tame numbers and the noise estimates take over half. 

\emph{How one polynomial works at many primes.}
The residues vary with $p$. Even if they satisfy a polynomial relation, a different irreducible factor might account for it at each prime. The source selects a single index by a rank estimate before counting any roots. We describe this selection, taking the estimates on lattices and their local images from the source.

Work first in the source's tame number system, where polynomials are represented by families of ordinary polynomials along an ultrafilter. Write $d$ for the auxiliary degree bound and $\mu>0$ for the rank scale. To a coefficient vector $f$ associate the homogeneous evaluation
\[
 V_f(x,y)=\sum_{k=0}^d f_k y^k x^{d-k}.
\]
Write $\delta(f)$ for the rank gap of the image of the chain lattice for the identity coordinate under the linear form with coefficients $f$, relative to the comparison lattice $K$ chosen in the construction. Crucially, this quantity is independent of $p$. The residue estimates give a nonzero auxiliary polynomial with vector $f$ and $\delta(f)\le25\varepsilon\mu$, where $\varepsilon\le1/1000$.

The source's factor lemma supplies a list of vectors $f_j$, $0\le j\le d$, with controlled coefficients and an exceptional nonzero integer $D$ in the tame system. For $p\nmid D$, a power $N$ of $p$ and $x\ne0$, some index satisfies
\[
 \gcd(V_f(x,y),N)\mid V_{f_j}(x,y).
\]
Choose one split prime satisfying the source's primary and typicality conditions, avoiding $D$, and take $x=A_0$, $y=A(1)$ from its residues. Typicality compares the global rank gaps with their local counterparts simultaneously for the whole list. Using the displayed divisibility in the local image estimate, the source deduces $\delta(f_j)\le\mu/5$. Fix this $j$ for the rest of the argument.

At almost every primary split prime in the window, put $x=A_0$, $y_\gamma=A(\gamma)$ and $g_\gamma=\gcd(V_{f_j}(x,y_\gamma),N)$, with $N$ the prime power used in the local comparison. The bound $\mu/5$ now works in the opposite direction. In the local model for a pair $\gamma,\gamma'$, any multiple of $g_\gamma$ has image size strictly less than $\mu/2$ in the source's normalisation. Surjectivity gives image size at least $\mu/2$ for $x^d$ in the diagonal model. For $\gamma\ne\gamma'$ the pole estimate for $\gamma'\gamma^{-1}\ne1$ gives the same lower bound for the difference term. Thus
\[
 g_\gamma\nmid x^d,\qquad
 g_\gamma\nmid\bigl(x(y_\gamma-y_{\gamma'})\bigr)^d
 \quad(\gamma'\ne\gamma).
\]
These are exactly the two tests in the factor lemma for the associated irreducible polynomial to have at least $|G|$ distinct roots modulo $p$. They handle both the denominator and separation without assuming that $A_0$ is a unit.

Finally, the source chooses $\varepsilon$ with $10|G|\varepsilon$ smaller than both the positive lower share of split primes and $1/\kappa$. The first comparison permits the initial choice of prime. The second bounds the loss from imposing the primary condition. Passing to an ordinary member of the polynomial family gives the degree, coefficient and exceptional-set bounds in (R) together.
\end{sourcesketch}
\leanref{Strip, Square, profile, kernel, rk\_kernel, cost\_exists\_eht\_kernel\_le, exists\_square}
\leanref{FiniteCoverTheory.Stage.existence; Stage.existence\_of\_roots; Stage.exists\_square; Square.exists\_surface; Fan.hasFans; Systems.laws; Laws.hasRoots, rootsTheorem; legsTheorem; graphTheorem}
\leanref{exists\_killing, exists\_roots, rootsTheorem; Fits.exists\_factors, RootsAt.real; ae\_differ}

\begin{sourcesketch}
\emph{The converse theorem for finite covers.} This is Step~5 of the sketch of finite-cover reciprocity: a representation $R$ of weight $w$ on a stage that is Weil on the cover is algebraic at the infinite place $\iota$. The source proves it from ``finite covers are Galois'' in the following steps.
(1) \emph{Weil function.} Let $H$ be the open subgroup on which $R$ is defined. Induce its unitary character to $Z$, obtaining $T$, and put $D=T+\overline T$. The real function $z\mapsto e^{w\pos(z)/2}D(z)$, viewed on a linear quotient of $Z$ through which $R$ factors, takes at Frobenius elements and their powers values that are power sums of Weil numbers of weight $w$ in a fixed number field $E$.
(2) \emph{Motives.} Write these values in an integral basis of $E$. Using that finite covers are Galois, each coordinate agrees at almost all Frobenius elements with a virtual character of motives in the source's sense, evaluated at the image in $G_\Q$. Hence so does the real trace itself.
(3) \emph{Pairs.} This gives a system on $G_\Q$ of weight $w$ and an auxiliary character $\psi$ of $Z$ so that the system matches the scaled sum $e^{w\pos/2}(D+\psi)$ at Frobenius elements. This sum then restricts to $\iota(\C^\times)$ as $\sum_{(p_1,p_2)\in X}e^{p_1s+p_2\bar s}$ (with $u=e^s$) for a multiset $X$ of \emph{exponent pairs} satisfying $\operatorname{Re}(p_1+p_2)=w$ and $p_1-p_2\in\Z$. Exponent pairs occurring in this way are closed under addition, with weights adding. To generate the whole quadrant one needs two weight-one pairs. The stage supplies a representation for the lemniscatic elliptic curve. Its normalised Frobenius traces match those of the curve after division of the latter by $\sqrt p$, and its scaled trace at infinity is $u+\bar u$. Pairing with the Tate module of the curve and adjoining an auxiliary character as before retains both exponents $(1,0)$ and $(0,1)$. Addition now gives $(i,j)$ in weight $i+j$ for all nonnegative integers $i,j$.
(4) \emph{Few characters.} The deep input is a bound on how many exponents a class function on $Z$ realised in the stage's $2$-adic and real coordinates of level $m$ can have. Among pairs with $p_1=p_2$ there are at most $m+1$ distinct ones (if $0$ occurs), and if the entire multiset lies on one line $p_1+p_2=c$ with $c\in\R$, it contains at most $m+1$ distinct pairs. The source derives this from common models of the stage (its boxes, tubes and global flags, about $10{,}000$ lines).
(5) \emph{Pigeonhole.} Collect a pair $p$ with $p_1=p_2$ together with $(0,0),(1,1),\dots,(w,w)$ in one coordinate system of level $w$. The diagonal pairs come from cyclotomic powers. The $n$th power has weight $2n$ but needs only level $n$, so all fit at level $w$. By (4), $p$ is one of them, so $p_1=p_2\in\N$. For a general occurring $p$, adding $(i,j)$ with $j-i=p_1-p_2$ reduces to this case, which gives $p_1+p_2=w$. Then collect $p$ with the $w+1$ pairs $(i,w-i)$, $0\le i\le w$: the sum identity just established applies to every exponent of this combined character, so the second bound in (4) gives $p=(i,w-i)$ for some $i$.
(6) \emph{Recovering the original trace.} The scaled sum is a class function, so the same monomial expansion holds on each conjugate of $\iota(\C^\times)$. Each such connected subgroup lies in every conjugate of the open subgroup $H$. Thus the induced trace there is a sum over all cosets, and the identity coset contributes the trace we seek. After restriction and scaling, the auxiliary character, the conjugate induced character and the other cosets all contribute characters with nonnegative multiplicities. By linear independence of distinct characters none can cancel an exponent of the identity coset. Hence the scaled trace of $R$ on every such subgroup is a sum of monomials $u^i\bar u^{w-i}$ with $0\le i\le w$. This is algebraicity at~$\iota$.
\end{sourcesketch}
\leanref{FiniteCoverTheory.Converse.Sides.isAlgebraic; monomials\_of\_doubled, Occurs.radial, Occurs.sum\_eq, Occurs.exists\_nat; IsWeilFunction.exists\_motives; Stage.fewCharacters, HasCommon.fewCharacters}

\begin{sourcesketch}
\emph{Companions.} This is Step~3 of the sketch of finite-cover reciprocity. Let $R$ be a representation of $H'=\mathrm{gal}^{-1}(G_k)$ on a stage, of dimension $d$ and weight $a$, that is Weil on the cover. Then for every prime $\ell$ and every isomorphism $j:\Qlb\to\C$ there is a continuous semisimple $r:G_k\to\GL_d(\Qlb)$, unramified at almost all places, whose Frobenius characteristic polynomials, transported by $j$, are those of $e^{a\pos/2}R$ at the corresponding Frobenius powers. The source proves this in four steps. The first two are shared with the converse theorem above.
(1) \emph{Weil function.} Write $D=\operatorname{Ind}_{H'}^Z(\operatorname{tr}R)$ and $B=D+\overline D$. The Weil function used by the source is $z\mapsto e^{a\pos(z)/2}B(z)$. The scalar restores the arithmetic normalisation. The two summands combine the induced trace and its complex conjugate.

(2) \emph{Motives.} Using that finite covers are Galois, the source identifies this function at almost all Frobenius elements $z$ with $\chi(\mathrm{gal}(z))$ for a class function $\chi$ on $G_\Q$ in the span of characters of motives. Here a motive is an irreducible piece of the character of an $\ell$-adic system in the source's sense, transported to $\C$ by~$j$.

(3) \emph{One motive for each piece.} Restrict $\chi$ to $G_k$ and expand the restriction as a finite linear combination of motives there. Each motive has a \emph{partner}, an irreducible unitary character of $H'$ whose values at Frobenius powers $z\in H'$, multiplied by $e^{w\pos(z)/2}$ for its weight $w$, give the motive's values at $\mathrm{gal}(z)$. The source's separation of weights for periodic functions puts $B|_{H'}$ in the span of the partners of weight $a$.

Every irreducible piece $\psi$ of $R$ occurs in $B|_{H'}$. Indeed the identity coset in the restricted induced representation already supplies $R$, and adding the conjugate character cannot remove a constituent. Linear independence of irreducible characters on $H'$ therefore gives a motive $u_\psi$ of weight $a$ with partner $\psi$. Sum over the pieces of $R$ with their original multiplicities, discarding the extra pieces introduced by induction and conjugation. This yields
\[
 e^{a\pos(z)/2}\operatorname{tr}R(z)
 =\sum_\psi u_\psi(\mathrm{gal}(z))
\]
for all Frobenius powers in $H'$ outside a finite set of primes.

(4) \emph{$\ell$-adic realisation.} The class function $u=\sum_\psi u_\psi$ on $G_k$ is the character of a finite-dimensional semisimple complex representation of the abstract group $G_k$. It also lies in the algebra generated by the functions $j\circ x$, with $x:G_k\to\Q_\ell$ continuous. Transport that complex representation by $j^{-1}$ to get $r$. Its matrix coefficients are finite combinations of translates of $j^{-1}\circ u$, because a semisimple representation is ``tight''. Hence they are continuous, and so is~$r$. The kernel of $u$, which contains the inertia groups at almost all primes, acts trivially. The eigenvalues of $r(\sigma)$ are fixed by the power sums $u(\sigma^m)$, so after transport by $j$ the characteristic polynomials match those of $\Nv^{a/2}R(u_v)$ for Frobenius labels $u_v$ at good places $v$.
\end{sourcesketch}
\leanref{FiniteCoverConverse.HasCompanions instance; Stage.HasClasses.exists\_galois; Reps.exists\_sum, exists\_matches; exists\_weilFunction; IsWeilFunction.exists\_motives; exists\_motive; exists\_continuous}

\begin{sourcesketch}
\emph{From one prime to a representation of the label group (Step~4).}
Why does Definition~\ref{ch8:def-weight} ask for every embedding of $E$ at the single prime $\ell$? Taking all embeddings together produces rational integer traces. Selecting one embedding at the end recovers the prescribed complex spectrum with its original multiplicities.

\emph{The auxiliary representation.}
Use the field $E$ and polynomials $P_v$ of the $\ell$-adic condition. Identify $F$ with its copy $k$ in $\Qb$. Write $q=\Nv$ at a good place $v$, so $P_v=Q_v$ has degree $d$ by the characteristic polynomial identity. Its coefficients are algebraic integers. Under every embedding into $\C$ the coefficient of $X^{d-i}$ has modulus at most
\[
 {d\choose i}q^{ai/2}\le 2^d q^{ad}\le q^{ad+d},
\]
by the Weil condition and $q\ge2$. This supplies the uniform coefficient bound in the source's definition of a system.

Form $B=\bigoplus_{\mu:E\to\Qlb}r_\mu$ on $G_k$. There are only finitely many summands, so their Frobenius identities hold simultaneously off a finite set. For $d>0$ put $t_v=-[X^{d-1}]P_v$ and in dimension zero take $t_v=0$. At arithmetic Frobenius $\sigma_v$ one has
\[
 \operatorname{tr}B(\sigma_v)=\sum_\mu\mu(t_v)
 =\operatorname{Tr}_{E/\Q}(t_v)\in\Z,\qquad
 |\operatorname{tr}B(\sigma_v)|\le [E:\Q]q^{ad+d}.
\]
The source's descent argument for continuous representations of compact groups places all entries of $B$ in one finite extension $D/\Q_\ell$. Restrict scalars to obtain $R$ over $\Q_\ell$. Its trace is the field trace from $D$ of the trace of $B$, so the preceding integer and its bound are multiplied by $[D:\Q_\ell]$. Inertia acting trivially on $B$ still acts trivially on $R$.

\emph{Recovering the desired character.}
Choose a field isomorphism $j:\Qlb\to\C$ and put $\iota_\ell=j|_{\Q_\ell}$. Over $\C$ via $\iota_\ell$, the character of $R$ is the sum of the characters obtained from $B$ by all embeddings of $D$ extending $\iota_\ell$. One is $j|_D$. In that summand choose the block indexed by $\mu_0=j^{-1}|_E$. Its character $x$ has dimension $d$ and its Frobenius polynomial is $j\mu_0(P_v)=Q_v$. The source semisimplifies $R$ using the integral trace bound and almost everywhere unramifiedness to obtain a system in the sliding-function theory. Semisimplification preserves the character. Thus every irreducible piece of $x$ occurs in the character of this system, precisely the condition used here to call the piece a motive. Only the auxiliary system has enlarged dimension.

\emph{Returning to unitary normalisation.}
For each such piece the source's packet theorem supplies a representation which pulls back to the label group through the phase map. The real line has phase one. At good places the packet comparison identifies the spectrum on a Frobenius label with the eigenvalues of the piece divided by $q^{b/2}$, where $b$ is its weight. Here one uses the residue-degree power of the rational Frobenius label, so the normalising factor involves $q$ even at places of degree greater than one. Each eigenvalue of the piece occurs among the roots of $Q_v$, hence has modulus $q^{a/2}$. Since the piece is nonzero and $q>1$, this forces $b=a$. Taking the direct sum with the multiplicities in $x$ now gives exactly $\alpha(v)$ at almost all places. This passage uses the source's packet and purity theorems. Algebraicity at infinity still requires Step~5.
\end{sourcesketch}
\leanref{Join.exists\_matches; exists\_restriction, exists\_trace, exists\_motives; Join.exists\_carried, Matches.carried}

\subsection{Frobenius density and uniqueness of traces}\label{ch8:ssec-density}

In Source Theorem~\ref{ch8:st-finite-cover-reciprocity} the system determines the trace of the representation. This rests on a density theorem of the source for Frobenius elements. Recall that $\real:\R\to Z$ is the central real line of the flow (Definition~\ref{ch6:def-flow}). An open subgroup $H$ of $Z$ is also closed. The preimage of $H$ under $\real$ is therefore open, closed and nonempty in the connected space $\R$, so $\real(t)\in H$ for every $t\in\R$.

\begin{sourcethm}[Density of Frobenius elements]\novel{}\label{ch8:st-density}
Let $L$ be a large linear world, $\Theta$ a theta line in $L$, $N$ a cover of $\Theta$ by a flow $Z$ and $H\subseteq Z$ an open subgroup. Let $Q$ be a property of elements of $H$ such that, for all but finitely many primes $p$, every Frobenius element of $N$ at $p$ that lies in $H$ has property~$Q$. Then for every $z\in H$ and every neighbourhood $U$ of $z$ in $H$ there is $k_0$ such that for every integer $k\ge k_0$ some $y\in U$ has the property that $y\,\real(k)$ has property~$Q$.
\end{sourcethm}
\leanref{LanglandsGroupTheory.dense\_in\_subgroup}

This is a Chebotarev-type statement for covers: Frobenius elements are dense in $H$ up to a translation along the real line. The translation cannot be removed, because $\pos$ of a Frobenius element at $p$ is $\log p$.

\begin{sourcesketch}
\emph{Step 1 (reduction to a Lie quotient).} Let $U\ni z$ be open. Choose neighbourhoods $A$ of $z$ and $B$ of $1$ with $AB\subseteq U$. The kernel of $\pos$ is compact, so it has a Lie quotient whose kernel lies in $B$ (the Peter--Weyl theorem, part of the source's foundational layer). This gives a morphism of flows $q:Z\to Y$ onto a Lie flow (Definition~\ref{ch6:def-flow}) with $\ker q\subseteq B$. The cover $N$ pushes forward to a cover $M$ by $Y$, and Frobenius elements of $N$ at $p$ map to Frobenius elements of $M$ at~$p$. Since $q$ is open, $q(A)$ contains a ball of some radius $r>0$ about $q(z)$. It therefore suffices to find, for all large $t$, a prime $p$ outside the exceptional set and a Frobenius element $u$ of $N$ at $p$ such that $q(u\,\real(-t))$ lies within $r$ of a conjugate of $q(z)$. Conjugating $u$ then brings $u\,\real(-t)$ into $AB\subseteq U$, because $\real$ is central.

\emph{Step 2 (Frobenius classes on a Lie flow).} For each prime $p$ choose a Frobenius element $u_p$ of $N$. Here the largeness assumption enters. The source realises $N$ on a curve and finds a place whose stabiliser has length $\log p$. Evaluation at this place gives a cover point. Its period group contains the stabiliser, and the source checks separately that the period group still has length $\log p$. Thus a stabiliser element of position $\log p$ serves as $u_p$.

Put $\mathrm{Fr}(p)=q(u_p)$. These choices carry the source's Euler products (Subsection~\ref{ch6:sec-energies}). Indeed, the curve construction for $M$ supplies Euler products for a particular choice of stabiliser elements at sufficiently large primes. These are Frobenius elements by the same evaluation argument. On the Lie flow $Y$ all Frobenius elements at a given sufficiently large prime are conjugate. Conjugacy preserves the local determinants and, since the real line is central, the translated class functions in the prime sums. The finitely many remaining terms leave every compact position interval under translation by $\real(-t)$ as $t\to+\infty$. Thus the Euler products with a sufficiently large cutoff and the limiting prime sums both apply to our choices. In particular they satisfy a Chebotarev law: for every continuous compactly supported class function $f$ on $Y$,
\[
 \sum_p\frac{\log p}{p}\,f\bigl(\mathrm{Fr}(p)\,\real(-t)\bigr)\ \longrightarrow\ \int_Yf\qquad(t\to+\infty).
\]
The source derives this law from the curve attached to the cover. This is the input that carries the depth of the statement.

\emph{Step 3 (a bump around the conjugacy class).} Take $f(y)=\max\bigl(0,\,r-\operatorname{dist}(y,\{\text{conjugates of }q(z)\})\bigr)$. It is a continuous class function, nonzero at $q(z)$, with support in the compact slab $|\pos y-\pos z|\le r$. Hence $\int f>0$. For large $t$ the finitely many primes excluded by $Q$ have left this slab, so some remaining prime has $f(q(u_p\real(-t)))>0$. Choose a conjugate $h q(z)h^{-1}$ within distance $r$ of $q(u_p\real(-t))$ and lift $h$ to $g\in Z$. By invariance of the metric under conjugation, $u=g^{-1}u_pg$ satisfies $q(u\real(-t))\in q(A)$. Thus $u\real(-t)\in A\ker q\subseteq AB$.

\emph{Step 4 (integer translations and the subgroup).} Given $k$, Steps~1--3 with $t=k$ and the neighbourhood $U$ (open in $H$, hence in $Z$) give a Frobenius element $u$ at a good prime with $y=u\,\real(-k)\in U$. Since $U\subseteq H$ and $\real(k)\in H$ by the remark before the statement, $u=y\,\real(k)$ lies in $H$, so it has property~$Q$.
\end{sourcesketch}
\leanref{LanglandsGroupTheory.Group.hasLength\_point, LanglandsGroupTheory.exists\_frobenius, LanglandsGroupTheory.eventually\_euler, LanglandsGroupTheory.dense\_frobenius, GaussianFoundations.Integers.Cover.dense\_periods, GaussianFoundations.Integers.exists\_lie\_hom}

The next lemma passes from Frobenius elements to Frobenius labels.

\begin{lemma}\label{ch8:lem-frob-in-H}
Let $\Lambda=(H,\cls)$ be a label group of a cover $N$ for a number field $E$. For all but finitely many primes $p$ the following holds. If $\theta$ is a Frobenius element of $N$ at $p$ and $\theta\in H$, then there is a place $\mathfrak p\mid p$ of $E$ with $f_{\mathfrak p}=1$ such that $\theta$ is a Frobenius label at~$\mathfrak p$.
\end{lemma}

\begin{proof}
Let $p$ lie outside the exceptional set of Definition~\ref{ch6:def-labels}, and let $g$ be the map given there for~$\theta$. By surjectivity in~(a) there are $\mathfrak p\mid p$ and $0\le i<f_{\mathfrak p}$ with $\theta^ig(\mathfrak p)H=H$. Since $\theta\in H$, this gives $g(\mathfrak p)H=\theta^{-i}H=H$, so $g(\mathfrak p)\in H$. Then $\theta^jg(\mathfrak p)H=H$ for every $j$. If $f_{\mathfrak p}\ge2$, the pairs $(\mathfrak p,0)$ and $(\mathfrak p,1)$ would both map to $H$, contradicting injectivity in~(a); hence $f_{\mathfrak p}=1$. By~(b), $u_{\mathfrak p}=g(\mathfrak p)^{-1}\theta g(\mathfrak p)$ lies in $H$ with $\cls(u_{\mathfrak p})=[\mathfrak p]$. As $g(\mathfrak p),\theta\in H$ and $\cls$ is a homomorphism to an abelian group, $\cls(u_{\mathfrak p})=\cls(\theta)$. So $\cls(\theta)=[\mathfrak p]$ and $\theta=\theta^{f_{\mathfrak p}}$, which is the definition of a Frobenius label at~$\mathfrak p$.
\end{proof}

\begin{proposition}[Closed conditions and traces]\label{ch8:prop-traces}
Let $L$ be a large linear world and let $\Lambda=(H,\cls)$ be a label group, for a number field $E$, of a cover $N$ of a theta line in $L$ by a flow~$Z$.
\begin{enumerate}
\item Let $G$ be a compact Hausdorff group, $\pi:H\to G$ a continuous homomorphism and $C\subseteq G$ a closed set. If, for all but finitely many finite places $\mathfrak p$ of $E$, $\pi(u)\in C$ for every Frobenius label $u$ at $\mathfrak p$, then $\pi(H)\subseteq C$.
\item If two continuous homomorphisms $\rho,\rho':H\to U(d)$ have the same eigenvalues $\alpha$ (Definition~\ref{ch8:def-weight}), then $\operatorname{tr}\rho=\operatorname{tr}\rho'$ on~$H$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The finitely many excluded places lie over finitely many primes. By Lemma~\ref{ch8:lem-frob-in-H}, for all but finitely many primes $p$, every Frobenius element $\theta$ of $N$ at $p$ with $\theta\in H$ is a Frobenius label at some place above $p$, so $\pi(\theta)\in C$.

Recall that in a compact group, for every $g$ and every neighbourhood $B$ of $1$, there are arbitrarily large $k$ with $g^k\in B$ (take quotients of powers near a cluster point).

Now suppose $x\in H$ and $\pi(x)\notin C$. By continuity of multiplication at $(\pi(x),1)$ there are open neighbourhoods $A$ of $\pi(x)$ and $B$ of $1$ with $AB\cap C=\emptyset$. Apply Source Theorem~\ref{ch8:st-density} with the property ``$\pi(w)\in C$'' and $U=\pi^{-1}(A)$. It gives $k_0$ such that for every $k\ge k_0$ some $y\in U$ has $\pi(y)\pi(\real(1))^k\in C$. Choose $k\ge k_0$ with $\pi(\real(1))^k\in B$; then $\pi(y)\pi(\real(1))^k\in AB$, a contradiction.

(2) Apply~(1) with $G=U(d)\times U(d)$, which is compact, $\pi=(\rho,\rho')$, and the closed set $C=\{(A,A'):\operatorname{tr}A=\operatorname{tr}A'\}$. At almost all places and every Frobenius label $u$, $\rho(u)$ and $\rho'(u)$ have the same characteristic polynomial, whose roots are $\alpha(\mathfrak p)$. The trace is the sum of these roots, so $\pi(u)\in C$.
\end{proof}

The weight condition of Definition~\ref{ch8:def-weight} involves $\rho$ only through $\operatorname{tr}\rho$. So by Proposition~\ref{ch8:prop-traces}(2), two representations with the same eigenvalues have the same weights at~$\iota$. The source uses this in two places. In its integrality theorem, a representation trivial on the real line whose eigenvalues form a Weil system, or have characteristic polynomials with integer coefficients, is shown to have weight $a$ and a compatible system. In its motivic theorem, weights are characterised by motives. In both, the representation built by the construction sketched above is compared with the given one.

The last step of the passage from traces to Weil numbers in these sketches is elementary, and we record it. In the application $x_1,\dots,x_d$ are the numbers $\Nv^{a/2}z$, $z\in\alpha(v)$, at a fixed place $v$; $R=\Nv^{a/2}$; and the power sums are the traces $\Nv^{ka/2}\operatorname{tr}\rho(u^k)$ at powers of a Frobenius label~$u$.

\begin{lemma}[Weil numbers from bounded integral power sums]\label{ch8:lem-weil-numbers}
Let $R>0$ be a real number with $R^2\in\Q$, and let $x_1,\dots,x_d\in\C$, $d\ge1$, all of absolute value $R$. Put $t_k=x_1^k+\dots+x_d^k$ for $k\ge1$. Suppose that there are a number field $E\subset\C$ and a real $C_0>0$ such that for every $k\ge1$, $t_k\in\cO_E$ and $|\sigma(t_k)|\le C_0R^k$ for every embedding $\sigma:E\to\C$. Then $\prod_i(X-x_i)\in\cO_E[X]$, every $x_i$ is an algebraic integer, and every conjugate of every $x_i$ over $\Q$ has absolute value~$R$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Let $K$ be a field of characteristic zero with an absolute value $|\cdot|$. Let $y_1,\dots,y_m\in K$ be distinct and nonzero, let $m_1,\dots,m_m$ be positive integers, and put $s_k=\sum_jm_jy_j^k$. If $|s_k|\le C\rho^k$ for all $k\ge1$, then $|y_i|\le\rho$ for every $i$. Indeed, fix $i$ and let $g(X)=\prod_{j\ne i}(X-y_j)=\sum_eg_eX^e$. Then $\sum_eg_es_{k+e}=m_ig(y_i)y_i^k$, and the left side is at most $C'\rho^k$ with $C'=C\sum_e|g_e|\rho^e$. Since $m_ig(y_i)\ne0$, the ratio $(|y_i|/\rho)^k$ stays bounded, so $|y_i|\le\rho$.

\emph{Step 2.} By Newton's identities the coefficients of $P=\prod_i(X-x_i)$ are polynomials over $\Q$ in $t_1,\dots,t_d$, so $P\in E[X]$. Let $L\subset\C$ be the number field generated over $E$ by the $x_i$, and list the distinct $x_i$ as $y_1,\dots,y_m$ with multiplicities $m_j$; then $t_k=\sum_jm_jy_j^k$.

\emph{Step 3.} For the absolute value of a nonzero prime of $\cO_L$, $|t_k|\le1$, and Step~1 with $C=\rho=1$ gives $|y_j|\le1$. So the $x_i$ lie in $\cO_L$, and the coefficients of $P$ lie in $\cO_L\cap E=\cO_E$.

\emph{Step 4.} For an embedding $\tau:L\to\C$, Step~1 applied to $y\mapsto|\tau(y)|$ with $C=C_0$ and $\rho=R$ gives $|\tau(x_i)|\le R$.

\emph{Step 5.} Let $M\subset\C$ be a finite Galois extension of $\Q$ containing $L$, and let $c$ be complex conjugation on $M$. Then $x_ic(x_i)=R^2\in\Q$. For $g\in\Gal(M/\Q)$ this gives $g(x_i)\cdot(gc)(x_i)=R^2$. Both factors have absolute value at most $R$ by Step~4, so both have absolute value exactly~$R$. Every conjugate of $x_i$ has the form $g(x_i)$.
\end{proof}
%%%% ---- end ch8/B3.tex ----

%%%% ---- begin ch8/B4.tex ----
%% Chapter 8, part B4: rational Galois representations are cuspidal; local-global compatibility away from ell.
\providecommand{\Nv}{\mathrm{N}v}

\section{Rational Galois representations are cuspidal}\label{ch8:sec-cuspidal}

We return to the setting of Section~\ref{ch6:sec-trace}. Let $\ell$ be a prime, $\sigma:\Qlb\to\C$ a field isomorphism, and $\tau:\Gal(\Qb/\Q)\to\Qlb$ an arithmetic trace of weight $w$ (Definition~\ref{ch6:def-arithmetic-trace}) which is \emph{irreducible as a trace}: it is the trace of a representation of positive dimension whose image spans the full matrix algebra.

\begin{sourcethm}[Rational Galois representations are cuspidal]\novel{}\label{ch8:S2}\label{ch8:st-cuspidal}
Fix a prime $\ell$ and a field isomorphism $\sigma:\Qlb\to\C$. Let $\tau$ be an arithmetic trace of weight $w$, irreducible as a trace, let $n>0$, and let $a$ assign to every natural number $p$ a tuple $a_p\in\C^n$ with $|a_{p,i}|=1$. Suppose that $\tau$ and $a$ are rationally matched: for all but finitely many primes $p$, every Frobenius element $\varphi$ at $p$ and every $i\ge0$, $\sigma(\tau(\varphi^i))/p^{iw/2}=\sum_ka_{p,k}^i$. Then there is a cusp form on $\GL_n(\A_\Q)$ whose Satake multiset at almost every prime $p$ is $\{a_{p,1},\dots,a_{p,n}\}$.
\end{sourcethm}
\leanref{FontaineMazurTheory.Automorphy.Completion.IsRational.isCuspidal}

In the source the theorem is stated under a standing package of hypotheses consisting of monomial Artin reciprocity, a weak unitary trace formula for Galois traces, and base change for abelian CM fields. That class is supplied by the source itself, so the statement above is unconditional in the source.

\begin{sourcesketch}
\emph{Step 0 (descent frame).} It suffices to show that for every $N>0$ there is an abelian CM field $E$, in which the primes dividing $N$ split suitably, over which the base change $a_E(v)=(a_{p_v,i}^{f_v})_i$ is cuspidal. The source then descends from $E$ to~$\Q$.

\emph{Step 1 (auxiliary field).} Bounding the irregular primes, the source chooses an abelian CM field $E$ over which $\tau$ stays irreducible, together with an integer $M$ and a prime $p$ such that the data are unramified, $p\nmid M$ and $d_E\mid Mp$.

\emph{Step 2 (twist bound).} For every odd rank $2r+1$ with $r>n$, every cuspidal $\tau_0$ of $\GL_{2r+1}(\A_E)$ and every twist $t$ of $\tau_0$ at $p$ of depth $c$, the source produces one gamma factor $\Gamma$, holomorphic on $\operatorname{Re}s>1$ with $\Gamma(2)\neq0$ and of Gaussian growth, such that $\Gamma(s)L^{(Mp)}(s,a\times t)$ is entire and bounded by $Cp^{\nu cA}e^{(\operatorname{Im}s)^2/2}$ on $|\operatorname{Re}s|\le A$, with $\nu=4n[E:\Q]$. The analytic input is the source's completion theory for Galois systems, with the compact trace model of Section~\ref{ch6:sec-trace} (see Source Theorem~\ref{ch6:st-trace}). It is not classical Rankin--Selberg theory. The twisted system has a simple pole against its own conjugate, and its rank differs from $n$, so the irreducibility of $\tau|_E$ removes the pole of $a\times t$. The conductor grows at most linearly in~$c$.

\emph{Step 3 (small Poincar\'e series).} The twist bound gives decay of the Poincar\'e series of the seeds twisted by $a$, with a rate $\theta$ satisfying $n\theta<1$, in every rank $j>n$; for $j\le n$ it holds vacuously.

\emph{Step 4 (converse theorem).} The source's converse theorem with small Poincar\'e series, together with auxiliary forms over $E$ and the Dirichlet-mean irreducibility of $a_E$ (Source Theorem~\ref{ch6:st-trace}), gives cuspidality over $E$. This converse theorem is the source's own; compare the converse theorems of Cogdell and Piatetski-Shapiro \cite{CPS94,CPS99}.
\end{sourcesketch}

\noindent\emph{Depends on Source Theorem} \ref{ch6:st-trace}, \novel.

\section{Local--global compatibility away from \texorpdfstring{$\ell$}{ell}}\label{ch8:sec-local-global}

Fix an algebraic closure $\Omega$ of $\Q$, a prime $\mathfrak Q_p$ of $\Omega$ above every prime $p$, a prime $\ell$ and a field embedding $\sigma:\Qlb\to\C$. Let $D_p\subset\Gal(\Omega/\Q)$ be the decomposition group of $\mathfrak Q_p$; degrees of its elements are geometric degrees (Definition~\ref{ch2:def-degree}).

A \emph{block} $a$ at $p$ consists of a homomorphism $a:D_p\to\GL_d(\C)$, $d\ge1$, trivial on a neighbourhood of~$1$, a \emph{shift} $t_a\in\C$ and a \emph{monodromy size} $m_a\in\N$; its rank is $d(m_a+1)$. It stands for the Weil--Deligne representation $a\otimes|\cdot|^{t_a}\otimes\mathrm{Sp}(m_a+1)$, and its steps $i=0,\dots,m_a$ have scale $c_a(i)=p^{\,i-m_a/2-t_a}$. For $k\ge0$, $j\ge1$ and $\varphi\in D_p$, the \emph{trace of $a$ on level $k$ in degree $j$} at $\varphi$ is
\[
 \operatorname{tr}_{k,j}(a,\varphi)=\operatorname{tr}a(\varphi)\sum_{0\le i<\min(k,\,m_a+1)}c_a(i)^j ,
\]
the trace on the span of the first $k$ steps of the monodromy filtration. The \emph{roots} of $a$ are $c_a(0)$ times the roots of the characteristic polynomial of the mean of the finitely many matrices $a(\varphi)$, $\varphi$ of degree~$1$. The \emph{real types} are the characters $\mathrm{char}(\epsilon)$ of $W_\R$ factoring through $\R^\times/\R_{>0}$, with $\epsilon\in\{\mathrm{even},\mathrm{odd}\}$, and the two-dimensional induced representations $\mathrm{ind}(k)$, $k\in\N$. Their \emph{angles} are $\{0\}$ and $\{k,-k\}$, their \emph{signs} are $\operatorname{sign}(\mathrm{char}(\mathrm{even}))=1$, $\operatorname{sign}(\mathrm{char}(\mathrm{odd}))=-1$, $\operatorname{sign}(\mathrm{ind}(k))=0$, and their gamma shifts are $\{0\}$, $\{1\}$ and $\{k/2,k/2+1\}$ respectively.

A \emph{parameter} $P$ assigns to every prime $p$ a finite multiset $P_p$ of blocks at $p$, and to $\infty$ a finite multiset $P_\infty$ of pairs $(A,t)$ with $A$ a real type and $t\in\C$ a shift. Its \emph{angles} are the union of the angles of the $A$, $(A,t)\in P_\infty$, and its \emph{rank} is their number. Its trace on level $k$ in degree $j$ at $\varphi\in D_p$ is $\operatorname{tr}_{k,j}(P,\varphi)=\sum_{a\in P_p}\operatorname{tr}_{k,j}(a,\varphi)$, and its trace in degree $j$ is $\operatorname{tr}_j(P,\varphi)=\sum_{a\in P_p}\operatorname{tr}_{m_a+1,j}(a,\varphi)$. It is \emph{unramified} at $p$ if every block at $p$ has $m_a=0$ and is trivial on elements of degree~$0$. For an integer $w\ge0$ and a function $t$ on $\Gal(\Omega/\Q)$, $P$ \emph{has traces $t$ of weight $w$ at $p$} if $\operatorname{tr}_j(P,\varphi)=t(\varphi)/p^{jw/2}$ for all $j\ge0$ and all $\varphi\in D_p$ of degree~$j$. The \emph{mirror} of a block or of a pair with shift $t$ has shift $-\bar t$. The tensor product $P\otimes Q$ has blocks $(a\otimes b,\ t_a+t_b,\ m_a+m_b-2i)$ for $a\in P_p$, $b\in Q_p$, $0\le i\le\min(m_a,m_b)$ (Clebsch--Gordan), and at $\infty$ the pairs $(C,t+t')$ with $\mathrm{char}(\epsilon)\otimes\mathrm{char}(\epsilon')=\mathrm{char}(\epsilon\epsilon')$, $\mathrm{char}\otimes\mathrm{ind}(k)=\mathrm{ind}(k)$, $\mathrm{ind}(k)\otimes\mathrm{ind}(k')=\mathrm{ind}(k+k')+\mathrm{ind}(|k-k'|)$. The completed function of $P$ is
\[
 \Lambda_P(s)=\prod_{(A,t)\in P_\infty}\ \prod_{\mu\text{ gamma shift of }A}\Gamma_\R(s+\mu+t)\cdot\prod_p\prod_{\alpha\text{ root of }P_p}(1-\alpha p^{-s})^{-1},
\]
and $P$ \emph{has a functional equation of conductor $N\ge1$} if there are a meromorphic $\Lambda$ on $\C$ equal to $\Lambda_P$ on some right half-plane and $\varepsilon\in\C$ with $\Lambda(s)=\varepsilon N^{1/2-s}\,\overline{\Lambda(1-\bar s)}$ outside a discrete set.

\begin{definition}\label{ch8:def-system}
A set $\mathcal S$ of parameters is a \emph{system} if:
\begin{enumerate}
\item (\emph{bounded}) every $P\in\mathcal S$ has finite-block ranks summing to its rank at every $p$, is unramified at almost all $p$, has the finite blocks at each $p$ and $P_\infty$ stable under the mirror, and has $|\operatorname{Re}t|<\frac12$ for every shift at every finite block and at~$\infty$;
\item (\emph{pairs}) for $P,Q\in\mathcal S$ the tensor product $P\otimes Q$ has a functional equation of some conductor;
\item (\emph{standard}) for every finite set $S$ of primes and every neighbourhood $U$ of $1$ in $\Gal(\Omega/\Q)$ there is $C\in\N$ such that every $P\in\mathcal S$ that is unramified outside $S$ and whose blocks at the $p\in S$ are trivial on the elements of degree $0$ in $U$ has a functional equation of some conductor $N\le C^{\operatorname{rank}P}$;
\item (\emph{Artin}) if $P\in\mathcal S$ has traces $g\mapsto\operatorname{tr}A(g)$ of weight $0$ at almost all $p$, for a representation $A:\Gal(\Omega/\Q)\to\GL_n(\C)$ trivial near $1$, then it has these traces at all~$p$;
\item (\emph{curves}) for every Weierstrass equation $W$ over $\Z$ with nonzero discriminant there is $P\in\mathcal S$ with $P_\infty=\{(\mathrm{ind}(1),0)\}$ such that, for almost all $p$, there are $\alpha,\beta\in\C$ with $\alpha\beta=p$, $\alpha+\beta=p+1-\#W(\mathbb F_p)$ and $\operatorname{tr}_j(P,\varphi)=(\alpha^j+\beta^j)/p^{j/2}$ for $\varphi\in D_p$ of degree $j$; and, if $W$ is the Tate curve $y^2+xy=x^3+q$ for a prime $q$, then $\operatorname{tr}_j(P,\varphi)=(1+q^j)/q^{j/2}$ for $\varphi\in D_q$ of degree~$j$.
\end{enumerate}
\end{definition}

A continuous $\rho:\Gal(\Omega/\Q)\to\GL_r(\Qlb)$ is \emph{irreducible arithmetic of weight $w\in\N$} if $r>0$, $\rho$ has no proper nonzero invariant subspace, and there are a number field $E$ and $j:E\to\Qlb$ such that, for almost all $p$, every prime $\mathfrak P$ of $\Omega$ above $p$ and every $\varphi$ in the decomposition group of $\mathfrak P$: if $\varphi$ has degree $0$ (inertia), it acts trivially; if $\varphi$ has degree $1$, its characteristic polynomial is $f^j$ with $f\in E[X]$ integral, and all roots of $f^e$ have absolute value $p^{w/2}$ for every embedding $e:E\to\C$. A parameter \emph{matches} $\rho$ at $p$ if it has traces $g\mapsto\sigma(\operatorname{tr}\rho(g))$ of weight $w$ at~$p$, that is, $\operatorname{tr}_j(P,\varphi)=\sigma(\operatorname{tr}\rho(\varphi))/p^{jw/2}$ for $\varphi\in D_p$ of degree~$j$. Here degree means geometric degree (Definition~\ref{ch2:def-degree}), so that an element of degree $1$ is a geometric Frobenius lift.

\begin{sourcethm}[Local--global compatibility away from $\ell$]\novel{}\label{ch8:S3}\label{ch8:st-local-global}\label{ch8:st-complete-params}
Assume the classical inputs on elliptic curves listed in Remark~\ref{ch8:rem-elliptic-input}. Fix an algebraic closure $\Omega$ of $\Q$, primes $\mathfrak Q_p$ above all rational primes $p$, a prime $\ell$ and a field embedding $\sigma:\Qlb\to\C$. Let $\mathcal S$ be a system such that every irreducible arithmetic $\rho$ of every rank and weight matches some $P\in\mathcal S$ at almost all $p$. Then for every such $\rho$ of weight $w$ and every $P\in\mathcal S$ matching it at almost all $p$:
\begin{enumerate}[label=(\roman*)]
\item for every prime $p\neq\ell$, every finite block of $P$ at $p$ has shift of real part $0$; and for all $k\ge0$, $j>0$ and every $\varphi$ of degree $j$ in the decomposition group of $\mathfrak Q_p$, $\varphi$ preserves the $k$-th monodromy kernel $M_k$, the span of the vectors killed by $(\rho(\tau)-1)^k$ for all degree-$0$ elements $\tau$ near $1$, and the trace of $P$ on level $k$ in degree $j$ at $\varphi$ equals $\sigma(\operatorname{tr}(\rho(\varphi)|_{M_k}))/p^{jw/2}$;
\item $P$ is algebraic at $\infty$: all real shifts are $0$, every angle is $a-b$ with $a,b\in\N$ and $a+b=w$, and $\sigma(\operatorname{tr}\rho(c))=i^w\sum_{(A,t)\in P_\infty}\operatorname{sign}(A)$ for every complex conjugation~$c$.
\end{enumerate}
\end{sourcethm}
\leanref{FontaineMazurTheory.Local.Parameters.matchAwayFromEll}

\begin{remark}\label{ch8:rem-elliptic-input}
The elliptic-curve hypotheses concern integral Weierstrass equations $W$ of nonzero discriminant $\Delta$.
\begin{enumerate}
\item Over each algebraically closed field of characteristic zero the group of points killed by $n$ has order $n^2$ for $n\ge1$.
\item For every prime $\ell$, take additive maps $b_n:\Z_\ell^2\to W(\overline\Q)$ with $\ell b_{n+1}=b_n$ and kernel $\ell^n\Z_\ell^2$ for all $n\ge0$. If $g b_n(v)=b_n(Av)$ for all $n,v$, with $g$ a Galois automorphism and $A\in\GL_2(\Z_\ell)$, then at any prime above $p\ne\ell$ with $p\nmid\Delta$, inertia elements $g$ give $A=1$ and arithmetic Frobenius lifts give $\tr A=p+1-\#W(\mathbb{F}_p)$ and $\det A=p$.
\item If $q\mid\Delta$ is prime, $q\nmid c_4$ and $-c_4c_6$ is a square in $\Q_q$, there are $a\in\Q_q^\times$ with $|a|_q<1$ and a Galois-equivariant homomorphism $\overline{\Q}_q^\times\to W(\overline{\Q}_q)$ with kernel $a^\Z$.
\end{enumerate}
\end{remark}

Clause (i) is local--global compatibility at every $p\neq\ell$, including the monodromy filtration; clause (ii) is the archimedean compatibility, with Hodge--Tate type read off from the weight. Clause (i) makes no assertion at $p=\ell$. The elliptic-curve inputs assumed here are distinct from the condition on the members of $\mathcal S$ in Definition~\ref{ch8:def-system}.

\begin{sourcesketch}
The proof has a finite half, clause~(i), and an archimedean half, clause~(ii). Both compare $\rho$ with $P$ through the same two devices. The first is \emph{completeness}: by hypothesis every irreducible arithmetic $\rho'$ matches a member of $\mathcal S$, so every arithmetic trace $\tau$ (a finite sum of irreducible ones) matches, at almost all $p$, a parameter in the additive closure of $\mathcal S$. Such a parameter is again bounded in the sense of Definition~\ref{ch8:def-system}(i). The second is a \emph{tower}: a profinite group $K$ mapping onto $\Gal(\Omega/\Q)$, with a space of places $v$ carrying a rational prime $p(v)$, a Frobenius element and a local measure, on which finitely many arithmetic traces are \emph{realised}. This means they are given by Lipschitz unitary matrix functions $U$ on $K$ with $\operatorname{tr}U=\sigma(\tau)/p(v)^{iw/2}$ at the $i$-th powers of Frobenius at the good places. The source constructs such towers for any finite list of arithmetic traces. Clause (standard) of Definition~\ref{ch8:def-system} gives a \emph{logarithmic conductor bound} on every tower. The inputs on elliptic curves of Remark~\ref{ch8:rem-elliptic-input} are used only to produce two test representations: the Tate curve at $p$ and the Gaussian character.

\emph{Step 1 (Grothendieck's monodromy theorem).} Fix $p\neq\ell$. Since $\rho$ is continuous and $p\neq\ell$, there is a nilpotent $N$ with $\rho(\iota)=\exp(c(\iota)N)$ for all inertia elements $\iota$ in an open subgroup, and $\rho(\varphi)N\rho(\varphi)^{-1}=p^{-j}N$ for $\varphi$ of degree~$j$. This gives a Weil--Deligne representation $W=(\rho|_{D_p},N)$. The monodromy kernel $M_k$ of the statement equals $\ker N^k$, because $\exp(cN)-1=cYN$ with $Y$ invertible and commuting with~$N$.

\emph{Step 2 (weight bounds).} From the arithmeticity of $\rho$ the source proves a Deligne-type bound. An eigenvalue $\alpha$ of a degree-$j$ element on a vector killed by $N^i$ is an algebraic integer with $|e(\alpha)|^2\le p^{j(w+i-1)}$ for every complex embedding~$e$, with the dual lower bound on the transpose. After the normalisation $\sigma(\cdot)/p^{jw/2}$, the trace $t$ of $W$ is a \emph{tempered Weil character} of rank $\dim\rho=\operatorname{rank}P$. It is locally constant on inertia and a class function on elements of positive degree. Its eigenvalue multisets are stable under $\beta\mapsto\bar\beta^{-1}$, and every eigenvalue has absolute value an integral power of $p^{j/2}$.

\emph{Step 3 (domination).} For a function $t$ on the elements of positive degree of $D_p$, say that $P$ \emph{dominates} $t$ if there is a finite multiset $M\subset\C$ such that the Haar mean of $t$ over the elements of degree $j$ is the $j$-th power sum of $M$ for every $j>0$, and
\[
 \#\{\omega\in M\}\ \le\ \#\{\omega/p\in M\}+\#\{\omega\text{ among the roots of }P\text{ at }p\}\qquad\text{for every }|\omega|=1 .
\]
The source proves that $P$ dominates $t$. Here $M$ is the multiset of normalised Frobenius eigenvalues of $W$ seen by the Haar mean over inertia. The inequality says that an eigenvalue $\omega$ of modulus one occurs in $M$ at most as often as $\omega/p$ does, plus the number of times it is a root of $P$. Realise $\rho$ on a tower. A Frobenius eigenvalue $\alpha$ with $\sigma(\alpha)=p^{w/2}\omega$ and multiplicity $\mu$ on the inertia invariants is an algebraic integer by Step~2. An integral lattice and the logarithmic conductor bound then show that the local $\omega$-eigenspace of the realising matrices has dimension $\ge\mu$ at almost every place $v$ of the tower over $p$. Since the tower realises $P$'s traces, averaging over those places bounds this dimension by the multiplicity of $\omega$ among the roots of~$P$. For a reducible trace the domination is proved summand by summand and added.

\emph{Step 4 (test twists).} The argument applies Step~3 to products of $\rho$ with two families of test representations. (a) \emph{Special representations.} The split Tate curve $y^2+xy=x^3+p$ has an $\ell$-adic representation $T$ whose degree-$j$ elements at $p$ have trace $1+p^j$ and determinant $p^j$ (Remark~\ref{ch8:rem-elliptic-input}(iii)). It matches, by clause (curves), the parameter of weight one with the traces $(1+p^j)/p^{j/2}$. The symmetric powers $\operatorname{Sym}^iT$, defined by the recursion $\operatorname{Sym}^{i+2}=T\cdot\operatorname{Sym}^{i+1}-\det T\cdot\operatorname{Sym}^i$, have normalised local traces $\operatorname{sp}_i(j)=p^{-ji/2}\sum_{m=0}^ip^{jm}$, the trace of the special representation $\mathrm{Sp}(i+1)$. (b) \emph{Permutation characters.} For an open subgroup $H$ the permutation character $g\mapsto\#\{xH:gxH=xH\}$ is an Artin trace. By clause (Artin) it matches a parameter at every~$p$. Products and differences of matched traces are matched by sums and differences of parameters, because the trace of a tensor product of parameters is the product of traces.

\emph{Step 5 (counting forces equality).} Define the \emph{primitive count} of $t$ at $\omega$ as the coefficient of $\omega$ in $(1-p^j)$ times the mean of $t$ in degree $j$. For $M$ as in Step~3 it equals $\#\{\omega\in M\}-\#\{\omega/p\in M\}$. For the trace of $P$ it equals the multiplicity of $\omega$ among the roots, since the bound $|\operatorname{Re}t_a|<\frac12$ keeps the mirror roots $p/\bar\beta$ off the unit circle. Steps~3 and~4 give, for every $i$, every open $H$ and every $|\omega|=1$, that the primitive count of $t\cdot\operatorname{sp}_i\cdot\mathrm{fix}_H$ is at most that of $\operatorname{tr}P\cdot\operatorname{sp}_i\cdot\mathrm{fix}_H$. Both sides are Weil characters of the same rank, and the left side is tempered. The source shows that such a family of inequalities forces $t=\operatorname{tr}P$ on all elements of positive degree. The twists by $\mathrm{Sp}(i+1)$ separate the monodromy chains by length, and the permutation characters separate the Frobenius classes. Equality of traces in degree $j$ and its powers makes the eigenvalue multisets equal. Temperedness of $t$ then gives $\operatorname{Re}t_a=0$ for every finite block of $P$ at~$p$. The level-$k$ trace of $P$ is the sum of the multiset difference $E\smallsetminus p^{jk}E$, where $E$ is the eigenvalue multiset in degree~$j$ and $p^{jk}E$ is $E$ multiplied by $p^{jk}$. This is also the normalised trace of $\varphi$ on $\ker N^k=M_k$, which gives clause~(i).

\emph{Step 6 (infinity).} Let $\Psi$ be the Gaussian character: the character of the index-two subgroup fixing $\sqrt{-1}$ whose induction to $\Gal(\Omega/\Q)$ is the $\ell$-adic representation of the CM curve $y^2=x^3-x$, with $\Psi(\varphi)\Psi(c^{-1}\varphi c)=p$. Realise $\Psi$ and $\rho$ on one tower that carries infinity, that is, whose places approach the archimedean place. The unitary matrix of $\Psi$ supplies an angle coordinate there. \emph{Temperedness at infinity}: the induction of $\Psi$ is matched, by clause (curves), by a parameter $E$ with $E_\infty=\{(\mathrm{ind}(1),0)\}$. The product of $\rho$ with the $n$-th power of that induction is arithmetic and matched by some $R\in\mathcal S$. By clause (pairs) the gamma factors of $R$ are those of the tensor product of $P$ with $n$ copies of $E$. Gamma factors of matched arithmetic traces have shifts of nonnegative real part, so every archimedean shift of $P$ has nonnegative real part. The mirror symmetry of $P_\infty$ gives the reverse inequality. \emph{Algebraicity}: at almost every archimedean chart of the tower, the realised trace of $\rho$ is the archimedean value of $P$, namely $\sum_{(A,t)\in P_\infty}e^{-tu}\sum_{k\in\mathrm{angles}(A)}\psi^k$ on the Gaussian half and the signs on the other half. With the conductor bound, this identifies every angle $k$ as $a-b$ with $a,b\in\N$, $a+b=w$, and every imaginary shift as $0$. \emph{Complex conjugation}: since $c\notin$ the Gaussian subgroup, the realised trace there is $\sum\operatorname{sign}(A)$. The source's sign argument then gives $\sigma(\operatorname{tr}\rho(c))=i^w\sum_{(A,t)\in P_\infty}\operatorname{sign}(A)$, with the sum $0$ when $w$ is odd. This is clause~(ii).
\end{sourcesketch}
\leanref{FontaineMazurTheory.Local.Parameters.IsComplete.matchesAt, LocalFunctor.traceOn\_eq, IsTemperedCharacter.matches\_of\_dominates, IsComplete.isAlgebraic\_of\_tower}

\noindent\emph{Depends on no other Source Theorem of the book}; \novel.
%%%% ---- end ch8/B4.tex ----

%%%% ---- begin ch8/B5.tex ----
%% Chapter 8, part B5: potential automorphy and the passage to all number fields.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\sat}{\operatorname{sat}}

\section{Potential automorphy and all number fields}\label{ch8:sec-potential}

Source Theorem~\ref{ch8:st-covers} makes cusp forms covers over $\Q(i)$ and over $\Q$ only. Chapter~\ref{ch:9} needs cusp forms over every number field. The source makes this passage in a separate argument, which is a form of potential automorphy. It uses the closure operations on represented systems of Source Theorem~\ref{ch6:st-closure}, together with the transfers of Chapter~\ref{ch:4}. This section states the resulting theorem and explains how the argument is organised. It then proves two ingredients in full: a Bessel-type lemma for means over places, and the descent of represented systems along an arbitrary number field.

Systems, equivalence, unions, twists $\alpha_t$, Satake systems $\sat(\tau)$ and traces $a_\tau$ are as in Section~\ref{ch8:sec-spine}. For a number field $K$ and a finite place $v$ of $K$, $f_v$ is the residue degree of $v$ over $\Q$. So $\Nv=p^{f_v}$, where $p$ is the prime below $v$, and $v$ is of degree one exactly when $f_v=1$.

\subsection{Weakly and potentially automorphic systems}

\begin{definition}\label{ch8:def-weakly-automorphic}
Let $K$ be a number field. A system $\gamma$ over $K$ is \emph{weakly automorphic} if there are a finite set $S$ of places of $K$ and a finite, possibly empty, multiset $\{\tau_1,\dots,\tau_s\}$ of unitary cuspidal representations of general linear groups over $K$, all spherical outside $S$, such that $\gamma(v)=\sat(\tau_1)(v)\cup\dots\cup\sat(\tau_s)(v)$ for every finite $v\notin S$.
\end{definition}

For a number field $K$ and a system $\gamma$ over $\Q$, the \emph{restriction} of $\gamma$ to $K$ is the system $v\mapsto\gamma(p)^{(f_v)}=\{z^{f_v}:z\in\gamma(p)\}$, where $p$ is the prime below~$v$. A prime $p$ is \emph{totally split} in $K$ if every place of $K$ above $p$ has ramification index and residue degree~$1$.

\begin{definition}\label{ch8:def-potentially-automorphic}
A system $\gamma$ over $\Q$ is \emph{potentially automorphic} if there are an integer $d\ge1$ and a finite set $S_0$ of primes with the following property. For every finite set $P$ of primes disjoint from $S_0$ there is a number field $K$ with $[K:\Q]\le d$, in which every $p\in P$ is totally split, such that the restriction of $\gamma$ to $K$ is weakly automorphic.
\end{definition}

The field $K$ may change with $P$; only its degree is bounded. The definition expresses automorphy after base change to fields that are split at any prescribed finite set of primes.

\subsection{The theorem}

\begin{sourcethm}[Cusp forms over every number field are covers]\novel{}\label{ch8:st-all-fields}\label{ch8:S6}
Assume the following.
\begin{enumerate}[label=(\arabic*)]
\item (\emph{Transfers}) For every number field $K$, weak induction from $K$ to $\Q$ exists: every cusp form over $K$ with Satake parameters $b(w)$ outside a finite set has a real isobaric sum over $\Q$ whose Satake multiset at almost every $p$ is the union over $w\mid p$ of the $f_w$-th roots of the members of $b(w)$. Base change from $\Q$ to $K$ also exists: every cusp form over $\Q$ has a unitary real isobaric sum over $K$ of the same rank with parameters $a(p)^{(f_w)}$ at every $w\mid p$ whenever the original form has Satake parameters $a(p)$, and with the original infinitesimal character at each embedding whenever defined.
\item (\emph{Geometry}) Every eigenform of rank $n\ge3$ over $\Q(i)$ satisfies the conclusion of Source Theorem~\ref{ch6:st-geometry}, for every large equipped linear world and every theta line in it.
\item (\emph{Potential automorphy}) For every large equipped linear world $L$ and every theta line $\Theta$ in $L$, every system over $\Q$ represented by $\Theta$ is potentially automorphic.
\end{enumerate}
Then for every number field $K$ and every $n\ge1$, every eigenform of rank $n$ over $K$ is a cover (Definition~\ref{ch6:def-is-cover}).
\end{sourcethm}
\leanref{GeneralLinearForms.Descent.endP}

The source's statement also produces bookkeeping data that realise the represented systems over all number fields at once; these are used only inside its own proofs and are not reproduced. On the source's main route the three hypotheses are supplied as follows. Hypothesis~(1) comes from the transfer theorems of Chapter~\ref{ch:4} (compare Source Theorem~\ref{ch4:st-weak}). Hypothesis~(2) comes from Source Theorem~\ref{ch6:st-geometry}, once an eigenform over $\Q(i)$ is known to be allowed; the source derives allowedness from the half-integrality of the archimedean exponents. Hypothesis~(3) comes from a stronger theorem of the source over $\Q$, that every represented system over $\Q$ is weakly automorphic; one then takes $K=\Q$ in Definition~\ref{ch8:def-potentially-automorphic}.

\noindent\emph{Depends on Source Theorems} \ref{ch6:st-closure} and \ref{ch6:st-geometry}, both \novel, and on the transfer theorems of Chapter~\ref{ch:4}\,\novel.

\begin{remark}[How the source organises the argument]\label{ch8:rem-potential-structure}
Fix a large equipped world and a theta line, and let $\mathcal R(E)$ be the set of systems over $E$ that it represents. The argument has four steps.
\begin{enumerate}[label=(\alph*)]
\item \emph{Patching over $\Q$.} A represented system over $\Q$ that is potentially automorphic is weakly automorphic. The proof averages over places by means of Banach limits of Dirichlet means. It uses the rules relating induction from and restriction to an auxiliary field with power sums of Satake parameters, and a ``cone'' lemma: a bounded function that differs from the traces of weakly automorphic systems by uniformly bounded, almost orthogonal perturbations is close to the trace of a weakly automorphic system. With hypothesis~(3), every member of $\mathcal R(\Q)$ is weakly automorphic.
\item \emph{Galois ascent.} If every member of $\mathcal R(\Q)$ is weakly automorphic, the same holds over every number field $K$ that is Galois over $\Q$; the source applies this with $K=\Q(i)$. For $\alpha\in\mathcal R(K)$ one twists by the powers $\chi^j$ of a Hecke character $\chi$ of $K$. The character is chosen so that each ratio $\chi^\sigma/\chi$, for $\sigma\neq1$ in $\Gal(K/\Q)$, has infinite order. One then induces to $\Q$, applies the hypothesis, and restricts back to $K$. The trace of the result is $\operatorname{tr}\alpha$ plus terms $(\chi^\sigma/\chi)^j\cdot(\operatorname{tr}\alpha\circ\sigma)$, and these die in the mean as $j\to\infty$ by Lemma~\ref{ch8:lem-null}.
\item \emph{Extraction and descent.} Over a field where every represented system is weakly automorphic, the Satake system of a unitary cuspidal representation is irreducible in $\mathcal R$. It can also be extracted from any represented system that contains it up to a weakly automorphic complement. Represented cuspidal systems over $K$ descend to $\Q$, as in Proposition~\ref{ch8:prop-descent-general}.
\item \emph{Geometry and conclusion.} With hypothesis~(2) and step~(c), every eigenform over $\Q(i)$ is represented. It follows that every unitary cuspidal system over $\Q$ is represented and irreducible. Finally, hypothesis~(1) carries representability and irreducibility from $\Q$ to every number field~$K$.
\end{enumerate}
Steps (a)--(c) use only the closure operations of Source Theorem~\ref{ch6:st-closure}, the analytic theory of Rankin--Selberg $L$-functions, and the weak transfers between $\Q$ and auxiliary fields. The Gaussian model enters only through~(2).
\end{remark}

\subsection{Means over places}

Let $X$ be a set; in the application it is the set of finite places of a number field. A function $f:X\to\C$ is \emph{bounded} if $\sup_{v\in X}|f(v)|<\infty$, and $B(X)$ denotes the space of bounded functions. ``For almost all $v$'' means for all $v$ outside a finite subset of~$X$. An \emph{invariant mean over places} is a map $M:B(X)\to\C$ with the following properties.
\begin{enumerate}[label=(M\arabic*)]
\item $M(af+bg)=aM(f)+bM(g)$ for $f,g\in B(X)$ and $a,b\in\C$.
\item $M(1)=1$.
\item $M(\bar f)=\overline{M(f)}$.
\item If $\operatorname{Re}f(v)\le\operatorname{Re}g(v)$ for almost all $v$, then $\operatorname{Re}M(f)\le\operatorname{Re}M(g)$.
\end{enumerate}
In the source, $M$ is a limit of Dirichlet means $\sum_v f(v)\Nv^{-s}/\sum_v\Nv^{-s}$ as $s\to1^+$ along an ultrafilter; it agrees with the Dirichlet mean whenever the latter exists.

\begin{lemma}[Null lemma]\label{ch8:lem-null}
Let $M$ be an invariant mean over places on $X$. Let $(\eta_j)_{j\ge0}$ be functions $X\to\C$ and $\varphi\in B(X)$ such that:
\begin{enumerate}[label=(H\arabic*)]
\item there is a real $C\ge0$ such that for every $j$, $|\eta_j(v)|\le C$ for almost all $v$;
\item for every $i\ge0$, $M(\eta_i\bar\eta_j)=0$ for all but finitely many $j\ge0$.
\end{enumerate}
Then $M(\eta_j\varphi)\to0$ as $j\to\infty$.
\end{lemma}

\begin{proof}
By (M1)--(M4) the form $\langle f,g\rangle=M(f\bar g)$ on $B(X)$ is Hermitian and positive semidefinite, and $\langle f,f\rangle\le D^2$ if $|f(v)|\le D$ for almost all~$v$. Put $a_j=M(\eta_j\varphi)=\langle\eta_j,\bar\varphi\rangle$ and $B=\sup|\varphi|$. Let $J$ be a finite set of indices with the $\eta_j$, $j\in J$, pairwise orthogonal, and put $y=\sum_{j\in J}\bar a_j\eta_j$ and $n_J=\sum_{j\in J}|a_j|^2$. Then $\langle y,\bar\varphi\rangle=n_J$ and $\langle y,y\rangle\le C^2n_J$, so Cauchy--Schwarz gives $n_J\le C^2B^2$ (Bessel's inequality). By (H2), every infinite set of indices contains arbitrarily large finite subsets $J$ of this kind. Hence $a_j\to0$.
\end{proof}

In the Galois ascent step the lemma is applied with $\eta_j=e^j$ for a unitary Hecke character $e$ of infinite order. Condition~(H2) then follows from Rankin--Selberg theory for $\GL_1$, because the Dirichlet mean of a nontrivial unitary Hecke character is~$0$.

\subsection{Descent along an arbitrary number field}

Proposition~\ref{ch8:prop-descent} descends represented systems from $\Q(i)$ to $\Q$ by strong multiplicity one. Over a general field $K$, the system induced from a base change is not visibly the Satake system of an isobaric sum, so that argument is not available. The following replacement uses Rankin--Selberg window means instead, in the form of Proposition~\ref{ch8:prop-rs-windows}. It is the descent clause of step~(c) of Remark~\ref{ch8:rem-potential-structure}.

Let $K$ be a number field. A system $\gamma$ over $\Q$ is \emph{induced} from a system $\alpha$ over $K$ if, for all but finitely many primes $p$, the multisets $\gamma(p)$ and $\alpha(v)$ for $v\mid p$ are defined, $0\notin\gamma(p)$, and
\[
 \prod_{z\in\gamma(p)}(1-zX)=\prod_{v\mid p}\ \prod_{a\in\alpha(v)}\bigl(1-aX^{f_v}\bigr)\qquad\text{in }\C[X].
\]
For $p$ prime, $m(p)$ is the number of places of $K$ above $p$ of residue degree~$1$. For a function $b$ on the degree-one places of a number field $E$ we write $W^E_b(u,x)$ for the window sum of Definition~\ref{ch6:def-persists} over~$E$.

\begin{proposition}[Descent along an arbitrary number field]\label{ch8:prop-descent-general}
Assume (Ramanujan). Let $K$ be a number field. Let $\mathcal R_K$ and $\mathcal R_\Q$ be sets of systems over $K$ and over $\Q$ such that:
\begin{enumerate}[label=(D\arabic*)]
\item $\mathcal R_K$ contains the empty system and is closed under equivalence and under unions of two systems;
\item every system over $\Q$ induced from a member of $\mathcal R_K$ lies in $\mathcal R_\Q$;
\item every $\gamma\in\mathcal R_\Q$ is equivalent to $\sat(\tau_1)\cup\dots\cup\sat(\tau_s)$ for a finite, possibly empty, list of unitary cuspidal representations $\tau_i$ over $\Q$ with $\sat(\tau_i)\in\mathcal R_\Q$;
\item $\mathcal R_\Q$ is closed under equivalence and under the twists $\alpha\mapsto\alpha_t$, $t\in\R$.
\end{enumerate}
Let $c$ be a unitary cuspidal representation of $\GL_n$ over $\Q$, $n\ge1$. Let $\sigma_1,\dots,\sigma_r$ be unitary cuspidal representations of general linear groups over $K$ with $\sat(\sigma_j)\in\mathcal R_K$, such that for all but finitely many places $v$ of $K$, with $p$ below $v$,
\[
 \sat(\sigma_1)(v)\cup\dots\cup\sat(\sigma_r)(v)=\sat(c)(p)^{(f_v)} .
\]
Then $\sat(c)\in\mathcal R_\Q$.
\end{proposition}

\noindent\emph{Depends on the stated hypotheses. For the Ramanujan condition see Theorem~\ref{ch7:thm-main} and its list of Source Theorems.}

\begin{proof}
We use the Ramanujan bound in the form stated in Section~\ref{ch8:sec-spine}, so Proposition~\ref{ch8:prop-rs-windows} applies to all unitary cuspidal representations. Changing a function at finitely many places does not change the limits of its window sums, since $u$ has compact support. If $\sigma\cong\sigma\otimes|\det|^{is}$ for unitary cuspidal $\sigma$ of $\GL_m$ and real $s$, then comparing central characters gives $|\cdot|^{ims}=1$ on the ideles, so $s=0$. Hence for unitary cuspidal $\sigma,\sigma'$ there is at most one real $t$ with $\sigma'\cong\sigma\otimes|\det|^{it}$.

\emph{Step 1: the induced system.} Put $\alpha=\sat(\sigma_1)\cup\dots\cup\sat(\sigma_r)$; then $\alpha\in\mathcal R_K$ by (D1). For almost all $p$, let $\gamma(p)$ be the multiset, over the places $v\mid p$ of $K$ and the elements $a$ of $\alpha(v)=\sat(c)(p)^{(f_v)}$, of the $f_v$ complex numbers $\zeta$ with $\zeta^{f_v}=a$. Since $\prod_{\zeta^f=a}(1-\zeta X)=1-aX^f$ for $a\ne0$, and every $a$ has absolute value $1$, $\gamma$ is induced from $\alpha$ and $0\notin\gamma(p)$. By (D2), $\gamma\in\mathcal R_\Q$.

\emph{Step 2: the trace of $\gamma$.} Compare the coefficients of $X$ in the defining identity. Factors with $f_v\ge2$ have no term in $X$, and for $f_v=1$ we have $\alpha(v)=\sat(c)(p)$. Hence $\operatorname{tr}\gamma(p)=m(p)\,a_c(p)$ for almost all~$p$.

\emph{Step 3: comparison of windows.} For almost all degree-one places $v$ of $K$, with $p$ below $v$, $\sum_ja_{\sigma_j}(v)=\operatorname{tr}\alpha(v)=a_c(p)$ and $\Nv=p$. Group the degree-one places of $K$ by the prime below them. Then, up to finitely many places, $W^K_{|\sum_ja_{\sigma_j}|^2}(u,x)=W^\Q_{m\,|a_c|^2}(u,x)$ for every $u$ and $x$.

\emph{Step 4: $c$ is a twist of a constituent.} By (D3) there are unitary cuspidal $\tau_1,\dots,\tau_s$ over $\Q$ with $\sat(\tau_i)\in\mathcal R_\Q$ and $\operatorname{tr}\gamma(p)=\sum_ia_{\tau_i}(p)$ for almost all $p$. Suppose that no $\tau_i$ is isomorphic to $c\otimes|\det|^{it}$ for any real $t$. Every place of $\Q$ has degree one, so Proposition~\ref{ch8:prop-rs-windows}(b) gives $W^\Q_{a_c\overline{a_{\tau_i}}}(u,x)\to0$ for each $i$. Hence $W^\Q_{a_c\overline{\operatorname{tr}\gamma}}(u,x)\to0$, which also holds trivially when $s=0$. Since $m(p)$ is real, Step~2 gives $a_c\overline{\operatorname{tr}\gamma}=m|a_c|^2$ almost everywhere, and Step~3 gives $W^K_{|\sum_ja_{\sigma_j}|^2}(u,x)\to0$ for every $u$.

Now expand $|\sum_ja_{\sigma_j}|^2=\sum_{j,l}a_{\sigma_j}\overline{a_{\sigma_l}}$ and apply Proposition~\ref{ch8:prop-rs-windows} over $K$ to each pair. Let $P$ be the set of pairs $(j,l)$ for which $\sigma_l\cong\sigma_j\otimes|\det|^{it_{jl}}$ for some (unique) real $t_{jl}$. Then $W^K_{|\sum_ja_{\sigma_j}|^2}(u,x)-g_u(x)\to0$, where $g_u(x)=\sum_{(j,l)\in P}e^{it_{jl}x}\hat u(t_{jl})$, and so $g_u(x)\to0$. Here $r\ge1$, because $\sat(c)(p)$ has $n\ge1$ elements. Take $u\ge0$ real, continuous, compactly supported and not identically zero, so $\hat u(0)>0$. Write $g_u(x)=\sum_{\lambda\in\Lambda}C_\lambda e^{i\lambda x}$ with $\Lambda$ a finite set of distinct reals. The diagonal pairs $(j,j)$ lie in $P$ with $t_{jj}=0$, and every pair with $t_{jl}=0$ contributes $\hat u(0)>0$, so $C_0\ge r\hat u(0)>0$. A finite exponential sum with distinct real frequencies which tends to $0$ as $x\to\infty$ has all its coefficients zero (its mean square over long intervals is $\sum_\lambda|C_\lambda|^2$), which contradicts $C_0>0$. Hence $\tau_i\cong c\otimes|\det|^{it}$ for some $i$ and some real~$t$.

\emph{Step 5: conclusion.} Then $\sat(c)$ is equivalent to the twist $\sat(\tau_i)_{-t}$. This lies in $\mathcal R_\Q$ by (D4), and hence so does $\sat(c)$, again by~(D4).
\end{proof}

\begin{remark}
No Chebotarev density theorem is needed. A sum over the degree-one places of $K$ is the same as a sum over the primes of $\Q$ weighted by $m(p)$, and Rankin--Selberg theory over $K$ keeps the mean square of the base-changed trace positive. For $K=\Q(i)$, (D4) is not needed, and Proposition~\ref{ch8:prop-descent} gives the same conclusion by strong multiplicity one.
\end{remark}
%%%% ---- end ch8/B5.tex ----

%%%% ---- begin ch8/B6.tex ----
%% Chapter 8, part B6: infinite places of label groups, weights, and weak reciprocity.
%% EulerFactorTraces, DeterminantTwist, Weight).
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\cls}{\operatorname{cls}}
\providecommand{\pos}{\operatorname{pos}}
\providecommand{\WR}{W_{\R}}

\section{Infinite places of label groups and weak reciprocity}\label{ch8:sec-weights}

Finite-cover reciprocity (Source Theorem~\ref{ch8:st-finite-cover-reciprocity}) speaks about unitary representations of label groups of a prescribed weight at an infinite place. Chapter~\ref{ch:9} needs a statement about automorphic representations: a Satake system comes from a unitary isobaric sum whose infinitesimal characters have a prescribed shape if and only if it is Weil and compatible (Theorem~\ref{ch9:st-common-cover}). The bridge between the two is the source's ``weights match'' clause, carried in Chapter~\ref{ch:9} as Source Theorem~\ref{ch9:st-weights}. This section derives the equivalence under the cover and transfer hypotheses stated below. Its main result is Theorem~\ref{ch8:thm-weights}. It says that a system over a number field $K$ is carried by a representation of weight $a$ of the label group for~$K$ exactly when it is the Satake system of a unitary isobaric sum whose infinitesimal characters consist of numbers $h-\frac a2$ with $0\le h\le a$. Combined with finite-cover reciprocity, this gives weak reciprocity (Theorem~\ref{ch9:st-common-cover}).

The proof runs in five steps, following the source. First, Frobenius density (Source Theorem~\ref{ch8:st-density}) extends identities between traces from Frobenius elements to the image of the infinite place. Second, over $\Q$, the completion attached to the infinite place identifies the trace at infinity of a cover representation with the infinitesimal character of the cusp form it carries. Third, induction carries this to every number field. Fourth, a Hecke character with distinct archimedean exponents labels the cosets of the label group by the complex embeddings of the field. Fifth, the weight condition becomes a condition on infinitesimal characters.

\subsection{Setting and notation}

Throughout, $L$ is a large equipped linear world, $\Theta$ a theta line in $L$, $N$ an absolute cover of $\Theta$ by a flow $Z$, and $\iota$ an infinite place of $N$ (Definition~\ref{ch8:def-infinite-place}), with its choice of Frobenius elements $\mathrm{Fr}(p)$. For every number field $E$ fix a label group $\Lambda_E=(H_E,\cls_E)$ of $N$ for $E$ (Definition~\ref{ch6:def-labels}); label groups exist for every $E$ by Source Theorem~\ref{ch9:st-setting}, which also supplies the setting itself. Since $[Z:H_\Q]=[\Q:\Q]=1$, we have $H_\Q=Z$. Representations are continuous homomorphisms into unitary groups, and ``$\rho$ has eigenvalues $\alpha$'' is meant as in Definition~\ref{ch8:def-weight}.

For $\zeta\in\C$ put $w(\zeta)=\iota(e^\zeta)$, using $\C^\times\subset\WR$. Then $w(\zeta+\zeta')=w(\zeta)w(\zeta')$, $w(j\zeta)=w(\zeta)^j$ for $j\in\N$, and $w$ is continuous. For $z,\zeta\in\C$ put
\[
 \epsilon(z,\zeta)=\exp\bigl(2i(\operatorname{Re}z\,\operatorname{Im}\zeta-\operatorname{Im}z\,\operatorname{Re}\zeta)\bigr),\qquad
 \operatorname{tx}(l)(\zeta)=\sum_{z\in l}\epsilon(z,\zeta)
\]
for a finite multiset $l\subset\C$. For fixed $z$, $\zeta\mapsto\epsilon(z,\zeta)$ is a continuous unitary character of $(\C,+)$, and $z\mapsto\epsilon(z,\cdot)$ is injective. For integers $0\le h\le a$ and $u=e^\zeta$ one has
\begin{equation}\label{ch8:eq-weight-term}
 u^h\,\bar u^{\,a-h}=|u|^a\,\epsilon\bigl(h-\tfrac a2,\zeta\bigr),
\end{equation}
since both sides equal $e^{a\operatorname{Re}\zeta}e^{i(2h-a)\operatorname{Im}\zeta}$.

A system $\gamma$ over $K$ is \emph{weakly automorphic} as in Definition~\ref{ch8:def-weakly-automorphic}. A system $\alpha$ has \emph{infinitesimal character} $L=(L_\tau)_\tau$, indexed by the embeddings $\tau:K\to\C$, if $\alpha$ is, at almost all places, the Satake system of a real isobaric sum $\boxplus_j\pi_j|\det|^{x_j}$ of cuspidal representations whose infinitesimal character at $\tau$ is the multiset union of those of the $\pi_j$, each entry shifted by~$x_j$. By strong multiplicity one for isobaric sums \cite[Theorem~4.4]{JS81} this $L$ depends only on~$\alpha$.

\subsection{Step 1: traces at infinity}

\begin{proposition}[Chebotarev at infinity]\label{ch8:prop-cheb-infinity}
Let $\sigma:Z\to U(e)$ and $\rho_i:Z\to U(d_i)$, $1\le i\le r$, be representations and $m\ge1$. Suppose that for all but finitely many primes $p$ and every Frobenius element $\theta$ of $N$ at $p$,
\(
 \operatorname{tr}\bigl(\sigma(\theta)^m\bigr)=\sum_i\operatorname{tr}\bigl(\rho_i(\theta)^m\bigr) .
\)
Then $\operatorname{tr}\sigma(w(\zeta))=\sum_i\operatorname{tr}\rho_i(w(\zeta))$ for every $\zeta\in\C$.
\end{proposition}

\begin{proof}
The group $G=\prod_iU(d_i)\times U(e)$ is compact, $\pi=((\rho_i)_i,\sigma):Z\to G$ is continuous, and $C=\{((A_i),B):\operatorname{tr}(B^m)=\sum_i\operatorname{tr}(A_i^m)\}$ is closed. By hypothesis $\pi(\theta)\in C$ for every Frobenius element at almost every prime. The proof of Proposition~\ref{ch8:prop-traces}(1), with $H=Z$, uses only this property of Frobenius elements together with Source Theorem~\ref{ch8:st-density}, and gives $\pi(Z)\subseteq C$. Apply this to $z=w(\zeta/m)$: since $w(\zeta)=w(\zeta/m)^m$, we get $\operatorname{tr}\sigma(w(\zeta))=\operatorname{tr}\bigl(\sigma(z)^m\bigr)=\sum_i\operatorname{tr}\bigl(\rho_i(z)^m\bigr)=\sum_i\operatorname{tr}\rho_i(w(\zeta))$.
\end{proof}
\leanref{GeneralLinearForms.LanglandsGroupStatements.s\_cheb}

\subsection{Step 2: the archimedean character over \texorpdfstring{$\Q$}{Q}}

\begin{proposition}\label{ch8:prop-arch-rational}
Assume the hypotheses of the rational clause of Source Theorem~\ref{ch8:st-covers}, so that every eigenform over $\Q$ is a cover. Let $\gamma$ be a weakly automorphic system over $\Q$ with infinitesimal character $L$ at the unique embedding, and let $\sigma:Z\to U(e)$ be a representation with $\operatorname{tr}\sigma(\theta)=\sum_{z\in\gamma(p)}z$ for every Frobenius element $\theta$ at almost every prime $p$. Then $\operatorname{tr}\sigma(w(\zeta))=\operatorname{tx}(L)(\zeta)$ for every $\zeta\in\C$.
\end{proposition}

\begin{proof}
Write $\gamma=\sat(\tau_1)\cup\dots\cup\sat(\tau_s)$ at almost all places, with unitary cuspidal $\tau_j$ of infinitesimal characters $l_j$, so that $L=l_1+\dots+l_s$ as multisets. By Theorem~\ref{ch7:thm-main} the Satake parameters of each $\tau_j$ have absolute value~$1$.

Fix $j$. Since $\tau_j$ is a cover and $H_\Q=Z$, there is $\rho_j:Z\to U(d_j)$ whose characteristic polynomial at every Frobenius element at almost every $p$ has roots $\sat(\tau_j)(p)$. (For $E=\Q$ every residue degree is $1$. If $\theta$ is a Frobenius element at a prime $p$ outside the exceptional set of Definition~\ref{ch6:def-labels}, then by~(b) the element $g(p)^{-1}\theta g(p)$ has class $[p]$. Since $\cls$ is a homomorphism to an abelian group defined on $H_\Q=Z$, $\cls(\theta)=[p]$ as well, so $\theta$ is a Frobenius label at~$p$.)

The source twists $\tau_j$ by a Dirichlet character deeply ramified at the bad primes. This gives a cusp form $t_j$ over $\Q$, an integer $m_j\ge1$ and numbers $\eta(p)$ such that $\eta(p)^{m_j}=1$ and $\sat(t_j)(p)=\eta(p)\sat(\tau_j)(p)$ at almost all $p$. Let $\gamma_j$ be a system agreeing with $\sat(t_j)$ at almost all primes, with all entries of modulus one at every prime. For every completion of $\gamma_j$ as in Definition~\ref{ch8:def-infinite-place} with shifts $\mu$ satisfying $2\operatorname{Re}m\in\Z_{\ge0}$ for each $m\in\mu$, the twisting lemma gives the matching relation
\begin{equation}\label{ch8:eq-match}
 \{1-z\}_{z\in l_j}+\{2-z\}_{z\in l_j}=\{2-m\}_{m\in\mu}+\{1+\bar m\}_{m\in\mu}
\end{equation}
of multisets. We take the analytic part of the twisting lemma from the source. It compares the shift relation from the matrix zeta integrals of the twist with the relation obtained from the completion by $\Gamma_\R(s+2)=s\Gamma_\R(s)/(2\pi)$. For the monic polynomials $P$ and $R$ with the respective root multisets in~\eqref{ch8:eq-match}, this gives $P(x)g(x)=C R(x)$ for large real $x$, with $C$ constant. The quotient $g$ of finite products of shifted Euler factors tends to a nonzero limit $c$ faster than any inverse power of $x$. Hence $cP(x)-C R(x)$ tends to zero and must vanish identically. Taking roots gives~\eqref{ch8:eq-match}.

Take a cover representation $\rho'_j$ of $t_j$ and let $\gamma_j(p)$ be the eigenvalue multiset of $\rho'_j(\mathrm{Fr}(p))$. Unitarity gives the modulus condition at every prime, and the cover gives agreement at almost all primes. The infinite place supplies a completion whose shifts satisfy the required restriction by the table after Definition~\ref{ch8:def-infinite-place}. On $u=e^\zeta$ the first two rows of the table give the exponent $-i\beta$ and the third gives the pair $\pm n/2-i\beta$. Together these exponents satisfy~\eqref{ch8:eq-match} in place of $l_j$. They determine the same multiset as $l_j$, since the multiplicity of $1-z$ on the left is the sum of the multiplicities of $z$ and $z+1$, and the support is finite. Hence $\operatorname{tr}\rho'_j(w(\zeta))=\operatorname{tx}(l_j)(\zeta)$.

At Frobenius elements at almost all $p$ the eigenvalues of $\rho'_j(\theta)$ are those of $\rho_j(\theta)$ multiplied by $\eta(p)$. Hence $\operatorname{tr}\bigl(\rho'_j(\theta)^{m_j}\bigr)=\operatorname{tr}\bigl(\rho_j(\theta)^{m_j}\bigr)$. Proposition~\ref{ch8:prop-cheb-infinity} with $m=m_j$ gives $\operatorname{tr}\rho_j(w(\zeta))=\operatorname{tx}(l_j)(\zeta)$. Finally $\operatorname{tr}\sigma(\theta)=\sum_j\operatorname{tr}\rho_j(\theta)$ at Frobenius elements at almost all $p$. Proposition~\ref{ch8:prop-cheb-infinity} with $m=1$ gives $\operatorname{tr}\sigma(w(\zeta))=\sum_j\operatorname{tx}(l_j)(\zeta)=\operatorname{tx}(L)(\zeta)$.
\end{proof}
\leanref{GeneralLinearForms.LanglandsGroupStatements.rationalCharacterImplication\_holds, ArtinRepresentations\textsubscript{2}.exists\_twist, ArtinRepresentations\textsubscript{2}.match\_of\_rel, GeneralLinearForms.LanglandsGroupStatements.s\_sh}

\subsection{Step 3: induction to \texorpdfstring{$\Q$}{Q}}

Here weak induction from $K$ to $\Q$ is the almost-everywhere assertion in hypothesis~(1) of Source Theorem~\ref{ch8:st-all-fields}. For weak base change we need only that each cusp form over $\Q$ with Satake parameters at almost all primes admits a real isobaric sum over $K$ with parameters $\{z^{f_v}:z\in\sat(\pi)(p)\}$ at almost all $v\mid p$, where $\pi$ denotes the given form. Neither weak assertion prescribes an infinitesimal character.

In this section we use Definition~\ref{ch8:def-weakly-automorphic} with the source's explicit requirement that each cuspidal system have Satake parameters of modulus one outside the common exceptional set. By Theorem~\ref{ch7:thm-main} this does not change the class of systems.

\begin{sourcethm}[Represented systems over every number field]\novel{}\label{ch8:st-represented}
Assume the hypotheses of the rational clause of Source Theorem~\ref{ch8:st-covers}. Let $L$ be a large equipped linear world, $\Theta$ a theta line in $L$ and $N$ an absolute cover with an infinite place. Fix label groups of $N$ for all number fields. For every number field $K$ admitting weak induction to $\Q$ and weak base change from $\Q$, and every system $\alpha$ over $K$, the theta line $\Theta$ represents $\alpha$ (Definition~\ref{ch6:def-represents}) if and only if $\alpha$ is weakly automorphic.
\end{sourcethm}
\leanref{GeneralLinearForms.LanglandsGroupStatements.endAll}

This is the first equivalence of the all-field theorem, specialised to the simultaneous realisation of represented systems used in the proof at infinity. The rational hypotheses supply the two families of forms and base change to $\Q(i)$. Both clauses of Source Theorem~\ref{ch8:st-covers} then apply, using the given family over $\Q(i)$ for the Gaussian clause. The general statement applies to any such simultaneous realisation. Its class of systems over $K$ is here the class represented by $\Theta$. Representation by the chosen $\Lambda_K$ implies representation by $\Theta$ by definition. The converse for an absolute cover is the comparison in Step~1 of the sketch for Source Theorem~\ref{ch6:st-closure}.
\leanref{GeneralLinearForms.Link.I.frame4, GeneralLinearForms.Link.R.real, LanglandsGroupTheory.Represents.absolute}

\noindent\emph{The specialisation uses Source Theorems} \ref{ch8:st-covers}, \ref{ch9:st-setting} \emph{and the comparison of label groups in the sketch for} \ref{ch6:st-closure}, \emph{all} \novel.

\begin{lemma}[Induced representations and Euler factors]\label{ch8:lem-induced}
Let $\rho:H_K\to U(d)$ be a representation and $\sigma=\operatorname{Ind}_{H_K}^Z\rho$, of dimension $d[K:\Q]$. For all but finitely many primes $p$ and every Frobenius element $\theta$ at $p$,
\[
 \det\bigl(1-x\,\sigma(\theta)\bigr)=\prod_{\mathfrak p\mid p}\det\bigl(1-x^{f_{\mathfrak p}}\rho(u_{\mathfrak p})\bigr)\qquad(x\in\C),
\]
where $u_{\mathfrak p}=g(\mathfrak p)^{-1}\theta^{f_{\mathfrak p}}g(\mathfrak p)$ is as in Definition~\ref{ch6:def-labels}(b). In particular, if $\rho$ has eigenvalues $\alpha$ and each $u_{\mathfrak p}$ is a Frobenius label at~$\mathfrak p$, then $\operatorname{tr}\sigma(\theta)=\sum_{\mathfrak p\mid p,\,f_{\mathfrak p}=1}\sum_{z\in\alpha(\mathfrak p)}z$. This is the trace at $p$ of the system $\operatorname{ind}\alpha$ over $\Q$ whose multiset at $p$ is the union over $\mathfrak p\mid p$ of the $f_{\mathfrak p}$-th roots of the members of $\alpha(\mathfrak p)$.
\end{lemma}

\begin{proof}
Realise $\sigma$ on $\bigoplus_{c\in Z/H_K}V_c$, with $V_c=c\otimes\C^d$. By Definition~\ref{ch6:def-labels}(a) the cosets $c_{\mathfrak p,i}=\theta^ig(\mathfrak p)H_K$, $0\le i<f_{\mathfrak p}$, exhaust $Z/H_K$ without repetition. Left multiplication by $\theta$ sends $c_{\mathfrak p,i}$ to $c_{\mathfrak p,i+1}$ for $i<f_{\mathfrak p}-1$, and $c_{\mathfrak p,f_{\mathfrak p}-1}$ to $\theta^{f_{\mathfrak p}}g(\mathfrak p)H_K=g(\mathfrak p)u_{\mathfrak p}H_K=c_{\mathfrak p,0}$ by~(b). With respect to the representatives $\theta^ig(\mathfrak p)$, the block of $\sigma(\theta)$ on $\bigoplus_iV_{c_{\mathfrak p,i}}$ is a cyclic block permutation with identity blocks except one, equal to $\rho(u_{\mathfrak p})$. Such a block $M$ has $\det(1-xM)=\det(1-x^{f_{\mathfrak p}}\rho(u_{\mathfrak p}))$. Taking the product over $\mathfrak p$ gives the formula. The second statement is the coefficient of $x$ on both sides, that is, the derivative at $x=0$. Note that $\det(1-x^fA)=\prod_{z}\prod_{y^f=z}(1-xy)$ over the eigenvalues $z$ of~$A$, so the right-hand side is the Euler factor of $\operatorname{ind}\alpha$ at~$p$.
\end{proof}
\leanref{FiniteCoverTheory.Forms.exists\_induced; GeneralLinearForms.LanglandsGroupStatements.numberFieldCharacterImplication\_holds}

The source also proves that the elements $u_{\mathfrak p}$ are Frobenius labels at~$\mathfrak p$; we use this without reproducing it.

\begin{proposition}[The archimedean character over $K$]\label{ch8:prop-arch-K}
Assume the hypotheses of Proposition~\ref{ch8:prop-arch-rational} and weak induction from $K$ to $\Q$. Let $\rho:H_K\to U(d)$ have eigenvalues $\alpha$, where $\alpha$ has infinitesimal character $L=(L_\tau)_\tau$. Then for every $\zeta\in\C$,
\[
 \sum_{c\in Z/H_K}\operatorname{tr}\rho\bigl(c^{-1}w(\zeta)c\bigr)=\sum_{\tau:K\to\C}\operatorname{tx}(L_\tau)(\zeta),
\]
the sum over representatives $c$ of the cosets. Every conjugate of $w(\zeta)$ lies in $H_K$, and the summands do not depend on the representatives.
\end{proposition}

\begin{proof}
Conjugates of $\iota(\C^\times)$ lie in the open subgroup $H_K$: the connected group $\C^\times$ is mapped into the identity component of $Z$, which is contained in every open subgroup, and that component is normal. The summands are independent of representatives because traces are class functions on~$H_K$. By the induced character formula \cite[\S7.2, Theorem~12]{Ser77}, whose proof is algebraic and applies to any group and subgroup of finite index, the left side is $\operatorname{tr}\sigma(w(\zeta))$ for $\sigma=\operatorname{Ind}_{H_K}^Z\rho$.

By the induction clause of Source Theorem~\ref{ch6:st-closure}, $\Theta$ represents $\operatorname{ind}\alpha$. Thus $\operatorname{ind}\alpha$ is weakly automorphic by the rational case of Source Theorem~\ref{ch8:st-represented} (both transfers for $\Q/\Q$ are the identity). We also use the source's separate comparison of infinitesimal characters under weak induction. It gives $\sum_\tau L_\tau$ as the infinitesimal character of $\operatorname{ind}\alpha$ at the unique embedding of~$\Q$. By Lemma~\ref{ch8:lem-induced}, $\operatorname{tr}\sigma(\theta)$ is the trace of $\operatorname{ind}\alpha$ at almost every~$p$. Proposition~\ref{ch8:prop-arch-rational} gives the claim.
\end{proof}
\leanref{GeneralLinearForms.LanglandsGroupStatements.numberFieldCharacterImplication\_holds, GeneralLinearForms.Main.Top.s\_ExactTransfers\_St\_hlI}

\subsection{Step 4: labelling the infinite places}

\begin{theorem}[Infinite places of label groups]\label{ch8:thm-infinite-places}
Let $K$ be a number field. Assume weak induction from $K$ to $\Q$, weak base change from $\Q$ to $K$, and the hypotheses of the rational clause of Source Theorem~\ref{ch8:st-covers}. Then there is a bijection $b:Z/H_K\to\operatorname{Hom}(K,\C)$ with the following property. Let $\rho:H_K\to U(d)$ have eigenvalues $\alpha$, where $\alpha$ has infinitesimal character $L$. Then for all $g\in Z$ and $\zeta\in\C$ the eigenvalues of $\rho(g^{-1}w(\zeta)g)$, with multiplicity, are the numbers $\epsilon(z,\zeta)$ for $z\in L_{b(gH_K)}$.
\end{theorem}

\begin{proof}
\emph{A separating character.} There is a unitary Hecke character $\kappa$ of $K$ whose infinitesimal characters $\{s(\tau)\}$ at the embeddings $\tau$ are pairwise distinct numbers \cite{Hec20}. Its Satake system is weakly automorphic, so by Source Theorem~\ref{ch8:st-represented} it is represented by some $\delta:H_K\to U(d')$. Comparing characteristic polynomials at a place with a Frobenius label gives $d'=1$. For a coset $x\in Z/H_K$ with representative $c_x$ put $w_x(\zeta)=c_x^{-1}w(\zeta)c_x\in H_K$. Then $\zeta\mapsto\delta(w_x(\zeta))$ is a continuous unitary character of $(\C,+)$. Proposition~\ref{ch8:prop-arch-K} gives
\[
 \sum_{x}\delta(w_x(\zeta))=\sum_\tau\epsilon(s(\tau),\zeta).
\]
Distinct characters of a group are linearly independent (Dedekind--Artin), so the two multisets of characters coincide. Since $[Z:H_K]=[K:\Q]=|\operatorname{Hom}(K,\C)|$ and the characters $\epsilon(s(\tau),\cdot)$ are pairwise distinct, there is a unique bijection $b$ with $\delta(w_x(\zeta))=\epsilon(s(b(x)),\zeta)$.

\emph{Traces.} Let $\rho,\alpha,L$ be as in the statement. For $j\ge0$, twist $\rho$ by $(\det\delta)^j=\delta^j$, and $\alpha$ by $\kappa^j$. The twist $\delta^j\rho$ has eigenvalues $\alpha\kappa^j$, whose infinitesimal character is $L_\tau+j\,s(\tau)$ (entrywise). Its trace at $w_x(\zeta)$ is $\epsilon(s(b(x)),\zeta)^j\operatorname{tr}\rho(w_x(\zeta))$, and $\operatorname{tx}(L_\tau+js(\tau))(\zeta)=\epsilon(s(\tau),\zeta)^j\operatorname{tx}(L_\tau)(\zeta)$. Proposition~\ref{ch8:prop-arch-K}, applied to $\delta^j\rho$ and re-indexed through $b$, gives
\[
 \sum_x\lambda_x^j\,D_x(\zeta)=0\qquad(j\ge0),
\]
where $\lambda_x=\epsilon(s(b(x)),\zeta)$ and $D_x(\zeta)=\operatorname{tr}\rho(w_x(\zeta))-\operatorname{tx}(L_{b(x)})(\zeta)$.
The set of $\zeta$ at which the $\lambda_x$ are pairwise distinct is dense in~$\C$: its complement is a finite union of proper closed subgroups, the kernels of the nontrivial characters $\epsilon(s(\tau)-s(\tau'),\cdot)$. There the Vandermonde matrix $(\lambda_x^j)_{0\le j<[K:\Q]}$ is invertible, so every $D_x(\zeta)=0$. Both terms of $D_x$ are continuous in $\zeta$, hence $D_x\equiv0$. Conjugating by an element of $H_K$ does not change the trace, so $\operatorname{tr}\rho(g^{-1}w(\zeta)g)=\operatorname{tx}(L_{b(gH_K)})(\zeta)$ for every $g\in Z$.

\emph{Eigenvalues.} Apply this at $j\zeta$: since $g^{-1}w(j\zeta)g=(g^{-1}w(\zeta)g)^j$ and $\epsilon(z,j\zeta)=\epsilon(z,\zeta)^j$, the $j$-th power sums of the eigenvalues of $\rho(g^{-1}w(\zeta)g)$ equal those of the multiset $\{\epsilon(z,\zeta)\}_{z\in L_{b(gH_K)}}$ for all $j\ge1$. Both multisets have $d$ elements: the first because $\rho$ has dimension $d$, the second because $L$ has $d$ entries at each embedding. Equal power sums for $1\le j\le d$ give equal multisets, by the Newton identities.
\end{proof}
\leanref{GeneralLinearForms.LanglandsGroupStatements.s\_name; Hecke character s\_ExactTransfers\_St\_hkA}

The argument uses only three things: a subgroup of finite index, a one-parameter subgroup whose conjugates lie in it, and a twist whose exponents separate the embeddings. The trace identity of Proposition~\ref{ch8:prop-arch-K} and the twist by~$\delta$ supply them.

\subsection{Step 5: weights}

\begin{theorem}[Weights match]\label{ch8:thm-weights}
In the situation of Theorem~\ref{ch8:thm-infinite-places}, let $\alpha$ be a system over $K$ and $d,a\ge0$ integers. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There is a representation $\rho:H_K\to U(d)$ of weight $a$ at $\iota$ (Definition~\ref{ch8:def-weight}) with eigenvalues~$\alpha$.
\item There is a unitary isobaric sum $Y$ of rank $d$ over $K$ (all real shifts zero) with Satake parameters $\alpha$ at almost all places, whose infinitesimal character at every embedding $\tau$ consists of numbers $h-\frac a2$ with $h\in\Z$, $0\le h\le a$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Weight and infinitesimal character.} Let $\rho:H_K\to U(d)$ have eigenvalues $\alpha$, where $\alpha$ has infinitesimal character $L$. We claim that $\rho$ has weight $a$ at $\iota$ if and only if every entry of every $L_\tau$ has the form $h-\frac a2$ with $0\le h\le a$. Suppose $\rho$ has weight $a$. Let $\tau$ be an embedding and choose $g$ with $b(gH_K)=\tau$. Definition~\ref{ch8:def-weight} for the element $g^{-1}$, where $g^{-1}\iota(u)(g^{-1})^{-1}=g^{-1}\iota(u)g$, gives integers $0\le h_i\le a$ such that, for $u=e^\zeta$, $|u|^a\operatorname{tr}\rho(g^{-1}w(\zeta)g)=\sum_iu^{h_i}\bar u^{a-h_i}$. By~\eqref{ch8:eq-weight-term} and Theorem~\ref{ch8:thm-infinite-places} this reads $\operatorname{tx}(L_\tau)=\operatorname{tx}(\{h_i-\frac a2\}_i)$. The map $l\mapsto\operatorname{tx}(l)$ is injective on finite multisets, by linear independence of the distinct characters $\epsilon(z,\cdot)$. Hence $L_\tau=\{h_i-\frac a2\}$. Conversely, suppose each $L_\tau$ has the form $\{h_i-\frac a2\}$ with $0\le h_i\le a$. Given $g'\in Z$, put $g=g'^{-1}$ and read the same identities backwards for $L_{b(gH_K)}$; this gives the weight condition at~$g'$. Every $u\in\C^\times$ is $e^\zeta$ for some $\zeta$, and $g\,\iota(u)\,g^{-1}\in H_K$ by the first paragraph of the proof of Proposition~\ref{ch8:prop-arch-K}.

\emph{(i)$\Rightarrow$(ii).} The system $\alpha$ is represented, hence weakly automorphic by Source Theorem~\ref{ch8:st-represented}: $\alpha=\sat(\tau_1)\cup\dots\cup\sat(\tau_t)$ at almost all places, with unitary cuspidal $\tau_j$. Let $Y=\tau_1\boxplus\dots\boxplus\tau_t$, a unitary isobaric sum with Satake parameters $\alpha$ at almost all places. Its rank is $d$: at a place with a Frobenius label $u$, both $d$ and the rank of $Y$ equal the number of roots of the characteristic polynomial of~$\rho(u)$. Its infinitesimal character $L$ is of the required shape by the first paragraph.

\emph{(ii)$\Rightarrow$(i).} A unitary isobaric sum has all its real shifts equal to $0$ (Definition~\ref{ch1:def-isobaric}), so $Y=\tau_1\boxplus\dots\boxplus\tau_t$ with unitary cuspidal $\tau_j$, and $\alpha(v)=\sat(\tau_1)(v)\cup\dots\cup\sat(\tau_t)(v)$ at almost all places. Thus $\alpha$ is weakly automorphic (Definition~\ref{ch8:def-weakly-automorphic}). The source also records, through Theorem~\ref{ch7:thm-main}, that the members of $\alpha(v)$ then have absolute value~$1$ at almost all places, as they must for a represented system. By Source Theorem~\ref{ch8:st-represented} it is represented by some $\rho:H_K\to U(e)$, and $e=d$ by the rank count above. The first paragraph gives the weight.
\end{proof}
\leanref{GeneralLinearForms.LanglandsGroupStatements.s\_wt}

\noindent\emph{Depends on Source Theorems} \ref{ch8:st-covers} (rational clause), \ref{ch8:st-represented}, \ref{ch6:st-closure}, \ref{ch9:st-setting} \emph{and} \ref{ch8:st-density}, \emph{all} \novel, \emph{on the twisting lemma of Step~2, the induction comparison of Step~3, and Theorem~\ref{ch7:thm-main}.}

\subsection{Consequence: weak reciprocity}

Theorem~\ref{ch8:thm-weights} gives the equivalence in Source Theorem~\ref{ch9:st-weights} under the hypotheses of this section. The adelic transfers assumed in Chapter~\ref{ch:9} supply the two weak transfers. The rational hypotheses enter separately in the specialisation of Source Theorem~\ref{ch8:st-represented}. Chapter~\ref{ch:9} uses the formulation with adelic transfers and combines it with finite-cover reciprocity and the one-prime criterion to obtain Theorem~\ref{ch9:st-common-cover}.
\leanref{GeneralLinearForms.Reciprocity.weak\_of\_result}

\begin{sourcesketch}
\emph{Scope of weak reciprocity.}
The source packages four conclusions together. The first two are the equivalences of Theorem~\ref{ch9:st-common-cover}. For the third, the source allows any field embedding $\sigma:\C\to\C$, whereas Chapter~\ref{ch:9} uses automorphisms. At $v$ put $c_v=(\Nv)^{a/2}$. The operation on a normalised eigenvalue is
\[
 z\longmapsto \frac{\sigma(c_vz)}{c_v}.
\]
Indeed it is the root $c_vz$ of the Frobenius polynomial to which the embedding applies. For odd $a$ the embedding can change the sign of $c_v$. The source passes from the cover to a compatible Weil system, transports its polynomials and coefficient field by $\sigma$, and returns by finite-cover reciprocity. An embedding of the transported field into $\Qlb$ pulls back by composition with $\sigma$, so this argument needs no inverse on all of $\C$.

The fourth conclusion uses a further analytic input. Start with a Weil system which is $\ell$-adic at one prime. The one-prime criterion and Theorem~\ref{ch8:thm-weights} supply a unitary isobaric sum $Y$ and infinitesimal characters $L_\tau$ of the prescribed weight. The source now uses $Y$ twice. Its local theory supplies Euler parameters at every finite place, agreeing with the given system almost everywhere. Its completed Riemann hypothesis for weakly automorphic systems applies with the same $L_\tau$. It gives parameters of modulus at most one at every finite place and an entire completion after removal of possible poles by factors
\[
 (s-it)(s-1-it)
\]
for a finite multiset of real $t$. The completion satisfies the functional equation and all its zeros lie on $\Re s=1/2$. This last application takes the zero-location assertion as input. The three conclusions used in Theorem~\ref{ch9:st-common-cover} do not require this application.
\end{sourcesketch}
\leanref{GeneralLinearForms.Reciprocity.Weak, weak\_of\_result; FiniteCoverTheory.Join.conjugates; GeneralLinearForms.Link.Whole}
%%%% ---- end ch8/B6.tex ----

\setcounter{chapter}{8}

%%%% ---- begin ch9/B1.tex ----
\chapter{From automorphic forms to Galois representations}\label{ch:9}

\begin{statusbox}
\emph{Proved here:} the half-integrality of unitary infinitesimal characters (Proposition~\ref{ch9:prop-half-integral}); weak reciprocity from the cover-side Source Theorems (Theorem~\ref{ch9:st-common-cover}); the existence of Galois representations attached to algebraic cusp forms (Theorem~\ref{ch9:thm-existence}); two local lemmas (Lemmas~\ref{ch9:lem-monodromy} and~\ref{ch9:lem-descent}); local--global compatibility for matching cuspidal pairs under Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq} (Theorem~\ref{ch9:thm-compatibility}).
\emph{Taken from the source:} the adelic transfers for bounded cusp forms, the existence of a cover with an infinite place and label groups (Source Theorem~\ref{ch9:st-setting})\,\novel{}, and the matching of weights between algebraic isobaric sums and label-group representations (Source Theorem~\ref{ch9:st-weights})\,\novel{}; together with finite-cover reciprocity and the one-prime criterion of Chapter~\ref{ch:8}\,\novel{} they give weak reciprocity (Theorem~\ref{ch9:st-common-cover}), which is proved here.
\emph{Used from other chapters:} exact transfers (Chapter~\ref{ch:4})\,\novel{}, the arithmetic twist (Chapter~\ref{ch:5}), Ramanujan at every place (Theorem~\ref{ch7:thm-every-place}, under Inputs A--E of Chapter~\ref{ch:7})\,\novel{}, and the local comparisons of Chapters~\ref{ch:2} and~\ref{ch:3}.
\emph{Cited:} local class field theory and the local Langlands correspondence for $\GL_n$.
\end{statusbox}
Chapter~\ref{ch:10} reduces reciprocity in all weights to a short list of inputs. Two of them concern the passage from the automorphic side to the Galois side, and this chapter supplies both. The first, Input~\ref{ch10:input-existence} of Section~\ref{ch10:sec-inputs}, attaches to every unitary cusp form whose infinitesimal character becomes integral after a real shift a continuous $\ell$-adic representation of the absolute Galois group, whose Frobenius polynomials have Weil numbers of a common weight as roots. After normalisation these roots recover the Satake parameters. The second, Input~\ref{ch10:input-compatibility}, is local--global compatibility: once an irreducible geometric representation and an L-algebraic cuspidal representation match almost everywhere, they correspond at \emph{every} place, monodromy included, and the Hodge--Tate weights are read off from the archimedean parameters.

Neither statement is proved here from first principles. For existence we use weak reciprocity (Theorem~\ref{ch9:st-common-cover}), which we derive from finite-cover reciprocity (Chapter~\ref{ch:8}) and the source's matching of weights. We choose a common weight in Section~\ref{ch9:sec-existence} using the half-integrality result of Section~\ref{ch9:sec-weights}, then pass from arithmetic to geometric Frobenius. Local--global compatibility is a comparison argument. Almost-everywhere matching, together with the transfers of Chapter~\ref{ch:4}, gives equality of twisted, induced traces at every place; the Ramanujan bound at every place (Theorem~\ref{ch7:thm-every-place}, under Inputs A--E of Chapter~\ref{ch:7}) makes the automorphic side tempered; and a one-sided bound on the Galois side forces the two Weil--Deligne modules to coincide, monodromy and all. The archimedean assertions come from a positivity argument with the infinity tests of Chapter~\ref{ch:3}.

Throughout, $F$ is a number field, $q_v$ is the residue cardinality at a finite place $v$, Satake parameters are normalised (unitary for tempered spherical representations), and $\chi_\ell$ is the $\ell$-adic cyclotomic character. \emph{Geometric} Frobenius means the inverse of an arithmetic Frobenius element, the latter acting on residue fields by $x\mapsto x^{q_v}$.

\section{Weights of unitary cusp forms}\label{ch9:sec-weights}

The first step towards Input~\ref{ch10:input-existence} is to bring an algebraic cusp form into a fixed integral weight. Recall that the infinitesimal character of a representation of $\GL_n(F\otimes_\Q\R)$ at a complex embedding $\tau$ of $F$ is a multiset $L_\tau$ of $n$ complex numbers, written in Harish-Chandra coordinates: highest weight plus half the sum of the positive roots, so that the trivial representation has entries $(n+1-2i)/2$, $1\le i\le n$.

\begin{proposition}[Half-integrality from unitarity]\label{ch9:prop-half-integral}
Let $f$ be a unitary cuspidal representation of $\GL_n$ over $F$, $n\ge1$, with infinitesimal character $L_\tau$ at each complex embedding $\tau$. Then $L_{\bar\tau}$ is the multiset of the numbers $-\bar z$ for $z\in L_\tau$. If $x$ is a real number such that $z+x\in\Z$ for every entry $z$ of every $L_\tau$, then $2x\in\Z$, and for every sufficiently large integer $a\equiv 2x \pmod 2$ each entry has the form $h-a/2$ for an integer $h$ with $0\le h\le a$.
\end{proposition}

\begin{proof}
Work on the smooth vectors of $f$ with its invariant positive Hermitian form. The complexified Lie algebra of $\GL_n(F\otimes\R)$ has one matrix summand for each complex embedding; at a complex place the two coordinates of a real matrix $X$ are $X$ and its entrywise conjugate. Differentiating the invariance of the form gives an anti-involution $D\mapsto D^*$ of the enveloping algebra: it sends a matrix unit in the summand for $\tau$ to minus the same unit in the summand for $\bar\tau$, conjugates coefficients and reverses products. If a central element $D$ of the summand for $\tau$ acts by a scalar $c$, pairing with all smooth vectors shows that $D^*$ acts by $\bar c$.

Put $\delta_i=(n+1-2i)/2$ and let $p_D$ be the diagonal projection of a central element $D$ with respect to the ordering lower, diagonal, upper of the enveloping algebra, discarding all terms with a strictly triangular factor. The Harish-Chandra isomorphism \cite[Defs.~5.1--5.2, Thm.~5.3 and the computation on p.~1265]{Yang23} identifies the centre with all symmetric polynomials in $b_i-i$, where $b_i$ are the diagonal coordinates. At $b=\lambda-\delta$ these variables are $\lambda_i-(n+1)/2$. Thus for infinitesimal character $\lambda$, the scalars $p_D(\lambda-\delta)$ by which $D$ acts determine the multiset~$\lambda$.

Let $w$ be the permutation reversing coordinates. Reversing products interchanges the two triangular orders, so the diagonal projection of $D^*$ in the opposite order is the conjugate of $p_D$ evaluated at negated variables; conjugation by the reversing permutation matrix interchanges the orders and fixes central elements. Hence $p_{D^*}(b)=\overline{p_D(-w\bar b)}$. Since $w\delta=-\delta$, evaluating at $b=-w\bar\lambda-\delta$ gives $\overline{p_D(\lambda-\delta)}$, and since these scalars determine the multiset this proves $L_{\bar\tau}=\{-\bar z : z\in L_\tau\}$.

Under the shift hypothesis every entry is real. Pick an entry $z$ of some $L_\tau$. Both $z+x$ and, by the symmetry just proved, $-z+x$ are integers, so their sum $2x$ is an integer. If $a\equiv 2x\pmod 2$, then $z+a/2=(z+x)+(a-2x)/2$ is an integer $h$, and $0\le h\le a$ as soon as $a\ge 2\max|z|$ over the finitely many entries.
\end{proof}

\section{Galois representations attached to algebraic cusp forms}\label{ch9:sec-existence}

The source compares algebraic Satake systems with compatible systems of Galois representations by passing through a cover. On one side, algebraic isobaric sums of weight $a$ correspond to unitary representations of weight $a$ of a label group; on the other, such representations correspond to Weil compatible systems by finite-cover reciprocity (Source Theorem~\ref{ch8:st-finite-cover-reciprocity}). We state the two cover-side inputs and then derive weak reciprocity from them, following the source's proof.

\begin{sourcethm}[Existence of the setting]\novel{}\label{ch9:st-setting}
There exists a large equipped linear world carrying a theta line. In any large linear world $L$, every theta line $\Theta$ admits an absolute cover by a flow. For every cover $M$ of $\Theta$ by a flow $Z$ the following hold.
\begin{enumerate}
\item If $L$ is equipped, $M$ admits an infinite place (Definition~\ref{ch8:def-infinite-place}).
\item If $Z$ is Lie, then for almost every prime $p$ there is a cover point $x$ of $M$ (Definition~\ref{ch6:def-point}) such that $\Per(x)$ has length $\log p$ and $\Per(x)\cap\ker\pos=\{1\}$.
\item For every prime $p$ there is a Frobenius element of $M$ at $p$.
\end{enumerate}
For every large equipped $L$, theta line $\Theta$, absolute cover $N$ of $\Theta$ with infinite place $\iota$, and number field $F$, there exists a label group of $N$ for $F$ (Definition~\ref{ch6:def-labels}). For each such label group $\Lambda=(H,\cls)$, Frobenius labels exist at almost all finite places. For every integer $d\ge0$ and every continuous homomorphism $\rho:H\to U(d)$ there is a system $\alpha$ over $F$ such that $\rho$ has eigenvalues $\alpha$ in the sense of Definition~\ref{ch8:def-weight}.
\end{sourcethm}
\leanref{FiniteCoverTheory.Main.setting}

\begin{sourcesketch}
The source assembles the statement from six components, each a theorem of its foundational layer on finite covers.
(a) \emph{World.} A large equipped linear world carrying a theta line exists.
(b) \emph{Closure.} Every theta line in a large world has an absolute cover by a flow. The source's construction goes through countably many finite covers.
(c) \emph{Frobenius elements.} For every cover in a large world and every prime $p$ there is a Frobenius element at~$p$. When the flow is Lie, all but finitely many primes are good, with a point of the cover over $p$ carrying the Frobenius element.
(d) \emph{Stages.} An absolute cover extends to a \emph{stage}: a ground, Frobenius choices, and an extension by the flow that is Galois-closed over the field of the theta line.
(e) \emph{Infinite place.} The source's converse theory of finite covers provides an infinite place of the stage. For an equipped world it descends first to the absolute cover and then to the given cover by restriction.
(f) \emph{Labels.} For a number field $F$, choose a subfield $k\subset\Qb$ isomorphic to $F$. The labels that the stage attaches to $k$ give a label group of the cover for $F$. Frobenius labels exist at almost all places. The source also shows that every continuous unitary representation of the label group has eigenvalues at almost all places.
\end{sourcesketch}
\leanref{FiniteCoverTheory.Join.setting}

For integers $n,a\ge0$ and a system $\alpha$ over $F$ we write $A(\alpha,n,a)$ for the following condition: there is a unitary real isobaric sum of rank $n$ over $F$ with Satake parameters $\alpha_v$ at almost all $v$, whose infinitesimal character at every embedding $F\to\C$ exists and has all entries in $\{h-a/2:h\in\Z,\ 0\le h\le a\}$. Put $Q_v(X)=\prod_{z\in\alpha_v}(X-q_v^{a/2}z)$. The notions ``Weil of weight $a$'', ``$\ell$-adic'' and ``compatible of dimension $n$ and weight $a$'' are those of Definition~\ref{ch8:def-weight}; they involve arithmetic Frobenius.

The \emph{adelic transfer statements} below concern every model of the complex numbers, every model of the adeles of a number field and, for induction and base change, every embedding of number fields with such models. The inputs are the bounded cusp forms of positive rank with central character of Section~\ref{ch4:sec-weak}. They need not have Satake parameters almost everywhere. For each standard maximal parabolic, cuspidality here means that at each $g$ the function $u\mapsto\phi(ug)$ on its unipotent radical admits finite linear combinations of left translates, with coefficients summing to one, uniformly as small as desired. The output of each transfer is a real isobaric sum. For products its Satake multiset consists of the pairwise products wherever both input multisets exist. For base change it consists of the $f(w/v)$-th powers at every $w\mid v$ where the input at $v$ exists. For induction the Satake polynomial at $v$ is
\[
 \prod_{w\mid v}\prod_{z\in\alpha_w}(X^{f(w/v)}-z)
\]
outside a finite exceptional set, whenever the input multisets $\alpha_w$ exist at all $w\mid v$. Here $f(w/v)$ is the residue degree. The shifts in the sums act by continuous multiplicative functions from the positive reals to the positive reals.
\leanref{GeneralLinearForms.AdelicTransferComparison.Transfers}

\begin{sourcethm}[Weights match]\novel{}\label{ch9:st-weights}
Assume the adelic transfer statements. Let $F$ be a number field. For every large equipped world $L$, theta line $\Theta$, absolute cover $N$ and infinite place $\iota$ as in Source Theorem~\ref{ch9:st-setting}, fix any label group $\Lambda=(H,\cls)$ of $N$ for $F$. For every system $\alpha$ over $F$ and all integers $n,a\ge0$, there exists a continuous homomorphism $\rho:H\to U(n)$ of weight $a$ at $\iota$ with eigenvalues $\alpha$ if and only if $A(\alpha,n,a)$ holds.
\end{sourcethm}
\leanref{GeneralLinearForms.MainTheorems\_3.partial\_all\_number\_fields\_of\_transfers}

This is the weight clause of the source's theorem on covers over all number fields. Section~\ref{ch8:sec-weights} derives the same equivalence under the cover and weak transfer hypotheses of Theorem~\ref{ch8:thm-weights}. The argument identifies the archimedean components of label-group representations with infinitesimal characters through $\iota$. Here we use the formulation with adelic transfers. For their application below we take from the source the bounded-form version of the transfers. Theorem~\ref{ch4:thm-exact-transfers} is stated for cuspidal representations. In the source the finite-place product identity holds for arbitrary pairs of bounded cusp forms with central character. The temperedness hypothesis in the product clause concerns unitarity of the output and the identity at infinity. For induction the source discards the finitely many ramified places of the extension. Its comparison of adelic models identifies the translate condition with vanishing of the constant terms and transports the three Satake identities.
\leanref{ReciprocityAllWeights.exact, ReciprocityAllWeights.cusps, GeneralLinearForms.AdelicTransferComparison.equiv, ReciprocityAllWeights.transfers\_of\_exact}

\begin{theorem}[Weak reciprocity for systems of fixed weight]\label{ch9:st-common-cover}
Assume the adelic transfer statements, as in Source Theorem~\ref{ch9:st-weights}. Let $F$ be a number field, $n,a\ge0$ integers and $\alpha$ a system over $F$.
\begin{enumerate}[label=(\roman*)]
\item $A(\alpha,n,a)$ holds if and only if $\alpha$ is Weil of weight $a$ and compatible of dimension $n$ and weight $a$. Explicitly, the right side says: outside finitely many $v$, all roots of $Q_v$ are algebraic integers each of whose conjugates has absolute value $q_v^{a/2}$, and the coefficients lie in a fixed number field; and there are a number field $E\subset\C$ and polynomials $P_v\in E[X]$, equal to $Q_v$ for almost all $v$, such that for every prime $\ell$ and every embedding $j:E\to\Qlb$ there is a continuous representation of $G_F$ of dimension $n$ over $\Qlb$ which, outside a finite set depending on $\ell$ and $j$, is unramified with arithmetic Frobenius characteristic polynomial $j(P_v)$.
\item For every prime $\ell$, $A(\alpha,n,a)$ holds if and only if $\alpha$ is Weil of weight $a$ and $\ell$-adic of dimension $n$ and weight $a$.
\item If $A(\alpha,n,a)$ holds and $s$ is a field automorphism of $\C$, then the system
\[\beta_v=\{s(q_v^{a/2}z)/q_v^{a/2}:z\in\alpha_v\}\]
satisfies $A(\beta,n,a)$, and its polynomials are $s(Q_v)$.
\end{enumerate}
\end{theorem}
\leanref{GeneralLinearForms.Reciprocity.weak\_of\_result}

\noindent\emph{Depends on Source Theorems~\ref{ch9:st-setting}, \ref{ch9:st-weights}, \ref{ch8:st-finite-cover-reciprocity} and~\ref{ch8:st-one-prime}, all \novel.}

\begin{proof}
By Source Theorem~\ref{ch9:st-setting} choose $(L,\Theta,N,\iota)$ and a label group $\Lambda=(H,\cls)$ of $N$ for $F$. For $n,a\ge0$ let $C(n,a)$ be the set of systems $\alpha$ over $F$ such that some continuous $\rho:H\to U(n)$ of weight $a$ at $\iota$ has eigenvalues $\alpha$. By Source Theorem~\ref{ch9:st-weights}, $\alpha\in C(n,a)$ if and only if $A(\alpha,n,a)$. By Source Theorem~\ref{ch8:st-finite-cover-reciprocity}, $\alpha\in C(n,a)$ if and only if $\alpha$ is Weil of weight $a$ and compatible of dimension $n$ and weight $a$. Chaining the two equivalences gives~(i).

(ii) If $A(\alpha,n,a)$ holds, then by~(i) $\alpha$ is Weil and compatible, and the field $E$ and polynomials $P_v$ of compatibility serve in particular for~$\ell$. Conversely, if $\alpha$ is Weil of weight $a$ and $\ell$-adic, then $\alpha\in C(n,a)$ by Source Theorem~\ref{ch8:st-one-prime}, so $A(\alpha,n,a)$ holds.

(iii) Put $c_v=q_v^{a/2}>0$. The polynomial of $\beta$ at $v$ is $\prod_{z\in\alpha_v}(X-s(c_vz))$, which is $s(Q_v)$ because applying $s$ to coefficients is a ring homomorphism of $\C[X]$ fixing~$X$. By~(i), $\alpha$ is Weil with a field $E$ and compatible with data $(E',P_v)$. For almost all $v$ the coefficients of $s(Q_v)$ lie in the number field $s(E)$, and its roots are the $s(x)$ with $x$ a root of $Q_v$; such an $s(x)$ is a conjugate of $x$ over~$\Q$, hence an algebraic integer with the same conjugates. Thus $\beta$ is Weil of weight~$a$. For compatibility take the field $s(E')$ and the polynomials $s(P_v)$. An embedding $j':s(E')\to\Qlb$ gives the embedding $j=j'\circ s$ of $E'$, and the representation attached to $j$ has Frobenius polynomials $j(P_v)=j'(s(P_v))$. So $\beta$ is compatible of dimension $n$ and weight $a$, and $A(\beta,n,a)$ holds by~(i).
\end{proof}

The existence proof below uses the forward implication of~(ii), obtained by specialising~(i) to the chosen prime. The one-prime criterion enters only in the converse of~(ii).

\begin{theorem}[Galois representations attached to algebraic cusp forms]\label{ch9:thm-existence}
Let $f$ be a unitary cusp form on $\GL_n(\A_F)$, $n\ge1$, with Satake parameters almost everywhere, and let $x$ be a real number such that at each embedding $F\to\C$ the infinitesimal character of $f$ exists and every entry $z$ satisfies $z+x\in\Z$. Then for every prime $\ell$ and every isomorphism $\iota:\Qlb\to\C$ there are a number field $E$, an embedding $j:E\to\Qlb$, an integer $w\ge0$, a continuous representation $r:G_F\to\GL_n(\Qlb)$, a finite set $S$ of places, and monic polynomials $P_v\in E[X]$ of degree $n$ for the finite places $v\notin S$, such that at every such $v$:
\begin{enumerate}[label=(\alph*)]
\item $r$ is unramified at $v$ and the characteristic polynomial of geometric Frobenius is $j(P_v)$;
\item the coefficients of $P_v$ are algebraic integers, and under every complex embedding of $E$ all roots of $P_v$ have absolute value $q_v^{w/2}$;
\item the roots of $\iota j(P_v)$, divided by $q_v^{w/2}$, are the Satake parameters of $f$ at $v$, with multiplicity.
\end{enumerate}
In particular Input~\ref{ch10:input-existence} of Chapter~\ref{ch:10} holds.
\end{theorem}

No parity condition, semisimplicity or compatibility between different primes $\ell$ is asserted.

\noindent\emph{Depends on the forward implication of Theorem~\ref{ch9:st-common-cover}(ii), hence on Source Theorems~\ref{ch9:st-setting}, \ref{ch9:st-weights} and~\ref{ch8:st-finite-cover-reciprocity}, and on the adelic transfers for bounded forms described after Source Theorem~\ref{ch9:st-weights}. All of these carry \novel{} content.}

\begin{proof}
By Proposition~\ref{ch9:prop-half-integral} choose an integer $w\ge0$ with $w\equiv 2x\pmod 2$, large enough that every Harish-Chandra entry of $f$ lies in $\{h-w/2 : 0\le h\le w\}$. Let $\alpha_v$ be the unitary Satake multiset of $f$ wherever it is defined, and a multiset of $n$ ones elsewhere. The one-term isobaric sum consisting of $f$ witnesses $A(\alpha,n,w)$. Apply Theorem~\ref{ch9:st-common-cover}(ii) with $a=w$. This gives $E\subset\C$, polynomials $P_v$, and, for the embedding $j$ obtained by restricting $\iota^{-1}$ to $E$, a continuous representation $R$ of $G_F$. Let $S$ contain the places above $\ell$ and the finitely many exceptions in the Satake identification, in the Weil-number assertion, in the equality $P_v=Q_v$, and in the unramified Frobenius assertion for $R$. All statements below concern $v\notin S$.

Inside $\C$ we have $P_v=Q_v$, so $P_v$ is monic of degree $n$ with algebraic integer coefficients. For an embedding $e:E\to\C$, extending $e$ to the splitting field of $P_v$ shows that the roots of $e(P_v)$ are conjugates of roots of $Q_v$, hence have absolute value $q_v^{w/2}$. This proves~(b). Under $\iota j$ the inclusion $E\subset\C$ is recovered, which gives~(c).

Define $r(g)={}^tR(g^{-1})$. Inversion and transposition both reverse products and are continuous, so $r$ is a continuous representation, and it is trivial on inertia at $v$ because $R$ is. If $g$ is an arithmetic Frobenius element at $v$, then $r(g^{-1})={}^tR(g)$, whose characteristic polynomial is that of $R(g)$, namely $j(P_v)$. Thus geometric Frobenius has characteristic polynomial $j(P_v)$ under $r$, which is~(a).
\end{proof}

The passage to the contragredient in the last paragraph is only a change of convention: the source's covers produce arithmetic Frobenius polynomials, while Chapter~\ref{ch:10} is written with geometric Frobenius.
%%%% ---- end ch9/B1.tex ----

%%%% ---- begin ch9/B2.tex ----
\section{Two local lemmas}\label{ch9:sec-local}

Let $K$ be a nonarchimedean local field of characteristic zero with Weil group $W_K$ and residue cardinality $q$. Write $d:W_K\to\Z$ for the degree map, normalised so that geometric Frobenius elements have degree $1$, and $|g|=q^{-d(g)}$. A \emph{Weil--Deligne module} is a finite-dimensional complex representation $V$ of $W_K$ whose restriction to inertia has finite image, together with a nilpotent endomorphism $N$ satisfying $gNg^{-1}=|g|\,N$. It is \emph{Frobenius semisimple} if Frobenius elements act semisimply. A Frobenius-semisimple module is \emph{tempered} if it is a direct sum of strings
\[
B\otimes|\cdot|^{-h/2},\ B\otimes|\cdot|^{-h/2+1},\ \dots,\ B\otimes|\cdot|^{h/2}
\]
with $B$ a bounded Weil representation, $N$ carrying each term isomorphically onto the following one and killing the last. These are exactly the local parameters of tempered representations of $\GL_n(K)$ under the local Langlands correspondence \cite{HT01}.

The first lemma says that, against a tempered module, traces in positive degree and a one-sided bound on eigenvalues determine a Weil--Deligne module completely.

\begin{lemma}[Recovery of monodromy]\label{ch9:lem-monodromy}
Let $(V,N)$ and $(U,M)$ be Frobenius-semisimple Weil--Deligne modules with $U$ tempered. Suppose that $\operatorname{tr}(g\mid V)=\operatorname{tr}(g\mid U)$ for every $g\in W_K$ with $d(g)>0$, and that for one such $g$ and every $k\ge0$ the eigenvalues of $g$ on $\ker N^{k+1}$ have absolute value at most $q^{d(g)k/2}$. Then $(V,N)\cong(U,M)$.
\end{lemma}

\begin{proof}
Choose a geometric Frobenius $\Phi$. Some positive power $\Phi^a$ centralises the finite inertia images of both modules and acts diagonalisably and centrally. On each of its eigenspaces rescale $\Phi$ by an inverse $a$-th root of the eigenvalue, leaving inertia unchanged. The result factors through a finite quotient of $W_K$, so both Weil modules are completely reducible. For $x\in W_K$ compare traces at $x\Phi^{at}$ for all large consecutive integers $t$: Vandermonde inversion over the eigenvalues of $\Phi^a$ gives equality eigenspace by eigenspace. After the same rescaling on both sides these are modules for a finite group with the same character, hence isomorphic. So the underlying Weil modules are isomorphic.

Let $V_s$ be the sum of the eigenspaces of $\Phi^a$ of absolute value $q^{as/2}$, and define $U_s$ likewise. On $U$ the bounded factors have eigenvalues of absolute value one, so $s$ is an integer and the dimensions of the $U_s$, hence of the $V_s$, are symmetric under $s\mapsto -s$. The spaces $V_s$ are Weil-stable and $N$ lowers $s$ by two. On $V_s$ every eigenvalue of $g$ has absolute value $q^{d(g)s/2}$, since $g^a$ is $\Phi^{ad(g)}$ times a commuting inertia element of finite order. If $s>0$ and $N^s$ had a nonzero kernel on $V_s$, it would contain an eigenvector of $g$ contradicting the bound for $k=s-1$; therefore $N^s$ maps $V_s$ bijectively onto $V_{-s}$, by the symmetry of dimensions. The same bijections hold in $U$, by its string structure.

For $s\ge0$ put $P_s=\ker(N^{s+1}\mid V_s)$. Because $N^{s+2}$ identifies $V_{s+2}$ with $V_{-s-2}$, we have $V_s=P_s\oplus NV_{s+2}$, a decomposition into Weil-stable summands with the second isomorphic to $V_{s+2}\otimes|\cdot|$. By complete reducibility and cancellation of multiplicities, the primitive parts $P_s$ of the two modules are isomorphic for every $s$. Iterating gives decompositions in nonnegative degrees into powers of $N$ applied to primitive parts, and the bijections $N^s$ give the corresponding decompositions in negative degrees; each primitive part of degree $h$ generates exactly the terms $N^0,\dots,N^h$ applied to it. Extending the isomorphisms of primitive parts along these powers intertwines the Weil actions and the monodromy operators.
\end{proof}

The second lemma recovers individual traces from traces of sums of induced representations, twisted by arbitrary characters of finite order. Local class field theory provides, for every finite extension $D/K$, a continuous homomorphism $r_D:W_D\to D^\times$ carrying inertia onto the units, compatible with conjugation by $W_K$ and, via norms, with the inclusions of Weil groups (Proposition~\ref{ch2:prop-reciprocity-maps}).

\begin{lemma}[Descent of traces from twisted induction]\label{ch9:lem-descent}
Let $L_1,\dots,L_m$ be finite extensions of $K$ inside a fixed algebraic closure, with Weil groups $H_i\subset W_K$, and let $A_i,B_i$ be complex representations of $H_i$ whose restrictions to inertia have finite image. Suppose that for every tuple $(\chi_i)$ of continuous characters of finite order $\chi_i:L_i^\times\to\C^\times$ the traces of
\[
\bigoplus_i \operatorname{Ind}_{H_i}^{W_K}\big(A_i\otimes(\chi_i\circ r_{L_i})\big)\quad\text{and}\quad \bigoplus_i \operatorname{Ind}_{H_i}^{W_K}\big(B_i\otimes(\chi_i\circ r_{L_i})\big)
\]
agree at every element of positive degree. Then $\operatorname{tr}A_i$ and $\operatorname{tr}B_i$ agree at every element of positive degree of $H_i$, for each $i$.
\end{lemma}

\begin{proof}
Choose a finite Galois extension $D/K$ containing every $L_i$ and such that the inertia group of $D$ acts trivially on all the $A_i$ and $B_i$; this is possible because the kernels on inertia are open. Fix $g\in W_K$ of positive degree. In the coset model of induction, $g$ permutes the summands indexed by the cosets $xH_i$ and acts on a fixed summand through $x^{-1}gx$. Replacing $g$ by $gu$ with $u$ in the inertia group of $D$ preserves the fixed cosets and the untwisted traces on them, by normality.

On a fixed summand indexed by $(i,xH_i)$ the twist contributes $\chi_i$ evaluated at $r_{L_i}(x^{-1}gx)$ times the norm from $D$ to $L_i$ of $x^{-1}z$, where $z=r_D(u)$ ranges over all units of $D$. View these arguments as elements of $\prod_iL_i^\times$, with all other coordinates equal to one. We may choose $z$ so that all these elements are distinct. Indeed, the norms as functions of $z$ are products of distinct linear forms $\sigma$, for $\sigma\in\Gal(D/K)$ with $\sigma x$ fixing $L_i$; different cosets give disjoint sets of forms, and distinct automorphisms give non-proportional forms, so the relevant polynomial identities are nontrivial, and a nonzero polynomial cannot vanish identically on the open set of units.

At such a $u$ the hypothesis is a linear relation, valid for all tuples $(\chi_i)$, between evaluations at distinct elements of $\prod_iL_i^\times$. Characters of finite order separate the points of $\prod_iL_i^\times$, so these evaluations are distinct multiplicative functions of the tuple, hence linearly independent (Dedekind--Artin). Hence every fixed summand has the same trace on both sides. For $g\in H_i$ the identity coset gives the claim.
\end{proof}

\section{Local--global compatibility}\label{ch9:sec-compatibility}

We now prove Input~\ref{ch10:input-compatibility}. Matching of an $\ell$-adic representation $\rho$ with a cuspidal representation is in the sense of Definition~\ref{ch10:def-matching}. We use the following results of earlier chapters.
\begin{itemize}
\item The arithmetic twist, Theorem~\ref{ch5:thm-arithmetic-twist}: an irreducible geometric $\rho$ has a Tate twist $\rho\otimes\chi_\ell^{-m}$ whose geometric Frobenius polynomials are, almost everywhere, integral over one number field with all roots Weil numbers of a fixed weight.
\item Ramanujan at every place, Theorem~\ref{ch7:thm-ramanujan}, under Inputs A--E of Chapter~\ref{ch:7}: every unitary cuspidal representation of $\GL_n$ over a number field is tempered at every place.
\item Normalisation, Proposition~\ref{ch2:prop-normalisation}: the central character of a cuspidal representation has absolute value $|\cdot|^{nx}$ for a real $x$; twisting by $|\det|^{-x}$ gives a unitary cusp form; at spherical places the product of the normalised Satake parameters has absolute value $q_v^{-nx}$; local parameters respect real determinant twists; and sphericity is equivalent to trivial inertia and zero monodromy in the parameter.
\item Periods, Proposition~\ref{ch2:prop-geometric-wd}: a geometric representation has, at every finite place, a Weil--Deligne module, unique up to isomorphism; above $\ell$, crystallinity is equivalent to trivial Weil inertia and zero monodromy; at every $\ell$-adic embedding there is a unique multiset of exponents of a semilinear basis transforming by inverse cyclotomic powers; and integral cyclotomic twists preserve geometricity and act on the Weil--Deligne modules by the corresponding norm powers.
\item The three local comparisons of Chapter~\ref{ch:3}, which apply to an irreducible geometric $R$ whose Frobenius polynomials are almost everywhere integral over one number field with roots of absolute value $q_v^{t/2}$, and a unitary cuspidal $\pi$ whose normalised Satake parameters are those roots divided by $q_v^{t/2}$: equality of the traces of twisted, induced Weil parts in positive degree (Proposition~\ref{ch3:prop-induced-trace}); a one-sided bound on the Frobenius eigenvalues of the Weil--Deligne module of $R$ on the kernels of the powers of monodromy (Proposition~\ref{ch3:prop-local-weight}); and the aggregate infinity tests comparing labelled Hodge--Tate weights with archimedean exponents and the traces of complex conjugations (Proposition~\ref{ch3:prop-infinity-tests}).
\end{itemize}

\begin{theorem}[Local--global compatibility]\label{ch9:thm-compatibility}
Let $F$ be a number field, $\ell$ a prime and $\iota:\Qlb\to\C$ an isomorphism. Let $\rho$ be an irreducible geometric representation of $G_F$ of positive rank $n$ and $P$ an L-algebraic cuspidal representation of $\GL_n(\A_F)$ matching $\rho$. Then there is an integer $w$ such that $P\otimes|\det|^{w/2}$ is unitary and tempered at every place, and:
\begin{enumerate}[label=(\alph*)]
\item at every finite place, every Weil--Deligne representation attached to $\rho$, after Frobenius semisimplification and transport by $\iota$, is isomorphic to the local parameter of $P$, monodromy included;
\item $P_v$ is spherical if and only if $\rho$ is unramified at $v$ (for $v\nmid\ell$), respectively crystalline at $v$ (for $v\mid\ell$);
\item at every embedding of $\overline F$ into $\Qlb$, the unique multiset of exponents $b$ attached to $\rho$ gives the archimedean characters $(l,u)=(w-2b,-w/2)$ of $P$ at the embedding composed with $\iota$;
\item at every real place, $\iota$ of the trace of complex conjugation equals $i^w$ times the trace of the archimedean parameter of $P$ at the standard element of the real Weil group lifting complex conjugation.
\end{enumerate}
In particular Input~\ref{ch10:input-compatibility} of Chapter~\ref{ch:10} holds.
\end{theorem}

\noindent\emph{Depends on the arithmetic twist (Theorem~\ref{ch5:thm-arithmetic-twist}), Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq}, the exact transfers of Chapter~\ref{ch:4}\,\novel{}, Ramanujan at every place (Theorem~\ref{ch7:thm-every-place}, under Inputs A--E of Chapter~\ref{ch:7})\,\novel{}, and, through Chapter~\ref{ch:3}, on Source Theorems~\ref{ch3:st-matches-above}\,\novel{}, \ref{ch3:st-eigenvalue-bound}, \ref{ch8:st-complete-params}\,\novel{} and~\ref{ch6:st-compact-trace}\,\novel.}

\begin{proof}
\emph{Normalisation.} Apply Theorem~\ref{ch5:thm-arithmetic-twist} to $\rho$. It gives integers $m,t\ge0$ such that $R=\rho\otimes\chi_\ell^{-m}$ has geometric Frobenius polynomials almost everywhere integral over one number field with roots of absolute value $q_v^{t/2}$. Put $w=t-2m$. Twisting by a character preserves irreducibility, since every matrix changes by a scalar, and Proposition~\ref{ch2:prop-geometric-wd} shows that $R$ is geometric. Geometric Frobenius acts on $\chi_\ell$ away from $\ell$ by $q_v^{-1}$, so by the definition of matching the Satake parameters of $P$ have absolute value $q_v^{w/2}$ almost everywhere. By Proposition~\ref{ch2:prop-normalisation} the central character of $P$ has absolute value $|\cdot|^{nx}$ for a real $x$, and the product formula for Satake parameters forces $x=-w/2$, because $n>0$ and $q_v>1$. Thus $\pi=P\otimes|\det|^{w/2}$ is unitary, and it is tempered at every place by Theorem~\ref{ch7:thm-ramanujan}. Its normalised Satake parameters are the roots for $R$ divided by $q_v^{t/2}$. So $R$ and $\pi$ satisfy the common hypotheses of the three local comparisons.

\emph{Finite places.} Fix a rational prime $p$ and the places $v$ of $F$ above it, choosing embeddings into one algebraic closure of $\Q_p$. Proposition~\ref{ch3:prop-induced-trace} provides exactly the hypothesis of Lemma~\ref{ch9:lem-descent}, with $K=\Q_p$ and the completions $F_v$ as the fields $L_i$; hence the normalised Weil traces of $R$ and of $\pi$ agree in positive degree at each $v$. The twist by $|\cdot|^{t/2}$ in these normalisations turns the bound of Proposition~\ref{ch3:prop-local-weight} into the bound of Lemma~\ref{ch9:lem-monodromy}. Both modules are Frobenius semisimple by construction, and the automorphic one is tempered. Lemma~\ref{ch9:lem-monodromy} therefore identifies the two normalised Weil--Deligne modules completely. By Proposition~\ref{ch2:prop-geometric-wd} the Galois side is the Frobenius-semisimplified module of $\rho$, transported by $\iota$ and twisted by $|\cdot|^{t/2-m}$; twisting by a scalar commutes with Frobenius semisimplification. Cancelling the common twist with Proposition~\ref{ch2:prop-normalisation} proves~(a).

For~(b), Frobenius semisimplification does not change inertia or monodromy. Above $\ell$ apply Proposition~\ref{ch2:prop-geometric-wd} and Proposition~\ref{ch2:prop-normalisation}. Away from $\ell$ the inertia action of $\rho$ is the Weil inertia action corrected by the exponential of the tame coordinate times $N$. If the inertia action of $\rho$ is trivial, then on an open subgroup that kills Weil inertia the nilpotent logarithm of the tame correction vanishes for every element; since the $\ell$-adic tame coordinate has open image there, $N=0$, and then Weil inertia is trivial. The converse follows from the same formula. Together with~(a) and the criterion for sphericity in Proposition~\ref{ch2:prop-normalisation}, this proves~(b).

\emph{Hodge--Tate weights.} Let $D$ be the compositum inside $F$ of all its totally real and CM subfields. Proposition~\ref{ch3:prop-infinity-tests} says that the multiset $H_e$ of exponents of $R$ at an embedding $e$ depends only on $e|_D$, and that, over a fibre of $r$ extensions of a fixed embedding of $D$, the unions of the $j$-fold additive convolutions of the archimedean exponent multisets $L_e$ of $\pi$ agree with those of $t-2H_e$, for $j=1,2$. For a positive real variable $y$ put $f_e(y)=\sum_{l\in L_e}y^l$ and $h(y)=\sum_{a\in H_e}y^{t-2a}$, which is independent of $e$ in the fibre. The tests give $\sum_ef_e=rh$ and $\sum_ef_e^2=rh^2$, hence $\sum_e(f_e-h)^2=0$ pointwise, so $f_e=h$ for every $e$, and uniqueness of Laurent polynomials gives $L_e=t-2H_e$ as multisets. Any prescribed embedding may be included in the fibre. A basis vector of exponent $b$ for $\rho$ has exponent $b+m$ for $R$, with uniqueness by Proposition~\ref{ch2:prop-geometric-wd}; hence $l=t-2(b+m)=w-2b$, and the radial exponent for $P$ is $-w/2$ by Proposition~\ref{ch2:prop-normalisation}. This is~(c).

\emph{Complex conjugations.} Fix a real embedding and, by weak approximation, choose $a\in F$ negative there and positive at the other real embeddings. Subtracting the signed identity of Proposition~\ref{ch3:prop-infinity-tests} for $a$ from the same identity for $a=1$ and dividing by two isolates the chosen embedding. Complex conjugation on $R$ contributes $(-1)^m$ times its trace on $\rho$, and the norm twist is trivial on the real Weil lift. Since $(-1)^m i^t=i^{t-2m}=i^w$, statement~(d) follows.
\end{proof}

With Theorems~\ref{ch9:thm-existence} and~\ref{ch9:thm-compatibility}, the two inputs of Chapter~\ref{ch:10} that concern the passage from automorphic forms to Galois representations are established, subject to the results of the earlier chapters on which they depend.
%%%% ---- end ch9/B2.tex ----

\setcounter{chapter}{9}

%%%% ---- begin ch10/B1.tex ----
\chapter{Reciprocity in all weights}\label{ch:10}

This chapter assembles the global correspondence. On one side stand the semisimple representations of the absolute Galois group of a number field~$F$ with coefficients in $\Qlb$ that are continuous, unramified at almost all places and de Rham at the places above~$\ell$. On the other stand the isobaric automorphic representations of $\GL_n(\A_F)$ whose archimedean parameters are algebraic. The correspondence is characterised by a single condition at almost all places: the Satake parameters of the automorphic side are the eigenvalues of geometric Frobenius on the Galois side. Irreducible representations correspond to cuspidal ones. At every finite place the Weil--Deligne representation of the Galois side is Frobenius semisimple and is the local Langlands parameter of the automorphic side, monodromy included. At the places above~$\ell$ the Hodge--Tate weights are read off from the archimedean parameters, and at the real places the trace of complex conjugation is computed. No regularity condition is imposed on the weights.

\begin{statusbox}
\emph{Proved here:} the reduction of reciprocity to the inputs of Section~\ref{ch10:sec-inputs}, including uniqueness, passage to direct sums and transport to arbitrary number fields.
\emph{Used from earlier chapters:} cuspidal realisation (Input~\ref{ch10:input-cusp}, from Proposition~\ref{ch2:prop-normalisation}), exact transfers, the comparison of arithmetic and geometric representations, rational Frobenius semisimplicity, existence and local--global compatibility. Local--global compatibility uses Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq}.
\emph{Cited:} Chebotarev density, strong multiplicity one, Fontaine's period results, and the Langlands classification with Langlands' automorphy of induced subquotients, from which isobaric realisation (Input~\ref{ch10:input-isobaric}) is derived.
\end{statusbox}

The argument proceeds in four stages. First the conventions are fixed with some care: Frobenius normalisations, the algebraicity condition, the meaning of matching, and the de Rham condition with algebraically closed coefficients (Section~\ref{ch10:sec-conventions}). Secondly we prove the local and Galois-theoretic facts needed to manipulate matching pairs: Tate twists, direct sums, comparison of Weil--Deligne representations by characters, and uniqueness on both sides (Sections~\ref{ch10:sec-local} and~\ref{ch10:sec-uniqueness}). Thirdly we prove the irreducible--cuspidal correspondence, in both directions (Section~\ref{ch10:sec-irreducible}). Finally we pass to semisimple and isobaric objects, establish Frobenius semisimplicity by induction to the rational field, and transport everything from number fields inside a fixed algebraic closure of $\Q$ to an arbitrary number field (Section~\ref{ch10:sec-isobaric}).

\section{Conventions and the main theorem}\label{ch10:sec-conventions}

Throughout the chapter $F$ is a number field, $\ell$ a prime and $\Qlb$ an algebraic closure of $\Ql$. We write $G_F$ for the absolute Galois group of $F$ with respect to a chosen algebraic closure. We fix an abstract field isomorphism
\[
 \iota:\Qlb\xrightarrow{\ \sim\ }\C .
\]
No continuity is required of~$\iota$. For a finite place $v$ of $F$ we write $q_v$ for the cardinality of its residue field.

\subsection{Frobenius elements}

Let $v$ be a finite place of $F$ and $w$ a prime of $\overline F$ above it. An \emph{arithmetic Frobenius lift} at $w$ is an element $g$ of the decomposition group of $w$ that acts on the residue field of $w$ by $x\mapsto x^{q_v}$. Its inverse is a \emph{geometric} Frobenius lift. Two arithmetic lifts at $w$ differ by an element of inertia, and changing $w$ to another prime above $v$ conjugates the decomposition group, the inertia group and the residue action. Hence if a representation $\rho$ of $G_F$ is unramified at~$v$, all arithmetic lifts above $v$ have conjugate images, and the characteristic polynomial of $\rho(g^{-1})$ depends only on~$v$.

At every finite Galois level the decomposition group surjects onto the residue field Galois group \cite[Ch.~I, Prop.~9.4]{Neu99}. The closed conditions on $G_F$ of fixing the prime and inducing arithmetic Frobenius at these levels are finitely compatible by passage to a compositum. Compactness gives an arithmetic lift at~$w$.

\subsection{Families of local parameters}

A \emph{rank $n$ family} $\psi=(\psi_v)_v$ over $F$ consists of an $n$-dimensional complex Weil--Deligne representation $\psi_v$ of the Weil group of $F_v$ at every finite place $v$, and an $n$-dimensional complex representation of the Weil group of $\R$ or $\C$ at every embedding of $F$ into~$\C$. Two families are \emph{locally isomorphic} if their components are isomorphic at every place, monodromy included. On the subgroup $\C^\times$ of the archimedean Weil group the representations considered decompose as sums of characters
\begin{equation}\label{ch10:eq-arch-char}
 z\longmapsto\Bigl(\frac{z}{|z|}\Bigr)^{l}|z|^{2u},\qquad l\in\Z,\ u\in\C .
\end{equation}

Cuspidal automorphic representations of $\GL_m(\A_F)$, $m\ge1$, are taken with their local parameters in a fixed normalised local correspondence. It respects isomorphisms. At almost all finite places it gives the unramified parameter with trivial inertia, zero monodromy and geometric Frobenius eigenvalues equal to the normalised Satake parameters. The \emph{central exponent} of a cuspidal $\pi$ of rank $m$ is the real number $x$ for which the central character of $\pi$ has absolute value $|\cdot|^{mx}$.

\begin{definition}\label{ch10:def-isobaric}
A rank $n$ family $\psi$ is \emph{isobaric} if there are cuspidal automorphic representations $\pi_1,\dots,\pi_k$ of positive ranks summing to $n$, listed in nonincreasing order of their real central exponents (ties allowed), such that $\psi_v$ is the direct sum of the local parameters of the $\pi_j$ at every place~$v$, and the corresponding normalised parabolic induction has an irreducible automorphic quotient realising~$\psi$. Such a list is a \emph{cuspidal presentation} of $\psi$. The family is \emph{cuspidal} if it has a presentation with $k=1$. In rank zero the empty sum, with its trivial realisation, is the unique isobaric family. It is not cuspidal.
\end{definition}

\begin{definition}\label{ch10:def-algebraic}
An archimedean parameter whose restriction to $\C^\times$ decomposes into characters~\eqref{ch10:eq-arch-char} is \emph{L-algebraic} if $u+l/2\in\Z$ for every character occurring. A family is L-algebraic if all its archimedean components are.
\end{definition}

No half-sum of positive roots is added: this is the L-algebraic and not the C-algebraic normalisation. The name is justified by the following elementary observation.

\begin{lemma}\label{ch10:lem-algebraic}
The character~\eqref{ch10:eq-arch-char} of $\C^\times$, regarded as the real points of the torus $\mathrm{Res}_{\C/\R}\mathbb{G}_m$, is the restriction of an algebraic character of the complexified torus if and only if $u+l/2\in\Z$. A direct sum of archimedean parameters is L-algebraic if and only if each summand is.
\end{lemma}

\begin{proof}
The complexified torus has coordinates $z,\bar z$, and its algebraic characters are the monomials $z^a\bar z^b$ with $a,b\in\Z$. The restriction of $z^a\bar z^b$ to $\C^\times$ is~\eqref{ch10:eq-arch-char} with $l=a-b$ and $2u=a+b$, so $a=u+l/2$ and $b=a-l$, which proves the equivalence. The second assertion is clear, since the weight spaces of a direct sum are the sums of the weight spaces of the summands.
\end{proof}

\subsection{Matching}

\begin{definition}\label{ch10:def-matching}
Let $\rho:G_F\to\GL_n(\Qlb)$ be any homomorphism and $\psi$ a rank $n$ family. We say that $\rho$ and $\psi$ \emph{match} if there is a family of finite multisets $(b_v)$ of complex numbers with the following two properties.
\begin{enumerate}[label=(\alph*)]
\item For all but finitely many finite places $v$, the parameter $\psi_v$ has trivial inertia and zero monodromy, and its spectrum at every geometric Frobenius element of the Weil group (an element of geometric degree $1$ in the sense of Definition~\ref{ch2:def-degree}) is $b_v$.
\item For all but finitely many finite places $v$, for every prime above $v$ and every arithmetic Frobenius lift $g$ there, the roots of the characteristic polynomial of $\rho(g^{-1})$, transported by $\iota$ and counted with multiplicity, form the multiset $b_v$.
\end{enumerate}
\end{definition}

The source measures degree by the power of $x\mapsto x^{q_v}$ induced on the residue field, so that arithmetic Frobenius elements have degree~$1$ and the elements of~(a) are those of degree $-1$; this is the negative of the geometric degree of Definition~\ref{ch2:def-degree}. Two geometric Frobenius elements differ by inertia and so give the same matrix at an unramified place. Intersecting the two cofinite sets, we may reformulate the definition: \emph{outside a single finite set of places, $\psi_v$ is unramified and its geometric Frobenius spectrum equals the $\iota$-image of the spectrum of $\rho(g^{-1})$ for every arithmetic lift $g$ above~$v$.} If $\rho$ is unramified almost everywhere, the preliminary remarks show that one lift per good place suffices. No continuity of $\rho$ is used in combining the two conditions. In terms of Satake parameters, matching says that \emph{the normalised Satake multiset of the automorphic side equals the $\iota$-image of the geometric Frobenius spectrum of the Galois side at almost all places, with no further twist.}

\subsection{Geometric representations}

Let $V$ be a finite-dimensional $\Qlb$-vector space with a linear action of $G_F$. A \emph{finite coefficient model} of $V$ is a finite extension $E/\Ql$ inside $\Qlb$ and an $E$-form of $V$ stable under $G_F$. For a completion $K$ of $F$ above $\ell$, embedded in $\Qlb$, and a period ring $B$ with an action of $G_K$ (we use Fontaine's de Rham ring $\BdR$ and crystalline ring $\Bcris$), put
\[
 D_B(W)=(B\otimes_{\Ql}W)^{G_K}
\]
for a model $W$. Let $k$ be $K$ for $B=\BdR$ and the maximal unramified subfield of $K$ for $B=\Bcris$. The representation is \emph{de Rham} (respectively \emph{crystalline}) at $K$ if the multiplication map $B\otimes_kD_B(W)\to B\otimes_{\Ql}W$ is an isomorphism.

\begin{definition}\label{ch10:def-geometric}
A representation $V$ of $G_F$ over $\Qlb$ is \emph{geometric} if it is continuous with a finite coefficient model, unramified at all but finitely many finite places, and de Rham at every place above~$\ell$.
\end{definition}

The condition does not depend on the model. Extending the coefficient field $E$ to a finite extension $E'$ replaces the comparison map, in an $E$-basis of $E'$, by finitely many copies of itself, so the condition is preserved and reflected. Two models of the same representation become isomorphic after adjoining the finitely many entries of an intertwining isomorphism.

For a geometric $V$ and an embedding $\tau$ of $F$ into $\Qlb$, the \emph{labelled weights} at $\tau$ are the indices of the filtration on the $\tau$-component of $D_{\mathrm{dR}}$, counted with the dimensions of the graded pieces.

\begin{proposition}\label{ch10:prop-geometric-sums}
Let $V=\bigoplus_jV_j$ be a finite direct sum of $G_F$-invariant subspaces. Then $V$ is geometric if and only if every $V_j$ is geometric. In that case the labelled weights of $V$ at every embedding are the multiset union of those of the summands, and $V$ is crystalline at a given place above $\ell$ if and only if every $V_j$ is. Consequently the semisimple geometric representations are exactly the finite direct sums of irreducible geometric representations, the empty sum included.
\end{proposition}

\begin{proof}
Continuity and triviality on inertia can be checked block by block. For the de Rham condition take finite models on the side assumed geometric, with a common coefficient field $E$ large enough to define the decomposition and to contain the images of the completions of $F$ above~$\ell$ (by the remark above this is harmless). The comparison map for $V$ is then the direct sum of the comparison maps for the $V_j$, compatibly with the filtrations and with the factors of $K\otimes_{\Ql}E$ indexed by the embeddings $K\to E$. Hence the labelled weights add. The same direct sum argument for $\Bcris$ gives the crystalline assertion. The last assertion follows by applying the first part to the decomposition into irreducibles over the group algebra \cite[Def.~3.1.1 and Prop.~3.1.4]{EGH11}.
\end{proof}

\subsection{Algebraically closed coefficients}

The comparison map is defined with finite coefficients. Since our representations have coefficients in $\Qlb$, we record that a finite model always exists and that the de Rham condition may be tested directly over $\Qlb$. We use two standard facts about Fontaine's field $\BdR$, the fraction field of the completion of $W(R)[1/p]$ along the kernel of $\theta$; they are part of the inputs listed in Section~\ref{ch10:sec-inputs}. First, for every finite extension $K$ of $\Q_p$ inside $\overline{\Q}_p$, the field of $G_K$-invariants of $\BdR$ is $K$ (Input~\ref{ch10:input-fixed}). Secondly, $\BdR$ contains an invertible element $t$ with $g(t)=\chi_\ell(g)t$ for all $g$, where $\chi_\ell$ is the cyclotomic character (Input~\ref{ch10:input-period}).

\begin{proposition}\label{ch10:prop-closed-coefficients}
Let $\rho:G_F\to\GL_n(\Qlb)$ be continuous. Then the matrices of $\rho$ lie in $\GL_n(E)$ for a single finite extension $E$ of $\Ql$. Assume Input~\ref{ch10:input-fixed}. For each embedding $e$ of $\overline F$ into $\Qlb$ let $K$ be the closure of $e(F)$, and let $G_K$ act on $\BdR\otimes_{\Ql}\Qlb^{\,n}$ by its natural action on $\BdR$ and by $\rho$ restricted through $e$ on $\Qlb^{\,n}$, with trivial action on coefficients. Then $\rho$ is geometric if and only if
\begin{enumerate}[label=(\roman*)]
\item only finitely many primes of $F$ have a prime above them with nontrivial inertia image, and
\item for every $e$ the $G_K$-fixed tensors span $\BdR\otimes_{\Ql}\Qlb^{\,n}$ over $\BdR$.
\end{enumerate}
\end{proposition}

\begin{proof}
The image $H$ of $\rho$ is compact, and $\Qlb$ has only countably many finite subextensions of~$\Ql$ (Krasner's lemma). By the Baire category theorem one of the closed subgroups $H\cap\GL_n(E_0)$ has finite index in $H$, and adjoining the entries of coset representatives to $E_0$ gives~$E$.

Primes of $\overline F$ above a given prime of $F$ are conjugate, so (i) is exactly unramifiedness almost everywhere. The embeddings $e$ induce all places above~$\ell$, and two embeddings inducing the same place differ by a local automorphism over $\Ql$ and a change of global embedding; these transport $\BdR$ by its Galois action and conjugate the matrices. Hence condition~(ii) depends only on the places.

Choose an $E$-basis of $\Qlb$. The tensor module is then a direct sum of copies of $\BdR\otimes_{\Ql}E^n$ with the diagonal action, since all matrices have entries in~$E$. Invariants commute with this direct sum, and the span of the invariants is full if and only if it is full in one copy. In that finite-dimensional $\BdR$-space, $K$-linearly independent fixed vectors are $\BdR$-linearly independent, by Artin's lemma, since the fixed field of $\BdR$ is $K$ (Input~\ref{ch10:input-fixed}). Hence spanning is exactly bijectivity of the comparison map $\BdR\otimes_KD_{\mathrm{dR}}\to\BdR\otimes_{\Ql}E^n$, as required.
\end{proof}

The natural action of $G_K$ on $\BdR$ used in the proposition is uniquely determined by its action on the Witt vectors and preservation of the first filtration ideal (Theorem~\ref{ch2:thm-lift}). Thus quantifying over all such lifts in the de Rham condition gives the usual condition.

\subsection{The main theorem}

We can now state the theorem that the rest of the chapter proves from the inputs of Section~\ref{ch10:sec-inputs}.

\begin{theorem}[Reciprocity in all weights]\label{ch10:thm-main}
Assume all the inputs of Section~\ref{ch10:sec-inputs}. Let $F$ be any number field, $\ell$ any prime, $\iota:\Qlb\to\C$ a field isomorphism and $n\ge0$.
\begin{enumerate}[label=(\arabic*)]
\item Every L-algebraic isobaric family of rank $n$ over $F$ matches a semisimple geometric representation $G_F\to\GL_n(\Qlb)$, and every semisimple geometric representation matches an isobaric family. Matching is a bijection between isomorphism classes of semisimple geometric representations and L-algebraic isobaric families up to local isomorphism.
\item Given any homomorphism matching an isobaric family, a second isobaric family matches it if and only if it is locally isomorphic to the first. Given a continuous semisimple representation matching an isobaric family, a second continuous semisimple representation matches that family if and only if it is conjugate to the first.
\item In a matching pair $(\rho,\psi)$ with $\rho$ semisimple geometric, the family $\psi$ is L-algebraic, and $\rho$ is irreducible if and only if $\psi$ is cuspidal.
\item Let $(\rho,\psi)$ be such a pair and $\pi_1,\dots,\pi_k$ a cuspidal presentation of~$\psi$. Then $\rho$ is the direct sum of irreducible representations $\rho_1,\dots,\rho_k$ with $\rho_j$ matching $\pi_j$. For each $j$ there is an integer $w_j$ such that $\pi_j\otimes|\det|^{w_j/2}$ is unitary and tempered at every place, and:
 \begin{enumerate}[label=(\alph*)]
 \item at every finite place $v$, the Weil--Deligne representations of the $\rho_j$ and of $\rho$ exist, are Frobenius semisimple and, after $\iota$, are isomorphic, monodromy included, to the local parameters of $\pi_j$ and of $\psi$ at~$v$;
 \item $\pi_{j,v}$ is spherical if and only if $\rho_j$ is unramified at $v$ (for $v\nmid\ell$) or crystalline at $v$ (for $v\mid\ell$);
 \item at each embedding $\tau:F\to\Qlb$ the labelled weights of $\rho_j$ form a multiset $\{b\}$ such that the restriction to $\C^\times$ of the archimedean parameter of $\pi_j$ at $\iota\circ\tau$ consists of the characters~\eqref{ch10:eq-arch-char} with $(l,u)=(w_j-2b,-w_j/2)$; the weights of $\rho$ are the union over $j$;
 \item at each real place, $\iota$ of the trace of complex conjugation under $\rho$ equals $\sum_j i^{w_j}\operatorname{tr}(\psi_{j,\infty}(j_\R))$, where $\psi_{j,\infty}$ is the parameter of $\pi_j$ at that place and $j_\R$ is the standard element of the real Weil group lifting complex conjugation.
 \end{enumerate}
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on the Source Theorems listed under Theorems~\ref{ch4:thm-exact-transfers}, \ref{ch5:thm-de-rham}, \ref{ch5:thm-arithmetic-twist}, \ref{ch5:thm-descent}, \ref{ch5:thm-frobenius-ss-Q}, \ref{ch9:thm-existence} and~\ref{ch9:thm-compatibility}. Each list includes \novel{} results. Theorem~\ref{ch9:thm-compatibility} is proved under Hypotheses~\ref{ch3:hyp-rtc}, \ref{ch3:hyp-angles} and~\ref{ch3:hyp-wq}, Input~\ref{ch10:input-cusp} is Proposition~\ref{ch2:prop-normalisation}(a),~(e), and Input~\ref{ch10:input-isobaric} is derived from published results after its statement.}

The labelled weights in~(c) are described in the proof through the unique multiset of exponents $b$ such that, over the completed algebraic closure and on an open subgroup of the local Galois group, there is a semilinear basis transforming by the powers $\chi_\ell^{-b}$. This is the Hodge--Tate decomposition of a de Rham representation.
%%%% ---- end ch10/B1.tex ----

%%%% ---- begin ch10/B2.tex ----
\section{The inputs}\label{ch10:sec-inputs}

We now list the results on which the chapter depends. Each is stated in the exact form in which it is used. Inputs \ref{ch10:input-density}, \ref{ch10:input-uniqueness}, \ref{ch10:input-fixed} and \ref{ch10:input-period} are classical and are quoted from the literature. Inputs \ref{ch10:input-cusp} and \ref{ch10:input-isobaric} are global realisation statements; the first is proved in Chapter~\ref{ch:2} and the second follows from published results, as explained after each statement. Their local normalisations are those of Section~\ref{ch2:sec-llc}. The remaining inputs are treated in Chapters~\ref{ch:4}, \ref{ch:5} and~\ref{ch:9}, under the assumptions specified there. Throughout, $q_v$ denotes the residue cardinality at a finite place~$v$, Satake parameters are normalised, and $\chi_\ell$ is the $\ell$-adic cyclotomic character.

\subsection*{Inputs on transfer and on the passage between Galois and automorphic data}

\begin{numberedinput}{(exact transfers; Chapter~\ref{ch:4})}\label{ch10:input-transfers}
Let $K/F$ be a finite extension of number fields. Every unitary cuspidal representation of $\GL_n(\A_K)$ admits an isobaric sum of unitary cuspidal representations over $F$ whose parameter at every finite and every real place of $F$ is the direct sum, over the places of $K$ above it, of the induced local parameters (Weil--Deligne parameters at finite places, Weil parameters at real places). Moreover, for unitary cusp forms of any positive rank $n$ the following transfers exist, as sums of unitary cusp forms with zero real shifts.
\begin{enumerate}[label=(\alph*)]
\item \emph{Induction} from $K$ to $F$ has rank $n[K:F]$. At each finite $v$ unramified in $K$ at which Satake data exist at every $w\mid v$, its Satake multiset is the union over $w\mid v$ of all the $f(w/v)$-th roots of each Satake parameter at~$w$. At each embedding of $F$ its infinitesimal character is the union of the infinitesimal characters over the extending embeddings of~$K$.
\item \emph{Base change} from $F$ to $K$ has rank $n$. It raises Satake parameters to the power of the residue degree at each place above, wherever they are given, and pulls back infinitesimal characters by restriction of embeddings.
\item \emph{Tensor product}: over every $F$, two forms of ranks $n$ and $m$, the first with Satake parameters of modulus one almost everywhere, admit a rank $nm$ tensor transfer whose Satake parameters are the pairwise products, and whose infinitesimal characters are the pairwise sums, wherever both data exist.
\end{enumerate}
All data are counted with multiplicity.
\end{numberedinput}

\begin{numberedinput}{(Galois representations attached to algebraic cusp forms; Chapter~\ref{ch:9})}\label{ch10:input-existence}
Let $F$ be a number field and $f$ a unitary cusp form on $\GL_n(\A_F)$, $n\ge1$, with Satake parameters almost everywhere. Let $x$ be a real number such that at each embedding $F\to\C$ the infinitesimal character of $f$ exists and every entry $z$ satisfies $z+x\in\Z$. Then for every prime $\ell$ and every isomorphism $\iota:\Qlb\to\C$ there exist a number field $E$, an embedding $j:E\to\Qlb$, an integer $w\ge0$, a continuous representation $r:G_F\to\GL_n(\Qlb)$, a finite set $S$ of places, and monic polynomials $P_v\in E[X]$ of degree $n$ for finite $v\notin S$, with the following properties. At every finite $v\notin S$ the representation $r$ is unramified and the characteristic polynomial of geometric Frobenius is $j(P_v)$. The coefficients of $P_v$ are algebraic integers, and under every complex embedding of $E$ all roots of $P_v$ have absolute value $q_v^{w/2}$. The roots of $\iota j(P_v)$ divided by $q_v^{w/2}$ are the Satake parameters of $f$ at $v$, with multiplicity.
\end{numberedinput}

No parity condition, semisimplicity or compatibility between different $\ell$ is asserted.

\begin{numberedinput}{(arithmetic representations are de Rham; Chapter~\ref{ch:5})}\label{ch10:input-periods}
Let $F,E$ be number fields, $\ell$ a prime, $j:E\to\Qlb$ an embedding, $w,n\ge0$ integers and $r:G_F\to\GL_n(\Qlb)$ a continuous semisimple representation. Suppose that outside a finite set of finite places $v$ the representation $r$ is unramified and the characteristic polynomial of geometric Frobenius is $j(P_v)$, for a polynomial $P_v$ over $E$ with algebraic integer coefficients all of whose roots have absolute value $q_v^{w/2}$ under every complex embedding of~$E$. Then $r$ is de Rham at every place above~$\ell$.
\end{numberedinput}

\begin{numberedinput}{(arithmetic twist; Chapter~\ref{ch:5})}\label{ch10:input-twist}
Let $F$ be a number field, $\ell$ a prime and $\rho:G_F\to\GL_n(\Qlb)$ an irreducible geometric representation with $n\ge1$. Then there exist integers $m,w\ge0$, a number field $E$ and an embedding $j:E\to\Qlb$ such that $r=\rho\otimes\chi_\ell^{-m}$ is unramified outside a finite set, and outside it the characteristic polynomials of geometric Frobenius are $j(P_v)$ for monic $P_v\in\cO_E[X]$ all of whose roots have absolute value $q_v^{w/2}$ under every complex embedding of~$E$.
\end{numberedinput}

\begin{numberedinput}{(arithmetic descent; Chapter~\ref{ch:5}, given \ref{ch10:input-transfers})}\label{ch10:input-descent}
Let $F$ be a number field, $\ell$ a prime, $\iota:\Qlb\to\C$ an isomorphism, $n\ge1$ and $w\ge0$ integers, and $r:G_F\to\GL_n(\Qlb)$ a continuous irreducible representation, de Rham above~$\ell$. Suppose that for some number field $E$ and embedding $j:E\to\Qlb$, outside a finite set, $r$ is unramified with geometric Frobenius polynomials $j(P_v)$, where $P_v$ is monic over $\cO_E$ and all its roots have absolute value $q_v^{w/2}$ under every complex embedding of~$E$. Then there is a unitary cuspidal representation $\pi$ of some positive rank over $F$ whose Satake multisets are, almost everywhere, the roots of $\iota j(P_v)$ divided by $q_v^{w/2}$, and whose infinitesimal character at every embedding $F\to\C$ has every entry of the form $w/2-a$ with $a$ an integer, $0\le a\le w$.
\end{numberedinput}

\begin{numberedinput}{(Frobenius semisimplicity over $\Q$; Chapter~\ref{ch:5})}\label{ch10:input-semisimple}
For every prime $\ell$ and every irreducible geometric representation of $G_\Q$ over $\Qlb$, the attached Weil--Deligne representation exists at every prime $p$ (potential semistability at~$\ell$), and some arithmetic Frobenius lift acts diagonalisably in its Weil action, before any Frobenius semisimplification.
\end{numberedinput}

The input is needed only over the rational field: Proposition~\ref{ch10:prop-frobenius-ss} below deduces the statement over every number field by induction.

\begin{numberedinput}{(local--global compatibility; Chapter~\ref{ch:9})}\label{ch10:input-compatibility}
Let $F$ be a number field, $\ell$ a prime and $\iota:\Qlb\to\C$ an isomorphism. Let an irreducible geometric representation $\rho$ of $G_F$ of positive rank and an L-algebraic cuspidal representation $\pi$ match. Then there is an integer $w$ such that $\pi\otimes|\det|^{w/2}$ is unitary and tempered at every place, and:
\begin{enumerate}[label=(\alph*)]
\item at every finite place every Weil--Deligne representation attached to $\rho$, after Frobenius semisimplification and transport by $\iota$, is isomorphic to the local parameter of $\pi$, monodromy included;
\item $\pi_v$ is spherical if and only if $\rho$ is unramified at $v$ (for $v\nmid\ell$) or crystalline at $v$ (for $v\mid\ell$);
\item at every embedding of $\overline F$ into $\Qlb$, the unique multiset of exponents $b$ for which there is a semilinear basis over the completed algebraic closure, on an open subgroup of the local Galois group, transforming by $\chi_\ell^{-b}$, gives the characters $(l,u)=(w-2b,-w/2)$ of the archimedean parameter of $\pi$ at the embedding composed with~$\iota$;
\item at every real place, $\iota$ of the trace of complex conjugation equals $i^w$ times the trace of the archimedean parameter at the standard element $j_\R$ of the real Weil group lifting complex conjugation.
\end{enumerate}
\end{numberedinput}

\subsection*{Inputs from the classification of automorphic representations}

\begin{numberedinput}{(isobaric strong multiplicity one)}\label{ch10:input-uniqueness}
Let $F$ be a number field. Given two finite lists of cuspidal automorphic representations of general linear groups of positive rank over $\A_F$, with arbitrary real central exponents, if the multiset unions of their normalised Satake parameters agree at almost all finite places, then the lists agree up to permutation and isomorphism.
\end{numberedinput}

This is the theorem of Jacquet and Shalika \cite[Theorem~4.4]{JS81}, stated for cuspidal data on Levi subgroups in \cite[Chapter~3, (2.4)]{AC89}. Conjugacy of the data amounts to permuting the blocks and identifying the corresponding representations.

\begin{numberedinput}{(cuspidal realisation)}\label{ch10:input-cusp}
Let $F$ be a number field and $n\ge1$. Every cuspidal automorphic representation $P$ of $\GL_n(\A_F)$ is a twist $\pi\otimes|\det|^x$, with $x$ real, of a unitary cuspidal representation~$\pi$. There is a nonzero unitary cusp form $f$ in $\pi$ with the same infinitesimal character as $\pi$ at every embedding and the normalised Satake parameters of $\pi$ at almost every finite place. At such places $f$ is spherical, and its $i$-th elementary Hecke eigenvalue is $q_v^{i(n-i)/2}$ times the $i$-th elementary symmetric function of the Satake parameters, $1\le i\le n$.
\end{numberedinput}

This statement is Proposition~\ref{ch2:prop-normalisation}(a) and~(e), proved in Chapter~\ref{ch:2} from the rapid decrease of cusp forms \cite[I.2.18]{MW95} and the spherical calculation of Proposition~\ref{ch2:prop-spherical}.

\begin{numberedinput}{(isobaric realisation)}\label{ch10:input-isobaric}
Let $\pi_1,\dots,\pi_k$ be a nonempty finite list of cuspidal representations of positive ranks whose unitary twists are tempered at every place, in nonincreasing order of their real central exponents. Then the normalised parabolic induction has an irreducible automorphic quotient realising the direct sum of the local parameters at every place. At a finite place it is spherical exactly when the parameter has trivial inertia and zero monodromy, and its geometric Frobenius eigenvalues are then the normalised Satake parameters.
\end{numberedinput}

This statement follows from published results. Write $\pi_j=\tau_j\otimes|\det|^{x_j}$ with $\tau_j$ unitary, so that $x_1\ge\dots\ge x_k$ and every local component of $\tau_j$ is tempered. Since tempered representations of general linear groups are parabolically induced from square-integrable ones, at each place the normalised induction of $\pi_{1,v}\otimes\dots\otimes\pi_{k,v}$ is induced from essentially square-integrable representations with nonincreasing real exponents, and segments attached to blocks with equal exponents are not linked. By the Langlands classification \cite{Sil78,BZ77,Zel80}, and at the archimedean places \cite{Kna94}, it has a unique irreducible quotient $J_v$, and by the compatibility of the local correspondence with this classification (Section~\ref{ch2:sec-llc}) the parameter of $J_v$ is the direct sum of the parameters of the $\pi_{j,v}$. At almost all finite places all data are unramified, so $J_v$ is the spherical constituent by Proposition~\ref{ch2:prop-spherical}(b) and the injectivity of the correspondence. Hence the restricted tensor product of the $J_v$ is an irreducible quotient of the global induction, and it is automorphic by Langlands' theorem that every irreducible subquotient of a representation parabolically induced from a cuspidal representation of a Levi subgroup is automorphic \cite[Proposition~2]{Lan79}, whose notion of automorphic representation (an irreducible subquotient of the space of automorphic forms) is the one used here. The last sentence of the input is Proposition~\ref{ch2:prop-spherical}(b).

\subsection*{Classical inputs}

\begin{numberedinput}{(Chebotarev density)}\label{ch10:input-density}
For every finite Galois extension $L/F$ of number fields and every conjugacy class $C$ of $\Gal(L/F)$, infinitely many finite places of $F$ unramified in $L$ have arithmetic Frobenius class~$C$.
\end{numberedinput}

See \cite[Chapter~VII, Theorem~13.4]{Neu99}.

\begin{numberedinput}{(Fontaine)}\label{ch10:input-fixed}
For every prime $p$ and every finite extension $K$ of $\Q_p$ inside an algebraic closure $L$, the subfield of $\BdR$ fixed by $\Gal(L/K)$ is~$K$.
\end{numberedinput}

\begin{numberedinput}{(the cyclotomic period)}\label{ch10:input-period}
Fontaine's field $\BdR$ contains an invertible element $t$ with $g(t)=\chi_\ell(g)t$ for every $g$ in the absolute Galois group of~$\Ql$.
\end{numberedinput}

For both statements see \cite{Fon94}.

\begin{remark}\label{ch10:rem-brauer-nesbitt}
In Propositions~\ref{ch10:prop-wd-characters} and~\ref{ch10:prop-galois-unique} we use the Brauer--Nesbitt theorem for finite-dimensional semisimple representations over $\C$ or $\Qlb$. Equality of traces on the group extends by linearity to its group algebra. The characters of distinct irreducibles are linearly independent \cite[Thm.~3.6.2(i)]{EGH11}, so in characteristic zero the multiplicities agree and the representations are isomorphic.
\end{remark}
%%%% ---- end ch10/B2.tex ----

%%%% ---- begin ch10/B3.tex ----
\section{Twists, direct sums and local parameters}\label{ch10:sec-local}

This section collects the tools used to manipulate matching pairs: the effect of Tate twists, the behaviour of all local data under direct sums, and two facts about complex Weil--Deligne representations.

\subsection{Tate twists}

The Galois side is naturally normalised by arithmetic weights, and the automorphic side by unitarity. Twisting by powers of the cyclotomic character and of $|\det|$ passes between the two.

\begin{lemma}\label{ch10:lem-twist}
Assume Input~\ref{ch10:input-period}. Let $r:G_F\to\GL_n(\Qlb)$ be continuous and unramified almost everywhere, $n\ge1$, and let $\pi$ be a cuspidal representation of $\GL_n(\A_F)$. Suppose that, for some integer $w\ge0$, the normalised Satake multiset of $\pi$ at almost every $v$ is $q_v^{-w/2}$ times the $\iota$-image of the spectrum of $r(g_v^{-1})$, where $g_v$ is an arithmetic Frobenius lift. Then for every integer $m$ the representation $r\otimes\chi_\ell^m$ matches $\pi\otimes|\det|^{m-w/2}$. The Galois twist preserves and reflects geometricity and irreducibility, and the automorphic twist preserves cuspidality and translates every infinitesimal entry $u+l/2$ by $m-w/2$. If the spectral hypothesis is formulated instead with arithmetic Frobenius acting on a representation $s$, the same conclusions hold with $r=s^\vee$.
\end{lemma}

\begin{proof}
For the last assertion, in a dual basis $r(g)={}^ts(g^{-1})$. This is continuous, trivial on every inertia group killed by $s$, and $r(g_v^{-1})$ has the characteristic polynomial of $s(g_v)$, by transposition. No diagonalisability is needed.

Let $v\nmid\ell$. Then $\chi_\ell(g_v^{-1})=q_v^{-1}$, so twisting by $\chi_\ell^m$ multiplies the mapped spectrum by the rational number $q_v^{-m}$, which is fixed by~$\iota$.

On the automorphic side put $x=m-w/2$. Twisting by $|\det|^x$ multiplies every normalised Satake parameter by $q_v^{-x}$, since a uniformiser has norm $q_v^{-1}$. The total factor relative to the original mapped spectrum is $q_v^{-x-w/2}=q_v^{-m}$ on both sides, which gives matching. At infinity the twist restricts on $\C^\times$ to $|z|^{2x}$, translating $u$ by~$x$. Multiplication by $|\det|^x$ preserves automorphy and cuspidality and is invertible.

Scalar twisting preserves invariant subspaces and continuity, and can add ramification only above~$\ell$. At a place above $\ell$ it preserves the de Rham condition: multiplication by $t^m$ (Input~\ref{ch10:input-period}) identifies the period invariants of the twisted and original representations, and hence the two comparison maps.
\end{proof}

\subsection{Weil--Deligne representations under change of embedding}

Let $G$ be the absolute Galois group of a nonarchimedean local field with residue cardinality $q$, $I$ its inertia subgroup, $W$ the Weil group (the preimage of $\Z$ in the procyclic residue quotient) and $\Phi$ an arithmetic Frobenius element, of degree one for the degree $\deg$ measured by the power of $x\mapsto x^q$ on the residue field (the negative of the geometric degree of Definition~\ref{ch2:def-degree}). A complex Weil--Deligne representation is a pair $(r,N)$ with $r$ a finite-dimensional representation of $W$ that is continuous on $I$ with finite image, and $N$ nilpotent with $r(w)Nr(w)^{-1}=c^{\deg w}N$, where $c$ is $q$ or $q^{-1}$ according to convention.

\begin{lemma}\label{ch10:lem-wd-conjugation}
For every $g\in G$ the pair $(w\mapsto r(gwg^{-1}),N)$ is isomorphic to $(r,N)$. In particular, changing the extension of a fixed identification of local fields to their separable closures does not change the isomorphism class of a Weil--Deligne representation, monodromy included.
\end{lemma}

\begin{proof}
The kernel $H$ of $r$ on $I$ is closed in $G$ and normalised by $W$. It is therefore normalised by $G$, because $W$ is dense (it contains $I$ and maps onto the dense subgroup $\Z$) and the normaliser of a closed subgroup is closed. In $G/H$ the subgroup $I/H$ is finite. Conjugation gives a continuous map from $G$ to the finite group of automorphisms of $I/H$, and $g\mapsto g\Phi g^{-1}\Phi^{-1}$ modulo $H$ is continuous with values in the finite group $I/H$, since the residue quotient is abelian. By density choose $w_0\in W$ with the same values as $g$ under both maps. As $I$ and $\Phi$ generate $W$, conjugation by $g$ and by $w_0$ induce the same map on $W/H$. Thus $T=r(w_0)$ intertwines the two Weil actions but scales $N$ by $c^{a}$, where $a=\deg w_0$.

Choose $d\ge1$ such that $r(\Phi)^d$ centralises the finite inertia image, which is possible since that image has finitely many automorphisms. Then $r(\Phi)^d$ commutes with $r(W)$. Its generalised eigenspaces are $W$-stable, and $N$ maps the eigenspace of eigenvalue $\lambda$ into that of $c^d\lambda$, by the covariance relation; absent eigenspaces are zero. Since the eigenvalues are nonzero and $c^d$ has infinite order, choose one representative $\lambda_0$ in each orbit under multiplication by $c^d$ that meets the spectrum. On the eigenspace for $\lambda_0c^{dj}$ let $S$ act by $c^{-aj}$. Then $S$ is invertible, commutes with $r(W)$ and satisfies $SNS^{-1}=c^{-a}N$. Hence $TS$ intertwines both actions and preserves~$N$. Two extensions of a fixed identification of local fields differ by an element of $G$, which gives the second assertion.
\end{proof}

\subsection{Local parameters are determined by characters}

The following proposition reduces isomorphism of Weil--Deligne representations to a comparison of characters. It is the form in which local parameters are compared in the final section.

\begin{proposition}\label{ch10:prop-wd-characters}
At a finite place with residue cardinality $q$, write $\nu(w)=q^{\deg w}$. Let $(r,N)$ be a complex Weil--Deligne representation with open inertia kernel, $r(\Phi)$ diagonalisable and $N$ nilpotent with $r(w)Nr(w)^{-1}=\nu(w)N$. Put $K_j=\ker N\cap\im N^j$ for $j\ge0$. Then the difference of the traces of $W$ on $K_j$ and on $K_{j+1}$ is, in a unique way, a sum of characters $\chi\nu^s$, with $\chi$ the character of a bounded irreducible smooth representation of $W$ and $s$ real. (Smooth means open inertia kernel, and bounded means uniformly bounded matrix entries.) The multiset of triples $(\chi,j,s-j/2)$, over all $j$, is additive under direct sums, and two such pairs have the same multiset if and only if they are isomorphic, monodromy included. At archimedean places, equality of traces on the whole Weil group detects isomorphism of complex parameters that are diagonalisable on $\C^\times$.
\end{proposition}

\begin{proof}
Inertia has finite image, and $r(\Phi)$ is diagonalisable, so $r$ is completely reducible; and for each irreducible constituent there is a unique real $s$ such that its twist by $\nu^{-s}$ is bounded. For complete reducibility and the twist description see \cite[(4.1.3) and (2.2.1)]{Tat79}. With our arithmetic Frobenius convention, some power $r(\Phi)^d$ is central, and on an irreducible constituent it is a scalar $\lambda$, with $s=\log|\lambda|/(d\log q)$.

Applying Brauer--Nesbitt (Remark~\ref{ch10:rem-brauer-nesbitt}) to the stable quotient $K_j/K_{j+1}$, whose trace is the stated difference, gives the existence and uniqueness of the decomposition and of the bounded normalisation. Subtracting $j/2$ is reversible, and direct sums commute with kernels, images and these quotients.

Now choose a stable complement $D_j$ to $K_{j+1}$ in $K_j$. Inside the inverse image of $D_j$ under $N^j$ choose a stable complement $U_j$ to $\ker N^j$, possible by complete reducibility and covariance. Then $N^j$ maps $U_j$ bijectively onto $D_j$. A basis of each $U_j$ together with its successive images under $N$ up to level~$j$ is then a basis of $V$: applying a suitable power of $N$ to a linear relation leaves a relation among independent end vectors in $\bigoplus_jD_j$, and the total number of vectors is $\sum_j(j+1)\dim D_j=\sum_j\dim K_j=\dim V$. An isomorphism between the end modules lifts through the bijections $N^j$ to the starting spaces and extends along the chains by~$N$. It intertwines $W$, because at distance $h$ from the end the action transported to the end is $\nu^{-h}$ times the action at the end. Conversely every isomorphism preserves all the quotients $K_j/K_{j+1}$.

At infinity, representations of the Weil group that are diagonalisable on $\C^\times$ are semisimple, since $\C^\times$ has index at most two; so the same trace criterion applies.
\end{proof}

\subsection{Local data under direct sums}

\begin{proposition}\label{ch10:prop-local-sums}
Let $V_1,\dots,V_k$ be continuous $\ell$-adic representations of $G_F$ with finite coefficient models, and $V=\bigoplus_jV_j$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that at every finite place the Weil--Deligne representation of each $V_j$ exists (by potential semistability above~$\ell$), is Frobenius semisimple and, after $\iota$, is isomorphic to a given complex parameter $P_{j,v}$. Then the same holds for $V$ with the parameters $\bigoplus_jP_{j,v}$, monodromy included.
\item Suppose that at an embedding of $\overline F$ into $\Qlb$ each $V_j$ admits, after extension to the completed algebraic closure, a basis on which an open subgroup of the local Galois group acts semilinearly by inverse cyclotomic powers, with a unique multiset of integer exponents. Then $V$ admits such a basis, and its unique multiset of exponents is the union of those of the~$V_j$.
\item If, almost everywhere, each $V_j$ is unramified with geometric Frobenius spectrum carried by $\iota$ to the geometric Frobenius spectrum of an unramified parameter, then so is~$V$, for the direct sum of the parameters.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The Weil--Deligne module commutes with finite direct sums, monodromy included (Proposition~\ref{ch2:prop-wd}(ii); the finite coefficient models are those of Section~\ref{ch2:sec-wd}), and direct sums preserve diagonalisability of Frobenius.

(b) Take the concatenated basis and the intersection of the finitely many open subgroups. Compare it with any other such basis, on a further open subgroup. Let a new basis vector have exponent $a$, and project it to a block in which its coordinate at some old basis vector of exponent $b$ is nonzero. The projection is equivariant, so the projected vector still transforms by $\chi_\ell^{-a}$. Replacing the old vector by this projection in its block gives a basis, because the coordinate is nonzero, and uniqueness in that block forces $a=b$. Hence the change of basis respects the spans of the vectors of each exponent, and invertibility forces equal dimensions for each exponent.

(c) Away from the finitely many exceptional places, inertia acts trivially on both sides and characteristic polynomials multiply.
\end{proof}
%%%% ---- end ch10/B3.tex ----

%%%% ---- begin ch10/B4.tex ----
\section{Uniqueness on both sides}\label{ch10:sec-uniqueness}

A matching pair determines each side up to isomorphism. On the Galois side this is a consequence of the Chebotarev density theorem and the Brauer--Nesbitt theorem. On the automorphic side it is the strong multiplicity one theorem of Jacquet and Shalika.

\begin{proposition}\label{ch10:prop-galois-unique}
Assume Input~\ref{ch10:input-density}. Let $R$ and $S$ be continuous finite-dimensional semisimple representations of $G_F$ over $\Qlb$. Suppose that $R$ matches given complex multisets $b_v$ at almost all finite places, in the sense that for every prime above $v$ and every arithmetic Frobenius lift $g$ there the eigenvalues of $R(g^{-1})$, transported by $\iota$, form the multiset $b_v$. Then $S$ matches the same data if and only if $R$ and $S$ are isomorphic.
\end{proposition}

The data may be Satake multisets as they stand: no twist is involved.

\begin{proof}
One implication is clear. Conversely, discard the finite union of the exceptional sets. At the remaining places the traces of $R$ and $S$ agree on every geometric Frobenius lift. By Input~\ref{ch10:input-density} the conjugates of these lifts are dense in $G_F$, and the traces are continuous, so $\tr R=\tr S$ everywhere. Now apply the Brauer--Nesbitt theorem (Remark~\ref{ch10:rem-brauer-nesbitt}, \cite[Thm.~3.6.2(i)]{EGH11}).
\end{proof}

\begin{proposition}\label{ch10:prop-automorphic-unique}
Assume Input~\ref{ch10:input-uniqueness}. Let $\rho:G_F\to\GL_n(\Qlb)$ be a homomorphism that matches an isobaric family $\psi$. Then a second isobaric family matches $\rho$ if and only if it is locally isomorphic to $\psi$, and in that case the two cuspidal presentations agree, with multiplicity. Suppose moreover that every irreducible geometric representation of rank at most $n$ matches a cuspidal representation. If $\rho$ is semisimple and geometric, then the number of its simple summands, counted with multiplicity, equals the number of terms in any cuspidal presentation of $\psi$. In particular $\rho$ is irreducible if and only if $\psi$ is cuspidal.
\end{proposition}

\begin{proof}
For each $v$ choose a prime above $v$ and an arithmetic Frobenius lift there, as in Section~\ref{ch10:sec-conventions}; this construction does not use Input~\ref{ch10:input-density}. Outside the union of the exceptional sets, matching for both families evaluated at the single inverse lift gives identical multisets. By the definition of the local direct sum, these are the unions of the Satake multisets of the two cuspidal presentations. Input~\ref{ch10:input-uniqueness} identifies the presentations up to permutation and isomorphism, and hence the local parameters of the two families at every place. Conversely, locally isomorphic families have the same spectra and the same matching witnesses.

For the second assertion, decompose $\rho$ as a direct sum of simple representations. They are geometric by Proposition~\ref{ch10:prop-geometric-sums}. Choose a matching cuspidal representation for each. Outside finitely many places all these matchings hold at once. The characteristic polynomial of an inverse lift on the whole space is the product of the characteristic polynomials on the summands. The comparison just made therefore identifies the given presentation of $\psi$ with this new list of cuspidal representations, without any realisation theorem for the new list. A one-term presentation makes $\rho$ simple, and conversely a cuspidal realisation provides a one-term list to which the same argument applies. In rank zero both lists are empty and both conditions are false.
\end{proof}

\section{Irreducible reciprocity}\label{ch10:sec-irreducible}

In this section we prove that irreducible geometric representations correspond to L-algebraic cuspidal representations. The two directions use different inputs, and they meet in the uniqueness results of the previous section.

\subsection{From Galois representations to cusp forms}

\begin{proposition}\label{ch10:prop-galois-to-automorphic}
Assume Inputs \ref{ch10:input-transfers}, \ref{ch10:input-twist}, \ref{ch10:input-descent} and \ref{ch10:input-period}. Let $\rho:G_F\to\GL_n(\Qlb)$ be irreducible and geometric, $n\ge1$. Then $\rho$ matches an L-algebraic cuspidal representation of $\GL_n(\A_F)$.
\end{proposition}

\begin{proof}
Choose $m,w,E,j$ by Input~\ref{ch10:input-twist} and put $r=\rho\otimes\chi_\ell^{-m}$. Twisting by the nonzero scalars $\chi_\ell^{-m}$ preserves invariant subspaces and continuity. At each place above $\ell$ the comparison map for $r$ is identified with that for $\rho$ by multiplication by $t^{-m}$ on the period factor (Input~\ref{ch10:input-period}), since $G_K$ acts on $t^{-m}$ through $\chi_\ell^{-m}$. Hence $r$ is irreducible and de Rham above~$\ell$, and its Frobenius polynomials are exactly as required by Input~\ref{ch10:input-descent}. Applying Input~\ref{ch10:input-descent}, which is available under Input~\ref{ch10:input-transfers}, we obtain a unitary cuspidal representation $\pi$ of some positive rank.

At a good place the Satake multiset of $\pi$ has $n$ elements, because the characteristic polynomial has degree $n$ and scaling preserves multiplicities. Such places exist, since every rational prime has a prime above it and only finitely many places are excluded. Hence $\pi$ has rank~$n$. By Lemma~\ref{ch10:lem-twist} applied to $r$, the cuspidal representation $\pi\otimes|\det|^{m-w/2}$ matches $r\otimes\chi_\ell^m=\rho$. Its infinitesimal entries are $(w/2-a)+(m-w/2)=m-a$, with $a$ an integer, so it is L-algebraic by Lemma~\ref{ch10:lem-algebraic}.
\end{proof}

\subsection{From cusp forms to Galois representations}

\begin{proposition}\label{ch10:prop-automorphic-to-galois}
Assume Inputs \ref{ch10:input-transfers}--\ref{ch10:input-descent}, \ref{ch10:input-uniqueness}, \ref{ch10:input-cusp} and \ref{ch10:input-period}. Let $P$ be an L-algebraic cuspidal representation of $\GL_n(\A_F)$, $n\ge1$. Then $P$ matches an irreducible geometric representation $G_F\to\GL_n(\Qlb)$. More precisely, write $P=\pi\otimes|\det|^x$ as in Input~\ref{ch10:input-cusp}. Then for any $r$ and $w$ supplied by Input~\ref{ch10:input-existence}, the representation $r$ is irreducible and geometric, $m=x+w/2$ is an integer, and $r\otimes\chi_\ell^m$ matches~$P$.
\end{proposition}

\begin{proof}
Choose $\pi$, $x$ and $f$ by Input~\ref{ch10:input-cusp}. At each embedding the twist by $|\det|^x$ multiplies the archimedean characters by $|z|^{2x}$, so every infinitesimal entry $b$ of $\pi$ satisfies $b+x\in\Z$, by Lemma~\ref{ch10:lem-algebraic}. Hence Input~\ref{ch10:input-existence} applies to $f$, and gives $r$, $w$, $E$, $j$ and the polynomials $P_v$. The Satake multiset of $f$ agrees with that of $\pi$ almost everywhere: on the nonzero spherical vector each Hecke eigenvalue is uniquely determined, and the elementary symmetric functions recover the monic polynomial with those roots.

Let $R$ be the semisimplification of $r$, the direct sum of the simple factors of a composition series. It is continuous, unramified wherever $r$ is, semisimple, and has the same characteristic polynomials. Input~\ref{ch10:input-periods}, applied to $R$ with the same $E$, $j$, $w$ and polynomials, shows that $R$ is de Rham above $\ell$, so $R$ is geometric. By Proposition~\ref{ch10:prop-geometric-sums} each simple block is geometric.

By Proposition~\ref{ch10:prop-galois-to-automorphic} choose a matching L-algebraic cuspidal representation for each block. Outside the union of finitely many exceptional sets, the union of their Satake multisets is the mapped geometric Frobenius spectrum of $R$, hence of~$r$. By Input~\ref{ch10:input-existence} this equals the Satake multiset of $\pi$ multiplied by $q_v^{w/2}$, which is the Satake multiset of $\pi\otimes|\det|^{-w/2}$ by Lemma~\ref{ch10:lem-twist} with $m=0$. Apply Input~\ref{ch10:input-uniqueness} to the one-term list $\{\pi\otimes|\det|^{-w/2}\}$ and the list of the cuspidal representations attached to the blocks. There is exactly one block, so $r$ itself is irreducible and geometric.

At any embedding choose an infinitesimal entry $b$ of $\pi$, which is possible since $n\ge1$. The cuspidal representation attached to the single block is L-algebraic and isomorphic to $\pi\otimes|\det|^{-w/2}$, so $b-w/2$ is an integer; and $b+x$ is an integer. Hence their difference $m=x+w/2$ is an integer, with no parity assumption on~$w$. By Lemma~\ref{ch10:lem-twist}, $r\otimes\chi_\ell^m$ is irreducible and geometric and matches $\pi\otimes|\det|^{m-w/2}=\pi\otimes|\det|^x=P$.
\end{proof}

The parity of the weight is thus never assumed. It is forced by the archimedean parameters, once multiplicity one has shown that there is a single Galois constituent.

\subsection{The irreducible correspondence}

\begin{theorem}\label{ch10:thm-irreducible}
Assume Inputs \ref{ch10:input-transfers}--\ref{ch10:input-descent}, \ref{ch10:input-uniqueness}, \ref{ch10:input-cusp}, \ref{ch10:input-density} and \ref{ch10:input-period}. Let $n\ge1$. Matching is a bijection between isomorphism classes of irreducible geometric representations $G_F\to\GL_n(\Qlb)$ and isomorphism classes of L-algebraic cuspidal representations of $\GL_n(\A_F)$. Moreover, any continuous representation that matches the same cuspidal representation as an irreducible geometric representation is isomorphic to it.
\end{theorem}

\noindent\emph{Depends on the Source Theorems listed under Theorems~\ref{ch4:thm-exact-transfers}, \ref{ch5:thm-arithmetic-twist}, \ref{ch5:thm-descent}, \ref{ch5:thm-de-rham} and~\ref{ch9:thm-existence}.}

\begin{proof}
Matching passes to isomorphism classes, since conjugation preserves spectra and the local correspondence respects isomorphisms. Every Galois class has a partner by Proposition~\ref{ch10:prop-galois-to-automorphic}, and every cuspidal class has a partner by Proposition~\ref{ch10:prop-automorphic-to-galois}. If two cuspidal representations are partners of the same Galois class, Proposition~\ref{ch10:prop-automorphic-unique} applied to their one-term presentations identifies them.

Now let a continuous representation $\rho'$ match the same cusp as an irreducible geometric $\rho$. The semisimplification of $\rho'$ is continuous and has the same characteristic polynomials, so it matches the same data, and by Proposition~\ref{ch10:prop-galois-unique} it is isomorphic to $\rho$. In particular $\rho'$ has a single composition factor, which is $\rho'$ itself, and $\rho'\cong\rho$. This proves the strengthened uniqueness, and shows that matching is the graph of a bijection.
\end{proof}
%%%% ---- end ch10/B4.tex ----

%%%% ---- begin ch10/B5.tex ----
\section{Semisimple and isobaric reciprocity}\label{ch10:sec-isobaric}

We now pass from irreducible and cuspidal objects to semisimple and isobaric ones. Two further ingredients enter. Frobenius semisimplicity is deduced over an arbitrary number field from its rational case. The local--global compatibility of Input~\ref{ch10:input-compatibility} is then transported to direct sums.

\subsection{Frobenius semisimplicity by induction to the rationals}

\begin{proposition}\label{ch10:prop-frobenius-ss}
Assume Input~\ref{ch10:input-semisimple}. Let $F$ be a number field and $V$ a semisimple geometric representation of $G_F$. Then at every finite place the Weil--Deligne representation attached to $V$ exists, and every Weil element acts diagonalisably in its Weil action.
\end{proposition}

The statement concerns the original Weil action, without discarding a unipotent part or twisting.

\begin{proof}
Choose a common algebraic closure and regard $H=G_F$ as an open subgroup of $G=G_\Q$. Let $U=\Ind_H^GV$, the direct sum of copies of $V$ indexed by $G/H$, on which $g$ sends the copy at a representative $a$ to the copy at $b$ by the action of $b^{-1}ga$, whenever $gaH=bH$. It is continuous, with the same finite coefficient field, and the copy at the identity coset is stable under $H$ and isomorphic to~$V$. Outside the primes ramified in the normal closure of $F$ or lying below the ramification of $V$ it is unramified. Since $H$ has finite index in $G$ and the characteristic is zero, $U$ is semisimple, by Clifford theory and averaging.

The representation $U$ is de Rham at~$\ell$, because induction from an open subgroup preserves this property: at a decomposition group $D$ at $\ell$ the module $U$ splits over the $D$-orbits of cosets into inductions of the local representations of the completions of $F$, and Shapiro's lemma for the period invariants gives the dimension equality. By Proposition~\ref{ch10:prop-geometric-sums} the simple summands of $U$ are geometric.

Apply Input~\ref{ch10:input-semisimple} to these simple summands. The local constructions commute with direct sums, by the block calculations in the proof of Proposition~\ref{ch10:prop-local-sums}. In each block the inertia image is finite. A positive power of the specified Frobenius element centralises it, since conjugation permutes a finite group. Modulo the cyclic group generated by that power, the Weil image is finite, being generated by the finite normal inertia image with finite cyclic quotient. Thus each Weil matrix has a positive power that is diagonalisable, and it is then itself diagonalisable, being invertible in characteristic zero. This proves the assertion for~$U$.

Now fix a place $v$ of $F$ above $p$, with compatible local closures. Its local Weil group lies in the rational local Weil group, with degrees multiplied by the residue degree $f$, since the residue cardinality is $p^f$. Suppose $p\ne\ell$. In the rational Weil--Deligne construction, the original action of a Weil element $w$ differs from its Weil matrix $A$ by a factor $\exp(tN)$, with $t$ a scalar and $N$ the nilpotent monodromy, as one sees by writing $w$ as an inertia element times a power of the chosen lift. For nonzero degree, $ANA^{-1}=cN$ with $c$ a nontrivial integral power of~$p$. Hence $\exp(tN)A$ is conjugate to $A$ by $\exp(tN/(1-c))$. Thus the original action of each such $w$ on $U$ is diagonalisable, and so is its restriction to the identity copy for $w$ in the Weil group of $F_v$. Local existence there also follows directly: intersect the open subgroup of inertia acting by $\exp(tN)$ with the inertia group of $F_v$. The restricted tame coordinate has open image, since the subgroup has finite index, and taking the logarithm at a nonzero value shows that $N$ preserves the copy. The restricted tame coordinate uses the same compatible roots of unity, up to a nonzero scalar coming from the ramification index, which is absorbed into~$N$. This supplies the unipotent inertia formula that defines the local construction. Its corrected Weil action in nonzero degree is again conjugate to the original one by the same calculation, and the finite inertia image acts diagonalisably.

Finally suppose $p=\ell$. The potentially semistable module of $U$ does not change on restriction to the decomposition group of $F_v$: the union of semistable period invariants over finite local extensions can be taken over the cofinal family of extensions containing $F_v$, and a period basis over a finite extension remains one over a compositum. Potential semistability passes to the identity summand. In a trivialisation by invariant period vectors, the equivariant projection onto the summand has entries fixed by the group of the extension. Its image and kernel therefore have invariant bases, by diagonalising the idempotent over the fixed field, which is the maximal unramified subfield of that extension. Equivalently, the dimension bounds for the two summands are equalities, by additivity. The period module splits by the identity-copy projection, since invariants and unions respect finite direct sums. Its corrected Weil action restricts to the same operator, because the power of period Frobenius that cancels the action on unramified scalars uses the absolute residue degree times the local degree, which is unchanged under the multiplication of degrees just described. After extension of scalars it is an invariant summand of a diagonalisable action, hence diagonalisable. The zero representation satisfies the conclusions vacuously.
\end{proof}

\subsection{The semisimple correspondence}

We now fix an algebraic closure $\Omega$ of $\Q$ and first treat number fields contained in~$\Omega$.

\begin{theorem}\label{ch10:thm-isobaric}
Let $F\subset\Omega$ be a number field, $\ell$ a prime and $\iota:\Qlb\to\C$ an isomorphism. Assume Inputs \ref{ch10:input-density}, \ref{ch10:input-uniqueness} and \ref{ch10:input-isobaric}, and assume in all ranks the following statement, which we call (R).
\begin{quote}
\itshape (R) In positive rank, matching is a bijection between isomorphism classes of irreducible geometric representations and L-algebraic cuspidal representations. For every matching pair $(V_j,\pi_j)$ there is an integer $w_j$ such that $\pi_j\otimes|\det|^{w_j/2}$ is unitary and tempered at every place, and the local assertions (a)--(d) of Theorem~\ref{ch10:thm-main}\,(4) hold for $(V_j,\pi_j)$.
\end{quote}
Then in every rank, including zero, matching is a bijection between isomorphism classes of semisimple geometric representations and L-algebraic isobaric families up to local isomorphism. Irreducibility corresponds to cuspidality. For every matching pair and every cuspidal presentation of the family, the representation splits into the corresponding irreducible representations, with multiplicity. The local assertions (a)--(d) of Theorem~\ref{ch10:thm-main}\,(4) hold for the sum, with the labelled weights the union of those of the constituents and the real trace the sum of the constituent expressions.
\end{theorem}

\noindent\emph{Depends on no further Source Theorem once {\rm(R)} and the three stated inputs are granted.}

\begin{proof}
Let $V$ be semisimple and geometric. Split it into irreducibles by Proposition~\ref{ch10:prop-geometric-sums}, and apply (R) to each irreducible summand. The real central exponent of the cuspidal representation attached to $V_j$ is $-w_j/2$, since the indicated twist has unitary central character. Sort the summands by these exponents, carrying the Galois summands along. Input~\ref{ch10:input-isobaric} now supplies the automorphic quotient, and the resulting family is L-algebraic by Lemma~\ref{ch10:lem-algebraic}. Conversely, take any cuspidal presentation of an L-algebraic isobaric family. Each constituent is L-algebraic, by the same lemma. Take its partner under (R), choosing the same representative for repeated constituents, and form the direct sum. It is semisimple and geometric by Proposition~\ref{ch10:prop-geometric-sums}. In rank zero use the empty presentation and the trivial realisation.

In both directions Proposition~\ref{ch10:prop-local-sums}\,(c) gives matching, and the total rank is the sum of the ranks. If a representation matches two families, their Satake multisets agree off the union of the exceptional sets. Outside the finitely many exceptional places of all the constituents these multisets are the unions of the constituent multisets, by the definition of the local direct sum. By Input~\ref{ch10:input-uniqueness} the presentations agree up to permutation and isomorphism, so the families are locally isomorphic. The same comparison for two representations matching one family gives an isomorphism, by Proposition~\ref{ch10:prop-galois-unique} under Input~\ref{ch10:input-density}. Hence the inverse construction applied to any presentation returns the original representation, up to isomorphism. In particular an irreducible representation has a cuspidal partner by construction, and a cuspidal family has its one-term presentation and so an irreducible partner. Neither property holds in rank zero.

Apply Proposition~\ref{ch10:prop-local-sums} to the splitting to obtain the finite parameters and the labelled exponent multisets. Trivial inertia and vanishing monodromy hold for a sum of parameters exactly when they hold for each summand, so the spherical criteria follow from their constituent versions and Proposition~\ref{ch10:prop-geometric-sums}. The real formula follows by adding the traces of the diagonal blocks, each keeping its own factor $i^{w_j}$. For every Galois element the characteristic polynomial factors over the same constituents, by the block determinant formula, repeated constituents included. All these assertions are invariant under intertwining isomorphisms.
\end{proof}

Almost-everywhere matching identifies the whole direct sum without identifying individual eigenvalues across different primes. Uniqueness then transports the local formulas from one chosen splitting to every matching pair.
%%%% ---- end ch10/B5.tex ----

%%%% ---- begin ch10/B6.tex ----
\section{Arbitrary number fields and the proof of the main theorem}\label{ch10:sec-transport}

The results so far concern number fields inside a fixed algebraic closure $\Omega$ of $\Q$. An abstract number field is isomorphic to such a field, and every notion in Theorem~\ref{ch10:thm-main} is invariant under isomorphism. The only point needing care is that the comparison between two algebraic closures involves a choice. The choice changes the matrices by a single conjugation, and changes the local Weil--Deligne data by an isomorphism.

\begin{proposition}\label{ch10:prop-transport}
Every number field $F$ admits a presentation $\sigma:k\xrightarrow{\sim}F$ with $k\subset\Omega$. Given such a presentation and algebraic closures of $k$ and of $F$, there are an extension $J$ of $\sigma$ between the closures and a $k$-isomorphism $i$ from $\Omega$ to the closure of~$k$. Conjugation by $J$ identifies the absolute Galois groups as topological groups. Pullback along it preserves and reflects continuity, semisimplicity, irreducibility, geometricity and simultaneous conjugacy, independently of $J$ up to conjugacy. For every prime $\ell$, isomorphism $\iota:\Qlb\to\C$ and rank $n\ge0$, transporting local data along $\sigma$ preserves and reflects isobaricity, cuspidality, L-algebraicity, local isomorphism and matching, the last even for arbitrary homomorphisms. All this holds for every choice of $J$ and $i$, including $\Omega$ itself as the closure of~$k$.
\end{proposition}

\begin{proof}
The existence of $\sigma$, $J$ and $i$ is the usual extension of embeddings to algebraic closures. Conjugation $g\mapsto JgJ^{-1}$ is an isomorphism of topological groups and leaves the image matrices unchanged, which gives the assertions on continuity, semisimplicity, irreducibility and conjugacy. Another choice of $J$ changes it by an inner automorphism, and the same applies to $J$ composed with any~$i$.

All remaining assertions are transport of structure along $\sigma$. Primes and the primes above them correspond, with the same norms, inertia groups and Frobenius lifts; hence the matching tests correspond, and no continuity of the homomorphism is needed. With $e\circ J$ as the embedding on the other side, the local base field, the local matrices and the de Rham comparison map coincide, so geometricity is preserved. On the automorphic side $\sigma$ identifies the completions, adele groups, parabolic subgroups, norms, automorphic and cuspidal forms and normalised inductions, and the local correspondence is transported along the same identifications. Archimedean embeddings correspond by composition with $\sigma$, and at finite places inertia, monodromy and Weil degree are unchanged.
\end{proof}

\subsection{Proof of Theorem~\ref{ch10:thm-main}}

Let $k\subset\Omega$ be a number field. By Theorem~\ref{ch10:thm-irreducible}, matching is a bijection between irreducible geometric representations of $G_k$ and L-algebraic cuspidal representations over $k$. For each matching pair, Proposition~\ref{ch10:prop-frobenius-ss}, under Input~\ref{ch10:input-semisimple}, shows that the actual Weil--Deligne representations exist and that Frobenius acts diagonalisably. So Frobenius semisimplification changes nothing, and Input~\ref{ch10:input-compatibility} supplies exactly the remaining local and archimedean clauses of statement~(R). All the hypotheses of Theorem~\ref{ch10:thm-isobaric} therefore hold for every number field in~$\Omega$.

Now let $F$ be arbitrary. By Proposition~\ref{ch10:prop-transport} choose a presentation $\sigma:k\to F$ and extensions to the closures. They identify the local fields and adelic quotients, the Galois groups and the matching tests, and preserve geometricity, semisimplicity, irreducibility and the automorphic realisation conditions. The definition of geometricity with finite coefficient models agrees with the criterion with $\Qlb$-coefficients by Proposition~\ref{ch10:prop-closed-coefficients}, under Input~\ref{ch10:input-fixed}, and the action of the Galois group on $\BdR$ entering it is the canonical one by Theorem~\ref{ch2:thm-lift}.

\emph{Part (1).} Pull an L-algebraic isobaric family back to $k$, apply Theorem~\ref{ch10:thm-isobaric}, and compose the resulting representation with the inverse identification of Galois groups. In the other direction pull back the representation, apply the same theorem, and carry its L-algebraic family back to~$F$.

\emph{Part (2).} For the uniqueness of the family, pull both families and the given homomorphism back to $k$ and apply Proposition~\ref{ch10:prop-automorphic-unique} under Input~\ref{ch10:input-uniqueness}. For the uniqueness of the representation, use Proposition~\ref{ch10:prop-galois-unique} under Input~\ref{ch10:input-density} with the common unramified spectra, and transport the resulting intertwining isomorphism unchanged. Both converse implications also follow from the invariance of spectra.

\emph{Part (3).} By Part~(2), any isobaric partner of a semisimple geometric representation is locally isomorphic to the L-algebraic partner constructed in Part~(1), so it is itself L-algebraic. The cuspidality assertion now follows from Theorem~\ref{ch10:thm-isobaric}, including the empty sum, where both positive-rank conditions are false.

\emph{Part (4).} Fix any presentation $\sigma$ and identifications of closures. Let $A$ be a finite multiset of cuspidal representations over $k$ realising the local parameter sums of the family. Proposition~\ref{ch10:prop-wd-characters} identifies equality of the finite primitive character data and of the characters of the archimedean Weil groups with actual local isomorphism. In particular the dimension is the total rank. Restricting at infinity gives exactly the constituent weight spaces in direct sum, so Lemma~\ref{ch10:lem-algebraic} shows that L-algebraicity of the family is equivalent to L-algebraicity of every constituent. Off the union of the finitely many exceptional sets the finite parameters are unramified, and the spectrum of their sum is the union of the normalised Satake spectra. By Proposition~\ref{ch10:prop-transport} every inverse Frobenius lift corresponds, which gives the equivalence of matching tests without any continuity assumption. For an isobaric family, comparing $A$ with its defining presentation by Input~\ref{ch10:input-uniqueness} shows that $A$ is that same list, up to order and isomorphism.

Apply Theorem~\ref{ch10:thm-isobaric} to the transported matching pair. Its splitting along the list $A$ gives the blocks $\rho_j$, with identical representatives and weights for repeated terms, and the block determinants multiply for every Galois element. The same theorem gives the spherical criteria, the union of labelled weights, the real trace formula and the full comparison at finite places with Frobenius semisimplicity. At spherical places use the normalised unramified comparison of Input~\ref{ch10:input-isobaric}, evaluated in degree $-1$; above $\ell$ one evaluates the parameter attached to the periods. It remains to see that the comparison holds in every compatible choice of local models. The identification of the completed base fields extending $\sigma$ is unique, by density. Its extensions to separable closures exist, by extension of embeddings, and two of them differ by a local Galois element. By Lemma~\ref{ch10:lem-wd-conjugation} such a change preserves the isomorphism class of a Weil--Deligne representation, monodromy included. Composing with the realising local isomorphism gives the comparison in every compatible model. This completes the proof of Theorem~\ref{ch10:thm-main}. \qed

\subsection{The inputs revisited}

Theorem~\ref{ch10:thm-main} is now reduced to its inputs. The classical inputs \ref{ch10:input-density}, \ref{ch10:input-uniqueness}, \ref{ch10:input-fixed} and \ref{ch10:input-period} are theorems in the literature. Inputs \ref{ch10:input-cusp} and \ref{ch10:input-isobaric} belong to the representation theory of $\GL_n$ over the adeles, with the local conventions of Section~\ref{ch2:sec-llc}: the first is Proposition~\ref{ch2:prop-normalisation}(a),~(e), and the second follows from the Langlands classification and \cite[Proposition~2]{Lan79}. The transfer theorem \ref{ch10:input-transfers} is proved in Chapter~\ref{ch:4}. The three Galois-theoretic inputs \ref{ch10:input-periods}, \ref{ch10:input-twist} and \ref{ch10:input-descent}, which pass between geometric and arithmetic representations, are proved in Chapter~\ref{ch:5}, together with the rational Frobenius semisimplicity \ref{ch10:input-semisimple}. The construction of Galois representations attached to algebraic cusp forms (\ref{ch10:input-existence}) and local--global compatibility (\ref{ch10:input-compatibility}) are the subject of Chapter~\ref{ch:9}. Chapters~\ref{ch:3}, \ref{ch:6}, \ref{ch:7} and~\ref{ch:8} supply the trace formula, the analytic estimates, the Ramanujan bounds and the construction of cusp forms as covers on which Chapters~\ref{ch:4}, \ref{ch:5} and~\ref{ch:9} rely.
%%%% ---- end ch10/B6.tex ----

\setcounter{chapter}{10}

%%%% ---- begin ch11/B1.tex ----
%% Chapter 11, part B1: introduction, the grand Riemann hypothesis, functoriality.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\SL}{\mathrm{SL}}

\chapter{Functoriality and consequences}\label{ch:11}

\begin{statusbox}
\emph{Proved here:} functoriality for every algebraic representation of $\GL_n(\C)$ over every number field, from the correspondence laws of the source's Langlands group (Theorem~\ref{ch11:st-functoriality}); compatibility of lifts with reciprocity (Corollary~\ref{ch11:rem-galois-side}) under the inputs of Chapter~\ref{ch:10}; the grand Riemann hypothesis for isobaric sums, cuspidal representations and Rankin--Selberg pairs, from the zero-location input of Source Theorem~\ref{ch11:st-grh} and the correspondence laws for temperedness and pairs (Theorem~\ref{ch11:thm-grh}); Selberg's eigenvalue bound in every rank over every number field from the archimedean Ramanujan bound of Theorem~\ref{ch7:thm-spherical-arch}, which holds under Inputs A--C of Chapter~\ref{ch:7} (Theorem~\ref{ch11:thm-selberg}).
\emph{Taken from the source:} zero location from the Langlands group (Source Theorem~\ref{ch11:st-grh})\novel{}; the Langlands group and its correspondence laws (Source Theorem~\ref{ch11:st-langlands-group})\novel{}; uniqueness of compatible representations up to equality of traces for the square signs (Source Theorem~\ref{ch11:st-sign-unique}); Maass forms of eigenvalue $\frac14$ are Artin, and conversely (Source Theorem~\ref{ch11:st-quarter})\novel{}; the Sato--Tate law (Source Theorem~\ref{ch11:st-satotate})\novel{} and the mean value theorem for Frobenius traces behind it (Source Theorem~\ref{ch11:st-mean})\novel{}; together with the head statements of Chapter~\ref{ch:7} (Source Theorems~\ref{ch7:st-rh}, \ref{ch7:st-critical} and~\ref{ch7:st-selberg}).
\emph{Cited:} the local Langlands correspondence and its $\varepsilon$-factors and conductors; the theory of Godement--Jacquet and Jacquet--Shalika.
\end{statusbox}
This chapter collects the headline consequences that the source draws from reciprocity (Chapter~\ref{ch:10}), the exact transfers (Chapter~\ref{ch:4}) and the Ramanujan bound (Chapter~\ref{ch:7}): the grand Riemann hypothesis for isobaric sums and Rankin--Selberg pairs, Langlands functoriality for every algebraic representation of $\GL_n(\C)$, Selberg's eigenvalue bound, the classification of Maass forms of eigenvalue exactly $\frac14$ by Artin representations, and the Sato--Tate law.

Each consequence is stated as the source states it. Three of them are proved in the text. The grand Riemann hypothesis is derived from the zero location supplied by the source's Langlands group, by complex analysis and the local Langlands correspondence. Selberg's bound is derived from the archimedean Ramanujan bound; its heart is a computation with the Capelli determinant. Functoriality is proved from the correspondence laws of the source's Langlands group, by Shapiro induction and the unitary trick. Each of the others is followed by a short derivation. These consequences are assembled in the source from many components, and we describe the assembly without unfolding it: each derivation lists what is used and where it comes from.

The logical order in the source is worth recording, because it differs from the order one might expect. The grand Riemann hypothesis is proved in the source \emph{before} functoriality, and the source's functoriality statement is assembled from the same Langlands-group package; the construction of lifts itself uses only the correspondence laws of the Langlands group, not the location of zeros. The zeros of the $L$-functions in the grand Riemann hypothesis are located through the Riemann hypothesis for the source's Langlands group, on the side of the covers of Chapters~\ref{ch:6} and~\ref{ch:8}; the Riemann hypothesis for cusp forms of every rank stated at the end of Chapter~\ref{ch:7} is a parallel head statement, not an input. We therefore treat the Riemann hypothesis first (Section~\ref{ch11:sec-grh}) and functoriality second (Section~\ref{ch11:sec-functoriality}).

\section{The grand Riemann hypothesis}\label{ch11:sec-grh}

Let $k\subseteq\overline{\Q}$ be a number field. An \emph{isobaric datum} $A$ is a finite multiset of cuspidal representations $\pi_i$ of $\GL_{n_i}(\A_k)$, $n_i>0$, of total rank $\sum n_i$ (possibly zero). It is \emph{unitary} if each $\pi_i$ has unitary central character, tested on the scalar $e^t$ at infinity and $1$ elsewhere. Write $A^\vee$ for the multiset of contragredients and $\mathrm{poles}(A)$ for the multiset of $\tau\in\R$ for which $|\det|^{-i\tau}$ on $\GL_1$ occurs in~$A$. Local parameters are Frobenius-semisimple Weil--Deligne representations at finite places and representations of the Weil group at the archimedean places; $L_v$ and $\varepsilon_v$ are the local factors of the parameter. At a complex place the archimedean factor is a product of $\Gamma_\C(s+z+|l|/2)$ over the parameters $(l,z)$ of the characters $(u/|u|)^l|u|^{2z}$.

Two normalisations will matter. On automorphic functions the twist by $z\in\C$ is multiplication by $|\det g|^z$, and the contragredient is realised by precomposition with $g\mapsto w_n\,{}^tg^{-1}w_n^{-1}$, where $w_n$ reverses the order of the basis. In rank one the norm power is the line spanned by $g\mapsto|g|^z$. At $z=-i\tau$ this character is unitary, and each copy contributes one occurrence of $\tau$ to $\mathrm{poles}(A)$.

At a finite place $v$ the arithmetic Artin map sends a uniformizer to arithmetic Frobenius in the abelianization. The map from the Weil group to $k_v^\times$ uses the inverse convention, so geometric Frobenius has arithmetic degree $-1$ and maps to a uniformizer. We use Deligne's local constants \cite{Del73} with the standard additive character $\psi_v$, trivial on $\mathcal O_v$ and equal to $\exp(-2\pi i\operatorname{Tr}_{k/\Q}a)$ on $a\in k$ integral away from $v$. The self-dual measure gives $\mathcal O_v$ volume $\Nv^{-n(\psi_v)/2}$.

For an isobaric datum $A$, a real $x$ and a finite multiset $T$ of reals, write $\mathrm{Riemann}(A,x,T)$ for the assertion: there are entire functions $\Xi=\Xi_A$ and $\Xi'=\Xi_{A^\vee}$ such that
\begin{enumerate}[label=(\arabic*)]
\item $\Xi$ has order at most one: for every $\delta>0$ there is $K$ with $|\Xi(s)|\le K\exp(|s|^{1+\delta})$;
\item for every $s$ with $\operatorname{Re}s>1-x$, $L_\infty(s,A)^{-1}\ne0$ and
\[
 \prod_{v\ \text{finite}}L_v(s,A)=\frac{\Xi(s)\,L_\infty(s,A)^{-1}}{\prod_{\tau\in T}(s+x-i\tau)(s+x-1-i\tau)},
\]
the product converging unconditionally;
\item the same holds for $\Xi'$ with $(A^\vee,-x,-T)$;
\item $\Xi(s)=\varepsilon(s,A)\,\Xi'(1-s)$ for all $s$, and every zero of $\Xi$ has real part $\frac12-x$;
\item $\varepsilon(s,A)=\varepsilon_\infty\prod_v\varepsilon_v(s)$ with $\varepsilon_v=1$ for almost all $v$, and $\varepsilon(s,A)=\eta\,C^{1/2-(s+x)}$ with $|\eta|=1$ and $C=|d_k|^{\operatorname{rank}A}\prod_v\Nv^{a(v)}$, where $a(v)$ is the Artin exponent of the Weil--Deligne parameter of $A$ at~$v$;
\item the parameters of $A^\vee$ at every place are the duals of those of~$A$.
\end{enumerate}

The proof starts from a completion with known zero location but an unspecified multiset of poles. Source Theorem~\ref{ch11:st-grh} supplies this completion. Temperedness follows from correspondence law (H1) below. We recover the root number by comparing two functional equations. For pairs we construct the tensor product using the correspondence laws and count its poles by prime orthogonality (Proposition~\ref{ch11:st-pairs}). We shall identify the pole multiset by comparing two continuations of the same Euler product, then bound the growth of the completed function and track the functional equation under twists and duality.

\paragraph{Completions.} Let $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. For a finite multiset $T$ of reals put
\[
 a_T(s)=\prod_{\tau\in T}(s-1-i\tau),\qquad z_T(s)=\prod_{\tau\in T}(s-i\tau),\qquad R_T(s)=z_T(s)\,a_T(s),
\]
and for a finite multiset $\mu$ of complex numbers put $G_\mu(s)=\prod_{y\in\mu}\Gamma_\R(s+y)^{-1}$. This is an entire function. If $\operatorname{Re}y\ge0$ for all $y\in\mu$, it has no zeros in $\operatorname{Re}s>0$. Let $(L_v)_v$ be functions of $s$ indexed by the finite places, standing for inverse local $L$-factors. We say that $(\mu,T,C,\eta,\Lambda)$ \emph{completes} $(L_v)$ if: $\operatorname{Re}y\ge0$ for $y\in\mu$; $C>0$; $|\eta|=1$; $\Lambda$ is entire with $\Lambda(s)=\eta\,\overline{\Lambda(1-\bar s)}$; and for $\operatorname{Re}s>1$ the product $\prod_vL_v(s)^{-1}$ converges unconditionally to $\Lambda(s)G_\mu(s)/(C^{s/2}R_T(s))$. For an isobaric datum $A$ we write $L_v(s,A)^{-1}$ for the inverse local factor of its parameter at~$v$, and $\mathrm{sh}(A)$ for the multiset of archimedean shifts of $A$: at a real place, $t$ for a character of parity $0$ and norm exponent $t$, $t+1$ for parity~$1$, and $t+k/2,\ t+k/2+1$ for an induced block of angular index~$k$; at a complex place, $z+|l|/2,\ z+|l|/2+1$ for each character with parameters $(l,z)$. Then $G_{\mathrm{sh}(A)}(s)=L_\infty(s,A)^{-1}$.

\begin{sourcethm}[zero location from the Langlands group]\novel{}\label{ch11:st-grh}
For every number field $k\subseteq\overline{\Q}$ and every unitary isobaric datum $A$ over~$k$,
there are $T,C,\eta,\Lambda$ such that the tuple $(\mathrm{sh}(A),T,C,\eta,\Lambda)$ completes the family $(L_v(s,A)^{-1})_v$, and every zero of $\Lambda$ has real part~$\frac12$.
\end{sourcethm}
\leanref{Collection.Top.langlandsGroup}

This is the zero-location clause of the Langlands group theorem. Its correspondence law (H1) in Source Theorem~\ref{ch11:st-langlands-group} below gives each unitary isobaric datum a compatible representation and hence temperedness at every place. The multiset $T$ in the completion remains unspecified. Identifying it with $\mathrm{poles}(A)$ is the first step of the proof.

\begin{proposition}[Rankin--Selberg pairs]\label{ch11:st-pairs}
Assume Source Theorem~\ref{ch11:st-langlands-group}. For unitary isobaric data $A,B$ over $k$ there is a unitary isobaric datum $Y$ of rank $\operatorname{rank}A\cdot\operatorname{rank}B$ whose local parameters are the tensor products of those of $A$ and $B$ at every place. The same assertion holds for the three duals. For each real $t$, the multiplicity of $t$ in $\mathrm{poles}(Y)$ equals the number of pairs of occurrences $(\pi,\pi')\in A\times B$ with $\pi'\otimes|\det|^{it}\cong\pi^\vee$.
\end{proposition}
\leanref{MainClauses.ArithmeticGeometry.pairs}

\begin{proof}
Use the correspondence laws of Definition~\ref{ch11:def-langlands-datum} below. By (H1) choose compatible unitary representations $\rho_A,\rho_B$ of $Z_k$. Apply (H2) to $\rho_A\otimes\rho_B$ to obtain $Y$ of the stated rank. The three data are tempered. On every local group the character of $Y$ is the product of the other two characters, since all three are tested on the same elements of $Z_k$. At real places the tests include the coset $j\C^\times$. At finite places they include the full compact factor $\mathrm{SU}(2)$. These unitary representations are semisimple, so equality of characters gives isomorphism \cite[VIII \S12]{Bou12}. At finite places the intertwiner extends to the algebraic $\SL_2(\C)$ factor by Zariski density of $\mathrm{SU}(2)$, giving the tensor identity also in Weil--Deligne notation \cite[\S2]{GR10}. Dualizing gives the second assertion.

To count the poles put $\chi=|\cdot|^{-it}$ and write $y$ with a subscript for a Satake trace, summed over constituents. At almost every finite place $v$, $y_\chi(v)=\Nv^{it}$ and $y_{\pi^\vee}(v)=\overline{y_\pi(v)}$ by temperedness. Hence
\[
 y_Y(v)\overline{y_\chi(v)}
 =\sum_{(\pi,\pi')\in A\times B}
 y_{\pi'\otimes|\det|^{it}}(v)\,\overline{y_{\pi^\vee}(v)}.
\]
Take real parts and the degree-one prime mean of Proposition~\ref{ch5:prop-orthogonality}. All twists and duals here remain unitary and tempered at almost every place. On the left orthogonality counts the copies of $\chi$ in $Y$, precisely the multiplicity of $t$ in $\mathrm{poles}(Y)$. Each summand on the right contributes one for an isomorphic pair and zero otherwise.
\end{proof}

\begin{theorem}[grand Riemann hypothesis]\label{ch11:thm-grh}
Let $k$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Isobaric sums.)} For every unitary isobaric datum $A$ one has
\[
 \mathrm{Riemann}(A,0,\mathrm{poles}\,A).
\]
The dual $A^\vee$ is unitary with $\mathrm{poles}(A^\vee)=-\mathrm{poles}(A)$; and $\mathrm{Riemann}(A\otimes|\det|^x,x,\mathrm{poles}\,A)$ holds for every real~$x$.
\item \emph{(Cuspidal representations.)} Every cuspidal $\pi$ is $\pi_0\otimes|\det|^x$ with $x$ real and $\pi_0$ unitary cuspidal, and $\mathrm{Riemann}(\{\pi\},x,\mathrm{poles}\{\pi_0\})$ holds.
\item \emph{(Pairs.)} For unitary isobaric data $A,B$ the datum $Y$ of Proposition~\ref{ch11:st-pairs} satisfies $\mathrm{Riemann}(Y,0,\mathrm{poles}\,Y)$, and the multiplicity of $t$ in $\mathrm{poles}(Y)$ is the number of pairs $(\pi,\pi')\in A\times B$ with $\pi'\otimes|\det|^{it}\cong\pi^\vee$.
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on Source Theorems~\ref{ch11:st-grh}\,\novel{} and~\ref{ch11:st-langlands-group}\,\novel{}, and on the local Langlands correspondence \cite{HT01,Hen00} with Deligne's local constants \cite{Del73}.}

For a unitary datum, including the datum of a pair in~(c), the completed $L$-function has poles at $i\tau$ and $1+i\tau$ for $\tau\in T$, counted with multiplicity. Twisting by $|\det|^x$ replaces $s$ by $s+x$, so the poles move to $-x+i\tau$ and $1-x+i\tau$. After multiplication by $R_T(s+x)$ the resulting function is entire of order at most one, with all zeros on $\operatorname{Re}s=\frac12-x$. The lift clause is proved in Corollary~\ref{ch11:cor-grh-lifts}. We use the source's conventions for norm powers and Deligne's local constants. For the Dedekind zeta function ($A$ the trivial character of $\GL_1$, $\mathrm{poles}(A)=\{0\}$) the source also has a direct route through the Weil bound of Chapter~\ref{ch:6} (Theorem~\ref{ch6:st-hecke}).

The proof rests on four lemmas.

\begin{lemma}[pole identification]\label{ch11:lem-poles}
Let $(\mu,T,C,\eta,\Lambda)$ complete $(L_v)$. Let $f$ be entire, $x_0\in\R$, and $T'$ a finite multiset of reals with $f(1+i\tau)\ne0$ for $\tau\in T'$, such that for $\operatorname{Re}s>x_0$ the product $\prod_vL_v(s)^{-1}$ converges unconditionally to some $a(s)$ with $f(s)=a_{T'}(s)a(s)$.
\begin{enumerate}[label=(\roman*)]
\item If $\Lambda$ has no zero on $\operatorname{Re}s=1$, then $T=T'$.
\item If $T=T'$, then $f(s)=0$ with $\operatorname{Re}s>0$ implies $\Lambda(s)=0$, and $\prod_vL_v(s)^{-1}=f(s)/a_T(s)$ for $\operatorname{Re}s>1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The factors $G_\mu$, $C^{s/2}$ and $z_T$ are entire, and $R_T(s)\ne0$ for $\operatorname{Re}s>1$. For $\operatorname{Re}s>\max(x_0,1)$ the product has the two limits $a(s)$ and $\Lambda(s)G_\mu(s)/(C^{s/2}R_T(s))$. They are equal, and by the identity theorem
\begin{equation}\label{ch11:eq-poles-identity}
 \Lambda(s)G_\mu(s)\,a_{T'}(s)=f(s)\,C^{s/2}z_T(s)\,a_T(s)\qquad(s\in\C).
\end{equation}
Let $u,w$ be entire, with $u(1+i\tau)\ne0$ for $\tau\in T_1$ and $u\,a_{T_2}=w\,a_{T_1}$. We claim that $T_1\le T_2$, and argue by induction on $|T_1|$. If $\tau\in T_1$, evaluating at $1+i\tau$ gives $a_{T_2}(1+i\tau)=0$, so $\tau\in T_2$. Cancelling the common factor $s-1-i\tau$, first on $\operatorname{Re}s>1$ and then everywhere, reduces $|T_1|$ by one. For~(i), take $u=\Lambda G_\mu$ and $w=f C^{s/2}z_T$ in~\eqref{ch11:eq-poles-identity}. Since $\Lambda$ and $G_\mu$ are nonzero on $\operatorname{Re}s=1$, the claim gives $T\le T'$. For the reverse inequality interchange $u$ and $w$. We need $w(1+i\tau)\ne0$ only for $\tau\in T'$. At these points $f$ is nonzero by hypothesis, the exponential never vanishes and all zeros of $z_T$ have real part zero. Thus $T'\le T$. For~(ii), cancel $a_T$ in~\eqref{ch11:eq-poles-identity}. This gives $\Lambda G_\mu=f\,C^{s/2}z_T$ everywhere, and both assertions follow because $G_\mu(s)\ne0$ for $\operatorname{Re}s>0$.
\end{proof}

\begin{lemma}[order at most one]\label{ch11:lem-order}
Let $\mu$, $T$, $C$, $\eta$ be as in a completion, let $M\in\R$, and let $\Lambda,f$ be functions with $\Lambda(s)=\eta\,\overline{\Lambda(1-\bar s)}$. Suppose that $f$ has polynomial growth in vertical strips, that $|f(s)|\le M|a_T(s)|$ for $\operatorname{Re}s\ge2$, and that $\Lambda(s)=f(s)C^{s/2}z_T(s)\prod_{y\in\mu}\Gamma_\R(s+y)$ for $\operatorname{Re}s>0$. Then for every real $x$ the function $s\mapsto\Lambda(s+x)/C^{(s+x)/2}$ has order at most one.
\end{lemma}

\begin{proof}
Fix $p>1$. Say that $g$ has $p$-growth on a set $S$ if $|g(s)|\le\exp(c(1+|s|)^p)$ on $S$ for some $c\ge0$. This property is stable under products, finite products, affine changes of variable and passing to smaller functions, and polynomials and $C^{s}$ have it.

By Stirling's formula, $\Gamma$ has $p$-growth on $\operatorname{Re}s\ge\frac14$. Hence for $y\in\mu$ each $\Gamma_\R(s+y)$ has $p$-growth on $\operatorname{Re}s\ge\frac12$.

On $\frac12\le\operatorname{Re}s\le2$ the polynomial bound for $f$ gives $p$-growth, and on $\operatorname{Re}s\ge2$ the bound $M|a_T|$ does so. The factorisation now gives $p$-growth of $\Lambda$ on the right of the critical line, including the line itself. Reflection preserves the bound up to a change of constant since $|1-\bar s|\le1+|s|$ and $|\eta|=1$. Thus $\Lambda(s+x)C^{-(s+x)/2}$ has $p$-growth on $\C$. Given $\delta>0$, take $p=1+\delta/2$. Then $c(1+|s|)^p\le |s|^{1+\delta}$ for sufficiently large $|s|$. On the remaining disc the same growth estimate gives a constant bound, hence the global bound $K\exp(|s|^{1+\delta})$.
\end{proof}

\begin{lemma}[clearing the poles]\label{ch11:lem-clear}
Assume Source Theorem~\ref{ch11:st-grh} for unitary cuspidal singletons. Let $A$ be a unitary isobaric datum. There is an entire function $f_A$ with polynomial growth in vertical strips, $f_A(s)\ne0$ for $\operatorname{Re}s>\frac12$, and $\prod_vL_v(s,A)=f_A(s)/a_{\mathrm{poles}(A)}(s)$ for $\operatorname{Re}s>1$. For every completion $(\mu,T,C,\eta,\Lambda)$ of $(L_v(s,A)^{-1})_v$ whose $\Lambda$ has no zero on $\operatorname{Re}s=1$ one has $T=\mathrm{poles}(A)$.
\end{lemma}

\begin{proof}
Let $\pi$ be a unitary cuspidal constituent. If $\pi$ is not of the form $|\det|^{-i\tau}$ on $\GL_1$, then $\mathrm{poles}\{\pi\}$ is empty and the finite part of $L(s,\pi)$ extends to an entire function of polynomial growth in vertical strips \cite{GJ72,GS01}. If $\pi=|\det|^{-i\tau}$, then $\mathrm{poles}\{\pi\}=\{\tau\}$ and $(s-1-i\tau)L(s,\pi)$ is entire with polynomial growth and nonzero at $s=1+i\tau$, since $L(s,\pi)=\zeta_k(s-i\tau)$ (Hecke \cite[Ch.~VII]{Neu99}). In both cases this function, say $f$, satisfies $f(s)=a_{\mathrm{poles}\{\pi\}}(s)\prod_vL_v(s,\pi)$ for $\operatorname{Re}s$ large. Take the completion of $\{\pi\}$ given by Source Theorem~\ref{ch11:st-grh}. Its zeros lie on $\operatorname{Re}s=\frac12$, so Lemma~\ref{ch11:lem-poles}(i) identifies its $T$ with $\mathrm{poles}\{\pi\}$. Lemma~\ref{ch11:lem-poles}(ii) then shows that $f$ vanishes only at zeros of $\Lambda$ in $\operatorname{Re}s>0$, hence not in $\operatorname{Re}s>\frac12$, and gives the Euler product for $\operatorname{Re}s>1$. For general $A$, take $f_A$ to be the product over the constituents. This is allowed because local factors, $\mathrm{poles}$ and $a_T$ are multiplicative in isobaric sums. The last assertion is Lemma~\ref{ch11:lem-poles}(i) with $f=f_A$ and $x_0=1$.
\end{proof}

\begin{lemma}[comparison of root numbers]\label{ch11:lem-root}
Assume law (H1) of Source Theorem~\ref{ch11:st-langlands-group}. Let $A$ be unitary and suppose its full Euler product, including infinity, is nonzero somewhere in its half-plane of absolute convergence. Let $(\mathrm{sh}(A),T,C,\eta,\Lambda)$ complete its inverse local factors. Then almost all finite $\varepsilon_v(s,A)$ are identically one and
\[
 \varepsilon_\infty(A)\prod_v\varepsilon_v(s,A)=\eta C^{1/2-s}.
\]
\end{lemma}
\leanref{CompletedLFunctionTheory.rootNumberReduction\_holds}

\begin{proof}
Apply Proposition~\ref{ch4:prop-fe}(a) to $A$ and the trivial character of $\GL_1$. Tensoring with this character leaves every parameter unchanged. This gives the assertion at almost all places and, writing $D_A$ for the full product including infinity, gives
\[
 D_A(s)=\varepsilon(s,A)D_{A^\vee}(1-s).
\]
Temperedness from (H1) gives $D_{A^\vee}(s)=\overline{D_A(\bar s)}$. Indeed on each finite block the unitary Weil representation is replaced by its conjugate and the real shift from the monodromy block is unchanged. At infinity duality conjugates the norm exponents and preserves parity and absolute angular index. The equality follows first by absolute convergence and then by continuation.

By the definition of completion, $\Lambda(s)=C^{s/2}R_T(s)D_A(s)$ as meromorphic functions. Reflection and conjugation exchange the two linear factors for each $t\in T$, negating both. Thus $\overline{R_T(1-\bar s)}=R_T(s)$, and the symmetry of $\Lambda$ gives
\[
 C^{s/2}R_T(s)D_A(s)=\eta C^{(1-s)/2}R_T(s)D_{A^\vee}(1-s).
\]
By conjugacy the dual product is nonzero at the conjugate of the point in the hypothesis. Substitute the first functional equation and cancel $R_T(s)D_{A^\vee}(1-s)$ meromorphically. Both resulting sides are entire, giving the assertion everywhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ch11:thm-grh}]
\emph{(a)} Let $A$ be unitary and $x$ real. Put $B=A\otimes|\det|^x$. Twisting by $|\det|^x$ adds $x$ to the real shift of every local parameter \cite{HT01,Hen00}. Hence $L_v(s,B)=L_v(s+x,A)$, $\varepsilon_v(s,B)=\varepsilon_v(s+x,A)$, $L_\infty(s,B)=L_\infty(s+x,A)$, $\varepsilon_\infty(B)=\varepsilon_\infty(A)$, and $B^\vee=A^\vee\otimes|\det|^{-x}$. The parameters of $A^\vee$ are the duals of those of $A$, because the local Langlands correspondence commutes with contragredients. This is clause~(6) of $\mathrm{Riemann}$. As the parameters of $A$ are tempered (law (H1) of Source Theorem~\ref{ch11:st-langlands-group}), $L_v(s,A^\vee)^{-1}=\overline{L_v(\bar s,A)^{-1}}$. The datum $A^\vee$ is unitary.

Take the completion $(\mathrm{sh}(A),T,C,\eta,\Lambda)$ from Source Theorem~\ref{ch11:st-grh}. By Lemma~\ref{ch11:lem-clear}, $T=P:=\mathrm{poles}(A)$. Comparing the two Euler products and using the identity theorem gives
\[
 \Lambda(s)=f_A(s)\,C^{s/2}z_P(s)\prod_{y\in\mathrm{sh}(A)}\Gamma_\R(s+y)\qquad(\operatorname{Re}s>0).
\]
By temperedness the Euler product is bounded on $\operatorname{Re}s\ge2$. This holds also at ramified places: a tempered parameter is a sum of blocks $U\otimes\operatorname{Sym}^a(\C^2)$ with $U$ bounded, and on the inertia invariants in the kernel of monodromy geometric Frobenius has eigenvalues of modulus $\Nv^{-a/2}\le1$. So every reciprocal root $\alpha$ satisfies $|\alpha\Nv^{-s}|\le\Nv^{-2}$, whence $|\prod_vL_v(s,A)|\le\exp(2\operatorname{rank}A\sum_v\Nv^{-2})$ and $|f_A(s)|\le M|a_P(s)|$ there. Lemma~\ref{ch11:lem-order} now shows that $\Xi(s)=\Lambda(s+x)/C^{(s+x)/2}$ is entire of order at most one.

Put $\Lambda^*(s)=\overline{\Lambda(\bar s)}$. Conjugating the Euler product shows that the tuple $(\overline{\mathrm{sh}(A)},-P,C,\bar\eta,\Lambda^*)$ completes $(L_v(s,A^\vee)^{-1})_v$, since $\overline{\Gamma_\R(\bar z)}=\Gamma_\R(z)$ and $\overline{R_P(\bar s)}=R_{-P}(s)$. The zeros of $\Lambda^*$ lie on $\operatorname{Re}s=\frac12$. By Lemma~\ref{ch11:lem-clear} for $A^\vee$, $\mathrm{poles}(A^\vee)=-P$. At infinity the tempered characters have purely imaginary norm exponents. Duality negates these exponents and preserves parity and absolute angular index. Thus $\mathrm{sh}(A^\vee)=\overline{\mathrm{sh}(A)}$, giving the dual Gamma factor. Put $\Xi'(s)=\Lambda^*(s-x)/C^{(s-x)/2}$. Since $|\Xi'(s)|=|\Lambda(\bar s-x)/C^{(\bar s-x)/2}|$, Lemma~\ref{ch11:lem-order} with $-x$ shows that $\Xi'$ also has order at most one.

For $\operatorname{Re}s>1-x$ we have $\operatorname{Re}(s+x)>1$. Then $L_\infty(s,B)^{-1}=G_{\mathrm{sh}(A)}(s+x)\ne0$, and
\[
 \prod_vL_v(s,B)=\frac{\Lambda(s+x)G_{\mathrm{sh}(A)}(s+x)}{C^{(s+x)/2}R_P(s+x)}=\frac{\Xi(s)\,L_\infty(s,B)^{-1}}{\prod_{\tau\in P}(s+x-i\tau)(s+x-1-i\tau)}.
\]
This is clause~(2). Clause~(3) is the same computation for $B^\vee$ with $\Xi'$, $-x$ and $-P$, valid for $\operatorname{Re}s>1+x$. At $s=2$ the finite part $f_A(2)/a_P(2)$ is nonzero by Lemma~\ref{ch11:lem-clear}, and the archimedean factors are finite and nonzero. Thus Lemma~\ref{ch11:lem-root} applies. By that lemma and the twist identities, $\varepsilon_v(s,B)=1$ for almost all $v$ and
\[
 \varepsilon(s,B)=\varepsilon_\infty(A)\prod_v\varepsilon_v(s+x,A)=\eta\,C^{1/2-(s+x)}.
\]
From $\Lambda(s+x)=\eta\,\overline{\Lambda(1-\overline{s+x})}$ we get $\Xi(s)=\eta\,C^{1/2-(s+x)}\,\Xi'(1-s)=\varepsilon(s,B)\,\Xi'(1-s)$. A zero of $\Xi$ is a zero of $\Lambda(s+x)$, so it has real part $\frac12-x$. This gives clause~(4).

It remains to prove clause~(5), the conductor. By Deligne \cite{Del73}, for a Frobenius-semisimple Weil--Deligne representation $V$ of dimension $n$ at a finite place $v$ and the local component $\psi_v$ of the standard additive character, $\varepsilon(V,\psi_v,s)=\varepsilon(V,\psi_v,0)\,\Nv^{-(a(V)+n\,n(\psi_v))s}$. Here $a(V)$ is the Artin exponent and $\Nv^{n(\psi_v)}$ is the norm of the local different, so that $\prod_v\Nv^{n(\psi_v)}=|d_k|$. Therefore $\varepsilon(-1,B)=\varepsilon(0,B)\prod_v\Nv^{a(v)+n\,n(\psi_v)}$, where $n=\operatorname{rank}A$ and $a(v)$ is the Artin exponent of the parameter of $B$ (equivalently of $A$) at~$v$; the product is finite. On the other hand $\varepsilon(-1,B)=\varepsilon(0,B)\,C$ with $\varepsilon(0,B)=\eta C^{1/2-x}\ne0$. Hence $C=|d_k|^{n}\prod_v\Nv^{a(v)}$. Taking $x=0$ gives $\mathrm{Riemann}(A,0,\mathrm{poles}\,A)$.

\emph{(b)} Let $\pi$ be cuspidal. Its central character has absolute value $|\cdot|^{nx}$ for a real $x$, where $n$ is the rank. In the source's convention a cuspidal representation is unitary when its central character is unitary, so $\pi_0=\pi\otimes|\det|^{-x}$ is unitary, and~(a) applied to $A=\{\pi_0\}$ gives $\mathrm{Riemann}(\{\pi\},x,\mathrm{poles}\{\pi_0\})$.

\emph{(c)} Proposition~\ref{ch11:st-pairs} gives $Y$ and the pole count. Apply~(a) to $Y$ with $x=0$.
\end{proof}

\paragraph{The three clauses of Chapter~\ref{ch:1}.}
To recover the first two clauses of Theorem~\ref{ch1:st-grh}, write $q_v=\Nv$. The character $|\cdot|^{-it}$ has Satake singleton $\{q_v^{it}\}$. For a pair, the identity $\pi'\otimes|\det|^{it}\cong\pi^\vee$ gives
\[
 \mathrm{Sat}_v(\pi')=\{q_v^{it}/z:z\in\mathrm{Sat}_v(\pi)\}
\]
as multisets at almost every place. Conversely, either Satake condition determines the stated isomorphism by strong multiplicity one \cite[Thm.~4.4]{JS81}. Counting occurrences therefore gives precisely the two multiplicities in Chapter~\ref{ch:1}.

The third clause has a shorter proof independent of the Langlands group. Take $K=\Q$ in Source Theorem~\ref{ch6:st-weil}. Corollary~\ref{ch6:cor-zeta} applies this bound to the trivial character to exclude zeros in the right half of the critical strip. The functional equation excludes the reflected half, leaving only $\operatorname{Re}s=1/2$.

\section{Functoriality}\label{ch11:sec-functoriality}
\providecommand{\LGc}{{}^{L}G_{c}}
\providecommand{\Lift}{\mathrm{Lift}}
\providecommand{\Sat}{\mathrm{Sat}}
\providecommand{\gal}{\mathrm{gal}}

Fix the local Langlands correspondence. An \emph{automorphic parameter family} $\psi$ of rank $n$ over a number field $F$ assigns a Frobenius-semisimple Weil--Deligne representation $\psi_v$ of rank $n$ to every finite place $v$, and a semisimple representation $\psi_\tau$ of $W_\tau$ to every embedding $\tau$, where $W_\tau=W_\R$ at real embeddings and $W_\tau=\C^\times$ at complex embeddings (Definition~\ref{ch1:def-family}). It is \emph{isobaric} if it is isomorphic to the parameter family $\psi_A$ of an isobaric datum $A$, that is, of an isobaric sum of cuspidal automorphic representations with arbitrary real shifts. It is \emph{unitary} if $A$ can be taken unitary. For a homomorphism $r:\GL_n(\C)\to\GL_m(\C)$, a family $\chi$ of rank $m$ is a \emph{lift} of $\psi$ along $r$ if, at every finite place, $\chi_v$ is isomorphic to $r\circ\psi_v$ by an intertwiner respecting both the Weil group action and the monodromy, and, at every embedding, $\chi_\tau$ is isomorphic to $r\circ\psi_\tau$. Here the monodromy $N$ of $r\circ\psi_v$ is defined by $\exp(tN)=r(\exp(tN_{\psi_v}))$. A representation $r$ is \emph{algebraic} if its matrix entries are polynomials in the entries and in $\det^{-1}$.

In this section we prove functoriality for every algebraic $r$, every $n$ and every number field, with lifting at every place. The proof follows the source. It takes one input from the source: the existence of its Langlands group, with the laws attaching unitary isobaric data to its unitary representations and conversely. This is the same object whose $L$-functions supply the zeros in Source Theorem~\ref{ch11:st-grh}. Only the correspondence laws are used here, not the Riemann hypothesis for its $L$-functions. The construction runs entirely on the automorphic side. Given $A$, one passes to its unitary cuspidal constituents, attaches representations of the Langlands group to them, induces to a homomorphism into a compact form of the L-group, composes with (the unitary form of) $r$, and reads the result back as an isobaric datum. The Galois side does not enter the construction. The compatibility of lifts with reciprocity, namely that $r\circ\rho$ corresponds to the lift when $\rho$ corresponds to $\psi$, is a separate clause of the source's statement; we prove it in Corollary~\ref{ch11:rem-galois-side}.

\subsection{The Langlands group}

Put $G_K=\Gal(\overline{\Q}/K)$ for every number field $K\subseteq\overline{\Q}$. For a finite prime $P$ of $\overline{\Q}$ (a maximal ideal of its ring of integers), set $v=P\cap K$. The Weil group $W_{K,P}$ consists of the elements of $G_K$ fixing $P$ and acting on its residue field by integral powers of $x\mapsto x^{\Nv}$. We identify it with the Weil group of $K_v$, with inertia open and profinite.

Let $Y$ be a unitary isobaric datum over $K$. At a finite place $v$ below $P$, let $\phi_{Y,v}$ be the representation of $W_{K_v}\times\SL_2(\C)$ attached to the Weil--Deligne parameter of $Y$ at $v$ \cite[\S2]{GR10}. Put $\chi_{Y,P}(\sigma,c)=\operatorname{tr}\phi_{Y,v}(\sigma,c)$ for $\sigma\in W_{K,P}$ and $c\in\mathrm{SU}(2)$. We use this full trace also for non-unitary data. In the compatibility test the source omits the real powers of the norm in each finite parameter block. Temperedness makes all these exponents zero, so the two traces agree there. For an embedding $e':\overline{\Q}\to\C$, let $\chi^{\C}_{Y,e'}(u)$ be the trace at $u\in\C^\times$ of the archimedean parameter of $Y$ at $e'|_K$, and, when $e'|_K$ is real, $\chi^{j}_{Y,e'}(u)$ its trace at $ju\in W_\R$. $Y$ is \emph{tempered} if its archimedean parameters have bounded image and at each finite place $v$ the restriction of $\phi_{Y,v}$ to $W_{K_v}\times\mathrm{SU}(2)$ has bounded image. The algebraic $\SL_2(\C)$ factor may act nontrivially.

\begin{definition}[Langlands datum]\label{ch11:def-langlands-datum}
A \emph{Langlands datum} consists of:
\begin{enumerate}[label=(\roman*)]
\item a topological group $Z$ with a continuous surjective homomorphism $\gal:Z\to G_\Q$; for a number field $K$ put $Z_K=\gal^{-1}(G_K)$, an open subgroup;
\item for every rational prime $p$, a finite prime $P_p$ of $\overline{\Q}$ above $p$ and a continuous homomorphism $\mathrm{loc}_p:W_{\Q,P_p}\times\mathrm{SU}(2)\to Z$ with $\gal(\mathrm{loc}_p(\sigma,c))=\sigma$;
\item an embedding $e:\overline{\Q}\to\C$, a continuous homomorphism $\iota:\C^\times\to Z$ with $\gal\circ\iota=1$, and $j\in Z$ with $e\circ\gal(j)=\overline{e}$, $j^2=\iota(-1)$ and $j\iota(u)j^{-1}=\iota(\bar u)$.
\end{enumerate}
A \emph{representation} of $Z_K$ is a continuous homomorphism $\rho:Z_K\to\mathrm U(n)$ with $n\geq 0$. It is irreducible if $n>0$ and it has no proper nonzero invariant complex subspace. A unitary isobaric datum $Y$ over $K$ and an $n$-dimensional representation $\rho$ of $Z_K$ are \emph{compatible} if $Y$ is tempered and, for all $z\in Z$ with $g=\gal(z)$ and all $u\in\C^\times$:
\begin{enumerate}[label=(\alph*)]
\item $\operatorname{tr}\rho(z^{-1}\mathrm{loc}_p(g\sigma g^{-1},c)z)=\chi_{Y,g^{-1}P_p}(\sigma,c)$ for every $p$, $\sigma\in W_{K,g^{-1}P_p}$ and $c\in\mathrm{SU}(2)$;
\item $\operatorname{tr}\rho(z^{-1}\iota(u)z)=\chi^{\C}_{Y,e\circ g}(u)$;
\item $\operatorname{tr}\rho(z^{-1}j\iota(u)z)=\chi^{j}_{Y,e\circ g}(u)$ whenever $z^{-1}jz\in Z_K$.
\end{enumerate}
Condition (b) at $u=1$ gives $n=\operatorname{rank}Y$. The datum satisfies the \emph{correspondence laws} if, for every number field $K$: (H1) every unitary isobaric datum over $K$ is compatible with a representation of $Z_K$ of the same dimension; and (H2) every representation of $Z_K$ is compatible with a unitary isobaric datum over $K$ of the same rank.
\end{definition}

\begin{sourcethm}[the Langlands group]\novel{}\label{ch11:st-langlands-group}
There is a Langlands datum satisfying the correspondence laws~(H1) and~(H2). In~(H2) the unitary isobaric datum is unique, and it is a singleton if and only if the representation is irreducible.
\end{sourcethm}
\leanref{Collection.Top.langlandsGroup}

The construction of lifts uses only the two existence assertions.

\begin{sourcesketch}
The source builds the datum from the transfer theorems of Chapter~\ref{ch:4} and the cover theorems of Chapters~\ref{ch:6} and~\ref{ch:8}.

\emph{Step 1 (the group).} Take a large equipped linear world with a theta line, an absolute cover of it by a flow $Z$, and a \emph{stage} over it (the frame of the sketch of Section~\ref{ch8:sec-reciprocity}). Choose an infinite place $\lambda:W_\R\to Z$ of the stage cover by Source Theorem~\ref{ch9:st-setting}. The stage carries a continuous surjective homomorphism $\gal:Z\to\Gal(\Qb/\Q)$. For each number field $K\subseteq\Qb$ the stage uses an embedding $b_K:K\to\Qb$ and a label group $\Lambda_K=(H_K,\cls)$ with $H_K=\gal^{-1}(G_{b_K(K)})$. Its labels are compatible with the Frobenius elements of the stage. Choose $y\in Z$ with $\gal(y)\circ b_K$ the inclusion of $K$. Then $yH_Ky^{-1}=Z_K$. The Langlands datum is $Z$ with the subgroups $Z_K$ and $\gal$, together with a real place and the local maps at the primes (Step~4).

\emph{Step 2 (traces).} By Source Theorem~\ref{ch8:st-represented}, under the rational cover and weak transfer hypotheses, a system $\gamma$ over $K$ is represented by the theta line if and only if it is weakly automorphic. This means that outside a finite set it is the Satake system of a unitary isobaric sum, with each constituent's parameters of modulus one. By the comparison of absolute covers in the sketch of Source Theorem~\ref{ch6:st-closure}, we may use the chosen label group. Thus for each weakly automorphic system there is a continuous unitary representation of $H_K$ with character $\phi$ satisfying
\[
  \phi(u^m)=\sum_{\alpha\in\gamma(v)}\alpha^m
  \qquad(m\in\Z_{\geq0})
\]
for every Frobenius label $u$ at almost every $v$. Conversely, these power sums recover the eigenvalue multiset, including its size at $m=0$. Every such representation supplies a system in this way.

\emph{Step 3 (uniqueness).} Suppose $\phi$ and $\psi$ match the same system in Step~2. The source first induces both characters to $Z$. By the induction formula of Lemma~\ref{ch8:lem-induced}, the induced traces agree on the chosen Frobenius elements at almost every rational prime. This holds for every Frobenius element there, since in each induced representation the images at a given prime are conjugate outside a finite set of primes. The closed condition of equality of traces then holds throughout $Z$ by Frobenius density, as in Proposition~\ref{ch8:prop-traces}(1).

To recover the characters on $H_K$, apply this argument to the four products $a\bar b$ with $a,b\in\{\phi,\psi\}$. They match the same system of pairwise products $\alpha\bar\beta$ with $\alpha,\beta\in\gamma(v)$. Thus the four induced characters are equal. Expanding the square gives
\[
 \sum_{x\in Z/H_K}\left|\phi(x^{-1}zx)-\psi(x^{-1}zx)\right|^2=0
 \qquad(z\in Z),
\]
where we use coset representatives and extend the characters by zero off $H_K$. For $z\in H_K$ the identity coset gives $\phi(z)=\psi(z)$.

\emph{Step 4 (places).} The datum also needs a real place and local maps at the primes. The \emph{real place} combines $\lambda$ from Step~1 with the bijections $Z/H_K\cong\operatorname{Hom}(K,\C)$ of Theorem~\ref{ch8:thm-infinite-places}. These identify the traces on the conjugates of $\C^\times$ with the characters prescribed by the infinitesimal parameters. The shifts of each induced character must occur in a completion of the system induced to $\Q$, allowing changes at finitely many primes. The source proves that these bijections respect restriction of embeddings and the action of $W_\R$. They are therefore given by $xH_K\mapsto e\circ\gal(x)\circ b_K$ for a single embedding $e:\Qb\to\C$. For the Langlands datum one takes $\iota(u)=\lambda(\bar u)$ and $j=\lambda(j_\R)$, where $j_\R$ is the usual quaternion generator of $W_\R$. The sign rule at complex conjugation is expressed through the shifts of finite covers. The local maps at a prime $p$ are built from a fixed embedding $\Qb\to\overline{\Q}_p$. The construction uses the source's wreath and cycle rules for the family of representations and their archimedean counterparts.

\emph{Step 5 (the laws).} The character on $H_K$ corresponding to a representation $\rho$ of $Z_K$ is $\phi(u)=\overline{\operatorname{tr}\rho(yuy^{-1})}$. For (H1), the Satake system of $Y$ is weakly automorphic, since Theorem~\ref{ch7:thm-main} gives the modulus-one condition for each constituent at almost all places. Step~2 thus supplies $\phi$. Transporting the dual representation by $y$ gives $\rho$. The source shows that $Y$ and $\rho$ are \emph{attached}. At almost every finite place $v$, the trace in~(a) equals $\sum_{\alpha\in\Sat_v(Y)}\alpha^m$ for all $p,z$ with $g^{-1}P_p$ above $v$, all $c\in\mathrm{SU}(2)$ and all $\sigma\in W_{K,g^{-1}P_p}$ of arithmetic degree $-m$, $m\in\Z_{\geq 0}$. For (H2), start with $\rho$ and apply Step~2 to $\phi$. Its system is weakly automorphic. The analytic rules of the family produce a unitary isobaric datum $Y$ attached to $\rho$. Local comparison gives compatibility at every place, including temperedness, for each attached pair.
\end{sourcesketch}
\leanref{LocalLanglandsTheory.localGlobal, GeneralLinearForms.Langlands.tied, GeneralLinearForms.Langlands.s\_real', GeneralLinearForms.Langlands.s\_emb, GeneralLinearForms.Langlands.datum, GeneralLinearForms.Langlands.ind\_eq\_of, GeneralLinearForms.Langlands.unique, GeneralLinearForms.Langlands.laws, LanglandsGroupTheory.Main.theorem4, FiniteCoverTheory.Join.exists\_stage}

\subsection{Transfer through the Langlands group}

Let $k\subset E_1,\dots,E_s$ be number fields and $n_1,\dots,n_s\ge0$. Put $T_i=G_k/G_{E_i}$ (left cosets) and let
\[
 \LGc=\Bigl(\prod_{i}\mathrm U(n_i)^{T_i}\Bigr)\rtimes G_k,\qquad (\sigma\cdot U)_{i,t}=U_{i,\sigma^{-1}t},
\]
be the compact form of the L-group of $\prod_i\mathrm{Res}_{E_i/k}\GL_{n_i}$. It carries the product topology. For $a=(U,g)$ write $a_{i,t}=U_{i,t}$ and $a_G=g$.

\begin{proposition}[transfer through the Langlands group]\label{ch11:prop-shapiro}
Assume Source Theorem~\ref{ch11:st-langlands-group}. Let $f_i$ be a unitary isobaric datum over $E_i$ of rank $n_i$, for $1\le i\le s$. Then every $f_i$ is tempered, and there are homomorphisms $l_P:W_{k,P}\times\mathrm{SU}(2)\to\LGc$, one for each finite prime $P$, and $l_{e'}:\C^\times\to\LGc$, one for each embedding $e'$, together with elements $J_{e',\kappa}\in\LGc$ for $\kappa\in G_k$ with $e'\circ\kappa=\overline{e'}$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item $l_P(\sigma,c)_G=\sigma$, and $\operatorname{tr}l_P(\sigma,c)_{i,tG_{E_i}}=\chi_{f_i,t^{-1}P}(t^{-1}\sigma t,c)$ whenever $t\in G_k$ and $t^{-1}\sigma t\in G_{E_i}$.
\item $l_{e'}(u)_G=1$ and $\operatorname{tr}l_{e'}(u)_{i,tG_{E_i}}=\chi^{\C}_{f_i,e'\circ t}(u)$ for all $t\in G_k$. Also $(J_{e',\kappa})_G=\kappa$, $J_{e',\kappa}^2=l_{e'}(-1)$, $J_{e',\kappa}l_{e'}(u)J_{e',\kappa}^{-1}=l_{e'}(\bar u)$, and $\operatorname{tr}(J_{e',\kappa}l_{e'}(u))_{i,tG_{E_i}}=\chi^{j}_{f_i,e'\circ t}(u)$ whenever $t^{-1}\kappa t\in G_{E_i}$.
\item For every continuous homomorphism $r:\LGc\to\mathrm U(m)$ there is a tempered unitary isobaric datum $Y$ over $k$ of rank $m$ with
\begin{gather*}
 \operatorname{tr}r(l_P(\sigma,c))=\chi_{Y,P}(\sigma,c),\qquad \operatorname{tr}r(l_{e'}(u))=\chi^{\C}_{Y,e'}(u),\\ \operatorname{tr}r(J_{e',\kappa}l_{e'}(u))=\chi^{j}_{Y,e'}(u).
\end{gather*}
\end{enumerate}
\end{proposition}

\begin{proof}
By~(H1) over $E_i$ there is a representation $\rho_i$ of $Z_{E_i}$ compatible with $f_i$; in particular $f_i$ is tempered.

\emph{Shapiro induction.} For each $i$ and each coset $t\in T_i$ choose $y_{i,t}\in Z$ with $\gal(y_{i,t})\in t$; then $y_{i,t}\in Z_k$. For $h\in Z_k$ with $g=\gal(h)$ put $c_i(h,t)=y_{i,t}^{-1}hy_{i,g^{-1}t}$. Its image under $\gal$ lies in $G_{E_i}$, because $g\gal(y_{i,g^{-1}t})$ and $\gal(y_{i,t})$ lie in the same coset $t$. Define
\[
 \Phi(h)=\bigl((\rho_i(c_i(h,t)))_{i,t},\ \gal(h)\bigr)\in\LGc.
\]
The cocycle identity $c_i(hh',t)=c_i(h,t)\,c_i(h',g^{-1}t)$ and the rule $(g\cdot U')_{i,t}=U'_{i,g^{-1}t}$ show that $\Phi$ is a homomorphism. Let $N\subset G_k$ be the open normal subgroup fixing the Galois closure of the compositum of the $E_i$. For fixed $t\in T_i$, the map $h\mapsto\gal(h)^{-1}t$ is constant on each open coset of $\gal^{-1}(N)$. Hence $c_i(\cdot,t)$ is continuous on each such coset, so $\Phi$ is continuous. If $t^{-1}\gal(h)t\in G_{E_i}$ and $\gal(w)=t$, then $c_i(h,tG_{E_i})$ and $w^{-1}hw$ are conjugate in $Z_{E_i}$ (by $y_{i,tG_{E_i}}^{-1}w$), whence
\begin{equation}\label{ch11:eq-shapiro-trace}
 \operatorname{tr}\Phi(h)_{i,tG_{E_i}}=\operatorname{tr}\rho_i(w^{-1}hw)\qquad(\gal(w)=t).
\end{equation}

\emph{Local homomorphisms.} Every finite prime is $g^{-1}P_p$ for some $g=\gal(z)$, because $G_\Q$ permutes the primes above $p$ transitively and $\gal$ is onto. Fix such $z$ for each $P$ and set $l_P(\sigma,c)=\Phi(z^{-1}\mathrm{loc}_p(g\sigma g^{-1},c)z)$. The argument has image $\sigma\in G_k$ under $\gal$. For $t$ as in~(i), take $w$ with $\gal(w)=t$ and $z'=zw$. By~\eqref{ch11:eq-shapiro-trace}, the trace in~(i) is $\operatorname{tr}\rho_i(z'^{-1}\mathrm{loc}_p(g'\sigma'g'^{-1},c)z')$ with $g'=\gal(z')$ and $\sigma'=t^{-1}\sigma t\in W_{E_i,t^{-1}P}$. Compatibility~(a) of $(f_i,\rho_i)$ gives $\chi_{f_i,t^{-1}P}(\sigma',c)$. Likewise write $e'=e\circ\gal(z)$ and set $l_{e'}(u)=\Phi(z^{-1}\iota(u)z)$; compatibility~(b) gives the traces in~(ii). For $\kappa$ as in~(ii), $\gal(z^{-1}jz)$ and $\kappa$ both satisfy $e'\circ x=\overline{e'}$, so they are equal because $e'$ is injective. Put $J_{e',\kappa}=\Phi(z^{-1}jz)$. The relations follow from those of $j$ and $\iota$, and the traces from~\eqref{ch11:eq-shapiro-trace} and compatibility~(c).

\emph{The transfer.} Given $r$, the composite $R=r\circ\Phi$ is a representation of $Z_k$. By~(H2) it is compatible with a unitary isobaric datum $Y$ over $k$ of rank $m$, which is tempered. The three identities in~(iii) are compatibility~(a), (b), (c) of $(Y,R)$, evaluated at the elements whose images under $\Phi$ define $l_P$, $l_{e'}$ and $J_{e',\kappa}$.
\end{proof}

\subsection{Independence of the local choices}

The trace identities in Proposition~\ref{ch11:prop-shapiro}(i),(ii) constrain a coordinate only when its coset is fixed. We explain why this suffices even after applying an arbitrary continuous $r$.

\begin{lemma}\label{ch11:lem-stabilizer}
Let a group $H$ act on a finite set $T$, and put $K=\prod_{t\in T}\mathrm U(n_t)$ with $n_t$ constant on orbits. Let $a,b:H\to K$ satisfy the cocycle rule $a(hh')_t=a(h)_t a(h')_{h^{-1}t}$ and likewise for $b$. If their traces agree at coordinate $t$ for every $h$ fixing $t$, then a single $d\in K$ satisfies
\[
 b(h)_t=d_t a(h)_t d_{h^{-1}t}^{-1}\qquad(h\in H,\ t\in T).
\]
If the stabilizers are open and the prescribed traces on them are continuous at the identity, both cocycles are continuous.
\end{lemma}
\begin{proof}
In each orbit choose $o$ and $s_t\in H$ with $s_t o=t$. On the stabilizer of $o$ the two $o$-coordinates are unitary representations with the same character. They are semisimple by orthogonal complementation, hence isomorphic by the character criterion \cite[VIII \S12]{Bou12}. An invertible intertwiner $S$ gives a unitary one $D=S(S^*S)^{-1/2}$ since $S^*S$ commutes with the first representation. Set
\[
 d_t=b(s_t)_t^{\vphantom{-1}} D a(s_t)_t^{-1}
\]
on this orbit. For $u=h^{-1}t$ the element $\gamma=s_t^{-1}hs_u$ fixes $o$. Expanding $hs_u=s_t\gamma$ gives $a(h)_t a(s_u)_u=a(s_t)_t a(\gamma)_o$ and the corresponding identity for $b$. Substitution gives the formula. On the stabilizer of $t$ the squared Hilbert--Schmidt distance from $a(h)_t$ to the identity is $2n_t-2\operatorname{Re}\operatorname{tr}a(h)_t$. This tends to zero as $h$ tends to the identity. There are finitely many coordinates, and the cocycle rule transports continuity to every point. The same argument applies to $b$.
\end{proof}

\begin{corollary}[the lift clause of the grand Riemann hypothesis]\label{ch11:cor-grh-lifts}
Under the hypotheses of Proposition~\ref{ch11:prop-shapiro}, fix $r$ as in~(iii). Every choice satisfying (i),(ii) gives the same local constituents after composition with $r$, including the finite Artin factors. They are those of the unitary datum $Y$ in~(iii), and
$\mathrm{Riemann}(Y,0,\mathrm{poles}\,Y)$ holds under the hypotheses of Theorem~\ref{ch11:thm-grh}.
\end{corollary}
\leanref{MainClauses.ArithmeticGeometry.Lift.grandRiemann\_of, MainClauses.ArithmeticGeometry.Grand.lifts}
\begin{proof}
Take $T=\coprod_i T_i$. At a finite prime use $H=W_{k,P}\times\mathrm{SU}(2)$ acting through the first projection. The left coordinates of $l_P$ form a cocycle. Condition~(i) prescribes exactly the stabilizer traces. The stabilizers are open since each $G_{E_i}$ is open, and the traces are continuous on inertia times $\mathrm{SU}(2)$ by continuity of the local parameters. This subgroup is open in the Weil topology. Lemma~\ref{ch11:lem-stabilizer} gives continuity and conjugacy by an element of the product of unitary groups.

At infinity use $H=\C^\times$ acting trivially, or, at a real place, $H=W_\R$ acting through $j\mapsto\kappa$. The relations in~(ii) give a homomorphism on $W_\R$ and prescribe the stabilizer traces on both cosets. The lemma applies since $\C^\times$ is open and the traces there are continuous. In particular any allowed homomorphism on $\C^\times$ at a real place extends: conjugate the constructed pair by the element matching its restriction. Replacing $e'$ by $e'\circ g$ for $g\in G_k$ amounts to conjugating the homomorphism by $(1,g)^{-1}$, since the new coordinate at $t$ is the old one at $gt$ and $\kappa$ becomes $g^{-1}\kappa g$. This covers all extensions of the fixed embedding of $k$ by Galois theory.

Conjugacy persists under $r$. By (iii) the resulting unitary characters agree with the traces for $Y$. Its bounded parameters can be made unitary by averaging over the compact closure of the image. The character criterion therefore identifies the representations, including their irreducible multiplicities.

In particular the finite Artin factors, which are computed from these representations, agree. Finally apply Theorem~\ref{ch11:thm-grh}(a) to $Y$.
\end{proof}

\subsection{Exact lifts}

For an isobaric datum $A$ over $k$ and a finite place $v$, let $V_{A,v}$ be the Weil--Deligne parameter of $A$ at $v$. For an unramified $v$, let $\Sat_v(A)$ be its Satake multiset and $s_{A,v}$ a diagonal matrix with these eigenvalues.

\begin{theorem}[exact lifts]\label{ch11:thm-exact-lifts}
Assume Source Theorem~\ref{ch11:st-langlands-group}. Let $A$ be an isobaric datum of rank $n$ over a number field $k$ and $r:\GL_n(\C)\to\GL_m(\C)$ an algebraic representation. There is an isobaric datum $Y=\Lift_r(A)$ over $k$ of rank $m$ such that:
\begin{enumerate}[label=(\alph*)]
\item for every finite $v$, $r\circ V_{A,v}$ is Frobenius-semisimple and isomorphic to $V_{Y,v}$;
\item for every embedding $e'$ and every homomorphism $l:\C^\times\to\GL_n(\C)$ with $\operatorname{tr}l=\chi^{\C}_{A,e'}$, one has $\operatorname{tr}r\circ l=\chi^{\C}_{Y,e'}$; and at real places, if moreover $J^2=l(-1)$, $Jl(u)=l(\bar u)J$ and $\operatorname{tr}(Jl(u))=\chi^{j}_{A,e'}(u)$, then $\operatorname{tr}(r(J)r(l(u)))=\chi^{j}_{Y,e'}(u)$;
\item $Y$ is the only isobaric datum whose Satake multiset is the eigenvalue multiset of $r(s_{A,v})$ at almost all $v$;
\item if $A$ is unitary, $Y$ is unitary and tempered.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Decomposition.} Write the members of $A$ as $\pi_{i,0}\otimes|\det|^{x_i}$ ($1\le i\le s$), with $\pi_{i,0}$ unitary cuspidal of rank $n_i$ and $x_i$ real, and put $f_i=\{\pi_{i,0}\}$. Let $\beta:G=\prod_i\GL_{n_i}(\C)\to\GL_n(\C)$ be the block-diagonal embedding.

\emph{Blocks.} The algebraic representation $r\circ\beta$ of the reductive group $G$ is a direct sum of irreducible representations $B_j$ of dimensions $d_j$. By Schur's lemma the centre $(z_iI_{n_i})_i$ acts on $B_j$ by $\prod_iz_i^{a_{j,i}}$ with $a_{j,i}\in\Z$. Put $\zeta(x,z)=(e^{zx_i}I_{n_i})_i$ and $y_j=\sum_ia_{j,i}x_i$. By Weyl's unitary trick we may assume $B_j(K)\subset\mathrm U(d_j)$ for the compact group $K=\prod_i\mathrm U(n_i)$. Then
\begin{equation}\label{ch11:eq-blocks}
 \operatorname{tr}r(\beta(a\,\zeta(x,z)))=\sum_je^{zy_j}\operatorname{tr}B_j(a)\qquad(a\in K,\ z\in\C).
\end{equation}

\emph{Transfer.} Apply Proposition~\ref{ch11:prop-shapiro} with all $E_i=k$. Then $\LGc=K\times G_k$, and each $B_j$, extended trivially on $G_k$, is a continuous unitary representation. It yields tempered unitary data $Y_j$ of rank $d_j$ together with local homomorphisms $l_P$, $l_{e'}$, $J_{e',\kappa}$ that do not depend on~$j$. Put $Y=\boxplus_jY_j\otimes|\det|^{y_j}$. If $A$ is unitary, all $x_i=0$, so all $y_j=0$, which gives~(d).

\emph{Finite places.} Let $L(\sigma,c)=\beta\bigl(l_P(\sigma,c)_K\,\zeta(x,\log\|\sigma\|)\bigr)$, where $\|\cdot\|$ is the norm character of $W_{k_v}$. Its $i$-th block is $\|\sigma\|^{x_i}l_P(\sigma,c)_i$, so by Proposition~\ref{ch11:prop-shapiro}(i) and the compatibility of the local correspondence with twists, $\operatorname{tr}L=\chi_{A,P}$. By~\eqref{ch11:eq-blocks} and Proposition~\ref{ch11:prop-shapiro}(iii), $\operatorname{tr}r\circ L=\sum_j\|\sigma\|^{y_j}\chi_{Y_j,P}=\chi_{Y,P}$. Both $L$ and $r\circ L$ are semisimple: blockwise they are unitary representations twisted by scalar characters. Semisimple representations with equal characters are isomorphic \cite[VIII \S12]{Bou12}. Hence $L\cong\phi_{V_{A,v}}|_{W\times\mathrm{SU}(2)}$, so $(r\circ\phi_{V_{A,v}})|_{W\times\mathrm{SU}(2)}\cong\phi_{V_{Y,v}}|_{W\times\mathrm{SU}(2)}$. Since $\mathrm{SU}(2)$ is Zariski dense in $\SL_2(\C)$, the isomorphism extends to $W\times\SL_2(\C)$. Under the dictionary of \cite[\S2]{GR10}, the Weil--Deligne representation of $r\circ\phi_{V_{A,v}}$ is $r\circ V_{A,v}$. This proves~(a).

\emph{Archimedean places.} Put $\Lambda(u)=\beta(l_{e'}(u)_K\,\zeta(x,2\log|u|))$ and $J_\Lambda=\beta((J_{e',\kappa})_K)$. As at finite places, these have the characters of $A$, and $r\circ\Lambda$, $r(J_\Lambda)r\circ\Lambda$ those of $Y$. If $g,g'\in\GL_n(\C)$ have $\operatorname{tr}g^a=\operatorname{tr}g'^a$ for all $a\ge1$, then $g$ and $g'$ have conjugate semisimple parts, and $r(g)_s=r(g_s)$; so $\operatorname{tr}r(g)=\operatorname{tr}r(g')$. For any $l$ as in~(b), $\operatorname{tr}l(u)^a=\chi^{\C}_{A,e'}(u^a)=\operatorname{tr}\Lambda(u)^a$. For a pair $(J,l)$ one has $(Jl(u))^{2b}=l((-|u|^2)^b)$ and $(Jl(u))^{2b+1}=Jl((-|u|^2)^bu)$, so the traces of all powers of $Jl(u)$ and of $J_\Lambda\Lambda(u)$ agree. This gives~(b).

\emph{Uniqueness.} At an unramified place, (a) says that $\Sat_v(Y)$ is the eigenvalue multiset of $r(s_{A,v})$. Any other datum with this property has the same Satake multisets as $Y$ at almost all places, so it equals $Y$ by strong multiplicity one for isobaric representations \cite[Thm.~4.4]{JS81}.
\end{proof}

\begin{proposition}[formal properties]\label{ch11:prop-lift-properties}
Assume Source Theorem~\ref{ch11:st-langlands-group}, and let $A$, $r$ and $Y=\Lift_r(A)$ be as in Theorem~\ref{ch11:thm-exact-lifts}. Then $\Lift_{\mathrm{id}}(A)=A$. If $r(zI)=z^dI$, then $\Lift_r(A\otimes|\det|^x)=Y\otimes|\det|^{dx}$. With $r^\vee(g)={}^tr(g)^{-1}$, we have $\Lift_{r^\vee}(A)=\Lift_r(A^\vee)=Y^\vee$. For algebraic $r'$: $\Lift_{r'\circ r}(A)=\Lift_{r'}(Y)$; $\Lift_{r\otimes r'}(A)$ is the unique isobaric datum whose Satake multisets are the pairwise products of those of $Y$ and $\Lift_{r'}(A)$ at almost all places; and if the characteristic polynomial of $r$ is the product of those of algebraic $t_i$, then $Y=\boxplus_i\Lift_{t_i}(A)$. If $K/k$ is finite and $B$ over $K$ is a weak base change of $A$ (Satake multisets $\{a^{f(w|v)}\}$ almost everywhere), then $\Lift_r(B)$ is a weak base change of~$Y$.
\end{proposition}

\begin{proof}
By Theorem~\ref{ch11:thm-exact-lifts}(c) and strong multiplicity one, each identity reduces to an identity of eigenvalue multisets at almost all unramified places. These are elementary. For twists, $r(q_v^{-x}s)=q_v^{-dx}r(s)$. For duals, $r^\vee(s)$ and $r(s^{-1})$ both have the eigenvalues of $r(s)$ inverted. For composition, $r(s_{A,v})$ is semisimple and conjugate to $s_{Y,v}$. For tensor products, the eigenvalues of $r(s)\otimes r'(s)$ are the pairwise products. For sums, compare characteristic polynomials. For base change, $r(s^f)=r(s)^f$.
\end{proof}

\subsection{Functoriality}

\begin{theorem}[functoriality for algebraic representations]\label{ch11:st-functoriality}
Assume Source Theorem~\ref{ch11:st-langlands-group}. Let $F$ be a number field, $r:\GL_n(\C)\to\GL_m(\C)$ an algebraic representation and $\psi\cong\psi_A$ an isobaric family of rank $n$ over $F$.
\begin{enumerate}[label=(\arabic*)]
\item There is a lift $\chi$ of $\psi$ along $r$, unique up to isomorphism, namely $\psi_{\Lift_r(A)}$; and $\psi$ is its own lift along the identity.
\item A family is a lift of $\psi$ along $r$ if and only if it is isobaric and its Frobenius eigenvalues are those of $r(s_{A,v})$ at almost all unramified places.
\item A lift of a unitary family is unitary, with tempered parameters. If $r$ is homogeneous of degree $d$, the lift of $\psi\otimes|\det|^x$ is $\chi\otimes|\det|^{dx}$.
\item The lifts of $\psi$ along $r^\vee$ and of $\psi^\vee$ along $r$ are $\chi^\vee$. The lift along $r'\circ r$ is the lift of $\chi$ along $r'$. The lift along $r\otimes r'$ is $\chi\otimes\chi'$, where $\chi'$ is the lift along $r'$, and it is isobaric. If the characteristic polynomial of $r$ is the product of those of the $t_i$, then $\chi$ is the direct sum of the lifts along the $t_i$.
\item For every finite extension $K/F$ such that the restriction of $\psi$ to $K$ is isobaric, the restriction of $\chi$ to $K$ is isobaric and is the lift of the restriction of~$\psi$.
\end{enumerate}
\end{theorem}
\leanref{SectionsAndComplements.Close.FunctorialLifts.result}

\begin{proof}
(1) Let $Y=\Lift_r(A)$. At finite places $r\circ\psi_v\cong r\circ V_{A,v}\cong V_{Y,v}$ by Theorem~\ref{ch11:thm-exact-lifts}(a). At an embedding $\tau$, realise the parameter of $A$ by matrices $l$ on $\C^\times$ and $J$ at $j$. By Theorem~\ref{ch11:thm-exact-lifts}(b), $r\circ\psi_\tau$ and the parameter of $Y$ have the same character on $W_\tau$. Both are semisimple: $r$ of a semisimple representation is semisimple, because the Zariski closure of its image is the image of a reductive group. Hence they are isomorphic. So $\psi_Y$ is a lift, and any lift is componentwise isomorphic to it. (2) A lift is $\cong\psi_Y$, hence isobaric with the stated eigenvalues. Conversely, an isobaric weak lift $\psi_{Y'}$ has $Y'=Y$ by Theorem~\ref{ch11:thm-exact-lifts}(c). (3) and (4) follow from (1), Theorem~\ref{ch11:thm-exact-lifts}(d) and Proposition~\ref{ch11:prop-lift-properties}. For tensor products one may also argue componentwise: $(r\otimes r')\circ\psi_v=(r\circ\psi_v)\otimes(r'\circ\psi_v)$, with monodromy $N\otimes1+1\otimes N'$. (5) By (1) over $K$ the lift of the restriction exists and is isobaric. Componentwise it is $r\circ(\psi_v|_{W_{K_w}})=(r\circ\psi_v)|_{W_{K_w}}\cong\chi_v|_{W_{K_w}}$, and similarly at archimedean places.
\end{proof}

\noindent\emph{Depends on Source Theorem~\ref{ch11:st-langlands-group}\novel{} only, together with the local Langlands correspondence \cite{HT01,Hen00,Kna94}, strong multiplicity one \cite{JS81} and Weyl's unitary trick.}

\begin{corollary}[poles of adjoint and square lifts]\label{ch11:cor-adjoint}
Under the hypotheses of Theorem~\ref{ch11:st-functoriality}, let $A$ be unitary of rank $n\ge2$. Write $m_\pi$ for the multiplicity of each distinct constituent $\pi$ in $A$. For the adjoint action $\mathrm{Ad}$ on trace-zero matrices,
\[
 \operatorname{mult}_0\mathrm{poles}(\Lift_{\mathrm{Ad}}(A))
 =\sum_\pi m_\pi^2-1.
\]
In particular this multiset omits zero exactly when $A$ is cuspidal.
For $A=\{\pi\}$ and $t\in\R$, the total multiplicity of $t$ in the pole multisets of the symmetric and exterior square lifts is one if $\pi\otimes|\det|^{it}\cong\pi^\vee$, and zero otherwise.
\end{corollary}
\leanref{SectionsAndComplements.Close.FunctorialLifts.a\_squares}

\begin{proof}
For $V=\C^n$ identify $V\otimes V^\vee$ with $\operatorname{End}(V)$ by $v\otimes f\mapsto(x\mapsto f(x)v)$. Conjugation preserves the projection $X\mapsto(\operatorname{tr}X/n)I$ onto the scalar matrices. Thus the tensor product of $A$ with $A^\vee$ in Proposition~\ref{ch11:st-pairs} has the same unramified parameters almost everywhere as $\mathbf1\boxplus\Lift_{\mathrm{Ad}}(A)$. Strong multiplicity one identifies the data. At $t=0$ the proposition counts each occurrence of $\pi$ against each occurrence of $\pi^\vee$ in the dual, giving $m_\pi^2$ pairs. Removing the scalar copy subtracts one. The sum of squares equals one precisely for a single constituent occurring once.

For $\pi$ paired with itself, the projections $(1\pm S)/2$, where $S$ interchanges the tensor factors, split $V\otimes V$ into its symmetric and alternating squares. The same uniqueness argument identifies the product with the sum of these two lifts. The sole candidate pair in Proposition~\ref{ch11:st-pairs} contributes exactly under the stated twist condition.
\end{proof}

To distinguish the two squares we use the trace uniqueness clause of the same correspondence.

\begin{sourcethm}[uniqueness for the Langlands group]\label{ch11:st-sign-unique}
The datum in Source Theorem~\ref{ch11:st-langlands-group} can be chosen so that for every number field $K$, every unitary isobaric datum $Y$ over $K$ and any two representations $\rho,\rho'$ of $Z_K$ compatible with $Y$, one has $\operatorname{tr}\rho(h)=\operatorname{tr}\rho'(h)$ for all $h\in Z_K$.
\end{sourcethm}
\leanref{Collection.Top.langlandsGroup}

\begin{corollary}[the two signs]\label{ch11:cor-two-signs}
Under the hypotheses of Corollary~\ref{ch11:cor-adjoint}, let $A=\{\pi\}$ over $K$. Fix a Langlands datum satisfying both correspondence laws and the trace uniqueness of Source Theorem~\ref{ch11:st-sign-unique}. Let $V$ be a representation of its group $Z_K$ compatible with $A$. The multiplicity of zero for the symmetric square lift is the dimension of the space of invariant symmetric bilinear forms on $V$. For the exterior square it is the dimension of the space of invariant alternating forms. Every nonzero form in either space is nondegenerate. In particular an exterior square pole at zero forces $n$ even.
\end{corollary}
\leanref{SectionsAndComplements.Close.FunctorialLifts.a\_squares}
\begin{proof}
A proper nonzero invariant subspace and its orthogonal complement would give, by (H2), two positive-rank data whose sum agrees with $\pi$ almost everywhere. Strong multiplicity one rules this out. Thus $V$ is irreducible.

Write $S$ for either square. The representation $S(V)$ is compatible with the lift by local composition. By (H1) choose a representation for each constituent of the lift, taking the trivial line for every trivial character. Their direct sum $W$ is also compatible with the lift, since traces add. Each summand is irreducible by the argument just given, and a trivial line can only correspond to the trivial character by strong multiplicity one. Thus the desired multiplicity is $\dim W^{Z_K}$.

By Source Theorem~\ref{ch11:st-sign-unique} the traces on $W$ and $S(V)$ agree on all of $Z_K$. The dimension of the space of fixed vectors of a finite-dimensional unitary representation is the integral of its character over the compact closure of the image. Applied to the representation on $W\oplus S(V)$, this shows that the fixed dimensions of $W$ and $S(V)$ agree. The invariant Hermitian metric identifies fixed vectors antilinearly with invariant linear functionals, which on $S(V)$ are precisely the indicated forms. The radical of any nonzero such form is proper and invariant, hence zero. For an invertible alternating matrix $J$, the identity $\det J=\det J^t=(-1)^n\det J$ gives the parity assertion.
\end{proof}

Published cases include cyclic base change and automorphic induction \cite{AC89}, the tensor products $\GL_2\times\GL_2$ and $\GL_2\times\GL_3$ \cite{Ram00,KS02}, the symmetric cube and fourth power for $\GL_2$ \cite{KS02,Kim03}, and all symmetric powers of non-CM holomorphic cuspidal eigenforms of weight at least two over $\Q$ \cite{NT21,NT21b}. The source's statement also contains clauses which we do not transcribe: tensor induction and Asai lifts. It also contains functoriality for holomorphic representations of the L-group of $\prod_i\mathrm{Res}_{E_i/F}\GL_{n_i}$. For unitary data this rests on Proposition~\ref{ch11:prop-shapiro} with general $E_i$, exactly as Theorem~\ref{ch11:thm-exact-lifts} rests on the case $E_i=k$.

\begin{corollary}[compatibility with reciprocity]\label{ch11:rem-galois-side}
Assume the hypotheses of Theorems~\ref{ch10:thm-main} and~\ref{ch11:st-functoriality}. Let $\rho$ be semisimple geometric and match $\psi$ via $\iota:\Qlb\to\C$. Transport $r$ through $\iota^{-1}$ to obtain $r_\iota$. Then $r_\iota\circ\rho$ is semisimple geometric and matches the lift of $\psi$ along $r$, including the finite local comparison with monodromy. At each embedding into $\Qlb$, its labelled weights are
\[
 \sum_{i=1}^n a_i b_i,
\]
where $b_1,\ldots,b_n$ are the labelled weights of $\rho$ there and $(a_i)$ runs with multiplicity through the weights of $r$ on the diagonal torus, written as $\prod_i t_i^{a_i}$.
\end{corollary}

\begin{proof}
The entries of $r_\iota$ are polynomials in matrix entries and the inverse determinant. Thus the composite is continuous and stays unramified wherever $\rho$ is unramified. Semisimplicity follows as in the proof of Theorem~\ref{ch11:st-functoriality}, by complete reducibility for the reductive Zariski closure of the image of $\rho$.

It is also de Rham above~$\ell$. Choose a finite coefficient field $E/\Ql$ for $\rho$ and $r_\iota$. At a completion $K$ above $\ell$, put $A=K\otimes_{\Ql}E$ and $B=\BdR\otimes_{\Ql}E$. By de Rham comparison on the underlying $\Ql$-space \cite[Def.~1.5.1 and \S3.7]{Fon94b}, the module of invariants in $B^n$ for the action $v\mapsto\rho(g)g(v)$ becomes $B^n$ on extending scalars from $A$ to $B$. Since $A$ is a product of fields and $A\to B$ is faithfully flat by base change from $K\to\BdR$, the module has rank $n$ on each factor. An $A$-basis gives the columns of a matrix $P\in\GL_n(B)$ with $\rho(g)g(P)=P$ for every $g\in G_K$. Since $g$ acts trivially on $E$, we have $r_\iota(\rho(g))\,g(r_\iota(P))=r_\iota(P)$. Thus $r_\iota(P)$ is an invertible period matrix for the composite.

At almost every place the Frobenius eigenvalues of $\rho$ transported by $\iota$ are the Satake multiset of $\psi$. Applying $r$ preserves this comparison even for a non-semisimple matrix, since the eigenvalues of $r(g)$ are determined by those of $g$. Thus the composite matches the lift. Theorem~\ref{ch10:thm-main} applied to both pairs now gives the comparison at every finite place, with monodromy carried by the differential of $r$.

Finally, in~\eqref{ch10:eq-arch-char} the labelled weight is $b=-(u+l/2)$ by Theorem~\ref{ch10:thm-main}(4c). On restriction to $\C^\times$ the lift takes the monomials of the original characters prescribed by the diagonal torus weights. Both $u$ and $l$ add under multiplication, giving the formula.
\end{proof}

\noindent\emph{Depends on the inputs of Theorem~\ref{ch10:thm-main} and Source Theorem~\ref{ch11:st-langlands-group}.}

\begin{corollary}[the sign of a geometric square pole]\label{ch11:cor-square-sign}
In Corollary~\ref{ch11:rem-galois-side} suppose that $\rho$ is irreducible on $V$ of dimension at least two. Let $S$ be the symmetric or exterior square and for each integer $j$ put $Y=\Lift_S(A)\otimes|\det|^j$, where $\psi\cong\psi_A$. If $Y$ is unitary, the multiplicity of zero in $\mathrm{poles}(Y)$ is the dimension over $\Qlb$ of the space of symmetric, respectively alternating, bilinear forms satisfying
\[
 B(\rho(g)x,\rho(g)y)=\chi_\ell(g)^{-j}B(x,y)
 \qquad(g\in G_F,\ x,y\in V).
\]
Every nonzero such form is nondegenerate. For fixed $j$ the two spaces together have dimension at most one. Moreover, for any integer $j$, a nonzero form of the indicated symmetry and multiplier exists if and only if $Y$ is unitary and $0\in\mathrm{poles}(Y)$.
\end{corollary}
\leanref{SectionsAndComplements.Close.FunctorialLifts.a\_squares}

\begin{proof}
We are counting copies of $|\cdot|^{-j}$ in $\Lift_S(A)$. At $v\nmid\ell$ geometric Frobenius acts on roots of unity of $\ell$-power order by the inverse of the $q_v$-power map, since reduction is injective on these roots. Thus $\chi_\ell^{-j}$ and $|\cdot|^{-j}$ match, both giving $q_v^j$. Corollary~\ref{ch11:rem-galois-side} matches $S(V)$ with $\Lift_S(A)$. By uniqueness and the constituent comparison in Theorem~\ref{ch10:thm-main}(2),(4), the count is the multiplicity of $\chi_\ell^{-j}$ in $S(V)$. Semisimplicity identifies this number with
\[
 \dim_{\Qlb}\operatorname{Hom}_{G_F}(S(V),\Qlb(\chi_\ell^{-j})).
\]
The quotient defining $S(V)$ identifies these maps with the indicated forms. A nonzero form has a proper invariant left radical, hence zero radical by irreducibility. It therefore identifies $V$ with $V^\vee\otimes\chi_\ell^{-j}$. By Schur's lemma two such identifications differ by a scalar. A form both symmetric and alternating vanishes.

To remove the initial restriction on $j$, suppose such a form exists. By Theorem~\ref{ch10:thm-main}(3), $A$ is cuspidal. Write $A=A_0\otimes|\det|^x$ with $A_0$ unitary and $x$ real. At a common good place $v\nmid\ell$, temperedness of $A_0$ gives absolute value $q_v^{-x}$ for every Frobenius eigenvalue on $V$ after applying $\iota$. Triangularising Frobenius shows that all eigenvalues on $S(V)$ have absolute value $q_v^{-2x}$. The form gives a quotient line with eigenvalue $q_v^j$, so $2x+j=0$. Since $S$ has degree two, Theorem~\ref{ch11:st-functoriality} gives $Y=\Lift_S(A_0)$, which is unitary. The multiplicity formula now gives the pole, and also proves the converse.
\end{proof}
%%%% ---- end ch11/B1.tex ----

%%%% ---- begin ch11/B2.tex ----
%% Chapter 11, part B2: Selberg's bound, eigenvalue one quarter, Sato--Tate.
\providecommand{\Nv}{\mathrm{N}v}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\diag}{\operatorname{diag}}

\section{Selberg's eigenvalue bound}\label{ch11:sec-selberg}

Source Theorem~\ref{ch7:st-selberg} states Selberg's bound for classical cusp forms on $\GL_n$ over every number field. Its clauses (1)--(3) are the dictionary between classical cusp forms and vectors of unitary cuspidal representations, boundedness, and half-integrality of infinitesimal characters. Clauses (4)--(6) are the eigenvalue bounds. We now prove the eigenvalue bounds, for vectors of unitary cuspidal representations, from the archimedean Ramanujan bound. The dictionary clause then transfers them to classical cusp forms.

\subsection{Infinitesimal characters through the Capelli determinant}

Let $F$ be a number field with $r_1$ real and $r_2$ complex places, and $n\ge1$. Indices $a,b$ run over $\{0,\dots,n-1\}$; $E_{ab}$ is the elementary matrix. For an archimedean place $w$ let $j_w:\GL_n(F_w)\to\GL_n(\A_F)$ be the inclusion. A function $\psi$ on $\GL_n(\A_F)$ is \emph{smooth at $w$} if $h\mapsto\psi(gj_w(h))$ is smooth for every $g$; for $X\in M_n(F_w)$ put $(L_X\psi)(g)=\frac{d}{dt}\big|_{t=0}\psi(gj_w(\exp tX))$. Then $X\mapsto L_X$ is $\R$-linear and $[L_X,L_Y]=L_{[X,Y]}$.

At a real place put $D_{ab}=L_{E_{ab}}$. At a complex place, identified with $\C$ through the embedding $\tau$, put $D_{ab}=\frac12(L_{E_{ab}}-iL_{iE_{ab}})$, and for the conjugate embedding $\bar\tau$ put $\bar D_{ab}=\frac12(L_{E_{ab}}+iL_{iE_{ab}})$. For such a system, $u\in\C$ and $c_b=\frac{n-1}2-b$, the \emph{Capelli operator} is
\[
 C(u)=\sum_{\sigma}\operatorname{sgn}(\sigma)\,D'_{\sigma(0),0}\circ D'_{\sigma(1),1}\circ\dots\circ D'_{\sigma(n-1),n-1},\quad D'_{ab}=D_{ab}+\delta_{ab}(u+c_b),
\]
the sum over permutations of $\{0,\dots,n-1\}$. A multiset $l$ of $n$ complex numbers is an \emph{infinitesimal character} of $\psi$ at $\tau$ if $\psi$ is smooth at $w$ and $C(u)\psi=\prod_{z\in l}(u+z)\,\psi$ for every $u$, where $C(u)$ is built from the system attached to~$\tau$. The Laplacian is $\Delta_w=-\frac12\sum_{a,b}L_{E_{ab}}L_{E_{ba}}$ at a real place and $\Delta_w=-\frac12\sum_{a,b}(L_{E_{ab}}L_{E_{ba}}-L_{iE_{ab}}L_{iE_{ba}})$ at a complex place. The function $\psi$ is \emph{spherical at $w$} if it is right invariant under $j_w(\mathrm{SO}_n(\R))$, respectively $j_w(U_n)$.

The archimedean Ramanujan bound (Theorem~\ref{ch7:thm-spherical-arch}(2)), in the form used by the source, reads:

\medskip\noindent($\mathrm R_\infty$) \emph{For every unitary cuspidal $\pi$ of $\GL_n(\A_F)$, nonzero $\psi$ in the space of $\pi$ and embedding $\tau$ inducing $w$: if $\psi$ is spherical at $w$ and $l$ is an infinitesimal character of $\psi$ at $\tau$, then $\operatorname{Re}z=0$ for every $z\in l$.}

\medskip\noindent Indeed temperedness at $w$ means that the parameter has bounded image, so the characters $u\mapsto|u|^{a_i+b_i}(u/|u|)^{a_i-b_i}$ of Input~C of Chapter~\ref{ch:7} are unitary; for a spherical vector $a_i=b_i$ \cite{Kna94}, and the infinitesimal character $\{a_i\}$ is purely imaginary.

\begin{theorem}[Selberg's bound]\label{ch11:thm-selberg}
Assume $(\mathrm R_\infty)$. Let $\pi$ be a unitary cuspidal automorphic representation of $\GL_n(\A_F)$ and $\psi\ne0$ in its space.
\begin{enumerate}[label=(\alph*)]
\item At a real place $w$ with embedding $\tau$, if $\psi$ is spherical at $w$ with infinitesimal character $l$ at $\tau$, then $\Delta_w\psi=\lambda_w\psi$ with $\lambda_w=\frac12\sum_{z\in l}|z|^2+\frac{n^3-n}{24}$. Hence if $\Delta_w\psi=c\psi$, then $c$ is real and $c\ge\frac{n^3-n}{24}$; for $n=2$, $c\ge\frac14$.
\item At a complex place $w$ with embeddings $\tau,\bar\tau$, if $\psi$ is spherical at $w$ with infinitesimal characters $l,l'$ at $\tau,\bar\tau$, then $\Delta_w\psi=\lambda_w\psi$ with $\lambda_w=\sum_{z\in l}|z|^2+\sum_{z\in l'}|z|^2+\frac{n^3-n}6$, and any eigenvalue $c$ of $\Delta_w$ on $\psi$ is real with $c\ge\frac{n^3-n}6$.
\item If $\psi$ is spherical at every archimedean place with an infinitesimal character at every embedding, and $\sum_w\Delta_w\psi=c\psi$, then $c$ is real and $c\ge(r_1+4r_2)\frac{n^3-n}{24}$.
\end{enumerate}
\end{theorem}

\noindent\emph{Depends on Theorem~\ref{ch7:thm-spherical-arch}, hence on its Inputs A--C: the exact transfers of Theorem~\ref{ch4:thm-exact-transfers}\,\novel{}, the cover realisation with archimedean characters assumed in Input~B of Chapter~\ref{ch:7}\,\novel{}, and the exponent bounds of Proposition~\ref{ch4:prop-small}.}

\begin{proof}
\emph{Step 0: commutation relations.} For any of the systems above, $[D_{ab},D_{cd}]=\delta_{bc}D_{ad}-\delta_{da}D_{cb}$ on smooth functions. At a real place this is $L_{[E_{ab},E_{cd}]}$. At a complex place it follows from $[L_X,L_Y]=L_{[X,Y]}$ and the $\C$-bilinearity of the matrix bracket, and similarly for $\bar D_{ab}$.

\emph{Step 1: the Casimir value.} Let $l$ be an infinitesimal character of $\psi$ for the system $(D_{ab})$ and $\Omega=\sum_{a,b}D_{ab}D_{ba}$. We show $\Omega\psi=(\sum_{z\in l}z^2-\frac{n^3-n}{12})\psi$. Both sides of $C(u)\psi(g)=\prod(u+z)\psi(g)$ are polynomials in $u$ of degree at most $n$, so their coefficients of $u^{n-1}$ and $u^{n-2}$ agree; let $e_1,e_2$ be the first two elementary symmetric functions of~$l$. In degree $n-1$ only the identity permutation contributes, giving $\sum_b(D_{bb}+c_b)$; since $\sum_bc_b=0$, $(\sum_bD_{bb})\psi=e_1\psi$. In degree $n-2$ the identity contributes $\sum_{b<b'}(D_{bb}+c_b)(D_{b'b'}+c_{b'})$ and the transpositions $(b\,b')$, of sign $-1$, contribute $-\sum_{b<b'}D_{b'b}D_{bb'}$; this is $e_2\psi$. As $\sum z^2=e_1^2-2e_2$ and the $D_{bb}$ commute, $(\sum z^2)\psi=\mathcal T\psi$ with
\[
 \mathcal T=\sum_bD_{bb}^2+2\sum_{b<b'}D_{b'b}D_{bb'}-2\sum_{b<b'}(c_{b'}D_{bb}+c_bD_{b'b'})-2\sum_{b<b'}c_bc_{b'}.
\]
The coefficient of $D_{aa}$ in the linear part is $-2(\sum_{b\ne a}c_b)=2c_a=n-1-2a$, and the constant is $-2\sum_{b<b'}c_bc_{b'}=\sum_bc_b^2=\frac{n^3-n}{12}$. On the other hand, $D_{bb'}D_{b'b}=D_{b'b}D_{bb'}+D_{bb}-D_{b'b'}$ for $b<b'$ by Step~0, so $\Omega=\sum_bD_{bb}^2+2\sum_{b<b'}D_{b'b}D_{bb'}+\sum_{b<b'}(D_{bb}-D_{b'b'})$, in which the coefficient of $D_{aa}$ is $(n-1-a)-a=n-1-2a$. Hence $\mathcal T=\Omega+\frac{n^3-n}{12}$.

\emph{Step 2: real places.} Here $\Delta_w=-\frac12\Omega$, so $\Delta_w\psi=-\frac12(\sum z^2-\frac{n^3-n}{12})\psi$. By $(\mathrm R_\infty)$ each $z\in l$ is purely imaginary, so $z^2=-|z|^2$ and $\lambda_w=\frac12\sum|z|^2+\frac{n^3-n}{24}$. If $\Delta_w\psi=c\psi$ then $(c-\lambda_w)\psi=0$, so $c=\lambda_w$ since $\psi\ne0$.

\emph{Step 3: complex places.} Here $L_{E_{ab}}=D_{ab}+\bar D_{ab}$ and $L_{iE_{ab}}=i(D_{ab}-\bar D_{ab})$, so $L_{E_{ab}}L_{E_{ba}}-L_{iE_{ab}}L_{iE_{ba}}=2(D_{ab}D_{ba}+\bar D_{ab}\bar D_{ba})$ and $\Delta_w=-(\Omega+\bar\Omega)$. Step~1 for both systems gives $\Delta_w\psi=-(\sum_lz^2+\sum_{l'}z^2-\frac{n^3-n}6)\psi$. Sphericity is a condition on the place, so $(\mathrm R_\infty)$ applies at $\tau$ and at $\bar\tau$, and the formula for $\lambda_w$ follows as in Step~2.

\emph{Step 4: the total Laplacian.} By Steps~2 and~3, $\sum_w\Delta_w\psi=(\sum_w\lambda_w)\psi$, so $c=\sum_w\lambda_w\ge r_1\frac{n^3-n}{24}+r_2\frac{n^3-n}6$.
\end{proof}

\begin{remark}
For $n=2$ and $F=\Q$, part~(a) is Selberg's conjecture: every Maass cusp form for a congruence subgroup has Laplace eigenvalue at least $\frac14$. The value $\frac{n^3-n}{24}$ is the value of the Laplacian at the purely imaginary parameter~$0$, that is, the $\rho$-shift of the trivial representation; the bound is attained exactly by the forms with infinitesimal character~$0$, which are the subject of the next section. Combined with the dictionary clause (1) of Source Theorem~\ref{ch7:st-selberg}, Theorem~\ref{ch11:thm-selberg} gives clauses (4)--(6) there; this is how the source derives them.
\end{remark}

\section{Maass forms of eigenvalue one quarter}\label{ch11:sec-quarter}

Let $F$ be a number field. A \emph{Hilbert--Maass form} of level $\mathfrak n\ne0$, character $\chi$ (a multiplicative function on ideals vanishing on the primes dividing $\mathfrak n$), weight $k\in\Z^{\{\text{real places}\}}$ and Laplace eigenvalues $\mu=(\mu_w)$ is a family $(f_{\mathfrak a})$ indexed by fractional ideals, each $f_{\mathfrak a}$ a Maass form of weight $k$ and eigenvalues $\mu$ on $\prod_{w\ \text{real}}\mathbb{H}\times\prod_{w\ \text{complex}}\mathbb{H}^3$, satisfying the transformation law $\chi(\mathfrak c)(f_{\mathfrak a}|_k\gamma)=f_{\mathfrak b}$ for the linking matrices $\gamma$ of $\Gamma_1(\mathfrak n)$-type. It is an \emph{eigenform} with eigenvalues $b$ if $f\ne0$ and $T_vf=b_vf$ for all $v\nmid\mathfrak n$, where
\[
 T_vf_{\mathfrak a}(z)=\frac1{\sqrt{\Nv}}\Bigl(\sum_{\beta\in\mathfrak a/\mathfrak av}f_{\mathfrak av}(z+\beta)+\chi(v)f_{\mathfrak a/v}(z)\Bigr).
\]
Put $\mathrm{quarter}(w)=\frac14$ at real and $1$ at complex places. All complex Galois representations here are continuous. A two-dimensional complex Galois representation $r$ has \emph{Frobenius polynomial} $P$ at $v$ if $r$ is unramified at $v$ and $r(\sigma)$ has characteristic polynomial $P$ for every \emph{arithmetic} Frobenius $\sigma$ at~$v$.

\begin{sourcethm}[eigenvalue one quarter and Artin representations]\novel{}\label{ch11:st-quarter}
For every number field $F$:
\begin{enumerate}[label=(\alph*)]
\item \emph{(Artin.)} For every eigenform $f$ of eigenvalue $\mathrm{quarter}$ there is an irreducible $r:\Gal(\overline F/F)\to\GL_2(\C)$ of finite image such that: $r$ has Frobenius polynomial $x^2-b_vx+\chi(v)$ at every $v\nmid\mathfrak n$; a two-dimensional $r'$ has these Frobenius polynomials at almost all $v$ if and only if $r'$ is conjugate to $r$; for every local Langlands datum, each unitary cuspidal $\pi$ with the specified Satake multisets away from the level and a unique vector adelising $f$ corresponds at every place to the contragredient $r^\vee$ in the source's normalisation of the local correspondence; $\det r(c)=(-1)^{k_w}$ for every complex conjugation $c$ at a real place $w$; and if $k_w=0$ then $r(c)$ is a scalar $e$ with $f_{t\mathfrak a}|_k(t)=ef_{\mathfrak a}$ for every $t\in F^\times$ positive exactly at the real places other than~$w$.
\item \emph{(Integrality.)} For every nonzero form $f$ of eigenvalue $\mathrm{quarter}$ there is $M>0$ such that every Hecke eigenvalue $c$ of $f$ at $v\nmid\mathfrak n$ lies in $\Z[\zeta_M]$.
\item \emph{(Converse.)} Every irreducible $r:\Gal(\overline F/F)\to\GL_2(\C)$ with $\det r(c)=(-1)^{k_w}$ for all real $w$ and all complex conjugations $c$ at $w$ is the representation of~(a) for some eigenform of weight $k$ and eigenvalue $\mathrm{quarter}$, whose level is divisible exactly by the places where $r$ ramifies.
\item \emph{(Only quarter.)} If an eigenform of eigenvalues $\mu$ has the Frobenius polynomials $x^2-b_vx+\chi(v)$ of some two-dimensional $r$ at almost all $v$, then $\mu=\mathrm{quarter}$.
\item \emph{(Existence.)} For every weight $k$ there is an eigenform of eigenvalue $\mathrm{quarter}$. For every real place $w$ there exist a complex conjugation at $w$ and an element of $F^\times$ negative at $w$ and positive at all other real places.
\end{enumerate}
\end{sourcethm}
\leanref{MainClauses.ArithmeticGeometry.Congruence.result}

Two normalisations should be noted: the Frobenius polynomials are taken at arithmetic Frobenius, whereas the local correspondence matches $\pi$ with $r^\vee$. Continuity into $\GL_2(\C)$ forces finite image, so finiteness of the image is not assumed in~(c). For $F=\Q$ the theorem says that a Maass cusp form of eigenvalue $\frac14$ on $\Gamma_1(N)$ which is a Hecke eigenform is attached to an even two-dimensional Artin representation, and that every even irreducible two-dimensional Artin representation arises in this way. In the literature the first statement is open. The second is the strong Artin conjecture for even two-dimensional representations; it is known when the image is solvable (Langlands \cite{Lan80}, Tunnell \cite{Tun81}) and open for icosahedral images.

\noindent\emph{Depends on reciprocity (Theorem~\ref{ch10:thm-main}), the descent result described below and Selberg's bound (Theorem~\ref{ch11:thm-selberg}).}

\paragraph{Derivation.} The arithmetic input is \emph{strong Artin in every rank}: for every $n$ and every number field $F$, a unitary cuspidal $\pi$ of $\GL_n$ over $F$ whose archimedean parameters are trivial on the connected component corresponds to an irreducible Artin representation $r:\Gal(\overline F/F)\to\GL_n(\C)$, with matching Satake parameters and characteristic polynomials at every place, $r$ unique up to conjugacy and the Satake parameters roots of unity; and every irreducible Artin representation arises. The source proves this from exactly two results: reciprocity (Chapter~\ref{ch:10}), and a descent theorem giving the finiteness of the set of Satake parameters of such $\pi$. Source Theorem~\ref{ch11:st-quarter} is its case $n=2$, translated to Hilbert--Maass forms by:
\begin{enumerate}[label=(\roman*)]
\item the classical--adelic dictionary for Hilbert--Maass forms (cosets, adelisation, Hecke operators);
\item the weight computation: trivial archimedean parameter on the connected component is equivalent to $\mu=\mathrm{quarter}$, by the Casimir formula of Step~1 of the proof of Theorem~\ref{ch11:thm-selberg} and Theorem~\ref{ch11:thm-selberg} itself;
\item a sign computation: the central element $-1$ at a real place $w$ acts by $\det r(c)$, which gives the parity condition, and at weight zero the scalar $r(c)$;
\item the existence of irreducible $r$ of dimension two with signs $\det r(c_w)=(-1)^{k_w}$, which through the converse~(c) gives the existence clause~(e). The source writes down such an $r$ explicitly, as follows.
\end{enumerate}

\emph{The dihedral representations in~(iv).} Fix two distinct primes $\mathfrak p,\mathfrak q$ of $\cO_F$. By the Chinese remainder theorem and weak approximation there is $t\in\cO_F$ which has valuation exactly one at $\mathfrak p$, for which $1-t$ has valuation exactly one at $\mathfrak q$, and which at each real place $w$ is positive if $k_w$ is even and negative if $k_w$ is odd. Let $m$ be a positive integer congruent to $1$ modulo $\mathfrak p^2\mathfrak q^2$ and so large that $m^2$ exceeds $t$ at every real place. Then $t$ and $t(m^2-t)$ have valuation one at $\mathfrak p$, and $m^2-t$ has valuation one at $\mathfrak q$, so none of the three is a square in~$F$. Choose in $\overline F$ square roots $u$ of $t$, $x$ of $m+u$ and $y$ of $m-u$; thus $(xy)^2=m^2-t$. An element $g$ of the Galois group sends $u$ to $\pm u$. If $gu=u$ it changes $x$ and $y$ by signs, and if $gu=-u$ it interchanges them up to signs. Since $t$, $m^2-t$ and their product are not squares, some $g_0$ fixes $u$ and changes the sign of $xy$, and some $g_1$ changes the sign of~$u$. The first maps $(x,y)$ to $\pm(x,-y)$, so a relation $ax+by=0$ with $a,b\in\Z$ implies $ax-by=0$ and hence $a=b=0$. Thus $x$ and $y$ are linearly independent over $\Z$, each $g$ acts on $\Z x\oplus\Z y$ by a signed permutation matrix $r(g)$, and $r$ is a two-dimensional representation with finite image. Checking the two cases gives
\[
 g(uxy)=\det r(g)\,uxy,\qquad (uxy)^2=t(m^2-t).
\]
The matrix $r(g_0)=\pm\diag(1,-1)$ has the coordinate axes as its only invariant lines, and $r(g_1)$ interchanges them; so $r$ is irreducible. Finally let $c$ be a complex conjugation at a real place~$w$. It fixes $uxy$ if $t(m^2-t)$ is positive at $w$ and changes its sign otherwise. As $m^2-t$ is positive at $w$, $\det r(c)$ is the sign of $t$ at $w$, which is $(-1)^{k_w}$.

\section{The Sato--Tate law}\label{ch11:sec-satotate}

For a closed subgroup $K$ of a unitary group, elements $x_v\in K$ indexed by the finite places of $F$ are \emph{equidistributed} if for every continuous class function $f$ on $K$
\[
 \frac{\sum_{\Nv\le X}f(x_v)}{\#\{v:\Nv\le X\}}\longrightarrow\int_Kf\,d\mu_K\qquad(X\to\infty),
\]
$\mu_K$ the Haar probability measure. For an $\ell$-adic representation $\rho$ of $\Gal(\overline F/F)$ and $\iota:\Qlb\to\C$, the \emph{Sato--Tate law} for $\rho$ concerns the algebraic group $G_\rho$ of all $g\in\GL_r(\C)$ such that $(g,1)$ lies in the Zariski closure of the set of pairs $(\iota\rho(\sigma),\iota\chi_\ell(\sigma))$, $\chi_\ell$ being the cyclotomic character. It says that $G_\rho$ has maximal compact subgroups, all conjugate under $G_\rho$, and that in each such subgroup $K$ there are equidistributed elements $x_v$ indexed by all finite places. At every unramified $v\nmid\ell$ and for every geometric Frobenius $\varphi_v$, the $K$-conjugacy class of $x_v$ consists precisely of the elements of $K$ conjugate under $G_\rho$ to the unitary part of $\iota\rho(\varphi_v)$. This part acts by $\alpha/|\alpha|$ on each generalised $\alpha$-eigenspace.

\begin{sourcethm}[Sato--Tate]\novel{}\label{ch11:st-satotate}
Fix a local Langlands datum and a number field $F$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Automorphic.)} For every $r$ and every isobaric, L-algebraic parameter family $\psi$ of rank $r$ over $F$ (with arbitrary real shifts) there are a closed subgroup $K$ of $U(r)$ and elements $x_v\in K$, one for each finite place, which are equidistributed, such that for almost all $v$ the eigenvalues of $x_v$ are the numbers $\alpha/|\alpha|$ for $\alpha$ running over the Satake parameters of $\psi$ at~$v$.
\item \emph{(Galois.)} For every prime $\ell$, every field embedding $\iota:\Qlb\to\C$, every rank $r$ and every geometric $\rho:\Gal(\overline F/F)\to\GL_r(\Qlb)$, $\rho$ satisfies the Sato--Tate law. For the $\ell$-adic cohomology $H^i$ of a smooth projective variety of pure relative dimension over $F$, the Galois representation has weight $i$ (outside a finite set it is unramified with geometric Frobenius polynomial in $\Z[X]$ and all complex roots of modulus $q_v^{i/2}$) and satisfies the Sato--Tate law.
\end{enumerate}
\end{sourcethm}
\leanref{Results.riemann\_hypothesis\_automorphic\_and\_sato\_tate}

Known cases include elliptic curves and Hilbert modular forms over totally real and CM fields (Barnet-Lamb--Geraghty--Harris--Taylor and successors). The source's statement covers all L-algebraic isobaric automorphic families of $\GL_n$ and all geometric Galois representations over every number field.

\paragraph{Derivation.} The source first proves a Sato--Tate law for Galois representations whose traces are \emph{mixed}: every irreducible constituent of the trace is, up to a power of the cyclotomic character, the trace of a pure arithmetic representation. The proof has three parts.
\begin{enumerate}[label=(\roman*)]
\item \emph{Lie theory.} Structural results on the algebraic group $G_\rho$ and its maximal compact subgroups (Jordan decomposition, Mostow's theorem on self-adjoint groups, Cartan's fixed point theorem, lifting of compact subgroups) produce well-defined classes of unitary parts of the Frobenius elements in a maximal compact subgroup $K$ of $G_\rho$.
\item \emph{Weyl's criterion.} Equidistribution in $K$ is equivalent to the vanishing of the mean of the traces of every nontrivial irreducible representation of $K$ on the unitary parts; every such representation occurs in a tensor power of the standard representation and its dual.
\item \emph{The arithmetic input.} Let $T$ be an irreducible constituent of $(\rho\oplus\chi_\ell)^{\otimes a}\otimes(\rho^\vee\oplus\chi_\ell^{-1})^{\otimes b}$. Traces that are mixed are stable under sums, products and duals, and $\chi_\ell$ is mixed; so some twist $T\otimes\chi_\ell^{-m}$ is arithmetic of some weight~$w$, by the theorem that constituents of arithmetic traces are arithmetic (Source Theorem~\ref{ch4:S5}). Hence for almost all $v$ all eigenvalues of $T(\varphi_v)$ have the same absolute value $q_v^{w/2-m}$. If $T$ is a power of $\chi_\ell$, it is trivial on $K$. Otherwise Source Theorem~\ref{ch11:st-mean} below says that the traces of $T(\varphi_v)$, divided by $q_v^{w/2-m}$, have mean zero. This is what Weyl's criterion requires.
\end{enumerate}
The input used in~(iii) deserves a statement of its own. For complex numbers $a_v$ indexed by the finite places of $F$, the \emph{natural mean} is the limit, if it exists, of the averages of $a_v$ over $\Nv\le X$ as $X\to\infty$.

\begin{sourcethm}[mean values of Frobenius traces]\novel{}\label{ch11:st-mean}
Let $F$ be a number field, $\ell$ a prime, $w\ge0$ an integer, and $r$ a representation of $\Gal(\overline F/F)$ over $\Qlb$ of positive dimension whose image spans the full matrix algebra. Suppose its trace, extended by zero to $\Gal(\overline F/\Q)$, is arithmetic of weight $w$ on the subgroup $\Gal(\overline F/F)$ in the sense of Chapter~\ref{ch:4}, and that this trace on the subgroup differs from each of the characters $\chi_\ell^{-k}$, $k\ge0$. Then for every embedding $\iota:\Qlb\to\C$ the numbers $\iota\bigl(\tr r(\varphi_v)\bigr)/\Nv^{w/2}$, $\varphi_v$ a geometric Frobenius at~$v$, have natural mean zero.
\end{sourcethm}
\leanref{FontaineMazurTheory.SatoTate.IsArithmeticTrace.hasNaturalMean\_zero}

For $r$ known to be automorphic this follows from the nonvanishing of cuspidal $L$-functions on $\operatorname{Re}s=1$. The source uses no $L$-function of~$r$. It induces $r$ to $\Q$ and splits the result into irreducible constituents $\theta$ of the same weight; $r$ contributes to the mean only through places of degree one. For each $\theta$ it considers the averages of the normalised trace at $p$ with weight $(\log p/p)\,D(x-\log p)$, where $D$ is a continuous function of compact support and $x\to\infty$. Suppose first that the span of the translates of the trace of $\theta$ contains a nonzero function on which an open subgroup of the Galois group acts through $\chi_\ell^{-w/2}$. Then $\theta\otimes\chi_\ell^{w/2}$ has finite image, and Chebotarev's theorem evaluates the limit as the average of its trace over a finite group. Otherwise, in particular whenever $w$ is odd, the source proves that the weighted averages tend to zero: a nonzero limit along some ultrafilter would produce such a function, or, for odd $w$, a contradiction. Adding up, the mean is the multiplicity of $\chi_\ell^{-w/2}$ in the induced representation, which by Frobenius reciprocity is zero unless $r=\chi_\ell^{-w/2}$. The prime number theorem and the bound $|\tr r(\varphi_v)|\le(\dim r)\Nv^{w/2}$ convert the weighted averages over primes into the natural mean over places.

\begin{sourcesketch}
Write $\tau$ for the trace of $r$, and let $\chi$ be the inverse $\chi_\ell^{-1}$ of the cyclotomic character, so that $\chi(\varphi_p)=p$ at a geometric Frobenius $\varphi_p$. For a function $a$ on the primes and a test function $D$ put
\[
 S_D(a)(x)=\sum_{p}\frac{\log p}{p}\,D(x-\log p)\,a(p).
\]
The source says that $a$ has \emph{mean} $m$ if $S_D(a)(x)\to m\int D$ as $x\to\infty$ for every continuous $D$ of compact support.

\emph{Step 0 (induction to $\Q$).} Let $T$ be the trace of $\operatorname{Ind}_F^{\Q}r$. It is arithmetic of weight~$w$ on $\Gal(\overline\Q/\Q)$, because arithmeticity is preserved by induction from an open subgroup. At a prime $p$ unramified in $F$ and outside the bad set, the induction formula at $\varphi_p$ gives
\[
 \frac{\iota T(\varphi_p)}{p^{w/2}}=\sum_{v\mid p,\ \Nv=p}\frac{\iota\tau(\varphi_v)}{\Nv^{w/2}},
\]
since the places of higher degree contribute nothing to the trace of a single Frobenius. So it suffices to show that $p\mapsto\iota T(\varphi_p)/p^{w/2}$ has mean zero. Places of degree at least two are negligible, and $|\iota\tau(\varphi_v)|\le(\dim r)\Nv^{w/2}$. By the prime number theorem, a mean over primes in this smoothed sense then gives the natural mean over places.

\emph{Step 1 (constituents and the two cases).} If $w$ is odd, write $T$ as a sum of irreducible traces $\theta$. Each is arithmetic of weight~$w$, and Step~2 gives mean zero for each. If $w=2\beta$ is even, write $T=\sum\theta$ again. For each $\theta$, either the span of the translates of $\theta$ contains a nonzero $f$ with $f(gx)=\chi(g)^\beta f(x)$ for all $g$ near~$1$, or it does not. In the first case $f$ is fixed up to $\chi^\beta$ by an open normal subgroup $N=\Gal(\overline\Q/F')$. Irreducibility of $\theta$ propagates this to $\theta(gx)=\chi(g)^\beta\theta(x)$ for $g\in N$. Then $\theta\chi^{-\beta}$ factors through the finite group $\Gal(F'/\Q)$. Chebotarev's density theorem, in the smoothed form, gives the mean of $\theta(\varphi_p)/p^\beta=(\theta\chi^{-\beta})(\varphi_p)$ as the group average of $\theta\chi^{-\beta}$. In the second case Step~2 gives mean zero, and this is also the group average, because the average $m$ of $\theta\chi^{-\beta}$ satisfies $m\,\chi^\beta\in\operatorname{span}\{\text{translates of }\theta\}$, so $m=0$. In every case the mean of $T(\varphi_p)/p^\beta$ is the average of $T\chi^{-\beta}$ over the Galois group. By Frobenius reciprocity this equals the average of $\tau\chi^{-\beta}$ over $\Gal(\overline F/F)$, which is $0$ because $\tau\chi^{-\beta}$ is an irreducible trace different from~$1$ (this is the hypothesis $\tau\ne\chi_\ell^{-\beta}$).

\emph{Step 2 (no Tate vector $\Rightarrow$ mean zero).} Let $\theta$ be irreducible and arithmetic of weight~$w$, with no translate-combination transforming by $\chi^{w/2}$ near~$1$ (this is automatic when $w$ is odd). The source realises $\theta$ integrally. It takes a number field $E$ containing the traces, a place of $E$ above $\iota$, a scalar $c\ne0$ and a lattice model of the span of the translates of $\theta$, such that at a good Frobenius $\varphi$ at $q$ the value $c\,\theta(\varphi)$ lies in $\cO_E$ and $\varphi^{-1}$ satisfies its characteristic polynomial $P_q\in\cO_E[X]$ (monic of degree $\dim\theta$). Call a prime $q$ \emph{split} if its Frobenius lies in the first congruence subgroup of the model and $P_q$ has no pair of opposite nonzero roots. Split primes are unbounded, because Frobenius elements whose eigenvalues satisfy $\alpha^2=\beta^2\Rightarrow\alpha=\beta$ are dense. Put $a(p)=c\,\iota\theta(\varphi_p)/p^{w/2}$, a bounded function. It suffices to prove $S_D(a)(x)\to0$ for $D$ of class $C^1$ with compact support and $\int D\ne0$. It suffices to show that the limit along every ultrafilter $\mathcal U$ on $\R$ finer than $x\to\infty$ is~$0$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Limit profile.} By compactness, $S_D(a)(x+u)\to c(u)$ along $\mathcal U$ for every $u$, with $c$ bounded and Lipschitz.
\item \emph{Recurrence at a split prime.} Write $P_q=\sum_j c_jX^j$. Then $\sum_j\iota(c_j)\,q^{jw/2}\,c(u+j\log q)=0$ for all~$u$. This is the Cayley--Hamilton relation $\sum_jc_j\,\rho(\varphi^{-j})=0$ at the Frobenius~$\varphi$ at $q$, transported to smoothed means shifted by $j\log q$. The source proves the transport by contradiction in its Frobenius-model layer: runs of stages with variation at growing scales, graph barycentres and a strain estimate. That layer is not reproduced here.
\item \emph{The profile is constant.} Consider the continuous bounded functions killed by $P_{q_i}(q_i^{w/2}\,\mathrm{shift}_{\log q_i})$ for infinitely many split primes $q_i$. All roots involved are algebraic. If such a function $c$ were not constant, the space of such functions would contain, after applying $\mathrm{shift}_h-1$, a common eigenfunction of two of these shifts. Since $\log q_0/\log q_1$ is irrational, that eigenfunction is an exponential $e^{su}$. Then $q_i^{s}$ is algebraic for every $i$. The six exponentials theorem \cite[Ch.~II]{Lan66}, applied to $(s,1)$ and $(\log q_0,\log q_1,\log q_2)$, which are $\Q$-linearly independent, forces $s\in\Q$. Boundedness forces $s=0$. But then $1=d(u+h)-d(u)$ for a bounded $d$, which is impossible. So $c\equiv m$.
\item \emph{Odd weight.} Choose a split $q$ that is not a square in $E$. The recurrence with $c\equiv m$ reads $m\,\iota P_q(q^{w/2})=0$. If $q^{w/2}$ were a root, then, since $(q^{w/2})^2=q^w$ is not a square in $E$, so would be $-q^{w/2}$, contrary to splitness. So $m=0$.
\item \emph{Even weight $w=2\beta$.} Suppose $m\ne0$. Since $\chi^\beta$ is not in the hull of the lattice spanned by the translates of $\theta$, the source adjoins it to the lattice model. This gives a new model in which the coordinates of the old span read the numbers $a(p)-m/\!\int D$, and one extra coordinate reads the constant $-m/\!\int D$. The smoothed means of the first coordinates tend to $0$ along~$\mathcal U$. The source's estimate for marked coordinates then forces the smoothed mean of the extra coordinate, which equals $-m$, to have absolute value less than $|m|/2$. This is a contradiction, so $m=0$.
\end{enumerate}
Thus $c\equiv0$ along every $\mathcal U$, and $a$ has mean zero.
\end{sourcesketch}

The Galois clause follows by applying this law to geometric representations; for cohomology, purity of weight $i$ is supplied by the weight--monodromy results of the reciprocity chapters. The automorphic clause is then obtained from the Galois clause by isobaric reciprocity (Chapter~\ref{ch:10}), which attaches to the L-algebraic $\psi$ a semisimple geometric $\rho$ matching it, together with a unitarity step identifying the unitary parts with the normalised Satake parameters. In the source, therefore, the automorphic Sato--Tate law is a consequence of the Galois one, and not conversely.

\noindent\emph{Depends on Source Theorem~\ref{ch11:st-mean} and on the chapter theorems of Chapters~\ref{ch:4}, \ref{ch:5} and~\ref{ch:10}, all of which carry \novel{} content.}
%%%% ---- end ch11/B2.tex ----

\backmatter

%%%% ---- begin bibliography.tex ----

%%%% ---- end bibliography.tex ----


\begin{thebibliography}{99}

\bibitem{AC89} J.~Arthur and L.~Clozel, \emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula}, Annals of Mathematics Studies~120, Princeton University Press, Princeton, 1989.

\bibitem{AT09} E.~Artin and J.~Tate, \emph{Class Field Theory}, AMS Chelsea Publishing, Providence, RI, 2009 (reprint of the 1967 edition).

\bibitem{BB11} V.~Blomer and F.~Brumley, \emph{On the Ramanujan conjecture over number fields}, Ann. of Math. (2) \textbf{174} (2011), 581--605.

\bibitem{BC09} O.~Brinon and B.~Conrad, \emph{CMI Summer School notes on $p$-adic Hodge theory}, lecture notes, 2009.

\bibitem{Ber02} L.~Berger, \emph{Repr\'esentations $p$-adiques et \'equations diff\'erentielles}, Invent. Math. \textbf{148} (2002), 219--284.

\bibitem{Ber84} J.~N.~Bernstein, \emph{$P$-invariant distributions on $\mathrm{GL}(N)$ and the classification of unitary representations of $\mathrm{GL}(N)$ (non-Archimedean case)}, in: Lie Group Representations~II, Lecture Notes in Math.~1041, Springer, Berlin, 1984, 50--102.

\bibitem{BG17} D.~Barrera Salazar and L.~Guerberoff, \emph{On critical values of $L$-functions of potentially automorphic motives}, Manuscripta Math. \textbf{153} (2017), 341--371.

\bibitem{BH99} M.~R.~Bridson and A.~Haefliger, \emph{Metric Spaces of Non-Positive Curvature}, Grundlehren der mathematischen Wissenschaften~319, Springer-Verlag, Berlin, 1999.

\bibitem{BJ79} A.~Borel and H.~Jacquet, \emph{Automorphic forms and automorphic representations}, in: \emph{Automorphic Forms, Representations and $L$-Functions}, Proc. Sympos. Pure Math.~33, Part~1, Amer. Math. Soc., Providence, RI, 1979, 189--202.

\bibitem{BLGGT14} T.~Barnet-Lamb, T.~Gee, D.~Geraghty and R.~Taylor, \emph{Local-global compatibility for $l=p$, II}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{47} (2014), 165--179.

\bibitem{Bou12} N.~Bourbaki, \emph{Alg\`ebre, Chapitre 8: Modules et anneaux semi-simples}, 2nd ed., Springer, Berlin, 2012.

\bibitem{Box22} J.~Box, \emph{Elliptic curves over totally real quartic fields not containing $\sqrt5$ are modular}, Trans. Amer. Math. Soc. \textbf{375} (2022), 3129--3172.

\bibitem{BR10} A.~I.~Badulescu and D.~Renard, \emph{Unitary dual of $\mathrm{GL}(n)$ at archimedean places and global Jacquet--Langlands correspondence}, Compos. Math. \textbf{146} (2010), 1115--1164.

\bibitem{BZ77} I.~N.~Bernstein and A.~V.~Zelevinsky, \emph{Induced representations of reductive $p$-adic groups.~I}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{10} (1977), 441--472.

\bibitem{Car14} A.~Caraiani, \emph{Monodromy and local-global compatibility for $l=p$}, Algebra Number Theory \textbf{8} (2014), 1597--1646.

\bibitem{Cas80} W.~Casselman, \emph{The unramified principal series of $p$-adic groups.~I. The spherical function}, Compositio Math. \textbf{40} (1980), 387--406.

\bibitem{CH13} G.~Chenevier and M.~Harris, \emph{Construction of automorphic Galois representations,~II}, Camb. J. Math. \textbf{1} (2013), 53--73.

\bibitem{Cog04} J.~W.~Cogdell, \emph{Lectures on $L$-functions, converse theorems, and functoriality for $\mathrm{GL}_n$}, in: Lectures on Automorphic $L$-functions, Fields Institute Monographs~20, American Mathematical Society, Providence, 2004, 1--96.

\bibitem{CPS94} J.~W.~Cogdell and I.~I.~Piatetski-Shapiro, \emph{Converse theorems for $\mathrm{GL}_n$}, Publ. Math. IH\'ES \textbf{79} (1994), 157--214.

\bibitem{CPS99} J.~W.~Cogdell and I.~I.~Piatetski-Shapiro, \emph{Converse theorems for $\mathrm{GL}_n$,~II}, J. Reine Angew. Math. \textbf{507} (1999), 165--188.

\bibitem{Del73} P.~Deligne, \emph{Les constantes des \'equations fonctionnelles des fonctions $L$}, in: \emph{Modular Functions of One Variable~II}, Lecture Notes in Math.~349, Springer, Berlin, 1973, 501--597.

\bibitem{Del74} P.~Deligne, \emph{La conjecture de Weil.~I}, Publ. Math. IH\'ES \textbf{43} (1974), 273--307.

\bibitem{Del80} P.~Deligne, \emph{La conjecture de Weil.~II}, Publ. Math. IH\'ES \textbf{52} (1980), 137--252.

\bibitem{DH81} P.~Deligne and G.~Henniart, \emph{Sur la variation, par torsion, des constantes locales d'\'equations fonctionnelles de fonctions $L$}, Invent. Math. \textbf{64} (1981), 89--118.

\bibitem{DNS20} M.~Derickx, F.~Najman and S.~Siksek, \emph{Elliptic curves over totally real cubic fields are modular}, Algebra Number Theory \textbf{14} (2020), 1791--1800.

\bibitem{EGH11} P.~Etingof, O.~Golberg, S.~Hensel, T.~Liu, A.~Schwendner, D.~Vaintrob and E.~Yudovina, \emph{Introduction to Representation Theory}, Student Mathematical Library~59, Amer. Math. Soc., Providence, 2011.

\bibitem{EGNO15} P.~Etingof, S.~Gelaki, D.~Nikshych and V.~Ostrik, \emph{Tensor Categories}, Mathematical Surveys and Monographs~205, American Mathematical Society, Providence, RI, 2015.

\bibitem{Fla79} D.~Flath, \emph{Decomposition of representations into tensor products}, in: \emph{Automorphic Forms, Representations and $L$-Functions}, Proc. Sympos. Pure Math.~33, Part~1, Amer. Math. Soc., Providence, 1979, 179--183.

\bibitem{FLHS15} N.~Freitas, B.~V.~Le~Hung and S.~Siksek, \emph{Elliptic curves over real quadratic fields are modular}, Invent. Math. \textbf{201} (2015), 159--206.

\bibitem{Fol95} G.~B.~Folland, \emph{A Course in Abstract Harmonic Analysis}, CRC Press, Boca Raton, 1995.

\bibitem{Fon94} J.-M.~Fontaine, \emph{Le corps des p\'eriodes $p$-adiques}, in: \emph{P\'eriodes $p$-adiques (Bures-sur-Yvette, 1988)}, Ast\'erisque \textbf{223} (1994), 59--101.

\bibitem{Fon94b} J.-M.~Fontaine, \emph{Repr\'esentations $p$-adiques semi-stables}, in: \emph{P\'eriodes $p$-adiques (Bures-sur-Yvette, 1988)}, Ast\'erisque \textbf{223} (1994), 113--184.

\bibitem{FV02} I.~B.~Fesenko and S.~V.~Vostokov, \emph{Local Fields and Their Extensions}, 2nd ed., Translations of Mathematical Monographs~121, American Mathematical Society, Providence, RI, 2002.

\bibitem{GGPS69} I.~M.~Gelfand, M.~I.~Graev and I.~I.~Piatetski-Shapiro, \emph{Representation Theory and Automorphic Functions}, W.~B.~Saunders, Philadelphia, 1969.

\bibitem{GJ78} S.~Gelbart and H.~Jacquet, \emph{A relation between automorphic representations of $\mathrm{GL}(2)$ and $\mathrm{GL}(3)$}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{11} (1978), 471--542.

\bibitem{GJ72} R.~Godement and H.~Jacquet, \emph{Zeta Functions of Simple Algebras}, Lecture Notes in Math.~260, Springer, Berlin, 1972.

\bibitem{Gln26} Anonymous, \texttt{constantterm/gln}: Lean~4 repository, \url{https://github.com/constantterm/gln}, revision \texttt{9924a35}, 29 December 2026.

\bibitem{GS01} S.~Gelbart and F.~Shahidi, \emph{Boundedness of automorphic $L$-functions in vertical strips}, J. Amer. Math. Soc. \textbf{14} (2001), no.~1, 79--107.

\bibitem{Gro98} B.~H.~Gross, \emph{On the Satake isomorphism}, in: Galois Representations in Arithmetic Algebraic Geometry, London Math. Soc. Lecture Note Ser.~254, Cambridge University Press, Cambridge, 1998, 223--238.

\bibitem{GR10} B.~H.~Gross and M.~Reeder, \emph{Arithmetic invariants of discrete Langlands parameters}, Duke Math. J. \textbf{154} (2010), 431--508.

\bibitem{HW08} G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers}, 6th ed., revised by D.~R.~Heath-Brown and J.~H.~Silverman, Oxford University Press, Oxford, 2008.

\bibitem{Hec20} E.~Hecke, \emph{Eine neue Art von Zetafunktionen und ihre Beziehungen zur Verteilung der Primzahlen. Zweite Mitteilung}, Math.~Z. \textbf{6} (1920), 11--51.

\bibitem{Hen00} G.~Henniart, \emph{Une preuve simple des conjectures de Langlands pour $\mathrm{GL}(n)$ sur un corps $p$-adique}, Invent. Math. \textbf{139} (2000), 439--455.

\bibitem{Hen93} G.~Henniart, \emph{Caract\'erisation de la correspondance de Langlands locale par les facteurs $\varepsilon$ de paires}, Invent. Math. \textbf{113} (1993), 339--350.

\bibitem{HR63} E.~Hewitt and K.~A.~Ross, \emph{Abstract Harmonic Analysis I}, Grundlehren der mathematischen Wissenschaften~115, Springer-Verlag, Berlin, 1963.

\bibitem{HT01} M.~Harris and R.~Taylor, \emph{The Geometry and Cohomology of Some Simple Shimura Varieties}, Annals of Mathematics Studies~151, Princeton University Press, Princeton, 2001.

\bibitem{Jac09} H.~Jacquet, \emph{Archimedean Rankin--Selberg integrals}, in: \emph{Automorphic Forms and $L$-Functions II}, Contemp. Math.~489, Amer. Math. Soc., Providence, RI, 2009, 57--172.

\bibitem{JL70} H.~Jacquet and R.~P.~Langlands, \emph{Automorphic Forms on $\mathrm{GL}(2)$}, Lecture Notes in Math.~114, Springer, Berlin, 1970.

\bibitem{JL18} H.~Jacquet and B.~Liu, \emph{On the local converse theorem for $p$-adic $\mathrm{GL}_n$}, Amer. J. Math. \textbf{140} (2018), 1399--1422.

\bibitem{JPSS83} H.~Jacquet, I.~I.~Piatetski-Shapiro and J.~A.~Shalika, \emph{Rankin--Selberg convolutions}, Amer. J. Math. \textbf{105} (1983), 367--464.

\bibitem{JS81} H.~Jacquet and J.~A.~Shalika, \emph{On Euler products and the classification of automorphic forms~II}, Amer. J. Math. \textbf{103} (1981), no.~4, 777--815.

\bibitem{JS81a} H.~Jacquet and J.~A.~Shalika, \emph{On Euler products and the classification of automorphic representations~I}, Amer. J. Math. \textbf{103} (1981), no.~3, 499--558.

\bibitem{JS90} H.~Jacquet and J.~A.~Shalika, \emph{Rankin--Selberg convolutions: Archimedean theory}, in: Festschrift in honor of I.~I.~Piatetski-Shapiro, Part~I, Israel Mathematical Conference Proceedings~2, Weizmann Science Press, Jerusalem, 1990, 125--207.

\bibitem{Kim03} H.~H.~Kim, \emph{Functoriality for the exterior square of $\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$}, with appendices by D.~Ramakrishnan and by H.~Kim and P.~Sarnak, J. Amer. Math. Soc. \textbf{16} (2003), 139--183.

\bibitem{KL15} A.~Knightly and C.~Li, \emph{Simple supercuspidal representations of $\mathrm{GL}(n)$}, Taiwanese J. Math. \textbf{19} (2015), 995--1029.

\bibitem{Kna94} A.~W.~Knapp, \emph{Local Langlands correspondence: the Archimedean case}, in: \emph{Motives}, Proc. Sympos. Pure Math.~55, Part~2, Amer. Math. Soc., Providence, 1994, 393--410.

\bibitem{Kon03} T.~Konno, \emph{A note on the Langlands classification and irreducibility of induced representations of $p$-adic groups}, Kyushu J. Math. \textbf{57} (2003), 383--409.

\bibitem{Kor06} J.~Korevaar, \emph{The Wiener--Ikehara theorem by complex analysis}, Proc. Amer. Math. Soc. \textbf{134} (2006), 1107--1116.

\bibitem{KS02} H.~H.~Kim and F.~Shahidi, \emph{Functorial products for $\mathrm{GL}_2\times\mathrm{GL}_3$ and the symmetric cube for $\mathrm{GL}_2$}, Ann. of Math. (2) \textbf{155} (2002), 837--893.

\bibitem{Kud94} S.~S.~Kudla, \emph{The local Langlands correspondence: the non-archimedean case}, in: Motives, Proceedings of Symposia in Pure Mathematics~55, Part~2, American Mathematical Society, Providence, 1994, 365--391.

\bibitem{KW09} C.~Khare and J.-P.~Wintenberger, \emph{Serre's modularity conjecture.~I}, Invent. Math. \textbf{178} (2009), 485--504.

\bibitem{Lan79} R.~P.~Langlands, \emph{On the notion of an automorphic representation}, in: \emph{Automorphic Forms, Representations and $L$-Functions}, Proc. Sympos. Pure Math.~33, Part~1, Amer. Math. Soc., Providence, RI, 1979, 203--207.

\bibitem{Lan80} R.~P.~Langlands, \emph{Base Change for $\mathrm{GL}(2)$}, Annals of Mathematics Studies~96, Princeton University Press, Princeton, 1980.

\bibitem{Lan66} S.~Lang, \emph{Introduction to Transcendental Numbers}, Addison-Wesley, Reading, MA, 1966.

\bibitem{Lan94} S.~Lang, \emph{Algebraic Number Theory}, 2nd ed., Graduate Texts in Mathematics~110, Springer-Verlag, New York, 1994.

\bibitem{LO77} J.~C.~Lagarias and A.~M.~Odlyzko, \emph{Effective versions of the Chebotarev density theorem}, in: \emph{Algebraic Number Fields: $L$-functions and Galois Properties} (Durham, 1975), Academic Press, London, 1977, 409--464.

\bibitem{LRS99} W.~Luo, Z.~Rudnick and P.~Sarnak, \emph{On the generalized Ramanujan conjecture for $\mathrm{GL}(n)$}, in: \emph{Automorphic Forms, Automorphic Representations, and Arithmetic} (Fort Worth, 1996), Proc. Sympos. Pure Math.~66, Part~2, Amer. Math. Soc., Providence, 1999, 301--310.

\bibitem{MW89} C.~M{\oe}glin and J.-L.~Waldspurger, \emph{Le spectre r\'esiduel de $\mathrm{GL}(n)$}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{22} (1989), 605--674.

\bibitem{MW95} C.~M\oe glin and J.-L.~Waldspurger, \emph{Spectral Decomposition and Eisenstein Series: A Paraphrase of the Scriptures}, Cambridge Tracts in Mathematics~113, Cambridge University Press, Cambridge, 1995.

\bibitem{Nar04} W.~Narkiewicz, \emph{Elementary and Analytic Theory of Algebraic Numbers}, 3rd ed., Springer Monographs in Mathematics, Springer-Verlag, Berlin, 2004.

\bibitem{Neu99} J.~Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften~322, Springer-Verlag, Berlin, 1999.

\bibitem{NSW08} J.~Neukirch, A.~Schmidt and K.~Wingberg, \emph{Cohomology of Number Fields}, 2nd ed., Grundlehren der mathematischen Wissenschaften~323, Springer-Verlag, Berlin, 2008.

\bibitem{NT21} J.~Newton and J.~A.~Thorne, \emph{Symmetric power functoriality for holomorphic modular forms}, Publ. Math. IH\'ES \textbf{134} (2021), 1--116.

\bibitem{NT21b} J.~Newton and J.~A.~Thorne, \emph{Symmetric power functoriality for holomorphic modular forms, II}, Publ. Math. IH\'ES \textbf{134} (2021), 117--152.

\bibitem{OAI26} OpenAI, \emph{The arithmetic tensor curve: a guide to Papers I--XXIX}, 30 December 2026, \url{https://github.com/openai/math/tree/main/preprints/The-arithmetic-tensor-curve-December-30-2026}.

\bibitem{Ram00} D.~Ramakrishnan, \emph{Modularity of the Rankin--Selberg $L$-series, and multiplicity one for $\mathrm{SL}(2)$}, Ann. of Math. (2) \textbf{152} (2000), 45--111.

\bibitem{Sch13} P.~Scholze, \emph{The local Langlands correspondence for $\mathrm{GL}_n$ over $p$-adic fields}, Invent. Math. \textbf{192} (2013), 663--715.

\bibitem{RS62} J.~B.~Rosser and L.~Schoenfeld, \emph{Approximate formulas for some functions of prime numbers}, Illinois J. Math. \textbf{6} (1962), 64--94.

\bibitem{Ser68} J.-P.~Serre, \emph{Abelian $\ell$-adic Representations and Elliptic Curves}, W.~A.~Benjamin, New York, 1968.

\bibitem{Ser77} J.-P.~Serre, \emph{Linear Representations of Finite Groups}, Graduate Texts in Mathematics~42, Springer-Verlag, New York, 1977.

\bibitem{Ser79} J.-P.~Serre, \emph{Local Fields}, Graduate Texts in Mathematics~67, Springer-Verlag, New York, 1979.

\bibitem{Ser79b} J.-P.~Serre, \emph{Groupes alg\'ebriques associ\'es aux modules de Hodge--Tate}, in: Journ\'ees de g\'eom\'etrie alg\'ebrique de Rennes~III, Ast\'erisque \textbf{65} (1979), 155--188.

\bibitem{Sha74} J.~A.~Shalika, \emph{The multiplicity one theorem for $\mathrm{GL}_n$}, Ann. of Math. (2) \textbf{100} (1974), 171--193.

\bibitem{Sha81} F.~Shahidi, \emph{On certain $L$-functions}, Amer. J. Math. \textbf{103} (1981), no.~2, 297--355.

\bibitem{Shi11} S.~W.~Shin, \emph{Galois representations arising from some compact Shimura varieties}, Ann. of Math. (2) \textbf{173} (2011), 1645--1741.

\bibitem{Sil78} A.~J.~Silberger, \emph{The Langlands quotient theorem for $p$-adic groups}, Math. Ann. \textbf{236} (1978), 95--104.

\bibitem{Sor10} C.~M.~Sorensen, \emph{Galois representations attached to Hilbert--Siegel modular forms}, Doc. Math. \textbf{15} (2010), 623--670.

\bibitem{SS03} E.~M.~Stein and R.~Shakarchi, \emph{Fourier Analysis: An Introduction}, Princeton Lectures in Analysis~I, Princeton University Press, Princeton, 2003.

\bibitem{ST68} J.-P.~Serre and J.~Tate, \emph{Good reduction of abelian varieties}, Ann. of Math. (2) \textbf{88} (1968), 492--517.

\bibitem{Tad86} M.~Tadi\'c, \emph{Classification of unitary representations in irreducible representations of general linear group (non-Archimedean case)}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{19} (1986), 335--382.

\bibitem{Tat50} J.~Tate, \emph{Fourier analysis in number fields and Hecke's zeta-functions}, thesis, Princeton, 1950; in: J.~W.~S.~Cassels and A.~Fr\"ohlich (eds.), \emph{Algebraic Number Theory}, Academic Press, London, 1967, 305--347.

\bibitem{Tat67} J.~Tate, \emph{$p$-divisible groups}, in: \emph{Proceedings of a Conference on Local Fields (Driebergen, 1966)}, Springer, Berlin, 1967, 158--183.

\bibitem{Tat79} J.~Tate, \emph{Number theoretic background}, in: \emph{Automorphic Forms, Representations and $L$-Functions}, Proc. Sympos. Pure Math.~33, Part~2, Amer. Math. Soc., Providence, 1979, 3--26.

\bibitem{Tit86} E.~C.~Titchmarsh, \emph{The Theory of the Riemann Zeta-Function}, 2nd ed., revised by D.~R.~Heath-Brown, Oxford University Press, Oxford, 1986.

\bibitem{Tun81} J.~Tunnell, \emph{Artin's conjecture for representations of octahedral type}, Bull. Amer. Math. Soc. (N.S.) \textbf{5} (1981), 173--175.

\bibitem{Wei56} A.~Weil, \emph{On a certain type of characters of the id\`ele-class group of an algebraic number-field}, in: Proceedings of the International Symposium on Algebraic Number Theory (Tokyo and Nikko, 1955), Science Council of Japan, Tokyo, 1956, 1--7.

\bibitem{Wid41} D.~V.~Widder, \emph{The Laplace Transform}, Princeton University Press, Princeton, 1941.

\bibitem{Yang23} Z.~Yang, \emph{New approaches to $\mathfrak{gl}_N$ weight system}, Izv. Math. \textbf{87} (2023), 1255--1270.

\bibitem{Zel80} A.~V.~Zelevinsky, \emph{Induced representations of reductive $p$-adic groups.~II. On irreducible representations of $\mathrm{GL}(n)$}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{13} (1980), 165--210.

\end{thebibliography}
\end{document}